\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,french,german,english]{babel}
\frenchsetup{StandardLayout=true}
\usepackage{textalpha}
\DeclareFontFamily{LGR}{lmr}{}
\DeclareFontShape{LGR}{lmr}{m}{n}{<->ssub*cmr/m/n}{}
\DeclareFontShape{LGR}{lmr}{m}{it}{<->ssub*cmr/m/it}{}
\DeclareFontShape{LGR}{lmr}{bx}{n}{<->ssub*cmr/bx/n}{}
\DeclareFontShape{LGR}{lmr}{b}{n}{<->ssub*cmr/bx/n}{}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{multicol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Georg Cantor, The Papers 1867–1899. Original text with an AI translation into English},
pdfsubject={The papers in which Cantor made set theory, with his theses, his work on trigonometric series, his philosophical essays and letters, in German, French and Latin with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Georg Cantor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Cantor-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\csdef{L@de@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Cantor}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Cantor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Year\hfil\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{cantor}
\UnitName{de}{D67}{1867.~De aequationibus secundi gradus}
\UnitName{de}{Z13}{1868.~Zwei Sätze über quadratische Formen}
\UnitName{de}{Z14a}{1869a.~Die einfachen Zahlensysteme}
\UnitName{de}{Z14b}{1869b.~Zerlegung in unendliche Producte}
\UnitName{de}{H69}{1869c.~De transformatione formarum ternariarum}
\UnitName{de}{C72a}{1870a.~Trigonometrische Reihen: Lehrsatz}
\UnitName{de}{C72b}{1870b.~Trigonometrische Reihen: Eindeutigkeit}
\UnitName{de}{C73}{1871a.~Notiz zu dem Aufsatze}
\UnitName{de}{M04}{1871b.~Ueber trigonometrische Reihen}
\UnitName{de}{M05a}{1872a.~Ausdehnung eines Satzes}
\UnitName{de}{M05b}{1872b.~Algebraische Notiz}
\UnitName{de}{H73}{1873.~Notizen über die Wahrscheinlichkeitsrechnung}
\UnitName{de}{C77}{1874.~Alle reellen algebraischen Zahlen}
\UnitName{de}{C84}{1878.~Ein Beitrag zur Mannigfaltigkeitslehre}
\UnitName{de}{N79}{1879a.~Stetige Mannigfaltigkeiten}
\UnitName{de}{M15}{1879b.~Lineare Punktmannichfaltigkeiten, 1}
\UnitName{de}{M16a}{1880a.~Bemerkung über trigonometrische Reihen}
\UnitName{de}{M16b}{1880b.~Fernere Bemerkung}
\UnitName{de}{M16c}{1880c.~Zahlentheoretische Functionen}
\UnitName{de}{M17}{1880d.~Lineare Punktmannichfaltigkeiten, 2}
\UnitName{de}{M19}{1882a.~Condensation der Singularitäten}
\UnitName{de}{M20}{1882b.~Lineare Punktmannichfaltigkeiten, 3}
\UnitName{de}{M21a}{1883a.~Lineare Punktmannichfaltigkeiten, 4}
\UnitName{de}{M21b}{1883b.~Punktmannichfaltigkeiten, 5: Grundlagen}
\UnitName{de}{A02}{1883c.~Sur divers théorèmes}
\UnitName{de}{M23}{1884a.~Lineare Punktmannichfaltigkeiten, 6}
\UnitName{de}{A04}{1884b.~De la puissance des ensembles parfaits}
\UnitName{de}{R84}{1884c.~Besprechung: H. Cohen}
\UnitName{de}{R85}{1885a.~Besprechung: G. Frege}
\UnitName{de}{A07}{1885b.~Verschiedene Theoreme}
\UnitName{de}{S85}{1885c.~Ludwig Scheeffer}
\UnitName{de}{P88}{1886.~Standpunkte: das actuale Unendliche}
\UnitName{de}{P91a}{1887a.~Lehre vom Transfiniten, I–VIII}
\UnitName{de}{P91b}{1887b.~Lehre vom Transfiniten, VIII}
\UnitName{de}{P92}{1888.~Lehre vom Transfiniten, Schluß}
\UnitName{de}{M33}{1889.~Bemerkung: Irrationalzahlen}
\UnitName{de}{J01}{1892.~Eine elementare Frage}
\UnitName{de}{M46}{1895a.~Transfinite Mengenlehre, 1}
\UnitName{de}{R95}{1895b.~Sui numeri transfiniti}
\UnitName{de}{M49}{1897.~Transfinite Mengenlehre, 2}
\UnitName{de}{L99}{1899.~Briefe an und von Dedekind}
\UnitName{en}{D67}{1867.~Equations of the Second Degree}
\UnitName{en}{Z13}{1868.~Two Theorems on Quadratic Forms}
\UnitName{en}{Z14a}{1869a.~Simple Number Systems}
\UnitName{en}{Z14b}{1869b.~Numbers as Infinite Products}
\UnitName{en}{H69}{1869c.~Transformation of Ternary Forms}
\UnitName{en}{C72a}{1870a.~A Theorem on Trigonometric Series}
\UnitName{en}{C72b}{1870b.~Trigonometric Series: Uniqueness}
\UnitName{en}{C73}{1871a.~Note to the Paper Before}
\UnitName{en}{M04}{1871b.~On Trigonometric Series}
\UnitName{en}{M05a}{1872a.~Extension of a Theorem}
\UnitName{en}{M05b}{1872b.~A Note on Algebra}
\UnitName{en}{H73}{1873.~Notes on the Calculus of Probabilities}
\UnitName{en}{C77}{1874.~All Real Algebraic Numbers}
\UnitName{en}{C84}{1878.~A Contribution to the Theory of Manifolds}
\UnitName{en}{N79}{1879a.~Continuous Manifolds}
\UnitName{en}{M15}{1879b.~Linear Point Manifolds, 1}
\UnitName{en}{M16a}{1880a.~Remark on Trigonometric Series}
\UnitName{en}{M16b}{1880b.~Another Remark}
\UnitName{en}{M16c}{1880c.~Functions in Number Theory}
\UnitName{en}{M17}{1880d.~Linear Point Manifolds, 2}
\UnitName{en}{M19}{1882a.~Condensation of Singularities}
\UnitName{en}{M20}{1882b.~Linear Point Manifolds, 3}
\UnitName{en}{M21a}{1883a.~Linear Point Manifolds, 4}
\UnitName{en}{M21b}{1883b.~Linear Point Manifolds, 5: Foundations}
\UnitName{en}{A02}{1883c.~On Several Theorems}
\UnitName{en}{M23}{1884a.~Linear Point Manifolds, 6}
\UnitName{en}{A04}{1884b.~On the Cardinality of Perfect Sets}
\UnitName{en}{R84}{1884c.~Review of H. Cohen}
\UnitName{en}{R85}{1885a.~Review of G. Frege}
\UnitName{en}{A07}{1885b.~Various Theorems}
\UnitName{en}{S85}{1885c.~Ludwig Scheeffer}
\UnitName{en}{P88}{1886.~Standpoints on the Actual Infinite}
\UnitName{en}{P91a}{1887a.~Theory of the Transfinite, I–VIII}
\UnitName{en}{P91b}{1887b.~Theory of the Transfinite, VIII}
\UnitName{en}{P92}{1888.~Theory of the Transfinite, End}
\UnitName{en}{M33}{1889.~Remark: Irrational Numbers}
\UnitName{en}{J01}{1892.~An Elementary Question}
\UnitName{en}{M46}{1895a.~Transfinite Set Theory, 1}
\UnitName{en}{R95}{1895b.~On Transfinite Numbers}
\UnitName{en}{M49}{1897.~Transfinite Set Theory, 2}
\UnitName{en}{L99}{1899.~Letters to and from Dedekind}

\input{figures}
\begin{document}
\shorthandoff{"}
\Drop{cover}{0}{Georg Cantor}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1867 to 1899}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Georg Cantor}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Abhandlungen 1867--1899\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Papers 1867--1899\par}
\vskip 4.5mm
\noindent{\large\color{Ink}From the first printings\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large The papers in which set theory was made. It starts with trigonometric series: to say at which points such a series may be left unexamined, Cantor takes the limit points of a set, the limit points of those, and so on, until he has to count beyond the infinite. In 1874 he proves that the real numbers cannot be counted, in 1878 that a line has as many points as space, in 1883 he builds the infinite whole numbers, in 1892 he finds the diagonal argument, and in 1895 and 1897 he sums up the theory. Between them stand the essays in which he defends the actual infinite against philosophers, theologians and mathematicians. The letters of 1899 to Dedekind, about collections that cannot be thought of as finished, close the book. As far as we know, there was no English edition of all these papers before.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{de-1}{Original text, AI-transcribed}{German, French and Latin, after the first printings}
\ReadingChoice{en-1}{English translation}{AI translation of all the papers}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents: the papers year by year}\par\smallskip
\Go{en-C77}{The real numbers cannot be counted (1874)}\par\smallskip
\Go{en-M21b}{Foundations of the infinite numbers (1883)}\par\smallskip
\Go{en-P91a}{Letters on the actual infinite (1887)}\par\smallskip
\Go{en-J01}{The diagonal argument (1892)}\par\smallskip
\Go{en-M46}{Transfinite set theory (1895, 1897)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the first printings}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{D67}{1867}{De aequationibus secundi gradus indeterminatis}{On Indeterminate Equations of the Second Degree}{Doctoral thesis, Berlin, defended on 14 December 1867, printed by Carl Schultze}
\URow{Z13}{1868}{Zwei Sätze aus der Theorie der binären quadratischen Formen}{Two Theorems from the Theory of Binary Quadratic Forms}{Zeitschrift für Mathematik und Physik 13 (1868), pp. 259–261}
\URow{Z14a}{1869a}{Ueber die einfachen Zahlensysteme}{On Simple Number Systems}{Zeitschrift für Mathematik und Physik 14 (1869), pp. 121–128}
\URow{Z14b}{1869b}{Zwei Sätze über eine gewisse Zerlegung der Zahlen in unendliche Producte}{Two Theorems on a Certain Decomposition of Numbers into Infinite Products}{Zeitschrift für Mathematik und Physik 14 (1869), pp. 152–158}
\URow{H69}{1869c}{De transformatione formarum ternariarum quadraticarum}{On the Transformation of Ternary Quadratic Forms}{Habilitation thesis, Halle, defended on 23 April 1869, printed by Gustav Schade in Berlin}
\URow{C72a}{1870a}{Ueber einen die trigonometrischen Reihen betreffenden Lehrsatz}{On a Theorem Concerning Trigonometric Series}{Journal für die reine und angewandte Mathematik 72 (1870), pp. 130–138}
\URow{C72b}{1870b}{Beweis, dass eine für jeden reellen Werth von \(x\) durch eine trigonometrische Reihe gegebene Function \(f(x)\) sich nur auf eine einzige Weise in dieser Form darstellen lässt}{Proof That a Function \(f(x)\) Given by a Trigonometric Series for Every Real Value of \(x\) Can Be Represented in This Form in Only One Way}{Journal für die reine und angewandte Mathematik 72 (1870), pp. 139–142}
\URow{C73}{1871a}{Notiz zu dem Aufsatze: Beweis, dass eine für jeden reellen Werth von \(x\) \ldots}{Note on the Paper of 1870: Beweis, dass eine für jeden reellen Werth von \(x\) \ldots}{Journal für die reine und angewandte Mathematik 73 (1871), pp. 294–296}
\URow{M04}{1871b}{Ueber trigonometrische Reihen}{On Trigonometric Series}{Mathematische Annalen 4 (1871), pp. 139–143}
\URow{M05a}{1872a}{Ueber die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen}{On the Extension of a Theorem from the Theory of Trigonometric Series}{Mathematische Annalen 5 (1872), pp. 123–132}
\URow{M05b}{1872b}{Algebraische Notiz}{An Algebraic Note}{Mathematische Annalen 5 (1872), pp. 133–134}
\URow{H73}{1873}{Historische Notizen über die Wahrscheinlichkeitsrechnung}{Historical Notes on the Calculus of Probabilities}{Bericht über die Sitzungen der naturforschenden Gesellschaft zu Halle im Jahre 1873, pp. 34–42}
\URow{C77}{1874}{Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen}{On a Property of the Totality of All Real Algebraic Numbers}{Journal für die reine und angewandte Mathematik 77 (1874), pp. 258–262}
\URow{C84}{1878}{Ein Beitrag zur Mannigfaltigkeitslehre}{A Contribution to the Theory of Manifolds}{Journal für die reine und angewandte Mathematik 84 (1878), pp. 242–258}
\URow{N79}{1879a}{Ueber einen Satz aus der Theorie der stetigen Mannigfaltigkeiten}{On a Theorem in the Theory of Continuous Manifolds}{Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen 1879, pp. 127–135}
\URow{M15}{1879b}{Ueber unendliche, lineare Punktmannichfaltigkeiten, 1}{On Infinite Linear Point Manifolds, 1}{Mathematische Annalen 15 (1879), pp. 1–7}
\URow{M16a}{1880a}{Bemerkung über trigonometrische Reihen}{A Remark on Trigonometric Series}{Mathematische Annalen 16 (1880), pp. 113–114}
\URow{M16b}{1880b}{Fernere Bemerkung über trigonometrische Reihen}{A Further Remark on Trigonometric Series}{Mathematische Annalen 16 (1880), pp. 267–269}
\URow{M16c}{1880c}{Zur Theorie der zahlentheoretischen Functionen}{On the Theory of Arithmetic Functions}{Mathematische Annalen 16 (1880), pp. 583–588}
\URow{M17}{1880d}{Ueber unendliche, lineare Punktmannichfaltigkeiten, 2}{On Infinite Linear Point Manifolds, 2}{Mathematische Annalen 17 (1880), pp. 355–358}
\URow{M19}{1882a}{Ueber ein neues und allgemeines Condensationsprincip der Singularitäten von Functionen}{On a New and General Principle for the Condensation of Singularities of Functions}{Mathematische Annalen 19 (1882), pp. 588–594}
\URow{M20}{1882b}{Ueber unendliche, lineare Punktmannichfaltigkeiten, 3}{On Infinite Linear Point Manifolds, 3}{Mathematische Annalen 20 (1882), pp. 113–121}
\URow{M21a}{1883a}{Ueber unendliche, lineare Punktmannichfaltigkeiten, 4}{On Infinite Linear Point Manifolds, 4}{Mathematische Annalen 21 (1883), pp. 51–58}
\URow{M21b}{1883b}{Ueber unendliche, lineare Punktmannichfaltigkeiten, 5 (Grundlagen einer allgemeinen Mannichfaltigkeitslehre)}{On Infinite Linear Point Manifolds, 5 (Foundations of a General Theory of Manifolds)}{Mathematische Annalen 21 (1883), pp. 545–591; at the same time a book of its own, Leipzig 1883, with the title and foreword given here in front}
\URow{A02}{1883c}{Sur divers théorèmes de la théorie des ensembles de points situés dans un espace continu à \(n\) dimensions}{On Several Theorems in the Theory of Sets of Points Lying in a Continuous Space of \(n\) Dimensions}{Acta Mathematica 2 (1883), pp. 409–414}
\URow{M23}{1884a}{Ueber unendliche, lineare Punktmannichfaltigkeiten, 6}{On Infinite Linear Point Manifolds, 6}{Mathematische Annalen 23 (1884), pp. 453–488}
\URow{A04}{1884b}{De la puissance des ensembles parfaits de points}{On the Cardinality of Perfect Sets of Points}{Acta Mathematica 4 (1884), pp. 381–392}
\URow{R84}{1884c}{Besprechung von H. Cohen, Das Princip der Infinitesimal-Methode und seine Geschichte}{Review of H. Cohen, Das Princip der Infinitesimal-Methode und seine Geschichte}{Deutsche Litteraturzeitung 5 (1884), columns 266–268}
\URow{R85}{1885a}{Besprechung von G. Frege, Die Grundlagen der Arithmetik}{Review of G. Frege, Die Grundlagen der Arithmetik}{Deutsche Litteraturzeitung 6 (1885), columns 728–729}
\URow{A07}{1885b}{Über verschiedene Theoreme aus der Theorie der Punctmengen in einem \(n\)-fach ausgedehnten stetigen Raume \(G_n\)}{On Various Theorems in the Theory of Point Sets in an \(n\)-Fold Extended Continuous Space \(G_n\)}{Acta Mathematica 7 (1885), pp. 105–124}
\URow{S85}{1885c}{Ludwig Scheeffer (Nekrolog)}{Ludwig Scheeffer (Obituary)}{Bibliotheca Mathematica 1885, pp. 197–199; given here after the collected edition of 1932, pp. 368–369}
\URow{P88}{1886}{Über die verschiedenen Standpunkte in Bezug auf das actuale Unendliche}{On the Various Standpoints Concerning the Actual Infinite}{Zeitschrift für Philosophie und philosophische Kritik 88 (1886), pp. 224–233}
\URow{P91a}{1887a}{Mitteilungen zur Lehre vom Transfiniten, 1}{Communications on the Theory of the Transfinite, 1}{Zeitschrift für Philosophie und philosophische Kritik 91 (1887), pp. 81–125}
\URow{P91b}{1887b}{Mitteilungen zur Lehre vom Transfiniten, 2}{Communications on the Theory of the Transfinite, 2}{Zeitschrift für Philosophie und philosophische Kritik 91 (1887), pp. 252–270}
\URow{P92}{1888}{Mitteilungen zur Lehre vom Transfiniten, 3}{Communications on the Theory of the Transfinite, 3}{Zeitschrift für Philosophie und philosophische Kritik 92 (1888), pp. 240–265}
\URow{M33}{1889}{Bemerkung mit Bezug auf den Aufsatz: Zur Weierstrass'-Cantor'schen Theorie der Irrationalzahlen in Math. Annalen Bd. XXXIII, p. 154}{Remark on the Paper: Zur Weierstrass'-Cantor'schen Theorie der Irrationalzahlen in Math. Annalen vol. XXXIII, p. 154}{Mathematische Annalen 33 (1889), p. 476}
\URow{J01}{1892}{Ueber eine elementare Frage der Mannigfaltigkeitslehre}{On an Elementary Question in the Theory of Manifolds}{Jahresbericht der Deutschen Mathematiker-Vereinigung 1 (1892), pp. 75–78}
\URow{M46}{1895a}{Beiträge zur Begründung der transfiniten Mengenlehre, 1}{Contributions to the Founding of Transfinite Set Theory, 1}{Mathematische Annalen 46 (1895), pp. 481–512}
\URow{R95}{1895b}{Sui numeri transfiniti}{On Transfinite Numbers}{Rivista di Matematica 5 (1895), pp. 104–109}
\URow{M49}{1897}{Beiträge zur Begründung der transfiniten Mengenlehre, 2}{Contributions to the Founding of Transfinite Set Theory, 2}{Mathematische Annalen 49 (1897), pp. 207–246}
\URow{L99}{1899}{Aus dem Briefwechsel zwischen Cantor und Dedekind}{From the Correspondence Between Cantor and Dedekind}{Letters of July and August 1899, after the collected edition of 1932, pp. 443–450}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{de}{en}{Original}{English}
\bookmark[dest=Cantor-de-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\selectlanguage{latin}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{D67}{1}{1867. De aequationibus secundi gradus}{1}
\Source{Doctoral thesis, Berlin, defended on 14 December 1867, printed by Carl Schultze}
\NFolio{D67}{0}\ChapTitle{DE AEQUATIONIBUS SECUNDI GRADUS INDETERMINATIS.}
\Center{DISSERTATIO INAUGURALIS}
\Center{QUAM}
\Center{CONSENSU ET AUCTORITATE}
\Center{AMPLISSIMI PHILOSOPHORUM ORDINIS}
\Center{IN}
\Center{ALMA LITTERARUM UNIVERSITATE FRIDERICA GUILELMA}
\Center{\Sp{BEROLINENSI}}
\Center{PRO}
\Center{SUMMIS IN PHILOSOPHIA HONORIBUS}
\Center{RITE CAPESSENDIS}
\Center{DIE XIV. M. DECEMBRIS A. MDCCCLXVII}
\Center{H. L. Q. S.}
\Center{PUBLICE DEFENDET}
\Center{\Sp{AUCTOR}}
\Center{\textbf{GEORGIUS CANTOR}}
\Center{PETROPOLITANUS.}
\ShortRule
\Center{ADVERSARII ERUNT:}
\Center{M. SIMON, \textsc{dr. phil.}}
\Center{M. HENOCH, \textsc{dr. phil.}}
\Center{E. LAMPE, \textsc{dr. phil.}}
\ShortRule
\Center{BEROLINI}
\Center{TYPIS CAROLI SCHULTZII}
\Center{KOMMANDANTEN-STRASSE.}
\NFolio{D67}{a}\Center{\Sp{VIRIS OPTIMIS CARISSIMIS}}
\Center{EDUARDO FLERSHEIM,}
\Center{BERNHARDO HORKHEIMER}
\NFolio{D67}{b}\Center{HASCE STUDIORUM PRIMITIAS}
\Center{EA QUA PAR EST REVERENTIA}
\Right{OFFERT}
\Right{\Sp{AUCTOR.}}
\NFolio{D67}{1}\InnerTitle{DE AEQUATIONIBUS SECUNDI GRADUS INDETERMINATIS.}
Problema de quo in sequentibus agimus hoc est: aequationis homogeneae secundi gradus \(F(X,Y,Z)=0\) solutiones omnes in numeris integris invenire. --- Convenit problema cum illo: aequationis \(F(\xi,\eta,1)=0\) omnes solutiones in numeris rationalibus invenire; --- quod a Diophanti temporibus tum sagacitatem multorum mathematicorum ad disquisitionem elicuit, quum denique\Fn{Histoire de l'Ac. de Berlin, 1767, p. 167.} ab ill. Lagrange primum ita investigatum est, ut nihil dubitationis relinqueretur.

Quodsi nihilominus denuo hanc quaestionem tractavi, causa mihi afferenda est, quae conatum probet. Quam ob rem solutione Lagrangii breviter exposita, ad ea adjumenta paucis verbis redeamus, quibus ill. Legendre et ill. Gauss rem perlucidiorem perfectioremque reddiderunt.~---

Lagrange postquam substitutione rationali aequationem generalem ad formam \(X^2=AY^2+BZ^2\) reduxit, ostendit, si haec aequatio solutionem admittat, semper alteram ejusdem formae aequationem exhiberi \(X_1^2=A_1Y_1^2+B_1Z_1^2\), in qua \(A_1B_1<AB\), quae et ipsa in numeris integris solvi possit; ex cujus solutione vice versa primae aequationis solutio proficiscitur. Quae transformatio si ad secundam aequationem rursus adhibetur et iterum iterumque repetitur, donec effici possit, perspicuum est, aut aequationem prodire, ad quam ratio processus nullo modo applicari possit, quae igitur irresolubilis sit et hanc indolem in omnes aequationes anteeuntes transferat, aut aequationem nasci, in qua productum \(AB=\pm 1\); ergo aequationem ultimam hujus formae esse: \(X^2=Y^2\pm Z^2\), qua omnes aequationes usque ad datam primam resolubiles fieri apparet.~---

Patet hanc rationem problematis investigandi tam quaestionem de possibilitate solutionis in omni casu decernere, quam in casu resolubili solutiones patefacere.

Quae via etiam ex essentia problematis ita est hausta, ut\Fn{Hist. de l'Ac. de Paris, 1784, p. 507. nec minus: Legendre, th. d. nombres, 1830. Tome I p. 32.} Legendre superstruere ei potuerit demonstrationem pulcherrimi illius theorematis, quod conditiones necessarias et sufficientes resolubilitatis exhibet. --- Si aequatio generalis substitutionibus rationalibus effectis ad hanc formam reducta est:

\(aXX+a'YY+a''ZZ=0\), ubi \(a\), \(a'\), \(a''\) numeri integri sunt, qui alius ad alium primi inter se sunt neque ullos divisores quadraticos implicant, ex theoremate ill. Legendre necessariae et sufficientes resolubilitatis conditiones hae sunt:

1) \(a\), \(a'\), \(a''\) eodem signo \(\pm\) non affecti;

2) \(-a'a''Ra\), \(-a''aRa'\), \(-aa'Ra''\), ubi littera \(R\) duabus quantitatibus interposita indicat, priorem sequentis esse residuum quadraticum.~---

Gauss profert in disq. arithmeticis\Fn{C. F. Gauss Werke, Göttingen, 1863, Bd. I p. 349.} duas novas theorematis demonstrationes, quae in eo praecipue nituntur, quod illis conditionibus locum habentibus forma \NFolio{D67}{2}\(aXX+a'YY+a''ZZ\) per substitutionem quandam rationalem et linearem in formam indefinitam determinantis 1 transit, quae ex § 277 ejusdem operis formae \(YY-2XZ\) aequivalet; quum aequatio \(YY-2XZ=0\) in integris resolubilis sit, solutionem datae trahit.~---

Ope unius solutionis aequationis \(F(X,Y,Z)=0\) formulae deducuntur, quae omnes solutiones complectuntur, et quae hanc ob causam problema absolvere omnibus visae sunt. Quae formulae tales sunt:
\[X:Y:Z=\varphi\left(\frac{p}{q},1\right):\psi\left(\frac{p}{q},1\right):\chi\left(\frac{p}{q},1\right),\]
ubi \(\varphi\), \(\psi\), \(\chi\) sunt functiones secundi gradus integrae ipsius \(\frac{p}{q}\), coefficientibus integris affectae.

Ad quemvis ipsius \(\frac{p}{q}\) valorem rationalem solum duae solutiones \(X_0\), \(Y_0\), \(Z_0\), \(-X_0\), \(-Y_0\), \(-Z_0\), ejus indolis referuntur, ut nullus divisor communis numeros illos metiatur; repraesentantur hae solutiones, quas \emph{irreducibiles} appellemus et ex quibus propter homogeneitatem aequationis omnia pendent, hisce formulis:
\[X_0=\pm\frac{\varphi(p,q)}{t};\quad Y_0=\pm\frac{\psi(p,q)}{t};\quad Z_0=\pm\frac{\chi(p,q)}{t}.\]
ubi ipsis \(p\), \(q\) omnes valores numerici attribuendi, qui inter se primi sunt, et ubi \(t\) divisorem maximum communem ipsorum \(\varphi\), \(\psi\), \(\chi\) denotat.~---

\emph{Sed quum ex hac numeri \(t\) definitione non eluceat, quomodo \(t\) generaliter e numeris \(p\), \(q\) pendeat, quumque igitur pro unoquoque binorum numerorum \(p\), \(q\) complexu peculiari operatione ad \(t\) computandum opus sit}, mihi quidem in illis formulis solutio problema absolvens inesse non videtur.

Quum quae in hac solutione imperfecta sunt applicatione quadam problematis luce clariora mihi reddita sint, ad subtilem disquisitionem aggressus cognovi, omnes aequationis resolubilis \(F(X,Y,Z)=0\) solutiones irreducibiles in multitudinem finitam systematum discedere, quorum unumquodque sub forma:
\[X_0=\varphi_\lambda(p,q);\quad Y_0=\psi_\lambda(p,q);\quad Z_0=\chi_\lambda(p,q)\]
repraesentari potest, ubi \(\varphi_\lambda\), \(\psi_\lambda\), \(\chi_\lambda\) formae sunt binariae, coefficientibus integris affectae; ubi \(p\), \(q\) eosdem numeros quos supra significant, ea conditione, ut campus horum numerorum in quovis systemate congruentiis linearibus circumscriptus sit. --- Hinc fit ut in aspectu omnium systematum:
\[\begin{array}{ccc}\varphi_1&\psi_1&\chi_1\\ \varphi_2&\psi_2&\chi_2\\ \cdot&\cdot&\cdot\\ \varphi_\varrho&\psi_\varrho&\chi_\varrho,\end{array}\]
si ad peculiarem ipsorum \(p\), \(q\) variabilitatis modum intra fines uniuscujusque systematis attendis, modus perfectus et monogenes expositionis infinite multarum solutionum irreducibilium oriatur, ubi omnes operationes in omni generalitate sunt cogitatae.~---

Quod problema quum subtiliter perscrutatus elucubrarem, iis formis \(F(X,Y,Z)\) disquisitionem definivi, in quibus coefficientes ipsorum \(XZ\), \(YZ\), \(XY\) evanescunt; ex quo sequitur, in hac commentatione tantum solutionem expletam hujus aequationis:
\[aXX+a'YY+a''ZZ=0\text{ contineri. ---}\]

\Head{\SecMark{D67-s1}{§ 1}§ 1.}
Sit: \(F(X,Y,Z)=aXX+a'YY+a''ZZ+2bYZ+2b'ZX+2b''XY\) forma indefinita ternaria, ubi \(a\), \(a'\), \(a''\), \(b\), \(b'\), \(b''\) integros sine divisore communi designant; \NFolio{D67}{3}formam indefinitam eam esse inter omnes constat, quae tam positivos quam negativos valores admittat, ita ut pro ea de repraesentatione cifrae agi possit.~---

Porro determinantem:
\[D=abb+a'b'b'+a''b''b''-aa'a''-2bb'b''\]
cifram non aequare suppono; atque per formam adjunctam hanc intellectam volo:
\[G(U,V,W)=dUU+d'VV+d''WW+2eVW+2e'WU+2e''UV\]
ubi:
\[\begin{array}{lll}d=bb-a'a'';&d'=b'b'-aa'';&d''=b''b''-aa';\\ e=ab-b'b'';&e'=a'b'-bb'';&e''=a''b''-bb'.\text{ ---}\end{array}\]

Connectam variabiles \(X\), \(Y\), \(Z\), \(U\), \(V\), \(W\) his aequationibus:
\[U=\frac{1}{2}\frac{\partial F}{\partial X};\quad V=\frac{1}{2}\frac{\partial F}{\partial Y};\quad W=\frac{1}{2}\frac{\partial F}{\partial Z};\]
quibus rebus constitutis aequatio sequitur:
\[G(U,V,W)=D\cdot F(X,Y,Z).\text{ ---}\tag{1}\]

Si tres formae binariae quadraticae, coefficientibus integris affectae:
\[\varphi=\alpha xx+2\alpha'xy+\alpha''yy;\quad \psi=\beta xx+2\beta'xy+\beta''yy;\quad \chi=\gamma xx+2\gamma'xy+\gamma''yy\]
(in quibus coefficientem medium parem suppositum esse apparet) loco ipsorum \(X\), \(Y\), \(Z\) resp. in formam \(F\) substitutae, aequationi:
\[F(\varphi,\psi,\chi)=0\tag{2}\]
identice respectu ipsorum \(x\), \(y\) satisfaciunt, appello \((\varphi,\psi,\chi)\) \emph{solutionem formalem} aeq. \(F=0\). --- Statim breviter eas res algebraicas in medio ponam, quae ex identitate (2) manant, et a quibus initium considerationum arithmeticarum repetendum est. --- Quod facillime efficitur.

Nam positis:
\[\left.\begin{aligned}X&=\alpha\xi+2\alpha'\eta+\alpha''\zeta\\ Y&=\beta\xi+2\beta'\eta+\beta''\zeta\\ Z&=\gamma\xi+2\gamma'\eta+\gamma''\zeta\end{aligned}\right\}\tag{3}\]
habemus aequationem:
\[F(X,Y,Z)=2K(\eta\eta-\xi\zeta),\tag{4}\]
ubi:
\[K=-\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha}\alpha''=2F(\alpha',\beta',\gamma').\]

Determinante \(\Sigma\pm\alpha\beta'\gamma''\) littera \(\delta\) designato, e theoremate illo, determinantem formae datae multiplicatum per quadratum determinantis substitutionis aequalem esse determinanti formae transmutatae, si applicatur hoc theorema ad transformationem (4), prodit:
\[K^3=2D\delta^2;\text{ unde posito: }-\frac{K}{\delta}=H,\]
fit:
\[K=\frac{2D}{H^2};\quad \delta=-\frac{2D}{H^3};\tag{5}\]
ubi \(H\) ex definitione numerus rationalis.~---

Ex aequationibus: \(\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha}\alpha=0\); \(\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha}\alpha'=0\) manant:
\[\frac{1}{2}\frac{\partial F}{\partial\alpha}=c(\beta\gamma'-\gamma\beta');\quad \frac{1}{2}\frac{\partial F}{\partial\beta}=c(\gamma\alpha'-\alpha\gamma');\quad \frac{1}{2}\frac{\partial F}{\partial\gamma}=c(\alpha\beta'-\beta\alpha');\] \NFolio{D67}{4}pari modo inveniuntur:
\[\begin{array}{lll}\frac{\partial F}{\partial\alpha'}=c'(\beta\gamma''-\gamma\beta'');&\frac{\partial F}{\partial\beta'}=c'(\gamma\alpha''-\alpha\gamma'');&\frac{\partial F}{\partial\gamma'}=c'(\alpha\beta''-\beta\alpha''),\\ \frac{1}{2}\frac{\partial F}{\partial\alpha''}=c''(\beta'\gamma''-\gamma'\beta'');&\frac{1}{2}\frac{\partial F}{\partial\beta''}=c''(\gamma'\alpha''-\alpha'\gamma'');&\frac{1}{2}\frac{\partial F}{\partial\gamma''}=c''(\alpha'\beta''-\beta'\alpha'').\text{ ---}\end{array}\]

Numerum \(c\) invenias, si tres priores aeq. per \(\alpha''\), \(\beta''\), \(\gamma''\) resp. multiplicatas addis; fit \(c=H\). Eodem modo valores ipsorum \(c'\), \(c''\) evadunt, nempe:
\[c'=c''=c=H;\text{ ita ut denique assequaris:}\]
\[\left.\begin{array}{lll}\frac{1}{2}\frac{\partial F}{\partial\alpha}=H(\beta\gamma'-\gamma\beta');&\frac{1}{2}\frac{\partial F}{\partial\beta}=H(\gamma\alpha'-\alpha\gamma');&\frac{1}{2}\frac{\partial F}{\partial\gamma}=H(\alpha\beta'-\beta\alpha')\\ \frac{\partial F}{\partial\alpha'}=H(\beta\gamma''-\gamma\beta'');&\frac{\partial F}{\partial\beta'}=H(\gamma\alpha''-\alpha\gamma'');&\frac{\partial F}{\partial\gamma'}=H(\alpha\beta''-\beta\alpha'')\\ \frac{1}{2}\frac{\partial F}{\partial\alpha''}=H(\beta'\gamma''-\gamma'\beta'');&\frac{1}{2}\frac{\partial F}{\partial\beta''}=H(\gamma'\alpha''-\alpha'\gamma'');&\frac{1}{2}\frac{\partial F}{\partial\gamma''}=H(\alpha'\beta''-\beta'\alpha'')\end{array}\right\}\tag{6}\]

Qua in re annotandum est, quod, ut ex aequatione (4) aequationes (6) fluunt, ita ex his illa proficiscitur; quod facile persuasum tibi habeas.~---

Solvendo aeq. (3) pro \(\xi\), \(\eta\), \(\zeta\) et rationem habendo aeq. (5), (6), prodit:
\[\begin{aligned}\frac{2D}{H^2}\xi&=-\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha''}x=-\Sigma U\alpha''\\ \frac{2D}{H^2}\eta&=+\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha'}x=+\Sigma U\alpha'\\ \frac{2D}{H^2}\zeta&=-\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha}x=-\Sigma U\alpha.\end{aligned}\text{\Sic{c028}\Sic{c029}\Sic{c030}}\]

Qui valores in aeq.: \(G(U,\penalty300 V,\penalty300 W)=DF(X,\penalty300 Y,\penalty300 Z)=\frac{4D^2}{H^2}(\eta\eta-\xi\zeta)\) substituti, suppeditant:
\[G(U,V,W)=H^2\{(\alpha'U+\beta'V+\gamma'W)^2-(\alpha U+\beta V+\gamma W)(\alpha''U+\beta''V+\gamma''W)\}.\]

Extemplo relationes hae deducuntur:
\[\begin{array}{lll}d=H^2(\alpha'\alpha'-\alpha\alpha'');&d'=H^2(\beta'\beta'-\beta\beta'');&d''=H^2(\gamma'\gamma'-\gamma\gamma'');\\ 2e=H^2(2\beta'\gamma'-\beta\gamma''-\gamma\beta'');&2e'=H^2(2\gamma'\alpha'-\alpha\gamma''-\gamma\alpha'');&2e''=H^2(2\alpha'\beta'-\alpha\beta''-\beta\alpha''),\end{array}\tag{7}\]
unde cognoscitur, determinantes formarum binariarum \(\varphi\), \(\psi\), \(\chi\) ad numeros \(d\), \(d'\), \(d''\) rationem quadraticam habere; numerus \(H\) in eo characteristicum est solutioni \((\varphi,\psi,\chi)\), quod determinantes formarum \(\varphi\), \(\psi\), \(\chi\) definit; \emph{quare afficiam solutionem \((\varphi,\psi,\chi)\) definitione \((H=H_0)\)}, ut ex. g. solutio \((H=\pm 1)\) talis sit in qua \(H=\pm 1\), ergo:
\[\alpha'\alpha'-\alpha\alpha''=d,\ldots\]

Quae demonstravimus ostendunt, numerum rationalem \(H_0\), ut proprius sit alcs. solutionis formalis \((\varphi,\psi,\chi)\), ea natura necessario gaudere, ut numeri:
\[\frac{d}{H_0^2},\quad \frac{d'}{H_0^2},\quad \frac{d''}{H_0^2},\quad \frac{2e}{H_0^2},\quad \frac{2e'}{H_0^2},\quad \frac{2e''}{H_0^2},\quad \frac{2D}{H_0^2},\quad \frac{2D}{H_0^3}\]
integri fiant. Si \(H_0\) valorem rationalem ejusmodi assecutus est, solutio unaquaeque \NFolio{D67}{5}\((H=\pm H_0)\) substitutionem (3) praebet, quae \(F\) in \(\frac{4D}{H_0^2}(\eta\eta-\xi\zeta)\) transformat; vice versa substitutio quaelibet:
\[\begin{aligned}x&=\alpha\xi+\bar{\alpha}'\eta+\alpha''\zeta\\ y&=\beta\xi+\bar{\beta}'\eta+\beta''\zeta\\ z&=\gamma\xi+\gamma'\eta+\gamma''\zeta\end{aligned}\text{\Sic{c032}}\]
quae \(F\) in \(\frac{4D}{H_0^2}(\eta\eta-\xi\zeta)\) traducat, suppeditat solutionem \((H=\pm H_0)\):
\[\varphi=\alpha xx+2\frac{\bar{\alpha}'}{2}xy+\alpha''yy;\ldots\]

Nam propter aequationes: \(\frac{d}{H_0^2}=\left(\frac{\bar{\alpha}'}{2}\right)^2-\alpha\alpha'',\ldots,\) quae manifesto hic quoque locum habent, numeri \(\frac{\bar{\alpha}'}{2}\), \(\frac{\bar{\beta}'}{2}\), \(\frac{\bar{\gamma}'}{2}\) erunt integri \(\alpha'\), \(\beta'\), \(\gamma'\); quae deliberatio nobis multis locis usui erit.~---

\Head{\SecMark{D67-s2}{§ 2}§ 2.}
Si \((\varphi,\psi,\chi)\) est solutio formalis aeq. \(F=0\), ex ea infinite multas alias solutiones \emph{f.} deducas, mutando variabiles \(x\), \(y\) substitutione integra \(x=\lambda x'+\mu y'\); \(y=\nu x'+\varrho y'\), ubi \(\lambda\varrho-\mu\nu=\pm 1\); unde quum eluceat, duas solutiones \((\varphi,\psi,\chi)\) \((\varphi',\psi',\chi')\) ejusmodi idem solutionum in integris systema comprehendere, dicemus, solutiones \((\varphi,\psi,\chi)\) \((\varphi',\psi',\chi')\) \emph{ad idem systema pertinere}, vel \emph{aequivalentes esse.}~---

Pro solutionibus formalibus ejusdem systematis, \(H\) eodem vel contrario valore gaudet, prout substitutio, qua altera solutio in alteram mutatur, valorem \(+1\) vel \(-1\) habet.

Si duae solutiones formales substitutione \(\left[\begin{array}{c}\lambda,\mu\\ \nu,\varrho\end{array}\right]\) altera in alteram transformantur, ubi \(\lambda\), \(\mu\), \(\nu\), \(\varrho\) integros esse non oportet, praeter illam sola substitutio \(\left[\begin{array}{c}-\lambda,-\mu\\ -\nu,-\varrho\end{array}\right]\) datur, qua altera in alteram transeat.~---

Itaque si duae solutiones \((\varphi,\psi,\chi)\), \((\varphi',\psi',\chi')\) proponuntur, quarum prima substutione\Sic{c031} non integra, puta \(\left[\begin{array}{cc}\sqrt{2},&1\\ 0&\frac{1}{\sqrt{2}}\end{array}\right]\) in alteram transit, pro certo habemus illas ad idem systema non pertinere.~---

Proposita forma \(F_1(X_1,Y_1,Z_1)\) aequivalente formae \(F\), quae substitutione integra: \(X_1=\sigma X+\tau Y+\vartheta Z\); \(Y_1=\sigma'X+\tau'Y+\vartheta'Z\); \(Z_1=\sigma''X+\tau''Y+\vartheta''Z\) in \(F\) transit, ubi \(\Sigma\pm\sigma\tau'\vartheta''=\pm 1\), ex unaquaque aequationis \(F=0\) solutione formali \((\varphi,\psi,\chi)\) prodit solutio \emph{f.} \((\varphi_1,\psi_1,\chi_1)\) aeq. \(F_1=0\), harum formularum ope: \(\varphi_1=\Sigma\sigma\varphi\); \(\psi_1=\Sigma\sigma'\varphi\); \(\chi_1=\Sigma\sigma''\varphi\), et ex his formulis omnes solutiones formales \((H=\pm H_0)\) aeq. \(F_1=0\) eruuntur, ponendo pro \((\varphi,\psi,\chi)\) omnes solutiones \((H=\pm H_0)\) ipsius \(F=0\).~---

Si \((\varphi,\psi,\chi)\), \((\varphi',\psi',\chi')\) sunt duae solutiones ejusdem systematis ipsius \(F=0\), iis illarum formularum ope solutiones \((\varphi_1,\psi_1,\chi_1)\) \((\varphi_1',\psi_1',\chi_1')\) respondent aeq. \(F_1=0\), quae ad idem systema pertinent.~---

Quodsi in proximo § theorema nobis demonstrandum est, solam finitam solutionum \NFolio{D67}{6}formalium \((H=\pm H_0)\) multitudinem dari, quae ad aeq. \(F=0\) spectant, licet formam \(F\) in aequivalentem \(F_1\) transformare et in hac transformata theorema probare.~---

\Head{\SecMark{D67-s3}{§ 3}§ 3.}
\Sp{Theorema}. \emph{Multitudo systematum solutionum formalium aeq. \(F=0\), quae ad unum eundemque numerum characteristicum \(\pm H_0\) referendae sunt, aut cifrae aequalis, aut finita est.}~---

\Sp{Demonstratio}. --- Sinit forma quaelibet \(F\) transformationem in formam aequivalentem \(F_1\), in qua aliquis trium priorum coefficientium formae adjunctae \(G_1\), ex. g. tertius \(d_1''\) valore negativo a cifra discrepante gaudet; quod propter aeq.: \(\frac{d_1''}{H_0^2}=b_1''b_1''-a_1a_1'\) efficit, ut \(a_1\) et \(a_1'\) a cifra discrepent et eodem signo affecti sint. --- Etenim si inter \(X,Y,Z\), \(X_1,Y_1,Z_1\) aequationes praecedentis § intercedunt, inter variabiles \(U,V,W\), \(U_1,V_1,W_1\), formarum \(G\), \(G_1\) locum habebunt aeq.:
\[U=\sigma U_1+\sigma'V_1+\sigma''W_1;\quad V=\tau U_1+\tau'V_1+\tau''W_1;\quad W=\vartheta U_1+\vartheta'V_1+\vartheta''W_1,\]
unde:
\[d_1''=G(\sigma'',\tau'',\vartheta'').\]

Sed quandoquidem \(F\) et \(G\) sunt formae indefinitae, \(\sigma''\), \(\tau''\), \(\vartheta''\) ita accipere licet, ut \(F(\sigma'',\tau'',\vartheta'')<0\)\Sic{c034} fiat et ut hi tres numeri nullum divisorem communem habeant; quo facto ceteri substitutionis coefficientes ita assumantur ut: \(\Sigma\pm\sigma\tau'\vartheta''=\pm 1\); quae si ita se habent, substitutio cum postulato congruit.~---

Secundum annotationem ultimi § formam \(F\) in demonstratione nostra ea indole supponere licet, ut \(d''<0\), ergo \(a\gtrless 0\), \(a'\gtrless 0\), \(a\), \(a'\) eodem signo \(\pm\) affecti.~---

Quo posito proveniunt hae aequationes identicae (Disq. 271):
\[\left.\begin{aligned}F&=\frac{D}{d''}ZZ-\frac{d''}{a}\left(Y-\frac{e}{d''}Z\right)^2+a\left(X+\frac{b''}{a}Y+\frac{b'}{a}Z\right)^2\\ F&=\frac{D}{d''}ZZ-\frac{d''}{a'}\left(X-\frac{e'}{d''}Z\right)^2+a'\left(Y+\frac{b''}{a'}X+\frac{b}{a'}Z\right)^2\end{aligned}\right\}\tag{1}\]

Sit \((\varphi_1,\psi_1,\chi_1)\) solutio formalis aliqua \((H=\pm H_0)\) ipsius \(F=0\), si exsistat; proin \(\chi_1\) est forma determinantis negativi \(\frac{d''}{H_0^2}\); secundum ill. Lagrange semper forma ipsi \(\chi_1\) aequivalens exsistit:
\[\chi=\gamma xx+2\gamma'xy+\gamma''yy,\]
in qua inaequationes locum habent:
\[\gamma\leqq\sqrt{-\frac{4}{3}\frac{d''}{H_0^2}};\quad \gamma'\leqq\sqrt{-\frac{1}{3}\frac{d''}{H_0^2}}.\tag{2}\]

Applicemus transformationem, quae \(\chi_1\) in \(\chi\) traducit, ad solutionem \((\varphi_1,\psi_1,\chi_1)\), qua re solutio transit in aequivalentem \((\varphi,\psi,\chi)\); ponimus:
\[\varphi=\alpha xx+2\alpha'xy+\alpha''yy;\quad \psi=\beta xy+2\beta'xy+\beta''yy.\text{\Sic{c033}}\]

Quibus rebus effectis habemus propter aeq. (4) \Go{de-D67-s1}{§ 1}:
\[F(\alpha,\beta,\gamma)=0,\quad F(\alpha',\beta',\gamma')=\frac{D}{H_0^2};\text{ ---}\]
tum autem ex formulis (1) hjs. §:
\NFolio{D67}{7}\[\begin{aligned}-\frac{D}{d''}a\gamma\gamma&=-d''\left(\beta-\frac{e}{d''}\gamma\right)^2+a^2\left(\alpha+\frac{b''}{a}\beta+\frac{b'}{a}\gamma\right)^2\\ -\frac{D}{d''}a'\gamma\gamma&=-d''\left(\alpha-\frac{e'}{d''}\gamma\right)^2+a'^2\left(\beta+\frac{b''}{a'}\alpha+\frac{b}{a'}\gamma\right)^2\\ \frac{Da}{H_0^2}-\frac{D}{d''}a\gamma'\gamma'&=-d''\left(\beta'-\frac{e}{d''}\gamma'\right)^2+a^2\left(\alpha'+\frac{b''}{a}\beta'+\frac{b'}{a}\gamma'\right)^2\\ \frac{Da'}{H_0^2}-\frac{D}{d''}a'\gamma'\gamma'&=-d''\left(\alpha'-\frac{e'}{d''}\gamma'\right)^2+a'^2\left(\beta'+\frac{b''}{a'}\alpha'+\frac{b}{a'}\gamma'\right)^2.\end{aligned}\]

Quum \(d''\) sit \(<0\) et \(F\) forma indefinita, numeri \(Da\), \(Da'\) sunt positivi; hinc ex aequationibus ultimis ope inaeq. (2) inaequationes:
\[\frac{4}{3}\frac{Da}{H_0^2}\geqq-d''\left(\beta-\frac{e}{d''}\gamma\right)^2;\quad \frac{4}{3}\frac{Da}{H_0^2}>-d''\left(\alpha-\frac{e'}{d''}\gamma\right)^2\text{\Sic{c035}\Sic{c036}}\tag{3}\]
\[\frac{4}{3}\frac{Da'}{H_0^2}\geqq-d''\left(\beta'-\frac{e}{d''}\gamma'\right)^2;\quad \frac{4}{3}\frac{Da'}{H_0^2}\geqq-d''\left(\alpha'-\frac{e'}{d''}\gamma'\right)^2\text{\Sic{c037}}\tag{4}\]
derivantur.~---

Jamvero si cum his inaequationibus confers aeq.:
\[\alpha'\alpha'-\alpha\alpha''=\frac{d}{H_0^2};\quad \beta'\beta'-\beta\beta''=\frac{d'}{H_0^2};\quad \gamma'\gamma'-\gamma\gamma''=\frac{d''}{H_0^2},\]
nullo negotio cernas, numeros omnes \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\), \(\alpha''\), \(\beta''\), \(\gamma''\) inter certas limites jacere.~---

Sed quoniam in systemate solutionum \((H=\pm H_0)\) quolibet solutio formalis \((\varphi,\psi,\chi)\) ejus indolis invenitur, theorema probatum est.~---

\ShortRule
Qua postrema transformatione ad aequationem \(aXX+a'YY+a''ZZ=0\) adhibita, in qua numeri \(a\), \(a'\), \(a''\) inter se alius ad alium sunt primi atque eodem signo non affecti, neque ullum divisorem quadraticum habent, propositio nascitur:

In quovis solutionum formalium systemate \((H=\pm 1)\) solutio \((\varphi,\psi,\chi)\) datur, in qua:
\[\alpha\leqq\sqrt{\left(\frac{4}{3}a'a''\right)};\quad \beta\leqq\sqrt{\left(\frac{4}{3}a''a\right)};\quad \gamma\leqq\sqrt{\left(\frac{4}{3}aa'\right)};\]
ubi uncis indicamus, semper valores absolutos sumendos esse.~---

Jam in \Go{de-D67-s10}{§ 10} demonstrabimus, si aequationis illius solutio irreducibilis \(\alpha_1\), \(\beta_1\), \(\gamma_1\) exsistat, etiam solutionem formalem \((\varphi_1,\psi_1,\chi_1)\) \((H=\pm 1)\) exstare, ubi formae \(\varphi_1\), \(\psi_1\), \(\chi_1\) numeros \(\alpha_1\), \(\beta_1\), \(\gamma_1\) pro primis coefficientibus habent.~---

Quum igitur ex iis quae demonstravimus sequatur, in eodem systemate ad quod solutio \((\varphi_1,\psi_1,\chi_1)\) pertineat, solutionem \((\varphi,\psi,\chi)\) quoque adesse, in qua \(\alpha\), \(\beta\), \(\gamma\) intra illas limites jaceant, quumque porro:
\[a\alpha\alpha+a'\beta\beta+a''\gamma\gamma=0,\]
theorema obtinemus:

Si aequatio \(aXX+a'YY+a''ZZ=0\), ubi bini numerorum \(a\), \(a'\), \(a''\) inter se primi sunt, idemque nullo divisore quadratico neque eodem signo \(\pm\) affecti sunt, in integris resolubilis est, eadem jam per numeros \(\alpha\), \(\beta\), \(\gamma\) solvitur, qui intra limites inclusi sunt:
\NFolio{D67}{8}\[\alpha\leqq\sqrt{\left(\frac{4}{3}a'a''\right)};\quad \beta\leqq\sqrt{\left(\frac{4}{3}aa''\right)};\quad \gamma\leqq\sqrt{\left(\frac{4}{3}aa'\right)};\]
quod criterium manifesto in omni casu proposito quaestionem de resolubilitate ad discrimen adducit.~---

\Head{\SecMark{D67-s4}{§ 4}§ 4.}
Si data est aequatio \(aXX+a'YY+a''ZZ=0\) (quam brevitatis gratia posthac per \([a,a',a'']=0\) designabimus), ubi \(a\), \(a'\), \(a''\) sine divisore communi, neque eodem signo affectos supponimus, solutiones in integris possibiles ad solutiones alius aeq. \([p,p',p'']=0\) prorsus reduci possunt, in \emph{qua bini numerorum \(p\), \(p'\), \(p''\) divisorem communem non habent; quales aequationes brevitatis gratia aequationes primarias nominabimus.}

Etenim designato divisore ipsis \(a'\) et \(a''\) communi per \(hgg\), ips. \(a''\) et \(a\) per \(h'g'g'\), ips. \(a''\)\Sic{c038} et \(a\) per \(h''g''g''\), ubi \(h\), \(h'\), \(h''\) divisorum quadraticorum expertes sunt, apparet, solutiones in integris possibiles formis esse:
\[X=hgX_1;\quad Y=h'g'Y_1;\quad Z=h''g''Z_1,\]
ubi \(X_1\), \(Y_1\), \(Z_1\) sunt solutiones aeq.:
\[[b,b',b'']=0,\]
si:
\[b=\frac{ah}{h'h''g'^2g''^2};\quad b'=\frac{a'h'}{h''hg''^2g^2};\quad b''=\frac{a''h''}{hh'g^2g'^2},\]
cujus aeq. determinans est:
\[-bb'b''=-\frac{aa'a''}{hh'h''(gg'g'')^2},\text{\Sic{c039}}\]
ergo minor, quam determinans \(-aa'a''\) prioris.~---

Si aequatio \([b,b',b'']=0\) non est primaria, eodem connexu ad aequationem \([c,c',c'']=0\) procedas, ubi \(cc'c''<bb'b''\); et sic porro. --- Quo modo, quum determinantes magis magisque diminuantur, patet aequationem primam \([a,a',a'']=0\) applicatione reductionis successiva ita connecti posse cum primaria quadam \([p,p',p'']=0\), ut solutiones in integris aeq. primae hisce aequationibus: \(X=mX_0\); \(Y=m'Y_0\); \(Z=m''Z_0\), solutionibus in integris \(X_0\), \(Y_0\), \(Z_0\) ultimae uno modo respondeant; facileque persuadeas tibi, \emph{omni solutioni irreducibili \(X_0\), \(Y_0\), \(Z_0\) solutionem irreducibilem \(X\), \(Y\), \(Z\) respondere.}

Quamobrem abhinc solas primarias aequationes considerabimus, et statim pro iis aggredimur quaestionem de solutionibus formalibus, in quibus \(H=\pm 1\); quas ob hanc causam inde ex hoc tempore simpliciter solutiones formales nominabimus, definitionem \((H=\pm 1)\) omittentes.

Quas solutiones formales quum in theoremate \Go{de-D67-s3}{§ 3}, in multitudinem finitam systematum discedere demonstraverimus, problema quod ad eas referri potest plane constitutum est, id est, si omnino solutiones formales exsistant, solutione \((\varphi_\lambda,\psi_\lambda,\chi_\lambda)\) quodvis systema repraesentante allata, omnia systemata reperire. Quo problemate soluto, in §\Go{de-D67-s10}{§ 10}, 11 ostendemus, qui connexus inter hoc problema et primum sit, quod erat, totam solutionum irreducibilium multitudinem aeq. primariae invenire.

\Head{\SecMark{D67-s5}{§ 5}§ 5.}
Sit \(\varphi=\alpha xx+2\alpha'xy+\alpha''yy\); \(\psi=\beta xx+2\beta'xy+\beta''yy\); \(\chi=\gamma xx+2\gamma'xy+\gamma''yy\) solutio formalis aequationis primariae:
\NFolio{D67}{9}\[[a,a',a'']=0;\]
ex \Go{de-D67-s1}{§ 1} fluunt aequationes:
\[aXX+a'YY+a''ZZ=4D(\eta\eta-\xi\zeta),\tag{1}\]
si inter \(X,Y,Z\), \(\xi\), \(\eta\), \(\zeta\) aequationes intercedunt:
\[X=\alpha\xi+2\alpha'\eta+\alpha''\zeta;\quad Y=\beta\xi+2\beta'\eta+\beta''\zeta;\quad Z=\gamma\xi+2\gamma'\eta+\gamma''\zeta,\tag{2}\]
porro:
\[\left.\begin{array}{lll}a\alpha=\beta\gamma'-\gamma\beta';&a'\beta=\gamma\alpha'-\alpha\gamma';&a''\gamma=\alpha\beta'-\beta\alpha';\\ 2a\alpha'=\beta\gamma''-\gamma\beta'';&2a'\beta'=\gamma\alpha''-\alpha\gamma'';&2a''\gamma'=\alpha\beta''-\beta\alpha'';\\ a\alpha''=\beta'\gamma''-\gamma'\beta'';&a'\beta''=\gamma'\alpha''-\alpha'\gamma'';&a''\gamma''=\alpha'\beta''-\beta'\alpha'';\end{array}\right\}\tag{3}\]
\[\alpha'\alpha'-\alpha\alpha''=-a'a'';\quad \beta'\beta'-\beta\beta''=-a''a;\quad \gamma'\gamma'-\gamma\gamma''=-aa';\tag{4}\]
ad quas formulas semper recurremus.~---

Annotandum est, hic \(H=+1\) suppositum esse, quod manifesto licet; nam si \(H=-1\) esset, ex eodem systemate aliam solutionem promere liceret, in qua \(H=-1\)\Sic{c040} esset.~---

Praecipue vero memoria teneamus, determinantes formarum \(\varphi\), \(\psi\), \(\chi\) resp. \(-a'a''\), \(-a''a\), \(-aa'\) esse (4).

Designemus maximum communem divisorem ipsorum \(\alpha\), \(\alpha'\), \(\alpha''\) per \(l\), ipsorum \(\beta\), \(\beta'\), \(\beta''\) per \(m\), ipsorum \(\gamma\), \(\gamma'\), \(\gamma''\) per \(n\), et ponamus:
\[\varphi=l\varphi_0;\quad \psi=m\psi_0;\quad \chi=n\chi_0,\]
ubi igitur \(\varphi_0\), \(\psi_0\), \(\chi_0\) sunt formae primitivae (in eodem sensu ac in disq. p. 226; 1863); tunc habemus:

\Sp{Theorema}. \emph{Numeri \(l\), \(m\), \(n\) formis sunt:}
\[l=\mu\nu;\quad m=\nu\lambda;\quad n=\lambda\mu,\]
\emph{ubi \(\lambda\), \(\mu\), \(\nu\) alius ad alium inter se primi sunt, atque \((\varphi_0,\psi_0,\chi_0)\) est solutio formalis aequationis primariae:}
\[\left[\frac{a}{\lambda\lambda},\frac{a'}{\mu\mu},\frac{a''}{\nu\nu}\right]=0.\]

\Sp{Dem.} Numeros tres \(l\), \(m\), \(n\) uno tantum modo sub hac forma:
\[l=\varrho\mu\nu\mathfrak{a};\quad m=\varrho\nu\lambda\mathfrak{b};\quad n=\varrho\lambda\mu\mathfrak{c}\]
semper repraesentari posse, perspicuum, ubi numeri \(\lambda\), \(\mu\), \(\nu\) alius ad alium inter se sunt primi; idem pro \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) valet, nec minus \(\mathfrak{a}\) est primus ad \(\lambda\), \(\mathfrak{b}\) ad \(\mu\), \(\mathfrak{c}\) ad \(\nu\). Quare demonstrandum est, quod: \(\varrho=\mathfrak{a}=\mathfrak{b}=\mathfrak{c}=1\).~---

Numeri \(l^2\), \(m^2\), \(n^2\) metiuntur resp. numeros \(a'a''\), \(a''a\), \(aa'\); quos tres numeros nullos\Sic{c041} communis divisor metitur, quia \([a,a',a'']\) forma primaria est; ergo:
\[\varrho=1.\text{ ---}\]

Ex eo quod numeri \(aa'\), \(aa''\) per \(\lambda^2\) divisibiles sunt et \(a'\), \(a''\) inter se primi, sequitur \(a\) dividi per \(\lambda^2\); ob eandem causam \(a'\) per \(\mu^2\), \(a''\) per \(\nu^2\) dividitur.~---

Sit \(\sigma l\) maximus communis divisor ipsorum \(\alpha\), \(2\alpha'\), \(\alpha''\), \(\tau m\) ips. \(\beta\), \(2\beta'\), \(\beta''\), \(\vartheta n\) ips. \(\gamma\), \(2\gamma'\), \(\gamma''\), ubi numeros \(\sigma\), \(\tau\), \(\vartheta\) praeter 1 et 2 alios valores non admittere patet. --- Tum ex aeq. (3) hujus § nullo negotio congruentiae deducuntur:
\[\sigma\frac{a}{\lambda^2}\mathfrak{a}\equiv 0\text{ mod }\mathfrak{b}\mathfrak{c};\quad \tau\frac{a'}{\mu^2}\mathfrak{b}\equiv 0\text{ mod }\mathfrak{c}\mathfrak{a};\quad \vartheta\frac{a''}{\nu^2}\mathfrak{c}\equiv 0\text{ mod }\mathfrak{a}\mathfrak{b}.\]

\NFolio{D67}{10}Ex quibus congruentiis sequitur, numeris quoque \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) alios valores atque 1 et 2 non attribuendos esse, quum bini numerorum \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) primi inter se sint et idem pro numeris \(\frac{a}{\lambda^2}\), \(\frac{a'}{\mu^2}\), \(\frac{a''}{\nu^2}\) valeat.~---

Itaque si 4 nullum numerorum \(\frac{a}{\lambda^2}\), \(\frac{a'}{\mu^2}\), \(\frac{a''}{\nu^2}\) metitur, ex eo quod \(\frac{aa'}{\lambda^2\mu^2\mathfrak{c}^2}\), \(\frac{a'a''}{\mu^2\nu^2\mathfrak{a}^2}\), \(\frac{a''a}{\nu^2\lambda^2\mathfrak{b}}\)\Sic{c042} integri sunt, sequitur:
\[\mathfrak{a}=\mathfrak{b}=\mathfrak{c}=1.\]

At si quis numerorum illorum per 4 dividitur, ex g. \(\frac{a}{\lambda^2}\), erunt \(\frac{a'}{\mu^2}\), \(\frac{a''}{\nu^2}\) impares, ergo:
\[\mathfrak{a}=1.\]

Quodsi \(\mathfrak{b}=1\), \(\mathfrak{c}=2\) esset, \(\tau\) fieret \(=1\), quia determinans formae primitivae \(\psi_0\) ex hypothesi par est, et aequationis:
\[\frac{a'}{\mu^2}\psi_0^2=-\frac{a}{\lambda^2}\varphi_0^2-4\frac{a''}{\nu^2}\chi_0^2\]
altera pars identice per 4 divisibilis esset, altera non divideretur.~---

Perinde ac illud ostenditur, hypothesin \(\mathfrak{c}=1\), \(\mathfrak{b}=2\) rejiciendam esse; quare in hoc casu quoque, necessario restat: \(\mathfrak{a}=\mathfrak{b}=\mathfrak{c}=1\).

\ShortRule
Itaque, quum quaevis aequationis primariae solutio formalis ope aequationum:
\[\varphi=\mu\nu\varphi_0,\quad \psi=\nu\lambda\psi_0,\quad \chi=\lambda\mu\chi_0\]
ad solutionem \((\varphi_0,\psi_0,\chi_0)\) alterius primariae revocetur, in qua formae \(\varphi_0\), \(\psi_0\), \(\chi_0\) sunt primitivae, considerationes ad solutiones formales hujusmodi restringere licet; quales solutiones \((\varphi_0,\psi_0,\chi_0)\) \emph{primitivas} nominabimus, systema ad quod solutio primitiva pertinet, \emph{systema primitivum.} Iam ut discrimen faciamus, solutionem:
\[\varphi=\mu\nu\varphi_0,\quad \psi=\nu\lambda\psi_0,\quad \chi=\lambda\mu\psi_0,\text{\Sic{c043}}\]
in qua haud omnes numeri \(\lambda\), \(\mu\), \(\nu=1\) sunt, solutionem ex primitiva \(\varphi_0\), \(\psi_0\), \(\chi_0\) derivatam nominamus, atque \emph{eam ad ordinem \(O(\lambda,\mu,\nu)\) pertinere dicimus}; eandem notationem ad systema extendimus, ad quod \((\varphi,\psi,\chi)\) pertinet.~---

Si \((\varphi,\psi,\chi)\) est solutio primitiva aeq. pr. \((a,a',a'')=0\), ad summum una formarum \(\varphi\), \(\psi\), \(\chi\) improprie primitiva esse potest, nam sint:

1) \(a\), \(a'\), \(a''\) impares. Si duae formarum \(\varphi\), \(\psi\), \(\chi\) puta \(\varphi\), \(\psi\) improprie primitivae essent, propter aeq. \(a\varphi^2+a'\psi^2+a''\chi^2=0\) tertia eodem charactere afficeretur; sequeretur:
\[-a'a''\equiv 1,\quad -a''a\equiv 1,\quad -aa'\equiv 1\text{ mod }4,\]
quae congruentiae manifesto eodem tempore coexistere nequeunt.~---

2) Sit unus aliquis numerorum \(a\), \(a'\), \(a''\) par, puta \(a\); formae \(\psi\), \(\chi\) hac de causa pr. primitivae erunt, quia eorum determinantes \(-aa''\), \(-aa'\) pares sunt.~---

\Head{\SecMark{D67-s6}{§ 6}§ 6.}
\Sp{Theorema}. \emph{Si \((\varphi,\psi,\chi)\) solutio primitiva aeq. prim. \([a,a',a'']=0\) est, tres numeri \(w\), \(w'\), \(w''\), si resp. ad modulos \(a\), \(a'\), \(a''\) respicis, plane definiti ejus indolis inveniuntur, ut hae congruentiae identice pro omnibus valoribus ipsorum \(x\), \(y\) locum habeant:}
\NFolio{D67}{11}\[\begin{array}{lll}w\psi\equiv a''\chi;&w\chi\equiv-a'\psi;&\text{mod }a.\\ w'\chi\equiv a\varphi;&w'\varphi\equiv-a''\chi;&\text{mod }a'\\ w''\varphi\equiv a'\psi;&w''\psi\equiv-a\varphi;&\text{mod }a''.\text{ ---}\end{array}\]

\Sp{Dem.} Hic solam existentiam numeri \(w\) cum primis duabus congruentiis probemus; disquisitionem enim pro ceteris eandem esse, perspicitur.~---

Quum utique altera formarum \(\psi\), \(\chi\) proprie primitiva sit, formam \(\psi\) talem supponere licet.~---

Tunc tres numeri \(\mathfrak{P}\), \(\mathfrak{Q}\), \(\mathfrak{R}\) ita determinari possunt, ut: \(\mathfrak{P}\beta+2\mathfrak{Q}\beta'+\mathfrak{R}\beta''=1\). Quo facto si ponitur:
\[w=(\mathfrak{P}\gamma+2\mathfrak{Q}\gamma'+\mathfrak{R}\gamma'')a'',\]
primis duabus congruentiis satisfactum esse, contendimus.~---

Habes enim:
\[w\psi=(\mathfrak{P}\gamma+2\mathfrak{Q}\gamma'+\mathfrak{R}\gamma'')(\beta xx+2\beta'xy+\beta''yy)a''.\text{ ---}\]

Ex relationibus autem fundamentalibus (3) \Go{de-D67-s5}{§ 5} fluunt:
\[\gamma\beta'\equiv\beta\gamma';\quad \gamma\beta''\equiv\beta\gamma'';\quad \gamma'\beta''\equiv\beta'\gamma''\text{ mod }a.\text{ ---}\]
Ergo:
\[\begin{aligned}w\psi&\equiv(\mathfrak{P}\beta+2\mathfrak{Q}\beta'+\mathfrak{R}\beta'')(\gamma xx+2\gamma'xy+\gamma''yy)a''\\ &\equiv a''\chi\text{ mod }a.\end{aligned}\]

Quibus effectis congruentia prima probata est.~---

Porro habemus:
\[w\chi\equiv a''(\mathfrak{P}\gamma+2\mathfrak{Q}\gamma'+\mathfrak{R}\gamma'')(\gamma xx+2\gamma'xy+\gamma''yy).\text{ ---}\]

Contemplando singulas relationes in identitate (1) \Go{de-D67-s5}{§ 5} exhibitas ut congruentias mod \(a\), obtinemus:
\[\begin{gathered}a''\gamma\gamma\equiv-a'\beta\beta;\quad a''\gamma\gamma'\equiv-a'\beta\beta';\quad a''\gamma\gamma''\equiv-a'\beta\beta'';\\ a''\gamma'\gamma'\equiv a'\beta'\beta';\quad a''\gamma''\gamma''\equiv-a'\beta''\beta'';\end{gathered}\text{\Sic{c044}}\]
ad quod si attendis in aequatione supra allata, invenies
\[\begin{aligned}w\chi&\equiv-a'(\mathfrak{P}\beta+2\mathfrak{Q}\beta'+\mathfrak{R}\beta'')(\beta xx+2\beta'xy+\beta''yy)\\ &\equiv-a'\psi\text{ mod }a;\end{aligned}\]
quae altera congruentiarum est. Ubi igitur existentia numeri \(w\) demonstrata est, facile ex congruentia:
\[w\psi\equiv a''\chi\text{ mod }a\]
colligitur, eundem numerum mod \(a\) prorsus determinatum esse.~---

Etenim si \(w_1\) est alius numerus ejusdem indolis, erit:
\[(w-w_1)\psi\equiv 0\text{ mod }a,\]
id est:
\[(w-w_1)\beta\equiv 0;\quad (w-w_1)2\beta'\equiv 0;\quad (w-w_1)\beta''\equiv 0\text{ mod }a\]
adeoque:
\[(w-w_1)(\mathfrak{P}\beta+2\mathfrak{Q}\beta'+\mathfrak{R}\beta'')\equiv w-w_1\equiv 0\text{ mod }a.\text{ ---}\]

\ShortRule
I. Multiplicando primas aequationes duas:
\[w\psi\equiv a''\chi;\quad w\chi\equiv-a'\psi\text{ mod }a\]
alteram per alteram, contingit:
\[(w^2+a'a'')\psi\chi\equiv 0\text{ mod }a.\]

\NFolio{D67}{12}Unde si \(a\) impar, proficiscitur:
\[w^2+a'a''\equiv 0\text{ mod }a,\]
quia \(\psi\), \(\chi\) sunt formae primitivae.

Si \(a\) par est, utraque forma \(\psi\) et \(\chi\) proprie primitiva evadit; quare tunc quoque oritur:
\[w^2+a'a''\equiv 0\text{ mod }a.\]

Perinde atque in casu tractato hae congruentiae derivantur:
\[w'^2+aa''\equiv 0\text{ mod }a';\quad w''^2+aa'\equiv 0\text{ mod }a'';\text{ ---}\]
ex quibus redundat, si aequatio primaria \([a,a',a'']\) solutionem primitivam admittat, semper \(-a'a''\) residuum quadraticum ipsius \(a\) esse, \(-aa''\) ips. \(a'\), \(-aa'\) ips. \(a''\). --- Quae igitur relationes numerorum \(a\), \(a'\), \(a''\) conditiones necessarias existentiae solutionum primitivarum aequationis primariae \([a,a',a'']=0\) comprehendunt.~---

II. Quum ex quavis solutione primitiva \((\varphi,\psi,\chi)\) secundum theorema hujus § certa combinatio \(w\), \(w'\), \(w''\) radicum congruentiarum:
\[w^2+a'a''\equiv 0\text{ mod }a;\quad w'^2+aa''\equiv 0\text{ mod }a';\quad w''^2+aa'\equiv 0\text{ mod }a''\]
nascatur, solutionem prim. \((\varphi,\psi,\chi)\) ita cum radicibus \(w\), \(w'\), \(w''\) conjungere possumus, ut dicamus, \emph{solutionem \((\varphi,\psi,\chi)\) ad combinationem \((w,w',w'')\) pertinere}; --- atque quoniam omnes solutiones \((\varphi',\psi',\chi')\), quae ad idem systema cum \((\varphi,\psi,\chi)\) pertinent, ad easdem quoque radices \(w\), \(w'\), \(w''\) manifesto nos adducunt, etiam expressione utemur: \emph{systema \((\varphi,\psi,\chi)\) ad combinationem \((w,w',w'')\) pertinere.}

III. Si systema quoddam primitivum \((\varphi,\psi,\chi)\) ad combinationem \((w,w',w'')\) pertinet, systema pr. \((-\varphi,-\psi,-\chi)\) ad eandem combinationem pertinet. --- Qualia solutionum systemata semper differunt\Fn{(v. \Go{de-D67-s2}{§ 2}).}, nam solutiones \((\varphi,\psi,\chi)\) \((-\varphi,-\psi,-\chi)\) substitutione \(\left\{\begin{array}{cc}\sqrt{-1}&0\\ 0&\sqrt{-1}\end{array}\right\}\) altera in alteram mutantur. Quaeritur, num praeter systemata concepta \((\varphi,\psi,\chi)\) \((-\varphi,-\psi,-\chi)\) alia cogitari possint, quae ad eandem combinationem pertineant.~---

Si 4 nullum numerorum \(a\), \(a'\), \(a''\) metitur, semper ex illis praeterea duo systemata \((\varphi',\psi',\chi')\) \((-\varphi'-\psi'-\chi')\)\Sic{c045}\Sic{c046} deducere potes, quae ad eandem combinationem pertinent.~---

Namque distinguuntur casus tres, si moduli 2 rationem habes:

1) \(\alpha\), \(\beta\), \(\gamma\) pares

2) \(\alpha''\), \(\beta''\), \(\gamma''\) pares.

3) \(\alpha+\alpha''\), \(\beta+\beta''\), \(\gamma+\gamma''\) pares; quorum casuum unusquisque ceteros excludit; --- quod facillime formulae docent:
\[2a\alpha'=\beta\gamma''-\gamma\beta'';\quad 2a'\beta'=\gamma\alpha''-\alpha\gamma'';\quad 2a''\gamma'=\alpha\beta''-\beta\alpha'',\]
si praeterea ad id respicis, quod \((\varphi,\psi,\chi)\) solutio primitiva est.~---

Quodsi 4 nullum numerorum \(a\), \(a'\), \(a''\) metitur, systema illud \((\varphi',\psi',\chi')\) pro singulis casibus 1), 2), 3) seorsim definitur; nam \((\varphi',\psi',\chi')\) ex \((\varphi,\psi,\chi)\) substitutionibus:
\[\begin{vmatrix}\frac{1}{\sqrt{2}}&0\\ 0&\sqrt{2}\end{vmatrix},\quad \begin{vmatrix}\sqrt{2}&0\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix},\quad \begin{vmatrix}\sqrt{2}&\frac{1}{\sqrt{2}}\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix}\text{ resp. nascitur. ---}\]

\NFolio{D67}{13}Quamobrem habebis in casu:
\[\arraycolsep=2.5pt\begin{array}{llll}\text{primo:}&\varphi'=\left(\frac{\alpha}{2},\alpha',2\alpha''\right);&\psi'=\left(\frac{\beta}{2},\beta',2\beta''\right);&\chi'=\left(\frac{\gamma}{2},\gamma',2\gamma''\right).\\ \text{secundo:}&\varphi'=\left(2\alpha,\alpha',\frac{\alpha''}{2}\right);&\psi'=\left(2\beta,\beta',\frac{\beta''}{2}\right);&\chi'=\left(2\gamma,\gamma',\frac{\gamma''}{2}\right).\\ \text{tertio:}&\varphi'=\left(2\alpha,\alpha+\alpha',\alpha'+\frac{\alpha+\alpha''}{2}\right);&\psi'=\left(2\beta,\beta+\beta',\beta'+\frac{\beta+\beta''}{2}\right);&\chi'=\left(2\gamma,\gamma+\gamma',\gamma'+\frac{\gamma+\gamma''}{2}\right).\end{array}\]

Facile confirmatur solutionem \((\varphi',\psi',\chi')\), tali modo definitam, primitivam adeoque systema \((\varphi',\psi',\chi')\) primitivam\Sic{c047} esse et ad eandem combinationem \((w,w',w'')\) pertinere.~---

Sed quandoquidem casuum 1, 2, 3 alius alium excludit, statim sentias, eas substitutiones solas quae singulis casibus respondeant, ad solutiones formales integras nos adducere.~---

Si eodem modo a systemate \((\varphi',\psi',\chi')\) profectus novum quoddam quaeris, ad systema \((\varphi,\psi,\chi)\) reverteris, quod nullo negotio colligitur.~---

Denique si 4 aliquem numerorum \(a\), \(a'\), \(a''\) metitur, puta \(a\), id tantum annotemus, quod solutio supra definita \((\varphi',\psi',\chi')\) primitiva non est, ea conditione semper servata, ut \((\varphi,\psi,\chi)\) talis sit.~---

Probamus dictum pro casu 1), in quo \(\alpha\), \(\beta\), \(\gamma\) pares sunt.~---

Propter:
\[-aa''=\beta'\beta'-\beta\beta'';\quad -aa'=\gamma'\gamma'-\gamma\gamma''\]
etiam \(\beta'\), \(\gamma'\) pares evadunt, ergo \(\beta''\) et \(\gamma''\) impares, alioquin enim \((\varphi,\psi,\chi)\) solutio primitiva non esset.~---

Quo admisso ex illis aeq. prodire liquet:
\[\beta\equiv 0,\quad \gamma\equiv 0\text{ mod }4,\]
unde formas \(\psi'\), \(\chi'\) sub 1) definitas primitivas non esse perspicitur. Aequo modo in casibus 2) et 3) solutionem \((\varphi',\psi',\chi')\) primitivam non esse demonstratur.~---

Itaque, casu \(D\equiv 0\text{ mod }4\) excepto, quum, si quod systema primitivum ad combinationem \((w,w',w'')\) pertinens notum est, omnino 4 talia systemata cognoverimus (quorum bina contraria sunt), quae ad eandem combinationem pertinent, quatuor haec systemata \emph{conjuncta} vocamus.

In casu \(D\equiv 0\text{ mod }4\) systemata contraria \((\varphi,\psi,\chi)\), \((-\varphi,-\psi,-\chi)\) et ipsa \emph{conjuncta} vocamus.~---

Designationum defensionem in sequente theoremate invenies.~---

\Head{\SecMark{D67-s7}{§ 7}§ 7.}
\Sp{Theorema}. \emph{Si \(\sigma\) systemata primitiva conjuncta solutionum aequationis primariae \([a,a',a'']=0\) proponuntur, (ubi ex \Go{de-D67-s6}{§ 6}, plerumque \(\sigma=4\), in casu \(D\equiv 0\text{ mod }4\): \(\sigma=2\)) quae ad combinationem \((w,w',w'')\) pertinent, praeter haec nulla systemata reperiuntur, quae ad eandem combinationem \((w,w',w'')\) pertineant.}~---

\Sp{Dem.} Sit \((\varphi,\psi,\chi)\) solutio formalis ex aliquo systematum \(\sigma\) datorum promta; supponimus aliquam solutionem \((\varphi_1,\psi_1,\chi_1)\) primitivam, quae ad eandem combinationem \((w,w',w'')\) pertineat, ac demonstramus eam in casu \(D\equiv 0\text{ mod }4\) cuidam solutionum \((\varphi,\psi,\chi)\), \((-\varphi,-\psi,-\chi)\) aequivalere, in ceteris casibus cuidam solutionum \((\varphi,\psi,\chi)\), \((-\varphi,-\psi,-\chi)\), \((\varphi',\psi',\chi')\), \((-\varphi',-\psi',-\chi')\), ubi \((\varphi',\psi',\chi')\) ex definitionibus § 5\Sic{c048} invenienda.~---

\NFolio{D67}{14}Ex hypothesi locum habent congruentiae:
\[\begin{array}{lll}w\psi\equiv a''\chi\text{ mod }a;&w'\chi\equiv a\varphi\text{ mod }a';&w''\varphi\equiv a'\psi\text{ mod }a'';\\ w\varphi_1\equiv a''\chi_1\text{ mod }a;&w'\chi_1\equiv a\varphi_1\text{ mod }a';&w''\varphi_1\equiv a'\psi_1\text{ mod }a''.\end{array}\text{\Sic{c049}}\]

Inducamus in calculum expressiones lineares:
\[\begin{array}{lll}X=\alpha\xi+2\alpha'\eta+\alpha''\zeta;&Y=\beta\xi+2\beta'\eta+\beta''\zeta;&Z=\gamma\xi+2\gamma'\eta+\gamma''\zeta;\\ X_1=\alpha_1\xi_1+2\alpha_1'\eta_1+\alpha_1''\zeta_1;&Y_1=\beta_1\xi_1+2\beta_1'\eta_1+\beta_1''\zeta_1;&Z_1=\gamma_1\xi_1+2\gamma_1'\eta_1+\gamma_1''\zeta_1.\end{array}\]

Hinc similiter atque antea erit:
\[\begin{array}{lll}wY\equiv a''Z\text{ mod }a;&w'Z\equiv aX\text{ mod }a';&w''X\equiv a'Y\text{ mod }a'';\\ wY_1\equiv a''Z_1\text{ mod }a;&w'Z_1\equiv aX_1\text{ mod }a';&w''X_1\equiv a'Y_1\text{ mod }a'',\end{array}\]
unde, quum \(a\), \(a'\), \(a''\) inter se sint primi:
\[YZ_1-ZY_1\equiv 0\text{ mod }a;\quad ZX_1-XZ_1\equiv 0\text{ mod }a';\quad XY_1-YX_1\equiv 0\text{ mod }a''.\tag{1}\]
quae congruentiae identicae pro \(\xi\eta\zeta\) \(\xi_1\eta_1\zeta_1\) habendae sunt.

Ex \Go{de-D67-s1}{§ 1} sumatur:
\[\begin{gathered}F(X,Y,Z)=4D(\eta\eta-\xi\zeta),\\ F(X_1,Y_1,Z_1)=4D(\eta_1\eta_1-\xi_1\zeta_1).\end{gathered}\]

Itaque si quantitates \(\xi\), \(\eta\), \(\zeta\), \(\xi_1\), \(\eta_1\), \(\zeta_1\) aequationibus:
\[X=X_1;\quad Y=Y_1;\quad Z=Z_1\tag{2}\]
connectuntur, erit:
\[\eta\eta-\xi\zeta=\eta_1\eta_1-\xi_1\zeta_1\tag{3}\]

Solvendo aequationes (2) provenit ut in \Go{de-D67-s1}{§ 1}:
\[\left.\begin{aligned}2aa'a''\xi&=a\alpha''X_1+a'\beta''Y_1+a''\gamma''Z_1\\ 2aa'a''\eta&=-a\alpha'X_1-a'\beta'Y_1-a''\gamma'Z_1\\ 2aa'a''\zeta&=a\alpha X_1+a'\beta Y_1+a''\gamma Z_1.\end{aligned}\right\}\tag{4}\]

Substitutis pro \(X_1\), \(Y_1\), \(Z_1\) valoribus in \(\xi_1\), \(\eta_1\), \(\zeta_1\) expressis eruuntur:
\[\left.\begin{aligned}\xi&=\lambda\xi_1+\mu\eta_1+\nu\zeta_1\\ \eta&=\lambda'\xi_1+\mu'\eta_1+\nu'\zeta_1\\ \zeta&=\eta''\zeta_1+\mu''\eta_1+\nu''\zeta_1\end{aligned}\right\},\text{\Sic{c050}}\tag{5}\]
in quibus \(\lambda\), \(\mu\), \(\nu\ldots\) sunt numeri rationales; atque contendimus hosce numeros \(\lambda\), \(\mu\), \(\nu\ldots\) ad summum denominatore 2 affectos esse. Primum demonstrationem numeros \(\lambda\), \(\mu\), \(\nu\), \(\lambda''\), \(\mu''\), \(\nu''\) respicientem efficimus; tunc propter (3) idem pro \(\lambda'\), \(\mu'\), \(\nu'\) valebit.~---

Dextram partem primae aequationum (4), quam littera \(P\) designabimus, per \(aa'a''\) divisibilem esse dicimus: nam patet esse:
\[P\equiv a'\beta''Y_1+a''\gamma''Z_1\text{ mod }a,\]
quare:
\[P\equiv a'a''(\gamma''Y_1-\beta''Z_1)\text{ mod }a;\text{\Sic{c051}}\]
ergo propter (1): \(Pw\equiv 0\text{ mod }a\), \(P\equiv 0\text{ mod }a\).~---

Similiter ostendas: \(P\equiv 0\text{ mod }a'\), \(P\equiv 0\text{ mod }a''\), unde:
\[P\equiv 0\text{ mod }aa'a''.\text{ ---}\]

Quae quum ita sint, numeri \(\lambda\), \(\mu\), \(\nu\) ad summum denominatore 2 affecti sunt; pariter eundem numerorum \(\lambda''\), \(\mu''\), \(\nu''\) characterem patefacias.~---

\NFolio{D67}{15}Jamjam haud difficile probetur, substitutionem \(\begin{vmatrix}\lambda&\mu&\nu\\ \lambda'&\mu'&\nu'\\ \lambda''&\mu''&\nu''\end{vmatrix}\), quae formam \(\eta\eta-\xi\zeta\) in se ipsam transformat et cujus numeri \(\lambda\), \(\mu\ldots\) ad summum denominatore 2 affecti sunt, in sequente schemate comprehendi:
\[\left.\begin{array}{lll}\lambda=\pm\frac{pp}{\tau};&\mu=\pm\frac{2pq}{\tau};&\nu=\pm\frac{qq}{\tau};\\ \lambda'=\pm\frac{pr}{\tau};&\mu'=\pm\frac{ps+qr}{\tau};&\nu'=\pm\frac{qs}{\tau};\\ \lambda''=\pm\frac{rr}{\tau};&\mu''=\pm\frac{2rs}{\tau};&\nu''=\pm\frac{ss}{\tau},\end{array}\right\}\tag{6}\]
ubi \(p\), \(q\), \(r\), \(s\) integros denotant, qui aequationi
\[ps-qr=\pm\tau\]
satisfaciunt, ubi \(\tau=1\), vel \(=2\) atque signum postremum \(\pm\) e signo \(\pm\) formularum (6) non pendet.~---

Aequationes (6) autem nihil docent, nisi quod solutio \((\varphi,\psi,\chi)\) in \((\varphi_1,\psi_1,\chi_1)\) transit aliqua harum quatuor substitutionum:
\[\begin{gathered}\begin{vmatrix}p&q\\ r&s\end{vmatrix}=\pm 1;\quad \begin{vmatrix}\sqrt{-1}p&\sqrt{-1}q\\ \sqrt{-1}r&\sqrt{-1}s\end{vmatrix}=\pm 1;\\ \begin{vmatrix}\frac{p}{\sqrt{2}}&\frac{q}{\sqrt{2}}\\ \frac{r}{\sqrt{2}}&\frac{s}{\sqrt{2}}\end{vmatrix}=\pm 1;\quad \begin{vmatrix}\frac{p}{\sqrt{-2}}&\frac{q}{\sqrt{-2}}\\ \frac{r}{\sqrt{-2}}&\frac{s}{\sqrt{-2}}\end{vmatrix}=\pm 1.\end{gathered}\]

Si altera duarum substitutionum priorum valet, perspicuum est \((\varphi_1,\psi_1,\chi_1)\) aut in systemate \((\varphi,\psi,\chi)\) aut in systemate \((-\varphi,-\psi,-\chi)\) contentam esse.~---

Tertiae substitutioni aliqua harum trium formarum tribuenda:
\[\begin{vmatrix}\frac{1}{\sqrt{2}}&0\\ 0&\sqrt{2}\end{vmatrix}E,\quad \begin{vmatrix}\sqrt{2}&0\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix}\cdot E,\quad \begin{vmatrix}\sqrt{2}&\frac{1}{\sqrt{2}}\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix}\cdot E,\]
littera \(E\) substitutionem determinantis \(\pm 1\) designante.

Ex quo sequitur hanc substitutionem tertiam certo \emph{non} valere, si \(D\equiv 0\text{ mod }4\); nam in § 5\Sic{c052} demonstravimus quamvis substitutionum:
\[\begin{vmatrix}\frac{1}{\sqrt{2}}&0\\ 0&\sqrt{2}\end{vmatrix},\quad \begin{vmatrix}\sqrt{2}&0\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix},\quad \begin{vmatrix}\sqrt{2}&\frac{1}{\sqrt{2}}\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix},\]
simulatque ad solutionem primitivam applicantur, ad derivatam quandam adducere.~---

Si \(D\) non est \(\equiv 0\text{ mod }4\), e definitionibus parapraphi\Sic{c053} 5\Sic{c054}, solutionem \((\varphi_1,\psi_1,\chi_1)\) in systemate \((\varphi',\psi',\chi')\) contineri, necessario sequitur.

Similiter colligas quartam substitutionem impossibilem esse, si \(D\equiv 0\text{ mod }4\), in ceteris casibus ad systema \((-\varphi',-\psi',-\chi')\) adducere.~---

\NFolio{D67}{16}Designemus per \(\omega\) multitudinem numerorum primorum imparium, inter se differentium, qui determinanten\Sic{c055} \(D=-aa'a''\) formae primariae \([a,a',a'']\) metiuntur.~---

Si conditiones in \Go{de-D67-s6}{§ 6} inventae, ad existentiam solutionum formalium primitivarum necessariae:
\[-a'a''Ra,\quad -a''aRa',\quad -aa'Ra''\]
admittuntur, ex notis theoriae congruentiarum quadraticarum theorematibus colliguntur \(2^{\omega+\eta}\) combinationes \((w,w',w'')\) cogitabiles radicum congruentiarum:
\[-a''a'\equiv w^2\text{ mod }a,\quad -aa''\equiv w'^2\text{ mod }a',\quad -aa'\equiv w''^2\text{ mod }a'',\]
ubi:
\[\begin{aligned}&\eta=0,\text{ si }D\text{ est impar, et si }D\equiv 2\text{ mod }4;\\ &\eta=1,\text{ si }D\equiv 4\text{ mod }8;\\ &\eta=2,\text{ si }D\equiv 0\text{ mod }8.\text{ ---}\end{aligned}\]

Qua de causa hae quaestiones oriuntur:

1) an conditiones necessariae in \Go{de-D67-s6}{§ 6}, I prolatae ad existentiam solutionum formalium primitivarum sufficiunt, nec ne?

2) si sufficiant, an pro quavis combinationum \(2^{\omega+\eta}\), quae cogitari possunt, systemata solutionum primitivarum inveniuntur?

Ad utramque quaestionem theorema I sequentis § respondebit.~---

\Head{\SecMark{D67-s8}{§ 8}§ 8.}
\Sp{Theorema} I. \emph{Si forma \([a,a',a'']\) indefinita primaria conditionibus satisfacit:}
\[-a'a''Ra,\quad -a''aRa',\quad -aa'Ra'',\]
\emph{et si \((w,w',w'')\) aliqua combinationum \(2^{\omega+\eta}\) est, quae cogitari possunt, ad hanc combinationem semper solutio primitiva \((\varphi,\psi,\chi)\) aequationis \([a,a',a'']=0\) invenitur.}~---

\Sp{Dem.} Demonstratio theorematis eadem ratione, qua ill. Gauss theorema ill. Legendre initio commentationis hujus commemoratum probavit, progreditur.~---

Sed majore cura et cautione quam quae illic desiderabatur, opus est.~---

Constituimus has distinctiones\Fn{Ope legis reciprocitatis in theoria residuorum quadraticorum facile ostenditur, distinctiones 1, 2, 3 ex conditionibus \(-a'a''Ra\), \(-a''aRa'\), \(-aa'Ra''\) manare. ---}:

1) \(a\), \(a'\), \(a''\) impares; quum \(a\equiv a'\equiv a''\text{ mod }4\) esse non possit, supponimus: \(a\equiv-a'\equiv-a''\text{ mod }4\).~---

2) \(a\equiv 2\text{ mod }4\), \(a'\equiv-a''\text{ mod }8\).

3) \(a\equiv 2\text{ mod }4\), \(a+a'+a''\equiv 0\text{ mod }8\).~---

4) \(a\equiv 0\text{ mod }4\); sit \(2^\varkappa\) summa potestas numeri 2 quae numerum \(a\) metiatur; \(w^2+a'a''\) aut per \(2^{\varkappa+1}\) divisibilis, aut non esse potest, quare distinguimus:

\(4\alpha)\) \(w^2+a'a''\equiv 0\text{ mod }2^{\varkappa+1}\); inde \(w_0\equiv w\text{ mod }a\) ita definiri potest, ut:
\[w_0^2+a'a''\equiv 0\text{ mod }2^{\varkappa+2};\]

\(4\beta)\) \(w^2+a'a''\) \emph{per} \(2^{\varkappa+1}\) non dividitur; inde \(w_0\equiv w\text{ mod }a\) ita definiri potest, ut in aequatione:
\[w_0^2+a'a''=n\cdot 2^\varkappa\]
numerus \(n\), prout placet, \(\equiv 1\) aut \(\equiv 3\text{ mod }4\) evadat.~---

Primum est ut numeros tres \(A\), \(B\), \(C\) reperiri demonstremus, qui nullum communem \NFolio{D67}{17}divisorem habeant, quorum primus \(A\) primus ad \(a'a''\), secundus \(B\) primus ad \(a''a\), tertius \(C\) primus ad \(aa'\) sit, qui congruentiis satisfaciant:
\[\left.\begin{array}{ll}Bw\equiv Ca'';&Cw\equiv-Ba'\text{ mod }a\\ Cw'\equiv Aa;&Aw'\equiv-Ca''\text{ mod }a'\\ Aw''\equiv Ba';&Bw''\equiv-Aa\text{ mod }a''\end{array}\right\}\tag{1}\]
\[aAA+a'BB+a''CC\equiv 0\text{ mod }4aa'a''.\text{ ---}\tag{2}\]

Quod ut efficiatur, definiamus in casibus 1) 2) 3) numeros \(A\), \(B\), \(C\) congruentiis:
\[\begin{array}{ll}B\equiv\mathfrak{A}a'';&C\equiv w\mathfrak{A}\text{ mod }a.\\ C\equiv\mathfrak{B}a;&A\equiv w'\mathfrak{B}\text{ mod }a'\\ A\equiv\mathfrak{C}a';&B\equiv w''\mathfrak{C}\text{ mod }a'',\end{array}\tag{3}\]
ubi \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) numeros quosdam significant, qui resp. ad \(a\), \(a'\), \(a''\) primi sint. Quo pacto congruentiis (1) ratio ducta est, et \(A\) ad \(a'a''\) primus est etc. Sed ut etiam congruentiae (2) satisfaciamus, hae conditiones superadditae, quas cum congruentiis (3) conjungere licet, statuendae nobis sunt:

In casu:

1) Aut \(A\) impar, \(B\) impar, \(C\) par

aut \(A\) impar, \(B\) par, \(C\) impar

In casu:

2) \(A\) par; hic \(B\) et \(C\) jam ex (3) impares evadunt.

In casu:

3) \(A\) impar; hic quoque \(B\) et \(C\) impares ex (3).

Quibus rebus constitutis, numeros ita definitos congruentiae (2) satisfacere, sine difficultatibus intelligitur.~---

Si quis divisor communis numeros \(A\), \(B\), \(C\) metiatur, idem primus ad \(2aa'a''\) est; id circo factorem illum communem rejicere poteris; ideoque numeri \(A\), \(B\), \(C\) tali modo collecti omnibus conditionibus tandem satisfacient.~---

In casu \(4\alpha)\) \(A\), \(B\), \(C\) determinentur congruentiis:
\[\begin{array}{ll}B\equiv\mathfrak{A}a'';&C\equiv w_0\mathfrak{A}\text{ mod }4a.\\ C\equiv\mathfrak{B}a;&A\equiv w'\mathfrak{B}\text{ mod }a'\\ A\equiv\mathfrak{C}a';&B\equiv w''\mathfrak{C}\text{ mod }a'';\end{array}\tag{4}\]
in quibus \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) eadem definitione gaudeant, ac supra, et \(A\) praeterea par sit. --- Illico congruentiarum (1), (2) rationem habitam esse patet; factorem communem ipsorum \(A\), \(B\), \(C\), qui forte adsit, pariter deleas, atque antea; adeoque numeri omnes conditiones servant.~---

In casu \(4\beta)\) similiter \(A\), \(B\), \(C\) congruentiis (4) definiantur, ubi \(w_0\equiv w\text{ mod }a\) ita deligendum est ut in aequatione: \(w_0^2+a'a''=n\cdot 2^\varkappa\) numerus \(n\) congruentiam patiatur:
\[\frac{a}{2^\varkappa}+a''n\equiv 0\text{ mod }4.\text{ ---}\]

Divisor numerorum \(A\), \(B\), \(C\) communis ut antea everti potest; dehinc numeri rati omnibus conditionibus satisfaciunt.~---

A quibus numeris \(A\), \(B\), \(C\) tali modo computatis jam proficiscimur.~---

Numeri \(Aa\), \(Ba'\), \(Ca''\) divisorem communem non habent; praeterea in omnibus casibus, ubi plurimum unus eorum par est.~---

Tres numeri \(\lambda'\), \(\mu'\), \(\nu'\) ejusmodi computari possunt, ut:
\[Aa\lambda'+Ba'\mu'+Ca''\nu'=1.\tag{5}\]

\NFolio{D67}{18}Porro sex numeri \(\lambda\), \(\mu\), \(\nu\), \(\lambda''\), \(\mu''\), \(\nu''\) ita computentur, ut:
\[2Aa'=\mu''\nu-\nu''\mu;\quad 2Ba'=\nu''\lambda-\lambda''\nu;\quad 2Ca''=\lambda''\mu-\mu''\lambda\text{\Sic{c056}}\tag{6}\]
his conditionibus superadditis: esse debent in casu:

1) \(\lambda\), \(\lambda''\) impares; simulque aut \(\mu\), \(\mu''\) pares, \(\nu\), \(\nu''\) impares aut \(\mu\), \(\mu''\) impares, \(\nu\), \(\nu''\) pares, prout \(B\) par et \(C\) impar aut \(B\) impar et \(C\) par est.~---

In casu:

2) \(\lambda\), \(\lambda''\) pares; \(\mu\), \(\mu''\), \(\nu\), \(\nu''\) impares.

In casu:

3) \(\lambda\), \(\lambda''\), \(\mu\), \(\mu''\), \(\nu\), \(\nu''\) impares.

In casu:

\(4\alpha)\) \(\lambda\), \(\lambda''\) pares, \(\mu\), \(\mu''\), \(\nu\), \(\nu''\) impares.

In casu:

\(4\beta)\) \(\lambda\), \(\lambda''\), \(\mu\), \(\mu''\), \(\nu\), \(\nu''\) impares.~---

Possibilitas aequationum (6) cum conditionibus additis ex lemmate, disq. 279 patefit, si praeterea res quasdam simplices meditaris.~---

Nunc ponatur:
\[\left.\begin{array}{lll}A'=\mu'\nu''-\nu'\mu'';&B'=\nu'\lambda''-\lambda'\nu'';&C'=\lambda'\mu''-\mu'\lambda''\\ A''=\mu\nu'-\nu\mu';&B''=\nu\lambda'-\lambda\nu';&C''=\lambda\mu'-\mu\lambda',\end{array}\right\}\tag{7}\]
quocirca propter: \(\Sigma\pm\lambda\mu'\nu''=2\) contingit:
\[\begin{array}{lll}\lambda=Ba'C''-Ca''B'';&\mu=Ca''A''-AaC'';&\nu=AaB''-Ba'A''.\text{ ---}\\ \lambda''=Ca''B'-Ba'C';&\mu''=AaC'-Ca''A';&\nu''=Ba'A'-AaB'.\end{array}\tag{8}\]

Quodsi substituis et ad characteres mod 2 et mod 4 omnium numerorum, qui adsunt diligenter attendis, veritatem congruentiarum sequentium intelliges:
\[\left.\begin{aligned}a\lambda\lambda+a'\mu\mu+a''\nu\nu&\equiv 0\text{ mod }4D\\ a\lambda\lambda''+a'\mu\mu''+a''\nu\nu''&\equiv 0\text{ mod }2D\\ a\lambda''\lambda''+a'\mu''\mu''+a''\nu''\nu''&\equiv 0\text{ mod }4D\end{aligned}\right\}\tag{9}\]

Porro ex (1) hujus paragraphi congruentiae manant:
\[\left.\begin{array}{llll}\mu w\equiv\nu a'';&\nu w\equiv-\mu a';&\mu''w\equiv\nu''a'';&\nu''w\equiv-\mu''a'\text{ mod }a\\ \nu w'\equiv\lambda a;&\lambda w'\equiv-\nu a'';&\nu''w'\equiv\lambda''a;&\lambda''w'\equiv-\nu''a''\text{ mod }a'\\ \lambda w''\equiv\mu a';&\mu w''\equiv-\lambda a;&\lambda''w''\equiv\mu''a';&\mu''w''\equiv-\lambda''a\text{ mod }a''\end{array}\right\}\tag{10}\]
quod substituendo expressiones (8) demonstres.~---

Denique numeros \(\lambda\), \(2\lambda'D\), \(\lambda''\) nullo alio divisore communi, nisi potestate ipsius 2 affectos esse patet; numeri \(\lambda\), \(\lambda'\), \(\lambda''\) enim propter (7) ad summum divisore communi 2 afficiuntur; si numeris \(\lambda\), \(\lambda''\) cum \(D=-aa'a''\) divisor impar esset communis, ex (6) liqueret, \(B\) non primum ad \(aa''\), aut \(C\) non primum ad \(aa'\) futurum esse, contra hypothesin.~---

Quotiescunque igitur \(\lambda\), \(\lambda''\) impares sunt, numeri \(\lambda\), \(2\lambda'D\), \(\lambda''\) divisorem communem non habent; idem pro numeris \(\mu\), \(2\mu'D\), \(\mu''\) quotiescunque \(\mu\), \(\mu''\) impares, et pro numeris \(\nu\), \(2\nu'D\), \(\nu''\), si \(\nu\), \(\nu''\) impares, evincas.~---

Nunc forma \(aXX+a'YY+a''ZZ\) substitutione:
\[\left\{\begin{array}{ccc}\lambda,&2\lambda'D,&\lambda''\\ \mu,&2\mu'D,&\mu''\\ \nu,&2\nu'D,&\nu''\end{array}\right\},\]
cujus valor \(4D\) est, transformetur.~---

\NFolio{D67}{19}Propter congruentias (19)\Sic{c057} forma transformata (notationibus disq. servatis) hanc formam induit:
\[\left(\begin{array}{ccc}4Dm,&4Dm',&4Dm''\\ 2Dn,&2Dn',&2Dn''\end{array}\right)=2D\left(\begin{array}{ccc}2m,&2m',&2m''\\ n,&n',&n''\end{array}\right).\]

Forma \(\left(\begin{array}{ccc}2m,\penalty300 &2m',\penalty300 &2m''\\ n,\penalty300 &n',\penalty300 &n''\end{array}\right)\) manifesto determinantem 2 habet praeterea identice per 2 dividitur, ergo e disq. 277. III formae \(\left(\begin{array}{ccc}0,\penalty300 &2,\penalty300 &0\\ 0,\penalty300 &1,\penalty300 &0\end{array}\right)\) aequivalet.~---

Quocirca substitutio \(\left\{\begin{array}{ccc}\sigma''&\tau''&\vartheta''\\ \sigma&\tau&\vartheta\\ \sigma'&\tau'&\vartheta'\end{array}\right\}\) datur, quae cum substitutione: \(\left\{\begin{array}{ccc}\lambda,\penalty300 &2\lambda'D,\penalty300 &\lambda''\\ \mu,\penalty300 &2\mu'D,\penalty300 &\mu''\\ \nu,\penalty300 &2\nu'D,\penalty300 &\nu''\end{array}\right\}\) composita formam \(aXX+a'YY+a''ZZ\) transmutat in: \(4D(\eta\eta-\xi\zeta)\).~---

Substitutio composita ex annotatione finali \Go{de-D67-s1}{§ 1}. formam exhibet:
\[\left\{\begin{array}{ccc}\alpha,&2\alpha',&\alpha''\\ \beta,&2\beta',&\beta''\\ \gamma,&2\gamma',&\gamma''\end{array}\right\}\]
et praebet solutionem formalem:
\[\varphi=\alpha xx+2\alpha'xy+\alpha''yy;\quad \psi=\beta xx+2\beta'xy+\beta''yy;\quad \chi=\gamma xx+2\gamma'xy+\gamma''yy\]
aequationis:
\[[a,a',a'']=0.\text{ ---}\]

\emph{Haec solutio primitiva} est, nam propter \(\Sigma\pm\sigma\tau'\vartheta''=\pm 1\) divisor communis maximus ipsorum \(\alpha\), \(2\alpha'\), \(\alpha''\) idem est qui ipsorum \(\lambda\), \(2\lambda'D\), \(\lambda''\), qui quum sola potestas ipsius 2 esse possit, quumque determinans \(-a'a''\) formae \(\varphi\) semper impar sit, forma \(\varphi\) primitiva est. Pariter divisor communis ips. \(\beta\), \(2\beta'\), \(\beta''\) idem est, qui ipsorum \(\mu\), \(2\mu'D\), \(\mu''\); quare in eo tantum casu, ubi \(a\equiv 0\text{ mod }4\), formam \(\psi\) primitivam esse non oporteret; tunc autem \(\mu\), \(\mu''\) semper impares sunt, ut supra suppositum est, ergo etiam nunc \(\psi\) primitiva; similiter \(\chi\) primitivam esse perspicuum.~---

Restat, ut solutionem formalem primitivam \((\varphi,\psi,\chi)\) quam reperimus, ad combinationem datam \((w,w',w'')\) pertinere demonstremus, congruentiis igitur, satisfactum esse:
\[\begin{array}{ll}w\varphi\equiv a''\chi&w\chi\equiv-a'\psi\text{ mod }a.\\ w'\chi\equiv a\varphi&w'\varphi\equiv-a''\chi\text{ mod }a'\\ w''\psi\equiv a'\psi&w''\psi\equiv-a\varphi\text{ mod }a''.\end{array}\text{\Sic{c058}\Sic{c059}}\]

Quod nullo negotio, ad congruentias (10) respicientes et pro \(\alpha\), \(2\alpha'\ldots\) expressiones in \(\lambda\), \(\lambda',\ldots\) substituentes, eruimus.~---

Quae quum ita sint, solutio formalis primitiva \((\varphi,\psi,\chi)\) evasit, quae ad combinationem datam \((w,w',w'')\) pertinet, ut theoremate contendimus.~---

\ShortRule
Quum autem, conditionibus necessariis existentiae solutionum primitivarum admissis, multitudo combinationum \((w,w',w'')\) \(2^{\omega+\eta}\) sit, quum ad quamvis combinationem systema primitivum inveniatur, denique quum ad quamvis combinationem \((w,w',w'')\) ex theoremate \Go{de-D67-s7}{§ 7}. \(\sigma\) systemata primitiva pertineant, colligitur:

\Sp{Theorema} II. \emph{Si quae forma primaria \([a,a',a'']\) ita est comparata, ut \(-\) \Sic{c060}\(-a'a''Ra\), \(-a''aRa'\), \(-aa'Ra''\), nec plus, nec minus quam \(\sigma\cdot 2^{\omega+\eta}\) systemata solutionum primitivarum aequationis \([a,a',a'']=0\) inveniuntur, ubi \(\omega\) multitudinem numerorum primorum imparium in \(D=-aa'a''\) designat, et ubi:}
\NFolio{D67}{20}\[\begin{aligned}&\sigma=2,\text{ si }D\equiv 0\text{ mod }4.\\ &\sigma=4,\text{ in ceteris casibus. ---}\\ &\eta=0,\text{ si }D\text{ impar, et si }D\equiv 2\text{ mod }4\\ &\eta=1,\text{ si }D\equiv 4\text{ mod }8.\\ &\eta=2,\text{ si }D\equiv 0\text{ mod }8.\text{ ---}\end{aligned}\]

\ShortRule
Inter alia pro exemplo a Gauss disq. 298 selecto aequationis primariae \([23,-15,7]=0\), secundum methodum in demonstratione patefactam systemata primitiva computavimus.

Congruentia \(15\cdot 7\equiv w^2\text{ mod }23\) radicibus gaudet \(w=\pm 6\), congr. \(-7\cdot 23\equiv w'^2\text{ mod }15\) radicibus, \(w'=\pm 7,\pm 2\), congruentia: \(15\cdot 23\equiv w''^2\text{ mod }7\) radicibus \(w''=\pm 3\).~---

Ad combinationem \(w=6\), \(w'=7\), \(w''=3\) quatuor systemata solutionibus formalibus repraesentantur:
\[\begin{array}{lll}\varphi=(8,9,-3);&\psi=(18,1,9);&\chi=(22,-9,-12);\\ \varphi'=(4,9,-6);&\psi'=(9,1,18);&\chi'=(11,-9,-24),\end{array}\]
cum solutionibus oppositis.~---

Ad \(w=-6\), \(w'=7\), \(w''=3\) inveniuntur:
\[\begin{array}{lll}\varphi=(2,-9,-12);&\psi=(22,13,15);&\chi=(-32,-21,-3);\\ \varphi'=(1,-9,-24);&\psi'=(11,13,30);&\chi'=(-16,-21,-6),\end{array}\]
cum oppositis.

Ad \(w=6\), \(w'=2\), \(w''=3\) inveniuntur:
\[\begin{array}{lll}\varphi=(-2,9,12);&\psi=(6,1,27);&\chi=(-8,-9,33);\\ \varphi'=(-1,9,24);&\psi'=(3,1,54);&\chi'=(-4,-9,66),\end{array}\]
cum oppositis.~---

Ad \(w=-6\), \(w'=2\), \(w''=3\) inveniuntur:
\[\begin{array}{lll}\varphi=(-8,1,13);&\psi=(10,-3,17);&\chi=(-2,19,-8);\\ \varphi'=(-4,1,26);&\psi'=(5,-3,34);&\chi'=(-1,19,-16),\end{array}\]
cum oppositis.~---

Ad ceteras combinationes solutiones ascribere opus non est; nam simplici quadam regula ex illis deducuntur; namque si ad \((w,w',w'')\) systema \((\varphi,\psi,\chi)\) pertinet, ad \((w,-w',-w'')\) systema \((\varphi,-\psi,-\chi)\) pertinebit; quocirca e datis octo systematis cetera per omnes signorum combinationes fluunt; quod revera multitudinem notam 64 systematum diversorum efficit.~---

\Head{\SecMark{D67-s9}{§ 9}§ 9.}
Relinquitur id quod nullam difficultatem objicit, ut quaestionem de aequatione data primaria propositam in discrimen vocemus, num omnino solutiones formales admittat, quibus in ordinibus illae quaerendae sint, quanta multitudo systematum diversorum solutionum sit.~---

Id circo ponimus:
\[a=bc^2;\quad a'=b'c'^2;\quad a''=b''c''^2,\]
ubi \(b\), \(b'\), \(b''\) factores quadraticos excludunt.~---

\NFolio{D67}{21}Solutio formalis quaevis sub hac forma (\Go{de-D67-s5}{§ 5}) repraesentatur:
\[\varphi=\mu\nu\varphi_0;\quad \psi=\nu\lambda\psi_0;\quad \chi=\lambda\mu\chi_0;\]
ubi \((\varphi_0,\psi_0,\chi_0)\) solutio primitiva aeq.: \(\left[\frac{a}{\lambda^2},\frac{a'}{\mu^2},\frac{a''}{\nu^2}\right]=0\); ex hoc conditiones necessariae existentiae solutionum formalium eruuntur, haec:
\[-b'b''Rb,\quad -b''bRb',\quad -bb'Rb''.\text{ ---}\]

Sufficiunt conditiones, quia, illis locum habentibus, ordo \(O(c,c',c'')\) systematum solutionum datur.~---

Quamobrem, conditionibus illis satisfactum esse, supponimus.~---

Numerum \(a\) ita discerpamus: \(a=bc_1^2c_2^2\), ut \(c_1\) tales factores impares primos comprehendat, quorum \(-b'b''\) residuum sit, \(c_2\) tales factores impares, quorum \(-b'b''\) sit non residuum; praeterea summa numeri 2 potestas, quae \(a\) metitur et cujus \(-b'b''\) residuum est, ad factorem \(bc_1^2\) adjiciatur.~---

Secundum eandem legem numeros \(a'\), \(a''\) repraesentamus his formulis: \(a'=b'c_1'^2c_2'^2\); \(a''=b''c_1''^2c_2''^2\), denique ponimus: \(bc_1^2=a_0\); \(b'c_1'^2=a_0'\); \(b''c_1''^2=a_0''\).

Unde sponte elucet, quamvis solutionem formalem \((\varphi,\psi,\chi)\) ipsius \([a,a',a'']=0\) necessario hanc formam induere:
\[\varphi=c_2'c_2''\varphi';\quad \psi=c_2''c_2\psi';\quad \chi=c_2c_2'\chi',\]
ubi \((\varphi',\psi',\chi')\) est solutio formalis aequationis \([a_0,a_0',a_0'']=0\), quae aequatio manifesto conditionibus necessariis et sufficientibus solutionum primitivarum satisfacit.~---

Praeterea aequationi \([a_0,a_0',a_0'']=0\) plerumque systemata solutionum ordinum derivatorum sunt; si \(f^2\) est quis divisor quadraticus determinantis \(-a_0a_0'a_0''\), \(f^2\) formam habet: \(\lambda^2\mu^2\nu^2\), ubi \(\frac{a_0}{\lambda^2}\), \(\frac{a_0'}{\mu^2}\), \(\frac{a_0''}{\nu^2}\) integri sunt. Respondet divisori \(f^2\) ordo \(O(\lambda,\mu,\nu)\); ergo multitudo ordinum systematum aeq. \([a_0,a_0',a_0'']=0\), ideoque aeq. \([a,a',a'']=0\) multitudinem divisorum diversorum numeri \(c_1c_1'c_1''\) aequat.~---

In quovis ordine multitudo systematum ex theoremate II \Go{de-D67-s8}{§ 8} computari potest; quibus multitudinibus additis, haud difficile invenias multitudinem totam \(\varrho\) systematum solutionum formalium aequationum \([a_0,a_0',a_0'']=0\), \([a,a',a'']=0\) hac ratione exprimendam esse:
\[\varrho=4(\pi+1)(\pi'+1)\ldots,\text{ si: }-a_0a_0'a_0''=\pm p^\pi p'^{\pi'}\ldots,\]
ubi \(p\), \(p',\ldots\) sunt numeri primi impares diversi;
\[\varrho=4\varkappa(\pi+1)(\pi'+1)\ldots,\text{ si: }-a_0a_0'a_0''=\pm 2^\varkappa p^\pi p'^{\pi'}\ldots,\varkappa>0.\text{ ---}\]

\Head{\SecMark{D67-s10}{§ 10}§ 10.}
Quum illud, quod in \Go{de-D67-s4}{§ 4} nuncupavimus, assecuti simus, quod erat, solutiones formales \((H=\pm 1)\) aequationis primariae, si exsistant, invenire, restat, ut qui connexus problematis soluti cum problemate dato sit, ostendamus, ut infinitam multitudinem solutionum irreducibilium in integris eo sensu explicemus, de quo in introductione diximus.~---

In \Go{de-D67-s4}{§ 4} demonstratum est, solutiones \emph{irreducibiles} aequationis cujuslibet \([a,a',a'']\) cum solutionibus \emph{irreducibilibus} aequationis primariae \([p,p',p'']=0\) his aequationibus:
\[X=mX_0;\quad Y=m'Y_0;\quad Z=m''Z_0\]
cohaerere.

\NFolio{D67}{22}Quam ob rem sit aequatio data \([a,a',a'']=0\) primaria.~---

Si \((\alpha,\beta,\gamma)\) solutio irreducibilis in integris est, dicimus \((\alpha,\beta,\gamma)\) ad ordinem \(O(\lambda,\mu,\nu)\) pertinere, si maximus divisor communis ipsorum \(\beta\), \(\gamma=\lambda\), ipsorum \(\gamma\), \(\alpha=\mu\), ipsorum \(\alpha\), \(\beta=\nu\) est.~---

Itaque numeri \(\alpha\), \(\beta\), \(\gamma\) in formas transeunt:
\[\alpha=\mu\nu\alpha_0,\quad \beta=\nu\lambda\beta_0,\quad \gamma=\lambda\mu\gamma_0\]
et \((\alpha_0,\beta_0,\gamma_0)\) solutio in integris ordinis \(O(1,1,1)\) aequationis primariae est: \(\left[\frac{a}{\lambda^2},\frac{a'}{\mu^2},\frac{a''}{\nu^2}\right]=0\). Porro theorema sequens habemus:

\Sp{Theorema}. \emph{Si \((\alpha,\beta,\gamma)\) solutio in integris aequationis primariae \([a,a',a'']=0\) ordinis \(O(\lambda,\mu,\nu)\) est, semper unum neque plus quam unum systema solutionum formalium ejusdem ordinis \(O(\lambda,\mu,\nu)\) datur, quod solutionem illam comprehendit.}~---

(Si systema \((\varphi,\psi,\chi)\) solutionem \((\alpha,\beta,\gamma)\) comprehendere dicimus, nihil aliud volumus, nisi ut aequationibus:
\[\varphi=\alpha,\quad \psi=\beta,\quad \chi=\gamma\]
valores integri pro \(x\), \(y\) substituti satisfaciunt. Insuper annotamus, si:
\[\varphi(p,q)=\alpha,\quad \psi(p,q)=\beta,\quad \chi(p,q)=\gamma,\]
aequationibus illis, praeterea hos solos valores: \(x=-p\), \(y=-q\) satisfacere; quod inde cognoscitur, quod determinans \(\Sigma\pm\alpha\beta'\gamma''=\pm 2aa'a''\) non evanescit. ---).~---

\Sp{Dem.} Sit:
\[\begin{array}{lll}\alpha=\mu\nu\alpha_0;&\beta=\nu\lambda\beta_0;&\gamma=\lambda\mu\gamma_0.\\ \frac{a}{\lambda^2}=a_0;&\frac{a'}{\mu^2}=a_0';&\frac{a''}{\nu^2}=a_0''.\text{ ---}\end{array}\]

Nobis est demonstrandum, solutionem \((\alpha_0,\beta_0,\gamma_0)\) aeq. \([a_0,a_0',a_0'']=0\) semper in uno et tantum in uno systemate solutionum primitivarum aeq. ultimae comprehendi. Quod dictum si verum supponimus, evidenter in quovis talium systematum solutiones formales inveniuntur, in quibus formae \(\varphi_0\), \(\psi_0\), \(\chi_0\) coefficientibus primis resp. \(\alpha_0\), \(\beta_0\), \(\gamma_0\) utuntur; itaque reliquum est, ut ostendamus, solutiones \((\varphi_0,\psi_0,\chi_0)\) ejusmodi dari et omnes aequivalere.

Ponamus: \(\varphi_0=(\alpha_0,\alpha',\alpha'')\); \(\psi_0=(\beta_0,\beta',\beta'')\); \(\chi_0=(\gamma_0,\gamma',\gamma'')\).

Demonstrandum est, numeros \(\alpha'\), \(\beta'\), \(\gamma'\), \(\alpha''\), \(\beta''\), \(\gamma''\) ita definiri posse, ut aequationes fundamentales § 4\Sic{c061}, quae \((\varphi_0,\psi_0,\chi_0)\) solutionem formalem ipsius \([a_0,a_0',a_0'']\) definiunt, expleantur.~---

Habemus aequationem:
\[a_0\alpha_0\alpha_0+a_0'\beta_0\beta_0+a_0''\gamma_0\gamma_0=0.\tag{1}\]

Primum dico, aequationes tres:
\[a_0\alpha_0=\beta_0\gamma'-\gamma_0\beta';\quad a_0'\beta_0=\gamma_0\alpha'-\alpha_0\gamma';\quad a_0''\gamma_0=\alpha_0\beta'-\beta_0\alpha'\tag{2}\]
numeris integris \(\alpha'\), \(\beta'\), \(\gamma'\) expleri.~---

Congruentia enim: \(\gamma_0\alpha'\equiv a_0'\beta_0\text{ mod }\alpha_0\), pro \(\alpha'\) resolubilis est, quia \(\gamma_0\) ad \(\alpha_0\) primus est; ideoque numeri \(\alpha'\), \(\gamma'\) tales inveniuntur, ut:
\[a_0'\beta_0=\gamma_0\alpha'-\alpha_0\gamma'\]

Ex (1) fit:
\[a_0'\beta_0\beta_0+a_0''\gamma_0\gamma_0\equiv 0\text{ mod }\alpha_0,\]
aut, quia \(\beta_0\), \(\gamma_0\) primi ad \(\alpha_0\):
\NFolio{D67}{23}\[\begin{aligned}a_0'\beta_0&\equiv-a_0''\frac{\gamma_0\gamma_0}{\beta_0}\text{ mod }\alpha_0;\text{ ergo:}\\ \gamma_0\alpha'&\equiv-a_0''\frac{\gamma_0\gamma_0}{\beta_0}\text{ mod }\alpha_0,\text{ vel etiam:}\\ \beta_0\alpha'+a_0''\gamma_0&\equiv 0\text{ mod }\alpha_0.\text{ ---}\end{aligned}\]

Quam obrem numerus \(\beta'\) invenitur, qui aequationi:
\[a_0''\gamma_0=\alpha_0\beta'-\beta_0\alpha'\]
satisfaciat.~---

Itaque tribus numeris \(\alpha'\), \(\beta'\), \(\gamma'\) inventis duae aequationes priores (2) explentur; sed extemplo propter (1) iidem numeri aequationi tertiae (2) satisfaciunt.~---

Denique multiplicando posteriores aequationes duas (2) alteram per alteram, erit:
\[\begin{gathered}\beta_0\gamma_0(a_0'a_0''+\alpha'\alpha')\equiv\text{ mod }\alpha_0.\text{ Pariter fit:}\\ \gamma_0\alpha_0(a_0''a_0+\beta'\beta')\equiv\text{ mod }\beta_0.\\ \alpha_0\beta_0(a_0a_0'+\gamma'\gamma')\equiv\text{ mod }\gamma_0.\end{gathered}\text{\Sic{c062}\Sic{c063}\Sic{c064}}\]

Inveniuntur igitur etiam tres numeri \(\alpha''\), \(\beta''\), \(\gamma''\), qui efficiunt:
\[-a_0'a_0''=\alpha'\alpha'-\alpha_0\alpha'';\quad -a_0''a_0=\beta'\beta'-\beta_0\beta'';\quad -a_0a_0'=\gamma'\gamma'-\gamma_0\gamma''\tag{3}\]

Nunc facillime confirmatur, aequationes sex (2) et (3) \((\varphi_0,\psi_0,\chi_0)\) ut solutionem formalem definire.~---

Aequationibus (2) praeter numeros \(\alpha'\), \(\beta'\), \(\gamma'\) inventos manifesto soli numeri:
\[\alpha'+t\alpha_0,\quad \beta'+t\beta_0,\quad \gamma'+t\gamma_0\]
satisfaciunt, ex quo omnes solutiones \((\varphi_0,\psi_0,\chi_0)\) aequivalere, evidens est.

Denique systema unicum inventum primitivum esse agnoscimus, quia solutio \(\alpha_0\), \(\beta_0\), \(\gamma_0\) in eo comprehensa ordinis \(O(1,1,1)\) est.~---

\Head{\SecMark{D67-s11}{§ 11}§ 11.}
Quum jam omnia systemata solutionum:
\[\begin{array}{ccc}(\varphi_1&\psi_1&\chi_1)\\ (\varphi_2&\psi_2&\chi_2)\\ \cdot&\cdot&\cdot\\ (\varphi_\varrho&\psi_\varrho&\chi_\varrho)\end{array}\tag{1}\]
coerceamus, e theoremate \Go{de-D67-s10}{§ 10} liquet, omnes solutiones irreducibiles aequationis primariae \([a,a',a'']=0\) a nobis teneri, nec minus, quamvis solutionem \((\alpha,\beta,\gamma)\) ejus indolis in uno tantum systemate \emph{ordinis respondentis} comprehendi; denique eandem solutionem una tantum repraesentatione in systemate respondente contentam esse, nisi forte repraesentationes oppositas \(x\), \(y\); \(-x\), \(-y\) diversas ducimus.~---

Unde hoc concludimus:

\emph{Si variabilitatem numerorum \(x\), \(y\) intra fines cujus vis solutionum \((\varphi,\psi,\chi)\) schematis (1) eo limitamus,} ut, \emph{si haec solutio formalis ad ordinem \(O(\lambda,\mu,\nu)\) pertineat, solutiones in integris repraesentatae irreducibiles ejusdem ordinis \(O(\lambda,\mu,\nu)\) fiant, in schemate (1) aspectus monogenes et perfectus solutionum irreducibilium exponitur.}~---

Quae variabilitatis numerorum \(x\), \(y\) limitatio e sequentibus liquet.

\Sp{Theorema}. \emph{Si \((\varphi,\psi,\chi)\) solutio primitiva aequationis primariae \([a,a',a'']=0\) est, et repraesentationes \(x\), \(y\) solutionum in integris ordinis \(O(1,1,1)\) quaeruntur, conditiones necessariae et sufficientes tales sunt, ut numeri \(x\), \(y\) inter se primi sint et in campo binarum congruentiarum sequentium multitudinis \(2D\varphi(2D)\) versantur:}
\NFolio{D67}{24}\[x\equiv I_\lambda,\quad y\equiv J_\lambda\text{ mod }2D;\text{ ---}\]
\emph{ubi \(\varphi\) signum functionis designat, quae multitudinem numerorum exhibet qui minores dato quodam et primi ad eundem sunt.}~---

\Sp{Dem.} Ut demonstrationem tanquam uno impetu superemus, supponimus, si una formarum \(\varphi\), \(\psi\), \(\chi\) improprie primitiva est, formam \(\varphi\) hoc charactere affectam esse, si omnes proprie primitivae sint (quod nisi unus numerorum \(a\), \(a'\), \(a''\) par est, esse nequit) numerum \(a\) parem esse.~---

Prima theorematis pars, quae numeros \(x\), \(y\) inter se primos opus esse dicit per se evidens est.~---

Tum autem supponimus numeros \(x\), \(y\) hac conditione restringi, ut numeri repraesentati \(\varphi\), \(\psi\), \(\chi\) alius ad alium primi sint.

Solvendo aequationes:
\[\begin{aligned}\varphi&=\alpha xx+2\alpha'xy+\alpha''yy.\\ \psi&=\beta xx+2\beta'xy+\beta''yy.\\ \chi&=\gamma xx+2\gamma'xy+\gamma''yy\text{ pro }xx,xy,yy,\end{aligned}\]
prodit:
\[\left.\begin{aligned}2aa'a''xx&=a\alpha''\varphi+a'\beta''\psi+a''\gamma''\chi\\ -2aa'a''xy&=a\alpha'\varphi+a'\beta'\psi+a''\gamma'\chi\\ 2aa'a''yy&=a\alpha\varphi+a'\beta\psi+a''\gamma\chi\end{aligned}\right\}\tag{1}\]

Porro ex hypothesi est:
\[a\varphi\varphi+a'\psi\psi+a''\chi\chi=0\tag{2}\]

Iam dicimus esse:

I) \(\psi\) primum ad \(2aa''\); alioquin enim propter (2) \(\psi\), \(\varphi\) aut \(\psi\), \(\chi\) factores communes haberent.~---

II) \(\chi\) primum ad \(a'\) causarum similium gratia.~---

Porro dicimus si vice versa variabilitas numerorum \(x\), \(y\) primorum inter se eo limitetur, ut conditiones I et II serventur, solutionem repraesentatam \(\varphi\), \(\psi\), \(\chi\) eam esse, quae quaerebatur.~---

Etenim id quod primum est, numeri \(\varphi\), \(\psi\), \(\chi\) divisorem communem non exhibent, nam si adesset, propter (1) etiam \(2aa'a''\) metiretur. Quod fieri nequit, quia \(\psi\) primus ad \(2aa''\), \(\chi\) ad \(a'\) suppositi erant.~---

Itaque divisor communis ipsorum \(\psi\), \(\chi\) propter (2) numerum \(a\) metiretur, contra I; divisor communis ipsorum \(\chi\), \(\varphi\) \(a'\) metiretur, contra II; denique factor communis ipsorum \(\varphi\), \(\psi\), \(a''\) metiretur, contra I.~---

E lemmate haud ignoto, quod in disquisitionibus ill. Dirichlet persaepe occurrit, ad conditionem I talibus congruentiis multitudinis \(2aa''\varphi(2aa'')\):
\[x\equiv i_\mu\quad y\equiv j_\mu\text{ mod }2aa''\]
pervenitur; quippe quorum modulus \(2aa''\), duplum determinantis formae \(\psi\) est; similiter ad conditionem II binis congruentiis multitudine \(\varphi(a')\)\Sic{c065} pervenitur:
\[x\equiv i_\nu'\quad y\equiv j_\nu'\text{ mod }a'.\]

Quum \(a'\) et \(2aa''\) primi inter se sint, ambo binarum congruentiarum systemata manifesto in \(2D\varphi(2D)\) congruentias colligere licet:
\[x\equiv I_\lambda\quad y\equiv J_\lambda\text{ mod }2D;\text{ ---}\]
quae limitationes variabilitatis ipsorum \(x\), \(y\) de quibus in theoremate diximus, includunt.

Ut limitationes necessariae variabilium \(x\), \(y\) in solutione ordinis \(O(\lambda,\mu,\nu)\) inveniantur, animus ad hanc rem advertatur, quod, si vis, ut solutio formalis:
\NFolio{D67}{25}\[\varphi=\mu\nu\varphi_0,\quad \psi=\nu\lambda\psi_0,\quad \chi=\lambda\mu\chi_0\]
solutionem in integris ordinis \(O(\lambda,\mu,\nu)\) praebeat:

1) solutionem in integris \(\varphi_0\), \(\psi_0\), \(\chi_0\) ordinis \(O(1,1,1)\) fieri necesse est, quae res congruentiis, quas in theoremate attulimus, efficitur.~---

2) \(\varphi_0\) et \(\lambda\), \(\psi_0\) et \(\mu\), \(\chi_0\) et \(\nu\) inter se primi esse debent; quae res et ipsa congruentiis linearibus efficitur, quas cum primis comparare opus est, sed quas hoc loco mittamus, liceat.~---

Quamquam omnia quae initio commentationis polliciti sumus plane ad finem perduximus, tamen multa, quae ad explicationem methodi desiderentur omissa esse, sponte concedimus. --- Hoc quidem loco annotetur veritatem theorematum in \Go{de-D67-s8}{§ 8} a nobis secunda demonstratione probatam esse, quae in integra inductione posita est, et methodos a nobis indagatas esse, quae via multo simpliciore ad omnes solutiones primitivas aequationum primariarum perducunt.~---

\ShortRule
\NFolio{D67}{26}\InnerTitle{VITA.}
\noindent Ego, \Sp{Georgius Cantor}, mense Martio anni MDCCCXLV patre \Sp{Georgio}, matre \Name{Maria}, e gente \Sp{Böhm}, Petropoli natus sum, quo pater meus, negociator Copenhageniensis commigraverat. --- Fidei addictus sum evangelicae. Primis litterarum elementis in schola S. Petri imbutus, puer undecim annorum Germaniam cum parentibus petivi.~---

Darmstadiae scholam realem, deinde scholam polytechnicam, quae rectore beato Pr. Dr. \Sp{Külp} florebant, quatuor per annos frequentavi, ubi anno MDCCCLXII testimonium maturitatis adeptus sum.

Sub hiemem ejusdem anni Turicum profectus sum, unde tamen morte patris mei, pia memoria per vitam colendi, jam ineunte vere anni MDCCCLXIII revocatus sum. Auctumno ejusdem anni, inter cives universitatis litterariae Friderico Guilelmae a rectore magnifico \Sp{Beseler} receptus, a decano spect. \Sp{Müllenhoff} philos. ordini adscriptus sum.~---

Per octo semestria studiis mathematicis me dedi fere continuo Berolini, nisi quod per semestre aestivum anni MDCCCLXVI in civitate Georgia Augusta Gottingensi versatus sum. Legentes audivi Berolini viros ill. \Sp{Arndt}, \Sp{Dove}, \Name{Kronecker}, \Name{Kummer}, \Name{Magnus}, \Sp{Trendelenburg}, \Name{Weierstrass}; Gottingiae viros ill. \Name{Lotze}, \Sp{Minnigerode}, \Sp{Schering}, \Name{Weber}.~---

Exercitationibus seminarii mathematici, quas moderantur viri ill. \Name{Kummer} et ill. \Name{Weierstrass} per quattuor semestria interfui.~---

Quibus viris omnibus maxime de me meritis, imprimis ill. \Name{Kronecker}, ill. \Name{Kummer}, ill. \Name{Weierstrass}, qui benevolentissime tironem adjuverunt, summas, quas possum, gratias ago.~---

Anno proximo disquisitionibus arithmeticis cel. \Name{Gauss} et theoriae numerorum cel. \Name{Legendre} operam navavi, unde materiam dissertationis depromsi.~---

\ShortRule
\InnerTitle{THESES.}
I. In arithmetica methodi mere arithmeticae analyticis longe praestant.~---

II. Num spatii ac temporis realitas absoluta sit, propter ipsam controversiae naturam dijudicari non potest.

III. In re mathematica ars proponendi quaestionem pluris facienda est quam solvendi.~---

\selectlanguage{german}\frenchspacing
\UnitStart{Z13}{1}{1868. Zwei Sätze über quadratische Formen}{1}
\Source{Zeitschrift für Mathematik und Physik 13 (1868), pp. 259–261}
\NFolio{Z13}{259}\ChapTitle{XII. Zwei Sätze aus der Theorie der binären quadratischen Formen.}
In seiner Inauguraldissertation „\emph{de aequationibus secundi gradus indeterminatis}“ leitet \Name{Göpel} aus der Kettenbruch-Entwickelung der Quadratwurzeln aus ganzen Zahlen interessante Sätze über gewisse Darstellungen der Form \(x^2 - Dy^2\) ab, wenn \(D\) eine Primzahl von den Formen \(8n + 3\), \(8n + 7\) oder das Doppelte einer solchen ist.

\Name{Jacobi} theilt den Inhalt dieser Arbeit im 35. Bande des Crelle'schen Journals in einer Notiz über Göpel mit, auf welche ich hier verweisen muss, da das obengenannte Schriftchen schwerlich im Buchhandel aufgefunden werden dürfte.

Es soll hier gezeigt werden, wie sich diese Sätze einfach und ohne Hülfe der Kettenbrüche nachweisen lassen und dabei gewisse Beschränkungen verlieren, welche ihnen bei jener Methode anhaften. Wir beweisen zu dem Ende die folgenden Sätze I. u. II., in denen, wie sich jeder überzeugen kann, die entsprechenden Sätze Göpels enthalten sind.

I. Ist \(D = p\) oder \(D = 2p\) und \(p\) eine Primzahl \(8n + 3\) und bezeichnet man mit \(\varphi\), \(\psi\) eine von denjenigen Darstellungen der Zahl \(D\) in der Form \(D = \varphi^2 + 2\psi^2\), in welchen \(\psi \equiv 1 \text{ \emph{mod.} } 4\) wenn \(D = p\), und \(\psi \equiv 1\) oder \(\equiv 3 \text{ \emph{mod.} } 8\) wenn \(D = 2p\), so ist die Form: \((-2\psi, \varphi, \psi)\) äquivalent der Form \((1, 0, -D)\).

\NFolio{Z13}{260}\Sp{Beweis}. Wir stützen uns auf einen Satz des \Name{Legendre}, welcher unter anderm in seiner „\emph{Théorie des nombres, tome I} §. VII“ gefunden werden kann, nach welchem die Zahl \(-2\) stets darstellbar ist in der Form: (1) \(-2 = s^2 - Dt^2\), wenn \(D\) die in unserem Theorem verlangten Bedeutungen hat.

Die Form \((Dt, s, t)\), welche aus jenen Zahlen \(s\), \(t\) gewonnen wird, hat nach (1) den Determinanten \(-2\) und ist daher, nach einem bekannten Satze der Theorie der quadratischen Formen, der Form \((1, 0, -2)\)\Sic{c286} äquivalent.

Ist also \(\begin{vmatrix} \alpha, & \gamma \\ \beta, & \delta \end{vmatrix}\) eine Substitution, durch welche letztere Form in die erste übergeht, so hat man:
\[Dt = a^2 + 2\beta^2, \quad s = \alpha\gamma + 2\beta\delta, \quad t = \gamma^2 + 2\delta^2.\text{\Sic{c285}} \tag{2}\]

Wir behaupten nun, dass die Substitution \(\begin{vmatrix} \alpha, & \beta \\ \gamma, & \delta \end{vmatrix}\), welche aus jener durch Vertauschung der Stellen von \(\beta\) und \(\gamma\) entsteht, die Form \((1, 0, -D)\) in eine von den beiden Formen: \((-2\psi, \varphi, \psi)\), \((-2\psi, -\varphi, \psi)\) überführt.

Denn bezeichnet man die transformirte Form mit \((a, b, c)\) so ist:
\[a = \alpha^2 - D\gamma^2, \quad b = \alpha\beta - D\gamma\delta, \quad c = \beta^2 - D\delta^2 \tag{3}\]
und man findet, wegen (2), dass:
\[a = -2c; \tag{4}\]
im Falle \(D = p\) ist \(b\) ungerade, \(c\) ungerade und:
\[c = \beta^2 - D\delta^2 \equiv \beta^2 + \delta^2 \equiv 1 \text{ \emph{mod.} } 4\]
im Falle \(D = 2p\) ist \(b\) gerade, \(c\) ungerade und:
\[c \equiv \beta^2 + 2\delta^2 \equiv 1 \text{ oder } \equiv 3 \text{ \emph{mod.} } 8.\]

Da nun \(D = b^2 - ac\), so folgt aus (4):
\[D = b^2 + 2c^2.\]
Hieraus sieht man, dass \(b\), \(c\) eine von den im Theoreme gemeinten Darstellungen \(\varphi\), \(\psi\) ist, und dass, da ausser der Darstellung \(\varphi\), \(\psi\) nur noch die Darstellung \(-\varphi\), \(\psi\) existirt: \(b = \pm\varphi\), \(c = \psi\).

Es ist also die Form \((1, 0, -D)\) stets einer von den Formen:
\[(-2\psi, \varphi, \psi), \quad (-2\psi, -\varphi, \psi) \text{ äquivalent},\]
woraus, wegen der Aequivalenz beider, die Richtigkeit des Satzes folgt.

II. Ist \(D = p\) oder \(= 2p\) und \(p\) eine Primzahl \(8n + 7\), und bezeichnet man mit \(\varphi\), \(\psi\) irgend eine von den unendlich vielen Darstellungen der Zahl \(D\) in der Form:
\[D = \varphi^2 - 2\psi^2, \text{ in welchen: } \psi \equiv 1 \text{ \emph{mod.} } 4 \text{ wenn } D = p,\]
\(\psi \equiv 1\) oder \(\equiv 3 \text{ \emph{mod.} } 8\) wenn \(D = 2p\), so ist die Form \((2\psi, \varphi, \psi)\) stets äquivalent der Form \((1, 0, -D)\).

\Sp{Beweis}. Hier ist nach derselben Quelle, welche wir im Beweise von I. angeführt, die Zahl \(+2\) stets darstellbar in der Form:
\[+2 = s^2 - Dt^2.\]

\NFolio{Z13}{261}Die Form \((Dt, s, t)\) hat den Determinanten 2 und ist, der Theorie der quadratischen Formen gemäss, äquivalent der Form \((1, 0, -2)\).

Bezeichnen wir nun eine Substitution, durch welche letztere Form in erstere übergeht, mit \(\begin{vmatrix} \alpha & \gamma \\ \beta & \delta \end{vmatrix}\), so findet man, ähnlich wie in dem Beweise von I., dass die Form \((1, 0, -D)\) durch die Substitution \(\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}\) in eine Form \((a, b, c)\) übergeht, in welcher: \(a = 2c\), und wo ausserdem \(c\) den Congruenzbedingungen von \(\psi\) genügt.

Da nun: \(D = bb - 2cc\), so folgt hieraus zunächst, dass es eine Darstellung \(b = \varphi_0\), \(c = \psi_0\) der Zahl \(D\) in der Form: \(D = \varphi\varphi - 2\psi\psi\) giebt, so dass die Formen \((1, 0, -D)\) und \((2\psi_0, \varphi_0, \psi_0)\) äquivalent sind.

Die übrigen Darstellungen \(\varphi\), \(\psi\) gehen aber, wie man aus der Theorie der quadratischen Formen des Determinanten 2 sieht, aus einer \(\varphi_0\) \(\psi_0\) vermittelst der Formeln: \(\varphi = \pm\varphi_0 u + 2v\psi_0\), \(\psi = \psi_0 u \pm \varphi_0 v\) (1) hervor, in welchen \(u\), \(v\) eine Lösung der Gleichung:
\[u^2 - 2v^2 = 1\]
bedeutet, bei welcher \(u\) positiv ist.

Die Zahlen \(u\), \(v\) sind ihrerseits in den Formen enthalten:
\[u = \omega^2 + 2\eta^2, \quad v = 2\omega\eta,\]
wo unter \(\omega\), \(\eta\) eine Lösung einer der beiden Gleichungen:
\[\omega^2 - 2\eta^2 = 1, \quad \omega^2 - 2\eta^2 = -1\]
zu denken ist.

Man überzeugt sich nun leicht, dass die Form \((1, 0, -D)\) durch die Substitution\hfil\break \(\begin{vmatrix} \pm\alpha\omega + 2\beta\eta, & \pm\alpha\eta + \beta\omega \\ \pm\gamma\omega + 2\delta\eta, & \pm\gamma\eta + \delta\omega \end{vmatrix}\) in \((2\psi, \varphi, \psi)\) übergeht, wenn das Zeichen \(\pm\) in derselben mit dem Zeichen \(\pm\) in den Formeln (1) übereinstimmend genommen wird.

Berlin, im April 1868.

\Right{\textsc{Georg Cantor}.}
\selectlanguage{german}\frenchspacing
\UnitStart{Z14a}{1}{1869a. Die einfachen Zahlensysteme}{1}
\Source{Zeitschrift für Mathematik und Physik 14 (1869), pp. 121–128}
\NFolio{Z14a}{121}\Center{V.}
\ChapTitle{Ueber die einfachen Zahlensysteme.}
\Center{Von}
\Center{Dr. \textsc{Georg Cantor}}
\Center{in Berlin.}
§. 1. Das Problem, bei einem beliebig gegebenen Systeme
\[a, a', a'', \ldots\]
von positiven ganzen Zahlen zu bestimmen, wie oft sich eine Zahl \(n\) aus den Gliedern jenes Systemes durch Addition zusammensetzen lässt, ist durch \Name{Euler} (\emph{Introductio}, Abschnitt: \emph{De partitione numerorum}) gleichsam des zahlentheoretischen Charakters entkleidet und als ein analytisches aufgefasst worden, bei welchem es sich darum handelt, ein unendliches Product in eine Potenzreihe zu verwandeln.

Jenes Zahlensystem kann so beschaffen sein, dass alle Glieder desselben von einander verschieden sind, es können aber auch darin mehrere Glieder, selbst in unendlicher Anzahl, einander gleich sein. Wir können uns daher das System so gegeben denken, dass die verschiedenen Glieder desselben der Grösse nach geordnet:
\[a, b, c, d, \ldots \tag{1)}\]
sind, und dass sie entsprechend in den Anzahlen:
\[\bar{a}, \bar{b}, \bar{c}, \bar{d}, \ldots \tag{2)}\]
vorkommen, wo
\[\bar{a}, \bar{b}, \bar{c}, \bar{d}, \ldots\]
nicht bestimmte ganze Zahlen zu sein brauchen, sondern ausserdem noch das unendliche Vorkommen der entsprechenden Zahlen in 1) angeben können.

Man sagt nun: \Sp{eine Zahl} \(n\) \Sp{wird in dem gegebenen Systeme dargestellt}, wenn man \(n\) auf die Weise
\[n = \alpha a + \beta b + \gamma c + \ldots\]
erhalten kann, wo \(\alpha\) die Werthe:
\[0, 1, 2, \ldots \bar{a}\] \NFolio{Z14a}{122}und allgemein die Zahl \(\lambda\), welche ein beliebiges Glied \(l\) der Reihe 1) multiplicirt die Werthe:
\[0, 1, 2, \ldots \bar{l}\]
annehmen darf.

Um die Anzahl der verschiedenen Darstellungen einer Zahl \(n\) in dem gegebenen Systeme zu finden, hat man nun nach \Name{Euler} das Product:
\[(1 + x^{a} + x^{2a} + \ldots + x^{\bar{a}a})(1 + x^{b} + x^{2b} + \ldots + x^{\bar{b}b}) \ldots\]
in eine Potenzreihe:
\[1 + C_1 x^1 + C_2 x^2 + C_3 x^3 + \ldots\]
umzuwandeln. Die Zahl \(C_n\) stellt alsdann die gesuchte Anzahl vor, wie oft die Zahl \(n\) in dem gegebenen Systeme dargestellt werden kann.

Wir wollen dieses \Name{Euler}'sche Partitionsproblem umkehren, indem wir fragen, welche Beschaffenheit das System haben muss, wenn die Zahlen \(C_1\), \(C_2\), \(C_3\), \(\ldots\) gegeben sind und wollen hier zunächst den einfachsten Fall nehmen, wo \(C_1\), \(C_2\), \(C_3\), \(\ldots\) alle gleich 1 sind. Demnach würde die Frage, welche wir hier behandeln, diese sein: Welches ist die Beschaffenheit eines Zahlensystemes, in welchem sich jede Zahl und jede nur auf eine einzige Weise darstellen lässt?

Die Zahlensysteme, welche die letzte Eigenschaft haben, verdienen vor allen übrigen ausgezeichnet zu werden; wir wollen sie \Sp{einfache Zahlensysteme} nennen. Unsere Aufgabe ist also keine andere, als zu bestimmen, welches die sämmtlichen einfachen Zahlensysteme sind; sie scheint mir deshalb nicht ohne Interesse, weil das verbreitetste aller Zahlensysteme, das dekadische, bei welchem die Reihen 1) und 2) diese sind:
\[1, 10, 100, 1000, 10000, \ldots \tag{1')}\]
\[9, 9, 9, 9, 9, \ldots, \tag{2')}\]
nebst sämmtlichen analogen, nämlich denjenigen, in welchen die Grundzahl nicht 10, sondern irgend eine andere Zahl ist, nur ganz specielle Fälle der allgemeinen einfachen Zahlensysteme bilden.

§. 2. Die Reihe 1), §. 1, besteht, um es zu wiederholen, aus den verschiedenen Zahlen des Systemes, ihrer Grösse nach geordnet, die Reihe 2), §. 1, aus den Anzahlen, wie oft die entsprechenden Zahlen in dem Systeme vorkommen. Soll das System ein einfaches sein, so muss man haben:
\[(1 + x^{a} + x^{2a} + \ldots + x^{\bar{a}a})(1 + x^{b} + x^{2b} + \ldots + x^{\bar{b}b}) \ldots = 1 + x + x^2 + \ldots,\]
oder anders:
\[\frac{1 - x^{a(\bar{a}+1)}}{1 - x^{a}} \cdot \frac{1 - x^{b(\bar{b}+1)}}{1 - x^{b}} \ldots = \frac{1}{1 - x}. \tag{1)}\]
Da alle Zahlen, also auch die Einheit, sich im Systeme darstellen lassen, so muss die kleinste Zahl der Reihe 1), §. 1, die wir \(a\) genannt haben, die Einheit selbst sein.

\NFolio{Z14a}{123}Man hat alsdann:
\[(1 - x^{\bar{a}+1})(1 + x^{b} + \ldots)(1 + x^{c} + \ldots) \ldots = 1.\]
Bedenkt man, dass \(b\), \(c\), \(\ldots\) grösser als die Einheit sind, und dass \(b < c < d \ldots\), so sieht man, dass sich diese Gleichung weder mit der Annahme \(\bar{a} + 1 > b\), noch mit der Annahme \(\bar{a} + 1 < b\) verträgt; es muss also \(\bar{a} + 1 = b\) sein. Wir sehen hieraus, \Sp{dass in einem einfachen Systeme die Einheit so oft vorkommt, als die um 1 verminderte nächstgrössere Zahl beträgt.}

Durch Einführung dieses Resultates in 1) erhält man:
\[(1 - x^{b(\bar{b}+1)})(1 + x^{c} + \ldots)(1 + x^{d} + \ldots) \ldots = 1.\]
Diese Gleichung ist wiederum nur mit der Annahme:
\[b(\bar{b} + 1) = c\]
verträglich, d. h.: \Sp{in einem einfachen Zahlensysteme ist die drittgrösste Zahl theilbar durch die zweitgrösste und der Quotient aus der letzteren in die erstere um eins vermindert giebt die Anzahl, wie oft die zweitgrösste Zahl im Systeme vorkommt.}

Setzen wir \(\frac{c}{b} = b'\), so ist:
\[c = bb', \quad b = b' - 1,\text{\Sic{c287}}\]
und man hat nun die neue Gleichung:
\[(1 - x^{c(\bar{c}+1)})(1 + x^{d} + \ldots)(1 + x^{e} + \ldots) \ldots = 1,\]
aus welcher man ähnlich wie oben die Gleichung:
\[c(\bar{c} + 1) = d\]
erschliesst.

Indem man diese Schlüsse wiederholt, erkennt man ganz allgemein, dass bei einem einfachen Systeme jede Zahl \(k\) der Reihe 1), §. 1, in der nächstgrösseren ohne Rest aufgeht und dass der entsprechende Quotient um 1 vermindert die Anzahl \(\bar{k}\) giebt, wie oft die Zahl \(k\) im Systeme vorkommt.

Die Reihen 1) und 2) von §. 1 haben also bei einem einfachen Systeme die Gestalten:
\[1, b, bb', bb'b'', bb'b''b''', \ldots \tag{2)}\]
\[b - 1, b' - 1, b'' - 1, b''' - 1, b'''' - 1,\text{\Sic{c288}} \tag{3)}\]
wo:
\[b, b', b'', b''', \ldots \tag{4)}\]
eine unendliche Reihe ganzer, von der Einheit verschiedener Zahlen ist. Es ist aber auch umgekehrt jedes Zahlensystem, wie das durch die Reihen 2), 3) definirte, ein einfaches; denn man hat:
\NFolio{Z14a}{124}\[\begin{aligned} &(1 + x + \ldots + x^{b-1})(1 + x^{b} + \ldots + x^{(b'-1)b}) \ldots \\ &= \frac{1 - x^{b}}{1 - x} \cdot \frac{1 - x^{bb'}}{1 - x^{b}} \cdot \frac{1 - x^{bb'b''}}{1 - x^{bb'}} \ldots = \frac{1}{1 - x}, \end{aligned}\]
also:
\[C_n = 1.\]
Wir erhalten demnach das Resultat: \Sp{die einfachen Zahlensysteme sind diejenigen, bei denen jede Zahl} \(k\) \Sp{in der nächstgrösseren} \(l\) \Sp{ohne Rest aufgeht und} \(k\) \Sp{so oft vorkommt als} \(\frac{l}{k} - 1\) \Sp{beträgt.}

§. 3. Die einfachen Zahlensysteme haben eine weitergehende Bedeutung. Führt man ausser den ganzen Zahlen des Systemes noch die Brüche:
\[\frac{1}{b}, \frac{1}{bb'}, \frac{1}{bb'b''}, \ldots \tag{1)}\]
und zwar entsprechend in den Anzahlen:
\[b - 1, \quad b' - 1, \quad b'' - 1, \ldots \tag{2)}\]
ein, so kann man in dem also erweiterten Zahlensysteme sämmtliche Zahlengrössen und jede nur auf eine einzige Weise durch Addition unendlich vieler Glieder des Systemes erhalten; d. h. wenn \(A\) eine beliebig gegebene Zahlengrösse ist, so hat man stets nur auf eine einzige Weise die Gleichung:
\[A = \alpha + \beta b + \gamma bb' + \delta bb'b'' + \ldots + \frac{\lambda}{b} + \frac{\mu}{bb'} + \frac{\nu}{bb'b''} + \ldots,\]
in welcher die Reihe auf der rechten Seite unendlich ist und die Zahlen \(\alpha\), \(\lambda\) die Werthe \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots b - 1\), die Zahlen \(\beta\), \(\mu\) die Werthe \(0, 1, 2 \ldots b' - 1\), die Zahlen \(\gamma\), \(\nu\) die Werthe \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots b'' - 1\) annehmen dürfen. Der ganzzahlige Theil:
\[A_0 = \alpha + \beta b + \gamma bb' + \ldots\]
ist bestimmt durch die Bedingungen:
\[A > A_0; \quad A \leqq A_0 + 1,\]
die Zahl \(\lambda\) durch die Bedingungen:
\[(A - A_0) b > \lambda, \quad (A - A_0) b \leqq \lambda + 1,\]
die Zahl \(\mu\) durch die Bedingungen:
\[(A - A_0) bb' - \lambda b' > \mu, \quad (A - A_0) bb' - \lambda b' \leqq \mu + 1\]
u. s. w.

§. 4. Wenn ein einfaches Zahlensystem die Beschaffenheit hat, dass bei beliebig gedachter Zahl \(q\) in der Reihe
\[1, b, bb', bb'b'', \ldots\]
von einem gewissen Gliede an, alle durch \(q\) theilbar sind, so lässt sich über die Darstellbarkeit eines rationalen Bruches \(\frac{p}{q}\) das folgende Theorem aussagen:

\Sp{Theorem}: Ist
\[A = \frac{p}{q}\] \NFolio{Z14a}{125}und
\[A = A_0 + \frac{\lambda}{b} + \frac{\mu}{bb'} + \ldots,\]
so hat die Zahlenreihe:
\[\lambda, \mu \ldots\]
die Beschaffenheit, dass von einem gewissen Gliede an sämmtliche Glieder die höchsten ihnen zustehenden Werthe haben.

\Sp{Beweis}: Man bezeichne \(\mu\) mit \(\lambda'\), \(\nu\) mit \(\lambda''\) u. s. w. und setze:
\[A_0 + \frac{\lambda}{b} + \frac{\lambda'}{bb'} + \ldots + \frac{\lambda^{(\varrho)}}{bb' \ldots b^{(\varrho)}} = \frac{m^{(\varrho)}}{n^{(\varrho)}},\]
wo:
\[n^{(\varrho)} = bb' \ldots b^{(\varrho)}.\]
Dann ist einmal:
\[\frac{p}{q} - \frac{m^{(\varrho)}}{n^{(\varrho)}} > 0,\]
andererseits:
\[\frac{p}{q} - \frac{m^{(\varrho)}}{n^{(\varrho)}} \leqq \frac{b^{(\varrho+1)} - 1}{bb' \ldots b^{(\varrho+1)}} + \frac{b^{(\varrho+2)} - 1}{bb' \ldots b^{(\varrho+2)}} + \ldots\]
Das ist:
\[\frac{p}{q} - \frac{m^{(\varrho)}}{n^{(\varrho)}} \leqq \frac{1}{n^{(\varrho)}}.\]
Wir haben also:
\[pn^{(\varrho)} - qm^{(\varrho)} > 0; \quad pn^{(\varrho)} - qm^{(\varrho)} \leqq q.\]
Sei nun \(n^{(s)}\) das erste Glied der Reihe
\[1, b, bb', \ldots\]
welches durch die Zahl \(q\) theilbar ist; dann ist
\[z = pn^{(s)} - qm^{(s)}\]
eine durch \(q\) theilbare ganze Zahl, die nach dem soeben Gezeigten in den Grenzen liegt:
\[z > 0; \quad z \leqq q;\]
es ist folglich:
\[z = q,\]
mithin:
\[\frac{p}{q} = \frac{m^{(s)}}{n^{(s)}} + \frac{1}{n^{(s)}},\]
oder auch:
\[A = A_0 + \frac{\lambda}{b} + \ldots + \frac{\lambda^{(s)}}{bb' \ldots b^{(s)}} + \frac{b^{(s+1)} - 1}{bb' \ldots b^{(s+1)}} + \frac{b^{(s+2)} - 1}{bb' \ldots b^{(s+2)}} + \ldots,\]
wie zu beweisen war.

\Sp{Corollar: Hat bei einer Zahl}
\[A = A_0 + \frac{\lambda}{b} + \frac{\mu}{bb'} + \ldots\]
\Sp{die Reihe} \(\lambda\), \(\mu\), \(\ldots\) \Sp{nicht die Beschaffenheit, welche in dem bewiesenen \NFolio{Z14a}{126}Theoreme für eine rationale Zahl} \(\frac{p}{q}\) \Sp{gefordert ist, so ist die Zahl} \(A\) \Sp{eine Irrationalzahl.}

Hierher gehört die Grundzahl des natürlichen Logarithmensystemes:
\[e = 2 + \frac{1}{2} + \frac{1}{2.3} + \frac{1}{2.3.4} + \ldots\]

§. 5. Von den einfachen Zahlensystemen wollen wir noch diejenigen berücksichtigen, bei denen die Reihe
\[b, b', b'' \ldots\]
von einem Glied \(b^{(\varrho)}\) an periodisch ist.

Sei \(\tau\) die Grösse der Periode, deren Glieder wir mit
\[c, c', \ldots c^{(\tau-1)}\]
bezeichnen wollen, so dass
\[b^{(\varrho+\tau'+h\tau)} = c^{(\tau')}, \tag{1)}\]
wo \(\tau'\) die Zahlenwerthe \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots \tau - 1\) annehmen kann und \(h\) eine beliebige positive ganze Zahl oder die Null ist.

Wird ferner:
\[bb' \ldots b^{(k)} = n^{(k)}\]
gesetzt und unter den dreien
\[b^{(-1)}, c^{(-1)}, n^{(-1)}\]
die positive Einheit verstanden, so hat man, wenn gesetzt wird:
\[n^{(\varrho-1)} = M, \quad cc' \ldots c^{(\tau-1)} = N, \tag{2)}\]
die Gleichung:
\[n^{(\varrho-1+\tau'+h\tau)} = MN^{h} cc' \ldots c^{(\tau'-1)}. \tag{3)}\]
Es besteht hier das folgende

\Sp{Theorem: Ist in dem einfachen Zahlensysteme dieses Paragraphen eine Zahl}
\[\frac{\beta}{b} + \frac{\beta'}{bb'} + \ldots\]
\Sp{dargestellt, in welcher die Zahlenreihe} \(\beta\), \(\beta'\), \(\ldots\) \Sp{von einem Gliede an periodisch ist, so ist diese Zahl eine rationale Zahl, und umgekehrt, wird ein ächter rationaler Bruch} \(\frac{p}{q}\) \Sp{in dem Systeme dargestellt durch die Gleichung:}
\[\frac{p}{q} = \frac{\beta}{b} + \frac{\beta'}{bb'} + \ldots,\]
\Sp{so ist die Reihe} \(\beta\), \(\beta'\), \(\ldots\) \Sp{von einem bestimmten Gliede an periodisch.}

\Sp{Beweis}: Den ersten Theil des Satzes zu beweisen hat keine Schwierigkeit, weil sich die gegebene Reihe auf eine endliche Anzahl geometrischer Reihen zurückführen lässt und damit eine rationale Zahl stets zur \NFolio{Z14a}{127}Summe hat. Anders mit dem zweiten Theile, welcher die vollständige Umkehrung des ersten ist.

Wir denken uns den Bruch \(\frac{p}{q}\) in der irreductibeln Form gegeben, darin \(p\) und \(q\) ohne gemeinschaftlichen Theiler sind und bezeichnen die ganze Zahl:
\[\beta^{(k)} + \beta^{(k-1)} b^{(k)} + \ldots + \beta bb' \ldots b^{(k)}\text{\Sic{c289}}\]
mit \(m^{(k)}\), so dass
\[\frac{p}{q} = \frac{m^{(k)}}{n^{(k)}} + \frac{\beta^{(k+1)}}{n^{(k+1)}} + \ldots\]
Dann ist:
\[\frac{p}{q} - \frac{m^{(k)}}{n^{(k)}} > 0, \quad \frac{p}{q} - \frac{m^{(k)}}{n^{(k)}} \leqq \frac{1}{n^{(k)}}.\]
Führen wir daher eine Zahlenreihe
\[\delta, \delta', \delta'' \ldots\]
durch die Gleichung:
\[\delta^{(k+1)} = pn^{(k)} - qm^{(k)} \tag{4)}\]
ein, so besteht dieselbe aus lauter positiven ganzen Zahlen, die sämmtlich kleiner sind als \(q + 1\). Diese Reihe der \(\delta\) steht mit der Reihe der \(\beta\) in einer solchen Verbindung, dass wenn die eine periodisch ist, es auch die andere ist, wegen der Periodicität der Reihe der \(b\).

Man hat nämlich:
\[\frac{b^{(k+1)} \delta^{(k+1)}}{q} = \beta^{(+1)} + \frac{\beta^{(k+2)}}{b^{(k+2)}} + \ldots\text{\Sic{c290}} \tag{5)}\]
und daraus:
\[\frac{b^{(k+1)} \delta^{(k+1)}}{q} > \beta^{(k+1)}, \quad \frac{b^{(k+1)} \delta^{(k+1)}}{q} \leqq \beta^{(k+1)} + 1. \tag{6)}\]
Durch die Gleichung 5) ist \(\delta^{(k+1)}\) eindeutig aus den \(\beta^{(k+1)}\), \(\beta^{(k+2)}\), \(\ldots\) bestimmt, durch die Ungleichheiten 6) hängt die ganze Zahl \(\beta^{(k+1)}\) eindeutig von \(\delta^{(k+1)}\) ab.

Wir haben also nur die Periodicität (von einem gewissen Gliede an) der Reihe:
\[\delta, \delta', \delta'', \ldots\]
nachzuweisen. Man hat, wenn \(k = \varrho - 1 + \tau' + h\tau\):
\[\delta^{(k+1)} = pMN^{h} cc' \ldots c^{(\tau'-1)} - qm^{(k)}.\]

Sei \(s\) der grösste gemeinschaftliche Theiler von \(q\) und \(M\), und es sei \(q = sr\); sei \(r = r'r''\), wo \(r''\) alle Primfactoren von \(r\) enthält, die auch in \(N\) vorkommen, so dass \(r'\) relativ prim zu \(N\) und zu \(r''\) ist.

Man verstehe ferner unter \(\vartheta\) die kleinste Zahl, für welche
\[N^{\vartheta} \equiv 1, \text{ \emph{mod} } r'\]
und unter \(\pi\) die kleinste Zahl, für welche
\[N^{\pi} \equiv 0, \text{ \emph{mod} } r'';\] \NFolio{Z14a}{128}dann ist in Bezug auf beide Moduln \(r'\) und \(r''\):
\[N^{\pi+\vartheta'+g\vartheta} \equiv N^{\pi+\vartheta'},\]
wo \(\vartheta'\) die Bedeutung einer der Zahlen \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots \vartheta - 1\) hat und \(g\) eine beliebige ganze positive Zahl ist. Da \(r'\) und \(r''\) relativ prim zu einander sind, so hat die letzte Congruenz auch für den Modul \(r\) Giltigkeit; es ist:
\[N^{\pi+\vartheta'+g\vartheta} \equiv N^{\pi+\vartheta'}, \text{ \emph{mod} } r.\]
Hieraus geht zunächst die Congruenz hervor:
\[\delta^{(\varrho+\pi\tau+\tau'+\vartheta'\tau+g\vartheta\tau)} \equiv \delta^{(\varrho+\pi\tau+\tau'+\vartheta'\tau)}, \text{ \emph{mod} } q. \tag{7)}\]
Die Zahlen \(\delta\) sind, wie wir gesehen haben, alle \(> 0\) und \(< q + 1\); sie können daher unter einander nur in dem Falle congruent in Bezug auf \(q\) sein, wenn sie einander gleich sind. Man hat also, wenn
\[\varrho + \pi\tau = \Omega, \quad \tau' + \vartheta'\tau = \Theta', \quad \tau\vartheta = \Theta\]
gesetzt wird:
\[\delta^{(\Omega+\Theta'+g\Theta)} = \delta^{(\Omega+\Theta')}. \tag{8)}\]
Berücksichtigt man die Werthreihe der \(\tau'\) und die der \(\vartheta'\), so findet man, dass die Werthreihe der \(\Theta'\)
\[0, 1, 2, \ldots \Theta - 1\]
ist. Die Gleichung 8) zeigt uns also, dass die Reihe der \(\delta\) vom Gliede \(\delta^{(\Omega)}\) an periodisch mit der Periode \(\Theta = \tau\vartheta\) ist. Einer frühern Bemerkung zufolge ist nun auch die Reihe der \(\beta\) vom Gliede \(\beta^{(\Omega)}\) an periodisch, und zwar mit derselben Periode \(\Theta\), weil \(\Theta\) theilbar ist durch \(\tau\).

Das dekadische Zahlensystem ist derjenige Fall der in diesem Paragraphen behandelten Systeme, in welchem
\[\varrho = 0, \quad \tau = 1, \quad c = 10.\]

\selectlanguage{german}\frenchspacing
\UnitStart{Z14b}{1}{1869b. Zerlegung in unendliche Producte}{1}
\Source{Zeitschrift für Mathematik und Physik 14 (1869), pp. 152–158}
\NFolio{Z14b}{152}\ChapTitle{VI. Zwei Sätze über eine gewisse Zerlegung der Zahlen in unendliche Producte.}
In \Name{Euler}'s „\emph{Introductio in analysin infinitorum}“, im Abschnitte „\emph{De partitione numerorum}“ findet sich, §. 328, das Product:
\[(1 + x)(1 + x^2) \ldots (1 + x^2)^{\lambda} \ldots,\text{\Sic{c292}}\]
dessen Werth daselbst, für \(x < 1\), gleich \(\frac{1}{1 - x}\) gefunden wird.

\Name{Euler} benutzt diese Gleichung nur dazu, die Zerlegung der ganzen Zahlen in die Summanden \(1,\penalty300  2,\penalty300  4,\penalty300  16,\penalty300  \ldots 2^{\lambda},\penalty300  \ldots\)\Sic{c291} nachzuweisen.

Es ruht aber auf dieser Gleichung eine bemerkenswerthe Darstellungsweise von Zahlengrössen in der Form unendlicher Producte, welche von zahlentheoretischem Interesse ist, in vieler Hinsicht der Darstellung der Zahlen als einfache Kettenbrüche:
\[1 + \frac{1}{a + \frac{1}{b + \ldots}}\] \NFolio{Z14b}{153}gegenüber gestellt werden kann, mit ihr sogar einige Anknüpfungspunkte gemein hat und vor allen Dingen, \Sp{wie bei den Kettenbrüchen, auf alle Zahlengrössen sich bezieht und für jede bestimmte Zahlengrösse eine einzige, bestimmte ist.}

Dies ist die Darstellung der Zahlengrössen \(A > 1\) in der Form:
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right)\left(1 + \frac{1}{c}\right) \ldots,\]
wo \(a\), \(b\), \(c\), \(\ldots\) ganze Zahlen sind, die unter einander den Grössenbedingungen unterworfen sind:
\[b \geqq aa, \quad c \geqq bb, \quad d \geqq cc. \ldots\]

Es mag hier genügen, die wesentlichsten Gesetze dieser Darstellungen in den beiden folgenden Theoremen zu geben.

\Sp{Theorem} I. \Sp{Man kann eine jede Zahlengrösse} \(A > 1\) \Sp{und zwar nur auf eine einzige Weise darstellen als Product:}
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right)\left(1 + \frac{1}{c}\right) \ldots,\]
\Sp{wo} \(a\), \(b\), \(c\), \(\ldots\) \Sp{ganze Zahlen sind, so beschaffen, dass:}
\[b \geqq aa, \quad c \geqq bb, \quad d \geqq cc. \ldots\]

\Sp{Beweis}. Wir wollen zuerst zeigen, dass, wenn die gegebene Zahlengrösse \(A\) in jener Form darstellbar, sie es nur auf eine Weise ist.

Aus
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots\]
ergiebt sich zunächst:
\[A > 1 + \frac{1}{a};\]
dann aber, da
\[b \geqq aa, \quad c \geqq a^4, \quad d \geqq a^8 \ldots,\]
ist auch:
\[A \leqq \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{aa}\right) \ldots \left(1 + \frac{1}{a^{2\lambda}}\right) \ldots\text{\Sic{c293}}\]
d. i. (nach \Name{Euler}):
\[A \leqq 1 + \frac{1}{a - 1}.\]

Man hat also:
\[a + 1 > \frac{A}{A - 1}, \quad a \leqq \frac{A}{A - 1}.\]

Diesen beiden Bedingungen genügt aber nur eine ganze Zahl \(a\); man hat, wenn unter \(E(x)\) die grösste in \(x\) enthaltene ganze Zahl verstanden wird:
\[a = E\left(\frac{A}{A - 1}\right).\]
Wird nun:
\NFolio{Z14b}{154}\[\frac{Aa}{a + 1} = B\]
gesetzt, so ergiebt sich aus \(B\), welche Grösse offenbar ebenfalls \(> 1\) ist, ebenso \(b\), nämlich:
\[b = E\left(\frac{B}{B - 1}\right),\]
und führt man allgemein
\[N = \frac{Mm}{m + 1} \tag{1)}\]
ein, so hat man die Gleichungen:
\[a = E\left(\frac{A}{A - 1}\right); \quad b = E\left(\frac{B}{B - 1}\right); \quad c = E\left(\frac{C}{C - 1}\right) \ldots \tag{2)}\]

Aus 1) und 2) folgt, dass die \(a\), \(b\), \(c\), \(\ldots\) ganz bestimmte, ohne Zweideutigkeit aus \(A\) sich ergebende ganze Zahlen sind.

Nun ist zu zeigen, dass, wenn bei gegebener Zahl \(A > 1\) die ganzen Zahlen \(a\), \(b\), \(c\), \(\ldots\) den Gleichungen 1) und 2) entsprechend bestimmt werden, sowohl:
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right)\left(1 + \frac{1}{c}\right) \ldots,\]
als auch:
\[b \geqq aa, \quad c \geqq bb, \quad d \geqq cc. \ldots\]

Wir wollen zunächst den letzten Punkt erledigen, weil der erste damit zusammenhängt.

Man hat:
\[b = E\left(\frac{B}{B - 1}\right) \text{ und } B = \frac{Aa}{A - 1};\text{\Sic{c294}}\]
daher:
\[b = E\left(\frac{Aa}{a[A - 1] - 1}\right).\]
Ferner
\[a = E\left(\frac{A}{A - 1}\right) = \frac{A}{A - 1} - \alpha,\]
wo \(\alpha\) eine positive Zahlengrösse, die kleiner als 1 ist.

Man findet daraus:
\[A = \frac{a + \alpha}{a + \alpha - 1}.\]

Setzt man diesen Werth in den letzten Ausdruck für \(b\) ein, so folgt:
\[b = E\left(\frac{a[a + \alpha]}{1 - \alpha}\right).\]

Hieraus sieht man unmittelbar, wegen der Bedeutung von \(\alpha\), dass:
\[b \geqq aa.\]
Ganz ebenso wird gezeigt, dass
\[c \geqq bb, \quad d \geqq cc. \ldots\]

\NFolio{Z14b}{155}Bemerkt man ausserdem, dass die ersten Zahlen der Reihe \(a\), \(b\), \(c\), \(\ldots\) nur so oft \(= 1\) sind, als die höchste in \(A\) enthaltene Potenz von 2 beträgt, so folgt aus dem soeben Bewiesenen, dass diese Zahlen von einer gewissen an sehr stark ins Unendliche zunehmen. --- Man setze nun, wenn \(n\) eine beliebige von 1 verschiedene Zahl jener Reihe und \(m\) die ihr voraufgehende ist:
\[\left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots \left(1 + \frac{1}{m}\right) = X,\]
dann ist:
\[A = XN.\]

Aus
\[n = E\left(\frac{N}{N - 1}\right)\]
folgt aber:
\[N > 1 + \frac{1}{n}, \quad N \leqq 1 + \frac{1}{n - 1};\]
daher
\[A > X, \quad A < X + \frac{A}{n - 1}.\]

Da nun \(n\) beliebig gross angenommen werden kann, so ist:
\[A = \lim X = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots\]

Hiermit ist der Satz in allen seinen Theilen bewiesen.

Ich will beispielsweise die Darstellungen einiger Quadratwurzeln in der Form unserer Producte anführen, welche bei gehöriger Induction ein einfaches Gesetz offenbaren, nach welchem die Zahlen \(a\), \(b\), \(c\), \(\ldots\) ins Unendliche wachsen. Man findet:
\[\sqrt{2} = \left(1 + \frac{1}{3}\right)\left(1 + \frac{1}{17}\right)\left(1 + \frac{1}{577}\right)\left(1 + \frac{1}{667967}\right) \ldots\text{\Sic{c295}} \tag{I.}\]

Man bemerkt, dass:
\[17 = 2.3^2 - 1, \quad 577 = 2.17^2 - 1, \quad 667967 = 2.577^2 - 1.\text{\Sic{c296}}\]
\[\sqrt{3} = \left(1 + \frac{1}{2}\right)\left(1 + \frac{1}{7}\right)\left(1 + \frac{1}{97}\right)\left(1 + \frac{1}{17617}\right) \ldots\text{\Sic{c297}} \tag{II.}\]
\[7 = 2.2^2 - 1, \quad 97 = 2.7^2 - 1, \quad 17617 = 2.97^2 - 1;\text{\Sic{c298}}\]
\[\sqrt{5} = 2\left(1 + \frac{1}{9}\right)\left(1 + \frac{1}{161}\right)\left(1 + \frac{1}{51841}\right)\left(1 + \frac{1}{5374978561}\right) \ldots \tag{III.}\]
\[161 = 2.9^2 - 1, \quad 51841 = 2.161^2 - 1, \quad 5374978561 = 2.51841^2 - 1;\]
\[\sqrt{15} = 2\left(1 + \frac{1}{2}\right)\left(1 + \frac{1}{4}\right)\left(1 + \frac{1}{31}\right)\left(1 + \frac{1}{1921}\right)\left(1 + \frac{1}{7380481}\right) \ldots \tag{IV.}\]
\[31 = 2.4^2 - 1, \quad 1921 = 2.31^2 - 1, \quad 7380481 = 2.1921^2 - 1.\]

In diesen vier Beispielen tritt also bei der Zahlenreihe:
\[a, b, c, d, \ldots\]
von einem bestimmten Gliede \(k\) an, das Gesetz hervor:
\[l = 2kk - 1, \quad m = 2ll - 1, \quad n = 2mm - 1 \ldots\]

\NFolio{Z14b}{156}\Sp{Theorem} II. \Sp{Ist} \(A\) \Sp{eine rationale Zahl} \(\frac{p}{q}\), \Sp{so hat die unter} I \Sp{nachgewiesene Entwickelung von} \(A\) \Sp{die specielle Form:}
\[\begin{gathered} A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right)\left(1 + \frac{1}{c}\right) \ldots \\ \left(1 + \frac{1}{i}\right)\left(1 + \frac{1}{k}\right)\left(1 + \frac{1}{kk}\right) \ldots \left(1 + \frac{1}{k^{2\lambda}}\right) \ldots \end{gathered}\text{\Sic{c299}}\]
\Sp{oder anders ausgedrückt: von einem bestimmten Gliede} \(k\) \Sp{an ist in der Reihe:} \(a\), \(b\), \(c\), \(d\), \(\ldots\) \Sp{einfach:}
\[l = kk, \quad m = ll, \quad n = mm.\]

\Sp{Beweis}. Seien \(p\), \(q\) relativ prim unter einander.

Man setze:
\[\left\{\begin{aligned} pa &= \delta p', & q(a + 1) &= \delta q'; \\ p'b &= \delta' p'', & q'(b + 1) &= \delta' q''; \\ p''c &= \delta'' p''', & q''(c + 1) &= \delta'' q'''; \\ &\ldots \end{aligned}\right. \tag{1)}\]
wo unter \(\delta\) der grösste gemeinschaftliche Theiler von \(pa\) und \(q(a + 1)\), unter \(\delta'\) der grösste gemeinschaftliche Theiler von \(p'b\) und \(q'(b + 1)\) u. s. w. zu denken ist.

Man hat alsdann:
\[A = \frac{p}{q}, \quad B = \frac{p'}{q'}, \quad C = \frac{p''}{q''} \ldots \tag{2)}\]

Aus 1) folgt:
\[\left\{\begin{aligned} \delta(p' - q') &= a(p - q) - q \\ \delta'(p'' - q'') &= b(p' - q') - q' \\ &\ldots \end{aligned}\right. \tag{3)}\]

Betrachten wir nun die Zahlenreihe:
\[p - q, \quad p' - q', \quad p'' - q'' \ldots \tag{4)}\]

Aus 2) geht, da \(A > 1\), \(B > 1\), \(C > 1\), \(\ldots\) hervor, dass alle Glieder derselben positive ganze Zahlen sind; aus 3) erkennt man, dass zwei benachbarte Glieder derselben relativ prim zu einander sind; denn würden beispielsweise \(p - q\), \(p' - q'\) einen gemeinschaftlichen Theiler haben, so wäre derselbe auch Theiler von \(q\) und \(p\). --- Ferner nehmen die Glieder unserer Reihe 4) bis zu einer gewissen Grenze ab; denn aus:
\[a = E\left(\frac{p}{p - q}\right)\]
folgt:
\[a \leqq \frac{p}{p - q},\]
daher mit Berücksichtigung der ersten Gleichung 3):
\[\delta(p' - q') \leqq p - q;\]
um so mehr:
\[p' - q' \leqq p - q.\] \NFolio{Z14b}{157}Ganz ähnlich erkennt man, dass:
\[p'' - q'' \leqq p' - q', \quad p''' - q''' \leqq p'' - q'' \text{ etc.}\]

Die nachgewiesene Grenze, bis zu welcher die Glieder der Reihe 4) abnehmen, kann aber keine andere sein, als die Einheit; denn wäre sie grösser als 1, so hätte man zwei gleiche, von 1 verschiedene, benachbarte Glieder der Reihe 4), von denen soeben gezeigt worden ist, dass sie relativ prim zu einander sind.

Man hat also für ein gewisses \(\lambda\):
\[p^{(\lambda)} - q^{(\lambda)} = p^{(\lambda+1)} - q^{(\lambda+1)} = \ldots = 1.\]

Setzt man:
\[p^{(\lambda)} = k,\]
so ist
\[q^{(\lambda)} = k - 1\]
und man hat:
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots \left(1 + \frac{1}{i}\right) K,\]
wo
\[K = \frac{p^{(\lambda)}}{q^{(\lambda)}} = \frac{k}{k - 1};\]
nach unserer Quelle hat man aber:
\[K = \left(1 + \frac{1}{k}\right)\left(1 + \frac{1}{k^2}\right) \ldots,\]
somit:
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots \left(1 + \frac{1}{i}\right)\left(1 + \frac{1}{k}\right)\left(1 + \frac{1}{k^2}\right) \ldots \left(1 + \frac{1}{k^{2\lambda}}\right) \ldots,\text{\Sic{c300}}\]
was zu beweisen war.

Nehmen wir als Beispiel die Zahl:
\[A = \frac{164511}{87880}.\]
Man hat:
\[\begin{gathered} a = E\left(\frac{164511}{76631}\right) = 2, \\ B = \frac{164511.2}{87880.3} = \frac{54837}{43940}, \quad b = E\left(\frac{54837}{10897}\right) = 5; \\ C = \frac{54837.5}{43940.6} = \frac{18279}{17576}, \quad c = E\left(\frac{18279}{703}\right) = 26; \\ D = \frac{18279.26}{17576.27} = \frac{677}{676}, \end{gathered}\]
daher:
\[\frac{164511}{87880} = \left(1 + \frac{1}{2}\right)\left(1 + \frac{1}{5}\right)\left(1 + \frac{1}{26}\right)\left(1 + \frac{1}{677}\right)\left(1 + \frac{1}{677^2}\right) \ldots\]

\Sp{Corollar. Hat man ein Product:}
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots,\] \NFolio{Z14b}{158}\Sp{in welchem} \(a\), \(b\), \(c\), \(\ldots\) \Sp{ganze Zahlen, und} \(b > aa\), \(c > bb\), \(d > cc \ldots\), \Sp{so ist} \(A\) \Sp{immer eine Irrationalzahl.}

Ich führe als Beispiel die Zahl an:
\[\left(1 - \frac{1}{a}\right)\left(1 - \frac{1}{aa}\right)\left(1 - \frac{1}{a^4}\right) \ldots \left(1 - \frac{1}{a^{2^{\lambda}}}\right) \ldots,\]
wo \(a\) eine beliebige ganze Zahl, ausser 1 sei. Der umgekehrte Werth dieser Zahl ist:
\[\left(1 + \frac{1}{a - 1}\right)\left(1 + \frac{1}{a^2 - 1}\right)\left(1 + \frac{1}{a^4 - 1}\right) \ldots \left(1 + \frac{1}{a^{2^{\lambda}} - 1}\right) \ldots\]
Man findet aber:
\[a^{2^{\lambda}} - 1 > (a^{2^{\lambda-1}} - 1)^2;\]
deshalb ist die letzte Zahl und mit ihr die ursprünglich gegebene eine Irrationalzahl.

\Sp{Berlin}.

\Right{Dr. \textsc{Georg Cantor}.}
\selectlanguage{latin}\frenchspacing
\UnitStart{H69}{1}{1869c. De transformatione formarum ternariarum}{1}
\Source{Habilitation thesis, Halle, defended on 23 April 1869, printed by Gustav Schade in Berlin}
\ChapTitle{DE TRANSFORMATIONE FORMARUM TERNARIARUM QUADRATICARUM.}
\Center{DISSERTATIO MATHEMATICA}
\Center{quam scripsit atque ex auctoritate amplissimi philosophorum ordinis in Academia Fridericiana Halensi cum Vitebergensi consociata ad veniam docendi rite impetrandam una cum sententiis controversis die XXIII. m. Aprilis a. MDCCCLXIX publice defendet}
\Center{\textbf{GEORGIUS CANTOR,} phil. dr.}
\Center{HALIS SAXONUM, TYPIS HENDELIIS.}
\ShortRule
\NFolio{H69}{1}Sicut omnino formarum quadraticarum cujusdam variabilium numeri ita maxime formarum ternariarum quadraticarum proprium est, ut binae formae, quarum determinans non evanescat, lineariter invicem in se transformari possint. Duabus igitur hujusmodi formis:
\[F(x, y, z) \text{ et } F_1(x_1, y_1, z_1)\]
datis, substitutionem:
\[x_1 = \pi x + \sigma y + \tau z, \quad y_1 = \pi' x + \sigma' y + \tau' z, \quad z_1 = \pi'' x + \sigma'' y + \tau'' z\]
adhibere possumus, in qua aequatio identica tenet locum:
\[F(x, y, z) = F_1(x_1, y_1, z_1).\]
Sed in theoria harum formarum id potissimum agendum est, ut substitutiones, quibus \(F_1\) in \(F\) transformatur, quaeque in \Sp{numero tripliciter infinito nobis occurrunt}, ad unam omnes enumerentur.

Sed quo simplicior res fiat, investigationem eo reducimus, ut binae formae aequales sint. Si enim \(A\) substitutio propria est, qua facta \(F_1\) in \(F\) mutatur, substitutioni cuivis \(S'\), qua \(F_1\) in \(F\) transformatur, certa quaedam \(S\) respondeat necesse est, qua \(F\) rursus in se transformetur, ita ut:
\[S' = A.S \text{ sit}\Fn{Sub \(A.S\) substitutionem ex \(A\) et \(S\) compositam intellectam volumus, ita quidem ut \(A\) sit substitutio prima, \(B\)\Sic{c066} secunda.}.\]

Quibus rebus constitutis id agitur, ut demonstremus, quomodo substitutiones \(S\), quibus forma \(F\) rursus in se transformari possit, pendeant ex tribus numeris arbitrario assumtis \(\lambda\), \(\mu\), \(\nu\). Quod propositum accuratius ita circumscribi potest:

\Sp{Sit forma data}:
\[F = axx + a'yy + a''zz + 2byz + 2b'zx + 2b''xy\]
\Sp{cujus determinans}:
\[D = abb + a'b'b' + a''b''b'' - aa'a'' - 2bb'b''\]
\Sp{non evanescit; substitutiones} \(S\), \Sp{quarum determinans} \(+1\) \Sp{valet, quibusque} \(F\) \Sp{in se rursus transformatur, rationaliter tribus numeris arbitrario} \NFolio{H69}{2}\Sp{assumtis} \(\lambda\), \(\mu\), \(\nu\) \Sp{ita obnoxiae sunt reddendae, ut primum quidem cujusque substitutionis} \(S\) \Sp{unum tantum numerorum systema} \(\lambda\), \(\mu\), \(\nu\) \Sp{proprium sit, deinde ut in expressionibus substitutionis elementorum, quae ex} \(\lambda\), \(\mu\), \(\nu\) \Sp{pendeant, numeri quoque} \(a\), \(a'\), \(a''\), \(b\), \(b'\), \(b''\) \Sp{rationaliter insint}.

Quam in quaestionem cum nuper in commentatione de aequationibus Diophanticis componenda versarer incidi; namque ad formas ternarias accuratius perspiciendas disquisitione hujusmodi algebraica opus erat; itaque rem diligenter sum perscrutatus et ad finem quondam adduxisse mihi videor. Quod cum jam alio modo in commentariorum Crellicorum volumine 47 ab \Name{Hermitio} in commentatione, quae inscribitur „Sur la théorie des formes quadratiques“ optime factum sit, tamen, quod res in formarum ternariarum theoria, sive algebram ipsam sive arithmeticam sublimiorem respicis, summi et principalis momenti esse videtur, si meam quoque sententiam exposuero, eo magis operae pretium erit, quo clarius et accuratius res ab alio alio modo tractata perspici atque intelligi solet. Sin autem extrema hac commentatione theorema aperuero, quod ad substitutiones \(S\) numerorum integrorum certi cujusdam generis formarum ternariarum spectat, hoc a re haud alienum erit.

\Head{\SecMark{H69-s1}{§ 1}§ 1.}
Nunc quidem ab eo initium capimus, ut formularum seriem deducamus ad substitutiones spectantes, quibus forma \(F\) traducitur in formam specialem:
\[4D(\eta\eta - \xi\zeta).\]
Talem substitutionem in hac forma:
\[x = \alpha\xi + 2\alpha'\eta + \alpha''\zeta, \quad y = \beta\xi + 2\beta'\eta + \beta''\zeta, \quad z = \gamma\xi + 2\gamma'\eta + \gamma''\zeta\]
adhibemus, et praeterea statuimus, ut valor determinantis hujus substitutionis \(= 4D\) sit, ita ut:
\[\sum \pm \alpha\beta'\gamma'' = 2D \text{ sit.} \tag{1}\]

His autem signis nobis uti liceat:
\[\left.\begin{aligned} &\gamma'\beta'' - \beta'\gamma'' = A, \quad \gamma\beta'' - \beta\gamma'' = 2A', \quad \gamma\beta' - \beta\gamma' = A'' \\ &\alpha'\gamma'' - \gamma'\alpha'' = B, \quad \alpha\gamma'' - \gamma\alpha'' = 2B', \quad \alpha\gamma' - \gamma\alpha' = B'' \\ &\beta'\alpha'' - \alpha'\beta'' = C, \quad \beta\alpha'' - \alpha\beta'' = 2C', \quad \beta\alpha' - \alpha\beta' = C'' \end{aligned}\right\} \tag{2}\]
ita ut:
\[\sum \pm AB'C'' = 2D^2 \tag{3}\]
et:
\[\left.\begin{aligned} &C'B'' - B'C'' = D\alpha, \quad CB'' - BC'' = 2D\alpha', \quad CB' - BC' = D\alpha'' \\ &A'C'' - C'A'' = D\beta, \quad AC'' - CA'' = 2D\beta', \quad AC' - CA' = D\beta'' \\ &B'A'' - A'B'' = D\gamma, \quad BA'' - AB'' = 2D\gamma', \quad BA' - AB' = D\gamma'' \end{aligned}\right\} \tag{4}\]
Ex aequatione identica:
\[F(x, y, z) = 4D(\eta\eta - \xi\xi)\text{\Sic{c067}}\]
proficiscuntur aequationes:
\NFolio{H69}{3}\[\begin{aligned} &\sum \frac{1}{2} \frac{\partial F}{\partial \alpha} \alpha = 0, \quad \sum \frac{1}{2} \frac{\partial F}{\partial \alpha'} \alpha' = D, \quad \sum \frac{1}{2} \frac{\partial F}{\partial \alpha''} \alpha'' = 0. \\ &\sum \frac{1}{2} \frac{\partial F}{\partial \alpha} \alpha' = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha'} \alpha = 0. \\ &\sum \frac{1}{2} \frac{\partial F}{\partial \alpha''} \alpha' = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha'} \alpha'' = 0. \\ &\sum \frac{1}{2} \frac{\partial F}{\partial \alpha} \alpha'' = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha''} \alpha = -2D. \end{aligned}\]
Ex aequatione prima et quarta sequitur:
\[\frac{1}{2} \frac{\partial F}{\partial \alpha} : \frac{1}{2} \frac{\partial F}{\partial \beta} : \frac{1}{2} \frac{\partial F}{\partial \gamma} = A'' : B'' : C''.\]
Ergo ita scribere possumus:
\[\frac{1}{2} \frac{\partial F}{\partial \alpha} = KA'', \quad \frac{1}{2} \frac{\partial F}{\partial \beta} = KB'', \quad \frac{1}{2} \frac{\partial F}{\partial \gamma} = KC''.\]
Ut autem quid \(K\) valeat exprimi possit, tres illae aequationes cum \(\alpha''\), \(\beta''\), \(\gamma''\) resp. sunt multiplicandae et tum addendae. Cum autem
\[\sum \frac{1}{2} \frac{\partial F}{\partial \alpha} \alpha'' = -2D \text{ et } \sum A''\alpha'' = -2D\]
sit, \(K\) unitatem positivam aequare necesse est.

Quo igitur modo nascuntur tres primae aequationes hujus formularum systematis:
\[\left.\begin{aligned} &\frac{1}{2} \frac{\partial F}{\partial \alpha} = A'', \quad \frac{1}{2} \frac{\partial F}{\partial \beta} = B'', \quad \frac{1}{2} \frac{\partial F}{\partial \gamma} = C'' \\ &\frac{1}{2} \frac{\partial F}{\partial \alpha'} = A', \quad \frac{1}{2} \frac{\partial F}{\partial \beta'} = B', \quad \frac{1}{2} \frac{\partial F}{\partial \gamma'} = C' \\ &\frac{1}{2} \frac{\partial F}{\partial \alpha''} = A, \quad \frac{1}{2} \frac{\partial F}{\partial \beta''} = B, \quad \frac{1}{2} \frac{\partial F}{\partial \gamma''} = C; \end{aligned}\right\} \tag{5}\]
reliquae simili modo deducendae sunt.

Vulgo sub forma ad \(F\) adjuncta haec intelligitur:
\[G(u, v, w) = duu + d'vv + d''wu + 2evw + 2e'wu + 2e''uv\text{\Sic{c068}}\]
in qua:
\[\begin{aligned} &d = bb - a'a'', \quad d' = b'b' - aa'', \quad d'' = b''b'' - aa' \\ &e = ab - b'b'', \quad e' = a'b' - bb'', \quad e'' = a''b'' - bb'. \end{aligned}\]
Conjuncta vero est cum forma ipsa \(F\) relationibus linearibus:
\[\frac{1}{2} \frac{\partial F}{\partial x} = u, \quad \frac{1}{2} \frac{\partial F}{\partial y} = v, \quad \frac{1}{2} \frac{\partial F}{\partial z} = w\]
ita ut:
\[G(u, v, w) = DF(x, y, z).\]
Sin autem aequationes:
\[x = \alpha\xi + 2\alpha'\eta + \alpha''\zeta, \quad y = \beta\xi + 2\beta'\eta + \beta''\zeta, \quad z = \gamma\xi + 2\gamma'\eta + \gamma''\xi\text{\Sic{c069}}\] \NFolio{H69}{4}pro \(\xi\), \(\eta\), \(\zeta\), formularum (2) et (5) ratione adhibita, solvuntur, hae consequuntur:
\[\begin{aligned} &2D\xi = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha''} x = \sum u\alpha'' \\ &2D\eta = -\sum \frac{1}{2} \frac{\partial F}{\partial \alpha'} x = -\sum u\alpha' \\ &2D\zeta = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha} x = \sum u\alpha. \end{aligned}\]
His vero ad aequationem:
\[G(u, v, w) = DF(x, y, z) = 4D^2(\eta\eta - \xi\zeta)\]
adhibitis, \Sp{sequitur identitas, quae nobis maximo usui est}:
\[G(u, v, w) = (\alpha'u + \beta'v + \gamma'w)^2 - (\alpha u + \beta v + \gamma w)(\alpha''u + \beta''v + \gamma''w). \tag{6}\]

Substitutione autem:
\[\begin{vmatrix} A & 2A' & A'' \\ B & 2B' & B'' \\ C & 2C' & C'' \end{vmatrix}\]
forma \(G\) in formam \(4D^2(\eta\eta - \xi\zeta)\) mutatur. Ergo secundum formularum systematum (5) et (6) analogiam, haec sine dispendio subscribere possumus:
\[\left.\begin{aligned} &\frac{1}{2} \frac{\partial G}{\partial A} = D\alpha'', \quad \frac{1}{2} \frac{\partial G}{\partial B} = D\beta'', \quad \frac{1}{2} \frac{\partial G}{\partial C} = D\gamma'' \\ &\frac{1}{2} \frac{\partial G}{\partial A'} = D\alpha', \quad \frac{1}{2} \frac{\partial G}{\partial B'} = D\beta', \quad \frac{1}{2} \frac{\partial G}{\partial C'} = D\gamma' \\ &\frac{1}{2} \frac{\partial G}{\partial A''} = D\alpha, \quad \frac{1}{2} \frac{\partial G}{\partial B''} = D\beta, \quad \frac{1}{2} \frac{\partial G}{\partial C''} = D\gamma \end{aligned}\right\} \tag{7}\]
\[DF(x, y, z) = (A'x + B'y + C'z)^2 - (Ax + By + Cz)(A''x + B''y + C''z) \tag{8}\]

\Head{\SecMark{H69-s2}{§ 2}§ 2.}
Superstruimus theorematum, quae sequuntur, demonstrationes hoc \Sp{lemmate}; si
\[\begin{vmatrix} \lambda & \mu & \nu \\ \lambda' & \mu' & \nu' \\ \lambda'' & \mu'' & \nu'' \end{vmatrix}\]
\Sp{substitutio est, cujus determinans} \(+1\) \Sp{valet et qua forma} \(\eta\eta - \xi\zeta\) \Sp{in se ipsam revertitur, hujus substitutionis numerorum systema} \(p\), \(q\), \(r\), \(s\) \Sp{aequationi} \(ps - qr = 1\) \Sp{sufficiens proprium est et praeter hoc nihil nisi contrarium} \(-p\), \(-q\), \(-r\), \(-s\), \Sp{ita ut}:
\[\begin{aligned} &\lambda = pp, \quad \mu = 2pq, \quad \nu = qq \\ &\lambda' = pr, \quad \mu' = ps + qr, \quad \nu' = qs \\ &\lambda'' = rr, \quad \mu'' = 2rs, \quad \nu'' = ss. \end{aligned}\]

\NFolio{H69}{5}\emph{Demonstratio.} Ex aequatione identica:
\[\eta\eta - \xi\zeta = (\lambda'\xi + \mu'\eta + \nu'\zeta)^2 - (\lambda\xi + \mu\eta + \nu\zeta)(\lambda''\xi + \mu''\eta + \nu''\zeta)\]
sequuntur relationes:
\[\lambda'\lambda' - \lambda\lambda'' = 0 \tag{1}\]
\[\nu'\nu' - \nu\nu'' = 0 \tag{2}\]
\[\lambda\nu'' + \nu\lambda'' - 2\lambda'\nu' = 1 \tag{3}\]
\[\lambda\mu'' + \mu\lambda'' - 2\lambda'\mu' = 0 \tag{4}\]
\[\mu\nu'' + \nu\mu'' - 2\mu'\nu' = 0 \tag{5}\]
\[\mu'\mu' - \mu\mu'' = 1 \tag{6}\]
Ex (1) et (2) sequitur, ut quatuor numeri \(p\), \(q\), \(r\), \(s\) exsistant, ita ut:
\[\lambda = pp, \quad \nu = qq, \quad \lambda'' = rr, \quad \nu'' = ss, \quad \lambda' = pr, \quad \nu' = qs.\]
Hi autem quatuor numeri cum propter (3) aequationi:
\[(ps - qr)^2 = 1\]
satisfaciant, justa signorum mutatione facta, ita determinari possunt, ut:
\[ps - qr = 1 \text{ sit.}\]
Ex (4) et (5) haec sequuntur:
\[\mu = 2\varepsilon pq, \quad \mu' = \varepsilon(ps + qr), \quad \nu' = 2\varepsilon rs.\text{\Sic{c070}}\]
Sed, aequationis \(\sum \pm \lambda\mu'\nu'' = 1\) ratione habita, \(\varepsilon = 1\) valere, apparet.

Praeter valores numerorum \(p\), \(q\), \(r\), \(s\) quos invenimus valores \(-p\), \(-q\), \(-r\), \(-s\) soli sufficiunt, quia:
\[p = \sqrt{\lambda}, \quad q = \sqrt{\nu}, \quad r = \sqrt{\lambda''}, \quad s = \sqrt{\nu''}\]
et praeterea:
\[p : r = \lambda : \lambda', \quad r : s = 2\lambda'' : \mu'', \quad s : q = \nu' : \nu \text{ est.}\]

\Head{\SecMark{H69-s3}{§ 3}§ 3.}
\emph{Theorema.} \Sp{Si}
\[\begin{vmatrix} \pi & \sigma & \tau \\ \pi' & \sigma' & \tau' \\ \pi'' & \sigma'' & \tau'' \end{vmatrix}\]
\Sp{substitutio} \(S\) \Sp{est, cuius determinans} \(+1\) \Sp{valet et qua forma} \(F\) \Sp{in se ipsam rursus transformatur, aequationi}:
\[tt - G(u, v, w) = 1\]
\Sp{sufficiens numerorum systema est} \(t\), \(u\), \(v\), \(w\) \Sp{et praeter hoc unum tantum idque contrarium} \(-t\), \(-u\), \(-v\), \(-w\) \Sp{ita ut}:
\NFolio{H69}{6}\[\begin{aligned} \pi &= -u \frac{\partial G}{\partial u} + 2t(vb' - wb'') + 2tt - 1 \\ \sigma &= -v \frac{\partial G}{\partial u} + 2t(vb - wa') \\ \tau &= -w \frac{\partial G}{\partial u} + 2t(va'' - wb) \\ \pi' &= -u \frac{\partial G}{\partial v} + 2t(wa - ub') \\ \sigma' &= -v \frac{\partial G}{\partial v} + 2t(wb'' - ub) + 2tt - 1 \\ \tau' &= -w \frac{\partial G}{\partial v} + 2t(wb' - ua'') \\ \pi'' &= -u \frac{\partial G}{\partial w} + 2t(ub'' - va) \\ \sigma'' &= -v \frac{\partial G}{\partial w} + 2t(ua' - vb'') \\ \tau'' &= -w \frac{\partial G}{\partial w} + 2t(ub - vb') + 2tt - 1. \end{aligned}\]

\emph{Demonstratio.} Sit
\[\begin{vmatrix} \pi & \sigma & \tau \\ \pi' & \sigma' & \tau' \\ \pi'' & \sigma'' & \tau'' \end{vmatrix}\]
data substitutio \(S\); \Sp{adjumenti} causa \Sp{quamlibet} substitutionem
\[\begin{vmatrix} \alpha & 2\alpha' & \alpha'' \\ \beta & 2\beta' & \beta'' \\ \gamma & 2\gamma' & \gamma'' \end{vmatrix}\]
qua forma \(F\) in \(4D(\eta\eta - \xi\zeta)\) transformatur, adhibemus, eique signum \(\varphi\) imponimus; inversae substitutioni quae ex \Go{de-H69-s1}{§ 1} hanc habet formam:
\[\begin{vmatrix} -\frac{A}{2D} & -\frac{B}{2D} & -\frac{C}{2D} \\ +\frac{A'}{2D} & +\frac{B'}{2D} & +\frac{C'}{2D} \\ -\frac{A''}{2D} & -\frac{B''}{2D} & -\frac{C''}{2D} \end{vmatrix}\]
signum \(\psi\) tribuimus.

Sin autem substitutionem compositam effingimus:
\[P = \psi.S.\varphi,\]
hac \(P\) formam \(\eta\eta - \xi\zeta\) in se ipsam transformari luculenter apparet.

\NFolio{H69}{7}Ergo est certa quaedam substitutio \(P\), quae \(\eta\eta - \xi\zeta\) in se ipsam transformet, ita ut:
\[S = \varphi.P.\psi \tag{1}\]
Sin autem invicem \(P\) talis est, substitutio \(S\) aequatione (1) data formam \(F\) in se transformat.

Paragraphi vero secundae lemmate substitutiones \(P\), itaque per (1) hujus paragraphi substitutiones \(S\) conjunguntur cum quatuor numeris aequationi \(ps - qr = 1\) sufficientibus \(p\), \(q\), \(r\), \(s\), ita ut cuique substitutioni \(S\) bina numerorum systemata \(p\), \(q\), \(r\), \(s\) et \(-p\), \(-q\), \(-r\), \(-s\) et cuique numerorum systemati \(p\), \(q\), \(r\), \(s\) una substitutio \(S\) sit adjudicanda.

Inducendi vero nunc sunt loco numerorum \(p\), \(q\), \(r\), \(s\) quatuor novi numeri \(t\), \(u\), \(v\), \(w\), qui cum illis aequationibus linearibus:
\[\left.\begin{aligned} p &= t - u\alpha' - v\beta' - w\gamma' \\ q &= -u\alpha'' - v\beta'' - w\gamma'' \\ r &= +u\alpha + v\beta + w\gamma \\ s &= t + u\alpha' + v\beta' + w\gamma' \end{aligned}\right\} \tag{2}\]
sunt conjuncti, ita ut invicem:
\[t = \frac{p + s}{2}.\]
\[\left.\begin{aligned} 2Du &= A''q - 2A'\frac{p - s}{2} - Ar \\ 2Dv &= B''q - 2B'\frac{p - s}{2} - Br \\ 2Dw &= C''q - 2C'\frac{p - s}{2} - Cr \end{aligned}\right\} \tag{3}\]
Cuique vero numerorum systemati \(p\), \(q\), \(r\), \(s\), quod aequationi \(ps - qr = 1\) sufficiat, paragraphi primae (6) ratione habita, certum quoddam aequationi:
\[tt - G(u, v, w) = 1 \tag{4}\]
sufficiens numerorum systema respondet:
\[t, u, v, w.\]
Si igitur valores numerorum \(p\), \(q\), \(r\), \(s\) secundum (2) hujus in expressionem \(\varphi.P.\psi\) substitutionis \(S\) substituimus, habemus substitutionis \(S\) elementa expressa functionibus integris et homogeneis secundi gradus quatuor numerorum \(t\), \(u\), \(v\), \(w\), qui ut in nostro theoremate aequationi (4) sufficiunt. Ita autem substitutio \(S\) e numeris \(t\), \(u\), \(v\), \(w\) pendet, ut cuique substitutioni \(S\) duo tantum numerorum systemata \(t\), \(u\), \(v\), \(w\) et \(-t\), \(-u\), \(-v\), \(-w\) sunt adnumeranda. Restat, ut demonstremus, expressiones, quae postremo gignantur, ejusdem formae esse, quam theorema nostrum indicat, \Sp{ita ut numeri} \(\alpha\), \(\beta\), \(\ldots\) \Sp{in quibus contemplationis nostrae fundamenta sita sunt, mirum in modum plane eliminentur}.

\NFolio{H69}{8}Si substitutioni:
\[\begin{vmatrix} \frac{d}{D} & \frac{e''}{D} & \frac{e'}{D} \\ \frac{e''}{D} & \frac{d'}{D} & \frac{e}{D} \\ \frac{e'}{D} & \frac{e}{D} & \frac{d''}{D} \end{vmatrix} \text{ signum } M\]
et substitutioni:
\[\begin{vmatrix} A'' & 2A' & A \\ B'' & 2B' & B \\ C'' & 2C' & C \end{vmatrix} \text{ signum } \chi\]
indimus, propter formulas (7) \Go{de-H69-s1}{§ 1}:
\[\varphi = M.\chi, \text{ itaque:}\]
\[S = M.\chi.P.\psi \text{ est.} \tag{5}\]

Nunc vero si substitutionem \(\chi.P.\psi\) quam ita
\[\begin{vmatrix} \delta & \varepsilon & \theta \\ \delta' & \varepsilon' & \theta' \\ \delta'' & \varepsilon'' & \theta'' \end{vmatrix}\]
scribere nobis liceat, componimus, et si brevitatis causa ponimus:
\[\begin{aligned} &A''pp + 2A'pr + Arr = X \\ &A''pq + A'(ps + qr) + Ars = Y \\ &A''qq + 2A'qs + Ass = Z \\ &B''pp + 2B'pr + Brr = X' \\ &B''pq + B'(ps + qr) + Brs = Y' \\ &B''qq + 2B'qs + Bss = Z' \\ &C''pp + 2C'pr + Crr = X'' \\ &C''pq + C'(ps + qr) + Crs = Y'' \\ &C''qq + 2C'qs + Css = Z'', \end{aligned}\]
haec eruuntur:
\[\begin{aligned} 2D\delta &= -AX + 2A'Y - A''Z \\ 2D\varepsilon &= -BX + 2B'Y - B''Z \\ 2D\theta &= -CX + 2C'Y - C''Z \\ 2D\delta' &= -AX' + 2A'Y' - A''Z' \\ 2D\varepsilon' &= -BX' + 2B'Y' - B''Z' \\ 2D\theta' &= -CX' + 2C'Y' - C''Z' \\ 2D\delta'' &= -AX'' + 2A'Y'' - A''Z'' \\ 2D\varepsilon'' &= -BX'' + 2B'Y'' - B''Z'' \\ 2D\theta'' &= -CX'' + 2C'Y'' - C''Z''. \end{aligned}\] \NFolio{H69}{9}Sin autem quae \(p\), \(q\), \(r\), \(s\) numeri valent in \(t\), \(u\), \(v\), \(w\), formularum in \Go{de-H69-s1}{§ 1} inventorum\Sic{c071} ratione habita, substituimus, haec consequuntur:
\[\begin{aligned} \delta &= -2Duu + a(2tt - 1) \\ \varepsilon &= -2Duv + b''(2tt - 1) - t \frac{\partial G}{\partial w} \\ \theta &= -2Duw + b'(2tt - 1) + t \frac{\partial G}{\partial v} \\ \delta' &= -2Dvu + b''(2tt - 1) + t \frac{\partial G}{\partial w} \\ \varepsilon' &= -2Dvv + a'(2tt - 1) \\ \theta' &= -2Dvw + b(2tt - 1) - t \frac{\partial G}{\partial u} \\ \delta'' &= -2Dwu + b'(2tt - 1) - t \frac{\partial G}{\partial v} \\ \varepsilon'' &= -2Dwv + b(2tt - 1) + t \frac{\partial G}{\partial u} \\ \theta'' &= -2Dww + a''(2tt - 1). \end{aligned}\]
Ex identitate vero:
\[\begin{vmatrix} \pi & \sigma & \tau \\ \pi' & \sigma' & \tau' \\ \pi'' & \sigma'' & \tau'' \end{vmatrix} = \begin{vmatrix} \frac{d}{D} & \frac{e''}{D} & \frac{e'}{D} \\ \frac{e''}{D} & \frac{d'}{D} & \frac{e}{D} \\ \frac{e'}{D} & \frac{e}{D} & \frac{d''}{D} \end{vmatrix} . \begin{vmatrix} \delta & \varepsilon & \theta \\ \delta' & \varepsilon' & \theta' \\ \delta'' & \varepsilon'' & \theta'' \end{vmatrix}\]
nunc sine ulla difficultate sequuntur expressiones elementorum \(\pi\), \(\sigma\), \(\ldots\), quae a nobis in theoremate nostro sunt commemoratae.

\Head{\emph{Corollarium.}}
Si quantitates \(\frac{u}{t} = \lambda\), \(\frac{v}{t} = \mu\), \(\frac{w}{t} = \nu\) inducuntur, elementa \(\pi\), \(\sigma\), \(\ldots\) rationales fiunt in \(\lambda\), \(\mu\), \(\nu\) et cujusque substitutionis \(S\), cum determinantis valore \(+1\), unum tantum systema \(\lambda\), \(\mu\), \(\nu\) proprium est. Haec forma elementorum substitutionum \(S\) est, quam a nobis deductum iri in initio commentationis polliciti sumus.

\Head{\SecMark{H69-s4}{§ 4}§ 4.}
Pauca autem expressionibus substitutionum \(S\), quales in theoremate \Go{de-H69-s3}{§ 3} investigavimus, addemus, quae e nostra ratione sine ulla difficultate deduci possunt.

\NFolio{H69}{10}Si substitutionis \(S\) systema \(t\), \(u\), \(v\), \(w\) proprium est, substitutioni inversae \(S'\) systema \(-t\), \(u\), \(v\), \(w\) tribuendum est. Revera autem si ponis, \(S\) in forma \(\varphi P\psi\) et \(S'\) in forma \(\varphi P'\psi\) esse,
\[P.P' = \begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{vmatrix}\]
necessario esse apparet. Facile nunc demonstrare possumus, si substitutionis \(P\) numeri \(p\), \(q\), \(r\), \(s\) proprii sunt, substitutioni \(P'\) numeros \(-s\), \(q\), \(r\), \(-p\) tribuendos esse; quae, si formulas (3) § 4\Sic{c072} contemplamur, ad ea, quae supra contendimus, nos adducunt.

Haud difficilius, nostra ratione adhibita, valores numerorum \(t''\), \(u''\), \(v''\), \(w''\), qui substitutioni \(S.S'\) respondent, si \(t\), \(u\), \(v\), \(w\) proprii sunt \(S\) et \(t'\), \(u'\), \(v'\), \(w'\) ad \(S'\) referendi sunt, inveniri possunt. Haec ita circumscribimus:

\emph{Theorema.} \Sp{Si} \(S\) \Sp{et} \(S'\) \Sp{duae substitutiones sunt, quibus} \(F\) \Sp{in} \(F\) \Sp{transformatur quibusque systemata}:
\[\begin{aligned} &t, \quad u, \quad v, \quad w \\ &t', \quad u', \quad v', \quad w' \end{aligned}\]
\Sp{respondent, substitutio composita} \(S.S'\) \Sp{propria est systematis} \(t''\), \(u''\), \(v''\), \(w''\), \Sp{in quo}:
\[\begin{aligned} t'' &= tt' + duu' + d'vv' + d''ww' + e(vw' + wv') + e'(wu' + uw') + e''(uv' + vu') \\ u'' &= tu' + ut' + a(vw' - wv') + b''(wu' - uw') + b'(uv' - vu') \\ v'' &= tv' + vt' + b''(vw' - wv') + a'(wu' - uw') + b(uv' - vu') \\ w'' &= tw' + wt' + b'(vw' - wv') + b(wu' - uw') + a''(uv' - vu'). \end{aligned}\]

\emph{Demonstratio.} Si id quod \Go{de-H69-s3}{§ 3} fecimus, \(S = \varphi.P.\psi\), \(S' = \varphi.P'.\psi\) ponimus, tunc etiam \(SS' = \varphi.PP'.\psi\) esse consequitur.

Facile vero est intellectu, si substitutionis \(P\) systema \(p\), \(q\), \(r\), \(s\), substitutionis \(P'\) systema \(p'\), \(q'\), \(r'\), \(s'\) proprium est, substitutionis \(P'' = P.P'\) systema:
\[p'' = pp' + qr', \quad q'' = pq' + qs', \quad r'' = rp' + sr', \quad s'' = rq' + ss' \tag{1}\]
proprium esse.

Nunc habemus:
\[\left.\begin{aligned} p &= t - u\alpha' - v\beta' - w\gamma', & p' &= t' - u'\alpha' - v'\beta' - w'\gamma' \\ q &= -u\alpha'' - v\beta'' - w\gamma'', & q' &= -u'\alpha'' - v'\beta'' - w'\gamma'' \\ r &= u\alpha + v\beta + w\gamma, & r' &= u'\alpha + v'\beta + w'\gamma \\ s &= t + u\alpha' + v\beta' + w\gamma', & s' &= t' + u'\alpha' + v'\beta' + w'\gamma' \end{aligned}\right\} \tag{2}\]
et ratione habita formularum, quae in \Go{de-H69-s1}{§ 1} sub (5) leguntur:
\NFolio{H69}{11}\[t'' = \frac{p'' + s''}{2}.\]
\[\begin{aligned} 2Du'' &= \frac{1}{2} \frac{\partial F}{\partial \alpha} q'' - (p'' - s'') \frac{1}{2} \frac{\partial F}{\partial \alpha'} - \frac{1}{2} \frac{\partial F}{\partial \alpha''} r'' \\ 2Dv'' &= \frac{1}{2} \frac{\partial F}{\partial \beta} q'' - (p'' - s'') \frac{1}{2} \frac{\partial F}{\partial \beta'} - \frac{1}{2} \frac{\partial F}{\partial \beta''} r'' \\ 2Dw'' &= \frac{1}{2} \frac{\partial F}{\partial \gamma} q'' - (p'' - s'') \frac{1}{2} \frac{\partial F}{\partial \gamma'} - \frac{1}{2} \frac{\partial F}{\partial \gamma''} r'' \end{aligned}\]
Sin autem ponimus:
\[\left.\begin{aligned} q''\alpha - (p'' - s'')\alpha' - \nu''\alpha'' &= L \\ q''\beta - (p'' - s'')\beta' - \nu''\beta'' &= M \\ q''\gamma - (p'' - s'')\gamma' - \nu''\gamma'' &= N \end{aligned}\right\}\text{\Sic{c073}\Sic{c074}\Sic{c075}} \tag{3}\]
tunc est:
\[\left.\begin{aligned} 2Du'' &= aL + b''M + b'N \\ 2Dv'' &= b''L + a'M + bN \\ 2Dw'' &= b'L + bM + a''N \end{aligned}\right\} \tag{4}\]
Sin autem expressiones quantitatum \(p''\), \(q''\), \(r''\), \(s''\) in \(t\), \(u\), \(v\), \(w\), \(t'\), \(u'\), \(v'\), \(w'\) quae ex combinatione formularum (1) et (2) hujus sequuntur, in (3) inscribimus, consequitur, \Go{de-H69-s1}{§ 1} semper adjuvante:
\[\left.\begin{aligned} L &= t \frac{\partial G}{\partial u'} + t' \frac{\partial G}{\partial u} + 2(vw' - wv')D \\ M &= t \frac{\partial G}{\partial v'} + t' \frac{\partial G}{\partial v} + 2(wu' - uw')D \\ N &= t \frac{\partial G}{\partial w'} + t' \frac{\partial G}{\partial w} + 2(uv' - vu')D \end{aligned}\right\} \tag{5}\]
\[t'' = tt' + duu' + d'vv' + d''ww' + e(vw' + wv') + e'(uw' + wu') + e''(uv' + vu')\]
e quibus theorema nostrum satis probatur.

\Head{\SecMark{H69-s5}{§ 5}§ 5.}
In theoria arithmetica formarum ternariarum, in quibus coefficientes sunt numeri integri, id maxime agendum est, ut substitutiones \(S\), in quibus elementa sunt numeri integri, inveniamus.

Si pro \(t\), \(u\), \(v\), \(w\) integri aequationi:
\[tt - G(u, v, w) = 1\]
sufficientes numeri eliguntur, substitutiones respondentes \(S\) tales evadunt, ut elementa sint numeri integri. --- Sed contrarium plerumque \Sp{non} tenet locum: integris \Sp{solis} \(t\), \(u\), \(v\), \(w\) tales substitutiones \(S\) respondere.

\NFolio{H69}{12}Substitutiones vero illae \(S\), quae numeris integris \(t\), \(u\), \(v\), \(w\) respondent, unum idque grave genus efficiunt, quod quanti faciendum sit, facillime intelligi potest. Hae enim, si componuntur cum finito numero aliarum substitutionum \(S\), in quibus elementa sunt numeri integri, genus totum substitutionum (numerorum integrorum) gignunt, ita ut in hac substitutionum explicatione quaeque substitutio simul tantum appareat.

Quod theorema pro genere formarum ternariarum, quae repraesentationem zifrae admittunt, accurate demonstravimus. Nititur autem imprimis theoremate \Go{de-H69-s2}{§ 2} commentationis meae „de aequationibus secundi gradus indeterminatis“ conscriptae.

\ShortRule
\Center{BEROLINI, TYPIS EXPRESSIT GUSTAVUS SCHADE.}
\NFolio{H69T}{1}\InnerTitle{\Sp{THESES}.}
I. Eodem modo literis atque arte animos delectari posse.

II. Iure Spinoza mathesi (Eth. pars. I. prop. XXXVI, app.) eam vim tribuit, ut hominibus norma et regula veri in omnibus rebus indagandi sit.

III. Numeros integros simili modo atque corpora coelestia totum quoddam legibus et relationibus compositum efficere.

\selectlanguage{german}\frenchspacing
\UnitStart{C72a}{1}{1870a. Trigonometrische Reihen: Lehrsatz}{1}
\Source{Journal für die reine und angewandte Mathematik 72 (1870), pp. 130–138}
\NFolio{C72a}{130}\ChapTitle{Ueber einen die trigonometrischen Reihen betreffenden Lehrsatz.}
\Center{(Von Herrn \emph{G. Cantor} in Halle\Fn{Zu den folgenden Arbeiten bin ich durch Herrn \emph{Heine} angeregt worden. Derselbe hat die Güte gehabt, mich mit seinen Untersuchungen über trigonometrische Reihen frühzeitig bekannt zu machen. Aus dem Versuche seine Resultate in der Richtung zu erweitern, dass jedwede Voraussetzung über die \emph{Art} der Convergenz bei den auftretenden Reihen vermieden wird, sind beide hervorgegangen.}.)}
\emph{Riemann}s Forschungen im Gebiete der trigonometrischen Reihen sind in der Abhandlung „Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe, Göttingen 1867“ bekannt geworden.

Dieselben beziehen sich zunächst in den §§. 7--10 auf Reihen, in welchen die Coefficienten unendlich klein werden; die übrigen Reihen werden alsdann, wenn nur Convergenz für einen Werth der Veränderlichen vorhanden ist, auf jene zurückgeführt.

Ich will im Folgenden den Satz beweisen:

„Wenn zwei unendliche Grössenreihen: \(a_1,\penalty300  a_2,\penalty300  \ldots,\penalty300  a_n,\penalty300  \ldots\) und \(b_1,\penalty300  b_2,\penalty300  \ldots,\penalty300  b_n,\penalty300  \ldots\) so beschaffen sind, dass die Grenze von
\[a_n \sin nx + b_n \cos nx\]
für jeden Werth von \(x\), der in einem gegebenen Intervalle \((a < x < b)\) des reellen Grössengebietes liegt, mit wachsendem \(n\) gleich Null ist, so convergirt sowohl \(a_n\) wie \(b_n\) mit wachsendem \(n\) gegen die Grenze Null“.

Wird dieser Satz auf die trigonometrischen Reihen angewandt, so giebt er die Einsicht, dass eine derartige Reihe
\[\frac{1}{2} b_0 + a_1 \sin x + b_1 \cos x + \cdots + a_n \sin nx + b_n \cos nx + \cdots\]
nur dann für alle Werthe von \(x\) in einem gegebenen Intervalle \((a < x < b)\) des reellen Grössengebietes convergiren kann, wenn die Coefficienten \(a_n\), \(b_n\) mit wachsendem \(n\) unendlich klein werden.

Diese Thatsache ist, wie aus mehreren Stellen der oben citirten Abhandlung hervorgeht, \emph{Riemann} bekannt gewesen; es scheint jedoch, dass er sie nur im Hinblicke auf diejenigen Fälle bewiesen hat, wo die Coefficienten \NFolio{C72a}{131}\(a_n\), \(b_n\) in der Form der Integralausdrücke:
\[\frac{1}{\pi} \int_{-\pi}^{+\pi} f(t) \sin nt\, dt, \quad \frac{1}{\pi} \int_{-\pi}^{+\pi} f(t) \cos nt\, dt\]
vorausgesetzt werden können.

\Head{\SecMark{C72a-s1}{§. 1}§. 1.}
Ich schicke das Lemma vorauf:

„Hat man eine unendliche Reihe ganzer positiver Zahlen:
\[u, v, w, x, \ldots \tag{\(R\).}\]
von der Beschaffenheit, dass:
\[v > 4u, \quad w > 8v, \quad x > 16w, \quad \ldots\]
so giebt es eine Zahlengrösse \(\Omega\), welche die Eigenschaft hat, dass das Product \(n\Omega\), wenn man für \(n\) eine der Zahlen (\(R\).) setzt, die Form hat:
\[n\Omega = 2z_n + 1 \pm \Theta_n,\]
wo \(z_n\) eine vom Index \(n\) abhangende positive ganze Zahl und \(\Theta_n\) eine zu \(n\) gehörige positive Grösse ist, welche unendlich klein wird, wenn man \(n\) in der Zahlenreihe (\(R\).) ins Unendliche fortschreiten lässt.“

\Sp{Beweis}. Ich bestimme auf Grundlage der Reihe (\(R\).) eine neue Reihe (\(S\).) von ungeraden ganzen Zahlen:
\[2g+1, \quad 2h+1, \quad 2i+1, \quad \ldots \tag{\(S\).}\]
nach folgendem Gesetze:

\(2g+1\) werde bestimmt durch die Bedingung, dass:
\[2g+1-\frac{v}{u}\]

dem absoluten Werthe nach kleiner oder gleich 1 sei. Falls in dieser Bestimmung eine Zweideutigkeit enthalten ist, entscheide man sich für die kleinere der beiden ihr genügenden ungeraden Zahlen. Wenn \(2g+1\) bestimmt ist, so wird \(2h+1\) durch die Bedingung: \(2h+1-(2g+1)\frac{w}{v}\) dem absoluten Betrage nach kleiner oder gleich 1 bestimmt, wobei man sich im Falle der Zweideutigkeit wie im ersten Falle zu verhalten hat.

Analog werde die dritte Zahl \(2i+1\) bestimmt durch die Bedingung: \(2i+1-(2h+1)\frac{x}{w}\) dem absoluten Werthe nach kleiner oder gleich 1 und ebenso alle folgenden Zahlen der Reihe (\(S\).).

\NFolio{C72a}{132}Man bilde aus (\(R\).) und (\(S\).) die unendliche Reihe rationaler Brüche:
\[\frac{1}{u}, \quad \frac{2g+1}{v}, \quad \frac{2h+1}{w}, \quad \frac{2i+1}{x}, \quad \ldots \tag{\(N\).}\]
Diese Brüche nähern sich einer festen von Null verschiedenen Grenze, einer Zahlengrösse, welche ich mit \(\Omega\) bezeichnen will.

Um dies zu sehen, bemerke man, dass, der Entstehungsweise der Reihe (\(S\).) zufolge, die nachstehenden Ungleichheiten Geltung haben:
\[\left(\frac{1}{u} - \frac{2g+1}{v}\right) \leqq \frac{1}{v}, \quad \left(\frac{2g+1}{v} - \frac{2h+1}{w}\right) \leqq \frac{1}{w}, \quad \ldots\]
Mithin ist die Differenz des ersten und irgend eines folgenden Bruches der Reihe (\(N\).) nicht grösser als die Summe:
\[\frac{1}{v} + \frac{1}{w} + \frac{1}{x} + \cdots \text{ in infinitum};\]
ebenso ist die Differenz des zweiten und irgend eines folgenden Bruches nicht grösser als die Summe:
\[\frac{1}{w} + \frac{1}{x} + \cdots \text{ in infinitum};\]
und das Aehnliche gilt für die Differenzen der übrigen Brüche in der Reihe (\(N\).).

Da die Reihe \(\frac{1}{v} + \frac{1}{w} + \cdots\), wegen der Bedingungen, denen die Zahlen (\(R\).) unterworfen sind, convergirt, so folgt hieraus, dass die Differenz zweier Brüche (\(N\).), wenn dieselben beliebig in der Reihe (\(N\).) stets weiter ins Unendliche rücken, unendlich klein wird, was die nothwendige und hinreichende Bedingung dafür ist, dass sich die Brüche (\(N\).) einer festen Grenze \(\Omega\) nähern.

Diese Zahlengrösse \(\Omega\) ist von Null verschieden; denn sie unterscheidet sich nach dem Gesagten von dem ersten Näherungsbruche \(\frac{1}{u}\) höchstens um die Summe:
\[\frac{1}{v} + \frac{1}{w} + \cdots;\]
die letztere ist aber kleiner als \(\frac{1}{v}(1 + \frac{1}{8} + \cdots)\), d. h. kleiner als \(\frac{5}{4v}\), also auch kleiner als \(\frac{5}{16u}\); es liegt daher \(\Omega\) in den Grenzen:
\[\frac{11}{16u} \text{ und } \frac{21}{16u}.\]
Es ist nun nicht schwer einzusehen, dass \(\Omega\) die im Lemma ausgesagten Eigenschaften hat, wenn man:
\[z_u = 0, \quad z_v = g, \quad z_w = h, \quad z_x = i, \quad \ldots\] \NFolio{C72a}{133}nimmt. Man hat nämlich:
\[\left(\Omega - \frac{1}{u}\right) \leqq \frac{1}{v} + \frac{1}{w} + \cdots, \quad \text{ also } \quad (\Omega u - 1) < \frac{1}{2};\]
ferner
\[\left(\Omega - \frac{2g+1}{v}\right) \leqq \frac{1}{w} + \frac{1}{x} + \cdots, \quad \text{ also } \quad (\Omega w - 2g - 1) < \frac{1}{4};\text{\Sic{c026}}\]
ebenso ist
\[(\Omega x - (2h+1)) < \frac{1}{8} \text{ u. s. f.}\text{\Sic{c027}}\]
Es nehmen also die Differenzen:
\[u\Omega - 2z_u - 1, \quad v\Omega - 2z_v - 1, \quad w\Omega - 2z_w - 1, \quad \ldots\]
welche ich mit:
\[\pm \Theta_u, \quad \pm \Theta_v, \quad \pm \Theta_w, \quad \ldots\]
bezeichnet habe, schneller ab als die Brüche:
\[\frac{1}{2}, \quad \frac{1}{4}, \quad \frac{1}{8}, \quad \ldots\]
Dies war zu beweisen.

\Head{\SecMark{C72a-s2}{§. 2}§. 2.}
„Die Zahlengrösse \(\Omega\) kann durch eine Modification des für sie festgestellten Entstehungsgesetzes so bestimmt werden, dass sie in ein gegebenes Intervall des reellen Grössengebietes zu liegen kommt.“

Ist das Intervall von 0 bis 2 in \(2\nu\) gleiche Intervalle getheilt und soll \(\Omega\) in das \(\mu^{\text{te}}\) von ihnen fallen, so befolge man nachstehende Regel:

Man benutze die Reihe (\(R\).) erst von demjenigen Gliede an, welches grösser ist als \(6\nu\); setzen wir der Kürze wegen voraus, dass schon \(u > 6\nu\), so bestimme man die ungerade Zahl \(2f+1\) so, dass der Bruch \(\frac{2f+1}{u}\) in den Grenzen \(\frac{3\mu-2}{3\nu}\) und \(\frac{3\mu-1}{3\nu}\) liege; die ungeraden Zahlen \(2g+1\), \(2h+1\), \(\ldots\) haben in ähnlichem Sinne wie oben, den Bedingungen:
\[\begin{gathered} \left(2g+1-(2f+1)\frac{v}{u}\right) \leqq 1, \\ \left(2h+1-(2g+1)\frac{w}{v}\right) \leqq 1 \\ \ldots \end{gathered}\]
zu genügen, so dass man hat:
\[\begin{gathered} \left(\frac{2f+1}{u} - \frac{2g+1}{v}\right) \leqq \frac{1}{v}, \\ \left(\frac{2g+1}{v} - \frac{2h+1}{w}\right) \leqq \frac{1}{w}, \\ \ldots \end{gathered}\] \NFolio{C72a}{134}Es fällt alsdann die Grenze \(\Omega\), welcher die Näherungsbrüche:
\[\frac{2f+1}{u}, \quad \frac{2g+1}{v}, \quad \frac{2h+1}{w}, \quad \ldots\]
zustreben, zwischen \(\frac{2f+1}{u} - \frac{5}{16u}\) und \(\frac{2f+1}{u} + \frac{5}{16u}\), mithin auch, wegen der Bestimmungen, die wir für \(2f+1\) und \(u\) getroffen haben, zwischen:
\[\frac{3\mu-2}{3\nu} - \frac{5}{6.16.\nu} \text{ und } \frac{3\mu-1}{3\nu} + \frac{5}{6.16.\nu}\]
und um wie vielmehr zwischen:
\[\frac{\mu-1}{\nu} \text{ und } \frac{\mu}{\nu}.\]
Die Zahlengrösse \(\Omega\) hat auch hier die im Lemma ausgesagten Eigenschaften, wenn man:
\[z_u = f, \quad z_v = g, \quad z_w = h, \quad \ldots\]
nimmt.

\Head{\SecMark{C72a-s3}{§. 3}§. 3.}
Wenn ich von einer unendlichen Grössenreihe:
\[\varrho_1, \varrho_2, \varrho_3, \ldots, \varrho_n, \ldots \tag{\(G\).}\]
sage, dass \(\lim \varrho_n = 0\), so verstehe ich darunter, dass, wenn \(\delta\) eine beliebig gegebene Grösse ist, man aus der Reihe (\(G\).) eine endliche Anzahl von Gliedern aussondern kann, so dass die übrig gebliebenen sämmtlich kleiner sind als \(\delta\).

In dieser Definition liegt, dass, wenn \(\lim \varrho_n = 0\) und
\[\alpha, \beta, \gamma, \ldots\]
irgend eine aus der Reihe der positiven ganzen Zahlen ausgehobene unendliche Zahlenreihe ist, in der Grössenreihe
\[\varrho_\alpha, \varrho_\beta, \varrho_\gamma, \ldots \tag{\(G'\).}\]
Glieder gefunden werden können, welche kleiner sind, als eine beliebig gegebene Grösse \(\delta\).

Es ist folgenreich, dass dieser Ausspruch sich durch den Satz umkehren lässt:

„Ist eine unendliche Grössenreihe (\(G\).) gegeben und weiss man, dass in jeder aus (\(G\).) gehobenen unendlichen Grössenreihe (\(G'\).) Glieder gefunden werden können, welche kleiner sind als eine willkürlich gegebene Grösse \(\delta\), so ist:
\[\lim \varrho_n = 0.\text{“}\]

\NFolio{C72a}{135}\Sp{Beweis}. Sei \(\Delta'\), \(\Delta''\), \(\ldots\) eine beliebige Reihe beständig abnehmender, unendlich klein werdender Grössen, z. B. die Reihe \(1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots,\penalty300  \frac{1}{n},\penalty300  \ldots\). Man hebe aus der Reihe (\(G\).) zuerst diejenigen Glieder aus, welche grösser als \(\Delta'\), dann von den übrig gebliebenen diejenigen, welche grösser sind als \(\Delta''\), u. s. f.; bei keiner von diesen Operationen gelangt man zum Ausheben unendlich vieler Glieder, weil sonst eine unendliche Reihe (\(G'\).) vorhanden wäre, deren Glieder sämmtlich grösser sind als eine von Null verschiedene Grösse \(\Delta^{(\nu)}\), was gegen die Voraussetzung ist; die Grössenreihe (\(G\).) ist also von der Beschaffenheit, dass, bei beliebig klein gegebener Grösse \(\Delta^{(\nu)}\), eine endliche Anzahl von Gliedern aus derselben ausgesondert werden kann, so dass die übrig bleibenden sämmtlich kleiner sind als \(\Delta^{(\nu)}\); es ist also \(\lim \varrho_n = 0\).

Daraus ergiebt sich als Corollar Folgendes:

„Ist eine unendliche Grössenreihe (\(G\).) gegeben und kann man aus jeder aus (\(G\).) gehobenen Grössenreihe (\(G'\).) eine neue Grössenreihe:
\[\varrho_u, \varrho_v, \varrho_w, \ldots \tag{\(G''\).}\]
ausheben, in welcher die Glieder mit wachsendem Index unendlich klein werden, so ist:
\[\lim \varrho_n = 0.\text{“}\]

\Head{\SecMark{C72a-s4}{§. 4}§. 4.}
\Sp{Lehrsatz}. „Wenn für jeden reellen Werth von \(x\) zwischen gegebenen Grenzen \((a < x < b)\):
\[\lim (a_n \sin nx + b_n \cos nx) = 0,\]
so ist sowohl:
\[\lim a_n = 0, \quad \text{ wie } \quad \lim b_n = 0.\text{“}\]

\Sp{Beweis}. Wir wollen \(a_n \sin nx + b_n \cos nx\) in die Form bringen \(\varrho_n \cos(\varphi_n - nx)\), wo \(\varrho_n = \sqrt{a_n^2 + b_n^2}\) und \(\varphi_n\) der zwischen 0 und \(2\pi\) liegende Bogen sei, dessen Sinus gleich \(\frac{a_n}{\varrho_n}\), dessen Cosinus gleich \(\frac{b_n}{\varrho_n}\) ist; es ist auf diese Weise nur zu zeigen, dass \(\lim \varrho_n = 0\), um alsdann unmittelbar schliessen zu können, dass \(\lim a_n = 0\), \(\lim b_n = 0\).

Wir bezeichnen die Reihe \(\varrho_1,\penalty300  \varrho_2,\penalty300  \ldots,\penalty300  \varrho_n,\penalty300  \ldots\) mit (\(G\).). Sei:
\[\varrho_\alpha, \varrho_\beta, \ldots \tag{\(G'\).}\]
irgend eine aus (\(G\).) gehobene unendliche Reihe; dann will ich zeigen, dass sich aus (\(G'\).) eine unendliche Reihe:
\[\varrho_u, \varrho_v, \varrho_w, \ldots \tag{\(G''\).}\]
ausheben lässt, deren Glieder mit wachsendem Index unendlich klein werden.

\NFolio{C72a}{136}Betrachten wir zu dem Ende die unendliche Reihe:
\[\varphi_\alpha, \varphi_\beta, \varphi_\gamma, \ldots; \tag{1.}\]
es muss, da die Glieder derselben alle zwischen 0 und \(2\pi\) liegen, ein Intervall von der Grösse \(\frac{\pi}{4}\) angegeben werden können, innerhalb welches unendlich viele Glieder der Reihe (1.) liegen.

Um die Ideen zu fixiren, sei \(\left(\Phi \leqq \varphi \leqq \Phi + \frac{\pi}{4}\right)\) ein solches Intervall, (wo also \(\Phi\) eine bestimmte zwischen 0 und \(\frac{7\pi}{4}\) gelegene Grösse ist) und sei:
\[\varphi_{\alpha'}, \quad \varphi_{\beta'}, \quad \varphi_{\gamma'}, \quad \ldots \tag{2.}\]
eine aus (1.) gehobene unendliche Grössenreihe, deren Glieder sämmtlich in diesem Intervalle liegen.

Aus der Zahlenreihe
\[\alpha', \quad \beta', \quad \gamma', \quad \ldots\]
hebe ich eine unendliche Zahlenreihe:
\[u, \quad v, \quad w, \quad \ldots \tag{\(R\).}\]
aus, welche den Bedingungen des Lemmas im \Go{de-C72a-s1}{§. 1} entspricht, und bei welcher ausserdem \(u\) so gross genommen ist, dass man die im \Go{de-C72a-s2}{§. 2} definirte Zahlengrösse \(\Omega\) in das Intervall \(\left(\frac{a}{\pi} \cdots \frac{b}{\pi}\right)\), mithin auch in das grössere \(\left(\frac{2a}{\pi} \cdots \frac{2b}{\pi}\right)\) verlegen kann. Die unendliche Grössenreihe:
\[\varrho_u, \quad \varrho_v, \quad \varrho_w, \quad \ldots, \tag{\(G''\).}\]
welche offenbar aus (\(G'\).) gehoben ist, ist es nun, von welcher ich nachweisen werde, dass ihre Glieder mit wachsendem Index unendlich klein werden.

Vorerst hebe ich hervor, dass die Glieder der mit (\(G''\).) parallel laufenden Reihe:
\[\varphi_u, \quad \varphi_v, \quad \varphi_w, \quad \ldots \tag{\(F\).}\]
in dem Intervalle \(\left(\Phi \ldots \Phi + \frac{\pi}{4}\right)\) enthalten sind, und unterscheide die beiden Fälle, dass dieses Intervall eine der beiden Grössen \(\frac{\pi}{2}\) und \(\frac{3\pi}{2}\) enthält oder keine von ihnen enthält.

\Head{\SecMark{C72a-h493}{Erster Fall:}\Sp{Erster Fall}:}
I. In dem Intervalle \(\left(\Phi \ldots \Phi + \frac{\pi}{4}\right)\) liegt weder \(\frac{\pi}{2}\) noch \(\frac{3\pi}{2}\). Ich kann eine von Null verschiedene Grösse \(\varepsilon\) angeben, so dass \(\cos \varphi\) seinem absoluten Werthe nach grösser als \(\varepsilon\) ist für jeden Werth von \(\varphi\) im Intervalle \(\left(\Phi \ldots \Phi + \frac{\pi}{4}\right)\).

\NFolio{C72a}{137}Man bestimme nach den Vorschriften des \Go{de-C72a-s2}{§. 2} eine Zahlengrösse \(\Omega\), so beschaffen, dass:

1) \(\Omega\) zwischen \(\frac{a}{\pi}\) und \(\frac{b}{\pi}\) zu liegen kommt,

2) \(\Omega n - (2z_n + 1) = \pm \Theta_n\) unendlich klein wird, wenn man für \(n\) die steigenden Zahlen der Reihe (\(R\).) setzt.

Setzt man in der mit den Reihen (\(G''\).) und (\(F\).) parallel laufenden:
\[\varrho_u \cos(\varphi_u - ux), \quad \varrho_v \cos(\varphi_v - vx), \quad \varrho_w \cos(\varphi_w - wx), \quad \ldots \tag{\(P\).}\]
\(x = \pi\Omega\), so ist klar, dass die Cosinusse der Reihe (\(P\).), von einem gewissen Index an, sämmtlich ihrem absoluten Werthe nach grösser sind als \(\frac{\varepsilon}{2}\).

Die Glieder selbst der Reihe (\(P\).) werden der Voraussetzung gemäss, welche im Theorem liegt, für jeden Werth von \(x\) in den Grenzen \(a\) und \(b\), mithin auch für \(x = \pi\Omega\), mit wachsendem Index unendlich klein; daraus folgt, dass die Glieder der Reihe (\(G''\).) mit wachsendem Index unendlich klein werden.

\Head{\SecMark{C72a-h500}{Zweiter Fall}\Sp{Zweiter Fall}.}
II. In dem Intervalle \(\left(\Phi \ldots \Phi + \frac{\pi}{4}\right)\) liegt entweder \(\frac{\pi}{2}\) oder \(\frac{3\pi}{2}\); dann liegt in dem Intervalle \(\left(\Phi + \frac{\pi}{2} \ldots \Phi + \frac{3\pi}{4}\right)\) kein ungerades Vielfaches von \(\frac{\pi}{2}\), und ich kann eine von Null verschiedene Grösse \(\varepsilon'\) angeben, so dass \(\cos \varphi\) seinem absoluten Betrage nach grösser ist als \(\varepsilon'\) für jeden Werth von \(\varphi\) im Intervalle \(\left(\Phi + \frac{\pi}{2} \ldots \Phi + \frac{3\pi}{4}\right)\).

Man bestimme nach den Vorschriften des \Go{de-C72a-s2}{§. 2} eine Zahlengrösse \(\Omega\), so beschaffen, dass:

1) \(\Omega\) zwischen \(\frac{2a}{\pi}\) und \(\frac{2b}{\pi}\) zu liegen kommt,

2) \(\Omega n - (2z_n + 1) = \pm \Theta_n\) unendlich klein wird, wenn man für \(n\) die steigenden Zahlen der Reihe (\(R\).) setzt.

Setzt man in der Reihe:
\[\varrho_u \cos(\varphi_u - ux), \quad \varrho_v \cos(\varphi_v - vx), \quad \ldots \tag{\(P\).}\]
\(x = \frac{\pi}{2}\Omega\), so ist klar, dass die Cosinusse in derselben, von einem gewissen Index an, sämmtlich ihrem absoluten Werthe nach grösser sind als \(\frac{\varepsilon'}{2}\).

Von den Gliedern selbst der Reihe (\(P\).) gilt das Nämliche wie unter I.; sie werden mit wachsendem Stellenzeiger für jeden Werth von \(x\) in den \NFolio{C72a}{138}Grenzen \(a\) und \(b\), mithin auch für \(x = \frac{\pi}{2}\Omega\) unendlich klein; es folgt also auch in diesem Falle, dass die Glieder der Reihe (\(G''\).) mit wachsendem Index unendlich klein werden.~---

Wir haben somit gezeigt, dass, wenn (\(G'\).) irgend eine aus (\(G\).) ausgehobene unendliche Reihe ist, man aus dieser eine Reihe (\(G''\).) ausheben kann, deren Glieder mit wachsendem Index unendlich klein werden.

Dem Corollar des \Go{de-C72a-s3}{§. 3} zufolge reicht dies aus, um schliessen zu können:
\[\lim \varrho_n = 0.\]

Berlin, den 20. März 1870.

\selectlanguage{german}\frenchspacing
\UnitStart{C72b}{1}{1870b. Trigonometrische Reihen: Eindeutigkeit}{1}
\Source{Journal für die reine und angewandte Mathematik 72 (1870), pp. 139–142}
\NFolio{C72b}{139}\ChapTitle{Beweis, dass eine für jeden reellen Werth von \(x\) durch eine trigonometrische Reihe gegebene Function \(f(x)\) sich nur auf eine einzige Weise in dieser Form darstellen lässt.}
\Center{(Von Herrn \emph{G. Cantor} in Halle.)}
Wenn eine Function \(f(x)\) einer reellen Veränderlichen \(x\) durch eine für jeden Werth von \(x\) convergente, trigonometrische Reihe:
\[f(x) = \frac{1}{2} b_0 + (a_1 \sin x + b_1 \cos x) + \cdots + (a_n \sin nx + b_n \cos nx) + \cdots\]
gegeben ist, so ist es von Wichtigkeit, zu wissen, ob es noch andre Reihen von derselben Form giebt, welche ebenfalls für jeden Werth von \(x\) convergiren und die Function \(f(x)\) darstellen. Diese Frage, welche erst in neuester Zeit angeregt worden ist, kann nicht etwa, wie gewöhnlich angenommen wird, dadurch entschieden werden, dass man jene Gleichung mit \(\cos n(x-t)dx\) multiplicirt und Glied für Glied von \(-\pi\) bis \(+\pi\) integrirt (wobei in der That auf der rechten Seite nur das aus dem \(n^{\text{ten}}\) Gliede hervorgehende Integral nicht wegfallen würde); denn, abgesehen davon, dass hierbei die Möglichkeit der Integration von \(f(x)\) vorausgesetzt würde, kann die Integration einer Reihe:
\[A_0 + A_1 + \cdots + A_n + \cdots,\]
in welcher die \(A_n\) Functionen einer Veränderlichen \(x\) sind, durch Integration ihrer Theile nur dann ohne Bedenken ausgeführt werden, wenn der Rest, welcher nach Abtrennung der \(n\) ersten Glieder übrig bleibt, für alle Werthe von \(x\), welche im Integrationsintervalle liegen, \emph{gleichzeitig} unendlich klein wird. Also muss, wenn man:
\[f(x) = A_0 + A_1 + \cdots + A_n + R_n\]
setzt, bei gegebener Grösse \(\varepsilon\), eine ganze Zahl \(m\) vorhanden sein, so beschaffen, dass für \(n \eqqgtr m\), \(R_n\) seinem absoluten Betrage nach kleiner ist als \(\varepsilon\) für alle Werthe von \(x\), welche in Betracht kommen.

Es ist nämlich die kleinste ganze Zahl \(m\), welche für ein gegebenes \(x\) die Bedingung erfüllt, dass der absolute Betrag von \(R_n\) kleiner ist als \(\varepsilon\), wenn \(n \eqqgtr m\), als eine unstetige Function von \(x\) und \(\varepsilon\) zu betrachten; bezeichnet \NFolio{C72b}{140}man sie unter diesen Umständen genauer mit \(m(x, \varepsilon)\), so weiss man nicht, ob die Function \(m(x, \varepsilon)\) bei gegebenem \(\varepsilon\) für alle Werthe von \(x\) unterhalb einer endlichen Grenze liegt; es ist sogar leicht einzusehen, dass, wenn \(f(x)\) für \(x = x_1\) eine Unstetigkeit hat, die Function \(m(x, \varepsilon)\) Werthe annehmen muss, welche jede angebbare Grenze übersteigen, wenn, bei festgehaltenem \(\varepsilon\), \(x\) dem Werthe \(x_1\) unendlich nahe rückt.

Hieraus geht hervor, dass die Eindeutigkeit der Darstellung einer Function durch eine für jeden Werth von \(x\) convergente trigonometrische Reihe auf diesem Wege nicht ergründet werden kann.

Durch die \emph{Riemann}sche Abhandlung „Ueber die Darstellung einer Function durch eine trigonometrische Reihe, Göttingen 1867“ bin ich auf einen andern, das Ziel erreichenden Weg geführt worden, welchen ich hier kurz angeben will.

Zuerst hebe ich hervor, dass, wie in meinem Aufsatze „Ueber einen die trigonometrischen Reihen betreffenden Lehrsatz“ bewiesen ist, bei einer trigonometrischen Reihe:
\[A_0 + A_1 + \cdots + A_n + \cdots,\]
welche für sämmtliche Werthe von \(x\) in einem gegebenen, übrigens beliebig kleinen Intervalle des reellen Grössengebietes convergirt, die Coefficienten \(a_n\), \(b_n\) mit wachsendem \(n\) unendlich klein werden.

Denkt man sich nun zwei trigonometrische Reihen, welche für jeden reellen Werth von \(x\) convergiren und denselben Werth annehmen, mithin dieselbe Function \(f(x)\) darstellen, so folgt durch Abziehen der einen von der andern, eine für jeden Werth von \(x\) convergente Darstellung der Null:
\[0 = C_0 + C_1 + \cdots + C_n + \cdots \tag{1.}\]
wo \(C_0 = \frac{1}{2} d_0\), \(C_n = c_n \sin nx + d_n \cos nx\) und wo die Coefficienten \(c_n\), \(d_n\) mit wachsendem \(n\), nach dem soeben Gesagten, unendlich klein werden. Ich bilde mit \emph{Riemann} aus der Reihe (1.) die Function:
\[F(x) = C_0 \frac{xx}{2} - C_1 - \cdots - \frac{C_n}{nn} - \cdots. \tag{2.}\]
Sie ist eine in der Nähe eines jeden Werthes von \(x\) stetige Function von \(x\)\Fn{Um dies einzusehen, würde es ausreichen, wenn man nur wüsste, dass die \(c_n\), \(d_n\) unter einer angebbaren Grenze liegen, der Nachweis davon dürfte jedoch dieselben Mittel in Anspruch nehmen, mit welchen gezeigt wird, dass \(\lim c_n = 0\) und \(\lim d_n = 0\).}, welche dem Lehrsatze 1 im §. 8 der vorhin genannten Abhandlung zufolge, die Eigenschaft hat, dass für jeden Werth von \(x\) der zweite Differenzquotient:
\NFolio{C72b}{141}\[\frac{F(x+\alpha) - 2F(x) + F(x-\alpha)}{\alpha\alpha}\]
mit unendlich abnehmendem \(\alpha\) sich der Grenze Null nähert.

Halten wir diese beiden data für die Function \(F(x)\) fest:

I. dass sie stetig ist in der Nähe eines jeden Werthes von \(x\),

II. dass die Grenze ihres zweiten Differenzquotienten mit unendlich abnehmendem \(\alpha\) für jeden Werth von \(x\) gleich Null ist, so lässt sich daraus zeigen, dass \(F(x)\) eine ganze Function ersten Grades \(cx + c'\) ist. Der folgende Beweis hiervon ist mir von Herrn \emph{Schwarz} in Zürich mitgetheilt worden\Fn{Dieser Beweis stützt sich im Wesentlichen auf den in den Vorlesungen des Herrn \emph{Weierstrass} häufig vorkommenden und bewiesenen Satz: \NPar „Eine in einem Intervalle \((a \ldots b)\) (die Grenzen incl.) der reellen Veränderlichen \(x\) gegebene, stetige Function \(\varphi(x)\) \emph{erreicht} das Maximum \(g\) der Werthe, welche sie annehmen kann, zum Mindesten für einen Werth \(x_0\) der Veränderlichen, so dass \(\varphi(x_0) = g\).“ \NPar Einen ähnlichen, auch hierauf beruhenden Beweis für den Fundamentalsatz der Differentialrechnung hat \emph{Ossian Bonnet} geführt; derselbe findet sich in „\emph{Cours de calcul différentiel et intégral}, par \emph{J. A. Serret}, Paris 1868“ im ersten Bande, Seite 17--19.}.

Man denke sich bei einer in einem Intervalle \((a \ldots b)\) der reellen Veränderlichen \(x\) gegebenen Function \(F_1(x)\) die Bedingungen I. und II. erfüllt, und zwar die erste in der Nähe eines jeden Werthes von \(x\) im Intervalle, die zweite für jeden Zwischenwerth \(x\), und betrachte, indem man unter \(i\) die positive oder negative Einheit, unter \(\varkappa\) irgend eine reelle Grösse versteht, die Function:
\[\varphi(x) = i\left\{F_1(x) - F_1(a) - \frac{x-a}{b-a}(F_1(b) - F_1(a))\right\} - \frac{\varkappa^2}{2}(x-a)(b-x).\]
Aus den Voraussetzungen über \(F_1(x)\) folgt, dass \(\varphi(x)\) im Intervalle \((a \ldots b)\) stetig ist, und dass die Grenze des zweiten Differenzquotienten von \(\varphi(x)\) gleich \(\varkappa^2\) ist für jeden Zwischenwerth \(x\), bei unendlich abnehmendem \(\alpha\); ferner ist: \(\varphi(a) = 0\), \(\varphi(b) = 0\). Bezeichnen wir daher:
\[\varphi(x+\alpha) - 2\varphi(x) + \varphi(x-\alpha) \text{ mit } \varphi(x, \alpha),\]
so ist \(\varphi(x, \alpha)\) für jeden Zwischenwerth \(x\), bei unendlich abnehmendem \(\alpha\), annähernd gleich \(\varkappa^2 \alpha^2\), also positiv und von Null verschieden für hinreichend kleine Werthe von \(\alpha\). Daraus folgt, dass \(\varphi(x)\) für keinen Werth von \(x\) im Intervalle positiv ist. In der That an den Grenzen ist \(\varphi(x) = 0\); würde \(\varphi(x)\) für einen Zwischenwerth positiv sein, so wäre das \emph{Maximum} der Werthe, welche \(\varphi(x)\) annehmen kann, ebenfalls eine positive Grösse und würde zum Mindesten für einen \emph{Zwischenwerth} \(x_0\) von \(x\) \emph{erreicht}; es wäre also für hinreichend kleine \NFolio{C72b}{142}Werthe von \(\alpha\): \(\varphi(x_0+\alpha) - \varphi(x_0) \eqqless 0\), \(\varphi(x_0-\alpha) - \varphi(x_0) \eqqless 0\), mithin auch: \(\varphi(x_0, \alpha) \eqqless 0\), während doch \(\varphi(x_0, \alpha)\) für hinreichend kleine Werthe von \(\alpha\) positiv ist. Man hat also für jeden Werth von \(x\) im Intervalle \((a \ldots b)\), für \(i = \pm 1\) und für einen beliebigen reellen Werth von \(\varkappa\):
\[\varphi(x) \eqqless 0;\]
lässt man hierin \(\varkappa\) unendlich klein werden, so folgt:
\[F_1(x) = F_1(a) + \frac{x-a}{b-a}(F_1(b) - F_1(a)).\]
Es ist also unter den gemachten Voraussetzungen \(F_1(x)\) eine ganze Function ersten Grades von \(x\).

Daraus ergiebt sich für unsere Function \(F(x)\) (da hier das Intervall beliebig erweitert werden kann) die für alle Werthe von \(x\) gültige Form: \(F(x) = cx + c'\), und man hat daher für jeden Werth von \(x\):
\[C_0 \frac{xx}{2} - cx - c' = C_1 + \frac{C_2}{4} + \cdots + \frac{C_n}{nn} + \cdots.\]
Aus der Periodicität auf der rechten Seite ergiebt sich zunächst, dass sowohl \(c = 0\), wie auch \(C_0 = \frac{d_0}{2} = 0\), und man behält daher die Gleichung:
\[-c' = C_1 + \frac{C_2}{4} + \cdots + \frac{C_n}{nn} + \cdots. \tag{3.}\]
Die Reihe rechts ist von der Art, dass man, bei gegebenem \(\varepsilon\), eine ganze Zahl \(m\) angeben kann, so dass, wenn \(n \eqqgtr m\), der Rest \(R_n\) seinem absoluten Betrage nach kleiner als \(\varepsilon\) ist \emph{für alle Werthe von \(x\)}.

Man kann daher die Gleichung (3.) nach Multiplication mit \(\cos n(x-t)dx\) \emph{Glied für Glied} von \(-\pi\) bis \(+\pi\) integriren; das Resultat ist
\[c_n \sin nt + d_n \cos nt = 0,\]
wo unter \(t\) eine beliebige reelle Grösse zu verstehen ist; man hat also: \(c_n = 0\), \(d_n = 0\), während schon vorher gefolgert wurde, dass \(d_0 = 0\).

Es ergiebt sich also das Resultat, dass eine für jeden einzelnen reellen Werth von \(x\) convergente Darstellung der Null durch eine trigonometrische Reihe (1.) nicht anders möglich ist, als wenn die Coefficienten \(d_0\), \(c_n\), \(d_n\) sämmtlich gleich Null sind und man hat den Satz:

„Wenn eine Function \(f(x)\) einer reellen Veränderlichen \(x\) durch eine für jeden Werth von \(x\) convergente trigonometrische Reihe gegeben ist, so giebt es keine andere Reihe von derselben Form, welche ebenfalls für jeden Werth von \(x\) convergirt und die nämliche Function \(f(x)\) darstellt.“

Berlin, den 6. April 1870.

\selectlanguage{german}\frenchspacing
\UnitStart{C73}{1}{1871a. Notiz zu dem Aufsatze}{1}
\Source{Journal für die reine und angewandte Mathematik 73 (1871), pp. 294–296}
\NFolio{C73}{294}\ChapTitle{Notiz zu dem Aufsatze: Beweis, dass eine für jeden reellen Werth von \(x\) durch eine trigonometrische Reihe gegebene Function \(f(x)\) sich nur auf eine einzige Weise in dieser Form darstellen lässt. Bd. 72, Seite 139 dieses Journals.}
\Center{(Von Herrn \emph{G. Cantor} in Halle.)}
Im Folgenden will ich einige Bemerkungen dem obigen Aufsatze hinzufügen.

Durch die erste\Fn{Ich verdanke sie einer gefälligen, mündlichen Mittheilung des Herrn Professor \emph{Kronecker}.} wird der Beweis, welchen ich a. a. O. für die Eindeutigkeit trigonometrischer Reihendarstellungen versuche, in gewisser Beziehung vereinfacht, indem er von dem für das Gebiet dieser Untersuchungen merkwürdigen Satze, welchen ich in einer vorhergehenden Arbeit aufstelle und streng beweise, unabhängig gemacht wird.

Unter \(u\) irgend eine feste Grösse verstehend, setze man in der Gleichung:
\[0 = C_0 + C_1 + C_2 + \cdots \tag{1.}\]
für \(x\) einmal \(u+x\), das andere Mal \(u-x\) und addire beide Gleichungen. Man erhält dadurch eine neue:
\[0 = e_0 + e_1 \cos x + e_2 \cos 2x + \cdots, \tag{1'.}\]
von welcher die Gültigkeit für jeden Werth von \(x\) eine unmittelbare Folge der unbeschränkten Gültigkeit von (1.) ist, die vorausgesetzt wurde. --- Die Coefficienten von (1'.) \(e_n = c_n \sin nu + d_n \cos nu\) werden aber mit wachsendem \(n\) schon aus dem Grunde unendlich klein, weil sie mit den Gliedern \(C_n\) von (1.), wenn in ihnen \(x\) gleich \(u\) gesetzt wird, übereinstimmen.

Werden daher die Schlüsse, welche im Aufsatze sich auf die Gleichung (1.) beziehen, ohne Aenderung auf (1'.) bezogen, so erhält man:
\[e_n = c_n \sin nu + d_n \cos nu = 0,\]
und man schliesst sodann, wegen der Willkürlichkeit der Grösse \(u\) auf das Verschwinden der Coefficienten \(c_n\), \(d_n\).

\NFolio{C73}{295}Die zweite Bemerkung bezieht sich auf eine gewisse Erweiterung des die Eindeutigkeit betreffenden Satzes. So wie derselbe im Aufsatze bewiesen ist, lässt er sich wie folgt ausdrücken:

„Hat man \emph{eine für jeden Werth} von \(x\) gültige, d. h. convergente Darstellung des Werthes Null durch eine trigonometrische Reihe (1.), so sind die Coefficienten \(c_n\), \(d_n\) dieser Darstellung gleich Null“.

Es lassen sich nun hierbei die Voraussetzungen in dem Sinne modificiren, dass man für gewisse Werthe von \(x\) entweder die Darstellung der Null durch (1.) oder die Convergenz der Reihe aufgiebt.

Sei \(\ldots x_{-1},\penalty300  x_0,\penalty300  x_1,\penalty300  \ldots\) die unendliche Werthreihe von \(x\), (der Grösse nach mit dem Index steigend) für welche entweder die Convergenz der Reihe (1.) aufhört oder die rechte Seite einen von Null verschiedenen Werth annimmt, und seien die \(x_\nu\) an die Beschränkung gebunden, in endlichen Intervallen in \emph{nur endlicher Anzahl} vorzukommen; es geht alsdann aus dem Aufsatze hervor, dass die dort mit \(F(x)\) bezeichnete Function in jedem Intervalle \((x_\nu \ldots x_{\nu+1})\) einer linearen Function \(k_\nu x + l_\nu\) gleich ist; und bleibt daher nur die Identität dieser linearen Functionen darzuthun, um die weiteren Schlüsse im Aufsatze auf \(F(x)\) anwenden zu können, welche zum Verschwinden der Coefficienten \(c_n\), \(d_n\) führen.

\emph{Dieser Nachweis} der Identität geschieht für je zwei benachbarte Functionen \(k_\nu x + l_\nu\), \(k_{\nu+1} x + l_{\nu+1}\) und damit für alle durch das nämliche Verfahren, welches Herr Professor \emph{Heine} bei einer analogen Frage in der Abhandlung: „Ueber trigonometrische Reihen“, Bd. 71, Seite 353 dieses Journals einführt; man hat nur die Stetigkeit der Function \(F(x)\), sowie den zweiten \emph{Riemann}schen Satz in dessen Abhandlung (S. \emph{Riemann}, über die Darstellbarkeit einer Function durch eine trigonometrische Reihe, Abh. d. Göttinger Gesellsch. Bd. 13) für den Werth \(x_{\nu+1}\) von \(x\) in Betracht zu ziehen; man findet:
\[F(x_{\nu+1}) = k_\nu x_{\nu+1} + l_\nu \text{ und } \lim \frac{x_{\nu+1}(k_{\nu+1} - k_\nu) + l_{\nu+1} - l_\nu + \alpha(k_{\nu+1} - k_\nu)}{\alpha} = 0 \text{ für } \lim \alpha = 0,\]
was nur möglich ist, wenn \(k_\nu = k_{\nu+1}\) und \(l_\nu = l_{\nu+1}\).~---

Diese Erweiterung des Satzes ist keineswegs die letzte; es ist mir gelungen, eine ebenfalls auf strengem Verfahren beruhende um Vieles weiter gehende Ausdehnung desselben zu finden, welche ich bei Gelegenheit mittheilen werde.

Schliesslich sei mir gestattet einen \emph{Ausdruck} in der hier besprochenen Arbeit zu verändern.

\NFolio{C73}{296}Ich führe daselbst in einer Note den Satz an:

„Eine in einem Intervalle \((a \ldots b)\) (incl. der Grenzen) der reellen Veränderlichen \(x\) gegebene, stetige Function \(\varphi(x)\) erreicht das \emph{Maximum} \(g\) der Werthe, welche sie annehmen kann, zum Mindesten für einen Werth \(x_0\) der Veränderlichen, so dass \(\varphi(x_0) = g\).“

Ich verstand hierbei, wie aus dem Sinne hervorgeht, unter \emph{Maximum} nicht den gewöhnlich mit diesem Worte verbundenen Begriff (in welchem das Erreichtwerden schon liegt), sondern die \emph{obere Grenze} der Functionswerthe von \(\varphi(x)\); und es würde dem entsprechend auch der letzte Ausdruck vorzuziehen sein.~---

Aus dem Begriffe einer in einem endlichen Bereiche \emph{gegebenen} (definirten) \emph{Werthmenge} wird gefolgert, dass dieselbe stets eine obere Grenze besitzt, \emph{d. i. eine Grösse \(g\), welche eine solche Beziehung zur Werthmenge hat, dass bei beliebig angenommener positiver Grösse \(\varepsilon\) zum wenigsten ein Werth der Menge vorhanden ist, der grösser als \(g-\varepsilon\) und kleiner oder gleich \(g\) ist, dass es aber keinen Werth der Menge giebt, welcher grösser wäre als \(g\).}~---

Nimmt man beispielsweise die Werthmenge, welche aus sämmtlichen Werthen einer in einem Intervalle \((a \ldots b)\) (mit Einschluss der Grenzen) gegebenen, endlichen, eindeutigen Function \(\varphi(x)\) besteht, so hat also diese Werthmenge eine obere Grenze \(g\). Fügt man noch die Bedingung der durchgängigen Stetigkeit von \(\varphi(x)\) hinzu, so folgert man weiter, dass die obere Grenze \(g\) von der Function auch erreicht wird, d. h. dass es einen Werth \(x_0\) von \(x\) giebt, für welchen \(\varphi(x_0) = g\). Dies ist der Sinn des angeführten Satzes, im Einklange mit der für ihn angeführten Quelle.~---

Berlin, d. 6. Januar 1871.

\ShortRule
\Head{\Sp{Druckfehler}.}
In dem Aufsatze: Ueber einen die trigonometrischen Reihen betreffenden Lehrsatz \Go{de-f-C72a-130}{Bd. 72 S. 130} dieses Journals

Seite 133 Z. 4 v. oben statt \((\Omega w - 2g - 1) < \frac{1}{4}\), lese man \((\Omega v - 2g - 1) < \frac{1}{4}\)

- - Z. 5 - - - \((\Omega x - (2h+1)) < \frac{1}{8}\), - - \((\Omega w - 2h - 1) < \frac{1}{8}\).

\selectlanguage{german}\frenchspacing
\UnitStart{M04}{1}{1871b. Ueber trigonometrische Reihen}{1}
\Source{Mathematische Annalen 4 (1871), pp. 139–143}
\NFolio{M04}{139}\ChapTitle{Ueber trigonometrische Reihen.}
\Center{Von \textsc{Cantor} in \textsc{Halle} a. d. S.}
Im 72. Bande des Journals für die reine und angewandte Mathematik leite ich einen Satz her, welcher zum Gegenstande hat das Unendlichkleinwerden der Coefficienten trigonometrischer Reihen unter gewissen Voraussetzungen. Ich möchte eine Darstellung des dazu erforderlichen Beweises geben, welche vielleicht in Bezug auf Uebersichtlichkeit und Einfachheit nichts zu wünschen übrig lassen wird. In der Reihe der Sätze, welche ich im Folgenden ableiten werde, ist es der letzte, um den es sich hier handelt, während die übrigen als Hülfssätze auftreten.

I. „\emph{Ist \(x_1,\penalty300  x_2,\penalty300  \ldots x_n,\penalty300  \ldots\) eine gegebene unendliche Reihe ganzer positiver Zahlen, welche nur an die Bedingungen gebunden ist, dass:}
\[x_2 \geqq kx_1, \quad x_3 \geqq k^2 x_2, \quad x_n \geqq k^{n-1} x_{n-1}, \ldots\]
\emph{wo \(k > 1\) ist, so giebt es Zahlengrössen \(\Omega\), welche eine solche Beziehung zur Zahlenreihe \(x_1, x_2, \cdots\) haben, dass das Product \(x_n \Omega\) sich von einer ungeraden ganzen Zahl \(2y_n + 1\) um eine Grösse \(\Theta_n\) unterscheidet, welche unendlich klein wird, wenn man \(n\) ins Unendliche wachsen lässt, und zwar kann die Zahlengrösse \(\Omega\) innerhalb eines willkührlich vorgegebenen Intervalles \((\alpha \ldots \beta)\) gefunden werden.}“

\emph{Beweis:} Ich will die Grösse des Intervalles \((\alpha \ldots \beta)\) mit \(i\) bezeichnen und dasselbe im Positiven voraussetzen, was erlaubt ist, da, wenn eine Zahlengrösse \(\Omega\) die behauptete Eigenschaft hat, auch \(-\Omega\) dieselbe Eigenschaft behält, wenn nur statt \(2y_n + 1\) die Zahl \(-(2y_n + 1)\) genommen wird. Man theile das Intervall in drei gleiche Theile; seien \(\gamma\) und \(\delta\) die Theilpunkte, so dass: \(\alpha\gamma = \gamma\delta = \delta\beta = \frac{i}{3}\).

\Drawing{M04_139}
Sei \(x_\nu\) die erste der Zahlen \(x_n\), welche grösser ist, als die grösste der beiden Grössen \(\frac{3}{(k-1)i}\) und \(\frac{6}{i}\).

Wir nehmen die ungerade Zahl \(2y_\nu + 1\) so an, dass der Bruch \(\frac{2y_\nu + 1}{x_\nu}\) in das Intervall \(\gamma\delta\) fällt; dies ist möglich, weil \(x_\nu > \frac{6}{i}\); alsdann \NFolio{M04}{140}denken wir uns die ungeraden Zahlen \(2y_{\nu+1} + 1, 2y_{\nu+2} + 1, \ldots\) so bestimmt, dass:
\[\begin{gathered} \left(2y_{\nu+1} + 1 - (2y_\nu + 1)\frac{x_{\nu+1}}{x_\nu}\right) \leqq 1 \\ \ldots \\ \left(2y_{n+1} + 1 - (2y_n + 1)\frac{x_{n+1}}{x_n}\right) \leqq 1\text{\Fn{Unter \((z)\) verstehe ich immer den absoluten Werth der Grösse \(z\).}}. \end{gathered} \tag{\textsf{A}}\]
Ich füge noch hinzu, dass, wenn hierbei irgend wo eine Zweideutigkeit für die Zahl \(2y_n + 1\) eintreten sollte, stets die kleinere Zahl genommen werden soll; alsdann ist durch das Bedingungssystem (\textsf{A}) eine Reihe ungerader Zahlen \(2y_n + 1\), von \(n = \nu\) an, eindeutig definirt; für kleinere Werthe von \(n\) setze man der Gleichförmigkeit wegen für \(2y_n + 1\) irgend welche ungerade Zahlen fest.

Die Zahlen \(x_n\) und \(y_n\) bestimmen nun eine unendliche Reihe von Brüchen:
\[\frac{2y_1 + 1}{x_1}, \quad \frac{2y_2 + 1}{x_2}, \cdots \frac{2y_n + 1}{x_n}, \ldots \tag{A}\]
welche sich mit wachsendem \(n\) einer bestimmten Grenze \(\Omega\) nähern; denn wegen des Bedingungssystems (\textsf{A}) und da die Reihe \(\frac{1}{x_\nu} + \frac{1}{x_{\nu+1}} + \cdots\) convergent ist, sieht man leicht, dass die Differenz:
\[\frac{2y_{n+m} + 1}{x_{n+m}} - \frac{2y_n + 1}{x_n}\]
unendlich klein wird, wenn, was auch \(m\) sei, \(n\) unendlich gross wird.

Aus (\textsf{A}) ergiebt sich nun, wenn \(n \eqqgtr \nu\), für \(\Omega\) die Relation:
\[\left(\Omega - \frac{2y_n + 1}{x_n}\right) \leqq \frac{1}{x_{n+1}} + \frac{1}{x_{n+2}} + \cdots\]
oder:
\[(\Omega x_n - 2y_n - 1) \leqq \frac{x_n}{x_{n+1}} + \frac{x_n}{x_{n+1}} \cdot \frac{x_{n+1}}{x_{n+2}} + \cdots;\]
es ist aber:
\[\frac{x_n}{x_{n+1}} \leqq \frac{1}{k^n}, \quad \frac{x_{n+1}}{x_{n+2}} \leqq \frac{1}{k^{n+1}}, \cdots\]
Daraus folgt:
\[(\Omega x_n - 2y_n - 1) \leqq \frac{1}{k^n} + \frac{1}{k^{2n+1}} + \frac{1}{k^{3n+3}} + \cdots\]
und umsomehr:
\[(\Omega x_n - 2y_n - 1) < \frac{1}{k^n - 1}. \tag{B}\]
Hieraus ersieht man, dass, da \(k > 1\), die Differenz \(\Theta_n = x_n \Omega - 2y_n - 1\) mit wachsendem \(n\) unendlich klein wird, und es ist somit der erste Theil des Satzes bewiesen.

\NFolio{M04}{141}Es bleibt nur noch zu zeigen, dass die hier gefundene Zahlengrösse \(\Omega\) im Intervalle \((\alpha \ldots \beta)\) liegt; dies ergiebt sich aus (B), wenn man darin \(n = \nu\) setzt; man hat:
\[\left(\Omega - \frac{2y_\nu + 1}{x_\nu}\right) < \frac{1}{x_\nu(k^\nu - 1)}\]
und umsomehr:
\[\left(\Omega - \frac{2y_\nu + 1}{x_\nu}\right) < \frac{1}{x_\nu(k - 1)}.\]
Es war aber \(x_\nu\) so angenommen, dass: \(\frac{1}{x_\nu(k-1)} < \frac{i}{3}\); man hat also:
\[\left(\Omega - \frac{2y_\nu + 1}{x_\nu}\right) < \frac{i}{3}. \tag{C}\]
Der Bruch \(\frac{2y_\nu + 1}{x_\nu}\) liegt, wie zu Anfang festgesetzt wurde, im Intervalle \((\gamma \ldots \delta)\); die Grösse \(\Omega\) liegt also wegen (C) jedenfalls im Intervalle \((\alpha \ldots \beta)\).

II. „\emph{Ist eine unendliche Grössenreihe:}
\[c_1, \quad c_2, \ldots, c_n, \ldots\]
\emph{so beschaffen, dass man aus jeder in ihr enthaltenen unendlichen Reihe:}
\[c_{\nu_1}, \quad c_{\nu_2}, \ldots, \quad c_{\nu_n}, \ldots,\]
\emph{eine neue Grössenreihe:}
\[c_{\nu_{\mu_1}}, \quad c_{\nu_{\mu_2}}, \ldots, \quad c_{\nu_{\mu_n}}, \ldots\]
\emph{ausheben kann, deren Glieder \(c_{\nu_{\mu_n}}\) mit wachsendem \(n\) unendlich klein werden, so werden auch die Glieder \(c_n\) der ursprünglichen Reihe mit wachsendem \(n\) unendlich klein.}“

\emph{Beweis.} Ist \(\varepsilon\) eine beliebig angenommene positive Grösse, so ist die Anzahl der Glieder in der Reihe \(c_n\), welche ihrem absoluten Betrage nach grösser als \(\varepsilon\) sind, endlich; denn würde sie unendlich sein, so hätte man eine in der ersten enthaltene unendliche Reihe \(c_{\nu_n}\), deren Glieder sämmtlich grösser wären als \(\varepsilon\), aus welcher sich daher keine Grössenreihe \(c_{\nu_{\mu_n}}\) ausheben liesse, deren Glieder mit wachsendem \(n\) unendlich klein würden.

Wenn aber in einer Reihe \(c_n\) die Anzahl der Glieder, welche grösser als eine willkürlich angenommene Grösse \(\varepsilon\) sind, endlich ist, so heisst dies nichts anders als, dass \(\lim c_n = 0\) für \(n = \infty\).

III. „\emph{Wenn für jeden Werth von \(x\) zwischen \(0\) und \(\frac{i}{2}\) (wo \(i\) eine beliebige positive Grösse ist):}
\[\begin{gathered} \lim c_n \sin nx = 0, \quad \text{ \emph{so ist:} } \\ \lim c_n = 0.\text{“} \end{gathered}\]

\NFolio{M04}{142}\emph{Beweis.} Sei \(c_{\nu_n}\) irgend eine in der Reihe \(c_n\) enthaltene unendliche Reihe; dann will ich zeigen, dass sich aus der Reihe \(c_{\nu_n}\) eine neue Reihe \(c_{\nu_{\mu_n}}\) ausheben lässt, so dass \(\lim c_{\nu_{\mu_n}} = 0\) für \(n = \infty\).

Die Reihe \(c_{\nu_{\mu_n}}\) werde so aus \(c_{\nu_n}\) gehoben, dass, bei irgend einer festgenommenen Zahl \(k > 1\), stets:
\[\nu_{\mu_n} \geqq k^{n-1} \nu_{\mu_{n-1}}. \tag{1}\]
Eine solche Aushebung ist immer möglich.

Man bestimme nun nach I. eine Zahlengrösse \(\Omega\) im Intervalle \(\left(0 \ldots \frac{i}{\pi}\right)\) so, dass:
\[\Omega \nu_{\mu_n} - (2y_n + 1) = \Theta_n\]
mit wachsendem \(n\) unendlich klein wird, wobei \(y_n\) eine ganze Zahl ist.

Die Zahlengrösse \(\Omega' = \Omega \frac{\pi}{2}\) (wo unter \(\pi\) die Verhältnisszahl des Umfangs zum Durchmesser beim Kreise ist\Sic{c086}), liegt alsdann im Intervalle \(\left(0 \ldots \frac{i}{2}\right)\) und es wird:
\[\Omega' \nu_{\mu_n} - \frac{\pi}{2}(2y_n + 1) = \Theta_n' \tag{2}\]
mit wachsendem \(n\) unendlich klein.

Wenden wir nun die Voraussetzung, welche dem Satze zu Grunde liegt (dass nämlich:
\[\lim c_n \sin nx = 0\]
für jeden Werth von \(x\) im Intervalle \(\left(0 \ldots \frac{i}{2}\right)\)), auf den Fall \(x = \Omega'\) an, so hat man:
\[\lim c_n \sin n\Omega' = 0\]
und daher auch:
\[\lim c_{\nu_{\mu_n}} \sin \nu_{\mu_n} \Omega' = 0 \text{ für } n = \infty.\]
Wegen (2) kann man hier \(\sin \nu_{\mu_n} \Omega'\) durch \(\pm \cos \Theta_n'\) ersetzen und man hat also:
\[\lim c_{\nu_{\mu_n}} \cos \Theta_n' = 0 \text{ für } n = \infty. \tag{3}\]
Da nun aber \(\Theta_n'\) mit wachsendem \(n\) unendlich klein wird, so folgt ohne Weiteres aus (3):
\[\lim c_{\nu_{\mu_n}} = 0 \text{ für } n = \infty.\]
Mit Zuhülfenahme des Satzes II. schliesst man nun, dass:
\[\lim c_n = 0 \text{ für } n = \infty.\]

IV. „\emph{Wenn für jeden reellen Werth von \(x\) zwischen gegebenen Grenzen \(\alpha \ldots \beta\) die Bedingung erfüllt ist:}
\NFolio{M04}{143}\[\lim (a_n \sin nx + b_n \cos nx) = 0,\]
\emph{so ist sowohl} \(\lim a_n = 0\), \emph{wie} \(\lim b_n = 0\).“

\emph{Beweis.} Sei \(\gamma\) der in der Mitte zwischen \(\alpha \ldots \beta\) gelegene Werth; die Grösse des Intervalles will ich hier wieder \(i\) nennen. Setzen wir:
\[\begin{aligned} & a_n \cos n\gamma - b_n \sin n\gamma = c_n \\ & a_n \sin n\gamma + b_n \cos n\gamma = d_n \text{ so ist: } \\ & a_n = c_n \cos n\gamma + d_n \sin n\gamma \\ & b_n = -c_n \sin n\gamma + d_n \cos n\gamma. \end{aligned}\]
Wenn wir nun zeigen könnten, dass \(\lim c_n = 0\), \(\lim d_n = 0\), so würde daraus folgen, dass \(\lim a_n = 0\), \(\lim b_n = 0\). Es ist aber wegen der Voraussetzung, welche dem Satze zu Grunde liegt, wenn man sie auf \(x = \gamma\) anwendet:
\[\lim d_n = 0\]
und es verbleibt daher nur noch zu beweisen, dass \(\lim c_n = 0\).

\Drawing{M04_143}
Dies geschieht auf folgende Weise.

Man hat für jeden positiven Werth von \(x < \frac{i}{2}\) die beiden Relationen:
\[\begin{gathered} \lim \left(a_n \sin n(\gamma + x) + b_n \cos n(\gamma + x)\right) = 0 \\ \lim \left(a_n \sin n(\gamma - x) + b_n \cos n(\gamma - x)\right) = 0, \end{gathered}\]
aus welchen durch Subtraction (wenn man ausserdem durch 2 dividirt) hervorgeht:
\[\lim c_n \sin nx = 0 \text{ für } n = \infty,\]
wenn \(x\) irgend ein positiver Werth, kleiner als \(\frac{i}{2}\) ist. Wegen des Satzes III. ist also:
\[\lim c_n = 0. \quad \text{ q. e. d.}\]

\Sp{Berlin}, den 21. April 1871.

\selectlanguage{german}\frenchspacing
\UnitStart{M05a}{1}{1872a. Ausdehnung eines Satzes}{1}
\Source{Mathematische Annalen 5 (1872), pp. 123–132}
\NFolio{M05a}{123}\ChapTitle{Ueber die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen.}
\Center{Von \textsc{G. Cantor} in \textsc{Halle} a. S.}
Im Folgenden werde ich eine gewisse Ausdehnung des Satzes, dass die trigonometrischen Reihendarstellungen eindeutig sind, mittheilen.

Dass zwei trigonometrische Reihen:
\[\frac{1}{2} b_0 + \Sigma (a_n \sin nx + b_n \cos nx) \text{ und } \frac{1}{2} b_0' + \Sigma (a_n' \sin nx + b_n' \cos nx),\]
welche für jeden Werth von \(x\) convergiren und dieselbe Summe haben, in ihren Coefficienten übereinstimmen, habe ich im „Journal für die reine und angewandte Mathematik, Bd. 72. S. 139“ nachzuweisen versucht; in einer auf diese Arbeit sich beziehenden Notiz habe ich a. a. O. ferner gezeigt, dass dieser Satz auch erhalten bleibt, wenn man für eine endliche Anzahl von Werthen des \(x\) entweder die Convergenz oder die Uebereinstimmung der Reihensummen aufgiebt.

Die \emph{hier} beabsichtigte Ausdehnung besteht darin, dass für eine \emph{unendliche} Anzahl von Werthen des \(x\) im Intervalle \(\left(0 \ldots (2\pi)\right)\) auf die Convergenz oder auf die Uebereinstimmung der Reihensummen verzichtet wird, ohne dass die Gültigkeit des Satzes aufhört.

Zu dem Ende bin ich aber genöthigt, wenn auch zum grössten Theile nur andeutungsweise, Erörterungen voraufzuschicken, welche dazu dienen mögen, Verhältnisse in ein Licht zu stellen, die stets auftreten, sobald Zahlengrössen in endlicher oder unendlicher Anzahl gegeben sind; dabei werde ich zu gewissen Definitionen hingeleitet, welche hier nur zum Behufe einer möglichst gedrängten Darstellung des beabsichtigten Satzes, dessen Beweis im \Go{de-M05a-s3}{§ 3}. gegeben wird, aufgestellt werden.

\Head{\SecMark{M05a-s1}{§ 1}§ 1.}
Die rationalen Zahlen bilden die Grundlage für die Feststellung des weiteren Begriffes einer Zahlengrösse; ich will sie das Gebiet \(A\) nennen (mit Einschluss der Null).

Wenn ich von einer Zahlengrösse im weiteren Sinne rede, so geschieht es zunächst in dem Falle, dass eine durch ein Gesetz gegebene unendliche Reihe von rationalen Zahlen:
\[a_1, \quad a_2, \ldots a_n, \ldots \tag{1}\]
vorliegt, welche die Beschaffenheit hat, dass die Differenz \(a_{n+m} - a_n\) \NFolio{M05a}{124}mit wachsendem \(n\) unendlich klein wird, was auch die positive ganze Zahl \(m\) sei, oder mit anderen Worten, dass bei beliebig angenommenem (positiven, rationalen) \(\varepsilon\) eine ganze Zahl \(n_1\) vorhanden ist, so dass \((a_{n+m} - a_n) < \varepsilon\), wenn \(n \eqqgtr n_1\) und wenn \(m\) eine beliebige positive ganze Zahl ist.

Diese Beschaffenheit der Reihe (1) drücke ich in den Worten aus: „\emph{Die Reihe} (1) \emph{hat eine bestimmte Grenze \(b\).}“

Es haben also diese Worte zunächst keinen anderen Sinn, als den eines Ausdruckes für jene Beschaffenheit der Reihe, und aus dem Umstande, dass wir mit der Reihe (1) ein besonderes Zeichen \(b\) verbinden, folgt, dass bei verschiedenen derartigen Reihen auch verschiedene Zeichen \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots\) zu bilden sind.

Ist eine zweite Reihe:
\[a_1', \quad a_2', \ldots a_n', \ldots \tag{1'}\]
gegeben, welche eine bestimmte Grenze \(b'\) hat, so findet man, dass die beiden Reihen (1) und (1') eine von den folgenden 3 Beziehungen stets haben, die sich gegenseitig ausschliessen: Entweder 1. wird \(a_n - a_n'\) unendlich klein mit wachsendem \(n\) oder 2. \(a_n - a_n'\) bleibt von einem gewissen \(n\) an stets grösser, als eine positive (rationale) Grösse \(\varepsilon\) oder 3. \(a_n - a_n'\) bleibt von einem gewissen \(n\) an stets kleiner, als eine negative (rationale) Grösse \(-\varepsilon\).

Wenn die erste Beziehung stattfindet, setze ich:
\[b = b',\]
bei der zweiten \(b > b'\), bei der dritten \(b < b'\).

Ebenso findet man, dass eine Reihe (1), welche eine Grenze \(b\) hat, zu einer rationalen Zahl \(a\) nur eine von den folgenden 3 Beziehungen hat. Entweder:

1. wird \(a_n - a\) unendlich klein mit wachsendem \(n\), oder 2. \(a_n - a\) bleibt von einem gewissen \(n\) an immer grösser, als eine positive (rationale) Grösse \(\varepsilon\) oder 3. \(a_n - a\) bleibt von einem gewissen \(n\) an immer kleiner, als eine negative (rationale) Grösse \(-\varepsilon\).

Um das Bestehen dieser Beziehungen auszudrücken, setzen wir resp.:
\[b = a, \quad b > a, \quad b < a.\]

Aus diesen und den gleich folgenden Definitionen ergiebt sich als \emph{Folge}, dass, wenn \(b\) die Grenze der Reihe (1) ist, alsdann \(b - a_n\) mit wachsendem \(n\) unendlich klein wird, womit \emph{nebenbei} die Bezeichnung „Grenze der Reihe (1)“ für \(b\) eine gewisse Rechtfertigung findet.

Die Gesammtheit der Zahlengrössen \(b\) möge durch \(B\) bezeichnet werden.

Mittelst obiger Festsetzungen lassen sich die Elementaroperationen, welche mit rationalen Zahlen vorgenommen werden, ausdehnen auf die beiden Gebiete \(A\) und \(B\) zusammengenommen.

\NFolio{M05a}{125}Sind nämlich \(b, b', b''\) drei Zahlengrössen aus \(B\), so dienen die Formeln:
\[b \pm b' = b'', \quad bb' = b'', \quad \frac{b}{b'} = b''\]
als Ausdruck dafür, dass zwischen den den Zahlen \(b, b', b''\) entsprechenden Reihen:
\[\begin{gathered} a_1, \quad a_2, \quad \ldots \\ a_1', \quad a_2', \quad \ldots \\ a_1'', \quad a_2'', \quad \ldots \end{gathered}\]
resp. die Beziehungen bestehen:
\[\begin{gathered} \lim (a_n \pm a_n' - a_n'') = 0, \quad \lim (a_n a_n' - a_n'') = 0, \\ \lim \left(\frac{a_n}{a_n'} - a_n''\right) = 0, \end{gathered}\]
wo ich auf die Bedeutung des Lim-Zeichens nach dem Vorhergehenden nicht näher einzugehen brauche. Aehnliche Definitionen werden für die Fälle aufgestellt, dass von den drei Zahlen eine oder zwei dem Gebiete \(A\) angehören.

Allgemein wird sich daraus jede mittelst einer endlichen Anzahl von Elementaroperationen gebildete Gleichung:
\[F(b, b', \ldots b^{(\varrho)}) = 0\]
als der Ausdruck für eine bestimmte Beziehung ergeben, welche unter den Reihen stattfindet, durch welche die Zahlengrössen \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots b^{(\varrho)}\) gegeben sind.\Fn{Wenn z. B. eine Gleichung \(\mu^{\text{ten}}\) Grades mit ganzzahligen Coefficienten: \(f(x) = 0\), eine reelle Wurzel \(\omega\) besitzt, so heisst dies im Allgemeinen \emph{nichts anderes}, als dass eine Reihe: \[a_1, a_2, \ldots, a_n, \ldots\] von der Beschaffenheit der Reihe (1) vorliegt, für deren Grenze das Zeichen \(\omega\) gewählt ist, welche ausserdem die Eigenschaft hat: \[\lim f(a_n) = 0.\]}

Das Gebiet \(B\) ergab sich aus dem Gebiete \(A\); es erzeugt nun in analoger Weise in Gemeinschaft mit dem Gebiete \(A\) ein neues Gebiet \(C\).

Liegt nämlich eine unendliche Reihe:
\[b_1, \quad b_2, \ldots b_n, \ldots \tag{2}\]
von Zahlengrössen aus den Gebieten \(A\) und \(B\) vor, welche nicht sämmtlich dem Gebiete \(A\) angehören, und hat diese Reihe die Beschaffenheit, dass \(b_{n+m} - b_n\) mit wachsendem \(n\) unendlich klein wird, was auch \(m\) sei, eine Beschaffenheit, die nach den vorangegangenen Definitionen begrifflich etwas ganz Bestimmtes ist, so sage ich von dieser Reihe aus, dass sie eine bestimmte Grenze \(c\) hat.

\NFolio{M05a}{126}Die Zahlengrössen \(c\) constituiren das Gebiet \(C\).

Die Definitionen des Gleich-, Grösser- und Kleinerseins, sowie der Elementaroperationen sowohl unter den Grössen \(c\), wie auch zwischen ihnen und den Grössen der Gebiete \(B\) und \(A\) werden dem Früheren analog gegeben.

Während sich nun die Gebiete \(B\) und \(A\) so zu einander verhalten, dass zwar jedes \(a\) einem \(b\), nicht aber umgekehrt jedes \(b\) einem \(a\) gleichgesetzt werden können, stellt es sich hier heraus, dass sowohl jedes \(b\) einem \(c\), wie auch umgekehrt jedes \(c\) einem \(b\) gleich gesetzt werden können.

Obgleich hierdurch die Gebiete \(B\) und \(C\) sich gewissermassen gegenseitig decken, ist es bei der hier dargelegten Theorie (in welcher die Zahlengrösse, zunächst an sich im Allgemeinen gegenstandlos, nur als Bestandtheil von Sätzen erscheint, welchen Gegenständlichkeit zukommt, des Satzes z. B., dass die entsprechende Reihe die Zahlengrösse zur Grenze hat) wesentlich, an dem begrifflichen Unterschiede der beiden Gebiete \(B\) und \(C\) festzuhalten, indem ja schon die Gleichsetzung zweier Zahlengrössen \(b, b'\) aus \(B\) ihre Identität nicht einschliesst, sondern nur eine bestimmte Relation ausdrückt, welche zwischen den Reihen stattfindet, auf welche sie sich beziehen.

Aus dem Gebiete \(C\) und den vorhergehenden geht analog ein Gebiet \(D\), aus diesen ein \(E\) hervor u. s. f.; durch \(\lambda\) solcher Uebergänge (wenn ich den Uebergang von \(A\) zu \(B\) als den ersten ansehe) gelangt man zu einem Gebiete \(L\) von Zahlengrössen. Dasselbe verhält sich, wenn man die Kette der Definitionen für Gleich-, Grösser- und Kleinersein und für die Elementaroperationen von Gebiet zu Gebiet vollzogen denkt, zu den vorhergehenden, mit Ausschluss von \(A\), so, dass eine Zahlengrösse \(l\) stets gleich gesetzt werden kann einer Zahlengrösse \(k,\penalty300  i,\penalty300  \ldots c,\penalty300  b\), und umgekehrt.

Auf die Form solcher Gleichsetzungen lassen sich die Resultate der Analysis (abgesehen von wenigen bekannten Fällen) zurückführen, obgleich (was hier nur mit Rücksicht auf jene Ausnahmen berührt sein mag) der Zahlenbegriff, soweit er hier entwickelt ist, den Keim zu einer in sich nothwendigen und absolut unendlichen Erweiterung in sich trägt.

Es scheint sachgemäss, wenn eine Zahlengrösse im Gebiete \(L\) gegeben ist, sich des Ausdruckes zu bedienen: \emph{sie ist als Zahlengrösse, Werth oder Grenze \(\lambda^{\text{ter}}\) Art gegeben}, woraus ersichtlich ist, dass ich mich der Worte \emph{Zahlengrösse}, \emph{Werth} und \emph{Grenze} im Allgemeinen in gleicher Bedeutung bediene.

Eine mittelst einer endlichen Anzahl von Elementaroperationen aus Zahlen \(l, l', \ldots l^{(\varrho)}\) gebildete Gleichung \(F(l, l', \ldots l^{(\varrho)}) = 0\) erscheint bei der hier angedeuteten Theorie genau genommen als der Ausdruck für eine bestimmte Beziehung zwischen \(\varrho + 1\), \emph{im Allgemeinen \NFolio{M05a}{127}\(\lambda\)fach unendlichen Reihen rationaler Zahlen}; es sind dies die Reihen, welche aus den einfach unendlichen, auf die sich die Grössen \(l, l', \ldots l^{(\varrho)}\) zunächst beziehen, hervorgehen, indem man in ihnen die Elemente durch ihre entsprechenden Reihen ersetzt, die entstehenden im Allgemeinen zweifach unendlichen Reihen ebenso behandelt und diesen Prozess so lange fortführt, bis man nur rationale Zahlen vor sich sieht.

Es sei mir vorbehalten auf alle diese Verhältnisse bei einer andern Gelegenheit ausführlicher zurückzukommen. \emph{Wie} die in diesem § auftretenden Festsetzungen und Operationen mit Nutzen der Infinitesimalanalysis dienen können, darauf einzugehen ist hier gleichfalls nicht der Ort. Auch das Folgende, wo der Zusammenhang der Zahlengrössen mit der Geometrie der geraden Linie dargelegt wird, beschränkt sich fast nur auf die nothwendigen Sätze, aus welchen, wenn ich nicht irre, das Uebrige mittels rein logischer Beweisführung abgeleitet werden kann. Zum Vergleiche mit \Go{de-M05a-s1}{§ 1}. und \Go{de-M05a-s2}{§ 2}. sei das 10. Buch der „Elemente des Euklides“ erwähnt, welches für den darin behandelten Gegenstand massgebend bleibt.

\Head{\SecMark{M05a-s2}{§ 2}§ 2.}
Die Punkte einer geraden Linie werden dadurch begrifflich bestimmt, dass man, unter Zugrundelegung einer Masseinheit, ihre Entfernungen, Abscissen, von einem festen Punkte \(o\) der geraden Linie mit dem \(+\) oder \(-\) Zeichen angiebt, jenachdem der betreffende Punkt in dem (vorher fixirten) positiven oder negativen Theile der Linie von \(o\) aus liegt.

Hat diese Entfernung zur Masseinheit ein rationales Verhältniss, so wird sie durch eine Zahlengrösse des Gebietes \(A\) ausgedrückt; im andern Falle ist es, wenn der Punkt etwa durch eine Construction \emph{bekannt} ist, immer möglich, eine Reihe:
\[a_1, a_2, \ldots a_n, \ldots \tag{1}\]
anzugeben, welche die in \Go{de-M05a-s1}{§ 1}. ausgedrückte Beschaffenheit und zur fraglichen Entfernung eine solche Beziehung hat, dass die Punkte der Geraden, denen die Entfernungen \(a_1,\penalty300  a_2,\penalty300  \ldots a_n,\penalty300  \ldots\) zukommen, dem zu bestimmenden Punkte mit wachsendem \(n\) unendlich nahe rücken.

Dies drücken wir so aus, dass wir sagen: \emph{Die Entfernung des zu bestimmenden Punktes von dem Punkte \(o\) ist gleich \(b\)}, wo \(b\) die der Reihe (1) entsprechende Zahlengrösse ist.

Hierauf wird nachgewiesen, dass das Grösser-, Kleiner- und Gleichsein von bekannten Entfernungen in Uebereinstimmung ist mit dem in \Go{de-M05a-s1}{§ 1}. definirten Grösser-, Kleiner- und Gleichsein der entsprechenden Zahlengrössen, welche die Entfernungen angeben.

\NFolio{M05a}{128}Dass nun ebenso auch die Zahlengrössen der Gebiete \(C, D, \ldots\) befähigt sind, bekannte Entfernungen zu bestimmen, ergiebt sich ohne Schwierigkeit. Um aber den in diesem § dargelegten Zusammenhang der Gebiete der in \Go{de-M05a-s1}{§ 1}. definirten Zahlengrössen mit der Geometrie der geraden Linie vollständig zu machen, ist nur noch ein \emph{Axiom} hinzuzufügen, welches einfach darin besteht, dass auch umgekehrt zu jeder Zahlengrösse ein bestimmter Punkt der Geraden gehört, dessen Coordinate gleich ist jener Zahlengrösse und zwar in dem Sinne gleich, wie solches in diesem § erklärt wird.\Fn{Es gehört also zu jeder Zahlengrösse ein bestimmter Punkt, einem Punkte kommen aber unzählig viele gleiche Zahlengrössen als Coordinaten im obigen Sinne zu; denn es folgt, wie schon oben angedeutet wurde, aus rein logischen Gründen, dass gleichen Zahlengrössen \emph{nicht} verschiedene Punkte entsprechen können, und dass ungleichen Zahlengrössen als Coordinaten \emph{nicht} ein und derselbe Punkt zukommen kann.}

Ich nenne diesen Satz ein \emph{Axiom}, weil es in seiner Natur liegt, nicht allgemein beweisbar zu sein.

Durch ihn wird denn auch nachträglich für die Zahlengrössen eine gewisse Gegenständlichkeit gewonnen, von welcher sie jedoch ganz unabhängig sind.

\emph{Dem Obigen gemäss betrachte ich einen Punkt der Geraden als bestimmt, wenn seine Entfernung von \(o\) mit dem gehörigen Zeichen versehen, als Zahlengrösse, Werth oder Grenze \(\lambda^{\text{ter}}\) Art gegeben ist.}

\ShortRule
Wir wollen nun, unserm eigentlichen Gegenstande näher tretend, Beziehungen betrachten, welche auftreten, sobald Zahlengrössen in endlicher oder unendlicher Anzahl gegeben sind.

Nach dem Vorhergehenden können die Zahlengrössen den Punkten einer Geraden zugeordnet gedacht werden. Der Anschaulichkeit wegen, (nicht dass es wesentlich zur Sache gehörte) bedienen wir uns dieser Vorstellung im Folgenden und haben, wenn wir von Punkten sprechen, stets Werthe im Auge, durch welche sie gegeben sind.

Eine gegebene endliche oder unendliche Anzahl von Zahlengrössen nenne ich der Kürze halber eine \emph{Werthmenge} und dem entsprechend eine gegebene endliche oder unendliche Anzahl von Punkten einer Geraden eine \emph{Punktmenge}. Was im Folgenden von Punktmengen ausgesprochen wird, lässt sich dem Gesagten gemäss unmittelbar auf Werthmengen übertragen.

Wenn in einem endlichen Intervalle eine Punktmenge gegeben ist, so ist mit ihr im Allgemeinen eine zweite Punktmenge, mit dieser im Allgemeinen eine dritte etc. gegeben, welche für die Auffassung der Natur der ersten Punktmenge wesentlich sind.

\NFolio{M05a}{129}Um diese abgeleiteten Punktmengen zu definiren, haben wir den Begriff \emph{Grenzpunkt einer Punktmenge} vorauszuschicken.

Unter einem Grenzpunkt einer Punktmenge \(P\) verstehe ich einen Punkt der Geraden von solcher Lage, dass in jeder Umgebung desselben unendlich viele Punkte aus \(P\) sich befinden, wobei es vorkommen kann, dass er ausserdem selbst zu der Menge gehört. Unter Umgebung eines Punktes sei aber hier ein jedes Intervall verstanden, welches den Punkt \emph{in seinem Innern} hat. Darnach ist es leicht zu beweisen, dass eine aus einer unendlichen Anzahl von Punkten bestehende Punktmenge stets zum Wenigsten \emph{einen} Grenzpunkt hat.

Es ist nun ein bestimmtes Verhalten eines jeden Punktes der Geraden zu einer gegebenen Menge \(P\), entweder ein Grenzpunkt derselben oder kein solcher zu sein, und es ist daher mit der Punktmenge \(P\) die Menge ihrer Grenzpunkte begrifflich mit gegeben, welche ich mit \(P'\) bezeichnen und die \emph{erste abgeleitete Punktmenge} von \(P\) nennen will.

Besteht die Punktmenge \(P'\) nicht aus einer blos endlichen Anzahl von Punkten, so hat sie gleichfalls eine abgeleitete Punktmenge \(P''\), ich nenne sie \emph{die zweite abgeleitete von \(P\)}. Man findet durch \(\nu\) solcher Uebergänge den Begriff der \(\nu^{\text{ten}}\) abgeleiteten Punktmenge \(P^{(\nu)}\) von \(P\).

Besteht beispielsweise die Menge \(P\) aus allen Punkten der Geraden, denen rationale Abscissen zwischen 0 und 1, die Grenzen ein- oder ausgeschlossen, zukommen, so besteht die abgeleitete Menge \(P'\) aus \emph{allen} Punkten des Intervalles \((0 \ldots 1)\), die Grenzen 0 und 1 mit eingeschlossen. Die folgenden Mengen \(P'', P''', \ldots\) stimmen hier mit \(P'\) überein. Oder, besteht die Menge \(P\) aus den Punkten, welchen die Abscissen \(1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots \frac{1}{n},\penalty300  \ldots\) zukommen, so besteht die Menge \(P'\) aus dem einen Punkte 0 und hat selbst keine Abgeleitete.

Es kann eintreffen, und dieser Fall ist es, welcher uns hier ausschliesslich interessirt, dass nach \(\nu\) Uebergängen die Menge \(P^{(\nu)}\) aus einer endlichen Anzahl von Punkten besteht, mithin selbst keine abgeleitete Menge hat; in diesem Falle wollen wir die ursprüngliche Punktmenge \(P\) \emph{von der \(\nu^{\text{ten}}\) Art} nennen, woraus folgt, dass alsdann \(P', P'', \ldots\) von der \(\overline{\nu-1}^{\text{ten}}, \overline{\nu-2}^{\text{ten}} \ldots\) Art sind.

Es wird also bei dieser Auffassungsweise das Gebiet aller Punktmengen bestimmter Art als ein besonderes Genus innerhalb des Gebietes aller denkbaren Punktmengen betrachtet, von welchem Genus die sogenannten Punktmengen \(\nu^{\text{ter}}\) Art eine besondere Art ausmachen.

Ein Beispiel einer Punktmenge \(\nu^{\text{ter}}\) Art bietet schon ein einzelner Punkt dar, wenn seine Abscisse als Zahlengrösse \(\nu^{\text{ter}}\) Art, welche gewissen, leicht festzustellenden Bedingungen genügt, gegeben ist. Löst man nämlich alsdann diese Zahlengrösse in die Glieder (\(\nu - 1^{\text{ter}}\) \NFolio{M05a}{130}Art) der ihr entsprechenden Reihe auf, diese Glieder wieder in die sie constituirenden Glieder (\(\overline{\nu-2}^{\text{ter}}\) Art) u. s. f., so erhält man zuletzt eine unendliche Anzahl rationaler Zahlen; denkt man sich die diesen Zahlen entsprechende Punktmenge, so ist dieselbe von der \(\nu^{\text{ten}}\) Art\Fn{Dass dies nicht stets der Fall ist, möchte vielleicht noch ausdrücklich hervorgehoben zu werden verdienen. Im Allgemeinen kann die auf jene Weise aus einer Zahlengrösse \(\nu^{\text{ter}}\) Art hervorgehende Punktmenge sowohl von niederer, wie auch von höherer als der \(\nu^{\text{ten}}\) Art oder selbst gar nicht von bestimmter Art sein.}.

Nach diesen Vorbereitungen sind wir nun im Stande, den beabsichtigten Satz im folgenden § kurz anzugeben und zu beweisen.

\Head{\SecMark{M05a-s3}{§ 3}§ 3.}
\textbf{Theorem.} \emph{Wenn eine Gleichung besteht von der Form:}
\[0 = C_0 + C_1 + \cdots + C_n + \cdots \tag{I}\]
wo \(C_0 = \frac{1}{2} d_0\); \(C_n = c_n \sin nx + d_n \cos nx\), \emph{für alle Werthe von \(x\) mit Ausnahme derjenigen, welche den Punkten einer im Intervalle \(\left(0 \ldots (2\pi)\right)\) gegebenen Punktmenge \(P\) der \(\nu^{\text{ten}}\) Art entsprechen, wobei \(\nu\) eine beliebig grosse ganze Zahl bedeutet, so ist:}
\[d_0 = 0, \quad c_n = d_n = 0.\]

\emph{Beweis:} In diesem Beweise hat man, wie durch den Fortgang ersichtlich wird, wenn von \(P\) die Rede ist, nicht blos die gegebene Menge \(\nu^{\text{ter}}\) Art der Ausnahmepunkte im Intervalle \(\left(0 \ldots (2\pi)\right)\), sondern diejenige Menge im Auge, welche auf der ganzen, unendlichen Linie aus der periodischen Wiederholung jener hervorgeht.

Betrachten wir nun die Function:
\[F(x) = C_0 \frac{xx}{2} - C_1 - \frac{C_2}{4} - \cdots - \frac{C_n}{nn} - \cdots\]
Aus der Natur einer Punktmenge \(\nu^{\text{ter}}\) Art ergiebt sich leicht, dass ein Intervall \((\alpha \ldots \beta)\) vorhanden sein muss, in welchem kein Punkt der Menge \(P\) liegt; für alle Werthe von \(x\) in diesem Intervalle wird also wegen der vorausgesetzten Convergenz unserer Reihe (I) sein:
\[\lim (c_n \sin nx + d_n \cos nx) = 0,\]
mithin ist einem bekannten Satze gemäss (S. diese Annalen Bd. IV. Seite 139):
\[\lim c_n = 0, \quad \lim d_n = 0.\]
Die Function \(F(x)\) hat also (siehe: \Name{Riemann}. Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe § 8.) folgende Eigenschaften:

1) sie ist stetig in der Nähe eines jeden Werthes von \(x\).

2) es ist \(\lim \frac{F(x+\alpha) + F(x-\alpha) - 2F(x)}{\alpha\alpha} = 0\), wenn \(\lim \alpha = 0\) \NFolio{M05a}{131}für alle Werthe von \(x\), mit Ausnahme der den Punkten der Menge \(P\) entsprechenden Werthe.

3) es ist: \(\lim \frac{F(x+\alpha) + F(x-\alpha) - 2F(x)}{\alpha} = 0\), wenn \(\lim \alpha = 0\), für jeden Werth von \(x\), ohne Ausnahme.

Ich will nun zeigen, dass \(F(x) = cx + c'\) ist.

Dazu betrachte ich zuerst irgend ein Intervall \((p \ldots q)\), in welchem nur eine endliche Anzahl von Punkten der Menge \(P\) liegt; diese Punkte seien \(x_0, x_1, \ldots x_r\), ihrer Aufeinanderfolge nach geschrieben.

Ich behaupte, dass \(F(x)\) im Intervalle \((p \ldots q)\) linear ist; denn \(F(x)\) ist wegen der Eigenschaften 1) und 2) eine lineare Function in jedem der Intervalle, in welche \((p \ldots q)\) durch die Punkte \(x_0, x_1, \ldots x_r\) getheilt wird; da nämlich in keines dieser Intervalle Ausnahmepunkte fallen, so gelten hier die im Aufsatze (siehe Journal f. r. u. a. Mathematik Bd. 72, S. 159\Sic{c087}) angewandten Schlüsse; es bleibt daher nur übrig, die Identität dieser linearen Functionen nachzuweisen.

Ich will dies für je zwei benachbarte thun und wähle dazu die in den beiden Intervallen \((x_0 x_1)\)\Sic{c089} und \((x_1 \ldots x_2)\).

In \((x_0 \ldots x_1)\) sei \(F(x) = kx + l\).

In \((x_1 \ldots x_2)\) sei \(F(x) = k'x + l'\).

Wegen 1) ist \(F(x_1) = kx_1 + l\); ferner ist für hinreichend kleine Werthe von \(\alpha\):
\[F(x_1 + \alpha) = k'(x_1 + \alpha) + l'; \quad F(x_1 - \alpha) = k(x_1 - \alpha) + l.\]

Wegen 3) hat man also:
\[\lim \frac{(k'-k)x_1 + l' - l + \alpha(k'-k)}{\alpha} = 0, \text{ für } \lim \alpha = 0,\]
was nicht anders möglich ist, als wenn:
\[k = k', \quad l = l'.\]
Wir wollen der Uebersicht wegen das Resultat besonders hervorheben:

(\textsf{A}) „\emph{Ist \((p \ldots q)\) irgend ein Intervall, in welchem nur eine endliche Anzahl von Punkten der Menge \(P\) liegt, so ist \(F(x)\) in diesem Intervalle linear.}“

Weiter betrachte ich irgend ein Intervall \((p' \ldots q')\), welches nur eine endliche Anzahl von Punkten \(x_0', x_1', \ldots x_r'\) der ersten abgeleiteten Menge \(P'\) enthält; --- und behaupte zunächst, dass in jedem der Theilintervalle, in welche \((p \ldots q)\)\Sic{c088} durch die Punkte \(x_0', x_1', \ldots\) zerfällt, die Function \(F(x)\) linear ist, z. B. in \((x_0' \ldots x_1')\).

\Drawing{M05a_131}
Denn jedes dieser Theilintervalle enthält zwar im Allgemeinen unendlich viele Punkte aus \(P\), so dass das Resultat (\textsf{A}) nicht unmittelbar \NFolio{M05a}{132}auf dasselbe Anwendung findet; dagegen enthält jedes Intervall \((s \ldots t)\), welches ganz innerhalb \((x_0' \ldots x_1')\) fällt, nur eine endliche Anzahl von Punkten aus \(P\) (weil sonst zwischen \(x_0'\) und \(x_1'\) noch andere Punkte der Menge \(P'\) fallen würden), und die Function ist also in \((s \ldots t)\) wegen (\textsf{A}) linear. Indem man aber die Endpunkte \(s\) und \(t\) den Punkten \(x_0'\) und \(x_1'\) beliebig nahe bringen kann, wird ohne Weiteres geschlossen, dass die stetige Function \(F(x)\) auch linear ist in \((x_0' \ldots x_1')\).

Nachdem dies für jedes der Theilintervalle von \((p' \ldots q')\) nachgewiesen ist;\Sic{c090} erhält man durch dieselben Schlüsse, wie diejenigen, welche das Resultat (\textsf{A}) erzielten, Folgendes:

(\textsf{A}') „\emph{Ist \((p' \ldots q')\) irgend ein Intervall, in welchem nur eine endliche Anzahl von Punkten der Menge \(P'\) liegt, so ist \(F(x)\) in diesem Intervalle linear.}“

Der Beweis geht in diesem Sinne fort. \emph{Steht nämlich einmal fest, dass \(F(x)\) eine lineare Function ist in irgend einem Intervalle \((p^{(k)} \ldots q^{(k)})\), welches nur eine endliche Anzahl von Punkten aus der \(k^{\text{ten}}\) abgeleiteten Punktmenge \(P^{(k)}\) von \(P\) enthält, so folgert man ebenso wie bei dem Uebergange von} (\textsf{A}) \emph{zu} (\textsf{A}') \emph{weiter, dass \(F(x)\) auch eine lineare Function ist in irgend einem Intervalle \((p^{(k+1)} \ldots q^{(k+1)})\), welches nur eine endliche Anzahl von Punkten der \((k+1)^{\text{ten}}\) abgeleiteten Punktmenge \(P^{(k+1)}\) in sich fasst.}

Wir schliessen so durch eine endliche Anzahl von Uebergängen, dass \(F(x)\) in jedem Intervalle, welches nur eine endliche Anzahl von Punkten der Menge \(P^{(\nu)}\) enthält, linear ist. Nun ist aber die Menge \(P\) von der \(\nu^{\text{ten}}\) Art, wie vorausgesetzt wurde, es enthält mithin überhaupt ein beliebig in der Geraden angenommenes Intervall \((a \ldots b)\) nur eine endliche Anzahl Punkte aus \(P^{(\nu)}\). Es ist also \(F(x)\) linear in jedem willkürlich angenommenen Intervalle \((a \ldots b)\) und daraus folgt, wie leicht zu sehen, für \(F(x)\) die Form: \(F(x) = cx + c'\) für alle Werthe des \(x\). Nachdem dies dargethan ist, geht der Beweis in der nämlichen Weise weiter, wie in der schon zweimal citirten Abhandlung von dem Momente an, wo darin ebenfalls für \(F(x)\) die lineare Form nachgewiesen ist.

Dem hier bewiesenen Satze kann auch die folgende Fassung gegeben werden:

„\emph{Eine unstetige Function \(f(x)\), welche für alle Werthe von \(x\), welche den Punkten einer im Intervalle \(\left(0 \ldots (2\pi)\right)\) gegebenen Punktmenge \(P\) der \(\nu^{\text{ten}}\) Art entsprechen, von Null verschieden, oder unbestimmt, für alle übrigen Werthe des \(x\) aber gleich Null ist, kann durch eine trigonometrische Reihe nicht dargestellt werden.}“

\Sp{Halle}, den 8. Nov. 1871.

\selectlanguage{german}\frenchspacing
\UnitStart{M05b}{1}{1872b. Algebraische Notiz}{1}
\Source{Mathematische Annalen 5 (1872), pp. 133–134}
\NFolio{M05b}{133}\ChapTitle{Algebraische Notiz.}
\Center{Von \textsc{G. Cantor} in \textsc{Halle} a. d. S.}
In der Algebra wird häufig von dem Satze Gebrauch gemacht: „\emph{Wenn \(w_1, w_2, \ldots w_n\) von einander verschiedene gegebene Grössen sind, so lassen sich in dem linearen Ausdrucke:}
\[x_1 w_1 + x_2 w_2 + \cdots + x_n w_n\]
\emph{die unbestimmten Grössen \(x\) als ganze Zahlen stets so annehmen, dass derselbe für alle \(n! = N\) verschiedenen Permutationen, die man mit \(w_1, w_2, \ldots w_n\) vornehmen kann, von einander verschiedene Werthe annimmt.}“

Da von diesem Satze in den Lehrbüchern kein Beweis zu bemerken ist, so möge der folgende hier eine Stelle finden.

Man bezeichne die Differenzen von je zwei der \(N\) linearen Ausdrücke, welche aus dem gegebenen mittelst der \(N\) Permutationen der Grössen \(w_1, w_2, \ldots w_n\) hervorgehen, mit:
\[\begin{gathered} a = x_1 \alpha_1 + x_2 \alpha_2 + \cdots + x_n \alpha_n \\ b = x_1 \beta_1 + x_2 \beta_2 + \cdots + x_n \beta_n \\ \ldots \\ \ldots \end{gathered} \tag{\textsf{A}}\]
wo die \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) zum Theil gleich Null sind, zum Theil die Werthe \(w_\lambda - w_\mu\) haben.

Dies sind \(\frac{N(N-1)}{2} = \varrho\) neue lineare Ausdrücke, von welchen keiner, wie aus ihrer Entstehungsweise hervorgeht, identisch gleich Null ist und von welchen zu zeigen wäre, dass sie durch bestimmte ganzzahlige Werthe der \(x\) sämmtlich von Null verschieden gemacht werden können; ist dies nämlich nachgewiesen, so ist damit auch gezeigt, dass die \(N\) linearen Ausdrücke, von welchen wir ausgingen, von einander verschiedene Werthe bei ganzzahligen \(x\) annehmen können.

Man theile die \(\varrho\) Ausdrücke \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) folgenderweise in Gruppen.

Sei \(x'\) irgend eine der unbestimmten \(x\); dann bringe man in die \emph{erste Gruppe} sämmtliche Ausdrücke (\textsf{A}) (und es ist einleuchtend, dass \NFolio{M05b}{134}es solcher giebt), in welchen \(x'\) einen von Null verschiedenen Coefficienten hat.

Sei \(x'''\)\Sic{c091} eine der übrigen Unbestimmten, welche zum Mindesten in einem der übrig gebliebenen Ausdrücke (\textsf{A}) mit einem von Null verschiedenen Coefficienten behaftet ist; die \emph{zweite Gruppe} soll nun \emph{alle} die übrig gebliebenen Ausdrücke (\textsf{A}) aufnehmen, in welchen \(x''\) in dieser Weise vorkommt.

Sei \(x'''\) ein drittes \(x\), welches in einem der nun übrig gebliebenen Ausdrücke wirklich vorkommt; die \emph{dritte Gruppe} enthalte \emph{alle} diese Ausdrücke, in welchen \(x'''\) einen von Null verschiedenen Coefficienten besitzt.

In dieser Weise fahre man fort; dann gelangt man, wenn einmal auf diesem Wege die Ausdrücke (\textsf{A}) alle erschöpft sind, zu einer bestimmten Vertheilung derselben in eine Anzahl Gruppen, welche Anzahl mit \(\nu\) bezeichnet werde. Das Gruppirungsgesetz ist allgemein dieses:

\emph{Die Ausdrücke der \(\pi^{\text{ten}}\) Gruppe enthalten \(x^{(\pi)}\) mit Coefficienten, die von Null verschieden sind; dagegen enthalten sie die früheren Unbestimmten \(x', x'', \ldots x^{(\pi-1)}\) gar nicht oder was dasselbe ist mit Coefficienten die gleich Null sind.}

Wenn die \(\nu\) Unbestimmten \(x', x'', \ldots x^{(\nu)}\) \emph{nicht} sämmtliche \(x_1, x_2, \ldots x_n\) erschöpfen, so gebe man den übrigen irgend welche ganzzahlige Werthe.

Nun kann man \(x^{(\nu)}\) ganzzahlig so bestimmen, dass die Ausdrücke der \(\nu^{\text{ten}}\) Gruppe, welche ja \(x', x'', \ldots x^{(\nu-1)}\) nicht enthalten, sämmtlich von Null verschieden ausfallen; man hat zu dem Ende \(x^{(\nu)}\) ganzzahlig so gross zu nehmen, dass in allen Ausdrücken dieser Gruppe das \(x^{(\nu)}\) enthaltende Glied die bekannte Summe der übrigen numerisch überwiegt.

Alsdann kann man ebenso \(x^{(\nu-1)}\) ganzzahlig so nehmen, dass die Ausdrücke der \(\nu - 1^{\text{ten}}\) Gruppe von Null verschieden ausfallen; u. s. f. Zuletzt wird \(x'\) ganzzahlig so gewählt, dass die Ausdrücke der ersten Gruppe alle von Null verschieden werden.

Damit sind nun für \(x_1, x_2, \ldots x_n\) ganzzahlige Werthe gewonnen, für welche die Ausdrücke (\textsf{A}) sämmtlich von Null verschieden und die Ausdrücke, welche aus:
\[x_1 w_1 + x_2 w_2 + \cdots + x_n w_n\]
durch die \(N\) Permutationen der Grössen \(w\) hervorgehen, \emph{von einander} verschieden ausfallen.

\Sp{Halle}, den 1. Dec. 1871.

\selectlanguage{german}\frenchspacing
\UnitStart{H73}{1}{1873. Notizen über die Wahrscheinlichkeitsrechnung}{1}
\Source{Bericht über die Sitzungen der naturforschenden Gesellschaft zu Halle im Jahre 1873, pp. 34–42}
\NFolio{H73}{34}\Center{Herr \textsc{Cantor}}
\noindent hielt einen Vortrag, unter dem Titel:

\ChapTitle{Historische Notizen über die Wahrscheinlichkeitsrechnung.}
In den vier Jahren, welche ich die Ehre habe der naturforschenden Gesellschaft als Mitglied anzugehören, ist mir oft die Gelegenheit zu Theil geworden, bei den hier gehaltenen Vorträgen, Forschungen kennen zu lernen, welche zu ihrer Entwickelung mehr oder weniger mathematischer Begriffe und Methoden sich bedienen.

Bei gewissen Gebieten der Naturwissenschaft ist der hülfreiche, fördernde, oft unerlässliche Antheil der Mathematik seit langen Zeiten zugestanden; die Astronomie besteht in ihrer einen Hälfte aus analytischen Theorien, welche die sich ändernden Zustände des Weltraumes zu ihrem Gegenstande haben; in der Physik macht sich einerseits überall, wo man ein durch die Beobachtung gefundenes Gesetz \NFolio{H73}{35}in einen einfachen, durchsichtigen Ausdruck bringen will, das Bedürfniss nach der algebraischen Formel geltend, andrerseits wirkt aber die Mathematik, wenn man sie in ausgedehnterem Masse auf physikalische Daten anwendet, wahrhaft schöpferisch und lässt auf Thatsachen schliessen, die theils der Beobachtung entgangen sind, theils aber auch ein so complicirtes Gewebe haben, dass die Empirie, welche sie nachträglich zu bestätigen sucht, aus eigenem Antriebe schwerlich zu ihrer Entdeckung gelangt sein würde; die Chemie ist erst von der Zeit zu einer systematischen, sich mit ungewöhnlicher Schnelligkeit weiter entwickelnden Wissenschaft geworden, als man sich die Zusammensetzung der Naturkörper durch Auffindung der sogenannten Atomgewichte an bestimmten Zahlverhältnissen vergegenwärtigen konnte. Aber auch in den übrigen Zweigen der Naturwissenschaft macht sich, wie ich höre, theils der Einfluss der mathematischen Methode, theils das Bedürfniss nach ihrer Anwendung mehr und mehr geltend; ich glaubte daraus den Schluss ziehen zu dürfen, dass, neben den in diesen Sitzungen über alle Theile der Naturforschung sich verbreitenden Vorträgen, auch einmal ein solcher nicht ohne Interesse sein würde, in welchem ein für die Naturwissenschaft fruchtbringender Theil der Mathematik, die Wahrscheinlichkeitsrechnung von historischen Gesichtspuncten aus betrachtet wird.

Die Wahrscheinlichkeitsrechnung bietet der historischen Untersuchung ein nach vielen Beziehungen angenehm zu behandelndes Feld; über das Jahrhundert, in welchem ihre Entstehung allein gesucht werden kann, braucht man nicht zu streiten, denn, darüber sind alle Gelehrten einig, es ist das siebenzehnte, welches an grossen Denkern und an weittragenden Entdeckungen so reich erscheint, dass man geneigt wäre, es für das ruhmvollste von allen Jahrhunderten zu halten; die Nationen, welche einander den Besitz an geistigen Errungenschaften fortwährend streitig machen, erschweren uns die Betrachtung ebensowenig; denn sie können in diesem Falle nicht umhin, die Wiege der Wahrscheinlichkeitsrechnung in Frankreich zu erblicken, wo um die Mitte des siebenzehnten Jahrhunderts die beiden Gelehrten \emph{Fermat} und \emph{Pascal} im regen brieflichen Verkehr über mathematische Fragen auch auf solche Aufgaben verfielen, welche zu ihrer Lösung die Principien der Wahrscheinlichkeitsrechnung nöthig hatten und es stellte sich zu beider Genugthuung heraus, dass sie unabhängig von einander zu denselben gelangt waren; während die gleichzeitigen Erfinder der Differential- und Integralrechnung \emph{Isaac Newton} und \emph{Gottfried Leibniz} sich zu einem Prioritätsstreit haben hinreissen lassen, der, von ihren Schülern und Nachfolgern in erbitterter Weise fortgeführt, noch heutiges Tages in seinen Wirkungen bemerkbar ist und dem Historiker den Blick zu trüben gesucht, --- sehen wir die Begründer der Wahrscheinlichkeitsrechnung friedlich über ihren gemeinschaftlichen Fund sich freuen, um die Zukunft und um ihre Ansprüche an dieselbe wenig besorgt.

\emph{Pierre Fermat} (geb. in Beaumont de Lomagne bei Tolouse\Sic{c076} 1608, gest. in Toulouse 1665) war Rath am Parlamente dieser Stadt und soll in dieser Eigenschaft sich als Jurist einen bedeutenden Namen erworben haben. In den beiden Haupttheilen der Mathematik, in der Geometrie und Arithmetik, werden ihm die wichtigsten Entdeckungen verdankt, von welchen ich nur die Tangentenmethode, welche in ihrer allgemeinen Ausbildung zur Differential- und Integralrechnung führen musste und die nach ihm benannten Sätze in der Zahlentheorie erwähnen möchte, deren Beweise später so fruchtbringende Mühe den Mathematikern gekostet haben.~---

\emph{Blaise Pascal} (geb. in Clairmont\Sic{c077}-Ferrand 1623, gest. in Paris 1662) lebte ohne öffentliches Amt abwechselnd in Clermont, Rouen und Paris; seine gegen die sittenverderbende Lehre der Jesuiten gerichtete, \NFolio{H73}{36}noch bis auf den heutigen Tag wegen des vortrefflichen Stiles, der feinen Ironie und des witzigen, gewandten Vortrages vielgelesene Schrift, lettres provinciales, begründete eine neue Epoche in der Prosaliteratur; \emph{Pascals} eigentliche Stärke darf aber wohl in seinen mathematischen und mechanischen Arbeiten angenommen werden, von denen leider eine Theorie der Kegelschnitte verloren gegangen ist; als Erinnerung an letztere sehen wir in fast allen Darstellungen dieses Gegenstandes den sogenannten \emph{Pascal}'schen Satz den vornehmsten Platz einnehmen.~---

\emph{Pascal} und \emph{Fermat} sind also die Begründer der Wahrscheinlichkeitsrechnung; ihr Zusammengehen darin tritt besonders lebhaft an der folgenden Stelle in einem Briefe \emph{Pascals} an \emph{Fermat} hervor (d. d. 29. Juli 1654):

„Je ne doute plus maintenant que je ne sois dans la vérité, après la rencontre admirable ou\Sic{c081} je me trouve avec vous. Je vois bien que la vérité est la même à Toulouse et à Paris“.

Wir erfahren nun einen Umstand, welcher als besonderer Anlass dieser Besprechungen angesehen werden kann. Ein gewisser \emph{Chevalier de Meré}, Mann von Ansehen und von Geist, will bei einer das Würfelspiel betreffenden Aufgabe die Autorität des Mathematikers durchaus nicht anerkennen; er hat sich eine andere Lösung in den Kopf gesetzt und in der Meinung, sie sei die richtige, klagt er die Mathematik öffentlich an, dass sie sich selbst widerspreche. Es handelte sich um Folgendes. Wenn man mit \Sp{einem} Würfel viermal werfen darf, so kann man mit \Sp{Vortheil} darauf wetten, mindestens einmal die 6 zu werfen. Spielt man mit \Sp{zwei} Würfeln, so findet sich, dass man \Sp{nicht mit Vortheil} annehmen kann, eine doppelte 6 unter vier und zwanzig Würfen zu erhalten. Nichtsdestoweniger verhalten sich beim zweiten Spiele die Zahl 24 zu der Anzahl der möglichen Fälle 36, wie 4 zu 6, d. h. wie beim ersten Spiele die entsprechenden Zahlen; und dies wollte dem \emph{Chevalier} nicht einleuchten. \emph{Pascal} in seiner lebhaften Weise berichtet an \emph{Fermat} wie folgt:

„Je n'ai pas le temps de vous envoyer la démonstration d'une difficulté qui étonnait fort \emph{M. de Meré}; car il est très bon esprit, mais il n'est pas géomètre. C'est comme vous savez un grand defaut\Sic{c082}, et même il ne comprend pas qu'une ligne mathematique\Sic{c078} soit divisible à l'infini et croit fort bien entendre qu'elle est composée de points en nombre infini, et jamais je n'ai pu l'en tirer; si vous le pouviez faire on le rendrait parfait“; und nachdem er die Streitfrage gezeichnet, fährt er fort: „voila\Sic{c079} quel était son grand scandale, qui lui faisait dire hautement que les propositions n'étaient pas constantes et que l'Arithmetique\Sic{c080} se démentait.“

Der \emph{Chevalier de Meré} darf, wie ich glaube, allen Widersachern der exacten Forschung, und es giebt deren zu jeder Zeit und überall, als ein warnendes Beispiel hingestellt werden; denn es kann auch diesen leicht begegnen, dass genau an jener Stelle, wo sie der Wissenschaft die tödtliche Wunde zu geben suchen, ein neuer Zweig derselben, schöner, wenn möglich, und zukunftreicher als alle früheren, rasch vor ihren Augen aufblüht, --- wie die Wahrscheinlichkeitsrechnung vor den Augen des \emph{Chevalier de Meré}.~---

Sehen wir auf diese Weise \emph{Pascal} und \emph{Fermat} im brieflichen Verkehr das Fundament der nachherigen Wissenschaft legen und verschiedene, zum Theil complicirte Aufgaben derselben stellen und lösen, so sprechen sie sich doch so gut wie gar nicht über die von ihnen befolgten Principien aus, welche gewissermassen nur zwischen den Zeilen zu erkennen sind und es muss daher die erste systematische Zusammenstellung und Begründung derselben besonders hoch geachtet werden. Bereits nach 3 Jahren unternahm \NFolio{H73}{37}es \emph{Hugens} diese Lücke auszufüllen. Als Anhang zu \emph{Schootens} exercitationum mathematicarum libri quinque erschien sein tractatus de ratiociniis in ludo aleae. Hier werden die Grundsätze der Wahrscheinlichkeitsrechnung, freilich noch nicht in der einfachsten Weise, entwickelt; der Verfasser wendet sie hauptsächlich auf die mit Würfeln angestellten Spiele an; er bezieht sich auf die Arbeiten seiner Vorgänger, musste jedoch fast ganz von vorn anfangen, weil sich jene über ihre Methoden nicht ausgesprochen hatten. In der Einleitung zum \emph{Hugens}'schen Werke heisst es: „Sciendum vero, quod jam pridem inter praestantissimos tota Gallia geometras calculus hic agitatus fuerit, ne quis indebitam mihi primae inventionis gloriam hac in re tribuat. Caeterum illi, dificillimis\Sic{c083} quibusque quaestionibus se invicem exercere soliti, methodum suam quisque occultam retinuere, adeo ut a primis elementis universam hanc materiam evolvere mihi necesse fuerit.“

Zu den frühesten Documenten der Wahrscheinlichkeitsrechnung gehört auch ein Brief des Amsterdamer Philosophen \emph{Benedictus de Spinoza} (geb. in Amsterdam 1632, gest. im Haag 1677). Während seines einsamen Landlebens in Voorburg löst er eine ihm von einem Freunde gestellte arithmetische Aufgabe und theilt demselben seine Lösung mit. Der Brief (in der \emph{Bruder}schen Ausgabe von \emph{Sp.}'s Werken der 43.) ist datirt den 1. October 1666; sehen wir uns seinen Inhalt genauer an, so finden wir darin gewisse Grundsätze der Wahrscheinlichkeitsrechnung mit der diesem Philosophen eigenen, fast unerreichbaren Strenge der Begriffsconstruction kurz enthalten. Ich muss es den Kennern überlassen, zu entscheiden, ob \emph{Spinoza} in den Briefwechsel zwischen \emph{Pascal} und \emph{Fermat} eingeweiht gewesen, ob er den \emph{Hugens}schen Tractat gekannt hat, oder ob er unabhängig von allen Vorgängern zu seinen Resultaten gelangt ist.~---

Wenn man das Wesen der Wahrscheinlichkeitsrechnung auf eine einfache und zugleich allgemeine Weise bezeichnen will, so muss man es in dem Grundsatze erblicken, dass die mathematische Wahrscheinlichkeit für den Eintritt eines erwarteten Ereignisses durch einen ächten Bruch gemessen wird, dessen Nenner die Anzahl aller denkbaren, sowohl günstigen, wie ungünstigen Fälle, welche eintreten können, dessen Zähler aber nur die Anzahl der dem Ereignisse günstigen Fälle angiebt, vorausgesetzt, dass ein jeder von den sämmtlichen, in Betracht zu ziehenden Fällen, mit Rücksicht auf unseren Wissenszustand, gleich möglich ist. --- Man ist also bei der Bestimmung der Wahrscheinlichkeit eines Ereignisses auf die Berechnung vom Zähler und Nenner derselben angewiesen, was je nach der Natur der betreffenden Aufgabe verschiedene Hülfsmittel erfordert.

\emph{Jacob Bernouilli} (geb. in Basel 1654, gest. in Basel 1705) hat in seinem Werke Ars conjectandi, welches nach seinem Tode von seinem Sohne \emph{Nikolaus} 1713 herausgegeben worden ist, die Berechnung der Wahrscheinlichkeiten für die bei den Hazardspielen denkbaren Aufgaben allgemein durchzuführen gesucht; er bemerkte, dass sie auf die Aufgabe zurückkommt, aus gegebenen Elementen nach einem vorgeschriebenen Modus alle möglichen Zusammenstellungen zu bilden; von den verschiedenen Modis, welche dabei erdacht werden können, wurden die häufigst vorkommenden ins Auge gefasst, die Permutationen, Combinationen und Variationen genannt und in dem zweiten Theile seines Buches ausführlich behandelt werden; in den ersten Theil desselben nahm er den \emph{Hugens}schen Tractat auf, dem er eigene Bemerkungen hinzufügte; der dritte Theil ist den Anwendungen auf das Hazardspiel gewidmet; der vierte Theil des unvollendet gebliebenen Werkes kann als der bedeutendste von allen betrachtet werden; wir sehen \emph{Bernouilli} hier ganz neue Bahnen betreten, welche, für alle späteren Bearbeitungen massgebend, der jungen \NFolio{H73}{38}Wissenschaft eine unvorhergesehene Tragweite und das unbestrittene Recht verschafften, in allen Gebieten des Lebens ein gewichtiges Wort mitreden zu dürfen.

Die Ueberschrift ist: „Pars quarta, tradens usum et applicationem praecedentis doctrinae in civilibus, moralibus et oeconomicis.“ Die Kapitel dieses Theiles sind folgendermassen betitelt:

„Cap. I. Praeliminaria quaedam de certitudine, probabilitate, necessitate et contingentia rerum.“

„Cap. II. De scientia et conjectura. De arte conjectandi. De argumentis conjecturarum. Axiomata quaedam generalia huc pertinentia.“

„Cap. III. De variis argumentorum generibus, et quomodo eorum pondera aestimentur ad supputandas rerum probabilitates.“

„Cap. IV. De duplici modo investigandi numeros casuum. Quid sentiendum de illo, qui instituitur per experimenta, Problema singulare eam in rem propositum.“

Wenn wir in der Gegenwart alle weisen Staatsverwaltungen der Wahrscheinlichkeitsrechnung als eines sicheren, zuverlässigen Instrumentes sich bedienen sehen, wenn wir bemerken, dass die modernen volkswirthschaftlichen Theorien durch sie umgestaltet und gefördert werden, so können wir nicht ohne eine gewisse Genugthuung auf das Buch des Baseler Universitätslehrers blicken, wo in den hier bezeichneten Capiteln die praktische Seite der Wahrscheinlichkeitsrechnung zum ersten Male wissenschaftlich vorbereitet wird.

Nur an den mathematischen Theil dieser Arbeit möchte ich hier wenige Bemerkungen knüpfen; derselbe gipfelt in dem von \emph{Bernouilli} gefundenen Satze, welcher das Verhältniss der sogenannten Wahrscheinlichkeit a priori zu der Wahrscheinlichkeit a posteriori bestimmt. Viele Ereignisse haben ein so zusammengesetztes Gefüge, dass es nicht möglich ist, ihre Wahrscheinlichkeit direct, d. h. a priori anzugeben; \emph{Bernouilli} lehrt uns, wie sie a posteriori, d. h. durch Beobachtungen gefunden werden kann. Dieser Satz wird uns leicht verständlich durch ein Beispiel. Man denke sich eine Urne, welche schwarze und weisse Kugeln enthält. Wenn man weiss, dass die Anzahl der schwarzen Kugeln \(p\) ist, die Anzahl sämmtlicher Kugeln \(n\), so ist die Wahrscheinlichkeit \(w\) des Ziehens einer schwarzen Kugel \(w = \frac{p}{n}\), gleich der Anzahl der günstigen Fälle, dividirt durch die Anzahl aller Fälle.

Denken wir uns aber dieses Verhältniss der schwarzen zu allen in der Urne enthaltenen Kugeln unbekannt, so ziehen wir blind eine Anzahl von Malen, die ich \(n'\) nennen will, je eine Kugel, die jedesmal wieder in die Urne zurückgeworfen wird; hierbei möge \(p'\) die Anzahl angeben, wie oft eine schwarze Kugel gezogen worden ist; dann giebt uns der \emph{Bernouilli}sche Satz eine bestimmte Beziehung zwischen der gesuchten Wahrscheinlichkeit \(w = \frac{p}{n}\) und dem auf diese Weise durch Versuche auffindbaren Bruche \(\frac{p'}{n'}\) an; der Satz lautet:

Man kann die Wahrscheinlichkeit, dass der Bruch \(\frac{p'}{n'}\) von der Wahrscheinlichkeit \(w\) um weniger als eine beliebig vorgegebene Grösse abweicht, der Gewissheit beliebig nahe bringen, wenn nur die Anzahl \(n'\) der Versuche hinreichend vergrössert wird.~---

Hieraus folgt nun, dass man für die Wahrscheinlichkeit \(w\) eines Ereignisses annäherungsweise mit grosser Glaubwürdigkeit den aus der Beobachtung sich ergebenden Bruch \(\frac{p'}{n'}\) substituiren kann, wenn nur \(n'\) gross genug angenommen wird.~---

\NFolio{H73}{39}\emph{Bernouilli} legte diesem Resultate mit Recht einen um so grösseren Werth bei, als er zu dessen Begründung erhebliche Schwierigkeiten besiegen musste. Sein Beweis enthält zwar einige Beschränkungen, kann aber, wie ich gefunden habe, ohne das dabei befolgte Princip zu ändern, vollkommen strenge gemacht werden; er hat vor dem später durch \emph{Laplace} gelieferten den grossen Vorzug, dass in ihm nur die elementarsten Mittel zur Anwendung kommen. Es wird erzählt, dass \emph{Bernouilli}, obgleich er von der Bedeutung seiner Arbeit durchdrungen war, dieselbe 20 Jahre lang unter seinen Papieren habe liegen lassen.~---

Bereits im Jahre 1708 erschien der Essai d'analyse sur les jeux de hazard von \emph{Pierre Rémond de Montmort} (geb. in Paris 1678, gest. in Paris 1719), Canonicus an Notredame und Mitglied der Academie zu Paris. Obgleich der Herausgabe nach älter als die ars conjectandi, welche erst 1713 erschien, ist dieses Werk doch nicht unabhängig von dem \emph{Bernouilli}schen. Der Verfasser sagt, dass er die Anregung dazu dem verdanke, was er berichtweise über die \emph{Bernouilli}schen Forschungen erfahren habe und wir können uns über den Inhalt der \emph{Montmort}schen Arbeit dahin aussprechen, dass sie im Wesentlichen mit den drei ersten Theilen der ars conjectandi parallel geht.

Von \emph{Moivre} erschien 1711 (Phil. Trans.) eine Abhandlung de mensura sortis, welcher im Jahre 1718 die Schrift folgte: Doctrine of chances. \emph{Abraham de Moivre} (geb. in Vitry in der Champagne 1667, gest. in London 1754) verliess nach Aufhebung des Edictes von Nantes als Protestant sein Vaterland und lebte als Privatlehrer der Mathematik in London, wo er in die Royal Society aufgenommen wurde.~---

In den \emph{Moivre}schen Arbeiten sehen wir mehr als in allen früheren über die Wahrscheinlichkeitsrechnung das Wesentliche von dem Unwesentlichen geschieden; dem \emph{Hugens}schen Tractate gegenüber erscheinen seine Methoden als die mehr genuinen und im Vergleiche zu der ars conjectandi macht sich eine zum Theil gewandtere Analyse geltend.

Im Jahre 1740 erschien in London von \emph{Thom. Simpson} treatise on the nature and laws of chance; es ist derselbe \emph{Simpson}, welchem wir werthvolle Bereicherungen in der Geometrie verdanken; die sogenannten \emph{Simpson}schen Regeln haben die Lehre von der näherungsweisen Quadratur angebahnt.~---

Indem wir der Entwickelung der Wahrscheinlichkeitsrechnung weiter folgen, treten wir in die Epoche der französischen Revolution; die Gedankenrichtung, welche dieses Ereigniss vorbereitete und durch eine schonungslose, auf den Umsturz des Bestehenden hinzielende Critik der Zustände des staatlichen und des Familienlebens bezeichnet ist, konnte ein Instrument nicht ungenutzt lassen, welches, wie kein anderes, die Befähigung giebt, die verschiedensten Culturelemente allgemeinen Gesichtspuncten unterzuordnen. Zu den Lieblingsideen dieser Aufklärungszeit gehörte dann auch, dass die Wahrscheinlichkeitsrechnung einer der wichtigsten Gegenstände des öffentlichen Unterrichts sei, denn sie sei die Rechnung des gesunden Menschenverstandes, durch deren Belehrungen allein der falsche Einfluss von Hoffnung, Furcht und allen Gemüthsbewegungen auf unser Urtheil vernichtet und somit Vorurtheil und Aberglaube aus dem Urtheil im bürgerlichen Leben verdrängt werden könne.

Vornehmlich begegnet uns hier der zu den Girondisten gezählte Marquis \emph{de Condorcet} (geb. in Ribemont 1743, gest. in dem Gefängniss zu Bourg la Reine 1794), Mitglied und später Secretär der Pariser Academie. Sein Essai sur l'application de l'analyse à la probabilité des décisions rendues à la \NFolio{H73}{40}pluralité des voix. Paris 1784 zeichnet sich durch seinen philosophischen Gehalt sowohl, wie auch durch die Neuheit der darin behandelten Probleme aus.~---

Durch \emph{Pierre-Simon Comte de Laplace} (Beaumont en Auge 1749 --- Paris 1827) erhält die Wahrscheinlichkeitsrechnung eine ausserordentliche Vollendung in ihren analytischen Bestandtheilen und in ihren Anwendungen auf das Leben.

\emph{Laplace} war erst Lehrer der Mathematik an der Militärschule seiner Vaterstadt, dann in Paris Examinator beim k. Artilleriecorps und später Professor der Mathematik an der école normale, daneben Mitglied der Academie und des bureau des longitudes, auch unter der Consularregierung kurze Zeit Minister des Innern. Er hat zwei Werke über die Wahrscheinlichkeitsrechnung hinterlassen; das grössere, die Théorie analytique des probabilités (Paris 1812) widmete er, wie schon früher seinen Traité de mécanique céleste dem ersten Napoleon; in der Widmung heisst es:

„Ce calcul délicat s'étend aux questions les plus importantes de la vie, qui ne sont, en effet, pour la plupart, que des problèmes de probabilité. Il doit, sous ce rapport, interesser\Sic{c084} votre Majesté dont le génie sait si bien apprécier et si dignement encourager tout ce qui peut contribuer au progrès des lumières, et de la prosperité\Sic{c085} publique.“

Das zweite Werk ist sein: Essai philosophique sur les probabilités Paris 1814; hier sehen wir, dass \emph{Laplace} nicht nur Meister in der Behandlung der schwierigsten analytischen Fragen ist, sondern auch, dass es ihm, wie keinem andern gegeben war, dieselben Gegenstände gemeinfasslich in der vollendetsten Form zu behandeln.~---

Deutschland erhält einen entschiedenen Antheil an der Ausbildung der Wahrscheinlichkeitsrechnung erst durch \emph{Gauss}, welcher besonders eine Seite ihrer Anwendungen untersucht und begründet hat.

Stets, wenn in der Natur Grössenmessungen vorgenommen werden, sind die Resultate derselben mit Fehlern behaftet, die theils vom Zufalle herbeigeführt, theils von störenden äusseren Umständen abhängig sind, theils aber auch in den Täuschungen ihre Ursache haben, welchen wir selbst, unserer Natur nach, beim Beobachten unterworfen sind.

Um nun diese Fehler, welche nach der einen oder andern Seite hin möglich sind, zu verkleinern, ist man schon frühe auf den Gedanken gekommen, eine und dieselbe Messung oder, allgemeiner gesprochen, ein und dasselbe System von Messungen öfter, als die Zahl der zu bestimmenden Grössen fordert und unter den verschiedensten Umständen vorzunehmen; die Resultate, welche man auf diese Weise erhält, sind nun zwar alle von dem richtigen aus den angeführten Gründen verschieden, aber es lässt sich annehmen, dass man durch eine verständige Combination derselben ein solches aus ihnen herleiten kann, welchem man eine grössere Glaubwürdigkeit beilegen muss, als jeder der ursprünglichen Messungen für sich.~---

In der Astronomie, wo das hier berührte Problem besonders dringend auftrat, hat bereits \emph{de Laplace} eine Methode entworfen, welche zu dem angegebenen Ziele führt.

\emph{Gauss} wandte zum ersten Male auf diese Aufgabe die Principien der Wahrscheinlichkeitsrechnung an und fand nicht nur eine einfachere Lösung derselben, sondern auch diejenige, welcher von allen möglichen die grösste Glaubwürdigkeit zukömmt. Die unter dem Namen: Methode der kleinsten Quadrate, von ihm begründete Näherungsmethode erschien zuerst als ein Bestandtheil seines grossen Werkes: Theoria \NFolio{H73}{41}motus corporum coelestium 1809, welches hauptsächlich der Bahnbestimmung der Planeten aus drei Bahnelementen gewidmet ist.

In den Jahren 1821, 1823 und 1826 widmete er dieser Theorie drei academische Abhandlungen: Theoria combinationis observationum erroribus minimis obnoxiae. Pars I. und II. und Supplementum theoriae combinationis observationum erroribus minimis obnoxiae.

Es liegt in der Aufgabe, welche ich mir gestellt, nur dasjenige kurz zu berühren, was in der Entwickelung der Wahrscheinlichkeitsrechnung als massgebend hervortritt; es sind aus diesem Grunde viele verdienstvolle Abhandlungen und Compendien von dieser Besprechung ausgeschlossen, die zur Vertiefung sowohl, wie zur Verbreitung der Wissenschaft Ausgezeichnetes beigetragen haben. --- Ich darf jedoch ein Moment nicht unerwähnt lassen, welches wesentlich zu unserer Wissenschaft gehört, ich meine ihre philosophische Begründung --- die Franzosen nennen es die Metaphysik der Wahrscheinlichkeitsrechnung.~---

Jede Wissenschaft, welche sich, wie die unsrige, auf Begriffe und Grundsätze stützt, die nicht blos spontan gebildet und mathematisch verwerthet werden, sondern auch eine gewisse reale Gültigkeit in Anspruch nehmen, so dass die Resultate der Rechnung eine Anwendung auf die Wirklichkeit erhalten sollen, jede derartige Wissenschaft erfordert nach Inhalt und Umfang eine philosophische Kritik. Die Mathematiker beschränken sich freilich in den meisten Fällen bei der Herleitung der Grundbegriffe, wie \Sp{mathematische Wahrscheinlichkeit}, \Sp{möglicher Fall}, \Sp{Gewissheit} und dergl., auf synthetische Begriffserklärungen, die Bedingungen ihrer Anwendbarkeit werden oft als etwas Selbstverständliches nicht weiter erörtert; um die fundamentalen Sätze, wie z. B. den für die Wahrscheinlichkeit zusammengesetzter Ereignisse zu beweisen, wird ein concreter Fall, wie etwa der einer Urne mit schwarzen und weissen Kugeln behandelt; und es wird manchmal stillschweigend die Richtigkeit derartiger Sätze auf Fälle übertragen, in welchen ihre Gültigkeit mindestens zweifelhaft ist.~---

Nirgends ist die Gelegenheit in dem Grade vorhanden, wie hier, die Kunst der Analysis in glänzender Weise zu entfalten; aber auch nirgends tritt der Fall häufiger auf, dass die mit Scharfsinn durchgeführte Rechnung von gar keinem Werthe ist, weil sie sich auf unrichtige Voraussetzungen stützt.~---

Die Wahrscheinlichkeitsrechnung hat also stets und besonders, wenn ihr ein neues Feld der Anwendung gegeben wird, eine Erörterung nöthig, worin die Gültigkeit ihrer Berechnungen genau festgestellt wird.~---

Diese Seite der Wissenschaft, nämlich ihre philosophische, finden wir denn auch von allen ihren Vertretern gewürdigt und gepflegt. \emph{Bernouilli} hat, wie wir sahen, das vierte Buch seiner ars conjectandi hauptsächlich der Kritik gewidmet; \emph{Condorcet} geht in seinem Werke von philosophischen Gesichtspuncten aus; \emph{Laplace} schrieb seinen Essai philosophique sur les probabilités; in \emph{Lacroix's} „Traité élémentaire du calcul des probabilités“ finden wir die philosophische Seite durchgehends vertreten. Hierbei bietet sich eine Bemerkung dar: die englischen und französischen Mathematiker gehen bei ihren philosophischen Betrachtungen zumeist von den Grundsätzen des \emph{Hume}'schen Scepticismus und des \emph{Locke}'schen Sensualismus aus; darnach finden wir bei ihnen auch die Begründung der Wahrscheinlichkeitsrechnung von diesen Gesichtspunkten aus; seitdem aber in Deutschland \emph{Kant} neue, die Erkenntniss betreffende Lehren angebahnt hat, wird auch die Wahrscheinlichkeitsrechnung im Kantischen Sinne kritisch untersucht und es sei mir in \NFolio{H73}{42}dieser Beziehung gestattet, nur an die Schrift von \emph{Jac. Fr. Fries} zu erinnern, betitelt: Versuch einer Kritik der Wahrscheinlichkeitsrechnung.

Obgleich ich nun mit \Sp{meinem} Versuche, aus den mir bekannt gewordenen Schriften und Ueberlieferungen ein flüchtiges Bild der Wissenschaft zu entwerfen, eigentlich zu Ende bin, kann ich der Versuchung doch nicht widerstehen, die Nützlichkeit und den Werth der Wahrscheinlichkeitsrechnung hervorzuheben, indem ich die Schlussworte aus dem essai philosophique von \emph{Laplace} in Uebersetzung hier anführe:

„Man sieht“, sagt er, „dass die Wahrscheinlichkeitsrechnung im Grunde nichts anderes ist, als der in Rechnung gebrachte gesunde Menschenverstand; sie lehrt dasjenige mit Genauigkeit bestimmen, was ein richtiger Verstand durch eine Art von Instinct fühlt, ohne sich immer Rechenschaft davon geben zu können. Sie lässt keine Willkühr bei der Wahl von Ansichten zu, da sie zeigt, welche von ihnen die glaubwürdigste sei. So bildet sie einen Ersatz für die natürliche Unwissenheit und Schwäche des menschlichen Geistes. Betrachtet man die analytischen Methoden, welche erst durch diese Theorie entstanden sind, die Wahrheit der Grundsätze, auf denen sie beruht, die feine und genaue Logik, welche ihr Gebrauch bei der Auflösung von Aufgaben erfordert, den Nutzen der auf sie gegründeten öffentlichen Anstalten und die Ausdehnung, welche sie auf die wichtigsten Aufgaben der Naturwissenschaft und der moralischen Wissenschaften erhalten hat und noch mehr erhalten kann; und berücksichtigt man zugleich, dass sie selbst bei Gegenständen, die der Rechnung nicht unterworfen werden können, die richtigsten Ansichten verschafft, welche die Urtheile darüber leiten können und dass sie vor verwirrenden Täuschungen sich hüten lehrt, so wird man einsehen, dass keine Wissenschaft des Nachdenkens würdiger ist und keine mit mehr Nutzen in das System des öffentlichen Unterrichts aufgenommen werden kann.“~---

\selectlanguage{german}\frenchspacing
\UnitStart{C77}{1}{1874. Alle reellen algebraischen Zahlen}{1}
\Source{Journal für die reine und angewandte Mathematik 77 (1874), pp. 258–262}
\NFolio{C77}{258}\ChapTitle{Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen.}
\Center{(Von Herrn \emph{Cantor} in Halle a. S.)}
Unter einer reellen algebraischen Zahl wird allgemein eine reelle Zahlgrösse \(\omega\) verstanden, welche einer nicht identischen Gleichung von der Form genügt:
\[a_0 \omega^{n} + a_1 \omega^{n-1} + \cdots + a_n = 0, \tag{1.}\]
wo \(n\), \(a_0\), \(a_1\), \(\cdots\) \(a_n\) ganze Zahlen sind; wir können uns hierbei die Zahlen \(n\) und \(a_0\) positiv, die Coefficienten \(a_0\), \(a_1\), \(\cdots\) \(a_n\) ohne gemeinschaftlichen Theiler und die Gleichung (1.) irreductibel denken; mit diesen Festsetzungen wird erreicht, dass nach den bekannten Grundsätzen der Arithmetik und Algebra die Gleichung (1.), welcher eine reelle algebraische Zahl genügt, eine völlig bestimmte ist; umgekehrt gehören bekanntlich zu einer Gleichung von der Form (1.) höchstens soviel reelle algebraische Zahlen \(\omega\), welche ihr genügen, als ihr Grad \(n\) angiebt. Die reellen algebraischen Zahlen bilden in ihrer Gesammtheit einen Inbegriff von Zahlgrössen, welcher mit \((\omega)\) bezeichnet werde; es hat derselbe, wie aus einfachen Betrachtungen hervorgeht, eine solche Beschaffenheit, dass in jeder Nähe irgend einer gedachten Zahl \(\alpha\) unendlich viele Zahlen aus \((\omega)\) liegen; um so auffallender dürfte daher für den ersten Anblick die Bemerkung sein, dass man den Inbegriff \((\omega)\) dem Inbegriffe aller ganzen positiven Zahlen \(\nu\), welcher durch das Zeichen \((\nu)\) angedeutet werde, eindeutig zuordnen kann, so dass zu jeder algebraischen Zahl \(\omega\) eine bestimmte ganze positive Zahl \(\nu\) und umgekehrt zu jeder positiven ganzen Zahl \(\nu\) eine völlig bestimmte reelle algebraische Zahl \(\omega\) gehört, dass also, um mit anderen Worten dasselbe zu bezeichnen, der Inbegriff \((\omega)\) in der Form einer unendlichen gesetzmässigen Reihe:
\[\omega_1, \omega_2, \cdots \omega_\nu, \cdots \tag{2.}\] \NFolio{C77}{259}gedacht werden kann, in welcher sämmtliche Individuen von \((\omega)\) vorkommen und ein jedes von ihnen sich an einer bestimmten Stelle in (2.), welche durch den zugehörigen Index gegeben ist, befindet. Sobald man ein Gesetz gefunden hat, nach welchem eine solche Zuordnung gedacht werden kann, lässt sich dasselbe nach Willkür modificiren; es wird daher genügen, wenn ich in \Go{de-C77-s1}{§. 1} denjenigen Anordnungsmodus mittheile, welcher, wie mir scheint, die wenigsten Umstände in Anspruch nimmt.

Um von dieser Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen eine Anwendung zu geben, füge ich zu dem \Go{de-C77-s1}{§. 1} den \Go{de-C77-s2}{§. 2} hinzu, in welchem ich zeige, dass, wenn eine beliebige Reihe reeller Zahlgrössen von der Form (2.) vorliegt, man in jedem vorgegebenen Intervalle \((\alpha\cdots\beta)\) Zahlen \(\eta\) bestimmen kann, welche nicht in (2.) enthalten sind; combinirt man die Inhalte dieser beiden Paragraphen, so ist damit ein neuer Beweis des zuerst von \emph{Liouville} bewiesenen Satzes gegeben, dass es in jedem vorgegebenen Intervalle \((\alpha\cdots\beta)\) unendlich viele transcendente, d. h. nicht algebraische reelle Zahlen giebt. Ferner stellt sich der Satz in \Go{de-C77-s2}{§. 2} als der Grund dar, warum Inbegriffe reeller Zahlgrössen, die ein sogenanntes Continuum bilden (etwa die sämmtlichen reellen Zahlen, welche \(\geqq 0\) und \(\leqq 1\) sind) sich nicht eindeutig auf den Inbegriff \((\nu)\) beziehen lassen; so fand ich den deutlichen Unterschied zwischen einem sogenannten Continuum und einem Inbegriffe von der Art der Gesammtheit aller reellen algebraischen Zahlen.

\Head{\SecMark{C77-s1}{§. 1}§. 1.}
Gehen wir auf die Gleichung (1.), welcher eine algebraische Zahl \(\omega\) genügt und welche nach den gedachten Festsetzungen eine völlig bestimmte ist, zurück, so möge die Summe der absoluten Beträge ihrer Coefficienten, vermehrt um die Zahl \(n-1\), wo \(n\) den Grad von \(\omega\) angiebt, die \emph{Höhe} der Zahl \(\omega\) genannt und mit \(N\) bezeichnet werden; es ist also, unter Anwendung einer üblich gewordenen Bezeichnungsweise:
\[N = n-1 + [a_0] + [a_1] + \cdots + [a_n]. \tag{3.}\]

Die Höhe \(N\) ist darnach für jede reelle algebraische Zahl \(\omega\) eine bestimmte positive ganze Zahl; umgekehrt giebt es zu jedem positiven ganzzahligen Werthe von \(N\) nur eine endliche Anzahl algebraischer reeller Zahlen mit der Höhe \(N\); die Anzahl derselben sei \(\varphi(N)\); es ist beispielsweise \NFolio{C77}{260}\(\varphi(1) = 1\); \(\varphi(2) = 2\); \(\varphi(3) = 4\). Es lassen sich alsdann die Zahlen des Inbegriffes \((\omega)\), d. h. sämmtliche algebraischen reellen Zahlen folgendermassen anordnen; man nehme als erste Zahl \(\omega_1\) die eine Zahl mit der Höhe \(N = 1\); lasse auf sie, der Grösse nach steigend, die \(\varphi(2) = 2\) algebraischen reellen Zahlen mit der Höhe \(N = 2\) folgen, bezeichne sie mit \(\omega_2\), \(\omega_3\); an diese mögen sich die \(\varphi(3) = 4\) Zahlen mit der Höhe \(N = 3\), ihrer Grösse nach aufsteigend, anschliessen; allgemein mögen, nachdem in dieser Weise sämmtliche Zahlen aus \((\omega)\) bis zu einer gewissen Höhe \(N = N_1\) abgezählt und an einen bestimmten Platz gewiesen sind, die reellen algebraischen Zahlen mit der Höhe \(N = N_1 + 1\) auf sie folgen und zwar der Grösse nach aufsteigend; so erhält man den Inbegriff \((\omega)\) aller reellen algebraischen Zahlen in der Form:
\[\omega_1, \omega_2, \cdots \omega_\nu, \cdots\]
und kann mit Rücksicht auf diese Anordnung von der \(\nu\)ten reellen algebraischen Zahl reden, wobei keine einzige aus dem Inbegriffe \((\omega)\) vergessen ist.~---

\Head{\SecMark{C77-s2}{§. 2}§. 2.}
Wenn eine nach irgend einem Gesetze gegebene unendliche Reihe von einander verschiedener reeller Zahlgrössen:
\[\omega_1, \omega_2, \cdots \omega_\nu, \cdots \tag{4.}\]
vorliegt, so lässt sich in jedem vorgegebenen Intervalle \((\alpha\cdots\beta)\) eine Zahl \(\eta\) (und folglich unendlich viele solcher Zahlen) bestimmen, welche in der Reihe (4.) nicht vorkommt; dies soll nun bewiesen werden.

Wir gehen zu dem Ende von dem Intervalle \((\alpha\cdots\beta)\) aus, welches uns beliebig vorgegeben sei, und es sei \(\alpha < \beta\); die ersten beiden Zahlen unserer Reihe (4.), welche im Innern dieses Intervalles (mit Ausschluss der Grenzen) liegen, mögen mit \(\alpha'\), \(\beta'\) bezeichnet werden, und es sei \(\alpha' < \beta'\); ebenso bezeichne man in unserer Reihe die ersten beiden Zahlen, welche im Innern von \((\alpha'\cdots\beta')\) liegen, mit \(\alpha''\), \(\beta''\), und es sei \(\alpha'' < \beta''\), und nach demselben Gesetze bilde man ein folgendes Intervall \((\alpha'''\cdots\beta''')\) u. s. w. Hier sind also \(\alpha'\), \(\alpha''\) \(\cdots\) der Definition nach bestimmte Zahlen unserer Reihe (4.), deren Indices im fortwährenden Steigen sich befinden, und das Gleiche gilt von den Zahlen \(\beta'\), \(\beta''\) \(\cdots\); ferner nehmen die Zahlen \(\alpha'\), \(\alpha''\), \(\cdots\) \NFolio{C77}{261}ihrer Grösse nach fortwährend zu, die Zahlen \(\beta'\), \(\beta''\), \(\cdots\) nehmen ihrer Grösse nach fortwährend ab; von den Intervallen \((\alpha\cdots\beta)\), \((\alpha'\cdots\beta')\), \((\alpha''\cdots\beta'')\), \(\cdots\) schliesst ein jedes alle auf dasselbe folgenden ein. --- Hierbei sind nun zwei Fälle denkbar.

\emph{Entweder} die Anzahl der so gebildeten Intervalle ist endlich; das letzte von ihnen sei \((\alpha^{(\nu)}\cdots\beta^{(\nu)})\); da im Innern desselben höchstens eine Zahl der Reihe (4.) liegen kann, so kann eine Zahl \(\eta\) in diesem Intervalle angenommen werden, welche nicht in (4.) enthalten ist, und es ist somit der Satz für diesen Fall bewiesen.~---

\emph{Oder} die Anzahl der gebildeten Intervalle ist unendlich gross; dann haben die Grössen \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), weil sie fortwährend ihrer Grösse nach zunehmen, ohne ins Unendliche zu wachsen, einen bestimmten Grenzwerth \(\alpha^{\infty}\); ein gleiches gilt für die Grössen \(\beta\), \(\beta'\), \(\beta''\), \(\cdots\), weil sie fortwährend ihrer Grösse nach abnehmen, ihr Grenzwerth sei \(\beta^{\infty}\); ist \(\alpha^{\infty} = \beta^{\infty}\) (ein Fall, der bei dem Inbegriffe \((\omega)\) aller reellen algebraischen Zahlen stets eintritt), so überzeugt man sich leicht, wenn man nur auf die Definition der Intervalle zurückblickt, dass die Zahl \(\eta = \alpha^{\infty} = \beta^{\infty}\) nicht in unserer Reihe enthalten sein kann\Fn{Wäre die Zahl \(\eta\) in unserer Reihe enthalten, so hätte man \(\eta = \omega_p\), wo \(p\) ein bestimmter Index ist; dies ist aber nicht möglich, denn \(\omega_p\) liegt \Sp{nicht} im Innern des Intervalles \((\alpha^{(p)}\ldots\beta^{(p)})\), während die Zahl \(\eta\) ihrer Definition nach im Innern dieses Intervalles liegt.}; ist aber \(\alpha^{\infty} < \beta^{\infty}\), so genügt jede Zahl \(\eta\) im Innern des Intervalles \((\alpha^{\infty}\cdots\beta^{\infty})\) oder auch an den Grenzen desselben der gestellten Forderung, nicht in der Reihe (4.) enthalten zu sein.~---

Die in diesem Aufsatze bewiesenen Sätze lassen Erweiterungen nach verschiedenen Richtungen zu, von welchen hier nur eine erwähnt sei:

„Ist \(\omega_1\), \(\omega_2\), \(\cdots\) \(\omega_n\), \(\cdots\) eine endliche oder unendliche Reihe von einander linear unabhängiger Zahlen (so dass keine Gleichung von der Form \(a_1 \omega_1 + a_2 \omega_2 + \cdots + a_n \omega_n = 0\) mit ganzzahligen Coefficienten, die nicht sämmtlich verschwinden, möglich ist) und denkt man sich den Inbegriff \((\Omega)\) aller derjenigen Zahlen \(\Omega\), welche sich als rationale Functionen mit ganzzahligen Coefficienten aus den gegebenen Zahlen \(\omega\) darstellen lassen, so giebt es in jedem Intervalle \((\alpha\cdots\beta)\) unendlich viele Zahlen, die nicht in \((\Omega)\) enthalten sind.“

In der That überzeugt man sich durch eine ähnliche Schlussweise, \NFolio{C77}{262}wie in \Go{de-C77-s1}{§. 1}, dass der Inbegriff \((\Omega)\) sich in der Reihenform:
\[\Omega_1, \Omega_2, \cdots \Omega_\nu, \cdots\]
auffassen lässt, woraus, mit Rücksicht auf diesen \Go{de-C77-s2}{§. 2}, die Richtigkeit des Satzes folgt.

Ein ganz specieller Fall des hier angeführten Satzes (in welchem die Reihe \(\omega_1\), \(\omega_2\), \(\cdots\) \(\omega_n\) \(\cdots\) eine endliche und der Grad der rationalen Functionen, welche den Inbegriff \((\Omega)\) liefern, ein vorgegebener ist) ist, unter Zurückführung auf \emph{Galois}sche Principien, von Herrn \emph{B. Minnigerode} bewiesen worden. (Siehe Math. Annalen von \emph{Clebsch} und \emph{Neumann}, Bd. IV. S. 497.)

Berlin, den 23. December 1873.

\selectlanguage{german}\frenchspacing
\UnitStart{C84}{1}{1878. Ein Beitrag zur Mannigfaltigkeitslehre}{1}
\Source{Journal für die reine und angewandte Mathematik 84 (1878), pp. 242–258}
\NFolio{C84}{242}\ChapTitle{Ein Beitrag zur Mannigfaltigkeitslehre.}
\Center{(Von Herrn \emph{G. Cantor} in Halle.)}
Wenn zwei wohldefinirte Mannigfaltigkeiten \(M\) und \(N\) sich eindeutig und vollständig, Element für Element, einander zuordnen lassen (was, wenn es auf eine Art möglich ist, immer auch noch auf viele andere Weisen geschehen kann), so möge für das Folgende die Ausdrucksweise gestattet sein, dass diese Mannigfaltigkeiten \emph{gleiche Mächtigkeit} haben, oder auch, dass sie \emph{äquivalent} sind. Unter einem \emph{Bestandtheil} einer Mannigfaltigkeit \(M\) verstehen wir jede andere Mannigfaltigkeit \(M'\), deren Elemente zugleich Elemente von \(M\) sind. Sind die beiden Mannigfaltigkeiten \(M\) und \(N\) nicht von gleicher Mächtigkeit, so wird entweder \(M\) mit einem Bestandtheile von \(N\) oder es wird \(N\) mit einem Bestandtheile von \(M\) gleiche Mächtigkeit haben; im ersteren Falle nennen wir die Mächtigkeit von \(M\) kleiner, im zweiten Falle nennen wir sie grösser als die Mächtigkeit von \(N\).

Wenn die zu betrachtenden Mannigfaltigkeiten \emph{endliche}, d. h. aus einer endlichen Anzahl von Elementen bestehende sind, so entspricht, wie leicht zu sehen, der Begriff der Mächtigkeit dem der \emph{Anzahl} und folglich dem der \emph{ganzen positiven Zahl}, da nämlich zweien solchen Mannigfaltigkeiten dann und nur dann gleiche Mächtigkeit zukommt, wenn die Anzahl ihrer Elemente die gleiche ist. Ein Bestandtheil einer endlichen Mannigfaltigkeit hat immer eine kleinere Mächtigkeit als die Mannigfaltigkeit selbst; dieses Verhältniss hört gänzlich auf bei den \emph{unendlichen}, d. i. aus einer unendlichen Anzahl von Elementen bestehenden Mannigfaltigkeiten. Aus dem Umstande allein, dass eine unendliche Mannigfaltigkeit \(M\) ein Bestandtheil einer andern \(N\) ist oder einem solchen eindeutig und vollständig zugeordnet werden kann, darf keineswegs geschlossen werden, dass ihre Mächtigkeit kleiner ist als die von \(N\); dieser Schluss ist nur dann berechtigt, wenn man weiss, dass die Mächtigkeit von \(M\) nicht gleich ist derjenigen von \(N\); ebensowenig darf der Umstand, dass \(N\) ein Bestandtheil von \(M\) ist oder einem solchen eindeutig und vollständig zugeordnet werden kann, als ausreichend dafür betrachtet werden, dass die Mächtigkeit von \(M\) grösser sei, als die von \(N\).

Um an ein einfaches Beispiel zu erinnern, sei \(M\) die Reihe der positiven, \NFolio{C84}{243}ganzen Zahlen \(\nu\), \(N\) die Reihe der positiven geraden ganzen Zahlen \(2\nu\); hier ist \(N\) ein Bestandtheil von \(M\) und nichtsdestoweniger sind \(M\) und \(N\) von gleicher Mächtigkeit.

Die Reihe der positiven, ganzen Zahlen \(\nu\) bietet, wie sich leicht zeigen lässt, die kleinste von allen Mächtigkeiten dar, welche bei unendlichen Mannigfaltigkeiten vorkommen. Nichtsdestoweniger ist die Klasse der Mannigfaltigkeiten, welche diese kleinste Mächtigkeit haben, eine ausserordentlich reiche und ausgedehnte. Zu dieser Klasse gehören beispielsweise alle diejenigen Mannigfaltigkeiten, welche Herr \emph{R. Dedekind} in seinen werthvollen und schönen Untersuchungen über die algebraischen Zahlen „\emph{endliche Körper}“ nennt (Man vergl. \emph{Dirichlet}s Vorlesungen über Zahlentheorie, zweite Auflage, Braunschweig 1871, S. 425 f.); ferner sind hier diejenigen, zuerst von mir in Betracht gezogenen, Mannigfaltigkeiten anzuführen, welche ich „\emph{Punktmengen der \(\nu^{\text{ten}}\) Art}“ genannt habe (Man vergl. Mathematische Annalen von \emph{Clebsch} und \emph{Neumann}, Bd. V. S. 129). Jede als einfach unendliche Reihe, mit dem allgemeinen Gliede \(a_\nu\), auftretende Mannigfaltigkeit gehört offenbar hierher; aber auch die Doppelreihen und allgemein die \(n\)-fachen Reihen mit dem allgemeinen Gliede \(a_{\nu_1, \nu_2, \ldots \nu_n}\) (wo \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_n\) unabhängig von einander alle positiven ganzen Zahlen durchlaufen) sind von dieser Klasse. Bei einer früheren Gelegenheit wurde sogar bewiesen, dass der Inbegriff \((\omega)\) aller reellen (und man könnte auch hinzufügen: aller complexen) algebraischen Zahlen in Form einer Reihe, mit dem allgemeinen Gliede \(\omega_\nu\), gedacht werden kann, was nichts anderes heisst, als, dass die Mannigfaltigkeit \((\omega)\) sowohl, wie auch jeder unendliche Bestandtheil derselben die Mächtigkeit der ganzen Zahlenreihe haben.

In Bezug auf die Mannigfaltigkeiten dieser Klasse gelten die folgenden, leicht zu beweisenden Sätze:

„Ist \(M\) eine Mannigfaltigkeit von der Mächtigkeit der positiven, ganzen Zahlenreihe, so hat auch jeder unendliche Bestandtheil von \(M\) gleiche Mächtigkeit mit \(M\).“

„Ist \(M'\), \(M''\), \(M'''\), \(\ldots\) eine endliche oder einfach unendliche Reihe von Mannigfaltigkeiten, von denen jede die Mächtigkeit der positiven, ganzen Zahlenreihe besitzt, so hat auch die Mannigfaltigkeit \(M\), welche aus der Zusammenfassung von \(M'\), \(M''\), \(M'''\), \(\ldots\) entsteht, dieselbe Mächtigkeit.“

Im Folgenden sollen nun die sogenannten stetigen, \(n\)-fachen Mannigfaltigkeiten hinsichtlich ihrer Mächtigkeit untersucht werden.

\NFolio{C84}{244}Die Forschungen, welche \emph{Riemann}\Fn{Man vergl. \emph{Riemann}s gesammelte mathematische Werke. Leipzig 1876. S. 254 f.} und \emph{Helmholtz}\Fn{Man vergl. \emph{Helmholtz}: „Ueber die thatsächlichen Grundlagen der Geometrie“. Heidelberger Jahrbücher 1868, No. 46 und 47 und: „Ueber die Thatsachen, welche der Geometrie zu Grunde liegen“. Göttinger Nachrichten 1868, No. 9; desselben Verfassers populäre Vorträge, Heft III, Braunschweig 1876, S. 21 f.} und nach ihnen andere\Fn{Man vergl. \emph{J. Rosanes}, über die neuesten Untersuchungen in Betreff unserer Anschauung vom Raume. Breslau, 1871, S. 13. --- \emph{O. Liebmann}, zur Analysis der Wirklichkeit. Strassburg, 1876, S. 58. --- \emph{B. Erdmann}, die Axiome der Geometrie. Leipzig, 1877, S. 45.} über die Hypothesen, welche der Geometrie zu Grunde liegen, angestellt haben, gehen bekanntlich von dem Begriffe einer \(n\)-fach ausgedehnten, stetigen Mannigfaltigkeit aus und setzen das wesentliche Kennzeichen derselben in den Umstand, dass ihre Elemente von \(n\) von einander unabhängigen, reellen, stetigen Veränderlichen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) abhängen, so dass zu jedem Elemente der Mannigfaltigkeit ein zulässiges Werthsystem \(x_1\), \(x_2\), \(\ldots\) \(x_n\), aber auch umgekehrt zu jedem zulässigen Werthsysteme \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ein gewisses Element der Mannigfaltigkeit gehört. Meist stillschweigend wird, wie aus dem Verlaufe jener Untersuchungen hervorgeht, ausserdem die \emph{Voraussetzung} gemacht, dass die zu Grunde gelegte \emph{Correspondenz} der Elemente der Mannigfaltigkeit und des Werthsystemes \(x_1\), \(x_2\), \(\ldots\) \(x_n\) eine stetige sei, so dass jeder unendlich kleinen Aenderung des Werthsystemes \(x_1\), \(x_2\) \(\ldots\) \(x_n\) eine unendlich kleine Aenderung des entsprechenden Elementes und umgekehrt jeder unendlich kleinen Aenderung des Elementes eine ebensolche Werthänderung seiner Coordinaten entspricht. Ob diese Voraussetzung als ausreichend zu betrachten, oder ob sie durch noch speciellere Bedingungen zu ergänzen sei, damit die beabsichtigte Begriffsbildung der \(n\)-fachen, stetigen Mannigfaltigkeit als eine gegen jeden Widerspruch gesicherte, in sich gefestigte betrachtet werden kann\Fn{Die Beantwortung dieser Frage, auf welche wir bei einer anderen Gelegenheit zurückkommen werden, scheint mir keinen nennenswerthen Schwierigkeiten zu begegnen.}, --- möge zunächst dahingestellt bleiben; hier soll allein gezeigt werden, dass wenn sie fallen gelassen wird, d. i. wenn hinsichtlich der Correspondenz zwischen der Mannigfaltigkeit und ihren Coordinaten keinerlei Beschränkung gemacht wird, alsdann jenes von den Autoren als wesentlich bezeichnete Merkmal (wonach eine \(n\)-fache stetige Mannigfaltigkeit eine solche ist, deren Elemente aus \(n\) von einander unabhängigen reellen, stetigen Coordinaten sich bestimmen lassen) durchaus hinfällig wird.

Wie unsere Untersuchung zeigen wird, ist es sogar möglich, die \NFolio{C84}{245}Elemente einer \(n\)-fach ausgedehnten stetigen Mannigfaltigkeit durch eine einzige, reelle stetige Coordinate \(t\) eindeutig und vollständig zu bestimmen. Daraus folgt alsdann, dass wenn für die Art der Correspondenz keine Voraussetzungen gestellt werden, die Anzahl der unabhängigen, stetigen, reellen Coordinaten, welche zur eindeutigen und vollständigen Bestimmung der Elemente einer \(n\)-fach ausgedehnten stetigen Mannigfaltigkeit zu benutzen sind, auf jede vorgegebene Zahl gebracht werden kann und also \emph{nicht} als unveränderliches Merkmal einer gegebenen Mannigfaltigkeit anzusehen ist. Indem ich mir die Frage vorlegte, ob eine stetige Mannigfaltigkeit von \(n\) Dimensionen sich eindeutig und vollständig einer stetigen Mannigfaltigkeit von nur einer Dimension zuordnen lässt, so dass jedem Elemente der einen von ihnen ein und \emph{nur} ein Element der andern entspricht, fand es sich, dass diese Frage bejaht werden muss.

Es lässt sich demnach eine stetige Fläche eindeutig und vollständig auf eine stetige Linie beziehen, das Gleiche gilt von stetigen Körpern und von stetigen Gebilden mit beliebig vielen Dimensionen.

Unter Anwendung der oben eingeführten Ausdrucksweise können wir daher sagen, dass die Mächtigkeit eines beliebigen stetigen, \(n\)-fach ausgedehnten Gebildes \emph{gleich} ist der Mächtigkeit einer einfach ausgedehnten stetigen Mannigfaltigkeit, wie beispielsweise einer begränzten, stetigen geraden Strecke.

\Head{\SecMark{C84-s1}{§. 1}§. 1.}
Da zwei stetige Gebilde von \emph{gleicher} Dimensionenzahl sich mittelst analytischer Functionen auf einander eindeutig und vollständig beziehen lassen, so kommt bei dem von uns verfolgten Zwecke (nämlich die Möglichkeit eindeutiger und vollständiger Zuordnungen von stetigen Gebilden mit verschiedener Dimensionenzahl nachzuweisen), wie man leicht einsieht, \emph{Alles} auf den Beweis des folgenden Satzes an:

(A.) „Sind \(x_1\), \(x_2\), \(\ldots\) \(x_n\) \(n\) von einander unabhängige, veränderliche reelle Grössen, von denen jede alle Werthe, die \(\geqq 0\) und \(\leqq 1\) sind, annehmen kann, und ist \(t\) eine andere Veränderliche mit dem gleichen Spielraum \((0 \leqq t \leqq 1)\), so ist es möglich, die eine Grösse \(t\) dem Systeme der \(n\) Grössen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) so zuzuordnen, dass zu jedem bestimmten Werthe von \(t\) ein bestimmtes Werthsystem \(x_1\), \(x_2\), \(\ldots\) \(x_n\) und umgekehrt zu jedem bestimmten Werthsysteme \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ein gewisser Werth von \(t\) gehört.“

\NFolio{C84}{246}Als Folge dieses Satzes stellt sich alsdann der von uns in Aussicht genommene andere dar:

(B.) „Eine nach \(n\) Dimensionen ausgedehnte stetige Mannigfaltigkeit lässt sich eindeutig und vollständig einer stetigen Mannigfaltigkeit von einer Dimension zuordnen; zwei stetige Mannigfaltigkeiten, die eine von \(n\), die andere von \(m\) Dimensionen, wo \(n \gtreqqless m\), haben gleiche Mächtigkeit; die Elemente einer nach \(n\) Dimensionen ausgedehnten, stetigen Mannigfaltigkeit lassen sich durch eine einzige stetige, reelle Coordinate \(t\) eindeutig bestimmen, sie lassen sich aber auch durch ein System von \(m\) stetigen Coordinaten \(t_1\), \(t_2\), \(\ldots\) \(t_m\) eindeutig und vollständig bestimmen.“

\Head{\SecMark{C84-s2}{§. 2}§. 2.}
Zum Beweise von (A.) gehen wir von dem bekannten Satze aus, dass jede \emph{irrationale} Zahl \(e \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\) sich auf eine völlig bestimmte Weise in der Form eines unendlichen Kettenbruches:
\[e = \frac{1}{\alpha_1 + \frac{1}{\alpha_2 + \ddots + \frac{1}{\alpha_\nu + \ddots}}} = (\alpha_1, \alpha_2, \ldots, \alpha_\nu, \ldots)\]
darstellen lässt, wo die \(\alpha_\nu\) positive, ganze rationale Zahlen sind.

Zu jeder irrationalen Zahl \(e \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\) gehört eine bestimmte unendliche Reihe von positiven ganzen Zahlen \(\alpha_\nu\) und umgekehrt bestimmt eine jede solche Reihe eine gewisse irrationale Zahl \(e \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\).

Sind nun \(e_1\), \(e_2\), \(\ldots\) \(e_n\) \(n\) von einander unabhängige veränderliche Grössen, von denen jede alle irrationalen Zahlwerthe des Intervalles \((0\ldots 1)\), und einen jeden von diesen nur einmal annehmen kann, so setze man:
\[\begin{aligned} e_1 &= (\alpha_{1,1}, \alpha_{1,2}, \ldots, \alpha_{1,\nu}, \ldots), \\ & \cdots \\ e_\mu &= (\alpha_{\mu,1}, \alpha_{\mu,2}, \ldots, \alpha_{\mu,\nu}, \ldots), \\ & \cdots \\ e_n &= (\alpha_{n,1}, \alpha_{n,2}, \ldots, \alpha_{n,\nu}, \ldots); \end{aligned}\]
diese \(n\) irrationalen Zahlen bestimmen eindeutig eine \(\overline{n+1}^{\text{te}}\) irrationale Zahl \(d \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\):
\[d = (\beta_1, \beta_2, \ldots, \beta_\nu, \ldots),\] \NFolio{C84}{247}wenn man zwischen den Zahlen \(\alpha\) und \(\beta\) folgende Beziehung festsetzt:
\[\beta_{(\nu-1)n+\mu} = \alpha_{\mu,\nu} \quad \left\{\begin{aligned} \mu &= 1, 2, \ldots n, \\ \nu &= 1, 2, \ldots \infty. \end{aligned}\right. \tag{1.}\]
Aber auch umgekehrt: wenn man von einer irrationalen Zahl \(d \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\) ausgeht, so bestimmt dieselbe die Reihe der \(\beta_\nu\) und vermöge (1.) auch die Reihen der \(\alpha_{\mu,\nu}\), d. h. \(d\) bestimmt eindeutig das System der \(n\) irrationalen Zahlen \(e_1\), \(e_2\), \(\ldots\) \(e_n\). Aus dieser Betrachtung ergiebt sich zunächst der folgende Satz:

(C.) „Sind \(e_1\), \(e_2\), \(\ldots\) \(e_n\) \(n\) von einander unabhängige veränderliche Grössen, von denen eine jede alle irrationalen Zahlwerthe des Intervalles \((0\ldots 1)\) annehmen kann, und ist \(d\) eine andere Veränderliche mit dem gleichen Spielraum, wie jene, so ist es möglich die eine Grösse \(d\) und das System der \(n\) Grössen \(e_1\), \(e_2\), \(\ldots\) \(e_n\) eindeutig und vollständig einander zuzuordnen.“

\Head{\SecMark{C84-s3}{§. 3}§. 3.}
Nachdem im vorigen Paragraphen der Satz (C.) bewiesen worden ist, muss es nun unsere Sache sein, den Beweis des folgenden Satzes zu führen:

(D.) „Eine veränderliche Grösse \(e\), welche alle irrationalen Zahlwerthe des Intervalles \((0\ldots 1)\) annehmen kann, lässt sich eindeutig einer Veränderlichen \(x\) zuordnen, welche alle reellen, d. h. rationalen und irrationalen Werthe, die \(\geqq 0\) und \(\leqq 1\) sind, erhält, so dass zu jedem irrationalen Werthe von \(e \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\) ein und nur ein reeller Werth von \(x \begin{smallmatrix} \geqq \, 0 \\ \leqq \, 1 \end{smallmatrix}\) und umgekehrt zu jedem reellen Werthe von \(x\) ein gewisser irrationaler Werth von \(e\) gehört.“

Denn ist einmal dieser Satz (D.) bewiesen, so denke man sich \emph{nach ihm} den im \Go{de-C84-s2}{§. 2} mit \(e_1\), \(e_2\), \(\ldots\) \(e_n\) und \(d\) bezeichneten \(n+1\) veränderlichen Grössen entsprechend die anderen Veränderlichen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) und \(t\) eindeutig und vollständig zugeordnet, wo jede dieser Veränderlichen ohne Beschränkung jeden reellen Werth, der \(\geqq 0\) und \(\leqq 1\), anzunehmen hat. Da zwischen der Veränderlichen \(d\) und dem System der \(n\) Veränderlichen \(e_1\), \(e_2\), \(\ldots\) \(e_n\) im \Go{de-C84-s2}{§. 2} eine eindeutige und vollständige Correspondenz hergestellt ist, so erhält man auf diese Weise eine eindeutige und vollständige \NFolio{C84}{248}Zuordnung der einen stetigen Veränderlichen \(t\) und des Systemes von \(n\) stetigen Veränderlichen \(x_1\), \(x_2\), \(\ldots\) \(x_n\), womit die Richtigkeit des Satzes (A.) nachgewiesen sein wird.~---

Wir werden uns also im Folgenden nur noch mit dem Beweise des Satzes (D.) zu beschäftigen haben; dabei möge eine einfache Symbolik, welche wir zunächst beschreiben wollen, Kürze halber, zur Anwendung kommen.

Unter einer \emph{linearen} Mannigfaltigkeit reeller Zahlen wollen wir jede wohldefinirte Mannigfaltigkeit reeller, von einander verschiedener, d. i. ungleicher, Zahlen verstehen, so dass eine und dieselbe Zahl in einer linearen Mannigfaltigkeit nicht öfter, als einmal als Element vorkommt.

Die reellen Veränderlichen, welche im Laufe dieser Untersuchung vorkommen, sind alle von der Art, dass der Spielraum einer jeden von ihnen, d. h. die Mannigfaltigkeit der Werthe, welche sie annehmen kann, eine gegebene lineare Mannigfaltigkeit ist; wir wollen daher auch diese, überall stillschweigend gemachte, Voraussetzung in dem Folgenden nicht mehr besonders hervorheben. Von zweien solchen Veränderlichen \(a\) und \(b\) wollen wir sagen, dass sie \emph{keinen Zusammenhang} haben, wenn kein Werth, welchen \(a\) annehmen kann, gleich ist einem Werthe von \(b\); d. h. die beiden Mannigfaltigkeiten der Werthe, welche die Veränderlichen \(a\), \(b\) annehmen können, haben keine gemeinschaftlichen Elemente, wenn gesagt werden soll, dass \(a\) und \(b\) \emph{ohne Zusammenhang} sind\Fn{Zwei Mannigfaltigkeiten \(M\) und \(N\) haben entweder \emph{keinen Zusammenhang}, wenn sie nämlich kein ihnen gemeinschaftlich angehöriges Element haben; oder sie hängen durch eine bestimmte dritte Mannigfaltigkeit \(P\) zusammen, nämlich durch die Mannigfaltigkeit der ihnen gemeinschaftlichen Elemente.}.

Hat man eine endliche oder unendliche Reihe \(a'\), \(a''\), \(a'''\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) wohldefinirter Veränderlichen oder Constanten, die paarweise keinen Zusammenhang haben, so lässt sich eine Veränderliche \(a\) dadurch definiren, dass ihr Spielraum aus der Zusammenfassung der Spielräume von \(a'\), \(a''\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) entsteht; umgekehrt lässt sich eine gegebene Veränderliche \(a\) nach den verschiedensten Modis in andere \(a'\), \(a''\), \(\ldots\) zerlegen, die paarweise keinen Zusammenhang haben; in diesen beiden Fällen drücken wir die Beziehung der Veränderlichen \(a\) zu den Veränderlichen \(a'\), \(a''\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) durch folgende Formel aus:
\[a \equiv \{a', a'', \ldots, a^{(\nu)}, \ldots\}.\] \NFolio{C84}{249}Zum Bestehen dieser Formel gehört also: 1) dass jeder Werth, welchen irgend eine der Veränderlichen \(a^{(\nu)}\) annehmen kann, auch ein der Veränderlichen \(a\) zustehender Werth ist; 2) dass jeder Werth, welchen \(a\) erhalten kann, auch von einer und nur einer der Grössen \(a^{(\nu)}\) angenommen wird. Um diese Formel zu erläutern, sei beispielsweise \(\varphi\) eine Veränderliche, welche alle rationalen Zahlwerthe, welche \(\geqq 0\) und \(\leqq 1\) sind, \(e\) eine Veränderliche, welche alle irrationalen Zahlwerthe des Intervalls \((0\ldots 1)\), und endlich \(x\) eine Veränderliche, welche alle reellen, rationalen und irrationalen Zahlwerthe, die \(\geqq 0\) und \(\leqq 1\) sind, annehmen kann, so ist:
\[x \equiv \{\varphi, e\}.\]
Sind \(a\) und \(b\) zwei veränderliche Grössen von der Art, dass es möglich ist, dieselben eindeutig und vollständig einander zuzuordnen, haben, mit anderen Worten, ihre beiden Spielräume gleiche Mächtigkeit, so wollen wir \(a\) und \(b\) einander \emph{äquivalent} nennen und dies durch eine der beiden Formeln
\[a \sim b \text{ oder } b \sim a\]
ausdrücken. Nach dieser Definition der Aequivalenz zweier veränderlichen Grössen folgt leicht, dass \(a \sim a\); ferner dass, wenn \(a \sim b\) und \(b \sim c\), alsdann auch immer \(a \sim c\) ist.

In der folgenden Untersuchung wird der nachstehende Satz, dessen Beweis wir wegen seiner Einfachheit übergehen dürfen, an verschiedenen Stellen zur Anwendung kommen:

(E.) „Ist \(a'\), \(a''\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) eine endliche oder unendliche Reihe von Veränderlichen oder Constanten, welche paarweise keinen Zusammenhang haben, \(b'\), \(b''\), \(\ldots\), \(b^{(\nu)}\), \(\ldots\) eine andere Reihe von derselben Beschaffenheit, entspricht jeder Veränderlichen \(a^{(\nu)}\) der ersten Reihe eine bestimmte Veränderliche \(b^{(\nu)}\) der zweiten und sind diese entsprechenden Veränderlichen stets einander äquivalent, d. h. ist: \(a^{(\nu)} \sim b^{(\nu)}\), so ist auch immer
\[a \sim b,\]
wenn
\[a \equiv \{a', a'', \ldots, a^{(\nu)}, \ldots\}\]
und
\[b \equiv \{b', b'', \ldots, b^{(\nu)}, \ldots\}.\text{“}\]

\Head{\SecMark{C84-s4}{§. 4}§. 4.}
Unsere Untersuchung ist nun so weit geführt, dass es uns nur noch auf den Beweis des Satzes (D.) in \Go{de-C84-s3}{§. 3} ankommt. Um zu diesem Ziele \NFolio{C84}{250}zu gelangen, gehen wir davon aus, dass die sämmtlichen rationalen Zahlen, welche \(\geqq 0\) und \(\leqq 1\) sind, sich in der Form einer einfach unendlichen Reihe:
\[\varphi_1, \varphi_2, \varphi_3, \ldots, \varphi_\nu, \ldots\]
mit einem allgemeinen Gliede \(\varphi_\nu\) schreiben lassen. Dies lässt sich am einfachsten wie folgt darthun: Ist \(\frac{p}{q}\) die \emph{irreductible} Form für eine rationale Zahl, die \(\geqq 0\) und \(\leqq 1\) ist, wo also \(p\) und \(q\) ganze, nicht negative Zahlen mit dem grössten gemeinschaftlichen Theiler 1 sind, so setze man \(p + q = N\). Es gehört alsdann zu jeder Zahl \(\frac{p}{q}\) ein bestimmter, ganzzahliger, positiver Werth von \(N\), umgekehrt gehört zu einem solchen Werthe von \(N\) immer nur eine endliche Anzahl von Zahlen \(\frac{p}{q}\). Werden nun die Zahlen \(\frac{p}{q}\) in einer solchen Reihenfolge gedacht, dass die zu kleineren Werthen von \(N\) gehörigen denen vorangehen, für welche \(N\) einen grösseren Werth hat, dass ferner die Zahlen \(\frac{p}{q}\), für welche \(N\) einen und denselben Werth hat, ihrer Grösse nach einander folgen, die grösseren auf die kleineren, so kommt jede der Zahlen \(\frac{p}{q}\) an eine ganz bestimmte Stelle einer einfach unendlichen Reihe, deren allgemeines Glied mit \(\varphi_\nu\) bezeichnet werde. Dieser Satz kann aber auch aus dem s. Z. von mir\Fn{Man vergleiche: \emph{G. Cantor}, „Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen“, dieses Journal, \Go{de-f-C77-258}{Bd. 77, S. 258} f.} gebrachten geschlossen werden, wonach der Inbegriff \((\omega)\) aller reellen \emph{algebraischen} Zahlen sich in der Form einer unendlichen Reihe:
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots\]
mit dem allgemeinen Gliede \(\omega_\nu\) auffassen lässt; diese Eigenschaft des Inbegriffes \((\omega)\) überträgt sich nämlich auf den Inbegriff aller rationalen Zahlen, die \(\geqq 0\) und \(\leqq 1\), weil diese Mannigfaltigkeit ein \emph{Theil} von jener ist. Sei nun \(e\) die im Satze (D.) vorkommende Veränderliche, welche alle reellen Zahlwerthe des Intervalles \((0\ldots 1)\) anzunehmen hat, mit Ausnahme der Zahlen \(\varphi_\nu\).

Man nehme ferner im Intervalle \((0\ldots 1)\) irgend eine unendliche Reihe irrationaler Zahlen \(\varepsilon_\nu\) an, welche nur an die Bedingungen gebunden ist, dass allgemein \(\varepsilon_\nu < \varepsilon_{\nu+1}\) und dass \(\lim \varepsilon_\nu = 1\) für \(\nu = \infty\); beispielsweise sei \(\varepsilon_\nu = 1 - \frac{\sqrt{2}}{2^{\nu}}\).

\NFolio{C84}{251}Man bezeichne mit \(f\) eine Veränderliche, welche alle reellen Werthe des Intervalles \((0\ldots 1)\) annehmen kann, mit Ausnahme der Werthe \(\varepsilon_\nu\), mit \(g\) eine andere Veränderliche, welche alle reellen Werthe des Intervalles \((0\ldots 1)\) anzunehmen hat, mit Ausnahme der \(\varepsilon_\nu\) und der \(\varphi_\nu\).

Wir behaupten, dass:
\[e \sim f.\]
In der That ist nach der Bezeichnungsweise des \Go{de-C84-s3}{§. 3}:
\[\begin{aligned} e &\equiv \{g, \varepsilon_\nu\}, \\ f &\equiv \{g, \varphi_\nu\}, \end{aligned}\]
und da \(g \sim g\); \(\varepsilon_\nu \sim \varphi_\nu\), so schliessen wir nach Satz (E.) dass:
\[e \sim f.\]
Der zu beweisende Satz (D.) ist daher zurückgeführt auf folgenden Satz:

(F.) „Eine Veränderliche \(f\), welche alle Werthe des Intervalles \((0\ldots 1)\) annehmen kann, mit Ausnahme der Werthe einer gegebenen Reihe \(\varepsilon_\nu\), welche an die Bedingungen gebunden ist, dass \(\varepsilon_\nu < \varepsilon_{\nu+1}\) und dass \(\lim \varepsilon_\nu = 1\) für \(\nu = \infty\), lässt sich eindeutig und vollständig einer Veränderlichen \(x\) zuordnen, welche alle Werthe \(\geqq 0\) und \(\leqq 1\) anzunehmen hat; es ist, mit anderen Worten \(f \sim x\).“

\Head{\SecMark{C84-s5}{§. 5}§. 5.}
Den Beweis von (F.) gründen wir auf die folgenden Sätze (G.), (H.), (J.):

(G.) „Ist \(y\) eine Veränderliche, welche alle Werthe des Intervalles \((0\ldots 1)\) mit Ausnahme des einen 0 anzunehmen hat, \(x\) eine Veränderliche, welche alle Werthe des Intervalles \((0\ldots 1)\), ohne Ausnahme erhält, so ist:
\[y \sim x.\text{“}\]

\Drawing{C84_251}
Der Beweis dieses Satzes (G.) wird am einfachsten durch die Betrachtung nebenstehender Curve geführt, deren Abscissen von \(O\) aus die Grösse \(x\), \NFolio{C84}{252}deren Ordinaten die Grösse \(y\) repräsentiren. Diese Curve besteht aus den unendlich vielen einander parallelen, mit ins Unendliche wachsendem \(\nu\) unendlich klein werdenden Strecken:
\[\overline{ab}, \overline{a'b'}, \ldots, \overline{a^{(\nu)}b^{(\nu)}}, \ldots\]
und aus dem isolirten Punkte \(c\), welchem sich jene Strecken asymptotisch nähern. Hierbei sind aber die Endpunkte \(a\), \(a'\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) als \emph{zur Curve gehörig}, dagegen die Endpunkte \(b\), \(b'\), \(\ldots\), \(b^{(\nu)}\), \(\ldots\) als \emph{von ihr ausgeschlossen} zu betrachten.

Die in der Figur vertretenen Längen sind:
\[\begin{gathered} \overline{Op} = \overline{pc} = 1; \quad \overline{Ob} = \overline{bp} = \overline{Oa} = \frac{1}{2}; \\ \overline{a^{(\nu)}d^{(\nu)}} = \overline{d^{(\nu)}b^{(\nu)}} = \overline{b_{\nu-1}b_\nu} = \frac{1}{2^{\nu+1}}. \end{gathered}\]
Man überzeugt sich, dass während die Abscisse \(x\) alle Werthe von 0 bis 1 annimmt, die Ordinate \(y\) alle diese Werthe mit \emph{Ausschluss} des einen Werthes 0 erhält.

Nachdem auf diese Weise der Satz (G.) bewiesen ist, erhält man zunächst durch die Anwendung der Transformationsformeln:
\[y = \frac{z-\alpha}{\beta-\alpha}; \quad x = \frac{u-\alpha}{\beta-\alpha};\]
die folgende Verallgemeinerung von (G.):

(H.) „Eine Veränderliche \(z\), welche alle Werthe eines Intervalles \((\alpha\ldots\beta)\), wo \(\alpha \gtrless \beta\), mit Ausnahme des einen Endwerthes \(\alpha\) annehmen kann, ist äquivalent einer Veränderlichen \(u\), welche alle Werthe desselben Intervalles \((\alpha\ldots\beta)\) ohne Ausnahme erhält.“

Von hier aus gelangen wir zunächst zu folgendem Satze:

(J.) „Ist \(w\) eine Veränderliche, welche alle Werthe des Intervalles \((\alpha\ldots\beta)\) mit Ausnahme der beiden Endwerthe \(\alpha\) und \(\beta\) desselben anzunehmen hat, \(u\) dieselbe Veränderliche wie in (H.), so ist:
\[w \sim u.\text{“}\]

In der That: es sei \(\gamma\) irgend ein Werth zwischen \(\alpha\) und \(\beta\); man führe hülfsweise vier neue Veränderliche \(w'\), \(w''\), \(u''\) und \(z\) ein.

\(z\) sei dieselbe Veränderliche wie in (H.), \(w'\) nehme alle Werthe des Intervalles \((\alpha\ldots\gamma)\) an, mit Ausnahme der beiden Endwerthe \(\alpha\) und \(\gamma\); \(w''\) erhalte alle Werthe des Intervalles \((\gamma\ldots\beta)\) mit Ausnahme des einen Endwerthes \NFolio{C84}{253}\(\beta\), \(u''\) sei eine Veränderliche, welche alle Werthe des Intervalles \((\gamma\ldots\beta)\) mit Einschluss der Endwerthe anzunehmen hat.

Es ist alsdann:
\[\begin{aligned} w &\equiv \{w', w''\}, \\ z &\equiv \{w', u''\}. \end{aligned}\]
In Folge des Satzes (H.) ist aber:
\[w'' \sim u'';\]
wir schliessen daher, dass:
\[w \sim z.\]
Nach Satz (H.) ist aber auch:
\[z \sim u;\]
folglich hat man auch: \(w \sim u\), womit Satz (J.) bewiesen ist.

Nun können wir den Satz (F.) wie folgt beweisen:

Indem wir auf die Bedeutung der Veränderlichen \(f\) und \(x\) in der Ankündigung des Satzes (F.) verweisen, führen wir gewisse Hülfsveränderliche:
\[f', f'', \ldots, f^{(\nu)}, \ldots\]
und
\[x'', x^{\mathrm{IV}}, \ldots, x^{(2\nu)}, \ldots\]
ein, und zwar seien:

\(f'\) eine Veränderliche, welche alle Werthe des Intervalles \((0\ldots\varepsilon_1)\) mit Ausnahme des einen Endwerthes \(\varepsilon_1\) erhält, \(f^{(\nu)}\) für \(\nu > 1\) eine Veränderliche, die alle Werthe des Intervalles \((\varepsilon_{\nu-1}\ldots\varepsilon_\nu)\) mit Ausnahme der beiden Endwerthe \(\varepsilon_{\nu-1}\) und \(\varepsilon_\nu\) anzunehmen hat; \(x^{(2\nu)}\) sei eine Veränderliche, welche alle Werthe des Intervalles \((\varepsilon_{2\nu-1}\ldots\varepsilon_{2\nu})\) ohne Ausnahme erhält.

Fügt man zu den Veränderlichen \(f'\), \(f''\), \(\ldots\) \(f^{(\nu)}\), \(\ldots\) noch die constante Zahl 1, so haben alle diese Grössen zusammengenommen denselben Spielraum wie \(f\), d. h. man hat:
\[f \equiv \{f', f'', \ldots, f^{(\nu)}, \ldots, 1\}.\]
Ebenso überzeugt man sich, dass:
\[x \equiv \{f', x'', f''', x^{\mathrm{IV}}, \ldots, f^{(2\nu-1)}, x^{(2\nu)}, \ldots, 1\}.\]
Dem Satze (J.) zufolge ist aber:
\[f^{(2\nu)} \sim x^{(2\nu)};\]
ferner ist:
\[f^{(2\nu-1)} \sim f^{(2\nu-1)}; \quad 1 \sim 1;\] \NFolio{C84}{254}daher ist, wegen des Satzes (E.) \Go{de-C84-s3}{§. 3}:
\[f \sim x,\]
w. z. b. w.

\Head{\SecMark{C84-s6}{§. 6}§. 6.}
Ich will nun für den Satz (D.) noch einen kürzeren Beweis geben; wenn ich mich auf diesen allein nicht beschränkt habe, so geschah es aus dem Grunde, weil die Hülfssätze (F.), (G.), (H.), (J.), welche bei der complicirteren Beweisführung gebraucht wurden, an sich von Interesse sind.

Unter \(x\) verstehen wir, wie früher, eine Veränderliche, welche alle reellen Werthe des Intervalles \((0\ldots 1)\), mit Einschluss der Endwerthe, anzunehmen hat, \(e\) sei eine Veränderliche, welche nur die irrationalen Werthe des Intervalles \((0\ldots 1)\) erhält; und zu beweisen ist, dass \(x \sim e\).

Die rationalen Zahlen \(\geqq 0\) und \(\leqq 1\) denken wir uns, wie in \Go{de-C84-s4}{§. 4}, in Reihenform mit dem allgemeinen Gliede \(\varphi_\nu\), wo \(\nu\) die Zahlenreihe 1, 2, 3, \(\ldots\) zu durchlaufen hat. Ferner nehmen wir eine beliebige unendliche Reihe von lauter irrationalen, von einander verschiedenen Zahlen des Intervalles \((0\ldots 1)\) an; das allgemeine Glied dieser Reihe sei \(\eta_\nu\). \(\left(\text{z. B. } \eta_\nu = \frac{\sqrt{2}}{2^{\nu}}\right)\).

Unter \(h\) verstehe man eine Veränderliche, welche alle Werthe des Intervalles \((0\ldots 1)\) mit Ausnahme der \(\varphi_\nu\) sowohl, wie der \(\eta_\nu\) anzunehmen hat.

Nach der in \Go{de-C84-s3}{§. 3} eingeführten Symbolik ist alsdann:
\[x \equiv \{h, \eta_\nu, \varphi_\nu\} \tag{1.}\]
und
\[e \equiv \{h, \eta_\nu\}.\]
Die letzte Formel können wir auch wie folgt schreiben:
\[e \equiv \{h, \eta_{2\nu-1}, \eta_{2\nu}\}. \tag{2.}\]
Bemerken wir nun, dass:
\[h \sim h; \quad \eta_\nu \sim \eta_{2\nu-1}; \quad \varphi_\nu \sim \eta_{2\nu}\]
und wenden auf die beiden Formeln (1.) und (2.) den Satz (E.) \Go{de-C84-s3}{§. 3} an, so erhalten wir:
\[x \sim e;\]
w. z. b. w.

\NFolio{C84}{255}\Head{\SecMark{C84-s7}{§. 7}§. 7.}
Es liegt der Gedanke nahe, zum Beweise von (A.) an Stelle des von uns benutzten Kettenbruches die Darstellungsform des unendlichen Decimalbruches zu wählen; obgleich es den Anschein haben könnte, dass dieser Weg schneller zum Ziele geführt haben würde, so bringt derselbe trotzdem eine Schwierigkeit mit sich, auf welche ich hier aufmerksam machen will; sie war der Grund, weshalb ich auf den Gebrauch der Decimalbrüche bei dieser Untersuchung verzichtet habe.

Hat man beispielsweise zwei Veränderliche \(x_1\) und \(x_2\) und setzt:
\[\begin{aligned} x_1 &= \frac{\alpha_1}{10} + \frac{\alpha_2}{10^{2}} + \cdots + \frac{\alpha_\nu}{10^{\nu}} + \cdots, \\ x_2 &= \frac{\beta_1}{10} + \frac{\beta_2}{10^{2}} + \cdots + \frac{\beta_\nu}{10^{\nu}} + \cdots \end{aligned}\]
mit der Bestimmung, dass die Zahlen \(\alpha_\nu\), \(\beta_\nu\) ganze Zahlen \(\geqq 0\) und \(\leqq 9\) werden und nicht von einem gewissen \(\nu\) an stets den Werth 0 annehmen (ausgenommen wenn \(x_1\) oder \(x_2\) selbst gleich Null sind), so werden diese Darstellungen von \(x_1\), \(x_2\) in allen Fällen eindeutig bestimmt sein, d. h. \(x_1\) und \(x_2\) bestimmen die unendlichen Zahlenreihen \(\alpha_\nu\) und \(\beta_\nu\), und umgekehrt. Leitet man nun aus \(x_1\) und \(x_2\) eine Zahl:
\[t = \frac{\gamma_1}{10} + \frac{\gamma_2}{10^{2}} + \cdots + \frac{\gamma_\nu}{10^{\nu}} + \cdots\]
her, indem man setzt:
\[\gamma_{2\nu-1} = \alpha_\nu; \quad \gamma_{2\nu} = \beta_\nu \text{ für } \nu = 1, 2, \ldots \infty,\]
so ist hiermit eine eindeutige Beziehung zwischen dem System \(x_1\), \(x_2\) und der einen Veränderlichen \(t\) hergestellt; denn \emph{nur ein einziges} Werthsystem \(x_1\), \(x_2\) führt zu einem gegebenen Werthe von \(t\). Die Veränderliche \(t\) nimmt aber, und dies ist der hier zu beachtende Umstand, nicht alle Werthe des Intervalles \((0\ldots 1)\) an, sie ist in ihrer Veränderlichkeit beschränkt, während \(x_1\) und \(x_2\) keiner Beschränkung innerhalb desselben Intervalles unterworfen werden.

Alle Werthe der Reihensumme:
\[\frac{\gamma_1}{10} + \frac{\gamma_2}{10^{2}} + \cdots + \frac{\gamma_\nu}{10^{\nu}} + \cdots,\]
bei welchen von einem gewissen \(\nu > 1\) an alle \(\gamma_{2\nu-1}\) oder alle \(\gamma_{2\nu}\) den Werth Null haben, müssen als von dem Veränderlichkeitsgebiet von \(t\) ausgeschlossen \NFolio{C84}{256}angesehen werden, weil sie auf ausgeschlossene, nämlich endliche Decimalbruchdarstellungen von \(x_1\) oder \(x_2\) zurückführen würden.

\Head{\SecMark{C84-s8}{§. 8}§. 8.}
Nachdem in den vorangehenden Paragraphen die beabsichtigte Untersuchung zu Ende geführt ist, mögen zum Schlusse einige erweiternde Bemerkungen Platz finden. Der Satz (A.) und demgemäss der Satz (B.) sind einer Verallgemeinerung fähig, wonach auch stetige Mannigfaltigkeiten von einer unendlich grossen Dimensionenzahl dieselbe Mächtigkeit haben, wie stetige Mannigfaltigkeiten von einer Dimension; diese Verallgemeinerung ist jedoch wesentlich an eine Voraussetzung gebunden, dass nämlich die unendlich vielen Dimensionen selbst eine Mannigfaltigkeit bilden, welche die Mächtigkeit der ganzen positiven Zahlenreihe hat.

An Stelle des Satzes (A.) tritt hier der folgende:

(A'.) „Ist \(x_1\), \(x_2\), \(\ldots\), \(x_\mu\), \(\ldots\) eine einfach unendliche Reihe von einander unabhängiger, veränderlicher, reeller Grössen, von denen jede alle Werthe, die \(\geqq 0\) und \(\leqq 1\) sind, annehmen kann, und ist \(t\) eine andere Veränderliche mit dem gleichen Spielraume \((0 \leqq t \leqq 1)\) wie jene, so ist es möglich, die eine Grösse \(t\) dem Systeme der unendlich vielen \(x_1\), \(x_2\), \(\ldots\), \(x_\mu\), \(\ldots\) eindeutig und vollständig zuzuordnen.“

Dieser Satz (A'.) wird mit Hülfe des Satzes (D.), \Go{de-C84-s3}{§. 3} zurückgeführt auf den folgenden:

(C'.) „Ist \(e_1\), \(e_2\), \(\ldots\), \(e_\mu\), \(\ldots\) eine unendliche Reihe von einander unabhängiger veränderlicher Grössen, von denen jede alle irrationalen Zahlwerthe des Intervalles \((0\ldots 1)\) annehmen kann und ist \(d\) eine andere irrationale Veränderliche mit dem nämlichen Spielraum, so ist es möglich die eine Grösse \(d\) dem Systeme der unendlich vielen Grössen \(e_1\), \(e_2\), \(\ldots\), \(e_\mu\), \(\ldots\) eindeutig und vollständig zuzuordnen.“

Der Beweis von (C'.) geschieht am einfachsten, indem man unter Anwendung der Kettenbruchentwickelung, wie in \Go{de-C84-s2}{§. 2}, setzt:
\[\begin{gathered} e_\mu = (\alpha_{\mu,1}, \alpha_{\mu,2}, \ldots, \alpha_{\mu,\nu}, \ldots) \text{ für } \mu = 1, 2, \ldots \infty, \\ d = (\beta_1, \beta_2, \ldots, \beta_\lambda, \ldots) \end{gathered}\]
und zwischen den ganzen positiven Zahlen \(\alpha\) und \(\beta\) den Zusammenhang \NFolio{C84}{257}herstellt:
\[\alpha_{\mu,\nu} = \beta_\lambda,\]
wo
\[\lambda = \mu + \frac{(\mu+\nu-1)(\mu+\nu-2)}{2}.\]
Es hat nämlich die Function \(\mu + \frac{(\mu+\nu-1)(\mu+\nu-2)}{2}\), wie leicht zu zeigen, die bemerkenswerthe Eigenschaft, dass sie alle positiven ganzen Zahlen und jede nur einmal darstellt, wenn in ihr \(\mu\) und \(\nu\) unabhängig von einander ebenfalls jeden positiven, ganzzahligen Werth erhalten.

Mit dem Satze (A'.) scheint aber zugleich die Grenze erreicht zu sein, bis zu welcher eine Verallgemeinerung des Satzes (A.) und seiner Folgerungen möglich ist.

Da auf diese Weise für ein ausserordentlich reiches und weites Gebiet von Mannigfaltigkeiten die Eigenschaft nachgewiesen ist, sich eindeutig und vollständig einer begränzten, stetigen Geraden oder einem Theile derselben (unter einem Theile einer Linie jede in ihr enthaltene Mannigfaltigkeit von Punkten verstanden) zuordnen zu lassen, so entsteht die Frage, wie sich die verschiedenen Theile einer stetigen geraden Linie, d. h. die verschiedenen in ihr denkbaren unendlichen Mannigfaltigkeiten von Punkten hinsichtlich ihrer Mächtigkeit verhalten. Entkleiden wir dieses Problem seines geometrischen Gewandes und verstehen, wie dies bereits in \Go{de-C84-s3}{§. 3} auseinandergesetzt ist, unter einer \emph{linearen} Mannigfaltigkeit reeller Zahlen jeden denkbaren Inbegriff unendlich vieler, von einander verschiedener reeller Zahlen, so fragt es sich in \emph{wie viel} und in welche Klassen die linearen Mannigfaltigkeiten zerfallen, wenn Mannigfaltigkeiten von gleicher Mächtigkeit in eine und dieselbe Klasse, Mannigfaltigkeiten von verschiedener Mächtigkeit in verschiedene Klassen gebracht werden. Durch ein Inductionsverfahren, auf dessen Darstellung wir hier nicht näher eingehen, wird der Satz nahe gebracht, dass die Anzahl der nach diesem Eintheilungsprincip sich ergebenden Klassen linearer Mannigfaltigkeiten eine endliche und zwar, dass sie gleich zwei ist.

Darnach würden die linearen Mannigfaltigkeiten aus zwei\Fn{Dass diese beiden Klassen in Wirklichkeit verschieden sind, folgt aus dem in \Go{de-C84-s2}{§. 2} der vorhin citirten Arbeit (Dieses Journal \Go{de-f-C77-258}{Bd. 77 S. 258} f.) bewiesenen Satze, wonach, wenn eine gesetzmässige, unendliche Reihe \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_\nu\), \(\ldots\) vorliegt, stets in jedem vorgegebenen Intervalle \((\alpha\ldots\beta)\) Zahlen \(\eta\) gefunden werden können, welche nicht in der gegebenen Reihe vorkommen.} Klassen \NFolio{C84}{258}bestehen, von denen die erste alle Mannigfaltigkeiten in sich fasst, welche sich auf die Form: functio ips. \(\nu\) (wo \(\nu\) alle positiven ganzen Zahlen durchläuft) bringen lassen; während die zweite Klasse alle diejenigen Mannigfaltigkeiten in sich aufnimmt, welche auf die Form: functio ips. \(x\) (wo \(x\) alle reellen Werthe \(\geqq 0\) und \(\leqq 1\) annehmen kann) zurückführbar sind. Entsprechend diesen beiden Klassen würden daher bei den unendlichen linearen Mannigfaltigkeiten nur zweierlei Mächtigkeiten vorkommen; die genaue Untersuchung dieser Frage verschieben wir auf eine spätere Gelegenheit.

Halle a. S., den 11. Juli 1877.

\selectlanguage{german}\frenchspacing
\UnitStart{N79}{1}{1879a. Stetige Mannigfaltigkeiten}{1}
\Source{Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen 1879, pp. 127–135}
\NFolio{N79}{127}\ChapTitle{Ueber einen Satz aus der Theorie der stetigen Mannigfaltigkeiten.}
\Center{Von}
\Center{Prof. \textbf{Georg Cantor}.}
In einer Arbeit, welche ich in Borchardt's Journal, \Go{de-f-C84-242}{Bd. 84, pag. 242} über gewisse Fragen aus der Mannigfaltigkeitslehre veröffentlicht habe, wurde der Nachweis geführt, daß zwei begrenzte oder unbegrenzte stetige Mannigfaltigkeiten der \(\mu\)ten und der \(\nu\)ten Ordnung, \(M_\mu\) und \(M_\nu\), wo \(\mu < \nu\), sehr wohl in eine solche Beziehung zu einander gesetzt werden können, daß zu jedem Elemente von \(M_\mu\) ein Element von \(M_\nu\) und auch umgekehrt zu jedem Elemente von \(M_\nu\) ein Element von \(M_\mu\) gehört, und es wurde diese \Sp{Thatsache} dadurch ausgedrückt, daß man den Gebieten \(M_\mu\) und \(M_\nu\) \Sp{gleiche Mächtigkeit} zusprach.

Die Abhängigkeit, in welche auf diese Weise zwei \Sp{stetige} Gebiete von verschiedener Ordnung gebracht worden sind, war, wie sich aus den \NFolio{N79}{128}dort gegebenen, verhältnißmäßig sehr einfachen Gesetzen unschwer erkennen ließ, eine durchgehends \Sp{unstetige} und es konnte mit ziemlich großer Wahrscheinlichkeit vorausgesehen werden, daß gerade an \Sp{diesen Umstand} die Möglichkeit, eine gegenseitig eindeutige Beziehung zwischen stetigen Gebieten von verschiedener Ordnung herzustellen, \Sp{wesentlich} geknüpft sei.

Auf die sich hieraus ergebende Forderung eines \Sp{Beweises} für den Satz, daß eine \(M_\mu\) und eine \(M_\nu\), wenn \(\mu < \nu\), sich \Sp{nicht} stetig und gegenseitig eindeutig auf einander abbilden lassen, habe ich daher schon damals hinweisen können, ohne jedoch auf diese Frage näher einzugehen.

Inzwischen ist dieselbe von verschiedenen Gesichtspuncten aufgenommen worden; zuerst von \Name{Lüroth} in den Sitzungsberichten der physikalisch-medicinischen Societät in Erlangen (d. 8. Juli 1878), wo die Fälle \(\nu = 2\) und \(\nu = 3\) behandelt wurden. Bald darauf gab \Name{Thomae} in den Göttinger Nachrichten (August 1878) eine Andeutung, wie der fragliche Beweis für ein beliebiges \(\nu\) zu liefern sei; es wurde aber \Sp{dagegen} von \Name{Lüroth} in einer Sitzung der mathem. Section der Naturforscherversammlung in Cassel \Sp{mit Recht} bemerkt, daß diese Deduction sich auf eine \Sp{Voraussetzung} der analysis situs stützt, welche von derselben \Sp{Tragweite} ist, wie der fragliche Satz, so daß kein Grund ersehen werden kann, warum der Hülfsatz einer Begründung \Sp{entbehren} sollte, während die Nothwendigkeit zugestanden wird, das mit ihm \Sp{gleichwerthige} Theorem zu beweisen. Bei dieser Gelegenheit (in Cassel) \NFolio{N79}{129}hielt E. \Name{Jürgens} einen Vortrag, welcher im Anschluß an die \Name{Lüroth}sche Arbeit den Fall \(\nu = 3\) unseres Satzes betraf. Zu diesen Beweisen ist neuerdings eine gleichfalls auf ein beliebiges \(\nu\) sich beziehende Arbeit von \Name{Netto} hinzugekommen. (V. Borchardt's Journal, Bd. 86, pag. 263).

Im Folgenden will ich eine von den bisher eingeschlagenen Wegen abweichende Methode versuchen, durch welche der in Rede stehende Satz, oder vielmehr eine gewisse Verallgemeinerung desselben, welche mit (III) bezeichnet werden wird, zurückgeführt werden soll, auf einen in der Analysis oft zur Anwendung kommenden Satz, in dessen Discussion einzugehen, hier nicht der Ort wäre, nämlich auf folgendes bekannte Theorem:

(I) »Eine eindeutige, stetige reelle Function \(f(t)\) einer reellen, stetigen Veränderlichen \(t\), welche für \(t = t_1\) einen positiven Werth \(f(t_1) > 0\), für \(t = t_2\) einen negativen Werth \(f(t_2) < 0\) erhält, nimmt für mindestens einen Werth \(t_0\) von \(t\), der zwischen \(t_1\) und \(t_2\) liegt, den Werth Null an, so daß \(f(t_0) = 0\)«\Fn{M. vergl. Cauchy, Cours d'analyse algébrique, note III, pag. 460.}.

Auf diesen Satz (I) gründet sich ein andrer (II), zu dessen Formulirung wir einige naheliegende Definitionen, welche auch für das Folgende erforderlich sind, vorausschicken.

Ist \(M_\mu\) eine stetige Mannigfaltigkeit von der \(\mu\)ten Ordnung, deren Elemente also von \(\mu\) stetigen, \NFolio{N79}{130}unabhängigen Coordinaten \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) stetig und eindeutig abhängen, so verstehe man unter einer Kugel \(\overline{\mu - 1}\)ter Ordnung: \(K_{\mu-1}\) ein zu \(M_\mu\) gehöriges Gebiet \(\overline{\mu - 1}\)ter Ordnung, welches aus \(M_\mu\) durch eine Gleichung von der Form:
\[F \equiv (x_1 - a_1)^2 + (x_2 - a_2)^2 + \ldots + (x_\mu - a_\mu)^2 - r^2 = 0\]
ausgesondert ist.

Eine solche \(K_{\mu-1}\) zerlegt das Gebiet \(M_\mu\) in \Sp{drei} Theile, in einen Theil \Sp{außerhalb} \(K_{\mu-1}\), für dessen Puncte der Ausdruck \(F > 0\), einen Theil \Sp{innerhalb} \(K_{\mu-1}\), für dessen Puncte \(F < 0\) und endlich in den Theil, für welchen \(F = 0\) ist, der daher nichts anderes als \(K_{\mu 1}\)\Sic{c191} selbst ist.

Die Puncte einer stetigen \(M_\mu\) zerfallen in zwei Classen, in sogenannte \Sp{innere Puncte} und in \Sp{Puncte auf der Begrenzung}; ein Punct \(p\) von \(M_\mu\) heißt \Sp{innerer} Punct, wenn sich um \(p\) als Mittelpunct eine \(K_{\mu-1}\) von so kleinem \(r\) beschreiben läßt, daß \Sp{alle} Puncte innerhalb und auf \(K_{\mu-1}\) zum Gebiete \(M_\mu\) gehören; jeder Punct \(p\) von \(M_\mu\), bei welchem eine solche Construction \Sp{nicht} möglich ist, wird zur \Sp{Begrenzung} von \(M_\mu\) gezählt. Die vollständige Begrenzung eines stetigen Gebietes \(M_\mu\) ist ein Gebiet niederer Ordnung, welches entweder ein stetig zusammenhängendes Stück \NFolio{N79}{131}bildet oder aus mehreren solchen getrennten Theilen besteht. Aus (I) folgt leicht der Satz:

(II) »Ist \(K_{\mu-1}\) eine in \(M_\mu\) gelegene Kugel \(\overline{\mu - 1}\)ter Ordnung, \(a\) ein Punct von \(M_\mu\) innerhalb \(K_{\mu-1}\), \(b\) ein Punct von \(M_\mu\) außerhalb \(K_{\mu-1}\) und ist \(N\) im Innern von \(M_\mu\) irgend ein stetig zusammenhängendes Gebiet (von beliebiger Ordnung), welches die beiden Puncte \(a\) und \(b\) enthält, dann giebt es zum Wenigsten einen Punct \(c\), welcher den beiden Gebieten \(K_{\mu-1}\) und \(N\) zugleich angehört«.

Den zu beweisenden Satz formuliren wir nun wie folgt:

(III) »Hat man zwischen zwei stetigen Gebieten \(M_\mu\) und \(M_\nu\) eine solche Abhängigkeit, daß zu jedem Puncte \(z\) von \(M_\mu\) \Sp{höchstens} ein Punct \(Z\) von \(M_\nu\), zu jedem Puncte \(Z\) von \(M_\nu\) \Sp{mindestens} ein Punct \(z\) von \(M_\mu\) gehört und ist ferner diese Beziehung eine stetige, so daß unendlich kleinen Aenderungen von \(z\), unendlich kleine Aenderungen von \(Z\) und auch umgekehrt unendlich kleinen Aenderungen von \(Z\) unendlich kleine Aenderungen von \(z\) entsprechen, so ist \(\mu \eqqgtr \nu\)«.

Für \(\nu = 1\) ist die Richtigkeit dieses Satzes unmittelbar einleuchtend; wir wollen seine Gültigkeit für jedes \(\nu\) dadurch nachweisen, daß wir ihn für \(\nu = n - 1\) als zugestanden denken und \NFolio{N79}{132}\Sp{unter dieser Voraussetzung} zeigen, daß er auch für \(\nu = n\) richtig ist; dies geschieht durch folgende Betrachtung.

Wäre der Satz (III) für \(\nu = n\) nicht richtig, so könnte man eine \(M_n\) auf eine \(M_\mu\), wo \(\mu < n\) so abbilden, daß zu jedem Puncte \(z\) von \(M_\mu\) \Sp{höchstens} ein Punct \(Z\) von \(M_n\), zu jedem Puncte \(Z\) von \(M_n\) \Sp{mindestens} ein Punct \(z\) von \(M_\mu\) gehört und daß die Beziehung zwischen \(z\) und \(Z\) eine stetige ist. Wir zeigen, daß diese Annahme zu einem Widerspruche mit dem Satze (II) und folglich auch mit dem Satze (I) hinführt.

Sei \(A\) ein \Sp{innerer} Punct von \(M_n\), zu welchem mindestens ein \Sp{innerer} Punct \(a\) von \(M_\mu\) gehört; solche Puncte \(A\) können wir annehmen, da sonst \(M_n\) auf die Begrenzung von \(M_\mu\) abgebildet wäre und man alsdann an Stelle von \(M_\mu\) ein Gebiet von noch niedrigerer Ordnung setzen könnte. Zu dem Puncte \(A\) von \(M_n\) können außer \(a\) noch andre Puncte von \(M_\mu\) gehören, deren Inbegriff mit \((a')\) bezeichnet werde. \(B\) sei irgend ein nicht mit \(A\) zusammenfallender Punct von \(M_n\), den Inbegriff aller ihm zugeordneten Puncte von \(M_\mu\) nennen wir \((b)\).

Um \(A\) als Mittelpunct beschreiben wir in \(M_n\) eine Kugel \(K_{n-1}\) so, daß der Punct \(B\) außerhalb derselben zu liegen kommt.

Um \(a\) als Mittelpunct beschreiben wir in \(M_\mu\) gleichfalls eine Kugel \(K_{\mu-1}\) so klein, daß: 1) \NFolio{N79}{133}alle Puncte des Inbegriffs \((b)\) außerhalb \(K_{\mu-1}\) fallen, 2) daß auch das der Kugel \(K_{\mu 1}\)\Sic{c192} entsprechende Bild \(G\) in \(M_n\) ganz innerhalb der Kugel \(K_{n-1}\) zu liegen kommt.

Diesen \Sp{beiden} Bedingungen kann, wegen der zu Grunde gelegten Stetigkeit der Beziehung, durch hinreichende Verkleinerung der Kugel \(K_{\mu-1}\) genügt werden.

Auf der Kugel \(K_{\mu-1}\) unterscheiden wir die Puncte \(z'\), welchen Puncte von \(M_n\) entsprechen, von \Sp{den} Puncten \(z''\), zu welchen überhaupt keine Bilder in \(M_n\) gehören.

Die ersteren \(z'\) bilden einen oder mehrere getrennte stetige Bestandtheile von \(K_{\mu-1}\), ihnen entspricht als Bild in \(M_n\) das Gebilde \(G\), welches ebenso aus einem oder mehreren getrennten, stetigen Theilen bestehen kann.

Jedem Puncte \(z'\) von \(K_{\mu-1}\) entspricht ein bestimmter Punct \(\zeta\) von \(G\), während einem Puncte \(\zeta\) von \(G\) mehrere Puncte \(z'\) von \(K_{\mu-1}\) zugeordnet sein können.

Das Gebilde \(G\) wird den Punct \(A\) zwar im Allgemeinen nicht enthalten, es ist aber auch der Fall denkbar, daß \(A\) ein Punct von \(G\) ist, wenn nämlich auf \(K_{\mu-1}\) Puncte des Inbegriffes \((a')\) fallen. Ist nun \(\zeta'\) ein, von \(A\) verschiedener, Punct \(\zeta\) des Gebildes \(G\), so ziehen wir in \(M_n\) den gradlinigen Strahl \(A\zeta'\); er trifft, in seiner Richtung verlängert die Kugel \(K_{n-1}\) in einem ganz bestimmten Puncte \(Z'\).

Auf diese Weise erhält man zu jedem Puncte \(z'\) auf \(K_{\mu-1}\), mit Ausnahme derjenigen, welche \NFolio{N79}{134}zu \((a')\) gehören, einen ganz bestimmten Punct \(Z'\) auf \(K_{n-1}\) und diese Beziehung zwischen \(z'\) und \(Z'\) ist, wie leicht zu erkennen, eine stetige.

Die Puncte \(Z'\) können \Sp{nicht} die Kugel \(K_{n-1}\) ganz bedecken; in der That würde, falls \(Z'\) alle Stellen in \(K_{n-1}\) einnehmen könnte, eine stetige Abbildung von \(K_{n-1}\) auf \(K_{\mu-1}\) existiren, wobei zu jedem Puncte von \(K_{\mu-1}\) \Sp{höchstens} ein Punct von \(K_{n-1}\) und zu jedem Puncte von \(K_{n-1}\) \Sp{mindestens} ein Punct von \(K_{\mu-1}\) gehörte, was, da \((\mu - 1) < (n - 1)\), unserm für den Fall \(\nu = n - 1\) als \Sp{richtig vorausgesetzten} Satze (III) widersprechen würde.

\Sp{Es müssen daher Puncte auf} \(K_{n-1}\) \Sp{vorhanden sein, mit welchen} \(Z'\) \emph{\Sp{nie}} \Sp{zusammenfällt; verbindet man den Punct} \(A\) \Sp{mit einem solchen Puncte} \(P\) \Sp{durch den gradlinigen Strahl} \(AP\), \Sp{so trifft der Strahl} \(AP\) \Sp{das Gebilde} \(G\) \Sp{sicher in keinem von} \(A\) \Sp{verschiedenen Puncte.}

Wird noch der Punct \(P\) mit dem Puncte \(B\) durch eine einfache, stetige, ganz außerhalb \(K_{n-1}\) in \(M_n\) verlaufende Linie \(PB\) verbunden, so haben wir nun eine stetige, von \(A\) nach \(B\) einfach hinführende Linie \(APB\), welche außer etwa in ihrem Ausgangspuncte \(A\), keinen einzigen Punct mit \(G\) gemeinschaftlich hat.

Dieser Linie \(APB\) entspricht in \(M_\mu\) ein vom Puncte \(a\) ausgehendes und zu einem oder mehreren der Puncte \((b)\) hinführendes stetiges Gebiet \(N\), welches \Sp{keinen} Punct mit \(K_{\mu-1}\) gemeinschaftlich \NFolio{N79}{135}hat; es kann in der That \(N\) keinen der Puncte \((a')\) mit \(K_{\mu-1}\) gemeinschaftlich haben, weil die Linie \(APB\) in ihrem Verlaufe zum Puncte \(A\) \Sp{nicht} zurückkehrt; ebensowenig kann \(N\) einen der andern Puncte \(z'\) mit \(K_{\mu-1}\) theilen, weil \(G\) mit \(APB\), außer in \(A\), nicht zusammentrifft; und endlich kann \(N\) auch keinen der Puncte \(z''\) von \(K_{\mu-1}\) enthalten, weil die \(z''\) diejenigen Puncte von \(K_{\mu-1}\) waren, welchen keine Bilder in \(M_n\) entsprechen.

Wir haben somit ein vom Puncte \(a\) ausgehendes und zu einem oder mehreren der, außerhalb \(K_{\mu-1}\) gelegenen, Puncte \((b)\) hinführendes, stetiges Gebiet \(N\), welches mit \(K_{\mu-1}\) keinen Punct gemeinsam hat; \Sp{dies widerspricht aber dem Satze} (II) \Sp{und also auch dem Satze} (I). Wir schließen daraus, daß unser Satz (III) auch für den Fall \(\nu = n\) und daher allgemein für jedes \(\nu\) richtig ist.

Halle, im Januar 1879.

\selectlanguage{german}\frenchspacing
\UnitStart{M15}{1}{1879b. Lineare Punktmannichfaltigkeiten, 1}{1}
\Source{Mathematische Annalen 15 (1879), pp. 1–7}
\NFolio{M15}{1}\ChapTitle{Ueber unendliche, lineare Punktmannichfaltigkeiten.}
\Center{Von \textsc{Georg Cantor} in Halle a. d. Saale.}
\Head{1.}
In einer, im \Name{Borchardt}'schen Journale, \Go{de-f-C84-242}{Bd. 84, pag. 242} herausgegebenen Abhandlung habe ich für ein sehr weitreichendes Gebiet von geometrischen und arithmetischen, sowohl continuirlichen, wie discontinuirlichen Mannichfaltigkeiten den Nachweis geführt, dass sie eindeutig und vollständig einer geraden Strecke oder einem discontinuirlichen Bestandtheile von ihr sich zuordnen lassen.

Hierdurch gewinnen die letzteren Mannichfaltigkeiten, wir nennen sie \emph{lineare Punktmannichfaltigkeiten} oder kürzer \emph{lineare Punktmengen}, welche also entweder eine continuirliche, endliche oder unendliche, gerade Strecke bilden oder doch mit allen ihren Punkten in einer solchen, als Theile enthalten sind, ein besonderes Interesse, und es dürfte daher nicht unwerth sein, wenn wir denselben eine Reihe von Betrachtungen widmen und zunächst im Folgenden ihre Classification untersuchen wollen. Verschiedene Gesichtspunkte und damit verbundene Classificationsprincipien führen uns dazu, die linearen Punktmengen in gewisse Gruppen zu fassen. Um mit einem dieser Gesichtspunkte zu beginnen, erinnern wir an den Begriff der \emph{Ableitung} einer gegebenen Punktmenge \(P\), welcher in einer Arbeit über trigonometrische Reihen (Math. Annalen, \Go{de-f-M05a-129}{Bd. V, pag. 129}) dargelegt worden ist; in dem jüngst erschienenen Werke Dini's (Fondamenti per la teorica d. funzioni d. variabili reali, Pisa, 1878) sehen wir diesen Begriff noch weiter entwickelt, indem er als Ausgangspunkt für eine Reihe bemerkenswerther Verallgemeinerungen von bekannten analytischen Sätzen genommen wird.\Fn{Man vergleiche auch: Ascoli. Nuove richerche\Sic{c092} sulla serie di Fourier, Reale Academia\Sic{c093} dei Lincei (1877--78)} Der Begriff der \emph{Ableitung} einer gegebenen Mannichfaltigkeit ist übrigens nicht auf die linearen Mannichfaltigkeiten beschränkt, sondern gilt in gleicher Weise auch für die \emph{ebenen}, \emph{räumlichen} und \emph{\(n\)-fachen} stetigen und unstetigen Mannichfaltigkeiten. Auf ihn wird, wie wir später zeigen wollen, die einfachste und zugleich vollständigste Erklärung resp. Bestimmung eines \emph{Continuums} gegründet.

\NFolio{M15}{2}Die Ableitung \(P'\) einer linearen Punktmenge \(P\) ist nämlich die Mannichfaltigkeit aller derjenigen Punkte, welche die Eigenschaft eines \emph{Grenzpunktes} von \(P\) besitzen, wobei es nicht darauf ankommt, ob der Grenzpunkt zugleich ein Punkt von \(P\) ist oder nicht.

Da hiernach die Ableitung einer Punktmenge \(P\) wieder eine bestimmte Punktmenge \(P'\) ist, so kann auch von dieser die Ableitung gesucht werden, welche alsdann \emph{zweite Ableitung} von \(P\) genannt und mit \(P''\) bezeichnet wird; durch eine Fortsetzung dieses Verfahrens erhält man die \(\nu^{\text{te}}\) Ableitung von \(P\), welche mit \(P^{(\nu)}\) bezeichnet wird.

Hier kann es nun vorkommen, dass der Progress der Ableitungen \(P'\), \(P''\), \(\cdots\) zu einer Ableitung \(P^{(n)}\) führt, welche aus Punkten besteht, die in jedem endlichen Bereiche nur in endlicher Anzahl vorkommen, so dass \(P^{(n)}\) \emph{keine} Grenzpunkte und folglich auch keine Ableitung hat; in diesem Falle sagen wir von der Punktmenge \(P\), dass sie von der \emph{ersten Gattung} und von der \(n^{\text{ten}}\) \emph{Art} sei. Bricht aber die Reihe der Ableitungen von \(P\), die Reihe \(P'\), \(P''\), \(P'''\), \(\cdots\) \(P^{(\nu)}\), \(\cdots\) \emph{nicht} ab, so sagen wir, dass die Punktmenge \(P\) von der \emph{zweiten Gattung} sei.

Leicht erkennt man hieraus, dass wenn \(P\) von der ersten Gattung und \(n^{\text{ter}}\) Art ist, alsdann auch \(P'\), \(P''\), \(P'''\) \(\cdots\) zur ersten Gattung gehören und dabei resp. von der \(\overline{n-1}^{\text{ten}}\), \(\overline{n-2}^{\text{ten}}\), \(\overline{n-3}^{\text{ten}}\) \(\cdots\) Art sind, dass ferner, wenn \(P\) zur zweiten Gattung gehört, ein gleiches auch von allen ihren Ableitungen \(P'\), \(P''\) \(\cdots\) gilt. Bemerkenswerth ist ferner, dass alle Punkte von \(P''\), \(P'''\) \(\cdots\) auch immer Punkte von \(P'\) sind, während ein zu \(P'\) gehöriger Punkt nicht nothwendig auch ein solcher von \(P\) ist.

Weiter ergeben sich wichtige Charaktere einer Punktmenge \(P\), wenn ihr Verhalten zu einem gegebenen, continuirlichen Intervall \((\alpha\cdots\beta)\), (dessen Endpunkte wir als ihm zugehörig ansehen) ins Auge gefasst wird. Hier kann es vorkommen, dass einzelne oder auch alle Punkte dieses Intervalles zugleich Punkte von \(P\) sind, oder auch dass kein Punkt von \((\alpha\cdots\beta)\) Punkt von \(P\) ist; im letzteren Fall sagen wir, dass \(P\) ganz ausserhalb des Intervalles \((\alpha\cdots\beta)\) liegt. Liegt \(P\) theilweise oder ganz im Intervalle \((\alpha\cdots\beta)\), so kann der bemerkenswerthe Fall eintreten, dass \emph{jedes noch so kleine} in \((\alpha\cdots\beta)\) enthaltene Intervall \((\gamma\cdots\delta)\) Punkte von \(P\) enthält. In einem solchen Falle wollen wir sagen, dass \emph{\(P\) im Intervalle \((\alpha\cdots\beta)\) überall-dicht} sei. \emph{Beispiele} von solchen im Intervall \((\alpha\cdots\beta)\) \emph{überall-dichten} Punktmengen sind: 1) Jede Punktmenge, zu welcher alle Punkte des Intervalles \((\alpha\cdots\beta)\) als Elemente mitgehören, 2) die Punktmenge, welche aus allen denjenigen Punkten des Intervalles \((\alpha\cdots\beta)\) besteht, deren Abscissen rationale Zahlen sind, 3) die Punktmenge, welche aus allen denjenigen Punkten des Intervalles \((\alpha\cdots\beta)\) besteht, deren Abscissen \NFolio{M15}{3}rationale Zahlen der Form \(\frac{2n+1}{2^{m}}\) (wo \(n\) und \(m\) ganze, rationale Zahlen) sind.

Aus dieser Erklärung des Ausdruckes „\emph{überall-dicht in einem gegebenen Intervalle}“ folgt, dass wenn eine Punktmenge in einem Intervalle \((\alpha\cdots\beta)\) \emph{nicht überall-dicht} ist, ein in jenem enthaltenes Intervall \((\gamma\cdots\delta)\) \emph{nothwendig} existiren muss, in welchem kein einziger Punkt von \(P\) liegt. Ferner lässt sich zeigen, dass wenn \(P\) im Intervall \((\alpha\cdots\beta)\) überall-dicht ist, alsdann von \(P'\) nicht nur ein Gleiches gilt, sondern dass auch \(P'\) \emph{alle Punkte} des Intervalles \((\alpha\cdots\beta)\) zu den ihren hat. Diese Eigenschaft von \(P'\) liesse sich auch zum Ausgangspunkte der Erklärung des \emph{Ueberall-dicht-seins} in einem Intervalle nehmen, indem man sagen kann: eine Punktmenge \(P\) wird in einem Intervalle \((\alpha\cdots\beta)\) \emph{überall-dicht} genannt, wenn ihre Ableitung \(P'\) alle Punkte von \((\alpha\cdots\beta)\) als Elemente enthält.

Ist \(P\) \emph{überall-dicht} in einem Intervalle \((\alpha\cdots\beta)\), so ist \(P\) auch \emph{überall-dicht} in jedem andern Intervalle \((\alpha'\cdots\beta')\), welches in jenem Intervalle enthalten ist.

Eine in einem Intervalle \((\alpha\cdots\beta)\) \emph{überall-dichte} Punktmenge \(P\) ist nothwendig von der \emph{zweiten Gattung}; denn auch \(P'\) und daher auch \(P''\), \(P'''\), \(\cdots\) sind alsdann im Intervalle \((\alpha\cdots\beta)\) \emph{überall-dicht}, dieser Progress der Ableitungen von \(P\) ist daher ein unbegrenzter, d. h. \(P\) gehört der \emph{zweiten Gattung} an.

Daraus ziehen wir den Schluss, dass eine Punktmenge \(P\) der \emph{ersten Gattung} in irgend einem vorgegebenen Intervalle \((\alpha\cdots\beta)\) sicher \emph{nicht} überall-dicht ist, dass folglich immer innerhalb \((\alpha\cdots\beta)\) ein Intervall \((\gamma\cdots\delta)\) gefunden werden kann, welches keinen einzigen Punkt von \(P\) enthält.

Ob nun auch umgekehrt \emph{jede} Punktmenge der \emph{zweiten Gattung} so beschaffen ist, dass ein Intervall \((\alpha\cdots\beta)\) existirt, in welchem sie \emph{überall-dicht} ist, diese Frage wird uns später beschäftigen.

Wir kommen nun zu einem ganz andern, nicht weniger bedeutungsvollen \emph{Eintheilungsgrunde} für lineare Punktmannichfaltigkeiten, nämlich zu ihrer \emph{Mächtigkeit}.

In der oben angeführten Abhandlung\Fn{\Name{Borchardt}'s Journal, \Go{de-f-C84-242}{Bd. 84, pag. 242}.} haben wir allgemein von zwei geometrischen, arithmetischen oder irgend einem andern, scharf ausgebildeten Begriffsgebiete angehörigen Mannichfaltigkeiten \(M\) und \(N\) gesagt, dass sie \emph{gleiche Mächtigkeit} haben, wenn man im Stande ist, sie nach irgend einem bestimmten Gesetze so einander zuzuordnen, dass zu jedem Elemente von \(M\) ein Element von \(N\) und auch umgekehrt zu jedem Elemente von \(N\) ein Element von \(M\) gehört.

\NFolio{M15}{4}Je nachdem nun zwei Mannichfaltigkeiten von gleicher oder verschiedener Mächtigkeit sind, können sie \emph{einer} und \emph{derselben Classe} oder \emph{verschiedenen Classen} zugetheilt werden. Diese allgemeinen Regeln lassen sich nun im Besondern auf die \emph{linearen Punktmengen} anwenden und es zerfallen daher dieselben in \emph{bestimmte Classen}; die Punktmengen einer Classe sind alle von gleicher \emph{Mächtigkeit}, dagegen Punktmengen, welche verschiedenen Klassen zugetheilt sind, verschiedene Mächtigkeit haben.

Jede specielle Punktmenge kann als \emph{Repräsentant} derjenigen Classe betrachtet werden, in welche sie gehört.

In \emph{erster Linie} bietet sich hier die Classe der \emph{in's Unendliche abzählbaren} Punktmengen dar, d. h. diejenigen Punktmengen, welche mit der natürlichen Zahlenreihe: 1, 2, 3, \(\ldots\), \(\nu\), \(\ldots\) gleiche Mächtigkeit haben und sich also in der Form einer einfach unendlichen Reihe, mit einem allgemeinen von \(\nu\) abhängigen Gliede, vorstellen lassen. In diese Classe gehören beispielsweise alle Punktmengen \emph{der ersten Gattung}; aber auch viele Punktmengen \emph{der zweiten Gattung} fallen in diese Classe, wie beispielsweise: 1) die Punktmenge, welche aus allen Punkten eines Intervalles besteht, deren Abscissen \emph{rationale} Zahlen sind\Fn{Man vergl. \Name{Borchardt's} Journal, \Go{de-f-C84-250}{Bd. 84, pag. 250}.}, 2) die Punktmenge, welche aus allen Punkten eines Intervalles besteht, deren Abscissen \emph{algebraische} Zahlen sind\Fn{Man vergl. \Name{Borchardt's} Journal, \Go{de-f-C77-258}{Bd. 77, pag. 258}.}.

\emph{Sodann} tritt uns diejenige Classe linearer Punktmengen entgegen, als deren Repräsentant wir ein beliebiges \emph{stetiges Intervall}, z. B. die Menge aller Punkte betrachten, deren Abscissen \(\geqq 0\) und \(\leqq 1\) sind.

In diese Classe gehören beispielsweise:

1) Jedes stetige Intervall \((\alpha\ldots\beta)\).

2) Jede Punktmenge, die aus mehreren getrennten, stetigen Intervallen \((\alpha\ldots\beta)\), \((\alpha'\ldots\beta')\), \((\alpha''\ldots\beta'')\) \(\ldots\), in endlicher oder unendlicher Anzahl besteht.

3) Jede Punktmenge, welche aus einem stetigen Intervalle dadurch hervorgeht, dass man eine \emph{endliche} oder \emph{abzählbar unendliche} Mannichfaltigkeit von Punkten \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_\nu\), \(\ldots\) daraus entfernt\Fn{Man vergl. \Name{Borchardt's} Journal, \Go{de-f-C84-254}{Bd. 84, pag. 254}.}.

Ob diese beiden Classen die \emph{einzigen} sind, in welche die linearen Punktmengen zerfallen, soll hier zunächst noch nicht untersucht werden; dagegen wollen wir den Nachweis führen, dass dieselben in \emph{Wirklichkeit verschiedene} Classen sind; um dies zu beweisen ist zu zeigen nöthig, dass irgend zwei Repräsentanten dieser beiden Classen sich \emph{nicht} eindeutig und vollständig einander zuordnen lassen.

Als Repräsentanten der zweiten Classe wählen wir auch hier \NFolio{M15}{5}das stetige Intervall \((0\ldots 1)\); würde diese Mannichfaltigkeit zugleich in die erste Classe gehören, so müsste eine einfach unendliche Reihe
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots\]
existiren, die aus \emph{allen reellen Zahlen} \(\geqq 0\) und \(\leqq 1\) besteht, so dass jede solche Zahl \(\zeta\) an einer bestimmten Stelle in jener Reihe vorhanden wäre. Dem widerspricht aber ein sehr allgemeiner Satz, welchen wir in \Name{Borchardt's} Journal, \Go{de-f-C77-260}{Bd. 77, pag. 260}, mit aller Strenge bewiesen haben, nämlich der folgende Satz:

„\emph{Hat man eine einfach unendliche Reihe}
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots\]
\emph{von reellen, ungleichen Zahlen, die nach irgend einem Gesetz fortschreiten, so lässt sich in jedem vorgegebenen Intervalle \((\alpha\ldots\beta)\) eine Zahl \(\eta\) (und folglich lassen sich deren unendlich viele) angeben, welche \Sp{nicht} in jener Reihe (als Glied derselben) vorkommt.}“

In Anbetracht des grossen Interesses, welches sich an diesen Satz, nicht blos bei der gegenwärtigen Erörterung, sondern auch in vielen anderen sowohl arithmetischen, wie analytischen Beziehungen, knüpft, dürfte es nicht überflüssig sein, wenn wir die dort befolgte Beweisführung, unter Anwendung vereinfachender Modificationen, hier deutlicher entwickeln.

Unter Zugrundelegung der Reihe:
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots,\]
(welcher wir das Zeichen \((\omega)\) beilegen) und eines beliebigen Intervalles \((\alpha\ldots\beta)\), wo \(\alpha < \beta\) ist, soll also nun gezeigt werden, dass in diesem Intervalle eine reelle Zahl \(\eta\) gefunden werden kann, welche in \((\omega)\) \emph{nicht} vorkommt.

I. Wir bemerken zunächst, dass wenn unsre Mannichfaltigkeit \((\omega)\) in dem Intervall \((\alpha\ldots\beta)\) \emph{nicht überall-dicht} ist, innerhalb dieses Intervalles ein anderes \((\gamma\ldots\delta)\) vorhanden sein muss, dessen Zahlen sämmtlich nicht zu \((\omega)\) gehören; man kann alsdann für \(\eta\) irgend eine Zahl des Intervalls \((\gamma\ldots\delta)\) wählen, sie liegt im Intervalle \((\alpha\ldots\beta)\) und kommt sicher in unsrer Reihe \((\omega)\) \emph{nicht} vor. Dieser Fall bietet daher keinerlei besondere Umstände; und wir können zu dem \emph{schwierigeren} übergehen.

II. Die Mannichfaltigkeit \((\omega)\) sei im Intervalle \((\alpha\ldots\beta)\) \emph{überall-dicht}. In diesem Falle enthält jedes, noch so kleine in \((\alpha\ldots\beta)\) gelegene Intervall \((\gamma\ldots\delta)\) Zahlen unserer Reihe \((\omega)\). Um zu zeigen, dass \emph{nichtsdestoweniger} Zahlen \(\eta\) im Intervalle \((\alpha\ldots\beta)\) existiren, welche in \((\omega)\) nicht vorkommen, stellen wir die folgende Betrachtung an.

Da in unserer Reihe:
\[\omega_1, \omega_2, \ldots, \omega_\nu \ldots\] \NFolio{M15}{6}sicher Zahlen \emph{innerhalb} des Intervalls \((\alpha\ldots\beta)\) vorkommen, so muss eine von diesen Zahlen den \emph{kleinsten Index} haben, sie sei \(\omega_{\varkappa_1}\), und eine andere: \(\omega_{\varkappa_2}\) mit dem nächst grösseren Index behaftet sein.

Die kleinere der beiden Zahlen \(\omega_{\varkappa_1}\), \(\omega_{\varkappa_2}\) werde mit \(\alpha'\), die grössere mit \(\beta'\) bezeichnet. (Ihre Gleichheit ist ausgeschlossen, weil wir voraussetzten, dass unsere Reihe aus lauter ungleichen Zahlen besteht.)

Es ist alsdann der Definition nach:
\[\alpha < \alpha' < \beta' < \beta,\]
ferner:
\[\varkappa_1 < \varkappa_2;\]
und ausserdem ist zu bemerken, dass alle Zahlen \(\omega_\mu\) unserer Reihe, für welche \(\mu \leqq \varkappa_2\) \emph{nicht} im Innern des Intervalls \((\alpha'\ldots\beta')\) liegen, wie aus der Bestimmung der Zahlen \(\omega_{\varkappa_1}\), \(\omega_{\varkappa_2}\) sofort erhellt. Ganz ebenso mögen \(\omega_{\varkappa_3}\), \(\omega_{\varkappa_4}\) die beiden mit den kleinsten Indices versehenen Zahlen unserer Reihen\Sic{c094} sein, welche in das \emph{Innere} des Intervalls \((\alpha'\ldots\beta')\) fallen und die kleinere der Zahlen \(\omega_{\varkappa_3}\), \(\omega_{\varkappa_4}\) werde mit \(\alpha''\), die grössere mit \(\beta''\) bezeichnet.

Man hat alsdann:
\[\begin{gathered} \alpha' < \alpha'' < \beta'' < \beta', \\ \varkappa_2 < \varkappa_3 < \varkappa_4, \end{gathered}\]
und man erkennt, dass alle Zahlen \(\omega_\mu\) unserer Reihe, für welche \(\mu \leqq \varkappa_4\) \emph{nicht} in das \emph{Innere} des Intervalls \((\alpha''\ldots\beta'')\) fallen.

Nachdem man unter Befolgung des gleichen Gesetzes zu einem Intervall \((\alpha^{(\nu-1)}, \ldots \beta^{(\nu-1)})\)\Sic{c095} gelangt ist, ergiebt sich das folgende Intervall dadurch aus demselben, dass man die beiden ersten (d. h. mit niedrigsten Indices versehenen) Zahlen unserer Reihe \((\omega)\) aufstellt (sie seien \(\omega_{\varkappa_{2\nu-1}}\) und \(\omega_{\varkappa_{2\nu}}\)), welche in das \emph{Innere} von \((\alpha^{(\nu-1)}\ldots\beta^{(\nu-1)})\) fallen; die kleinere dieser beiden Zahlen wird mit \(\alpha^{(\nu)}\), die grössere mit \(\beta^{(\nu)}\) bezeichnet.

Das Intervall \((\alpha^{(\nu)}\ldots\beta^{(\nu)})\) liegt alsdann im \emph{Innern} aller vorangegangenen Intervalle und hat zu unserer Reihe \((\omega)\) die \emph{eigenthümliche} Beziehung, dass alle Zahlen \(\omega_\mu\), für welche \(\mu \eqqless \varkappa_{2\nu}\), \emph{sicher nicht in seinem Innern} liegen. Da offenbar:
\[\varkappa_1 < \varkappa_2 < \varkappa_3 < \ldots, \varkappa_{2\nu-2} < \varkappa_{2\nu-1} < \varkappa_{2\nu}, \ldots\]
und diese Zahlen, als Indices, \emph{ganze} Zahlen sind, so ist:
\[\varkappa_{2\nu} \eqqgtr 2\nu,\]
und daher:
\[\nu < \varkappa_{2\nu};\]
wir können daher, und dies ist für das Folgende ausreichend, gewiss sagen:

\emph{Dass, wenn \(\nu\) eine beliebige ganze Zahl ist, die Grösse \(\omega_\nu\) ausserhalb des Intervalls \((\alpha^{(\nu)}\ldots\beta^{(\nu)})\) liegt.}

\NFolio{M15}{7}Da die Zahlen \(\alpha'\), \(\alpha''\), \(\alpha'''\), \(\ldots\), \(\alpha^{(\nu)}\), \(\ldots\) ihrer Grösse nach fortwährend wachsen, dabei jedoch im Intervalle \((\alpha\ldots\beta)\) eingeschlossen sind, so haben sie, nach einem bekannten Fundamentalsatze der Grössenlehre, eine Grenze, die wir mit \(A\) bezeichnen, so dass:
\[A = \Lim \alpha^{(\nu)} \text{ für } \nu = \infty.\]
Ein Gleiches gilt für die Zahlen \(\beta'\), \(\beta''\), \(\beta'''\), \(\ldots\), \(\beta^{(\nu)}\), \(\cdots\), welche fortwährend abnehmen und dabei ebenfalls im Intervalle \((\alpha\ldots\beta)\) liegen; wir nennen ihre Grenze \(B\), so dass:
\[B = \Lim \beta^{(\nu)} \text{ für } \nu = \infty.\]

Man hat offenbar:
\[\alpha^{(\nu)} < A \leqq B < \beta^{(\nu)}.\]

Es ist aber leicht zu sehen, dass der Fall \(A < B\) hier \emph{nicht} vorkommen kann; da sonst jede Zahl \(\omega_\nu\) unserer Reihe \emph{ausserhalb} des Intervalles \((A\ldots B)\) liegen würde, indem \(\omega_\nu\) ausserhalb des Intervalls \((\alpha^{(\nu)}\ldots\beta^{(\nu)})\) gelegen ist; unsere Reihe \((\omega)\) wäre im Intervall \((\alpha\ldots\beta)\) \emph{nicht überalldicht}, gegen die Voraussetzung.

Es bleibt daher nur der Fall \(A = B\) übrig und es zeigt sich nun, dass die Zahl:
\[\eta = A = B\]
in unserer Reihe \((\omega)\) \emph{nicht} vorkommt.

Denn, würde sie ein Glied unserer Reihe sein, etwa das \(\nu^{\text{te}}\), so hätte man: \(\eta = \omega_\nu\).

Die letztere Gleichung ist aber für keinen Werth von \(\nu\) möglich, weil \(\eta\) im \emph{Innern} des Intervalls \((\alpha^{(\nu)}\ldots\beta^{(\nu)})\), \(\omega_\nu\) aber \emph{ausserhalb} desselben liegt.

\Sp{Halle} a. d. S., im Januar 1879.

\Right{(Fortsetzung folgt.)}
\selectlanguage{german}\frenchspacing
\UnitStart{M16a}{1}{1880a. Bemerkung über trigonometrische Reihen}{1}
\Source{Mathematische Annalen 16 (1880), pp. 113–114}
\NFolio{M16a}{113}\ChapTitle{Bemerkung über trigonometrische Reihen.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a. d. Saale.}
Auf Seite 95 im \(64^{\text{ten}}\) Theile des Archivs der Math. u. Physik versucht Herr \Name{Appell} für einen von mir in \Name{Borchardt's} Journal Bd. 72 bewiesenen Satz einen einfacheren Beweis zu geben.

Es handelt sich darum, zu zeigen, dass, wenn für jeden speciellen Werth von \(x\) in einem Intervalle \((\alpha\cdots\beta)\) die Bedingung erfüllt ist:
\[\begin{gathered} \Lim (a_n \cos nx + b_n \sin nx) = 0 \\ \text{ für } n = \infty, \end{gathered}\]
alsdann \(a_n\) und \(b_n\) mit wachsendem \(n\) unendlich klein werden.

Herr \Name{Appell} versteht unter \(B_n\) den absolut grössten Werth, welchen die Function \(a_n \cos nx + b_n \sin nx\) für alle Werthe von \(x\) im Intervalle \((\alpha\cdots\beta)\) annimmt und sagt: „cette valeur \(B_n\) tend également sur \(0\) quand \(n\) augmente indéfiniment.“

Diese Behauptung jedoch, auf welche sich der ganze Beweis des Herrn \Name{Appell} gründet, ist, wenn sie nicht speciell begründet wird, durchaus \emph{unzulässig} und \emph{gleichbedeutend} mit der \emph{Annahme}, dass die Function
\[a_n \cos nx + b_n \sin nx\]
für alle Werthe von \(x\) im gedachten Intervalle in \emph{gleichem Grade} gegen Null convergirt,\Fn{Man sagt von einer \(f(n, x)\), dass sie mit unbegrenzt wachsendem \(n\) für alle Werthe von \(x\) eines Intervalls \((\alpha\cdots\beta)\) \emph{in gleichem Grade} unendlich klein wird oder sich der Null nähert, wenn, bei beliebig vorgegebener positiver Grösse \(\delta\), eine Zahl \(n_\delta\) angegeben werden kann, so dass für \(n \geqq n_\delta\) und \emph{für alle Werthe von \(x\)} im betrachteten Intervalle dem absoluten Betrage nach \(f(n, x)\) kleiner ist als \(\delta\).} wenn \(n\) in das Unendliche wächst.

Dass mit \emph{Hinzuziehung} dieser \emph{Annahme} der Beweis des Satzes \NFolio{M16a}{114}\emph{leicht} geführt werden kann, ist bereits von Herrn \Name{Heine} in \Name{Borchardt's} Journal Bd. 71, pag. 357 gezeigt worden.

Uebrigens habe ich eine etwas vereinfachende Darstellung meines, auf die \emph{Annahme} der Convergenz in gleichem Grade sich \emph{in keiner Weise} stützenden Beweises in den Math. Annalen \Go{de-f-M04-139}{Bd. IV, pag. 139} gegeben. Eine noch grössere Vereinfachung lässt sich, meines Erachtens, bei der Natur des Gegenstandes nicht erreichen.

\Sp{Halle} a. d. S., im September 1879.

\selectlanguage{german}\frenchspacing
\UnitStart{M16b}{1}{1880b. Fernere Bemerkung}{1}
\Source{Mathematische Annalen 16 (1880), pp. 267–269}
\NFolio{M16b}{267}\ChapTitle{Fernere Bemerkung über trigonometrische Reihen.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a. d. Saale.}
Zur näheren Erläuterung dessen, was ich auf pag. 113 dieses Bandes gesagt habe, erlaube ich mir noch Folgendes hinzuzufügen.

Dass der, von Herrn \Name{Appell}, im Archiv d. Math. u. Physik, 64 Th. pag. 96, \emph{implicite} angewandte Satz:

„\emph{Wenn für jeden speciellen Werth von \(x \geqq \alpha\) und \(\leqq \beta\):}
\[\Lim f(n, x) = 0 \quad \text{ \emph{für} } \quad n = \infty,\]
\emph{wo \(f(n, x)\) für jedes specielle \(n\) eine stetige Function von \(x\) bedeutet, deren absolutes Maximum \(B_n\) sei, so ist:}
\[\Lim B_n = 0 \quad \text{ \emph{für} } \quad n = \infty.\text{“}\]
im Allgemeinen \emph{falsch} ist, geht unter anderm aus dem folgenden einfachen Beispiele hervor:
\[f(n, x) = \frac{nx(1-x)}{n^2x^2 + (1-x)^2}\]
für
\[0 \leqq x \leqq 1.\]
Hier ist für jedes specielle \(x \geqq 0\) und \(\leqq 1\):
\[\Lim f(n, x) = 0 \quad \text{ für } \quad n = \infty;\]
es ist ferner \(f(n, x)\) eine stetige Function von \(x\); \emph{nichtsdestoweniger} ist \(B_n = f\left(n, \frac{1}{n+1}\right) = \frac{1}{2}\) und es wird also in diesem Falle \(B_n\) \emph{nicht} unendlich klein.

Dass für den Fall
\[f(n, x) = a_n \cos nx + b_n \sin nx,\]
(wenn die Bedingung
\[\Lim f(n, x) = 0 \quad \text{ für } \quad n = \infty,\]
für jeden speciellen Werth von \(x \geqq \alpha\) und \(\leqq \beta\) erfüllt ist) \emph{in der That} auch
\[\Lim B_n = 0 \text{ für } n = \infty,\]
\emph{ergiebt sich erst als eine unmittelbare Folge meines Beweises} (Math. Annalen \Go{de-f-M04-139}{Bd. IV, pag. 139}); es darf aber diese Thatsache nicht ohne \NFolio{M16b}{268}Beweis \emph{vorausgesetzt} werden, da sonst hiermit, wie bei Herrn \Name{Appell}, \emph{gewissermassen} ein circulus vitiosus begangen wird.

Einen andern Beweis für den in Rede stehenden Satz über trigonometrische Reihen hat Herr P. \Name{du Bois-Reymond} in einer Abhandlung „Beweis, dass die Coefficienten etc. § 15., Note 12, Abh. d. königl. bayr. Ak. der W. II. Cl. XII. Bd. I. Abth.“ versucht; derselbe beruht jedoch auf ähnlichen Voraussetzungen, wie die des Herrn \Name{Appell} und ist daher ebenso unzulässig.

Durch das oben gegebene Beispiel wird übrigens noch eine andere Frage berührt.

Bekanntlich haben \Name{Abel} und später \Name{Seidel} auf das Vorkommen der ungleichmässigen Convergenz unendlicher Reihen aufmerksam gemacht, \Name{Abel}, indem er auf einen Irrthum \Name{Cauchy's} in dessen analyse algébrique hinwies, in welcher \Name{Cauchy} aus dem Umstande der Convergenz einer Reihe für alle Werthe von \(x \geqq \alpha\) und \(\leqq \beta\) auf die Stetigkeit der Reihensumme einen Schluss zog und dabei unbewusst die \emph{Voraussetzung} der \emph{gleichmässigen} Convergenz eintreten liess, welche in der That, wenn die einzelnen Glieder der Reihe stetige Functionen von \(x\) sind, die Stetigkeit der Reihensumme zur Folge hat. \Name{Seidel} hat das Vorkommen der ungleichmässigen Convergenz in der „Note über eine Eigenschaft der Reihen, welche discontinuirliche Functionen darstellen, Denkschriften der Münchener Akademie, Jahrgang 1848“ ausführlich discutirt und gezeigt, wie Reihen, welche für jeden Werth von \(x \geqq \alpha\) und \(\leqq \beta\) convergiren und unstetige Functionen darstellen, \emph{ungleichmässig} convergiren müssen. \emph{Ungewiss} blieb darnach, ob die Unstetigkeit der dargestellten Function eine wesentliche Bedingung für das Vorkommen der ungleichmässigen Convergenz sei. Herr \Name{Heine} bezeichnet ausdrücklich in seiner Arbeit „Ueber trigonometrische Reihen, § 1.“ (Borch. Journal Bd. 71. pag. 353) diesen Gegenstand als \emph{noch nicht aufgeklärt.}

Es ist sogar von Herrn O. \Name{Stolz} der Versuch gemacht worden (Bericht des naturw. medicinischen Vereins in Innsbruck, v. December 1874), den Satz zu beweisen, dass\Fn{Herr \Name{Stolz} hat selbst bereits im Jahrb. d. Fortschr. d. Math. VII. Bd. p. 157 auf die Ungültigkeit seines Beweises aufmerksam gemacht, nachdem ich in einem Briefwechsel mit ihm (April 1875) meine Bedenken gegen seinen Beweis zur Geltung gebracht hatte.}, wenn in einer für jeden Werth von \(x \geqq \alpha\) und \(\leqq \beta\) gültigen Gleichung:
\[f(x) = \sum_{1}^{\infty} \varphi_\nu(x),\]
sowohl \(f(x)\), wie auch die \(\varphi_\nu(x)\) stetige Functionen von \(x\) sind, alsdann die Reihe rechts in \emph{gleichem Grade} convergirt. Dass dieser Satz \NFolio{M16b}{269}nicht zugestanden werden kann, wird \emph{nun} durch folgendes Beispiel gezeigt; setzt man:
\[\varphi_\nu(x) = \frac{\nu x(1-x)}{\nu^2x^2 + (1-x)^2} - \frac{(\nu+1)x(1-x)}{(\nu+1)^2x^2 + (1-x)^2},\]
so ist für \(0 \leqq x \leqq 1\):
\[\frac{x(1-x)}{x^2 + (1-x)^2} = \sum_{1}^{\infty} \varphi\,(x),\text{\Sic{c096}}\]
trennt man die ersten \(n - 1\) Glieder der Reihe ab, so ist der Rest:
\[R_n(x) = \frac{nx(1-x)}{n^2x^2 + (1-x)^2},\]
er wird zwar für jedes einzelne \(x\) mit unendlich wachsendem \(n\) unendlich klein, aber wie oben gezeigt wurde \emph{nicht} in gleichem Grade, weil es kein noch so grosses \(n\) giebt, so dass für \emph{alle} Werthe von \(x \geqq 0\) und \(\leqq 1\) die Ungleichung bestünde:
\[R_n(x) < \frac{1}{2}.\]
In der That hat man für jedes \(n\):
\[R_n\left(\frac{1}{n+1}\right) = \frac{1}{2}.\]

Wie ich nachträglich von befreundeter Seite aufmerksam gemacht werde, hat sowohl Herr \Name{du Bois-Reymond} in der oben citirten Abhandlung, Note 1, ein ähnliches, wenn auch complicirteres Beispiel gegeben, wie auch Herr \Name{Darboux} in seiner mir bisher unbekannt gebliebenen Abhandlung „Mémoire sur les fonctions discontinues“ die nämliche Frage discutirt, so dass ich den genannten Herren in diesem Punkte mit Vergnügen die Priorität zugestehen kann. Das folgende von Herrn \Name{Darboux} herrührende Beispiel bietet noch ein besonderes Interesse dar, indem es nicht nur eine Reihe liefert, die ungleichmässig convergirt und dennoch eine stetige Function darstellt, sondern auch die \emph{bestimmte gliedweise} Integration in einem Intervalle, dessen einer Endwerth \(0\) ist, \emph{nicht} zulässt.

Man hat für jedes reelle \(x\):
\[2xe^{-x^2} = \sum_{1}^{\infty} (2\nu xe^{-\nu x^2} - 2(\nu+1)xe^{-(\nu+1)x^2});\]
der Rest nach Abtrennung der \(n - 1\) ersten Glieder ist hier:
\[R_n(x) = 2nxe^{-nx^2} \text{ und man hat: } \int_{0}^{\beta} R_n(x)dx = (1 - e^{-n\beta^2}),\]
welches Integral mit wachsendem \(n\) \emph{nicht} unendlich klein wird.

\Sp{Halle} a. d. Saale, im December 1879.

\selectlanguage{german}\frenchspacing
\UnitStart{M16c}{1}{1880c. Zahlentheoretische Functionen}{1}
\Source{Mathematische Annalen 16 (1880), pp. 583–588}
\NFolio{M16c}{583}\ChapTitle{Zur Theorie der zahlentheoretischen Functionen.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a. d. Saale.\Fn{Abgedruckt aus den Nachrichten der K. Ges. d. W. zu Göttingen.}}
Eine kürzlich von Herrn R. \Name{Lipschitz} in den C. R. der Pariser Akademie (8. Dec. 1879) veröffentlichte Notiz über die Sätze
\[\sum_{n} f(n)n^{-s} = (\zeta(s))^2 \tag{1}\]
\[\sum_{n} g(n)n^{-s} = \zeta(s)\zeta(s-1) \tag{2}\]
\[\sum_{n} \varphi(n)n^{-s} = \frac{\zeta(s-1)}{\zeta(s)}, \tag{3}\]
(wo \(\zeta(s) = \sum_{n} n^{-s}\), \(f(n)\) die Anzahl der Divisoren von \(n\), \(g(n)\) die Summe derselben, \(\varphi(n)\) die Anzahl der Zahlen ist, welche rel. prim zu \(n\) und kleiner als \(n\) sind; wo in den Summen der Buchstabe \(n\), wie auch im \emph{Folgenden} die Buchstaben \(\nu\), \(\mu\), \(\nu_0\), \(\nu_1\), \(\ldots\) etc. alle positiven ganzen Zahlen zu durchlaufen haben, wenn nicht Besonderes über sie bestimmt wird), brachte mir eine Untersuchung wieder in Erinnerung, welche ich vor einer längeren Reihe von Jahren unter dem Eindrucke der Arbeit \Name{Riemanns}: Ueber die Anzahl der Primzahlen unter einer gegebenen Grösse (Monatsb. d. Berl. Akad. Nov. 1859) ausgeführt und in welcher ich nicht nur \emph{jene}, sondern auch noch \emph{allgemeinere} Sätze entwickelt und \emph{Folgerungen} aus ihnen gezogen habe, wovon ich hier Einiges mittheilen möchte.

Die oben angeführten Sätze und alle desselben Charakters beruhen auf der von \Name{Lejeune Dirichlet} häufig gebrauchten \Name{Euler}'schen Identität:
\[\prod_{p} \sum_{\alpha} \psi(p^\alpha)p^{-\alpha s} = \sum_{n} \psi(n) \cdot n^{-s}, \tag{4}\] \NFolio{M16c}{584}wo der Buchstabe \(\alpha\) die Zahlen \(0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  \ldots\) zu durchlaufen hat, während in dem Producte der Buchstabe \(p\) alle Primzahlwerthe \(2,\penalty300  3,\penalty300  5,\penalty300  7,\penalty300  11,\penalty300  \ldots\) erhält; es bedeutet \(\psi(n)\) \emph{irgend} eine Function von \(n\), welche der Functionalgleichung:
\[\psi(m)\psi(n) = \psi(mn) \tag{5}\]
genügt, wenn \(m\) und \(n\) rel. prim zu einander sind.

Unter \(\eta(n)\) verstehen wir im Folgenden diejenige zahlentheoretische Function, welche, wenn \(n\) durch \emph{kein} von \(1\) verschiedenes Quadrat theilbar ist, die Werthe \(+1\) oder \(-1\) erhält, je nachdem die Anzahl der in \(n\) aufgehenden Primzahlen gerade oder ungerade ist; in den übrigen Fällen hat \(\eta(n)\) den Werth \(0\). Man hat alsdann:
\[\sum_{n} \eta(n)n^{-s} = \frac{1}{\zeta(s)}. \tag{6}\]
Die Gleichnng\Sic{c097} (3) lässt sich in folgender Form schreiben:
\[\sum_{\mu} \mu^{-s} \cdot \sum_{\nu} \varphi(\nu)\nu^{-s} = \sum_{n} n \cdot n^{-s}\]
und ergiebt, wenn beide Seiten verglichen werden, den bekannten Satz:
\[\sum_{\nu} \varphi(\nu) = n, \tag{7}\]
wo die Summation über alle Zahlen \(\nu\) auszudehnen ist, welcher\Sic{c099} der Gleichung \(\nu\mu = n\) genügen, d. h. über alle Divisoren \(\nu\) von \(n\).

Multiplicirt man aber die aus (3) fliessenden \(\varrho\) Gleichungen:
\[\begin{gathered} \sum_{\nu_0} \varphi(\nu_0)\nu_0^{-s} = \frac{\zeta(s-1)}{\zeta(s)}; \quad \sum_{\nu_1} \varphi(\nu_1)\nu_1^{-(s+1)} = \frac{\zeta(s)}{\zeta(s+1)}; \cdots \\ \sum_{\nu_{\varrho-1}} \varphi(\nu_{\varrho-1})\nu_{\varrho-1}^{-(s+\varrho-1)} = \frac{\zeta(s+\varrho-2)}{\zeta(s+\varrho-1)} \end{gathered}\]
in einander und mit der Gleichung:
\[\sum_{\nu_\varrho} \nu_\varrho^{-(s+\varrho-1)} = \zeta(s+\varrho-1),\]
so erhält man den allgemeineren Satz:
\[\sum_{\nu_0, \nu_1, \ldots \nu_{\varrho-1}} \nu_0^{\varrho-1} \varrho_1^{\varrho-2} \cdots \nu_{\varrho-3}^2 \nu_{\varrho-2}^1 \varphi(\nu_0)\varphi(\nu_1)\cdots\varphi(\nu_{\varrho-1}) = n^\varrho.\text{\Sic{c098}} \tag{8}\]
Hier ist die Summe auszudehnen über alle verschiedenen Lösungen \(\nu_0, \nu_1, \cdots \nu_{\varrho-1}\) der Gleichung:
\[\nu_0\nu_1\nu_2\cdots\nu_{\varrho-1}\nu_\varrho = n.\]
Dass dieser Satz (8) auch auf rein zahlentheoretischem Wege als eine \NFolio{M16c}{585}Folge von (7) (freilich nicht durch Potenzirung) abgeleitet werden kann, geht schon aus dem \emph{bekannten} Umstande hervor, dass der Satz (7) für die Function \(\varphi(n)\) \emph{bestimmend} ist, indem \emph{nur} \(\varphi(n)\) dieser Gleichung genügt.

Ist \(f_{\varrho-1}(n)\) die \emph{Anzahl} jener Lösungen, so genügt \(f_{\varrho-1}(n)\) der Functionalgleichung (5), und wenn \(p\) eine Primzahl ist, so hat man:
\[f_{\varrho-1}(p^\alpha) = \frac{(\alpha+1)(\alpha+2)\cdots(\alpha+\varrho)}{1 \cdot 2 \cdot 3 \cdots \varrho}. \tag{9}\]
Daraus folgt unter Anwendung von (4):
\[\sum_{n} f_{\varrho-1}(n)n^{-s} = (\zeta(s))^{\varrho+1}. \tag{10}\]
Im engen Zusammenhange mit \(f_{\varrho-1}(n)\) steht eine Function \(\Theta_{\varrho-1}(n)\), die auch der Functionalgleichung (5) unterworfen ist und für welche, wenn \(p\) eine Primzahl ist:
\[\Theta_{\varrho-1}(p^\alpha) = \frac{(a+1)(\alpha+2)\cdots(a+\varrho) - (\alpha-1)(\alpha-2)\cdots(\alpha-\varrho)}{1 \cdot 2 \cdot 3 \cdots \varrho}.\text{\Sic{c100}\Sic{c101}} \tag{11}\]
Man erhält bei Anwendung von (4):
\[\sum_{n} \Theta_{\varrho-1}(n)n^{-s} = \frac{(\zeta(s))^{\varrho+1}}{\zeta(\overline{\varrho+1} \cdot s)}. \tag{12}\]
und es ergeben sich nun aus (6), (10) und (12) leicht die Sätze:
\[\sum_{\nu} f_{\varrho-2}(\nu) = f_{\varrho-1}(n); \cdots \{\nu\mu = n\}. \tag{13}\]
\[\sum_{\nu} \Theta_{\varrho-1}(\nu) = f_{\varrho-1}(n); \cdots \{\nu\mu^{\varrho+1} = n\}. \tag{14}\]
\[\sum_{\nu,\mu} \eta(\mu)f_{\varrho-1}(\nu) = \Theta_{\varrho-1}(n); \cdots \{\nu\mu^{\varrho+1} = n\}. \tag{15}\]
Wir haben hier neben jede dieser Formeln in Klammer \(\{\cdots\}\) die Gleichung gesetzt, welcher in der betreffenden Summe die Buchstaben \(\nu\), \(\mu\) unterworfen sind.

Im Besondern erhält man aus diesen Sätzen folgende Resultate:
\[\begin{gathered} \text{es ist } \Theta_0(p^\alpha) = 2; \quad \Theta_1(p^\alpha) = 3\alpha; \quad \Theta_2(p^\alpha) = 2(\alpha^2+1); \\ \Theta_3(p^\alpha) = \frac{5}{6}\alpha(\alpha^2+5); \end{gathered}\]
versteht man daher, wenn \(n = p^\alpha q^\beta r^\gamma \cdots\), unter \(\varpi(n)\) die Anzahl der verschiedenen Primzahlen \(p,\penalty300  q,\penalty300  r,\penalty300  \cdots\) unter \(\varkappa(n)\) das Product \(\alpha\beta\gamma\cdots\), unter \(\lambda(n)\) das Product \((\alpha^2+1)(\beta^2+1)\cdots\); unter \(\lambda_1(n)\) das Product: \((\alpha^2+5)(\beta^2+5)\cdots\), \(\varkappa(1) = 1\); \(\lambda(1) = \lambda_1(1) = 1\); so hat man:
\NFolio{M16c}{586}\[f(n) = \sum_{\nu} 2^{\varpi(\nu)} \cdots \{\nu\mu^2 = n\}. \tag{16}\]
\[f_1(n) = \sum_{\nu} 3^{\varpi(\nu)} \varkappa(\nu) \cdots \{\nu\mu^3 = n\}. \tag{17}\]
\[f_2(n) = \sum_{\nu} 2^{\varpi(\nu)} \lambda(\nu) \cdots \{\nu\mu^4 = n\}. \tag{18}\]
\[f_3(n) = \sum_{\nu} \left(\frac{5}{6}\right)^{\varpi(\nu)} \varkappa(\nu)\lambda_1(\nu) \cdots \{\nu\mu^5 = n\}. \tag{19}\]
Durch Vergleichung der Formeln (1), (2), (3), (10) ergeben sich noch die Sätze:
\[g(n) = \sum_{\nu,\mu} \varphi(\nu)f(\mu); \cdots \{\nu\mu = n\}. \tag{20}\]
\[nf(n) = \sum_{\nu,\mu} \varphi(\nu)g(\mu); \cdots \{\nu\mu = n\}. \tag{21}\]
\[\sum_{\nu,\mu} f(\nu)g(\mu) = \sum_{\mu,\nu} \mu f_1(\nu); \cdots \{\nu\mu = n\}. \tag{22}\]
Bei Anwendung der Formel (4) findet man noch folgende Sätze:
\[\sum_{n} \varkappa(n)n^{-s} = \frac{\zeta(s)\zeta(2s)\zeta(3s)}{\zeta(6s)}, \tag{23}\]
\[\sum_{n} \varrho(n)n^{-s} = \frac{\zeta(2s)}{\zeta(s)}, \tag{24}\]
\[\sum_{n} \sigma(n)n^{-s} = \frac{\zeta(s)\zeta(2s)}{\zeta(3s)}, \tag{25}\]
wo, wenn \(n = p^\alpha q^\beta r^\gamma \cdots\),: \(\varrho(n) = (-1)^{\alpha+\beta+\gamma+\cdots}\), und
\[\sigma(n) = \frac{3+(-1)^\alpha}{2} \cdot \frac{3+(-1)^\beta}{2} \cdot \frac{3+(-1)^\gamma}{2} \cdots \varrho(1) = \sigma(1) = 1.\]
Zu diesen Formeln könnten wir noch manche anderen hinzufügen, welche sich aus demselben Principe ergeben und verschiedene Folgerungen zulassen; es würde dies jedoch hier zu weit führen.

Um die hier vorkommenden zahlentheoretischen Functionen \(\varphi(n)\), \(f(n)\), \(g(n)\), \(\eta(n)\), etc. \(\cdots\) in \emph{analytische} Formen zu bringen, bedienen wir uns einer Methode, welche derjenigen verwandt ist, welche \Name{Lejeune Dirichlet}, \Name{Riemann} und \Name{Kronecker} (vergl. Monatsb. d. Berl. Akad. Febr. 1838, Nov. 1859 und Jan. 1878) in ähnlichen Fällen gebraucht haben.\Fn{Man vergleiche noch: \Name{Dirichlet}, Ueber die Best. d. mittleren Werthe etc. Abh. d. Berl. Ac. 1849; ferner \Name{Dirichlet}, Sur l'usage etc. \Name{Crelle} J. Bd. 18 und Recherches etc. \Name{Crelle} J. Bd. 19 u. 21.}

Sei \(\psi(n)\) irgend eine zahlentheoretische Function der ganzen, positiven \NFolio{M16c}{587}Zahl \(n\), welche nur die Bedingung erfüllt, dass die unendliche Reihe:
\[\sum_{n} \psi(n)n^{-s} = F(s) \tag{26}\]
für solche complexe Werthe von \(s = u + vi\), in welchen \(u\) positiv ist und eine angebbare Grenze überschreitet, \emph{absolut} convergirt. Sei \(\sigma\) ein reeller positiver, im Folgenden als \emph{constant} gebrauchter Werth von \(s\), für welchen jene Bedingung erfüllt ist, so dass sicher die Reihe:
\[F(\sigma+s) = \sum_{n} \psi(n)n^{-\sigma} \cdot n^{-s} \tag{27}\]
für alle Werthe von \(s = u + vi\), in welchen \(u\) \emph{nicht} negativ ist, absolut convergirt.

Wir betrachten die Function \(F(s)\) für die Werthe von \(s\), für welche die Reihe (26) convergirt, als \emph{bekannt}, was beispielsweise für die Annahmen \(\psi(n) = f(n)\), \(g(n)\), \(\varphi(n)\), \(\varkappa(n)\) durch die Sätze (1), (2), (3), (23) erfüllt ist, und suchen aus \(F(s)\) einen Ausdruck für \(\psi(n)\) zu gewinnen.

Zu dem Ende führen wir hülfsweise eine Function \(G(x)\) durch die für alle Werthe von \(x\), deren reeller Theil nicht negativ ist, \emph{absolut} und gleichmässig convergente Reihe ein:
\[G(x) = \sum_{n} \psi(n)n^{-\sigma}e^{-nx}. \tag{28}\]
Es ist bekanntlich, unter \(\Gamma(s)\) die bekannte \Name{Euler-Legendre}'sche Function verstanden:
\[n^{-s}\Gamma(s) = \int_{0}^{\infty} e^{-nx}x^{s-1}dx,\]
und daher:
\[F(\sigma+s) \cdot \Gamma(s) = \int_{0}^{\infty} G(x)x^{s-1}dx.\]
Setzt man hierin \(x = e^y\), \(s = u + vi\), wo \(u \eqqgtr 0\), so kommt:
\[F(\sigma+s) \cdot \Gamma(s) = \int_{-\infty}^{+\infty} G(e^y)e^{y(u+vi)}dy.\]
Diese Gleichung werde mit \(\frac{1}{2\pi}e^{-iv\eta}dv\) multiplicirt und nach \(v\) in den Grenzen \(-\infty\) und \(+\infty\) integrirt. Unter Anwendung der bekannten \Name{Fourier}'schen Formel:
\[f(\eta) = \frac{1}{2\pi}\int_{-\infty}^{+\infty} dv\int_{-\infty}^{+\infty} f(y)e^{iv(y-\eta)}dy\] \NFolio{M16c}{588}auf die Function \(f(\eta) = G(e^\eta) \cdot e^{\eta u}\) erhält man:
\[\frac{1}{2\pi}\int_{-\infty}^{+\infty} F(\sigma+s)\Gamma(s)e^{-iv\eta}dv = G(e^\eta)e^{\eta u}\]
und wenn man in dieser Gleichung \(\eta\) durch \(y = \log x\) ersetzt:
\[G(x) = \frac{1}{2\pi} \cdot \int_{-\infty}^{+\infty} F(\sigma+s)\Gamma(s) \cdot x^{-s}dv. \tag{30}\]
Durch diesen Ausdruck ist die Function \(G(x)\) auf die als bekannt vorausgesetzte Function \(F(s)\) \emph{allerdings}, wie aus der Ableitung hervorgeht, zunächst nur für \emph{reelle} positive Werthe von \(x\) zurückgeführt; man ist aber nach den bekannten neueren analytischen Fortsetzungsmethoden im Stande, daraus die Function \(G(x)\) auch für die übrigen Werthe von \(x\) auszudrücken.

Betrachten wir daher \(G(x)\) für rein imaginäre Werthe von \(x\) als bekannt und setzen \(x = ti\), so folgt, nach geläufiger Weise, aus (28):
\[\psi(n) = \frac{n^\sigma}{2\pi} \cdot \int_{0}^{2\pi} G(ti)e^{nti}dt. \tag{31}\]
Auf eine umformende Behandlung dieser Formeln (30) und (31) möchte ich bei einer späteren Gelegenheit eingehen, wo es sich zeigen wird, wie dieselben zur Bestimmung der asymptotischen Gesetze der betreffenden zahlentheoretischen Functionen \(\psi(n)\) dienen können.

\Sp{Halle} a. d. S., im Januar 1880.

\selectlanguage{german}\frenchspacing
\UnitStart{M17}{1}{1880d. Lineare Punktmannichfaltigkeiten, 2}{1}
\Source{Mathematische Annalen 17 (1880), pp. 355–358}
\NFolio{M17}{355}\ChapTitle{Ueber unendliche, lineare Punktmannichfaltigkeiten.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a. d. Saale.}
\Head{2.}
\Center{(Fortsetzung des Artikels in \Go{de-f-M15-1}{Bd. XV, pag. 1}.)}
Um die folgende Darstellung durch Abkürzung zu erleichtern, sei mir zunächst gestattet einiges Formale festzustellen.

Die Identität zweier Punktmengen \(P\) und \(Q\) werde durch die Formel: \(P \equiv Q\) ausgedrückt. Haben zwei Mengen \(P\) und \(Q\) kein gemeinschaftliches Element, so sagen wir, sie seien \emph{ohne Zusammenhang}. Entsteht eine Menge \(P\) aus der Zusammenfassung mehrerer: \(P_1\), \(P_2\), \(P_3\), \(\cdots\), in endlicher oder unendlicher Anzahl, welche paarweise keinen Zusammenhang haben, so schreiben wir:
\[P \equiv \{P_1, P_2, P_3, \cdots\}.\]

Gehören alle Punkte einer Menge \(P\) zu einer andern Menge \(Q\), so sagen wir: \(P\) sei in \(Q\) \emph{enthalten} oder auch \(P\) sei ein Divisor von \(Q\), \(Q\) ein Multiplum von \(P\). Sind \(P_1\), \(P_2\), \(P_3\), \(\cdots\) irgend welche Punktmengen in endlicher oder unendlicher Anzahl, so gehört zu ihnen sowohl ein kleinstes gemeinsames Multiplum, welches wir mit:
\[\mathfrak{M}(P_1, P_2, P_3, \cdots)\]
bezeichnen und welches die Menge ist, die aus allen verschiedenen Punkten von \(P_1\), \(P_2\), \(P_2\)\Sic{c102}, \(\cdots\) besteht und sonst keine anderen Punkte als Elemente besitzt, --- wie auch ein grösster gemeinsamer Divisor, den wir \(\equiv\)
\[\mathfrak{D}(P_1, P_2, P_3, \cdots)\]
setzen und welcher die Menge der Punkte ist, die allen \(P_1\), \(P_2\), \(P_3\), \(\cdots\) gemeinsam sind. Beispielsweise können wir, wenn \(P'\), \(P''\), \(P'''\), \(\cdots\) die auf einander folgenden Ableitungen einer Punktmenge \(P\) sind (s. Art. 1, pag. 2), sagen, dass \(P''\) ein Divisor von \(P'\), \(P'''\) sowohl \NFolio{M17}{356}Divisor von \(P''\), wie auch von \(P'\), allgemein \(P^{(\nu)}\) Divisor von \(P^{(\nu-1)}\), \(P^{(\nu-2)}\), \(\cdots\) \(P'\) ist; dagegen ist \(P'\) \emph{im Allgemeinen kein} Divisor von \(P\); wenn aber \(P\) selbst die erste Ableitung einer Menge \(Q\) ist, so ist \(P'\) Divisor von \(P\).

Es ist ferner zweckmässig ein Zeichen zu haben, welches die Abwesenheit von Punkten ausdrückt, wir wählen dazu den Buchstaben \(O\); \(P \equiv O\) bedeutet also, dass die Menge \(P\) \emph{keinen einzigen} Punkt enthält, also streng genommen als solche gar nicht vorhanden ist. Um auch hierfür ein Beispiel zu geben, so ist eine Punktmenge \emph{erster Gattung} und \(n^{\text{ter}}\) Art dadurch charakterisirt, dass:
\[P^{(n+1)} \equiv O,\]
dagegen \(P^{(n)}\) von \(O\) verschieden ist.

Zwei Mengen \emph{hängen} durch ihren grössten gemeinsamen Divisor \emph{zusammen}, und wenn der letztere \(\equiv 0\) ist, so sind sie \emph{ohne Zusammenhang}.

Besitzen zwei Punktmengen, \(P\) und \(Q\) gleiche \emph{Mächtigkeit}, gehören sie also zu \emph{einer} Classe (Art. 1, pag. 3 u. 4), so nennen wir sie \emph{äquivalent} und drücken diese Beziehung durch die Formel aus:
\[P \sim Q.\]

Hat man \(P \sim Q\); \(Q \sim R\); so ist auch immer:
\[P \sim R.\]

Ist ferner \(P_1\), \(P_2\), \(P_3\), \(\cdots\) eine Reihe von Mengen, welche paarweise keinen Zusammenhang haben, \(Q_1\), \(Q_2\), \(Q_3\), \(\cdots\) eine andere Reihe, von welcher das Gleiche gilt und hat man: \(P_1 \sim Q_1\); \(P_2 \sim Q_2\); \(P_3 \sim Q_3\); \(\cdots\), so ist auch:
\[\{P_1, P_2, P_3, \cdots\} \sim \{Q_1, Q_2, Q_3, \cdots\}.\]

\ShortRule
Die Punktmengen der ersten Gattung lassen sich, wie wir soeben gesehen, durch den Begriff der Ableitung, soweit er bisher entwickelt ist, vollkommen charakterisiren, für die der zweiten Gattung reicht jener Begriff nicht aus, hier wird eine Erweiterung desselben nothwendig, die sich bei tieferem Erfassen wie von selbst darbietet.

Man beachte, dass in der Reihe der Ableitungen \(P'\), \(P''\), \(P'''\), \(\cdots\) einer Menge \(P\) jedes Glied ein Divisor der vorangehenden ist, jede neue Ableitung \(P^{(\nu)}\) also aus der vorhergehenden \(P^{(\nu-1)}\) durch \emph{Wegfall} gewisser Punkte entsteht, \emph{ohne} dass neue Punkte hinzukommen.

Gehört \(P\) zur zweiten Gattung, so wird \(P'\) sich aus zwei wesentlich verschiedenen Punktmengen \(Q\) und \(R\) zusammensetzen, so dass:
\[P' \equiv \{Q, R\},\] \NFolio{M17}{357}die eine \(Q\) besteht aus denjenigen Punkten von \(P'\), welche bei hinreichendem Fortschreiten in der Folge \(P'\), \(P''\), \(P'''\), \(\cdots\) verloren gehen, die andere \(R\) umfasst diejenigen Punkte, welche in \emph{allen} Gliedern der Folge \(P'\), \(P''\), \(P'''\), \(\cdots\) erhalten bleiben, es ist also \(R\) definirt durch die Formel:
\[R \equiv \mathfrak{D}(P', P'', P''', \cdots).\]

Wir haben aber auch offenbar:
\[R \equiv \mathfrak{D}(P'', P''', P^{IV}, \cdots)\]
und allgemein:
\[R \equiv \mathfrak{D}(P^{(n_1)}, P^{(n_2)}, P^{(n_3)}, \cdots),\]
wo \(n_1\), \(n_2\), \(n_3\), \(\cdots\) irgend eine Reihe ins Unendliche wachsender ganzer, positiver Zahlen ist.

Diese aus der Menge \(P\) hervorgehende Punktmenge \(R\) werde nun durch das Zeichen:
\[P^{(\infty)}\]
ausgedrückt und Ableitung von \(P\) der Ordnung \(\infty\) genannt.

Die erste Ableitung von \(P^{(\infty)}\) werde mit \(P^{(\infty+1)}\), die \(n^{\text{te}}\) Ableitung von \(P^{(\infty)}\) mit \(P^{(\infty+n)}\) bezeichnet; \(P^{(\infty)}\) wird aber auch eine, im Allgemeinen von \(O\) verschiedene Ableitung von der Ordnung \(\infty\) haben, wir nennen sie \(P^{(2\infty)}\). Durch Fortsetzung dieser Begriffsconstructionen kommt man zu Ableitungen, die consequenterweise durch:
\[P^{(n_0\infty+n_1)}\]
zu bezeichnen sind, wo \(n_0\), \(n_1\) positive ganze Zahlen sind. Wir kommen aber auch darüber hinaus, indem wir:
\[\mathfrak{D}(P^{(\infty)}, P^{(2\infty)}, P^{(3\infty)}, \cdots)\]
bilden und dafür das Zeichen \(P^{(\infty^{2})}\) festsetzen.

Hieraus ergiebt sich durch Wiederholung derselben Operation und Combinirung mit den früher gewonnenen der allgemeinere Begriff:
\[P^{(n_0\infty^{2}+n_1\infty+n_2)},\]
und durch Fortsetzung dieses Verfahrens kommt man zu:
\[P^{(n_0\infty^{\nu}+n_1\infty^{\nu-1}+\cdots+n_\nu)},\]
wo \(n_0\), \(n_1\), \(\cdots\), \(n_\nu\) positive ganze Zahlen sind. Zu weiteren Begriffen gelangt man, indem man \(\nu\) variabel werden lässt; man setze:
\[P^{(\infty^{\infty})} \equiv \mathfrak{D}(P^{(\infty)}, P^{(\infty^{2})}, P^{(\infty^{3})}, \cdots).\]

Durch consequentes Fortschreiten gewinnt man successive die weiteren Begriffe:
\[P^{(n\infty^{\infty})}, P^{(\infty^{\infty+1})}, P^{(\infty^{\infty+n})}, P^{(\infty^{n\infty})}, P^{(\infty^{\infty^{n}})}, P^{(\infty^{\infty^{\infty}})} \text{ u. s. w.;}\] \NFolio{M17}{358}wir sehen hier eine dialektische Begriffserzeugung\Fn{Zu derselben bin ich vor nun zehn Jahren gelangt; bei Gelegenheit einer eigenthümlichen Darstellung des Zahlbegriffs (Math. Ann. Bd. V) habe ich entfernt darauf hingewiesen.}, welche immer weiter führt und dabei frei von jeglicher Willkür in sich nothwendig und consequent bleibt.

Für die Punktmengen der ersten Gattung ist, wie aus ihrem Begriffe folgt:
\[P^{(\infty)} \equiv O;\]
es ist bemerkenswerth, dass auch das Umgekehrte bewiesen werden kann: jede Punktmenge, für welche jene Gleichung besteht, ist von der ersten Gattung; die Mengen erster Gattung sind also durch jene Gleichung \emph{völlig charakterisirt}.

Es ist leicht, das Beispiel einer Punktmenge zweiter Gattung zu bilden, für welche \(P^{(\infty)}\) aus einem Punkte \(p\) besteht; man nehme in Intervallen, die auf einander folgen, an einander grenzen und dabei unendlich klein werdend gegen \(p\) convergiren, Punktmengen der ersten Gattung an, deren Ordnungszahlen über alle Grenzen hinaus wachsen, wenn die entsprechenden Intervalle sich dem \(p\) nähern, --- so bilden sie zusammengenommen ein derartiges Beispiel, welches zugleich die in Art. 1., pag. 3 aufgeworfene Frage erledigt, ob zu einer Punktmenge zweiter Gattung ein Intervall immer gehören müsse, in welchem sie \emph{überalldicht} sei; wir sehen an diesem Beispiel, dass dies \emph{keineswegs} erforderlich ist.

Mit gleicher Leichtigkeit construirt man Punktmengen der zweiten Gattung, für welche \(P^{(\infty+n)}\) oder \(P^{(2\infty)}\) oder allgemeiner:
\[P^{(n_0\infty^{\nu}+n_1\infty^{\nu-1}+\cdots+n_\nu)}\]
aus einem vorgeschriebenen Punkte \(p\) bestehen.

Alle derartigen Mengen sind in \emph{keinem} Intervalle überalldicht und gehören ausserdem der \emph{ersten} Classe an; sie gleichen in diesen beiden Beziehungen den Punktmengen erster Gattung.

\Right{(Fortsetzung folgt.)}
\Sp{Halle} im Mai 1880.

\selectlanguage{german}\frenchspacing
\UnitStart{M19}{1}{1882a. Condensation der Singularitäten}{1}
\Source{Mathematische Annalen 19 (1882), pp. 588–594}
\NFolio{M19}{588}\ChapTitle{Ueber ein neues und allgemeines Condensationsprincip der Singularitäten von Functionen.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a. d. Saale.}
Bekanntlich hat H. \Name{Hankel}, dessen scharfsinnige Publicationen den Verlust, welchen die Wissenschaft durch sein frühzeitiges Hinscheiden zu beklagen hat, aufs deutlichste hervortreten lassen, kurze Zeit vor seinem Ende eine Abhandlung veröffentlicht in Form eines Tübinger Universitätsprogramms (zum 6. März 1870): „Untersuchungen über die unendlich oft oscillirenden und unstetigen Functionen, ein Beitrag zur Feststellung des Begriffs der Function überhaupt“.

Es finden sich in dieser Schrift geistvolle, dem damaligen Standpunkte der betreffenden Fragen vollkommen entsprechende, auf genauer Kenntniss der einschlägigen Literatur beruhende, wenn auch in mancher Beziehung nicht ganz strenge Erörterungen über den Umfang des allgemeinen Functionsbegriffs und die ersten beachtenswerthen Versuche, Unterschiede ausfindig zu machen, auf welche eine naturgemässe Classification der betreffenden Begriffsgebiete gegründet werden könne. Jedenfalls hat diese Arbeit anregend auf die bezügliche Richtung der mathematischen Forschung gewirkt, wie man an vielen später erschienenen Untersuchungen anderer Mathematiker ersehen kann, z. B. an dem verdienstvollen Werke von Herrn \Name{Ulisses\Sic{c103} Dini}: „Fondamenti per la teorica delle funzioni di variabili reali“.

Dasselbe enthält einzelne Kapitel, welche ausdrücklich der genaueren Untersuchung und Umgrenzung von Fragen gewidmet sind, die H. \Name{Hankel}, wesentlich angeregt durch \Name{Riemann's} Forschungen im Gebiete der trigonometrischen Reihen, zum ersten Mal in obengenannter Abhandlung einer ausführlichen und selbständigen Besprechung unterzogen hat.

Der interessanteste Abschnitt in der \Name{Hankel}'schen Arbeit, auf dessen völlige Klarstellung die Bestrebungen des Herrn \Name{Dini} mit Erfolg gerichtet waren, bezieht sich auf eine Methode, welche von \NFolio{M19}{589}\Name{Hankel} \emph{„Condensationsprincip der Singularitäten“} genannt wird und mit welchem es ihm gelingt, aus Functionen \(\varphi(x)\), die an einer gegebenen Stelle, (\(x = 0\)), irgend eine Singularität (wie etwa eine Unstetigkeit oder den Mangel eines bestimmten Differentialquotienten) darbieten, andere Functionen herzustellen, welche dieselbe Art von Singularität nicht allein an unendlich vielen Stellen zeigen, sondern sogar an einer Mannichfaltigkeit von Stellen, welche, wie ich mich ausdrücke, in jedem Intervalle \emph{überalldicht} ist (s. Mathem. Ann. \Go{de-f-M15-2}{Bd. XV, pag. 2}). Es ist dies die Menge aller Stellen, für welche \(x\) eine rationale Zahl ist.

Das besagte Princip besteht einfach in der Bildung folgender Function:
\[f(x) = \sum_{\nu=1}^{\infty} c_\nu\varphi\left(\sin(\nu\pi x)\right), \tag{I}\]
wobei durch angemessene Wahl der Reihencoefficienten \(c_\nu\) für die Convergenz dieser Reihe sowohl, wie der aus ihr hervorgehenden Reihen, soweit letztere gebraucht werden, gesorgt werden muss.~---

Diese von \Name{Hankel} erfundene Methode der Condensation von gegebenen Singularitäten auf alle rationalen Stellen der Veränderlichen \(x\) birgt, so einfach sie scheint und so verdienstlich sie zweifellos auch gewesen ist, doch mancherlei Mängel in sich, die schon in einer kurzen Besprechung hervortreten, welche ich sehr bald nach Erscheinen der \Name{Hankel}'schen Schrift über dieselbe gegeben habe. (M. s. Literarisches Centralblatt v. 1871, pag. 150, v. 18. Februar).

\emph{Erstens} ist die Untersuchung der Function \(f(x)\) dadurch erschwert, dass die auf eine Stelle \(x = \frac{p}{q}\) übertragene Singularität an unendlich vielen Gliedern der Reihe gleichzeitig auftritt, nämlich an allen denjenigen Gliedern, in welchen, wenn \(p\) und \(q\) relativ prim sind, \(\nu\) ein ein\Sic{c104}Vielfaches von \(q\) ist; dadurch tritt die Möglichkeit einer gegenseitigen Compensation der Irregularitäten ein und es wird bestenfalls die Mühe gefordert, den Nachweis zu führen, dass diese Eventualität nicht vorliege.

\emph{Zweitens} führt man durch die Anwendung des Sinus unter dem Functionszeichen \(\varphi\) Schwankungen herbei, die den Gang der Function \(f(x)\) in überflüssiger und mit dem gesetzten Ziele gar nicht zusammenhängender Weise compliciren.

\emph{Drittens} endlich entbehrt die \Name{Hankel}'sche Methode insofern der \emph{Allgemeinheit}, als die Mannichfaltigkeit der Stellen, auf welche die Singularität von \(\varphi(x)\) übertragen wird, die Menge der \emph{rationalen Zahlen} ist und es ist nicht abzusehen, in wie weit sich das Princip auf andere Mengen von Singularitätsstellen verallgemeinern liesse. \NFolio{M19}{590}Nun bildet aber die Menge aller rationalen Zahlen ebenso wie andere Mannichfaltigkeiten, welche viel umfassender und inhaltreicher sind, wie beispielsweise die Menge \emph{aller algebraischen Zahlen}, wie ich vor acht Jahren gefunden, eine sogenannte \emph{abzählbare Menge}, (m. s. \Name{Borchardt's} J., Bd. 77, pag. 242\Sic{c106}, \Go{de-f-C84-250}{Bd. 84, pag. 250}, ferner Math. Ann. \Go{de-f-M15-4}{Bd. XV, pag. 4}); d. h. man kann eine solche Menge, \emph{unerachtet} und trotz ihres \emph{Ueberalldichtseins} in jedem Intervalle, (auf viele Weisen) nach einem bestimmten leicht zu definirenden Gesetze in die Form einer einfach unendlichen Reihe mit dem allgemeinen Gliede \(\omega_\nu\), wo \(\nu\) ein positiver unbeschränkter ganzzahliger Index ist, bringen, so dass jedes Glied oder Element der Menge an einer bestimmten Stelle \(\nu\) dieser Reihe steht und auch umgekehrt jedes Glied \(\omega_\nu\) der Reihe ein Element der gedachten Mannichfaltigkeit ist. --- Diese Bemerkung führt, worauf mich Herr \Name{Weierstrass} aufmerksam gemacht hat, zu einer viel einfacheren Methode der \emph{Condensation von Singularitäten} als die \Name{Hankel}'sche ist, und, was die Hauptsache zu sein scheint, es ist diese Methode zugleich frei von allen Umständen, welche die Anwendung jener älteren zugleich beschränken und erschweren. Ist wiederum \(\varphi(x)\) eine gegebene Function mit der einzigen singulären Stelle \(x = 0\) und hat man eine beliebige \emph{abzählbare} Menge von Werthen, die wir \(\omega_1,\penalty300  \omega_2,\penalty300  \cdots,\penalty300  \omega_\gamma,\penalty300  \cdots\)\Sic{c107} nennen, beispielsweise die Menge aller \emph{algebraischen} Zahlen, so setze man:
\[f(x) = \sum_{\nu=1}^{\infty} c_\nu\varphi(x - \omega_\nu), \tag{II}\]
wo durch passende Wahl der Coefficienten für die absolute und gleichmässige Convergenz der Reihe für \(f(x)\) und nöthigenfalls auch der aus ihr abgeleiteten oder mit ihr zusammenhängenden Reihen gesorgt werde.

Man erhält auf diese Weise Functionen, welche an \emph{allen} Stellen \(x = \omega_\mu\) dieselbe Art der Singularität haben, wie \(\varphi(x)\) an der Stelle \(x = 0\), und an den übrigen Stellen, welche von den Stellen \(\omega_\mu\) verschieden sind, wird sich \(f(x)\) im Allgemeinen regulär verhalten. Der Vorzug unserer Methode vor der älteren dürfte, neben der einfacheren Bildungsweise, auf den Umstand zurückzuführen zu\Sic{c105}sein, dass die auf die Stelle \(x = \omega_\mu\) übertragene Singularität \emph{ausschliesslich} dem \emph{einen} Gliede der Reihe (II) zu verdanken ist, in welchem \(\nu = \mu\) ist, während alle übrigen Glieder, in denen \(\nu\) von \(\mu\) verschieden ist, sich an der Stelle \(x = \omega_\mu\) regulär verhalten und auch ihre Gesammtheit, bei gehöriger Wahl der Coefficienten \(c_\nu\), keine fremdartige Complication herbeiführt.

Auf diese Weise scheint, da sowohl die Function \(\varphi(x)\) nach Massgabe des jeweiligen Bedürfnisses und desgleichen auch die \emph{abzählbare} \NFolio{M19}{591}Menge der Singularitätsstellen \(\omega_\mu\) \emph{frei} gewählt werden können, ein ziemlich weites Feld für singuläre Functionsbildungen und deren Untersuchung eröffnet, welches denjenigen Fachgenossen vielleicht nicht unwillkommen sein wird, die sich für die Ausbildung der Functionenlehre in der auch von \Name{Hankel} mit Erfolg betretenen Richtung interessiren.

Indem ich mir vorbehalte, auf diesen Gegenstand ausführlicher zurückzukommen, möchte ich hier nur auf zwei besondere Fälle aufmerksam machen, die ich der Güte meines hochverehrten früheren Lehrers, des Herrn \Name{Weierstrass} verdanke.

Das erste betrifft die Annahme \(\varphi(x) = \sqrt[3]{x}\), womit bei passender Wahl der positiven Coefficienten \(c_\nu\) eine Function \(f(x)\) gewonnen wird, die endlich und stetig für alle endlichen reellen Werthe von \(x\) ist, mit \(x\) gleichzeitig zu- und abnimmt, und dennoch die Eigenthümlichkeit hat, an allen Stellen \(x = \omega_\mu\) einen unendlich grossen Differentialquotienten zu besitzen. Das zweite Beispiel erlaube ich mir wörtlich, abgesehen von unbedeutenden Vereinfachungen, in der Darlegung des grossen Mathematikers zu geben.

Es sei \(x\) eine reelle Veränderliche und:
\[\varphi(x) = x - \frac{1}{2}x\sin\left(\frac{1}{2}\log(x^2)\right), \tag{1}\]
wo dem Logarithmus von \(x^2\) sein reeller Werth gegeben werden soll; so ist \(\varphi(x)\) differentiirbar für jeden von Null verschiedenen Werth der Grösse \(x\) und es liegt der Differentialquotient:
\[\begin{aligned} \varphi'(x) &= 1 - \frac{1}{2}\sin\left(\frac{1}{2}\log(x^2)\right) - \frac{1}{2}\cos\left(\frac{1}{2}\log(x^2)\right) \\ &= 1 - \frac{1}{\sqrt{2}}\sin\left(\frac{\pi}{4} + \frac{1}{2}\log(x^2)\right) \end{aligned} \tag{2}\]
beständig in dem durch die beiden Grenzen \(1 - \frac{1}{\sqrt{2}}\), \(1 + \frac{1}{\sqrt{2}}\) bezeichneten Intervalle. Sind daher \(x_1\), \(x_2\) irgend zwei bestimmte Werthe und setzt man:
\[\varphi(x_2) - \varphi(x_1) = (x_2 - x_1)\varphi(x_1, x_2), \tag{3}\]
so ergiebt sich zunächst für den Fall, wo \(x_1\), \(x_2\) dasselbe Zeichen haben, dass der Werth von \(\varphi(x_1, x_2)\) ebenfalls in dem angegebenen Intervalle liegt. Da aber \(\varphi(x)\) eine durchweg stetige Function ist, so gilt das Gesagte auch, wenn eine der Grössen \(x_1\), \(x_2\) gleich Null ist. Haben endlich diese Grössen verschiedene Zeichen, so hat man:
\[\begin{gathered} \varphi(x_2) = x_2\varphi(0, x_2), \quad \varphi(x_1) = x_1\varphi(x_1, 0), \\ \varphi(x_2) - \varphi(x_1) = (x_2 - x_1)\left\{\frac{x_2}{x_2 - x_1}\varphi(0, x_2) + \frac{-x_1}{x_2 - x_1}\varphi(x_1, 0)\right\} \end{gathered}\] \NFolio{M19}{592}und es ist demnach, da \(\frac{x_2}{x_2 - x_1}\), \(\frac{-x_1}{x_2 - x_1}\) positive Grössen und die Summe derselben gleich \(1\) ist, \(\varphi(x_1, x_2)\) ein Mittelwerth zwischen \(\varphi(0, x_2)\) und \(\varphi(x_1, 0)\), also nach dem eben Bemerkten auch jetzt in dem genannten Intervalle enthalten. Man hat daher in allen Fällen:
\[1 - \frac{1}{\sqrt{2}} \leqq \frac{\varphi(x_2) - \varphi(x_1)}{x_2 - x_1} \leqq 1 + \frac{1}{\sqrt{2}}. \tag{4}\]

Dies vorausgeschickt sei nun:
\[\omega_1, \omega_2, \omega_3, \cdots, \omega_\nu, \cdots \tag{5}\]
\emph{irgend eine abzählbare} Mannigfaltigkeit von reellen unter einander verschiedenen Zahlwerthen, ferner:
\[c_1, c_2, c_3, \cdots, c_\nu, \cdots \tag{6}\]
eine unendliche Reihe \emph{positiver} Grössen, welche nur die Bedingungen zu erfüllen hat, dass die \emph{beiden} Reihen:
\[\sum_{\nu=1}^{\infty} c_\nu \text{ und } \sum_{\nu=1}^{\infty} [\omega_\nu]c_\nu\]
convergiren. (Ich bemerke, dass was auch die Reihe (5) sei, die Reihe (6) immer so gewählt werden kann, dass diese beiden Bedingungen zugleich realisirt sind. Besonders einfach lässt sich solches erreichen, wenn (5) aus \emph{allen algebraischen} Zahlen in \emph{derjenigen Anordnung} besteht, welche ich in \Name{Borchardt's} Journal \Go{de-f-C77-259}{Bd. 77, pag. 259} aufgestellt habe. Man überzeugt sich nämlich leicht, dass bei dieser Anordnung sämmtlicher reellen algebraischen Zahlen immer \([\omega_\nu] < \nu\); es genügt also in diesem Falle \(c_\nu = k^\nu\) zu setzen, um jenen beiden Bedingungen zu genügen, vorausgesetzt nur \(k > 0\) und \(< 1\).)

Nun definire man eine Function \(f(x)\) mittels der Gleichung:
\[f(x) = \sum_{\nu=1}^{\infty} c_\nu\varphi(x - \omega_\nu), \tag{7}\]
so ist \(f(x)\) eine continuirliche Function, welche ebenso wie \(\varphi(x)\) mit der Veränderlichen \(x\) gleichzeitig wächst und abnimmt und über deren Differentiirbarkeit sich folgendes feststellen lässt:

1. Giebt man der Veränderlichen \(x\) einen Werth \(x_0\), der \emph{nicht} in der Reihe (5) enthalten ist, so nähert sich der Quotient:
\[\frac{f(x_0 + h) - f(x_0)}{h},\]
wenn die Veränderliche \(h\) irgendwie unendlich klein wird, einer bestimmten endlichen Grenze und diese wird erhalten, wenn man in der angegebenen Reihe (7) von jedem einzelnen Gliede die Ableitung bestimmt und dann \(x = x_0\) setzt.

\NFolio{M19}{593}Zunächst folgt aus (2) und der über die Grössen \(c_\nu\) gemachten Annahme, dass die Reihe:
\[g(x_0) = \sum_{\nu=1}^{\infty} c_\nu\varphi'(x_0 - \omega_\nu) \tag{8}\]
einen bestimmten endlichen Werth hat. Unter \(\mu\) eine beliebige ganze positive Zahl verstehend, sei nun:
\[\left\{\begin{aligned} S_\mu &= \sum_{\nu=1}^{\mu} c_\nu\varphi'(x_0 - \omega_\nu), \\ S_\mu' &= \sum_{\mu+1}^{\infty} c_\nu\varphi'(x_0 - \omega_\nu), \end{aligned}\right. \tag{9}\]
ferner:
\[\left\{\begin{aligned} f_\mu(x) &= \sum_{\nu=1}^{\mu} c_\nu\varphi(x - \omega_\nu), \\ F_\mu(x) = f(x) - f_\mu(x) &= \sum_{\nu=\mu+1}^{\infty} c_\nu\varphi(x - \omega_\nu), \\ C_\mu &= \sum_{\nu=\mu+1}^{\infty} c_\nu, \end{aligned}\right. \tag{10}\]
so wird:
\[\frac{f(x_0 + h) - f(x_0)}{h} = \frac{f_\mu(x_0 + h) - f_\mu(x_0)}{h} + \frac{F_\mu(x_0 + h) - F_\mu(x_0)}{h},\]
und es ist nach dem Obigen für einen beliebigen von Null verschiedenen Werth der Grösse \(h\):
\[C_\mu\left(1 - \frac{1}{\sqrt{2}}\right) \leqq \frac{F_\mu(x_0 + h) - F_\mu(x_0)}{h} \leqq C_\mu\left(1 + \frac{1}{\sqrt{2}}\right). \tag{11}\]

Man hat also:
\[\frac{f(x_0 + h) - f(x_0)}{h} = g(x_0) + \frac{f_\mu(x_0 + h) - f_\mu(x_0)}{h} - S_\mu - S_\mu' + C_\mu\Theta_\mu, \tag{12}\]
wo:
\[1 - \frac{1}{\sqrt{2}} \leqq \Theta_\mu \leqq 1 + \frac{1}{\sqrt{2}}.\]

Nun sei \(\delta\) eine beliebig klein angenommene positive Grösse, so kann man der Zahl \(\mu\) einen so grossen Werth geben, dass für jeden Werth von \(h\) der absolute Betrag von
\[-S_\mu' + C_\mu\Theta_\mu\]
kleiner als \(\delta\) ist. Da nun ferner:
\[\Lim_{h=0} \frac{f_\mu(x_0 + h) - f_\mu(x_0)}{h} = S_\mu,\]
so folgt aus (12), dass der Werth von \(\frac{f(x_0 + h) - f(x_0)}{h}\) stets zwischen \(g(x_0) - 2\delta\) und \(g(x_0) + 2\delta\) liegt, sobald der absolute Betrag von \(h\) \NFolio{M19}{594}unterhalb einer bestimmten Grenze angenommen wird, d. h. dass \(\frac{f(x_0 + h) - f(x_0)}{h}\), wenn \(h\) unendlich klein wird, sich der bestimmten endlichen Grenze \(g(x_0)\) nähert; w. z. b. w.

2. Giebt man dagegen der Veränderlichen \(x\) einen in der Reihe (5) enthaltenen Werth \(\omega_\lambda\), so nähert sich der Quotient
\[\frac{f(\omega_\lambda + h) - f(\omega_\lambda)}{h}\]
keiner bestimmten Grenze, sondern schwankt zwischen zwei verschiedenen endlichen Grenzen in der Art, dass es unter den Werthen von \(h\), welche kleiner als eine beliebig angenommene Grösse sind, stets solche giebt, für welche der in Rede stehende Quotient einen zwischen den genannten Grenzen beliebig anzunehmenden Werth hat.

Es giebt nämlich unter den Gliedern der Reihe (7) eines, das dem Werthe \(\nu = \lambda\) entspricht; trennt man dasselbe ab und setzt:
\[f(x) = c_\lambda\varphi(x - \omega_\lambda) + F(x), \tag{13}\]
so hat man:
\[\begin{aligned} \frac{f(\omega_\lambda + h) - f(\omega_\lambda)}{h} &= c_\lambda\frac{\varphi(h)}{h} + \frac{F(\omega_\lambda + h) - F(\omega^\lambda)}{h} \\ &= c_\lambda\left(1 - \frac{1}{2}\sin\left(\frac{1}{2}\log(h^2)\right)\right) + \frac{F(\omega_\lambda + h) - F(\omega_\lambda)}{h}. \end{aligned}\text{\Sic{c109}} \tag{14}\]

Der Quotient \(\frac{F(\omega_\lambda + h) - F(\omega_\lambda)}{h}\) nähert sich nach dem unter 1. Bewiesenen, wenn \(h\) unendlich klein wird, einer bestimmten endlichen Grenze, die mit \(G(\omega_\lambda)\) bezeichnet werde. Die Function \(1 - \frac{1}{2}\sin\left(\frac{1}{2}\log(h^2)\right)\) kann aber, eine wie kleine obere Grenze man auch für den absoluten Betrag von \(h\) festsetzen möge, jeden in dem Intervalle
\[\frac{1}{2} \cdots \frac{3}{2}\]
enthaltenen Werth annehmen.

Der Werth des Quotienten \(\frac{f(\omega_\lambda + h) - f(\omega_\lambda)}{h}\) schwankt also in der angegebenen Weise zwischen den Grenzen;\Sic{c108}
\[\frac{1}{2}c_\lambda + G(\omega_\lambda) \text{ und } \frac{3}{2}c_\lambda + G(\omega_\lambda),\]
was man auch so ausdrücken kann:

Der in Rede stehende Quotient kann für unendlich kleine Werthe von \(h\) jeden zwischen den angegebenen Grenzen liegenden Werth annehmen. Die Function \(f(x)\) hat also für die der Reihe \(\omega_1,\penalty300  \omega_2,\penalty300  \cdots,\penalty300  \omega_\lambda,\penalty300  \cdots\) angehörigen Werthe von \(x\) keinen bestimmten Differentialquotienten, obwohl der Quotient \(\frac{f(x + h) - f(x)}{h}\) bei gegebenem Werth von \(x\) für jeden Werth von \(h\) zwischen zwei angebbaren Grenzen bleibt.

\Sp{Halle} a. d. S., den 11. Februar 1882.

\selectlanguage{german}\frenchspacing
\UnitStart{M20}{1}{1882b. Lineare Punktmannichfaltigkeiten, 3}{1}
\Source{Mathematische Annalen 20 (1882), pp. 113–121}
\NFolio{M20}{113}\ChapTitle{Ueber unendliche, lineare Punktmannichfaltigkeiten.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a. d. Saale.}
\Head{3.}
\Center{(Fortsetzung des Artikels in \Go{de-f-M17-355}{Bd. XVII, pag. 355}.)}
In den beiden vorangegangenen Artikeln 1. und 2. haben wir uns streng an den in der Ueberschrift bezeichneten Gegenstand gehalten und uns ausschliesslich mit \emph{linearen} Punktmengen d. h. mit gesetzmässig gegebenen Mannichfaltigkeiten von Punkten beschäftigt, welche einer unendlichen stetigen geraden Linie angehören. Mit Absicht hatte ich der Darstellung zunächst diese Grenze gezogen, weil, namentlich im Hinblick auf meine in der Abhandlung „Ein Beitrag zur Mannichfaltigkeitslehre“ (\Name{Borchardt's} Journal, \Go{de-f-C84-242}{Bd. 84, pag. 242}) gewonnenen Resultate, durch welche ebene, räumliche und allgemein \(n\)-fach ausgedehnte Gebilde in eindeutige Beziehung zu linearen Punktmengen gesetzt worden sind, von vornherein angenommen werden konnte, dass die meisten an linearen Punktmengen hervortretenden Eigenschaften und Beziehungen mit naheliegenden Modificationen bei Punktmengen sich nachweisen lassen, die in stetigen Flächen, Räumen oder \(n\)-dimensionalen Gebieten enthalten sind. Diese Verallgemeinerung möchte ich aber nun deutlicher hervortreten lassen, da sie nicht nur an sich und mit Rücksicht auf Anwendungen in der Functionentheorie von Interesse ist, sondern auch neue Gesichtspunkte für die Erkenntniss des Gebietes der linearen Punktmengen liefert.

Um mit Einem anzufangen, so sind die bisher vorgekommenen Begriffe der \emph{Ableitungen} verschiedener Ordnung, wobei letztere nicht blos durch eine endliche ganze Zahl bestimmt wird, sondern unter Umständen auch durch gewisse scharf bestimmte Unendlichkeitssymbole charakterisirt werden muss, ohne Weiteres auf die in stetigen \(n\)-dimensionalen Gebieten vorkommenden Punktmengen ausdehnbar. Der Ableitungsbegriff stützt sich auch hier auf den Begriff des \emph{Grenzpunktes} \NFolio{M20}{114}zu einer gegebenen Punktmenge \(P\), welcher dadurch definirt ist, dass in jeder noch so kleinen \emph{Umgebung} desselben von ihm verschiedene Punkte der Menge \(P\) vorkommen, wobei es gleichgültig ist, ob ein solcher Grenzpunkt zur Menge \(P\) mitgehört oder nicht. Der Satz, dass jede aus unendlich vielen Punkten bestehende in einem \(n\)-fach ausgedehnten stetigen und im Endlichen liegenden Gebiete verbreitete Punktmenge \emph{zum Wenigsten einen} Grenzpunkt besitzt, dürfte in dieser Allgemeinheit zuerst von C. \Name{Weierstrass} ausgesprochen, bewiesen und aufs Umfassendste in der Functionentheorie verwerthet worden sein.

Der Inbegriff \emph{aller} Grenzpunkte einer Menge \(P\) bildet eine im Allgemeinen von \(P\) verschiedene neue Punktmenge \(P'\), welche ich die \emph{erste Ableitung} von \(P\) nenne. Daraus ergeben sich durch Iteration dieser Begriffsbildung in endlicher oder selbst in \emph{unendlicher} Folge mit in gewissem Sinne nothwendiger Dialectik die Begriffe der Ableitungen höherer Ordnung. Hierbei tritt immer die leicht zu begründende Erscheinung auf, dass jede Ableitung, mit Ausnahme der ersten, als Bestandtheil in den vorangehenden mit Einschluss der ersten Ableitung \(P'\) enthalten ist, während die ursprünglich gegebene Menge \(P\) im Allgemeinen ganz andere Punkte enthält als ihre Ableitungen. Ebenso ist der Begriff des \emph{Ueberalldichtseins}, welchen wir zunächst nur an den linearen Punktmengen in Betracht gezogen haben, ohne Weiteres auf Mengen in höheren Dimensionen zu übertragen; eine in einem stetigen \(n\)-dimensionalen Gebiete \(A\) vorkommende Punktmenge \(P\) wird nämlich, wenn \(a\) ein stetiges Theilgebiet von \(A\) ist, \emph{in dem Gebiete \(a\) überalldicht} genannt, wenn jedes stetige Theilgebiet \(a'\) von \(a\)\Sic{c110} Punkte der Menge \(P\) in seinem Innern hat.

Die erste Ableitung \(P'\) (und ebenso alle folgenden) von einer in einem stetigen Gebiete \(a\) überalldichten Punktmenge \(P\) enthält das stetige Gebiet \(a\) selbst mit allen Punkten der Begrenzung des Letzteren und es kann auch umgekehrt diese Eigenschaft der Punktmenge \(P\) als Ausgangspunkt für die Definition des Ueberalldichtseins derselben in dem Gebiete \(a\) genommen werden.

Auch der \emph{Mächtigkeitsbegriff}, welcher den Begriff der ganzen Zahl, dieses Fundament der Grössenlehre, als Specialfall in sich fasst und als das allgemeinste genuine Moment bei Mannichfaltigkeiten angesehen werden dürfte, ist so wenig auf die linearen Punktmengen beschränkt, dass er vielmehr als Attribut einer jeglichen \emph{wohldefinirten} Mannichfaltigkeit betrachtet werden kann, welche begriffliche Beschaffenheit ihre Elemente auch haben mögen.

Eine Mannichfaltigkeit (ein Inbegriff, eine Menge) von Elementen, die irgend welcher Begriffssphäre angehören, nenne ich \emph{wohldefinirt}, wenn auf Grund ihrer Definition und in Folge des logischen Princips vom ausgeschlossenen Dritten es als \emph{intern bestimmt} angesehen \NFolio{M20}{115}werden muss, \emph{sowohl} ob irgend ein derselben Begriffssphäre angehöriges Object zu der gedachten Mannichfaltigkeit als Element gehört oder nicht, \emph{wie auch} ob zwei zur Menge gehörige Objecte, trotz formaler Unterschiede in der Art des Gegebenseins einander gleich sind oder nicht.

Im Allgemeinen werden die betreffenden Entscheidungen nicht mit den zu Gebote stehenden Methoden oder Fähigkeiten in Wirklichkeit sicher und genau ausführbar sein; darauf kommt es aber hier durchaus nicht an, sondern \emph{allein} auf die \emph{interne Determination}, welche in concreten Fällen, wo es die Zwecke fordern, durch Vervollkommnung der Hülfsmittel zu einer \emph{actuellen (externen) Determination} auszubilden ist.

Ich erinnere hier zur Erläuterung an die Definition der Menge aller algebraischen Zahlen, welche zweifellos so gefasst werden kann, dass mit ihr die interne Determination dafür gegeben ist, ob eine beliebig angenommene bestimmte Zahl \(\eta\) zu den algebraischen Zahlen gehört oder nicht; nichtsdestoweniger zählt das Problem, für eine gegebene Zahl \(\eta\) diese Entscheidung thatsächlich auszuführen, wie bekannt, oft zu den \emph{schwierigsten} und es ist beispielsweise noch immer eine offene Frage von eminentem Interesse, ob die Zahl \(\pi\), welche das Verhältniss des Kreisumfanges zum Durchmesser ausdrückt, eine algebraische, oder, wie höchst wahrscheinlich, eine transcendente Zahl ist. Für die Grundzahl \(e\) des natürlichen Logarithmensystems ist diese Aufgabe erst vor acht Jahren von Ch. \Name{Hermite} in der bewundernswerthen Abhandlung: „Sur la fonction exponentielle, Paris 1874“ gelöst worden; hier wird gezeigt, dass die Zahl \(e\) keiner algebraischen Gleichung mit ganzzahligen rationalen Coefficienten als Wurzel genügt.

Hat man es mit einer geometrischen Mannichfaltigkeit zu thun, deren \emph{Elemente} nicht allein Punkte, sondern auch Linien, Flächen oder Körper sein können, so tritt, wenn sie \emph{wohldefinirt} ist, auch hier sofort die Frage nach ihrer Mächtigkeit auf und es wird letztere entweder \emph{gleich} sein einer bei Punktmengen vorkommenden Mächtigkeit oder \emph{grösser} sein als alle solche Mächtigkeiten.

Was im Besondern die in \(n\)-dimensionalen stetigen Gebieten enthaltenen \emph{Punktmengen} anbetrifft, so habe ich (\Name{Borchardt's} Journal \Go{de-f-C84-242}{Bd. 84, pag. 242}) strenge gezeigt, dass ihre Mächtigkeiten mit denen der \emph{linearen} Punktmengen übereinstimmen; es kann nämlich diese Thatsache als eine einfache Folge des dort bewiesenen Satzes aufgefasst werden, wonach ein \(n\)-fach ausgedehntes stetiges Gebilde in gegenseitig-eindeutige, durchaus gesetzmässige und verhältnissmässig einfache Beziehung zu einem eindimensionalen stetigen Gebiete, also zum geraden \emph{Linearcontinuum} gebracht werden kann; die Frage nach den verschiedenen Mächtigkeiten bei \emph{Punktmengen} kann somit, ohne dass hierdurch ihre Allgemeinheit eingeschränkt wird, an den \emph{linearen} \NFolio{M20}{116}Punktmengen untersucht werden, wie ich schon am Schlusse der soeben citirten Abhandlung hervorgehoben habe.

Den Ausdruck „\emph{Mächtigkeit}“ habe ich J. \Name{Steiner} entlehnt\Fn{M. s. dessen Vorlesungen über synthetische Geometrie der Kegelschnitte, herausgeg. von \Name{Schröter}; § 2.} der ihn in einem ganz speciellen, immerhin jedoch verwandten Sinne gebraucht, um auszusprechen, dass zwei Gebilde durch \emph{projectivische} Zuordnung so auf einander bezogen sind, dass jedem Element des einen ein und nur ein Element des andern entspricht; bei dem hier gemeinten absoluten Mächtigkeitsbegriff wird zwar an der gegenseitig-eindeutigen Beziehbarkeit festgehalten, dagegen für das Gesetz der Zuordnung keinerlei Beschränkung, namentlich keine Beschränkung in Bezug auf Stetigkeit und Unstetigkeit gemacht, so dass zweien Mengen dann aber auch nur dann \emph{gleiche} Mächtigkeit zugestanden wird, wenn sie nach irgend einem Gesetze einander gegenseitig-eindeutig zugeordnet werden können; sind die beiden Mengen \emph{wohldefinirt}, so ist es als \emph{intern determinirt} anzusehen, ob sie gleiche Mächtigkeit haben oder nicht, die \emph{actuelle} Entscheidung darüber gehört aber in den concreten Fällen oft zu den mühsamsten Aufgaben. So ist es mir erst nach vielen fruchtlosen Versuchen vor acht Jahren mit Hülfe eines Satzes, den ich sowohl in Borchardts J. \Go{de-f-C77-260}{Bd. 77, pag. 260}, wie auch im Artikel 1 dieser Abh. bewiesen habe, gelungen zu zeigen, dass das Linearcontinuum \emph{nicht} gleiche Mächtigkeit mit der natürlichen Zahlenreihe hat.

Die \emph{Mannichfaltigkeitslehre} in der ihr hier zu Theil gewordenen Auffassung, umspannt, wenn wir das Mathematische allein ins Auge fassen und die übrigen Begriffssphären vorläufig unberücksichtigt lassen, die Gebiete der Arithmetik, der Functionenlehre und der Geometrie; sie fasst sie auf Grund des Mächtigkeitsbegriffs zu einer höheren Einheit zusammen. \emph{Unstetiges} und \emph{Stetiges} findet sich solcherweise von demselben Gesichtspunkte aus betrachtet und mit gemeinschaftlichem Maasse gemessen.

Die \emph{kleinste} Mächtigkeit, welche überhaupt an \emph{unendlichen}, d. h. aus unendlich vielen Elementen bestehenden Mengen auftreten kann, ist die Mächtigkeit der positiven ganzen rationalen Zahlenreihe; ich habe die Mannichfaltigkeiten dieser Classe \emph{ins unendliche abzählbare Mengen} oder kürzer und einfacher \emph{abzählbare Mengen} genannt; sie sind dadurch charakterisirt, dass sie sich (auf viele Weisen) in der Form einer einfach unendlichen, gesetzmässigen Reihe:
\[E_1, E_2, \cdots, E_\nu, \cdots\]
vorstellen lassen, so dass jedes Element der Menge an einer bestimmten \NFolio{M20}{117}Stelle dieser Reihe steht und auch die Reihe keine anderen Glieder enthält als Elemente der gegebenen Menge.

Jeder unendliche Bestandtheil einer abzählbaren Menge bildet wieder eine ins unendliche abzählbare Menge.

Hat man eine endliche oder abzählbar unendliche Menge von Mengen \((E),\penalty300  (E'),\penalty300  (E''),\penalty300  \cdots\), deren jede ihrerseits abzählbar ist, so ist auch die aus der Zusammenfassung aller Elemente von \((E),\penalty300  (E'),\penalty300  (E''),\penalty300  \cdots\) hervorgehende Menge abzählbar.

Diese beiden einfachen, leicht zu beweisenden Sätze bilden die Grundlage für den Nachweis der Abzählbarkeit. So erkennt man aus ihnen bald, wie ich schon wiederholt bemerkt habe, dass alle Mengen, die in Form einer \(n\)-fach unendlichen Reihe mit dem allgemeinen Gliede \(E_{\nu_1, \nu_2, \ldots, \nu_n}\) (wo \(\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n\) unabhängig von einander alle positiven ganzen Zahlenwerthe zu erhalten haben) gegeben sind, abzählbare Mengen sind, d. h. sich in Form \emph{einfach} unendlicher Reihen vorstellen lassen; aber auch Mengen, deren allgemeines Glied die Form hat:
\[E_{\nu_1, \nu_2, \ldots, \nu_\mu},\]
wo nun auch \(\mu\) alle positiven ganzen Zahlwerthe zu erhalten hat, gehören in diese Classe; ein besonders merkwürdiger Fall der letzten Art ist der Inbegriff aller algebraischen Zahlen (S. Borchardt's J. \Go{de-f-C77-258}{Bd. 77, pag. 258}.) Arithmetik und Algebra bieten demnach eine unerschöpfliche Fülle von Beispielen der Abzählbarkeit; doch nicht weniger ergiebig ist in dieser Rücksicht die Geometrie. Der folgende Satz, welcher manche schönen Anwendungen in der Zahlentheorie und Functionenlehre gestattet, dürfte eine Vorstellung hiervon geben.

In einem \(n\)-dimensionalen überall ins Unendliche ausgedehnten stetigen Raume \(A\) sei eine unendliche Anzahl von \(n\)-dimensionalen stetigen\Fn{Bei jedem stetigen Gebilde werden die Punkte seiner Begrenzung als ihm zugehörig betrachtet.}, von einander getrennten und höchstens an ihren Begrenzungen zusammenstossenden Theilgebieten \((a)\) definirt; \emph{die Mannichfaltigkeit \((a)\) solcher Theilgebiete ist immer abzählbar.}

Es verdient hervorgehoben zu werden, dass hier keinerlei Voraussetzung über die Vertheilung und über die Grösse des Rauminhaltes der Gebiete \(a\) gemacht wird, sie können mit beliebiger Kleinheit ihrer Ausdehnung an jeden ihnen nicht zugehörigen Punkt von \(A\) unendlich nahe heranrücken, der Satz hat keinerlei Ausnahme, wenn nur jedes Theilgebiet \(a\) (alle \(a\) sind vorausgesetztermassen \(n\)-dimensional) einen bestimmten (beliebig kleinen) Rauminhalt hat und die verschiedenen \(a\) höchstens in ihren Begrenzungen zusammenfallen.

Der Beweis dieses Satzes lässt sich wie folgt führen: es werde der \(n\)-dimensionale unendliche Raum \(A\) mittelst reciproker Radii vectores \NFolio{M20}{118}auf ein innerhalb eines \(\overline{n+1}\)-dimensionalen unendlichen Raumes \(A\)\Sic{c111} verlaufendes \(n\)-fach ausgedehntes Gebilde \(B\) bezogen, welches dadurch bestimmt ist, dass dessen Punkte von einem festen Punkte des Raumes \(A'\) die constante Entfernung \(1\) haben. (Im Falle \(n = 1\) ist dies ein Einheitskreis, im Falle \(n = 2\) eine Einheitskugel.) Jedem \(n\)-dimensionalen Theilgebiete \(a\) von \(A\) entspricht ein \(n\)-dimensionales Theilgebiet \(b\) von \(B\) mit bestimmtem Rauminhalt; lässt sich nun die Abzählbarkeit für die Menge \((b)\) nachweisen, so folgt hieraus wegen der gegenseitig eindeutigen Zuordnung die Abzählbarkeit der Menge \((a)\).

Die Menge \((b)\) ist aber aus dem Grunde abzählbar, weil die Anzahl der Gebiete \(b\), welche ihrem Rauminhalte nach grösser sind als eine beliebig gegebene Zahl \(\gamma\) nothwendig eine endliche ist; denn ihre Summe ist kleiner als die Zahl \(2^n\pi\), nämlich kleiner als der Rauminhalt des Gebildes \(B\), in welchem die \(b\) alle enthalten sind; daraus folgt, dass die Gebiete \(b\) nach der Grösse ihres Rauminhaltes in eine einfach unendliche Reihe geordnet werden können, so dass die kleineren den grösseren folgen und in dieser Folge zuletzt unendlich klein werden.

Der Fall \(n = 1\) liefert folgenden Satz, welcher für die weitere Ausbildung der Theorie der linearen Punktmengen wesentlich ist: \emph{jeder Inbegriff von getrennten, höchstens in ihren Endpunkten zusammenfallenden Intervallen \((\alpha\cdots\beta)\), welche in einer unendlichen geraden Linie definirt sind, ist nothwendig ein abzählbarer Inbegriff;} das Gleiche gilt folglich auch von der Menge der Endpunkte \(\alpha\) und \(\beta\), jedoch nicht immer von der Ableitung der letzteren Punktmenge.

Der Fall \(n = 2\), welcher die Eigenschaft der Abzählbarkeit einem jeden Inbegriffe von getrennten höchstens in ihren Begrenzungen zusammenstossenden Flächentheilen in einer unendlichen Ebene zuweist, scheint in der Functionentheorie complexer Grössen von Bedeutung zu sein. Hierbei bemerke ich, dass es nicht schwer ist, diesen Satz auch auf Inbegriffe getrennter Flächentheile auszudehnen, die in einem Gebiete definirt sind, welches die Ebene \(m\)-fach oder selbst abzählbar unendlich oft bedeckt.

Was die abzählbaren \emph{Punktmengen} anbetrifft, so bieten sie eine merkwürdige Erscheinung dar, welche ich im Folgenden zum Ausdruck bringen möchte. Betrachten wir irgend eine Punktmenge \((M)\), welche innerhalb eines \(n\)-dimensionalen stetig zusammenhängenden Gebietes \(A\) \emph{überalldicht} verbreitet ist und die Eigenschaft der Abzählbarkeit besitzt, so dass die zu \((M)\) gehörigen Punkte sich in der Reihenform:
\[M_1, M_2, \cdots, M_\nu, \cdots\]
vorstellen lassen; als Beispiel diene die Menge aller derjenigen Punkte unseres dreidimensionalen Raumes, deren Coordinaten in Bezug auf ein orthogonales Coordinatensystem \(x, y, z\) alle drei \emph{algebraische} Zahlenwerthe haben. Denkt man sich aus dem Gebiete \(A\) die abzählbare \NFolio{M20}{119}Punktmenge \((M)\) entfernt und das alsdann übrig gebliebene Gebiet mit \(\mathfrak{A}\) bezeichnet, so besteht der merkwürdige Satz, dass für \(n \eqqgtr 2\) das Gebiet \(\mathfrak{A}\) \emph{nicht aufhört stetig zusammenhängend} zu sein, dass mit anderen Worten je zwei Punkte \(N\) und \(N'\) des Gebietes \(\mathfrak{A}\) immer verbunden werden können durch eine \emph{stetige Linie}, welche mit allen ihren Punkten dem Gebiete \(\mathfrak{A}\) angehört, so dass auf ihr kein einziger Punkt der Menge \((M)\) liegt.

Es genügt, diesen Satz für den Fall \(n = 2\) als richtig zu erkennen; sein Beweis beruht wesentlich auf dem in Art. 1 bewiesenen Satze, dass, wenn irgend eine gesetzmässige Reihe reeller Grössen:
\[\omega_1, \omega_2, \cdots, \omega_\nu, \cdots,\]
(unter denen auch gleiche vorkommen können, was an dem Wesen des Satzes offenbar nichts ändert) vorliegt, in jedem noch so kleinen willkürlich gegebenen Intervalle \((\alpha\cdots\beta)\) reelle Grössen \(\eta\) gefunden werden können, die in jener Reihe \emph{nicht} vorkommen.

Sei in der That \(A\) irgend ein zusammenhängendes stetiges Stück der unendlichen Ebene, in \(A\) nehme man die überalldichte abzählbare Punktmenge \((M)\) an und es seien \(N\) und \(N'\) irgend zwei der Menge \((M)\) nicht angehörige Punkte des Gebietes \(A\), die wir zunächst unbekümmert um die Punkte \((M)\) durch eine stetige innerhalb \(A\) verlaufende Linie \(l\) mit einander verbinden; es soll nun gezeigt werden, dass die Linie \(l\) durch eine andere stetige Linie \(l'\) ersetzt werden kann, welche gleichfalls die Punkte \(N\) und \(N'\) mit einander verbindet, ebenfalls im Innern von \(A\) verläuft, jedoch keinen einzigen Punkt der Menge \((M)\) enthält.~---

Auf \(l\) werden im Allgemeinen unendlich viele Punkte der Menge \((M)\) liegen, jedenfalls bilden sie auf ihr einen Bestandtheil von \((M)\), also gleichfalls eine \emph{abzählbare} Menge.

Folglich giebt es, dem soeben erwähnten arithmetischen Satze zufolge, in jedem noch so kleinen Intervalle der Linie \(l\) Punkte, welche nicht zu \((M)\) gehören. Von diesen Punkten der Linie \(l\) fassen wir eine endliche Anzahl \(N_1,\penalty300  N_2,\penalty300  \cdots,\penalty300  N_k\) derart ins Auge, dass die geraden Strecken \(NN_1,\penalty300  N_1N_2,\penalty300  \cdots,\penalty300  N_kN'\) ebenfalls ganz im Innern von \(A\) liegen. Diese Strecken lassen sich nun immer durch Kreisbögen mit denselben Endpunkten ersetzen, welche gleichfalls innerhalb \(A\) verlaufen, keinen einzigen Punkt der Menge \((M)\) enthalten und in ihrer Zusammensetzung eine stetige Linie \(l'\) von der oben charakterisirten Beschaffenheit bilden.~---

Es wird genügen, wenn wir diese Thatsache an einer der Strecken, wir nehmen die erste \(NN_1\), nachweisen.

Die durch die Punkte \(N\) und \(N_1\) hindurchgehenden Kreise bilden eine einfach unendliche Schaar, ihre Mittelpunkte liegen auf einer bestimmten Geraden \(g\); die Lage eines solchen Mittelpunktes werde durch \NFolio{M20}{120}den Abstand \(u\) von einem festen Punkte \(O\) der Geraden \(g\) mit Vorzeichen bestimmt; jedenfalls kann alsdann der Grösse \(u\) ein Intervall \((\alpha\cdots\beta)\) als Spielraum derart zugewiesen werden, dass für jeden einem solchen \(u\) entsprechenden Kreis einer der beiden \(N\) und \(N_1\) verbindenden Kreisbögen ganz im Gebiete \(A\) zu liegen kommt.

Die Mittelpunkte derjenigen Kreise unserer Kreischaar\Sic{c112}, welche durch die Punkte:
\[M_1, M_2, \cdots, M_\nu, \cdots\]
der Menge \((M)\) gehen, bilden auf der geraden\Sic{c113} \(g\) eine abzählbare Punktmenge:
\[P_1, P_2, \cdots, P_\nu, \cdots,\]
die zugehörigen Werthe von \(u\) seien:
\[\omega_1, \omega_2, \cdots, \omega_\nu, \cdots\]
Nimmt man alsdann im Intervall \((\alpha\cdots\beta)\) eine Zahl \(\eta\) an, welche keinem \(\omega_\nu\) gleich ist, (was nach dem angeführten Satze immer möglich ist), so erhält man durch die Annahme:
\[u = \eta\]
einen Kreis der Schaar, auf dessen Umfang kein einziger Punkt der Menge \((M)\) liegt und der uns, wegen \(\alpha < \eta < \beta\), einen die Punkte \(N\) und \(N_1\) verbindenden Kreisbogen von der verlangten Beschaffenheit liefert.~---

Auf diese Weise ist gezeigt, dass je zwei Punkte \(N\) und \(N'\) des Gebietes \(\mathfrak{A}\), welches nach Abzug einer überalldichten abzählbaren Punktmenge \((M)\) vom Gebiete \(A\) übrig bleibt, sich durch eine stetige aus einer endlichen Anzahl von Kreisbögen zusammengesetzte Linie \(l'\) verbinden lassen, welche mit allen ihren Punkten dem Gebiete \(\mathfrak{A}\) angehört, d. h. keinen einzigen Punkt der Menge \((M)\) enthält. Uebrigens würde es mit demselben Hülfsmittel auch möglich sein, die Verbindung der Punkte \(N\) und \(N'\) durch eine nach einem \emph{einzigen analytischen Gesetze} verlaufende continuirliche Linie herzustellen, welche ganz im Gebiete \(\mathfrak{A}\) enthalten ist.

An diese Sätze knüpfen sich Erwägungen über die Beschaffenheit des der realen Welt, zum Zwecke begrifflicher Beschreibung und Erklärung der in ihr vorkommenden Erscheinungen, zu Grunde zu legenden dreidimensionalen Raumes. Bekanntlich wird derselbe sowohl wegen der in ihm auftretenden Formen, wie auch namentlich mit Rücksicht auf die darin vor sich gehenden Bewegungen als \emph{durchgängig stetig} angenommen. Diese letztere Annahme besteht nach den gleichzeitigen, von einander unabhängigen Untersuchungen \Name{Dedekind's} (M. s. das Schriftchen: Stetigkeit und irrationale Zahlen von R. \Name{Dedekind}, Braunschweig 1872) und des Verfassers (Mathem. Annalen \Go{de-f-M05a-127}{Bd. V, p. 127} und 128) in nichts anderem, als dass jeder \NFolio{M20}{121}Punkt, dessen Coordinaten \(x, y, z\) in Bezug auf ein rechtwinkliges Coordinatensystem durch \emph{irgend welche} bestimmte reelle rationale oder irrationale Zahlen vorgegeben sind, als \emph{wirklich zum Raume gehörig} gedacht wird, wozu im Allgemeinen kein innerer Zwang vorliegt und worin daher ein freier Act unserer gedanklichen Constructionsthätigkeit gesehen werden muss. Die \emph{Hypothese der Stetigkeit des Raumes} ist also nichts Anderes, als die an sich willkürliche Voraussetzung der vollständigen, gegenseitig-eindeutigen Correspondenz zwischen dem dreidimensionalen \emph{rein arithmetischen Continuum} \((x, y, z)\) und dem der Erscheinungswelt zu Grunde gelegten Raume.\Fn{Ich glaube hier als bekannt voraussetzen zu können, dass eine allgemeine, rein arithmetische, d. h. von allen geometrischen Anschauungsgrundsätzen vollkommen unabhängige Grössenlehre möglich und in ihren Grundzügen auch ausgebildet ist; ich verweise in dieser Beziehung ausser auf die citirten freilich nur sehr kurz gehaltenen Aufsätze von \Name{Dedekind} und mir noch auf die ausgezeichnete Schrift des Herrn \Name{Lipschitz}: Grundlagen der Analysis, Bonn 1877. Die meisten principiellen Schwierigkeiten, welche in der Mathematik gefunden werden, scheinen mir ihren Ursprung darin zu haben, dass die Möglichkeit einer rein arithmetischen Grössen- und Mannichfaltigkeitslehre verkannt wird. Namentlich sind hierauf die Irrthümer derjenigen Autoren zurückzuführen, welche das \emph{Unendlichkleine} als \emph{Grösse} und nicht als einen \emph{Modus} der Veränderlichkeit von Grössen auffassen. Vom Standpunkte der reinen \emph{arithmetischen Analysis} aus \emph{giebt es keine} unendlich kleinen Grössen, wohl aber unendlich klein \emph{werdende}, veränderliche Grössen.}~---

Unser Denken kann aber mit gleicher Leichtigkeit von einzelnen Raumpunkten, sogar wenn sie überalldicht vorkommen, sehr wohl abstrahiren und sich den Begriff eines \emph{unstetigen} dreidimensionalen Raumes \(\mathfrak{A}\) von der im Vorhergehenden charakterisirten Beschaffenheit bilden. Die sich alsdann ergebende Frage, ob auch in so \emph{unstetigen} Räumen \(\mathfrak{A}\) \emph{stetige Bewegung} gedacht werden könne, muss nach dem Vorhergehenden unbedingt \emph{bejaht} werden, weil wir gezeigt haben, dass je zwei Punkte eines Gebildes \(\mathfrak{A}\) durch unzählig viele stetige, vollkommen reguläre Linien verbunden werden können. Es stellt sich also merkwürdigerweise heraus, dass aus der blossen Thatsache der stetigen Bewegung auf die durchgängige Stetigkeit des zur Erklärung der Bewegungserscheinungen gebrauchten dreidimensionalen Raumbegriffs zunächst kein Schluss gemacht werden kann. Daher liegt es nahe, den Versuch einer modificirten, für Räume von der Beschaffenheit \(\mathfrak{A}\) gültigen Mechanik zu unternehmen, um aus den Consequenzen einer derartigen Untersuchung und aus ihrem Vergleich mit Thatsachen möglicherweise wirkliche Stützpunkte für die Hypothese der durchgängigen Stetigkeit des der Erfahrung unterzulegenden Raumbegriffs zu gewinnen.~---

\Sp{Berlin}, den 31. März 1882.

\selectlanguage{german}\frenchspacing
\UnitStart{M21a}{1}{1883a. Lineare Punktmannichfaltigkeiten, 4}{1}
\Source{Mathematische Annalen 21 (1883), pp. 51–58}
\NFolio{M21a}{51}\ChapTitle{Ueber unendliche, lineare Punktmannichfaltigkeiten.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a. d. Saale.}
\Center{(Fortsetzung des Artikels in \Go{de-f-M20-113}{Bd. XX, pag. 113}.)}
\Head{4.}
Es sollen jetzt im Anschluss an die vorangegangenen Entwickelungen verschiedene neue Sätze aufgestellt und bewiesen werden, die sowohl an sich von Interesse, wie auch in der Functionentheorie von Nutzen sind. Dabei bedienen wir uns der folgenden Bezeichnungen.

Sind mehrere Punktmengen \(P_1, P_2, P_3\), paarweise ohne Zusammenhang, so wollen wir, wenn \(P\) die aus ihrer Zusammenfassung hervorgehende Menge ist, an Stelle einer früher gebrauchten Formulirung (\Go{de-f-M17-355}{Bd. XVII, pag. 355}) die bequemere wählen:
\[P \equiv P_1 + P_2 + P_3 + \cdots.\]
Und im Einklange hiermit möge, wenn \(Q\) eine in \(P\) enthaltene Menge und \(R\) diejenige Menge ist, welche übrig bleibt, wenn man \(Q\) von \(P\) entfernt, geschrieben werden:
\[R \equiv P - Q.\]

Eine Punktmenge \(Q\), die wir uns in einem \(n\)-dimensionalen stetigen Raume liegend denken, kann so beschaffen sein, dass \emph{kein} zu ihr gehöriger Punkt zugleich Grenzpunkt derselben ist; eine solche Menge, für welche also
\[\mathfrak{D}(Q, Q') \equiv 0,\]
nennen wir eine \emph{isolirte} Punktmenge. Hat man \emph{irgend} eine Punktmenge \(P\), die \emph{nicht} isolirt ist, so geht aus ihr eine \emph{isolirte} \(Q\) dadurch hervor, dass man von ihr die Menge \(\mathfrak{D}(P, P')\) entfernt.

Hier ist also:
\[Q \equiv P - \mathfrak{D}(P, P')\]
und folglich:
\[P \equiv Q + \mathfrak{D}(P, P').\]

Jede Punktmenge kann also zusammengesetzt werden aus einer isolirten Menge \(Q\) und aus einer andern \(R\), welche Divisor der Ableitung \NFolio{M21a}{52}\(P'\) ist. Beachten wir ferner, worauf wiederholt aufmerksam gemacht worden ist, dass jede höhere Ableitung einer \(P\) in der vorhergehenden Ableitung enthalten ist, so folgt, dass:
\[P' - P'', P'' - P''', \cdots, P^{(\nu)} - P^{(\nu+1)}, \cdots\]
lauter \emph{isolirte} Mengen sind.

Man hat aber die für das folgende wichtigen Zerlegungen:
\[P' \equiv (P' - P'') + (P'' - P''') + \cdots + (P^{(n-1)} - P^{(n)}) + P^{(n)}\]
und:
\[P' \equiv (P' - P'') + (P'' - P''') + \cdots + (P^{(\nu-1)} - P^{(\nu)}) + \text{ in infinitum } + P^{(\infty)}.\]

Von isolirten Punktmengen gilt nun der folgende Satz:

\Sp{Theorem} I. \emph{Jede isolirte Punktmenge ist abzählbar, gehört also zur ersten Classe.}

\Sp{Beweis}. \(Q\) sei irgend eine innerhalb eines \(n\)-dimensionalen Raumes gelegene \emph{isolirte} Punktmenge, \(q\) sei ein Punkt derselben, \(q',\penalty300  q'',\penalty300  q''',\penalty300  \cdots\) seien die übrigen Punkte von \(Q\).

Die Entfernungen \(\overline{qq'},\penalty300  \overline{qq''},\penalty300  \overline{qq'''},\penalty300  \cdots\) haben eine \emph{untere Grenze}, welche mit \(\varrho\) bezeichnet werde.

Ebenso sei \(\varrho'\) die untere Grenze der Entfernungen \(\overline{q'q},\penalty300  \overline{q'q''},\penalty300  \overline{q'q'''},\penalty300  \cdots\), \(\varrho''\) die untere Grenze der Entfernungen \(\overline{q''q},\penalty300  \overline{q''q'},\penalty300  \overline{q''q'''},\penalty300  \cdots\) u. s. w.

Alle diese Grössen \(\varrho,\penalty300  \varrho',\penalty300  \varrho'',\penalty300  \cdots\) \emph{sind von Null verschieden}, weil \(Q\) eine \emph{isolirte} Menge ist.

Man beschreibe mit \(q\) als Mittelpunkt dasjenige \((n - 1)\)-dimensionale Gebilde, dessen Punkte von \(q\) die Entfernung \(\frac{\varrho}{2}\) haben; dieses Gebilde begrenzt eine \(n\)-dimensionale Vollkugel, welche wir mit \(K\) bezeichnen wollen. Ganz ebenso bilde man eine zum Punkte \(q'\) als Mittelpunkt gehörige Vollkugel \(K'\) mit dem Radius \(\frac{\varrho'}{2}\), eine zum Punkte \(q''\) als Mittelpunkt gehörige Vollkugel \(K''\) mit dem Radius \(\frac{\varrho''}{2}\) u. s. w.

Es ist nun wesentlich, dass irgend zwei dieser Vollkugeln, z. B. \(K\) und \(K'\) sich höchstens berühren können, sonst aber ganz ausser einander liegen.

Dies hängt damit zusammen, dass, wie aus der Definition der Grössen \(\varrho\) und \(\varrho'\) folgt, beide kleiner oder gleich \(\overline{qq'}\), also die Radien \(\frac{\varrho}{2}\), \(\frac{\varrho'}{2}\) der beiden Kugeln \(K\) und \(K'\) nicht grösser sind als die Hälfte der Centrallinie \(\overline{qq'}\).

Somit bilden die Vollkugeln \(K, K', \cdots\) einen Inbegriff von ausser einander liegenden \(n\)-dimensionalen Theilgebieten des zu Grunde gelegten \NFolio{M21a}{53}\(n\)-dimensionalen Raumes; ein derartiger Inbegriff ist aber, wie im XX. Bd. pag. 117 bewiesen worden ist, immer \emph{abzählbar.} Folglich bilden auch die Mittelpunkte \(q,\penalty300  q',\penalty300  q'',\penalty300  \cdots\) eine abzählbare Menge, d. h. \(Q\) ist abzählbar.

Wir sind nun im Stande die folgenden Sätze zu bringen.

\Sp{Theorem} II. \emph{Ist die Ableitung \(P'\) einer Punktmenge \(P\) abzählbar, so ist \(P\) gleichfalls abzählbar.}

\Sp{Beweis}. Man bezeichne den grössten gemeinsamen Divisor von \(P\) und \(P'\) mit \(R\), so dass:
\[R \equiv \mathfrak{D}(P, P')\]
und setze:
\[P - R \equiv Q.\]

\(Q\) ist alsdann, wie wir schon oben gesehen haben, eine \emph{isolirte} Menge, also abzählbar nach Th. I.

\(R\) ist abzählbar, weil es ein Bestandtheil der als abzählbar vorausgesetzten Menge \(P'\) ist.

Die Zusammenfassung zweier abzählbaren Mengen ergiebt aber stets wieder eine abzählbare Menge; daher ist \(P \equiv Q + R\) abzählbar.

\Sp{Theorem} III. \emph{Jede Punktmenge der ersten Gattung und \(n^{\text{ter}}\) Art ist abzählbar.}

\(1^{\text{ter}}\) \Sp{Beweis}. Für Punktmengen \(0^{\text{ter}}\) Art ist der Satz einleuchtend, weil solche offenbar \emph{isolirte} Punktmengen sind. Wir wollen nun eine vollständige Induction ausführen, indem wir annehmen, es sei der Satz für Punktmengen \(0^{\text{ter}}\), \(1^{\text{ter}}\), \(2^{\text{ter}}\) \(\cdots\) \((n - 1)^{\text{ter}}\) Art richtig und wollen unter dieser Voraussetzung zeigen, dass er auch richtig ist für Punktmengen der \(n^{\text{ten}}\) Art.

Ist \(P\) eine Pm. der \(n^{\text{ten}}\) Art, so ist \(P'\) von der \((n - 1)^{\text{ten}}\) Art; \(P'\) ist also abzählbar der Voraussetzung nach, folglich auch \(P\) abzählbar nach Th. II.

\(2^{\text{ter}}\) \Sp{Beweis}. Ist \(P\) eine Punktmenge \(n^{\text{ter}}\) Art, so ist \(P^{(n)}\) von der \(0^{\text{ten}}\) Art, also eine isolirte Pm.

Man hat nun:
\[P' \equiv (P' - P'') + (P'' - P''') + \cdots + (P^{(n-1)} - P^{(n)}) + P^{(n)}.\]

Hier sind alle Bestandtheile auf der rechten Seite \((P' - P''),\penalty300  (P'' - P'''),\penalty300  \cdots,\penalty300  (P^{(n-1)} - P^{(n)})\) und \(P^{(n)}\) \emph{isolirte} Mengen, also nach Th. I sämmtlich abzählbar, folglich ist auch die aus ihrer Zusammenfassung entstehende Menge \(P'\) abzählbar, daher nach Th. II auch \(P\) abzählbar.

\Sp{Theorem} IV. \emph{Jede Punktmenge \(P\) der zweiten Gattung, für welche \(P^{(\infty)}\) abzählbar, ist selbst abzählbar.}

Der Beweis dieses Satzes ergiebt sich aus der Zerlegung:
\[P' \equiv (P' - P'') + \cdots + (P^{(\nu-1)} - P^{(\nu)}) + \cdots \text{ in infinitum } + P^{(\infty)}.\]

\NFolio{M21a}{54}Da nämlich alle Bestandtheile der rechten Seite abzählbar sind und die \emph{Anzahl} dieser Bestandtheile eine \emph{abzählbar unendliche} ist, so folgt daraus die Abzählbarkeit von \(P'\) und nach Th. II diejenige von \(P\).

Versteht man unter \(\alpha\) irgend eines der in \Go{de-f-M17-357}{Bd. XVII pag. 357} eingeführten \emph{Unendlichkeitssymbole}, so hat man den umfassenderen Satz:

\Sp{Theorem} V. \emph{Jede Punktmenge \(P\) zweiter Gattung, für welche \(P^{(\alpha)}\) abzählbar, ist selbst abzählbar.}

Der Beweis dieses Satzes wird mit Hülfe vollständiger Induction ebenso geführt wie die Beweise der Theoreme III und IV.

Die letzten Sätze kann man auch in folgender Weise formuliren:

\emph{Ist \(P\) eine \Sp{nicht abzählbare} Punktmenge, so ist auch \(P^{(\alpha)}\) \Sp{nicht abzählbar}, sowohl wenn \(\alpha\) eine endliche ganze Zahl, wie auch wenn es eines der Unendlichkeitssymbole ist.}~---

Bei Untersuchungen, welche die Herren \Name{du Bois-Reymond} und \Name{Harnack} über gewisse Verallgemeinerungen von Sätzen der Integralrechnung angestellt haben, werden lineare Punktmengen gebraucht, welche die Beschaffenheit haben, dass sie sich in eine endliche Anzahl von Intervallen einschliessen lassen, \emph{so dass die Summe aller Intervalle kleiner ist, als eine beliebig vorgegebene Grösse.}

Damit eine lineare Punktmenge die hierdurch ausgedrückte Eigenschaft besitze, ist es offenbar nothwendig, dass sie in keinem noch so kleinen Intervalle überalldicht sei; doch scheint diese letztere Bedingung nicht auszureichen um einer Punktmenge die erwähnte Beschaffenheit zu verleihen. Dagegen sind wir im Stande den folgenden Satz zu beweisen.

\Sp{Theorem} VI. \emph{Ist eine in einem Intervalle \((a, b)\) enthaltene lineare Punktmenge \(P\) so beschaffen, dass ihre Ableitung \(P'\) abzählbar ist, so ist es immer möglich \(P\) in eine endliche Anzahl von Intervallen mit beliebig kleiner Intervallsumme einzuschliessen.}

Bei dem gleich folgenden Beweise werden hülfsweise die folgenden Sätze gebraucht, von denen der erste eine bekannte Eigenschaft stetiger Functionen ausspricht, die beiden anderen von unseren früheren Betrachtungen her bekannt sind.

\Sp{Hülfssatz} I. Eine in einem Intervalle \((c, d)\) der stetigen Veränderlichen \(x\) gegebene, stetige Function \(\varphi(x)\), welche an den Grenzen \emph{ungleiche} Werthe \(\varphi(c)\) und \(\varphi(d)\) hat, nimmt irgend einen in den Grenzen \(\varphi(c)\) und \(\varphi(d)\) liegenden Werth \(y\) zum Mindesten einmal an.

\Sp{Hülfssatz} II. Eine in einer unendlichen Graden liegende unendliche Anzahl von Intervallen, die ausser einander liegen, höchstens an ihren Grenzen zusammenstossen, ist immer abzählbar.

\Sp{Hülfssatz} III. Hat man eine abzählbar unendliche Menge von Grössen:
\NFolio{M21a}{55}\[\omega_1, \omega_2, \cdots, \omega_\nu, \cdots,\]
so lässt sich in jedem vorgegebenen Intervalle eine Grösse \(\eta\) finden, welche unter jenen Grössen nicht vorkommt.

\Sp{Beweis von Theorem} VI. Das Intervall \((a, b)\), in welchem \(P\) liegt, nehmen wir zur Vereinfachung so an, dass \(a = 0\), \(b = 1\), auf welchen Fall sich der allgemeine durch Transformation leicht zurückführen lässt. \(P\) liegt also im Intervall \((0, 1)\), das Gleiche gilt offenbar von \(P'\) und von derjenigen Menge, welche aus der Zusammenfassung der Punkte von \(P\) und \(P'\) hervorgeht und die wir mit \(Q\) bezeichnen wollen.

Es ist:
\[Q \equiv \mathfrak{M}(P, P').\]

Wir bezeichnen ferner mit \(R\) diejenige Pm. im Intervalle \((0, 1)\), welche von letzterem nach Abzug der Menge \(Q\) übrig bleibt, so dass:
\[(0, 1) \equiv Q + R. \tag{1}\]

Mit der vorausgesetzten Abzählbarkeit der Menge \(P'\) hängt zunächst folgendes zusammen:

1. Es ist auch \(P\) abzählbar nach Th. II, \emph{daher ist auch \(Q\) abzählbar.}

2. Es ist \(P\) und daher auch \(P'\) in keinem Intervalle überalldicht; wäre nämlich \(P\) überalldicht im Intervalle \((i, k)\), so würden alle Punkte des letzteren zu \(P'\) gehören und es könnte \(P'\) nicht abzählbar sein, nach Hülfssatz III. \emph{Daher ist auch \(Q\) in keinem Intervalle überalldicht.} Die Coordinatenwerthe, welche den Punkten der abzählbaren Menge \(Q\) entsprechen, mögen sein:
\[u_1, u_2, \cdots, u_\nu, \cdots. \tag{2}\]

Betrachten wir nunmehr die Menge \(R\), so lässt sich zeigen, dass die ihren Punkten entsprechenden Coordinatenwerthe übereinstimmen mit sämmtlichen \emph{inneren} Werthen einer unendlichen Reihe von Intervallen:
\[(c_1, d_1), (c_2, d_2), \cdots, (c_\nu, d_\nu), \cdots, \tag{3}\]
welche ausser einander liegen und natürlich im Intervalle \((0, 1)\) enthalten sind. Da nur die \emph{inneren} Werthe dieser Intervalle zu Punkten der Menge \(R\) gehören, so folgt aus der Relation (1) sofort, dass die Grenzen \(c_\nu\) und \(d_\nu\) dieser Intervalle Punkten der Menge \(Q\) entsprechen, also in der Reihe (2) vorkommen.

In der That sei \(r\) ein Punkt von \(R\), so können Punkte von \(Q\) nicht unendlich nahe an \(r\) herantreten, weil sonst \(r\) ein Grenzpunkt von \(P\) wäre, folglich zu \(Q\) gehören würde. Es muss nun links von \(r\) ein Punkt \(c\) und rechts von \(r\) ein Punkt \(d\) liegen, so dass im Innern \NFolio{M21a}{56}des Intervalles \((c, d)\) kein Punkt von \(Q\) liegt, dagegen\Sic{c114} ausserhalb dieses Intervalles Punkte von \(Q\) in beliebiger Nähe von \(c\) und \(d\) vorkommen; weil aber jeder Grenzpunkt von \(Q\) zu \(Q\) mitgehört, so sind \(c\) und \(d\) \Sic{c115}selbst zu \(Q\) gehörige Punkte. Die unendlich vielen Intervalle \((c, d)\), welche auf solche Weise entstehen, liegen alle offenbar ausser einander und bilden daher nach Hülfssatz II eine abzählbare Menge (3), wie zu beweisen war.~---

Die Grösse des Intervalles \((c_\nu, d_\nu)\) ist, da wir \(c_\nu < d_\nu\) voraussetzen:
\[= d_\nu - c_\nu.\]

Die Summe aller dieser Intervallgrössen wollen wir \(\sigma\) nennen, so dass:
\[\sum_{\nu=1}^{\infty} (d_\nu - c_\nu) = \sigma. \tag{4}\]

Von vornherein sieht man, dass \(\sigma \eqqless 1\), weil die Intervalle alle ausser einander liegen und im Intervalle \((0, 1)\) enthalten sind. Wären wir nun im Stande zu zeigen, dass \(\sigma = 1\), also die Möglichkeit \(\sigma < 1\) ausgeschlossen ist, so würde damit, wie eine höchst einfache an die Bedeutung der Intervalle \((c_\nu, d_\nu)\) anknüpfende Betrachtung zeigt, unser Theorem VI bewiesen sein.

Es geht also unser Beweis darauf aus zu zeigen, dass die Annahme \(\sigma < 1\) zu einem Widerspruche führt.~---

Zu dem Ende definiren wir für \(0 < x \leqq 1\) eine Function \(f(x)\) wie folgt: Man summire die Grössen aller Intervalle \((c_\nu, d_\nu)\), soweit die letzteren in das Innere des Intervalles \((0, x)\) hineinfallen und setze diese Summe \(= f(x)\). (Dabei soll von einem Intervalle \((c_\nu, d_\nu)\), welches theilweise ausserhalb \((0, x)\) liegt, nur der entsprechende in das Innere von \((0, x)\) fallende Theil in diese Summe aufgenommen werden.)

Man hat offenbar:
\[f(1) = \sigma.\]

Setzt man ausserdem fest, dass \(f(0) = 0\) sei, so folgt leicht, dass \(f(x)\) eine \emph{stetige} Function von \(x\) ist für \(0 \leqq x \leqq 1\).

Aus der Definition von \(f(x)\) folgt nämlich unmittelbar, dass wenn \(x\) und \(x + h\) zwei verschiedene Werthe des Intervalles \((0, 1)\) sind, man für positive Werthe von \(h\) hat:
\[f(x + h) - f(x) \begin{array}{l} > 0 \\ \leqq h \end{array}.\]

Hieraus folgert man die Stetigkeit von \(f(x)\).

Es zeigt sich ferner sofort, wenn man auf die Definition von \(f(x)\) zurückgeht, dass \emph{wenn \(x\) und \(x + h\) zwei verschiedene Werthe eines und desselben Theilintervalles \((c_\nu, d_\nu)\) sind, man hat:}
\[f(x + h) - f(x) = h,\] \NFolio{M21a}{57}also auch:
\[(x + h) - f(x + h) = x - f(x).\]

Führt man daher die Function
\[\varphi(x) = x - f(x),\]
ein, so ist auch \(\varphi(x)\) eine \emph{stetige} Function von \(x\), welche, wenn \(x\) von \(0\) bis \(1\) wächst, sich ohne Abnahme von \(0\) bis \(1 - \sigma\) ändert. \emph{Diese Aenderung geschieht so, dass innerhalb eines der Theilintervalle \((c_\nu, d_\nu)\) die stetige Function \(\varphi(x)\) einen constanten Werth behält.}

Daraus folgt für die Function \(\varphi(x)\) die Eigenthümlichkeit, dass \emph{alle von ihr angenommenen Werthe durch die Werthreihe:}
\[\varphi(u_1), \varphi(u_2), \cdots, \varphi(u_\nu), \cdots \tag{5}\]
\emph{erschöpft werden.}

In der That kann \(x\) entweder einem der Werthe \(u_\nu\) gleich sein, in diesem Falle haben wir:
\[\varphi(x) = \varphi(u_\nu).\]

Oder es ist \(x\) ein Werth im Innern eines der Intervalle \((c_\nu, d_\nu)\); in diesem Falle haben wir wegen der Constanz von \(\varphi(x)\) innerhalb eines solchen Intervalles:
\[\varphi(x) = \varphi(c_\nu) = \varphi(d_\nu).\]

Nun gehören aber, wie wir oben gesehen, die Werthe \(c_\nu\) und \(d_\nu\) gleichfalls zu der Reihe (2), es ist etwa:
\[c_\nu = u_\lambda.\]

Folglich hat man auch in diesem Falle:
\[\varphi(x) = \varphi(u_\lambda).\]

In der Reihe (5) sind also alle Werthe enthalten, welche \(\varphi(x)\) überhaupt annehmen kann.

Die Werthmenge, welche die stetige Function \(\varphi(x)\) annehmen kann, ist somit \emph{abzählbar.}

Wäre nun \(\sigma < 1\), also \(1 - \sigma\) von Null verschieden, so würde nach Hülfssatz I die stetige Function \(\varphi(x)\) jeden Werth \(y\) zwischen \(0\) und \(1 - \sigma\) mindestens einmal annehmen. Folglich würden in der Reihe (5), welche, wie soeben gezeigt worden ist, alle von der Function \(\varphi(x)\) angenommenen Werthe erschöpft, alle möglichen Zahlen des Intervalles \((0, 1 - \sigma)\) vorkommen, was dem Hülfssatze III entgegen steht. Somit bleibt nur die Annahme \(\sigma = 1\) übrig, was zu beweisen war.

\ShortRule
Zum Schlusse möchte ich eine in der vorigen Nummer dieser Abhandlung (\Go{de-f-M20-118}{Bd. XX pag. 118}) enthaltene Constantenangabe berichtigen, \NFolio{M21a}{58}wenn auch für die dortigen Zwecke auf deren Genauigkeit nichts ankommt. Der \(n\)-dimensionale Rauminhalt des mit \(B\) bezeichneten Gebildes findet sich bei genauerer Untersuchung:
\[= \frac{2\pi^{\frac{n+1}{2}}}{\Gamma\left(\frac{n+1}{2}\right)},\]
eine Zahl, die nur in den Fällen \(n = 1\) und \(n = 2\) mit \(2^n\pi\) zusammenfällt, sonst aber kleiner als \(2^n\pi\) ist.

\Sp{Harzburg}, 1. September 1882.

\selectlanguage{german}\frenchspacing
\UnitStart{M21b}{1}{1883b. Punktmannichfaltigkeiten, 5: Grundlagen}{1}
\Source{Mathematische Annalen 21 (1883), pp. 545–591; at the same time a book of its own, Leipzig 1883, with the title and foreword given here in front}
\NFolio{G83}{0}\ChapTitle{Grundlagen einer allgemeinen Mannichfaltigkeitslehre.}
\Center{Ein mathematisch-philosophischer Versuch in der Lehre des Unendlichen.}
\Center{Von Dr. Georg Cantor, ordentlicher Professor a. d. Universität Halle-Wittenberg.}
\Center{Leipzig, Commissions-Verlag von B. G. Teubner. 1883.}
\NFolio{G83}{1}\Head{\SecMark{M21b-h1118}{Vorwort}\Sp{Vorwort}.}
Die vorliegende Abhandlung wird nächstens in den mathematischen Annalen als fünfte Nummer eines Aufsatzes erscheinen, welcher den Titel „Ueber unendliche, lineare Punktmannichfaltigkeiten“ führt und dessen erste vier Nummern in den Bänden: XV, XVII, XX und XXI derselben Zeitschrift enthalten sind. Es stehen alle diese Arbeiten in Zusammenhang mit zwei Aufsätzen, welche ich in den Bänden: LXXVII und LXXXIV des Borchardt'schen Journals veröffentlicht habe, in denen sich die Hauptgesichtspunkte, welche mich in der Mannichfaltigkeitslehre leiten, ihren Anfängen nach bereits vorfinden. Da nun der gegenwärtige Aufsatz den Gegenstand in manchen Beziehungen viel weiter führt und dabei der Hauptsache nach unabhängig von den früheren Aufsätzen ist, so habe ich mich entschlossen, ihn als besondere Schrift erscheinen zu lassen und mit einem seinem Inhalte entsprechenderen Titel zu versehen.

Indem ich diese Blätter der Oeffentlichkeit übergebe, will ich nicht unerwähnt lassen, dass ich sie hauptsächlich im Hinblick auf zwei Leserkreise geschrieben habe, für Philosophen, welche der Entwickelung der Mathematik bis in die neueste Zeit gefolgt und für Mathematiker, die mit den wichtigsten älteren und neueren Erscheinungen der Philosophie vertraut sind.

Ich weiss sehr wohl, dass das von mir behandelte Thema zu allen Zeiten den verschiedensten Meinungen und Auffassungen begegnet ist und dass weder Mathematiker noch Philosophen darin zu einer allseitigen Einigung gelangt sind. Es liegt mir daher sehr fern zu glauben, dass ich in einer so schwierigen, verwickelten und vielumfassenden Materie, wie sie das Unendliche darbietet, das letzte Wort zu sprechen in der Lage sei; da ich aber in diesem Gegenstand durch langjährige Forschung zu bestimmten Ueberzeugungen gelangt bin und dieselben im weiteren Verlaufe meiner Studien nicht wankend, sondern nur fester geworden sind, so glaubte ich eine gewisse Verpflichtung zu haben, sie zu ordnen und bekannt zu machen.

Möchte es mir hierbei gelungen sein die objective Wahrheit, um welche ich mich bemüht habe, zu finden und auszudrücken.

\Sp{Halle}, Weihnachten 1882.

\Right{\textbf{Der Verfasser.}}
\NFolio{M21b}{545}\InnerTitle{Ueber unendliche, lineare Punktmannichfaltigkeiten.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle.}
\Center{(Fortsetzung des Artikels in \Go{de-f-M21a-51}{Bd. XXI, pag. 51}.)}
\Head{\SecMark{M21b-h1129}{5. § 1}5.}
\Head{\SecMark{M21b-s1}{§ 1}§ 1.}
Die bisherige Darstellung meiner Untersuchungen in der Mannichfaltigkeitslehre\EndN{1} ist an einen Punkt gelangt, wo ihre Fortführung von einer Erweiterung des realen ganzen Zahlbegriffs über die bisherigen Grenzen hinaus abhängig wird, und zwar fällt diese Erweiterung in eine Richtung, in welcher sie meines Wissens bisher von Niemandem gesucht worden ist.

Die Abhängigkeit, in welche ich mich von dieser Ausdehnung des Zahlbegriffs versetzt sehe, ist eine so grosse, dass es mir ohne letztere kaum möglich sein würde, zwanglos den kleinsten Schritt weiter vorwärts in der Mengenlehre auszuführen; möge in diesem Umstande eine Rechtfertigung oder, wenn nöthig, eine Entschuldigung dafür gefunden werden, dass ich scheinbar fremdartige Ideen in meine Betrachtungen einführe. Denn es handelt sich um eine Erweiterung resp. Fortsetzung der realen ganzen Zahlenreihe über das Unendliche hinaus; so gewagt dies auch scheinen möchte, kann ich dennoch nicht nur die Hoffnung, sondern die feste Ueberzeugung aussprechen, dass diese Erweiterung mit der Zeit als eine durchaus einfache, angemessene, natürliche wird angesehen werden müssen. Dabei verhehle ich mir keineswegs, dass ich mit diesem Unternehmen in einen gewissen Gegensatz zu weitverbreiteten Anschauungen über das mathematische Unendliche und zu häufig vertretenen Ansichten über das Wesen der Zahlgrösse mich stelle.

Was das mathematische Unendliche anbetrifft, soweit es eine berechtigte Verwendung in der Wissenschaft bisher gefunden und zum Nutzen derselben beigetragen hat, so scheint mir dasselbe in erster Linie in der Bedeutung einer veränderlichen, entweder über \NFolio{M21b}{546}alle Grenzen hinaus wachsenden oder bis zu beliebiger Kleinheit abnehmenden, aber stets endlich bleibenden Grösse aufzutreten. Ich nenne dieses Unendliche das Uneigentlich-unendliche.

Daneben hat sich aber in der neueren und neuesten Zeit sowohl in der Geometrie wie auch namentlich in der Functionentheorie eine andere ebenso berechtigte Art von Unendlichkeitsbegriffen herausgebildet, wonach beispielsweise bei der Untersuchung einer analytischen Function einer complexen veränderlichen Grösse es nothwendig und allgemein üblich geworden ist, sich in der die complexe Variable repräsentirenden Ebene einen einzigen im Unendlichen liegenden, d. h. unendlich entfernten aber bestimmten Punkt zu denken und das Verhalten der Function in der Nähe dieses Punktes ebenso zu prüfen, wie dasjenige in der Nähe irgend eines anderen Punktes; dabei zeigt es sich, dass das Verhalten der Function in der Nähe des unendlich fernen Punktes genau dieselben Vorkommnisse darbietet, wie an jedem andern, im Endlichen gelegenen Punkte, so dass hieraus die volle Berechtigung dafür gefolgert wird, das Unendliche in diesem Falle in einen ganz bestimmten Punkt verlegt zu denken.

Wenn das Unendliche in solch einer bestimmten Form auftritt, so nenne ich es Eigentlich-Unendliches.

Diese beiden Erscheinungsarten, in welchen das mathematische Unendliche hervorgetreten ist, wobei es in beiden Formen die grössten Fortschritte in der Geometrie, in der Analysis und in der mathematischen Physik bewirkt hat, halten wir zum Verständniss des Folgenden wohl auseinander.

In der ersteren Form, als Uneigentlich-Unendliches, stellt es sich als ein veränderliches Endliche dar; in der andern Form, wo ich es Eigentlich-Unendliches nenne, tritt es als ein durchaus bestimmtes Unendliches auf. Die unendlichen realen ganzen Zahlen, welche ich im Folgenden definiren will und zu denen ich schon vor einer längeren Reihe von Jahren geführt worden bin, ohne dass es mir zum deutlichen Bewusstsein gekommen war, in ihnen concrete Zahlen von realer Bedeutung zu besitzen\Fn{Ich nannte sie bisher „bestimmt definirte Unendlichkeitssymbole“ m. v. math. Ann. \Go{de-f-M17-357}{Bd. XVII, pag. 357}, \Go{de-f-M20-113}{Bd. XX, pag. 113}, \Go{de-f-M21a-54}{Bd. XXI, pag. 54}.}, haben durchaus nichts gemein mit der ersten von jenen beiden Formen, mit dem Uneigentlich-Unendlichen, dagegen ist ihnen derselbe Charakter der Bestimmtheit eigen, wie wir ihn bei dem unendlich fernen Punkte in der analytischen Functionentheorie antreffen; sie gehören also zu den Formen und Affectionen des Eigentlich-Unendlichen. --- Während aber der Punkt im Unendlichen der complexen Zahlenebene vereinzelt dasteht gegenüber allen im Endlichen liegenden Punkten, erhalten wir nicht blos eine einzige unendliche \NFolio{M21b}{547}ganze Zahl, sondern eine unendliche Folge von solchen, die von einander wohl unterschieden sind und in gesetzmässigen zahlentheoretischen Beziehungen zu einander sowohl wie zu den endlichen ganzen Zahlen stehen. Diese Beziehungen sind nicht etwa solche, welche sich im Grunde auf Beziehungen endlicher Zahlen unter einander zurückführen lassen; die letztere Erscheinung tritt allerdings, aber auch nur bei den verschiedenen Stärken und Formen des Uneigentlich-Unendlichen häufig auf, z. B. bei unendlich klein- oder unendlich grosswerdenden Functionen einer Veränderlichen \(x\), falls sie bestimmte endliche Ordnungszahlen des Unendlich-werdens haben. Solche Beziehungen können in der That nur als verschleierte Verhältnisse des Endlichen oder doch als auf letztere unmittelbar zurückführbar angesehen werden; die Gesetze unter den zu definirenden eigentlich-unendlichen ganzen Zahlen sind dagegen von Grund aus verschieden von den im Endlichen herrschenden Abhängigkeiten, womit aber nicht ausgeschlossen ist, dass die endlichen reellen Zahlen selbst gewisse neue Bestimmungen mit Hülfe der bestimmt-unendlichen Zahlen erfahren können.

Die \emph{beiden Erzeugungsprincipe}, mit deren Hülfe, wie sich zeigen wird, die neuen bestimmt unendlichen Zahlen definirt werden, sind solcher Art, dass durch ihre vereinigte Wirkung jede Schranke in der Begriffsbildung realer ganzer Zahlen durchbrochen werden kann; glücklicherweise stellt sich ihnen aber, wie wir sehen werden, ein \emph{drittes} Princip, welches ich das \emph{Hemmungs-} oder \emph{Beschränkungsprincip} nenne, entgegen, wodurch dem durchaus endlosen Bildungsprocess successive gewisse Schranken auferlegt werden, sodass wir natürliche Abschnitte in der absolut unendlichen Folge der realen ganzen Zahlen erhalten, welche Abschnitte ich \emph{Zahlenclassen} nenne.

Die \emph{erste} Zahlenclasse (I) ist die Menge der endlichen ganzen Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  \nu,\penalty300  \cdots\), auf sie folgt die \emph{zweite} Zahlenclasse (II), bestehend aus gewissen in bestimmter Succession einander folgenden unendlichen ganzen Zahlen; erst nachdem die zweite Zahlenclasse definirt ist, kommt man zur dritten, dann zur vierten u. s. w.

Von der grössten Bedeutung scheint mir zunächst die Einführung der neuen ganzen Zahlen für die Entwickelung und Verschärfung des in meinen Arbeiten (Borchardts J. Bd. 77, pag. 257\Sic{c116}; \Go{de-f-C84-242}{Bd. 84, pag. 242}) eingeführten und in den früheren Nummern dieses Aufsatzes vielfach verwandten Mächtigkeitsbegriffes. Jeder wohldefinirten Menge kommt darnach eine bestimmte Mächtigkeit zu, wobei zweien Mengen dieselbe Mächtigkeit zugeschrieben wird, wenn sie sich gegenseitig eindeutig, Element für Element, einander zuordnen lassen.

Bei endlichen Mengen fällt die Mächtigkeit mit der \emph{Anzahl} der Elemente zusammen, weil solche Mengen in jeder Anordnung bekanntlich dieselbe Anzahl von Elementen haben.

\NFolio{M21b}{548}Bei unendlichen Mengen hingegen war bisher überhaupt weder in meinen Arbeiten noch sonst wo von einer präcis definirten \emph{Anzahl} ihrer Elemente die Rede, wohl aber konnte auch ihnen eine bestimmte, von ihrer Anordnung völlig unabhängige \emph{Mächtigkeit} zugeschrieben werden.

Die kleinste Mächtigkeit unendlicher Mengen musste, wie leicht zu rechtfertigen war, denjenigen Mengen zugeschrieben werden, welche sich gegenseitig eindeutig der ersten Zahlenclasse zuordnen lassen und daher mit ihr gleiche Mächtigkeit haben. Dagegen fehlte es bisher an einer ebenso einfachen, natürlichen Definition der höheren Mächtigkeiten.

Unsere oben erwähnten Zahlenclassen der bestimmt-unendlichen realen ganzen Zahlen weisen sich nun als die natürlichen, in einheitlicher Form sich darbietenden Repräsentanten der in gesetzmässiger Folge aufsteigenden Mächtigkeiten von wohldefinirten Mengen aus. Ich zeige aufs Bestimmteste, dass die Mächtigkeit der zweiten Zahlenclasse (II) nicht nur verschieden ist von der Mächtigkeit der ersten Zahlenclasse, sondern dass sie auch thatsächlich die nächst höhere Mächtigkeit ist; wir können sie daher die zweite Mächtigkeit oder die Mächtigkeit zweiter Classe nennen. Ebenso ergiebt die dritte Zahlenclasse die Definition der dritten Mächtigkeit oder der Mächtigkeit dritter Classe u. s. w. u. s. w.

\Head{\SecMark{M21b-s2}{§ 2}§ 2.}
Ein anderer grosser, den neuen Zahlen zuzuschreibender Gewinn besteht für mich in einem \emph{neuen}, bisher noch nicht vorgekommenen Begriffe, in dem Begriffe der \emph{Anzahl} der Elemente einer \emph{wohlgeordneten} unendlichen Mannichfaltigkeit; da dieser Begriff immer durch eine ganz bestimmte Zahl unseres erweiterten Zahlengebietes ausgedrückt wird, wofern nur die sogleich näher zu definirende Ordnung der Elemente der Menge bestimmt ist und da andererseits der Anzahlbegriff in unserer inneren Anschauung eine unmittelbare gegenständliche Repräsentation erhält, so ist durch diesen Zusammenhang zwischen Anzahl und Zahl die von mir betonte Realität der letzteren auch in den Fällen, dass sie bestimmt-unendlich ist, erwiesen.

Unter einer \emph{wohlgeordneten} Menge ist jede wohldefinirte Menge zu verstehen, bei welcher die Elemente durch eine bestimmt vorgegebene Succession mit einander verbunden sind, welcher gemäss es ein \emph{erstes} Element der Menge giebt und sowohl auf jedes einzelne Element (falls es nicht das letzte in der Succession ist) ein bestimmtes anderes folgt, wie auch zu jeder beliebigen endlichen oder unendlichen Menge von Elementen ein bestimmtes Element gehört, welches das ihnen allen \emph{nächst} folgende Element in der Succession ist (es sei denn, dass es ein ihnen \NFolio{M21b}{549}allen in der Succession folgendes überhaupt nicht giebt). Zwei „wohlgeordnete“ Mengen werden nun von derselben \emph{Anzahl} (mit Bezug auf die für sie vorgegebenen Successionen) genannt, wenn eine gegenseitig eindeutige Zuordnung derselben derart möglich ist, dass, wenn \(E\) und \(F\) irgend zwei Elemente der einen, \(E_1\) und \(F_1\) die entsprechenden Elemente der anderen sind, immer die Stellung von \(E\) und \(F\) in der Succession der ersten Menge in Uebereinstimmung ist mit der Stellung von \(E_1\) und \(F_1\) in der Succession der zweiten Menge, so dass, wenn \(E\) dem \(F\) vorangeht in der Succession der ersten Menge, alsdann auch \(E_1\) dem \(F_1\) vorangeht in der Succession der zweiten Menge. Diese Zuordnung ist, wenn sie überhaupt möglich, wie man leicht sieht, immer eine durchaus bestimmte und da sich in der erweiterten Zahlenreihe stets eine und nur eine Zahl \(\alpha\) findet, so dass die ihr \emph{vorangehenden} Zahlen (von \(1\) an) in der natürlichen Succession dieselbe Anzahl haben, so wird man genöthigt, die Anzahl jener beiden „wohlgeordneten“ Mengen geradezu gleich \(\alpha\) zu setzen, wenn \(\alpha\) eine unendlich grosse Zahl ist, und gleich der der Zahl \(\alpha\) nächstvorangehenden Zahl \(\alpha - 1\), wenn \(\alpha\) eine endliche ganze Zahl ist.

Der wesentliche Unterschied zwischen den endlichen und unendlichen Mengen zeigt sich nun darin, dass eine endliche Menge in jeder Succession, welche man ihren Elementen geben kann, dieselbe Anzahl von Elementen darbietet; dagegen werden einer aus unendlich vielen Elementen bestehenden Menge im Allgemeinen verschiedene Anzahlen zukommen, je nach der Succession, welche man den Elementen giebt. Die \emph{Mächtigkeit} einer Menge ist, wie wir gesehen, ein von der Anordnung unabhängiges Attribut derselben; die \emph{Anzahl} der Menge weist sich aber als ein von einer gegebenen Succession der Elemente im Allgemeinen abhängiger Factor aus, sobald man es mit unendlichen Mengen zu thun hat. Indessen besteht dennoch auch bei den unendlichen Mengen ein gewisser Zusammenhang zwischen der \emph{Mächtigkeit} der Menge und der bei gegebener Succession bestimmten \emph{Anzahl} ihrer Elemente.

Nehmen wir zuerst eine Menge, welche die Mächtigkeit der ersten Classe hat und geben den Elementen \emph{irgend} eine bestimmte Succession, so dass sie zu einer „wohlgeordneten“ Menge wird, so ist ihre Anzahl immer eine bestimmte Zahl der \emph{zweiten} Zahlenclasse und kann niemals durch eine Zahl einer anderen, als der zweiten, Zahlenclasse bestimmt werden. Andrerseits lässt sich jede Menge von der ersten Mächtigkeit in eine solche Succession ordnen, dass ihre Anzahl, mit Bezug auf diese Succession, gleich einer beliebig vorgezeichneten Zahl der zweiten Zahlenclasse wird. Wir können diese Sätze auch folgendermaassen ausdrücken: jede Menge von der Mächtigkeit \emph{erster} Classe ist \emph{abzählbar durch} Zahlen der \emph{zweiten} Zahlenclasse und nur \emph{durch} solche, und zwar \NFolio{M21b}{550}kann der Menge stets eine solche Succession ihrer Elemente gegeben werden, dass sie in dieser Succession \emph{durch} eine beliebig vorgegebene Zahl der zweiten Zahlenclasse abgezählt wird, welche Zahl die Anzahl der Elemente der Menge mit Bezug auf jene Succession angiebt.

Die analogen Gesetze gelten für die Mengen höherer Mächtigkeiten. So ist jede wohldefinirte Menge von der Mächtigkeit \emph{zweiter} Classe abzählbar \emph{durch} Zahlen der \emph{dritten} Zahlenclasse und nur \emph{durch} solche, und zwar kann der Menge stets eine solche Succession ihrer Elemente gegeben werden, dass sie in dieser Succession \emph{durch} eine \emph{beliebig vorgegebene} Zahl der \emph{dritten} Zahlenclasse abgezählt\Fn{Was ich bisher in den früheren Nummern dieses Aufsatzes „abzählbar“ genannt habe, ist nach der jetzt eingeführten, zugleich verschärften und verallgemeinerten Definition nichts anderes, als Abzählbarkeit \emph{durch} Zahlen der ersten Classe (endliche Mengen) oder \emph{durch} Zahlen der zweiten Classe (Mengen von der ersten Mächtigkeit).} wird, welche Zahl die Anzahl der Elemente der Menge mit Bezug auf jene Succession bestimmt.

\Head{\SecMark{M21b-s3}{§ 3}§ 3.}
Der Begriff der \emph{wohlgeordneten Menge} weist sich als fundamental für die ganze Mannichfaltigkeitslehre aus. Dass es immer möglich ist, jede \emph{wohldefinirte} Menge in die \emph{Form} einer \emph{wohlgeordneten} Menge zu bringen, auf dieses, wie mir scheint, grundlegende und folgenreiche, durch seine Allgemeingültigkeit besonders merkwürdige Denkgesetz werde ich in einer späteren Abhandlung zurückkommen. Hier beschränke ich mich auf den Nachweis, wie aus dem Begriffe der \emph{wohlgeordneten} Menge die Grundoperationen für die ganzen, sei es endlichen oder bestimmt-unendlichen Zahlen, in der einfachsten Weise sich ergeben und wie die Gesetze derselben aus der unmittelbaren inneren Anschauung mit apodictischer Gewissheit erschlossen werden. Sind zunächst zwei \emph{wohlgeordnete} Mengen \(M\) und \(M_1\), denen als Anzahlen die Zahlen \(\alpha\) und \(\beta\) entsprechen, gegeben, so ist \(M + M_1\) wieder eine \emph{wohlgeordnete} Menge, welche entsteht, wenn zuerst die Menge \(M\) und auf sie folgend die Menge \(M_1\) gesetzt und mit jener vereiniget wird; es entspricht also auch der Menge \(M + M_1\) in Bezug auf die sich ergebende Succession ihrer Elemente eine bestimmte Zahl als Anzahl; diese Zahl wird die Summe von \(\alpha\) und \(\beta\) genannt und mit \(\alpha + \beta\) bezeichnet; hier zeigt sich sofort, dass, wenn nicht \(\alpha\) und \(\beta\) beide endlich sind, \(\alpha + \beta\) im Allgemeinen von \(\beta + \alpha\) verschieden ist. Das \emph{commutative} Gesetz hört also bereits bei der Addition auf im Allgemeinen gültig zu sein. Es ist nun so einfach, den Begriff der Summe von mehreren in bestimmter Folge gegebenen Summanden, wobei diese Folge selbst eine bestimmt-unendliche sein kann, zu bilden, \NFolio{M21b}{551}dass ich hier nicht näher darauf einzugehen brauche und ich bemerke daher nur, dass das \emph{associative} Gesetz allgemein sich als gültig erweist. Man hat im Besondern: \(\alpha + (\beta + \gamma) = (\alpha + \beta) + \gamma\).

Nimmt man eine durch eine Zahl \(\beta\) bestimmte Succession von lauter gleichen und gleichgeordneten Mengen, bei welchen einzeln die Anzahl der Elemente gleich \(\alpha\) ist, so erhält man eine neue \emph{wohlgeordnete} Menge, deren zugehörige Anzahl die Definition für das Product \(\beta\alpha\) liefert, wo \(\beta\) der Multiplicator, \(\alpha\) der Multiplicandus ist; auch hier findet sich, dass \(\beta\alpha\) im Allgemeinen von \(\alpha\beta\) verschieden, also das commutative Gesetz auch bei der Multiplication der Zahlen im Allgemeinen ungültig ist. Dagegen findet sich das associative Gesetz auch bei der Multiplication als allgemein herrschend, so dass man hat: \(\alpha(\beta\gamma) = (\alpha\beta)\gamma\).

Von den neuen Zahlen zeichnen sich gewisse vor den anderen dadurch aus, dass sie Primzahleigenschaft haben, doch muss letztere hier in etwas bestimmterer Weise charakterisirt werden, indem man unter Primzahl eine solche Zahl \(\alpha\) versteht, für welche die Zerlegung: \(\alpha = \beta\gamma\), wo \(\beta\) Multiplicator, nicht anders möglich ist, als wenn \(\beta = 1\) oder \(\beta = \alpha\); dagegen wird im Allgemeinen auch bei Primzahlen \(\alpha\) der Multiplicandus einen gewissen Spielraum der Unbestimmtheit haben, was nach der Natur der Dinge nicht abgeändert werden kann. Nichtsdestoweniger soll in einer späteren Abhandlung gezeigt werden, dass die Zerlegung einer Zahl in ihre Primfactoren stets auf eine im Wesentlichen einzige und sogar hinsichtlich der Folge der Factoren (soweit dieselben nicht endliche im Product benachbart auftretende Primzahlen sind) bestimmte Weise erfolgen kann. Dabei stellen sich zwei Arten von bestimmt-unendlichen Primzahlen heraus, von denen die erste den endlichen Primzahlen näher steht, wogegen die Primzahlen der zweiten Art einen ganz andern Charakter haben.

Ferner wird es mir nun mit Hülfe der neuen Erkenntnisse möglich sein, demnächst eine strenge Begründung des in der Abhandlung: „Ein Beitrag zur Mannichfaltigkeitslehre“ (Borchardts J. \Go{de-f-C84-257}{Bd. 84, pag. 257}) am Schlusse derselben angeführten Satzes über die sogenannten linearen unendlichen Mannichfaltigkeiten zu bringen.

In der letzten Nummer (4) dieses Aufsatzes (\Go{de-f-M21a-54}{Bd. XXI, pag. 54}) leitete ich für Punktmengen \(P\), die in einem \(n\)-dimensionalen stetigen Gebiete enthalten sind, einen Satz her, der sich mit Anwendung der neuen, vorhin definirten Ausdrucksweise, wie folgt aussprechen lässt: „Ist \(P\) eine Punktmenge, deren Ableitung \(P^{(\alpha)}\) identisch verschwindet, wo \(\alpha\) eine beliebige ganze Zahl der \emph{ersten} oder \emph{zweiten} Zahlenclasse ist, so ist die erste Ableitung \(P^{(1)}\), und daher auch \(P\) selbst, eine Punktmenge von der Mächtigkeit \emph{erster} Classe.“ Es scheint mir höchst merkwürdig, dass sich dieser Satz wie folgt umkehren lässt: „Ist \(P\) \NFolio{M21b}{552}eine Punktmenge, deren erste Ableitung \(P^{(1)}\) die Mächtigkeit \emph{erster} Classe hat, so giebt es der \emph{ersten} oder \emph{zweiten} Zahlenclasse angehörige ganze Zahlen \(\alpha\), für welche \(P^{(\alpha)}\) identisch verschwindet, und es ist von den Zahlen \(\alpha\), für welche diese Erscheinung eintritt, eine die kleinste.“

Den Beweis dieses Satzes werde ich in der nächsten Zeit, in Folge einer freundlichen Aufforderung meines hochverehrten Freundes, des Herrn Prof. \Name{Mittag-Leffler} in Stockholm, in dem ersten Bande des von ihm redigirten neuen mathematischen Journals publiciren. Im Anschlusse hieran wird Herr \Name{Mittag-Leffler} einen Aufsatz veröffentlichen, in welchem er zeigen wird, wie auf Grund dieses Satzes seinen und des Herrn Prof. \Name{Weierstrass} Untersuchungen über die Existenz eindeutiger analytischer Functionen mit gegebenen Singularitätsstellen eine erhebliche Verallgemeinerung gegeben werden kann.

\Head{\SecMark{M21b-s4}{§ 4}§ 4.}
Die erweiterte ganze Zahlenreihe kann, wenn es die Zwecke fordern, ohne Weiteres zu einer continuirlichen Zahlenmenge vervollständiget werden, indem man zu jeder ganzen Zahl \(\alpha\) alle reellen Zahlen \(x\), die grösser als Null und kleiner als Eins sind, hinzufügt.

Es wird nun vielleicht hieran die Frage geknüpft werden, ob man, da doch auf diese Weise eine bestimmte Erweiterung des reellen Zahlengebietes in das Unendlichgrosse erreicht ist, nicht auch mit gleichem Erfolge bestimmte unendlich kleine Zahlen oder, was auf dasselbe hinauslaufen möchte, endliche Zahlen definiren könnte, welche mit den rationalen und irrationalen Zahlen (die als Grenzwerthe von Reihen rationaler Zahlen auftreten) nicht zusammenfallen, sondern sich an muthmaasslichen Zwischenstellen inmitten der reellen Zahlen ebenso einfügen möchten, wie die irrationalen Zahlen in die Kette der rationalen oder wie die transcendenten Zahlen in das Gefüge der algebraischen Zahlen sich einschieben?

Die Frage der Herstellung solcher Interpolationen, auf welche von einigen Autoren viel Mühe verwandt worden ist, lässt sich, meines Erachtens und wie ich zeigen werde, erst mit Hülfe unsrer neuen Zahlen und namentlich auf Grund des allgemeinen Anzahlbegriffes wohlgeordneter Mengen klar und deutlich beantworten; während die bisherigen Versuche, wie mir scheint, theils auf einer irrthümlichen Verwechslung des Uneigentlich-Unendlichen mit dem Eigentlich-Unendlichen beruhen, theils auf einer durchaus unsicheren, schwankenden Basis ausgeführt worden sind.

Das Uneigentlich-Unendliche ist oft von neueren Philosophen „schlechtes“ Unendliche genannt worden, meines Erachtens mit Unrecht, da es sich in der Mathematik und in den Naturwissenschaften als ein sehr gutes, höchst brauchbares Instrument bewährt hat. Die \NFolio{M21b}{553}unendlichkleinen Grössen sind, meines Wissens, bisher überhaupt nur in der Form des Uneigentlich-Unendlichen zum Nutzen ausgebildet und sind als solches aller jener Verschiedenheiten, Modificationen und Beziehungen fähig, welche in der Infinitesimalanalysis sowohl wie in der Functionentheorie gebraucht werden und zum Ausdruck kommen, um dort die reiche Fülle der analytischen Wahrheiten zu begründen. Dagegen müssten alle Versuche, dieses Unendlichkleine gewaltsam zu einem eigentlichen Unendlichkleinen zu machen als zwecklos endlich aufgegeben werden. Wenn anders überhaupt eigentlichunendlichkleine Grössen existiren, d. h. definirbar sind, so stehen sie sicherlich in keinem unmittelbaren Zusammenhange mit den gewöhnlichen, unendlich klein \emph{werdenden} Grössen.

Im Gegensatz zu den erwähnten Versuchen über das Unendlichkleine und zu der Verwechselung der beiden Erscheinungsformen des Unendlichen findet sich eine Ansicht über das Wesen und die Bedeutung der Zahlgrössen vielfach vertreten, nach welcher keine anderen Zahlen als wirklich existirend aufgefasst werden, als die endlichen realen ganzen Zahlen unsrer Zahlenclasse (I).

Höchstens den aus ihnen unmittelbar hervorgehenden rationalen Zahlen wird eine gewisse Realität zugestanden. Was aber die Irrationalen anbetrifft, so soll denselben in der reinen Mathematik eine bloss formale Bedeutung zukommen, indem sie gewissermassen nur als Rechenmarken dazu dienen, Eigenschaften von Gruppen ganzer Zahlen zu fixiren und auf einfache, einheitliche Weise zu beschreiben. Das eigentliche Material der Analysis wird ausschliesslich, dieser Ansicht zufolge, von den endlichen, realen, ganzen Zahlen gebildet und alle in der Arithmetik und Analysis gefundenen oder noch der Entdeckung harrenden Wahrheiten sollen als Beziehungen der endlichen ganzen Zahlen untereinander aufzufassen sein; es wird die Infinitesimalanalysis und mit ihr die Functionentheorie nur insoweit für legalisirt gehalten, wie ihre Sätze sich nachweisbar als unter ganzen endlichen Zahlen herrschende Gesetze deuten lassen. Mit dieser Auffassung der reinen Mathematik, obgleich ich ihr nicht zustimmen kann, sind unstreitig gewisse Vorzüge verbunden, die ich hier hervorheben möchte; spricht doch für ihre Bedeutung auch der Umstand, dass zu ihren Vertretern ein Theil der verdienstvollsten Mathematiker der Gegenwart gehört.

Sind, wie es hier angenommen wird, nur die endlichen ganzen Zahlen wirklich, alle übrigen aber nichts Anderes als Beziehungsformen, so kann verlangt werden, dass die Beweise der analytischen Sätze nach ihrem „zahlentheoretischen Gehalte“ geprüft werden und dass man jede Lücke, die sich in ihnen zeigt, nach den Grundsätzen der Arithmetik ausfülle; in der Thunlichkeit solcher Ergänzung wird der wahre Prüfstein für die Aechtheit und vollendete Strenge der Beweise gesehen. \NFolio{M21b}{554}Es ist nicht zu leugnen, dass auf diesem Wege die Begründung vieler Sätze vervollkommnet und auch sonstige methodische Verbesserungen in verschiedenen Theilen der Analysis bewirkt werden können; auch sieht man in der Befolgung der aus jener Anschauung fliessenden Grundsätze eine Sicherung vor jeder Art von Ungereimtheiten oder Fehlern.

Auf diese Weise ist ein bestimmtes, wenn auch ziemlich nüchternes und naheliegendes Princip gesetzt, das als Richtschnur Allen empfohlen wird; es soll dazu dienen, den Flug der mathematischen Speculations- und Conceptionslust in die wahren Grenzen zu weisen, wo sie keine Gefahr läuft, in den Abgrund des „Transcendenten“ zu gerathen, dorthin, wo, wie zur Furcht und zum heilsamen Schrecken gesagt wird, „Alles möglich“ sein soll. Dies dahingestellt, wer weiss, ob nicht gerade der Gesichtspunkt der Zweckmässigkeit es allein gewesen ist, welcher die Urheber der Ansicht bestimmt hat, sie den aufstrebenden, so leicht durch Uebermuth und Maasslosigkeit in Gefahr kommenden Kräften zum Schutz vor allen Irrthümern als ein wirksames Regulativ zu empfehlen, obgleich ein fruchtbares Princip darin nicht gefunden werden kann; denn die Annahme, dass sie selbst bei Auffindung neuer Wahrheiten von diesen Grundsätzen ausgegangen wären, ist für mich deshalb ausgeschlossen, weil ich, soviel gute Seiten ich diesen Maximen auch abgewinne, sie streng genommen für irrig halten muss; wir verdanken denselben keine wahren Fortschritte und wenn es wirklich genau nach ihnen zugegangen wäre, so würde die Wissenschaft zurückgehalten oder doch in die engsten Grenzen gebannt worden sein. Glücklicherweise stehen die Dinge in Wahrheit nicht so schlimm und die Anpreisung sowohl wie die Befolgung jener unter Umständen und Voraussetzungen nützlichen Regeln sind nie so ganz wörtlich genommen worden; auch hat es bis jetzt auffallenderweise, so viel mir bekannt geworden, an Jemandem gefehlt, der es unternommen hätte, sie vollständiger und besser zu formuliren, als es hier von mir versucht worden ist.

Sehen wir uns in der Geschichte um, so zeigt sich, dass ähnliche Ansichten öfter vertreten waren und schon bei \Name{Aristoteles} vorkommen. Bekanntlich findet sich im Mittelalter durchgehends bei allen \Sp{Scholastikern} das „infinitum actu non datur“ als unumstösslicher, von \Name{Aristoteles} hergenommener, Satz vertreten. Wenn man aber die Gründe betrachtet, welche \Name{Aristoteles}\EndN{2} gegen die reale Existenz des Unendlichen vorführt (m. s. z. B. seine „Metaphysik“, Buch XI, Cap. 10), so lassen sie sich der Hauptsache nach auf eine Voraussetzung zurückführen, die eine \emph{petitio principii} involvirt, auf die Voraussetzung nämlich, dass es nur endliche Zahlen gebe, was er daraus schloss, dass ihm nur Zählungen an endlichen Mengen bekannt waren. Ich glaube aber oben bewiesen zu haben und es wird sich dies im Folgenden dieser Arbeit \NFolio{M21b}{555}noch deutlicher zeigen, dass eben so bestimmte Zählungen wie an endlichen auch an unendlichen Mengen vorgenommen werden können, vorausgesetzt, dass man den Mengen ein bestimmtes Gesetz giebt, wonach sie zu \emph{wohlgeordneten} Mengen werden. Dass ohne eine solche gesetzmässige Succession der Elemente einer Menge keine Zählung mit ihr vorgenommen werden kann --- dies liegt in der Natur des Begriffes \emph{Zählung}; auch bei endlichen Mengen kann eine Zählung nur bei einer bestimmten Aufeinanderfolge der gezählten Elemente ausgeführt werden, es zeigt sich aber hier als eine besondere Beschaffenheit endlicher Mengen, dass das Resultat der Zählung --- die \emph{Anzahl} --- unabhängig ist von der jeweiligen Anordnung; während bei unendlichen Mengen, wie wir gesehen haben, eine solche Unabhängigkeit im Allgemeinen nicht zutrifft, sondern die Anzahl einer unendlichen Menge eine durch das Gesetz der Zählung \emph{mitbestimmte} unendliche ganze Zahl ist; hierin liegt eben und hierin allein der in der Natur selbst begründete und daher niemals fortzuschaffende wesentliche Unterschied zwischen dem Endlichen und Unendlichen; nimmermehr wird aber um dieses Unterschiedes willen die Existenz des Unendlichen geläugnet, dagegen die des Endlichen aufrecht erhalten werden können; lässt man das Eine fallen, so muss man mit dem Andern auch aufräumen; wo würden wir also auf diesem Wege hinkommen?

Ein anderes von \Name{Aristoteles} gegen die Wirklichkeit des Unendlichen gebrauchte\Sic{c117} Argument besteht in der Behauptung, dass das Endliche vom Unendlichen, wenn dieses existirte, aufgehoben und zerstört werden würde, weil die endliche Zahl durch eine unendliche Zahl angeblich vernichtet wird; die Sache verhält sich, wie man im Folgenden deutlich sehen wird, in Wahrheit so, dass zu einer unendlichen Zahl, wenn sie als bestimmt und vollendet gedacht wird, \emph{sehr wohl} eine endliche hinzugefügt und mit ihr vereinigt werden kann, ohne dass hierdurch eine Aufhebung der letzteren bewirkt wird (vielmehr wird die unendliche Zahl durch eine solche Hinzufügung einer endlichen Zahl zu ihr modificirt); nur der umgekehrte Vorgang, die Hinzufügung einer unendlichen Zahl zu einer endlichen, wenn diese zuerst gesetzt wird, bewirkt die Aufhebung der letzteren, ohne dass eine Modification der ersteren eintritt. --- Dieser richtige Sachverhalt hinsichtlich des Endlichen und Unendlichen, der von \Name{Aristoteles} gänzlich verkannt worden ist, dürfte nicht nur in der Analysis, sondern auch in anderen Wissenschaften, namentlich in den Naturwissenschaften zu neuen Anregungen führen.

Zu dem Gedanken, das Unendlichgrosse nicht bloss in der Form des unbegrenzt Wachsenden und in der hiermit eng zusammenhängenden Form der im siebenzehnten Jahrhundert zuerst eingeführten convergenten unendlichen Reihen zu betrachten, sondern es auch in der \NFolio{M21b}{556}bestimmten Form des Vollendetunendlichen mathematisch durch Zahlen zu fixiren, bin ich fast wider meinen Willen, weil im Gegensatz zu mir werthgewordenen Traditionen, durch den Verlauf vieljähriger wissenschaftlicher Bemühungen und Versuche logisch gezwungen worden und ich glaube daher auch nicht, dass Gründe sich dagegen werden geltend machen lassen, denen ich nicht zu begegnen wüsste.

\Head{\SecMark{M21b-s5}{§ 5}§ 5.}
Wenn ich soeben von Traditionen sprach, so verstand ich dieselben nicht blos im engeren Sinne des Erlebten, sondern führe sie auf die Begründer der neueren Philosophie und Naturwissenschaften zurück. Zur Beurtheilung der Frage, um die es sich hier handelt, gebe ich nur einige der wichtigsten Quellen an. Man vergleiche:

\Name{Locke}, Essay o. h. u. lib. II, cap. XVI und XVII.

\Name{Descartes}, Briefe und Erläuterungen zu seinen Meditationen; ferner Principia I, 26.

\Name{Spinoza}, Brief XXIX; cogitata metaph. pars I und II.

\Name{Leibniz}, Erdmannsche Ausg. pag. 138, 244, 436, 744; Pertzsche Ausg. II, 1 pag. 209; III, 4 pag. 218; III, 5 pag. 307, 322, 389; III, 7 pag. 273\Fn{Beachtenswerth ist auch: Hobbes, de corpore cap. VII, 11. Berkeley, Treatise on the princ. of hum. Knowledge, CXXVIII--CXXXI.}.

Stärkere Gründe, als man sie hier gegen die Einführung unendlicher ganzer Zahlen zusammen findet, können wohl auch heute nicht ersonnen werden; man prüfe daher und vergleiche sie mit den meinigen für dieselben. Eine ausführliche und eingehende Besprechung dieser Stellen und namentlich des höchst bedeutenden, inhaltsvollen Briefes \Name{Spinozas} an L. \Name{Meyer} behalte ich mir für eine andere Gelegenheit vor, beschränke mich aber hier auf folgendes.

So verschieden auch die Lehren dieser Schriftsteller sind, in der Beurtheilung des Endlichen und Unendlichen stimmen sie an jenen Stellen im Wesentlichen darin überein, dass zu dem Begriffe einer Zahl die Endlichkeit derselben gehöre, und dass andrerseits das wahre Unendliche oder Absolute, welches in Gott ist, keinerlei Determination gestattet. Was den letzteren Punkt anbetrifft, so stimme ich, wie es nicht anders sein kann, demselben völlig bei, denn der Satz: „omnis determinatio est negatio“ steht für mich ganz ausser Frage; dagegen sehe ich im ersteren, wie ich schon oben bei Erörterung der \Name{Aristotelischen} Gründe gegen das „infinitum actu“ gesagt habe, eine petitio principii, welche manche Widersprüche erklärlich macht, die sich bei allen diesen Autoren und namentlich auch bei \Name{Spinoza} und \Name{Leibniz} finden. Die Annahme, dass es ausser dem Absoluten durch keine Determination \NFolio{M21b}{557}Erreichbaren und dem Endlichen keine Modificationen geben sollte, die, obgleich sie nicht endlich, dennoch durch Zahlen bestimmbar und folglich das sind, was ich Eigentlich-Unendliches nenne --- diese Annahme finde ich durch nichts gerechtfertigt und sie steht, m. E., sogar im Widerspruch zu gewissen von den beiden letzteren Philosophen aufgestellten Sätzen. Was ich behaupte und durch diese Arbeit, wie auch durch meine früheren Versuche bewiesen zu haben glaube, ist, dass es nach dem Endlichen ein \emph{Transfinitum} (welches man auch \emph{Suprafinitum} nennen könnte), d. i. eine unbegrenzte Stufenleiter von bestimmten Modis giebt, die ihrer Natur nach nicht endlich, sondern unendlich sind, welche aber ebenso wie das Endliche durch bestimmte, wohldefinirte und von einander unterscheidbare Zahlen determinirt werden können. Mit den endlichen Grössen ist daher meiner Ueberzeugung nach das Bereich der definirbaren Grössen nicht abgeschlossen und die Grenzen unseres Erkennens lassen sich entsprechend weiter ausdehnen, ohne dass es dabei nöthig wäre unsrer Natur irgend welchen Zwang anzuthun. An Stelle des in \Go{de-M21b-s4}{§. 4} besprochenen Aristotelisch-scholastischen Satzes, setze ich daher den andern:

Omnia seu finita seu infinita \emph{definita} sunt et excepto Deo ab intellectu determinari possunt.\EndN{3}

Man führt so oft die Endlichkeit des menschlichen Verstandes als Grund an, warum nur endliche Zahlen denkbar sind; doch sehe ich in dieser Behauptung wieder den erwähnten Cirkelschluss. Stillschweigend wird nämlich bei der „Endlichkeit des Verstandes“ gemeint, dass sein Vermögen rücksichtlich der Zahlenbildung auf endliche Zahlen beschränkt sei. Zeigt es sich aber, dass der Verstand auch in bestimmtem Sinne unendliche, d. i. \emph{überendliche} Zahlen definiren und von einander unterscheiden kann, so muss entweder den Worten „endlicher Verstand“ eine erweiterte Bedeutung gegeben werden, wonach alsdann jener Schluss aus ihnen nicht mehr gezogen werden kann; oder es muss auch dem menschlichen Verstand das Prädicat „unendlich“ in gewissen Rücksichten zugestanden werden, was meines Erachtens das einzig Richtige ist. Die Worte „endlicher Verstand“, welche man so vielfach zu hören bekommt, treffen, wie ich glaube, in keiner Weise zu; so beschränkt auch die menschliche Natur in Wahrheit ist, vom Unendlichen haftet ihr doch sehr vieles an und ich meine sogar, dass wenn sie nicht in vielen Beziehungen selbst unendlich wäre, die feste Zuversicht und Gewissheit hinsichtlich des Seins des Absoluten, worin wir uns Alle einig wissen, nicht zu erklären sein würde. Und im Besondern vertrete ich die Ansicht, dass der menschliche Verstand eine unbegrenzte Anlage für die stufenweise Bildung von ganzen Zahlenclassen hat, die zu den unendlichen Modis in einer bestimmten Beziehung stehen und deren \emph{Mächtigkeiten} von aufsteigender Stärke sind.

\NFolio{M21b}{558}Die Hauptschwierigkeiten in den zwar äusserlich verschiedenartigen, innerlich aber durchaus verwandten Systemen der beiden zuletzt genannten Denker lassen sich, wie ich glaube, auf dem von mir eingeschlagenen Wege der Lösung näher bringen und selbst manche von ihnen schon jetzt befriedigend lösen und aufklären. Es sind dies Schwierigkeiten, welche zu dem späteren Kriticismus mit Veranlassung gegeben haben, der bei all seinen Vorzügen einen ausreichenden Ersatz für die gehemmte Entwickelung der Lehren \Name{Spinozas} und \Name{Leibnizens} mir nicht zu gewähren scheint. Denn neben oder an Stelle der mechanischen Naturerklärung, die innerhalb ihrer Sphäre alle Hülfsmittel und Vortheile mathematischer Analyse zur Verfügung hat, von welcher aber die Einseitigkeit und Unzulänglichkeit so treffend durch \Name{Kant} aufgedeckt worden sind, ist bisher eine mit derselben mathematischen Strenge ausgerüstete, über jene hinausgreifende \emph{organische} Naturerklärung nicht einmal dem Anfange nach getreten; sie kann, wie ich glaube, nur durch Wiederaufnahme und Fortbildung der Arbeiten und Bestrebungen Jener angebahnt werden.

Ein besonders schwieriger Punkt in dem Systeme des \Name{Spinoza} ist das Verhältniss der endlichen Modi zu den unendlichen Modis; es bleibt dort unaufgeklärt, wieso und unter welchen Umständen sich das Endliche gegenüber dem Unendlichen oder das Unendliche gegenüber dem noch stärker Unendlichen in seiner Selbständigkeit behaupten könne. Das im \Go{de-M21b-s4}{§ 4} bereits berührte Beispiel scheint mir in seiner schlichten Symbolik den Weg zu bezeichnen, auf welchem man der Lösung dieser Frage vielleicht näher kommen kann. Ist \(\omega\) die erste Zahl der zweiten Zahlenclasse, so hat man: \(1 + \omega = \omega\), dagegen \(\omega + 1 = (\omega + 1)\), wo \((\omega + 1)\) eine von \(\omega\) durchaus verschiedene Zahl ist. Auf die \emph{Stellung} des Endlichen zum Unendlichen kommt also, wie man hier deutlich sieht, Alles an; tritt das Erstere vor, so geht es in dem Unendlichen auf und verschwindet darin, \emph{bescheidet} es sich aber und nimmt seinen Platz \emph{hinter} dem Unendlichen, so bleibt es erhalten und verbindet sich mit jenem zu einem neuen, weil modificirten Unendlichen.

\Head{\SecMark{M21b-s6}{§ 6}§ 6.}
Wenn es Schwierigkeiten bereiten sollte \emph{unendlich grosse, abgeschlossene}, unter sich und mit den endlichen Zahlen vergleichbare, unter sich und mit den endlichen Zahlen durch feste Gesetze verbundene ganze Zahlen aufzufassen, so werden diese Schwierigkeiten mit der Wahrnehmung zusammenhängen, dass die neuen Zahlen zwar in vielen Beziehungen den Charakter der früheren, in viel mehr anderen Rücksichten aber eine durchaus eigenartige Natur haben, die es sogar oft mit sich bringt, dass verschiedene Merkmale an einer und derselben \NFolio{M21b}{559}Zahl sich vereinigt finden, die bei den endlichen Zahlen nie zusammen vorkommen, sondern disparat sind. Findet sich doch schon an einer der im vorigen § citirten Stellen die Ueberlegung, eine unendliche ganze Zahl müsste, falls sie existirte, sowohl eine gerade, wie auch eine ungerade Zahl sein und da diese beiden Merkmale nicht vereinigt auftreten können, so existirt deshalb keine solche Zahl.

Man nimmt hier offenbar stillschweigend an, dass Merkmale, welche an den hergebrachten Zahlen disjunct sind, auch an den neuen Zahlen dieses Verhältniss zu einander haben müssten und schliesst daraus auf die Unmöglichkeit der unendlichen Zahlen. Wem springt hier der Paralogismus nicht in die Augen? Ist denn nicht jede Verallgemeinerung oder Erweiterung von Begriffen mit einem Aufgeben von Besonderheiten verbunden, ja selbst ohne ein solches undenkbar? Hat man nicht erst in neuerer Zeit den für die Entwickelung der Analysis so wichtigen, zu den grössten Fortschritten hinleitenden Gedanken gefasst, die complexen Grössen einzuführen, ohne ein Hinderniss darin zu sehen, dass sie weder positiv noch negativ genannt werden können? Und nur ein ähnlicher Schritt ist es, den ich hier wage; es wird vielleicht sogar dem allgemeinen Bewusstsein viel leichter werden mir zu folgen, als es möglich war von den reellen Zahlen zu den complexen überzugehen; denn die neuen ganzen Zahlen haben, wenn sie sich auch durch intensivere, substanzielle Bestimmtheit vor den hergebrachten auszeichnen, dennoch als Anzahlen durchaus die gleichartige Realität mit diesen gemein, wogegen der Einführung der complexen Grössen sich so lange Schwierigkeiten entgegenstellten, bis man ihre geometrische Repräsentation durch Punkte oder Strecken in einer Ebene nach vielen Mühen gefunden hatte.

Um auf jene Ueberlegung mit dem Gerade- und Ungeradesein noch kurz zurückzukommen, betrachten wir wieder die Zahl \(\omega\), um an ihr zu zeigen, wie jene an den endlichen Zahlen unvereinbaren Merkmale hier sich ohne jeglichen Widerspruch beisammen finden. In dem \Go{de-M21b-s3}{§ 3} sind die allgemeinen Definitionen für die Addition und die Multiplication aufgestellt und ich habe hervorgehoben, dass bei diesen Operationen das commutative Gesetz im Allgemeinen keine Gültigkeit hat; hierin erblicke ich einen wesentlichen Unterschied zwischen den unendlichen und endlichen Zahlen. Beachte man noch, dass ich in einem Product \(\beta\alpha\) unter \(\beta\) den Multiplicator, unter \(\alpha\) den Multiplicandus verstehe. Ohne Weiteres ergeben sich alsdann für \(\omega\) folgende zwei Formen: \(\omega = \omega \cdot 2\) und \(\omega = 1 + \omega \cdot 2\). Ihnen gemäss kann also \(\omega\) sowohl als eine gerade, wie als eine ungerade Zahl aufgefasst werden. Von einem andern Gesichtspunkt, wenn nämlich \(2\) als Multiplicator genommen wird, liesse sich aber auch sagen, dass \(\omega\) weder eine gerade noch eine ungerade Zahl ist, weil, wie man leicht beweisen kann, \(\omega\) weder \NFolio{M21b}{560}in der Form \(2 \cdot \alpha\), noch in der Form \(2 \cdot \alpha + 1\) sich darstellen lässt. Es hat also in der That die Zahl \(\omega\), im Vergleich zu den hergebrachten Zahlen eine ganz eigenartige Natur, da alle diese Merkmale und Eigenschaften in ihr vereinigt sind. Um noch vieles eigenartiger sind die übrigen Zahlen der zweiten Zahlenclasse, wie ich dies später zeigen werde.

\Head{\SecMark{M21b-s7}{§ 7}§ 7.}
Obgleich ich in \Go{de-M21b-s5}{§. 5} viele Stellen aus \Name{Leibniz}' Werken angeführt habe, in welchen er sich gegen die unendlichen Zahlen ausspricht, indem er unter Anderm dort sagt: „Il n'y a point de nombre infini ni de ligne ou autre quantité infinie, si on les prend pour des Touts veritables\Sic{c118}.“ „L'infini véritable n'est pas une modification, c'est l'absolu; au contraire, dès qu'on modifie on se borne ou forme un fini“ (wobei ich ihm in der letzteren Stelle in Bezug auf die erste Aussage zustimme, hinsichtlich der zweiten aber nicht) bin ich doch andrerseits in der glücklichen Lage, Aussprüche desselben Denkers nachweisen zu können, in welchen er gewissermaassen im Widerspruch mit sich selbst für das Eigentlich-Unendliche (vom Absoluten Verschiedene) in der unzweideutigsten Weise sich ausspricht. So sagt er in Erdm. pag. 118:

„Je suis tellement pour l'infini actuel, qu'au lieu d'admettre que la nature l'abhorre, comme l'on dit vulgairement, je tiens qu'elle l'affecte partout, pour mieux marquer les perfections de son Auteur. Ainsi je crois qu'il n'y a aucune partie de la matière qui ne soit, je ne dis pas divisible, mais actuellement divisée; et par conséquent la moindre particelle doit être considerée\Sic{c119} comme un monde plein d'une infinité de créatures différentes.“

Doch den entschiedensten Vertheidiger hat das Eigentlich-Unendliche, wie es uns beispielsweise in den wohldefinirten Punktmengen oder in der Constitution der Körper aus punktuellen Atomen, (ich meine also hier nicht die chemisch-physikalischen, \Name{Demokrit}ischen Atome\Sic{c120} weil ich sie weder im Begriffe noch in der Wirklichkeit für existent halten kann, so viel Nützliches auch mit dieser Fiction bis zu einer gewissen Grenze zu Wege gebracht wird) entgegentritt, in einem höchst scharfsinnigen Philosophen und Mathematiker unseres Jahrhunderts, in \Name{Bernhard Bolzano} gefunden, der seine betreffenden Ansichten namentlich in der schönen und gehaltreichen Schrift: „Paradoxien des Unendlichen, Leipzig 1851“ entwickelt hat, deren Zweck es ist, nachzuweisen, wie die von Skeptikern und Peripatetikern \emph{aller Zeiten} im Unendlichen gesuchten Widersprüche gar nicht vorhanden sind, sobald man sich nur die freilich nicht immer ganz leichte Mühe nimmt, die Unendlichkeitsbegriffe allen Ernstes ihrem wahren Inhalte nach in sich aufzunehmen. In dieser \NFolio{M21b}{561}Schrift findet man daher auch eine in vielen Beziehungen zutreffende Erörterung über das mathematische Uneigentlich-Unendliche, wie es in der Gestalt von Differenzialen erster und höherer Ordnung oder in den unendlichen Reihensummen oder bei sonstigen Grenzprocessen auftritt. Dieses Unendliche (von einigen Scholastikern synkategorematisches Unendliches genannt) ist ein blosser Hülfs- und Beziehungsbegriff unseres Denkens, welcher seiner Definition nach die Veränderlichkeit einschliesst und von dem somit das „datur“ niemals im eigentlichen Sinne ausgesagt werden kann.

Es ist sehr bemerkenswerth, dass hinsichtlich dieser Art des Unendlichen keinerlei wesentliche Meinungsverschiedenheit auch unter den Philosophen der Gegenwart herrscht, wenn ich davon absehen darf, dass gewisse moderne Schulen von sogenannten Positivisten oder Realisten\EndN{4} oder Materialisten in diesem \emph{synkategorematischen} Unendlichen, von welchem sie selbst zugeben müssen, dass es kein eigentliches Sein hat, den \emph{höchsten Begriff} zu sehen glauben.

Doch findet sich schon bei \Name{Leibniz} der im Wesentlichen richtige Sachverhalt an vielen Orten angegeben; denn auf dieses Uneigentlich-Unendliche bezieht sich beispielsweise die folgende Stelle Erdmann pag. 436:

„Ego philosophice loquendo non magis statuo magnitudines infinite parvas quam infinite magnas, seu non magis infinitesimas quam infinituplas. Utrasque enim per modum loquendi compendiosum pro mentis fictionibus habeo, ad calculum aptis, quales etiam sunt radices imaginariae in Algebra. Interim demonstravi, magnum has expressiones usum habere ad compendium cogitandi adeoque ad inventionem; et in errorem ducere non posse, cum pro infinite parvo substituere sufficiat tam parvum quam quis volet, ut error sit minor dato, unde consequitur errorem dari non posse.“

\Name{Bolzano} ist vielleicht der Einzige, bei dem die eigentlich-unendlichen Zahlen zu einem gewissen Rechte kommen, wenigstens ist von ihnen vielfach die Rede; doch stimme ich gerade in der Art, wie er mit ihnen umgeht, ohne eine rechte Definition von ihnen aufstellen zu können, ganz und gar nicht mit ihm überein und sehe beispielsweise die §§ 29--33 jenes Buches als haltlos und irrig an. Es fehlt dem Autor zur wirklichen Begriffsfassung bestimmt-unendlicher Zahlen sowohl der allgemeine \emph{Mächtigkeitsbegriff}, wie auch der präcise \emph{Anzahlbegriff}. Beide treten zwar an einzelnen Stellen ihrem Keime nach in Form von Specialitäten bei ihm auf, er arbeitet sich aber dabei zu der vollen Klarheit und Bestimmtheit, wie mir scheint, nicht durch und daraus erklären sich viele Inconsequenzen und selbst manche Irrthümer dieser werthvollen Schrift.

Ohne die erwähnten beiden Begriffe kommt man meiner Ueberzeugung \NFolio{M21b}{562}nach in der Mannichfaltigkeitslehre nicht weiter und das Gleiche gilt, wie ich glaube, von den Gebieten, welche unter der Mannichfaltigkeitslehre stehen oder mit ihr die innigste Berührung haben, wie beispielsweise von der modernen Functionentheorie einerseits und von der Logik und Erkenntnisslehre andrerseits. Fasse ich das Unendliche so auf, wie dies von mir hier und bei meinen früheren Versuchen geschehen ist, so folgt daraus für mich ein wahrer Genuss, dem ich mich dankerfüllt hingebe, zu sehen, wie der ganze Zahlbegriff, der im Endlichen nur den Hintergrund der \emph{Anzahl} hat, wenn wir aufsteigen zum Unendlichen sich gewissermassen \emph{spaltet} in zwei Begriffe, in denjenigen der \emph{Mächtigkeit}, welche unabhängig ist von der Ordnung die einer Menge gegeben wird und in den der \emph{Anzahl}, welche nothwendig an eine gesetzmässige Ordnung der Menge gebunden ist, vermöge welcher letztere zu einer \emph{wohlgeordneten Menge} wird. Und steige ich wieder herab vom Unendlichen zum Endlichen, so sehe ich ebenso klar und schön, wie die beiden Begriffe wieder Eins werden und \emph{zusammenfliessen} zum Begriffe der endlichen ganzen Zahl.

\Head{\SecMark{M21b-s8}{§. 8}§. 8.}
Wir können in zwei Bedeutungen von der Wirklichkeit oder Existenz der ganzen Zahlen, der endlichen sowie der unendlichen sprechen; genau genommen sind es aber dieselben zwei Beziehungen, in welchen allgemein die Realität von irgend welchen Begriffen und Ideen in Betracht gezogen werden kann. Einmal dürfen wir die ganzen Zahlen insofern für wirklich ansehen, als sie auf Grund von Definitionen in unserm Verstande einen ganz bestimmten Platz einnehmen, von allen übrigen Bestandtheilen unseres Denkens aufs Beste unterschieden werden, zu ihnen in bestimmten Beziehungen stehen und somit die Substanz unseres Geistes in bestimmter Weise modificiren; es sei mir gestattet diese Art der Realität unsrer Zahlen ihre \emph{intrasubjective} oder \emph{immanente Realität} zu nennen.\EndN{5} Dann kann aber auch den Zahlen insofern Wirklichkeit zugeschrieben werden, als sie für einen Ausdruck oder ein Abbild von Vorgängen und Beziehungen in der dem Intellect gegenüberstehenden Aussenwelt gehalten werden müssen, als ferner die verschiedenen Zahlenclassen (I), (II), (III) u. s. w. Repräsentanten von Mächtigkeiten sind, die in der körperlichen und geistigen Natur thatsächlich vorkommen. Diese zweite Art der Realität nenne ich die \emph{transsubjective} oder auch \emph{transiente Realität} der ganzen Zahlen.

Bei der durchaus realistischen, zugleich aber nicht weniger idealistischen Grundlage meiner Betrachtungen unterliegt es für mich keinem Zweifel, dass diese beiden Arten der Realität stets sich zusammenfinden in dem Sinne, dass ein in der ersteren Hinsicht als \NFolio{M21b}{563}ntexiste\Sic{c121} zu bezeichnender Begriff immer in gewissen, sogar unendlich vielen Beziehungen auch eine transiente Realität besitzt\EndN{6}, deren Feststellung freilich meist zu den mühsamsten und schwierigsten Aufgaben der Metaphysik gehört und oft den Zeiten überlassen werden muss, in welchen die natürliche Entwickelung einer der übrigen Wissenschaften die transiente Bedeutung des in Frage stehenden Begriffs enthüllt.

Dieser Zusammenhang beider Realitäten hat seinen eigentlichen Grund in der \emph{Einheit} des \emph{Alls, zu welchem wir selbst mitgehören}. --- Der Hinweis auf diesen Zusammenhang hat nun hier den Zweck, eine mir sehr wichtig scheinende Consequenz für die Mathematik daraus herzuleiten, dass nämlich letztere bei der Ausbildung ihres Ideenmaterials \emph{einzig} und \emph{allein} auf die \emph{immanente} Realität ihrer Begriffe Rücksicht zu nehmen und daher \emph{keinerlei} Verbindlichkeit hat, sie auch nach ihrer \emph{transienten} Realität zu prüfen. Wegen dieser ausgezeichneten Stellung, die sie von allen anderen Wissenschaften unterscheidet und die eine Erklärung für die verhältnissmässig leichte und zwanglose Art der Beschäftigung mit ihr liefert, verdient sie ganz besonders den Namen der \emph{freien Mathematik}, eine Bezeichnung, welcher ich, wenn ich die Wahl hätte, den Vorzug vor der üblich gewordenen „reinen“ Mathematik geben würde.

Die Mathematik ist in ihrer Entwickelung völlig frei und nur an die selbstredende Rücksicht gebunden, dass ihre Begriffe sowohl in sich widerspruchslos sind, als auch in festen durch Definitionen geordneten Beziehungen zu den vorher gebildeten, bereits vorhandenen und bewährten Begriffen stehen.\EndN{7} Im Besondern ist sie bei der Einführung neuer Zahlen nur verpflichtet, Definitionen von ihnen zu geben, durch welche ihnen eine solche Bestimmtheit und unter Umständen eine solche Beziehung zu den älteren Zahlen verliehen wird, dass sie sich in gegebenen Fällen unter einander bestimmt unterscheiden lassen. Sobald eine Zahl allen diesen Bedingungen genügt, kann und muss sie als existent und real in der Mathematik betrachtet werden. Hierin erblicke ich den in \Go{de-M21b-s4}{§. 4} angedeuteten Grund, warum man die rationalen, irrationalen und die complexen Zahlen für durchaus ebenso existent anzusehen hat, wie die endlichen positiven ganzen Zahlen.

Es ist, wie ich glaube, nicht nöthig in diesen Grundsätzen irgendeine Gefahr für die Wissenschaft zu befürchten, wie dies von Vielen geschieht; einerseits sind die bezeichneten Bedingungen, unter welchen die Freiheit der Zahlenbildung allein geübt werden kann, derartige, dass sie der Willkür einen äusserst geringen Spielraum lassen; dann aber trägt auch jeder mathematische Begriff das nöthige Correctiv in sich selbst einher; ist er unfruchtbar oder unzweckmässig, so zeigt er es sehr bald durch seine Unbrauchbarkeit und er wird alsdann, \NFolio{M21b}{564}wegen mangelnden Erfolgs, fallen gelassen. Dagegen scheint mir aber jede überflüssige Einengung des mathematischen Forschungstriebes eine viel grössere Gefahr mit sich zu bringen und eine um so grössere, als dafür aus dem Wesen der Wissenschaft wirklich keinerlei Rechtfertigung gezogen werden kann; denn das \emph{Wesen} der \emph{Mathematik} liegt gerade in ihrer \emph{Freiheit}.

Würde mir diese Beschaffenheit der Mathematik nicht aus den erwähnten Gründen sich ergeben haben, so müsste mich doch die ganze Entwickelung der Wissenschaft selbst, wie wir sie in unserm Jahrhundert wahrnehmen, genau zu denselben Ansichten hinführen.

Wären \Name{Gauss}, \Name{Cauchy}, \Name{Abel}, \Name{Jacobi}, \Name{Dirichlet}, \Name{Weierstrass}, \Name{Hermite} und \Name{Riemann} verbunden gewesen, ihre neuen Ideen stets einer metaphysischen Controlle zu unterwerfen, wir würden uns fürwahr nicht des grossartigen Aufbaues der neueren Functionentheorie zu erfreuen haben, der, obgleich völlig frei und ohne transeunte Zwecke entworfen und errichtet, dennoch schon jetzt in Anwendungen auf Mechanik, Astronomie und mathematische Physik seine transiente Bedeutung, wie nicht anders zu erwarten war, offenbart; wir würden nicht den grossen Aufschwung in der Theorie der Differentialgleichungen durch \Name{Fuchs}, \Name{Poincaré} und viele andere herbeigeführt sehen, wenn diese ausgezeichneten Kräfte durch fremdartige Einflüsse gehemmt und eingeschnürt gewesen wären; und wenn \Name{Kummer} die folgenreiche Freiheit der Einführung sogenannter „idealer“ Zahlen in die Zahlentheorie sich nicht genommen haben würde, wir wären heute nicht in der Lage, die so wichtigen und vorzüglichen algebraischen und arithmetischen Arbeiten \Name{Kroneckers} und \Name{Dedekinds} zu bewundern.

So berechtigt daher die Mathematik ist, sich durchaus frei von allen metaphysischen Fesseln zu bewegen, vermag ich doch andrerseits der „angewandten“ Mathematik, wie beispielsweise der analytischen Mechanik und der mathematischen Physik dasselbe Recht nicht zuzugestehen; diese Disciplinen sind m. E. in ihren Grundlagen sowohl, wie in ihren Zielen \emph{metaphysisch}; suchen sie sich hiervon frei zu machen, wie dies neuerdings seitens eines berühmten Physikers vorgeschlagen worden ist, so arten sie in eine „Naturbeschreibung“ aus, welcher der frische Hauch des freien mathematischen Gedankens ebensowohl, wie die Macht der \emph{Erklärung} und \emph{Ergründung} von Naturerscheinungen fehlen muss.

\Head{\SecMark{M21b-s9}{§ 9}§ 9.}
Bei der grossen Bedeutung, welche den sogenannten reellen, rationalen und irrationalen Zahlen in der Mannichfaltigkeitslehre zukommt, möchte ich es nicht unterlassen, über ihre Definitionen das Wichtigste hier zu sagen. Ich gehe auf die Einführung der rationalen Zahlen \NFolio{M21b}{565}nicht näher ein, da hiervon streng arithmetische Darstellungen vielfach ausgebildet sind; von den mir näher stehenden hebe ich diejenigen von H. \Name{Grassmann} (Lehrbuch der Arithmetik, Berlin 1861) und J. H. T. \Name{Müller} (Lehrbuch der allgemeinen Arithmetik, Halle 1855) hervor. Dagegen möchte ich in Kürze die drei mir bekannten und wohl auch im Wesentlichen einzigen Hauptformen der streng arithmetischen Einführung der allgemeinen reellen Zahlen genauer besprechen. Es sind dies \emph{erstens} die Einführungsart, welcher sich Herr Prof. \Name{Weierstrass} seit vielen Jahren in seinen Vorlesungen über analytische Functionen bedient und von welcher man einige Andeutungen in der Programmabhandlung von Herrn E. \Name{Kossak} (Die Elemente der Arithmetik, Berlin 1872) finden kann. \emph{Zweitens} hat Herr R. \Name{Dedekind} in seiner Schrift: Stetigkeit und irrationale Zahlen, Braunschweig 1872 eine eigenartige Definitionsform publicirt und \emph{drittens} ist von mir im Jahre 1871 (Math. Annalen \Go{de-f-M05a-123}{Bd. V, pag. 123}) eine Definitionsform angegeben worden, die äusserlich eine gewisse Aehnlichkeit mit der \Name{Weierstrass}'schen hat, so dass sie von Herrn H. \Name{Weber} (Zeitschrift für Mathematik und Physik, 27. Jahrg., historisch liter. Abth., pag. 163) mit dieser verwechselt werden konnte; m. E. ist aber diese \emph{dritte}, später auch von Herrn \Name{Lipschitz} (Grundlagen der Analysis, Bonn 1877) entwickelte Definitionsform die einfachste und natürlichste von allen und man hat an ihr den Vortheil, dass sie sich dem analytischen Calcül am unmittelbarsten anpasst.

Zur Definition einer irrationalen reellen Zahl gehört stets eine wohldefinirte unendliche Menge erster Mächtigkeit von rationalen Zahlen; hierin besteht das Gemeinschaftliche aller Definitionsformen, ihr Unterschied liegt in dem Erzeugungsmoment, durch welches die Menge mit der durch sie definirten Zahl verknüpft ist und in den Bedingungen, welche die Menge zu erfüllen hat, damit sie als Grundlage für die betreffende Zahlendefinition sich eigne.

Bei der \emph{ersten} Definitionsform wird eine Menge positiver rationaler Zahlen \(a_\nu\) zu Grunde gelegt, die mit \((a_\nu)\) bezeichnet werde und welche die Bedingung erfüllt, dass, wie viele und welche auch von den \(a_\nu\) in endlicher Anzahl summirt werden, diese Summe immer unterhalb einer angebbaren Grenze bleibt. Hat man nun zwei solche Aggregate \((a_\nu)\) und \((a_\nu')\), so wird strenge gezeigt, dass sie drei Fälle darbieten können; entweder ist jeder Theil \(\frac{1}{n}\) der Einheit in beiden Aggregaten, sofern man ihre Elemente in hinreichender, vergrösserungsfähiger, endlicher Anzahl summirt, stets gleich oft enthalten; oder es ist \(\frac{1}{n}\), von einem gewissen \(n\) an, in dem ersten Aggregat stets öfter als in dem zweiten, oder drittens es ist \(\frac{1}{n}\), von einem gewissen \(n\) an, in dem zweiten stets \NFolio{M21b}{566}öfter als in dem ersten enthalten. Diesen Vorkommnissen entsprechend wird, wenn \(b\) und \(b'\) die durch die beiden Aggregate \((a_\nu)\) und \((a_\nu')\) zu definirenden Zahlen sind, im ersten Falle \(b = b'\), im zweiten \(b > b'\), im dritten \(b < b'\) gesetzt. Vereinigt man die beiden Aggregate zu einem neuen \((a_\nu, a_\nu')\)\Sic{c122}, so giebt dieses die Grundlage für die Definition von \(b + b'\); bildet man aber aus den beiden Aggregaten \((a_\nu)\) und \((a_\nu')\) das neue \((a_\nu \cdot a_\mu')\), in welchem die Elemente die Producte aus allen \(a_\nu\) in alle \(a_\mu'\) sind, so wird dieses neue Aggregat zur Grundlage der Definition für das Product \(bb'\) genommen.

Man sieht, dass hier das Erzeugungsmoment, welches die Menge mit der durch sie zu definirenden Zahl verknüpft, in der Summenbildung liegt; doch muss als \emph{wesentlich} hervorgehoben werden, dass nur die Summation einer stets endlichen Anzahl von rationalen Elementen zur Anwendung kommt und \emph{nicht} etwa von vornherein die zu definirende Zahl \(b\) als die Summe \(\Sigma a_\nu\) der unendlichen Reihe \((a_\nu)\) gesetzt wird; es würde hierin ein \emph{logischer Fehler} liegen, weil vielmehr die Definition der Summe \(\Sigma a_\nu\) erst durch Gleichsetzung mit der nothwendig vorher schon definirten, fertigen Zahl \(b\) gewonnen wird. Ich glaube, dass dieser erst von Herrn \Name{Weierstrass} vermiedene logische Fehler in früheren Zeiten fast allgemein begangen und aus dem Grunde nicht bemerkt worden ist, weil er zu den seltenen Fällen gehört, in welchen wirkliche Fehler keinen bedeutenderen Schaden im Calcül anrichten können. --- Trotzdem hängen, meiner Ueberzeugung nach, mit dem bezeichneten Fehler alle Schwierigkeiten zusammen, welche in dem Begriff des Irrationalen gefunden worden sind, wogegen bei Vermeidung dieses Fehlers die irrationale Zahl mit derselben Bestimmtheit, Deutlichkeit und Klarheit sich in unserm Geiste festsetzt, wie die rationale Zahl.

Die Definitionsform von Herrn \Name{Dedekind} legt die Gesammtheit aller rationalen Zahlen, diese aber in zwei Gruppen derart getheilt zu Grunde, dass, wenn die Zahlen der ersten Gruppe mit \(\mathfrak{A}_\nu\), die der zweiten Gruppe mit \(\mathfrak{B}_\mu\) bezeichnet werden, stets \(\mathfrak{A}_\nu < \mathfrak{B}_\mu\) ist; eine solche Theilung der rationalen Zahlenmenge nennt Herr \Name{Dedekind} einen Schnitt derselben, bezeichnet ihn mit \((\mathfrak{A}_\nu \mid \mathfrak{B}_\mu)\) und ordnet ihm eine Zahl \(b\) zu. Vergleicht man zwei solche Schnitte \((\mathfrak{A}_\nu \mid \mathfrak{B}_\mu)\) und \((\mathfrak{A}_\nu' \mid \mathfrak{B}_\mu')\) mit einander, so finden sich ebenso wie bei der \emph{ersten} Definitionsform im ganzen \emph{drei} Möglichkeiten, denen entsprechend die durch die beiden Schnitte repräsentirten Zahlen \(b\) und \(b'\) einander gleich oder \(b > b'\) oder \(b < b'\) gesetzt werden. Der erste Fall findet, abgesehen von gewissen leicht zu regulirenden Ausnahmen, welche bei dem Rationalsein der zu definirenden Zahlen vorkommen, nur bei völliger Identität der beiden Schnitte statt und hierbei tritt der nicht wegzuleugnende entschiedene Vorzug dieser Definitionsform vor den beiden anderen hervor, \NFolio{M21b}{567}dass jeder Zahl \(b\) nur ein einziger Schnitt entspricht, welchem Umstande aber der grosse Nachtheil gegenübersteht, dass die Zahlen in der Analysis sich \emph{niemals} in der Form von „Schnitten“ darbieten, in welche sie erst mit grosser Kunst und Umständlichkeit gebracht werden müssen.

Nun folgen auch hier die Definitionen für die Summe \(b + b'\) und das Product \(bb'\) auf Grund neuer aus den beiden gegebenen hervorgehenden Schnitte.

Der Nachtheil, der mit der \emph{ersten} und \emph{dritten} Definitionsform verbunden ist, dass nämlich hier dieselben d. h. gleichen Zahlen unendlich oft sich darbieten und somit eine eindeutige Uebersicht über sämmtliche reellen Zahlen nicht unmittelbar erhalten wird, kann mit der grössten Leichtigkeit durch Specialisirung der zu Grunde gelegten Mengen \((a_\nu)\) beseitigt werden, indem man irgend eine der bekannten eindeutigen Systembildungen, wie das Decimalsystem oder die einfache Kettenbruchentwickelung heranzieht.

Ich komme nun zu der \emph{dritten} Definitionsform der reellen Zahlen. Auch hier wird eine unendliche Menge rationaler Zahlen \((a_\nu)\) von der ersten Mächtigkeit zu Grunde gelegt, von ihr jedoch eine andere Beschaffenheit verlangt, wie bei der \Name{Weierstrass}'schen Definitionsform; ich fordre, dass nach Annahme einer beliebig kleinen rationalen Zahl \(\varepsilon\) eine endliche Anzahl von Gliedern der Menge abgeschieden werden kann, so dass die übrig bleibenden paarweise einen Unterschied haben, der seiner absoluten Grösse nach kleiner ist als \(\varepsilon\). Jede derartige Menge \((a_\nu)\), welche auch durch die Forderung:
\[\Lim_{\nu=\infty} (a_{\nu+\mu} - a_\nu) = 0 \quad (\text{bei beliebig gelassenem } \mu)\]
charakterisirt werden kann, nenne ich eine \emph{Fundamentalreihe} und ordne ihr eine durch sie zu definirende Zahl \(b\) zu, für welche man sogar zweckmässig das Zeichen \((a_\nu)\) selbst gebrauchen kann, wie dies von Herrn \Name{Heine}, der in diesen Fragen nach vielen mündlichen Erörterungen sich mir angeschlossen hatte, in Vorschlag gebracht worden ist. (Man vgl. Borchardts J. Bd. 74 pag. 172). Eine solche \emph{Fundamentalreihe} bietet, wie sich streng aus ihrem Begriffe deduciren lässt, drei Fälle dar; entweder es sind ihre Glieder \(a_\nu\) für hinreichend grosse Werthe von \(\nu\) kleiner, ihrem absoluten Betrage nach, als eine beliebig vorgegebene Zahl; oder es sind dieselben von einem gewissen \(\nu\) an grösser als eine bestimmt angebbare positive rationale Zahl \(\varrho\); oder sie sind von einem gewissen \(\nu\) an kleiner als eine bestimmt angebbare negative rationale Grösse \(-\varrho\). In dem ersten Falle sage ich, dass \(b\) gleich Null, im zweiten, dass \(b\) grösser als Null oder positiv, im dritten, dass \(b\) kleiner als Null oder negativ sei.

Nun kommen die Elementaroperationen. Sind \((a_\nu)\) und \((a_\nu')\) zwei \NFolio{M21b}{568}\emph{Fundamentalreihen} durch welche die Zahlen \(b\) und \(b'\) determinirt seien, so zeigt sich, dass auch \((a_\nu \pm a'_\nu)\) und \((a_\nu \cdot a_\nu')\) \emph{Fundamentalreihen} sind, die also drei neue Zahlen bestimmen, welche mir als Definitionen für die Summe und Differenz \(b \pm b'\) und für das Product \(b \cdot b'\) dienen.

Ist zudem \(b\) von Null verschieden, wofür im Vorhergehenden die Definition gegeben ist, so beweist man, dass auch \(\left(\frac{a'_\nu}{a_\nu}\right)\) eine \emph{Fundamentalreihe} ist, deren zugehörige Zahl die Definition für den Quotienten \(\frac{b'}{b}\) liefert.

Die Elementaroperationen zwischen einer durch eine Fundamentalreihe \((a_\nu)\) gegebenen Zahl \(b\) und einer direct gegebenen rationalen Zahl \(a\) sind in den soeben festgesetzten eingeschlossen, indem man \(a_\nu' = a\), \(b' = a\) sein lässt.

Jetzt erst kommen die Definitionen des Gleich-, Grösser- und Kleinerseins zweier Zahlen \(b\) und \(b'\) (von denen \(b'\) auch \(= a\) sein kann) und zwar sagt man, dass \(b = b'\) oder \(b > b'\) oder \(b < b'\) ist, je nachdem \(b - b'\) gleich Null oder grösser oder kleiner als Null ist.

Nach allen diesen Vorbereitungen ergiebt sich als erster \emph{streng beweisbarer} Satz, dass, wenn \(b\) die durch eine Fundamentalreihe \((a_\nu)\) bestimmte Zahl ist, alsdann \(b - a_\nu\) mit wachsendem \(\nu\) dem absoluten Betrage nach kleiner wird als jede denkbare rationale Zahl, oder was dasselbe heisst, dass:
\[\Lim_{\nu=\infty} a_\nu = b.\]
Man achte wohl auf diesen Cardinalpunct, dessen Bedeutung leicht übersehen werden kann: Bei der \emph{dritten} Definitionsform wird nicht etwa die Zahl \(b\) definirt als Grenze der Glieder \(a_\nu\) einer Fundamentalreihe \((a_\nu)\); denn dies würde ein ähnlicher logischer Fehler sein, wie der bei Besprechung der \emph{ersten} Definitionsform hervorgehobene und zwar aus dem Grunde, weil alsdann die Existenz der Grenze \(\Lim_{\nu=\infty} a_\nu\) präsumirt würde; vielmehr verhält sich die Sache umgekehrt so, dass durch unsere vorangegangenen Definitionen der Begriff \(b\) mit solchen Eigenschaften und Beziehungen zu den rationalen Zahlen bedacht worden ist, dass daraus mit logischer Evidenz der Schluss gezogen werden kann: \(\Lim_{\nu=\infty} a_\nu\) existirt und ist gleich \(b\). Man verzeihe mir hier die Ausführlichkeit, welche ich mit der Wahrnehmung motivire, dass an dieser unscheinbaren Kleinigkeit die Meisten vorübergehen und sich alsdann leicht in Zweifel und Widersprüche mit Bezug auf das Irrationale verstricken, von denen sie bei Beobachtung der hier hervorgehobenen Umstände völlig verschont bleiben würden; denn sie würden alsdann klar erkennen, dass die irrationale Zahl vermöge der ihr \emph{durch die Definitionen gegebenen Beschaffenheit} eine ebenso bestimmte Realität in \NFolio{M21b}{569}unserm Geiste hat, wie die rationale, selbst wie die ganze rationale Zahl und dass man sie nicht erst durch einen Grenzprocess zu \emph{gewinnen} braucht, sondern vielmehr im Gegentheil durch ihren \emph{Besitz} von der Thunlichkeit und Evidenz der Grenzprocesse allgemein überzeugt wird\EndN{8}; denn nun erweitert man mit Leichtigkeit den soeben angeführten Satz zu folgendem: Ist \((b_\nu)\) irgend eine Menge rationaler oder irrationaler Zahlen mit der Beschaffenheit, dass \(\Lim_{\nu=\infty} (b_{\nu+\mu} - b_\nu) = 0\), (was auch \(\mu\) sei), so giebt es eine durch eine Fundamentalreihe \((a_\nu)\) bestimmte Zahl \(b\), so dass:
\[\Lim_{\nu=\infty} b_\nu = b\]

Es zeigt sich also, dass \emph{dieselben} Zahlen \(b\), welche auf Grund von Fundamentalreihen \((a_\nu)\) (ich nenne diese Fundamentalreihen von der \emph{ersten} Ordnung) derart definirt sind, dass sie sich als Grenzen der \(a_\nu\) ausweisen, auf mannichfache Weisen auch als Grenzen von Reihen \((b_\nu)\) darstellbar sind, wo jedes der \(b_\nu\) durch eine Fundamentalreihe erster Ordnung \((a_\mu^{(\nu)})\) (mit festem \(\nu\)) definirt ist.

Ich nenne daher eine solche Menge \((b_\nu)\), wenn sie die Beschaffenheit hat, dass \(\Lim_{\nu=\infty} (b_{\nu+\mu} - b_\nu) = 0\) (bei beliebigem \(\mu\)), eine Fundamentalreihe \emph{zweiter} Ordnung.

Ebenso lassen sich Fundamentalreihen \emph{dritter}, \emph{vierter}, \(\cdots\) \(n^{\text{ter}}\) Ordnung, aber auch Fundamentalreihen \(\alpha^{\text{ter}}\) Ordnung bilden, wo \(\alpha\) eine beliebige Zahl der zweiten Zahlenclasse ist.

Alle diese Fundamentalreihen leisten für die Bestimmung einer reellen Zahl \(b\) genau dasselbe, wie die Fundamentalreihen \emph{erster} Ordnung und der Unterschied liegt nur in der complicirteren, ausgebreiteteren Form des Gegebenseins. Nichts destoweniger scheint es mir, wofern man sich auf den Standpunkt der dritten Definitionsform überhaupt stellen will, in hohem Grade angemessen, diesen Unterschied in der bezeichneten Weise zu fixiren, wie ich dies auch am angeführten Orte (Math. Ann. \Go{de-f-M05a-123}{Bd. V, pag. 123}) in ähnlicher Weise schon gethan habe. Ich bediene mich deshalb jetzt der Ausdrucksweise: die Zahlengrösse \(b\) ist durch eine Fundamentalreihe \(n^{\text{ter}}\) resp. \(\alpha^{\text{ter}}\) Ordnung gegeben. Entschliesst man sich hierzu, so erreicht man damit eine ausserordentlich leichtflüssige und zugleich fassliche Sprache, um die Fülle der vielgestaltigen, oft so complicirten Gewebe der Analysis in der allereinfachsten und bezeichnendsten Weise zu beschreiben, womit ein nach meiner Meinung nicht zu unterschätzender Gewinn an Klarheit und Durchsichtigkeit erzielt wird. Ich trete hiermit dem Bedenken entgegen, welches Herr \Name{Dedekind} in der Vorrede seiner Schrift „Stetigkeit und irrationale Zahlen“ hinsichtlich dieser Unterscheidungen ausgesprochen hat; es lag mir nicht entfernt im Sinne, durch die Fundamentalreihen \NFolio{M21b}{570}zweiter, dritter Ordnung etc. \emph{neue} Zahlen einzuführen, die nicht schon durch die Fundamentalreihen erster Ordnung bestimmbar wären, sondern ich hatte nur die begrifflich verschiedene Form des Gegebenseins im Auge; es geht dies aus einzelnen Stellen meiner Arbeit selbst deutlich hervor.

Auf einen merkwürdigen Umstand möchte ich hierbei aufmerksam machen, dass nämlich in diesen von mir durch Zahlen der ersten und zweiten Zahlenclasse unterschiedenen Ordnungen von Fundamentalreihen, alle überhaupt denkbaren in der Analysis bereits gefundenen oder noch ungefundenen Formen mit dem üblichen Reihencharakter durchaus erschöpft sind, in dem Sinne, dass es Fundamentalreihen deren Ordnungszahl etwa durch eine Zahl der dritten Zahlenclasse bezeichnet werden möchte, gar nicht giebt, wie ich bei anderer Gelegenheit streng beweisen werde.

Ich will nun in Kürze versuchen, die Zweckmässigkeit der \emph{dritten} Definitionsform zu erklären.

Zur Bezeichnung dafür, dass eine Zahl \(b\) auf Grund einer Fundamentalreihe \((e_\nu)\) irgend welcher Ordnung \(n\) oder \(\alpha\) gegeben ist, bediene ich mich der Formeln:
\[b \sim (e_\nu) \text{ oder } (e_\nu) \sim b.\]

Liegt beispielsweise eine convergente Reihe mit dem allgemeinen Gliede \(c_\nu\) vor, so ist die nothwendige und hinreichende Bedingung für die Convergenz bekanntlich diese, dass: \(\lim_{\nu=\infty} (c_{\nu+1} + \cdots + c_{\nu+\mu}) = 0\) (wo \(\mu\) beliebig).

Man definirt daher die Summe der Reihe durch die Formel:
\[\sum_{n=0}^{\infty} c_n \sim \left( \sum_{n=0}^{\nu} c_n \right).\]
Sind z. B. alle \(c_n\) definirt auf Grund von Fundamentalreihen \(k^{\text{ter}}\) Ordnung, so gilt ein gleiches von \(\sum_{n=0}^{\nu} c_n\) und es tritt uns hier die Summe \(\sum_{n=0}^{\infty} c_n\) als definirt durch eine Fundamentalreihe \((k+1)^{\text{ter}}\) Ordnung entgegen.

Soll beispielsweise der gedankliche Inhalt des Satzes \(\sin \left( \frac{\pi}{2} \right) = 1\) beschrieben werden, so kann man sich etwa \(\frac{\pi}{2}\) und dessen Potenzen gegeben denken durch die Formeln:
\[\frac{\pi}{2} \sim (a_\nu), \quad \left( \frac{\pi}{2} \right)^{2m+1} \sim (a_\nu^{2m+1}),\] \NFolio{M21b}{571}wo zur Abkürzung gesetzt ist:
\[2 \sum_{n=0}^{\nu} \frac{(-1)^n}{2n+1} = a_\nu.\]
Ferner wird sein:
\[\sin \left( \frac{\pi}{2} \right) \sim \left( \sum_{m=0}^{\mu} (-1)^m \frac{\left( \frac{\pi}{2} \right)^{2m+1}}{(2m+1)!} \right),\]
d. h. \(\sin \left( \frac{\pi}{2} \right)\) ist auf Grund einer Fundamentalreihe zweiter Ordnung definirt, und durch jenen Satz wird also das Gleichsein der rationalen Zahl \(1\) und einer auf Grund einer Fundamentalreihe zweiter Ordnung gegebenen Zahl \(\sin \left( \frac{\pi}{2} \right)\) ausgedrückt.

In ähnlicher Weise lässt sich der gedankliche Inhalt complicirterer Formeln, wie beispielsweise derjenigen aus der Theorie der Thetafunctionen präcis und verhältnissmässig einfach beschreiben, --- während die Zurückführung unendlicher Reihen auf solche, die aus lauter rationalen Gliedern, zumal mit stets gleichem Vorzeichen, gebildet sind und unbedingt convergiren, meistens mit der grössten Umständlichkeit verbunden ist, die hier bei der \emph{dritten} Definitionsform im Gegensatze zur \emph{ersten} gänzlich vermieden wird und offenbar auch vermieden werden kann, so lange es sich nicht um eine numerische näherungsweise Bestimmung von Reihensummen mittelst rationaler Zahlen, sondern allein um unbedingt scharfe Definitionen derselben sich \Sic{c124}handelt. Die \emph{erste} Definitionsform scheint mir allerdings nicht so leicht brauchbar zu sein, wenn es sich um die präcise Definition der Summen von Reihen handelt, die nicht unbedingt convergiren, bei denen vielmehr die Anordnung ihrer sowohl positiven wie negativen Glieder eine bestimmt vorgezeichnete ist. Doch selbst bei Reihen mit unbedingter Convergenz wird die Herstellung der Summe, wenn auch letztere unabhängig von der Anordnung ist, nur bei einer bestimmten Anordnung wirklich ausführbar sein; man ist daher auch in solchen Fällen versucht, der \emph{dritten} Definitionsform den Vorzug vor der ersten zu geben. Endlich scheint mir für die \emph{dritte} Definitionsform ihre Verallgemeinerungsfähigkeit auf \emph{überendliche} Zahlen zu sprechen, während eine solche Ausbildung der \emph{ersten} Definitionsform ganz \emph{unmöglich} ist; dieser Unterschied liegt einfach daran, dass bei den überendlichen Zahlen das commutative Gesetz schon bei der Addition im Allgemeinen ungültig ist; die erste Definitionsform ist aber mit diesem Gesetze \emph{untrennbar verknüpft}, sie steht und fällt mit demselben. Doch bei allen Zahlenarten, wo das commutative Additiongesetz\Sic{c123} gültig ist, erweist sich die \emph{erste} Definitionsform, abgesehen von den bezeichneten Puncten, als ganz vortrefflich.

\NFolio{M21b}{572}\Head{\SecMark{M21b-s10}{§ 10}§ 10.}
Der Begriff des „Continuums“ hat in der Entwickelung der Wissenschaften überall nicht nur eine bedeutende Rolle gespielt, sondern auch stets die grössten Meinungsverschiedenheiten und sogar heftige Streitigkeiten hervorgerufen. Dies liegt vielleicht daran, dass die ihm zu Grunde liegende Idee in ihrer Erscheinung bei den Dissentirenden einen verschiedenen Inhalt aus dem Grunde angenommen hat, weil ihnen die genaue und vollständige Definition des Begriffs nicht überliefert worden war; vielleicht aber auch, und dies ist mir das Wahrscheinlichste, ist die Idee des Continuums schon von denjenigen Griechen, welche sie zuerst gefasst haben mögen, nicht mit der Klarheit und Vollständigkeit gedacht worden, welche erforderlich gewesen wäre, um die Möglichkeit verschiedener Auffassungen seitens der Nachfolger auszuschliessen. So sehen wir, dass \Name{Leukipp}, \Name{Demokrit} und \Name{Aristoteles} das Continuum als ein Compositum betrachten, welches ex partibus sine fine divisibilibus besteht, dagegen \Name{Epikur} und \Name{Lucretius} dasselbe aus ihren Atomen, als endlichen Dingen zusammensetzen, woraus nachmals ein grosser Streit unter den Philosophen entstanden ist, von denen einige dem \Name{Aristoteles}, andere dem \Name{Epikur} gefolgt sind; andere wieder statuirten, um diesem Streit fern zu bleiben, mit \Name{Thomas von Aquino},\EndN{9} dass das Continuum weder aus unendlich vielen, noch aus einer endlichen Anzahl von Theilen, sondern aus \emph{gar keinen} Theilen bestehe; diese letztere Meinung scheint mir weniger eine Sacherklärung als das stillschweigende Bekenntniss zu enthalten, dass man der Sache nicht auf den Grund gekommen ist und es vorzieht, ihr vornehm aus dem Wege zu gehen. Hier sehen wir den \emph{mittelalterlich-scholastischen Ursprung} einer Ansicht, die wir noch heutigen Tages vertreten finden, wonach das Continuum ein unzerlegbarer Begriff oder auch, wie andere sich ausdrücken, eine reine aprioristische Anschauung sei, die kaum einer Bestimmung durch Begriffe zugänglich wäre; jeder arithmetische \emph{Determinationsversuch} dieses \emph{Mysteriums} wird als ein unerlaubter Eingriff angesehen und mit gehörigem Nachdruck zurückgewiesen; schüchterne Naturen empfangen dabei den Eindruck, als ob es sich bei dem „Continuum“ nicht um einen \emph{mathematisch-logischen Begriff} sondern viel eher um ein \emph{religiöses Dogma} handle.

Mir liegt es sehr fern, diese Streitfragen wieder heraufzubeschwören, auch würde mir zu einer genaueren Besprechung derselben in diesem engen Rahmen der Raum fehlen; ich sehe mich nur verpflichtet, den Begriff des Continuums, so logisch-nüchtern wie ich ihn auffassen muss und in der Mannichfaltigkeitslehre ihn brauche, hier möglichst kurz und auch nur mit Rücksicht auf die \emph{mathematische} Mengenlehre zu entwickeln. Diese Bearbeitung ist mir aus dem Grunde nicht leicht \NFolio{M21b}{573}geworden, weil unter den Mathematikern, auf deren Autorität ich mich gern berufe, kein Einziger sich mit dem Continuum in dem Sinne genauer beschäftiget hat, wie ich es hier nöthig habe.

Man hat zwar unter Zugrundelegung einer oder mehrerer reellen oder complexen continuirlichen Grössen (oder, wie ich glaube richtiger mich auszudrücken, continuirlicher Grössenmengen) den Begriff eines von ihnen ein- oder mehrdeutig abhängigen Continuums, d. h. den stetigen Functionsbegriff nach den verschiedensten Richtungen aufs Beste ausgebildet und es ist auf diese Weise die Theorie der sogenannten \emph{analytischen} Functionen, wie auch der allgemeineren Functionen mit ihren höchst merkwürdigen Erscheinungen (wie Nichtdifferentiirbarkeit und Aehnliches) entstanden; aber das \emph{unabhängige} Continuum selbst ist von den mathematischen Autoren nur in jener einfachsten Erscheinungsform vorausgesetzt und keiner eingehenderen Betrachtung unterworfen worden.

Zunächst habe ich zu erklären, dass meiner Meinung nach die Heranziehung des \emph{Zeitbegriffs} oder der \emph{Zeitanschauung} bei Erörterung des viel ursprünglicheren und allgemeineren Begriffs des Continuums nicht in der Ordnung ist; die \emph{Zeit} ist meines Erachtens eine Vorstellung, die zu ihrer deutlichen Erklärung den von ihr unabhängigen Continuitätsbegriff zur Voraussetzung hat und sogar mit Zuhülfenahme desselben weder objectiv als eine Substanz, noch subjectiv als eine nothwendige apriorische Anschauungsform aufgefasst werden kann, sondern nichts Anderes als ein \emph{Hülfs- und Beziehungsbegriff} ist, durch welchen die Relation zwischen verschiedenen in der Natur vorkommenden und von uns wahrgenommenen Bewegungen festgestellt wird. So etwas wie \emph{objective} oder \emph{absolute Zeit} kommt in der Natur nirgends vor und es kann daher auch nicht die \emph{Zeit} als Maass der \emph{Bewegung}, viel eher könnte diese als Maass der \emph{Zeit} angesehen werden, wenn nicht dem Letzteren entgegenstünde, dass die \emph{Zeit} selbst in der bescheidenen Rolle einer \emph{subjectiv nothwendigen apriorischen} Anschauungsform es zu keinem erspriesslichen, unangefochtenen Gedeihen hat bringen können, obgleich ihr seit \Name{Kant} die Zeit dazu nicht gefehlt haben würde.

Ebenso ist es meine Ueberzeugung, dass man mit der sogenannten \emph{Anschauungsform} des \emph{Raumes} gar nichts anfangen kann, um Aufschluss über das \emph{Continuum} zu gewinnen, da auch der \emph{Raum} und die in ihm gedachten Gebilde nur mit Hülfe eines begrifflich bereits fertigen Continuums denjenigen Gehalt erlangen, mit welchem sie Gegenstand nicht blos ästhetischer Betrachtungen oder philosophischen Scharfsinnes oder ungenauer Vergleiche, sondern nüchtern-exacter mathematischer Untersuchungen werden können.

Somit bleibt mir nichts Anderes übrig, als mit Hülfe der in \Go{de-M21b-s9}{§ 9} \NFolio{M21b}{574}definirten reellen Zahlbegriffe einen möglichst allgemeinen rein arithmetischen Begriff eines Punctcontinuums zu versuchen. Als Grundlage dient mir hierbei, wie dies nicht anders sein kann, der \(n\)-dimensionale ebene \emph{arithmetische} Raum \(G_n\), d. h. der Inbegriff aller Werthsysteme:
\[(x_1 | x_2 | \cdots | x_n),\]
in welchen jedes \(x\) unabhängig von den anderen \emph{alle reellen} Zahlenwerthe von \(-\infty\) bis \(+\infty\) erhalten kann. Jedes besondere derartige Werthsystem nenne ich einen \emph{arithmetischen} Punct von \(G_n\). Die Entfernung zweier solcher Puncte wird durch den Ausdruck:
\[+\sqrt{(x_1' - x_1)^2 + (x_2' - x_2)^2 + \cdots + (x_n' - x_n)^2}\]
definirt und unter einer \emph{arithmetischen} in \(G_n\) enthaltenen Punctmenge \(P\) jeder gesetzmässig gegebene Inbegriff von Puncten des Raumes \(G_n\) verstanden. Die Untersuchung läuft also darauf hinaus, eine scharfe und zugleich möglichst allgemeine Definition dafür aufzustellen, \emph{wann \(P\) ein Continuum zu nennen ist.}

Ich habe in Borchardts J. \Go{de-f-C84-242}{Bd. 84, pag. 242} bewiesen, dass alle Räume \(G_n\), wie gross auch die sogenannte Dimensionenanzahl \(n\) sei, \emph{gleiche} Mächtigkeit haben und folglich \emph{ebenso mächtig} sind wie das Linearcontinuum, wie also etwa der Inbegriff aller reellen Zahlen des Intervalles \((0\cdots 1)\). Es reducirt sich daher die Untersuchung und Feststellung der Mächtigkeit von \(G_n\) auf dieselbe Frage, specialisirt auf das Intervall \((0\cdots 1)\) und ich hoffe, sie schon bald durch einen strengen Beweis dahin beantworten zu können, dass die gesuchte Mächtigkeit keine andere ist als diejenige unserer zweiten Zahlenclasse (II). Hieraus wird folgen, dass sämmtliche unendliche Punktmengen \(P\) entweder die Mächtigkeit der ersten Zahlenclasse (I) oder die Mächtigkeit der zweiten Zahlenclasse (II) haben. Es wird sich auch noch die weitere Consequenz daraus ziehen lassen, dass der Inbegriff aller Functionen von einer oder mehreren Veränderlichen, welche durch eine vorgegebene unendliche Reihenform, gleichviel welche, darstellbar sind, \emph{auch nur} die Mächtigkeit der zweiten Zahlenclasse (II) besitzt und daher \emph{durch} Zahlen der dritten Zahlenclasse (III) \emph{abzählbar} ist.\EndN{10} Dieser Satz wird sich also beispielsweise auf den Inbegriff aller „analytischen“, d. h. durch Fortsetzung convergenter Potenzreihen hervorgehender Functionen von einer oder mehreren Veränderlichen oder auf die Menge aller Functionen einer oder mehrerer reellen Veränderlichen beziehen, die durch trigonometrische Reihen darstellbar sind.

Um nun dem allgemeinen Begriff eines innerhalb \(G_n\) gelegenen Continuums näher zu kommen, erinnere ich an den Begriff der Ableitung \(P^{(1)}\) einer beliebig gegebenen Punktmenge \(P\), wie er zuerst in der Arbeit: Math. Ann. Bd. V, dann in Bd. XV, XVII, XX und XXI \NFolio{M21b}{575}sich entwickelt und zum Begriff einer Ableitung \(P^{(\gamma)}\) erweitert findet, wo \(\gamma\) irgend eine ganze Zahl einer der Zahlclassen (I), (II), (III) etc. sein kann.

Es lassen sich nun die Punktmengen \(P\) auch nach der Mächtigkeit ihrer ersten Ableitung \(P^{(1)}\) in zwei Classen eintheilen. Hat \(P^{(1)}\) die Mächtigkeit von (I), so zeigt sich, wie ich in \Go{de-M21b-s3}{§ 3} dieser Schrift schon gesagt habe, dass es eine erste ganze Zahl \(\alpha\) der \emph{ersten} oder \emph{zweiten} Zahlenclasse (II) giebt, für welche \(P^{(\alpha)}\) verschwindet. Hat aber \(P^{(1)}\) die Mächtigkeit der zweiten Zahlenclasse (II), so lässt sich \(P^{(1)}\) stets und zwar nur auf \Sic{c125}einzige Weise in zwei Mengen \(R\) und \(S\) zerlegen, so dass:
\[P^{(1)} \equiv R + S,\]
wo \(R\) und \(S\) eine äusserst verschiedene Beschaffenheit haben:

\(R\) ist so beschaffen, dass sie durch den wiederholten Ableitungsprocess einer fortwährenden Reduction bis zur Annihilation fähig ist, so dass es immer eine erste ganze Zahl \(\gamma\) der Zahlenclassen (I) oder (II) giebt, für welche:
\[R^{(\gamma)} \equiv 0;\]
solche Punktmengen \(R\) nenne ich \emph{reductibel.}

\(S\) dagegen ist so beschaffen, dass bei dieser Punktmenge der Ableitungsprocess gar keine Aenderung hervorbringt, indem:
\[S \equiv S^{(1)}\]
und folglich auch:
\[S \equiv S^{(\gamma)}\]
ist; derartige Mengen \(S\) nenne ich \emph{perfecte} Punktmengen. Wir können daher sagen: ist \(P^{(1)}\) von der Mächtigkeit der zweiten Zahlenclasse (II), so zerfällt \(P^{(1)}\) in eine bestimmte \emph{reductible} und eine bestimmte \emph{perfecte} Punktmenge.

Obgleich diese beiden Prädicate „reductibel“ und „perfect“ in einer und derselben Punktmenge nicht vereinbar sind, so ist doch andrerseits irreductibel nicht soviel wie perfect und ebensowenig imperfect genau dasselbe wie reductibel, wie man bei einiger Aufmerksamkeit leicht sieht.

Die \emph{perfecten} Punktmengen \(S\) sind keineswegs immer in ihrem Innern das, was ich in meinen vorhin genannten Arbeiten „überall-dicht“ genannt habe\EndN{11}; deshalb eignen sie sich auch noch nicht allein zur vollständigen Definition eines Punktcontinuums, wenn man auch sofort zugeben muss, dass letzteres stets eine \emph{perfecte} Menge sein muss.

Es ist vielmehr noch ein Begriff erforderlich, um im Verein mit dem vorhergehenden das Continuum zu definiren, nämlich der Begriff einer \emph{zusammenhängenden} Punktmenge \(T\).

Wir nennen \(T\) eine \emph{zusammenhängende} Punktmenge, wenn für je zwei Punkte \(t\) und \(t'\) derselben, bei vorgegebener beliebig kleiner \NFolio{M21b}{576}Zahl \(\varepsilon\) immer eine \emph{endliche} Anzahl Punkte \(t_1, t_2, \cdots t_\nu\) von \(T\) auf mehrfache Art vorhanden sind, so dass die Entfernungen \(\overline{tt_1},\penalty300  \overline{t_1t_2},\penalty300  \overline{t_2t_3},\penalty300  \cdots \overline{t_\nu t'}\) sämmtlich kleiner sind als \(\varepsilon\).

Alle uns bekannten geometrischen Punktcontinua fallen nun auch, wie leicht zu sehen, unter diesen Begriff der \emph{zusammenhängenden} Punktmenge; ich glaube aber nun auch in diesen \emph{beiden} Prädicaten „perfect“ und „zusammenhängend“ die nothwendigen und \emph{hinreichenden} Merkmale eines Punktcontinuums zu erkennen und definire daher ein Punktcontinuum innerhalb \(G_n\) als eine \emph{perfect-zusammenhängende Menge.}\EndN{12} Hier sind „perfect“ und „zusammenhängend“ nicht blosse Worte, sondern durch die vorangegangenen Definitionen aufs schärfste begrifflich charakterisirte, ganz allgemeine Prädicate des \emph{Continuums.}

Die \Name{Bolzano}sche Definition des Continuums (Paradoxien § 38) ist gewiss nicht richtig; sie drückt einseitig bloss \emph{eine} Eigenschaft des Continuums aus, die aber auch erfüllt ist bei Mengen, welche aus \(G_n\) dadurch hervorgehen, dass man sich von \(G_n\) irgend eine „isolirte“ Punktmenge (man vgl. Math. Ann. \Go{de-f-M21a-51}{Bd. XXI, pag. 51}) entfernt denkt; desgleichen ist sie erfüllt bei Mengen, welche aus mehreren getrennten Continuis bestehen; offenbar liegt in solchen Fällen kein Continuum vor, obgleich nach \Name{Bolzano} dies der Fall wäre: Wir sehen also hier einen Verstoss gegen den Satz: „ad essentiam alicujus rei pertinet id, quo dato res necessario ponitur et quo sublato res necessario tollitur; vel id, sine quo res, et vice versa quod sine re nec esse nec concipi potest.“

Ebenso scheint mir aber auch in der Schrift des Herrn \Name{Dedekind} (Stetigkeit und irrationale Zahlen) nur eine \emph{andere} Eigenschaft des Continuums einseitig hervorgehoben zu sein, diejenige nämlich, welche es mit \emph{allen „perfecten“} Mengen gemeinsam hat.

\Head{\SecMark{M21b-s11}{§ 11}§ 11.}
Es soll nun gezeigt werden, wie man zu den Definitionen der neuen Zahlen geführt wird und auf welche Weise sich die natürlichen Abschnitte in der absolut-unendlichen realen ganzen Zahlenfolge, welche ich \emph{Zahlenclassen} nenne, ergeben. An diese Auseinandersetzung will ich alsdann nur noch die obersten Sätze über die \emph{zweite} Zahlenclasse und ihr Verhältniss zur ersten hinzufügen. Die Reihe (I) der positiven realen ganzen Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  \nu,\penalty300  \cdots\) hat ihren Entstehungsgrund in der wiederholten Setzung und Vereinigung von zu Grunde gelegten als gleich angesehenen Einheiten; die Zahl \(\nu\) ist der Ausdruck sowohl für eine bestimmte endliche Anzahl solcher auf einander folgenden Setzungen, wie auch für die Vereinigung der gesetzten Einheiten zu einem Ganzen. Es beruht somit die Bildung der endlichen ganzen realen Zahlen auf dem Princip der Hinzufügung einer Einheit zu einer vorhandenen schon gebildeten Zahl; ich nenne dieses Moment, welches, \NFolio{M21b}{577}wie wir gleich sehen werden, auch bei der Erzeugung der höheren ganzen Zahlen eine wesentliche Rolle spielt\Sic{c126} das \emph{erste Erzeugungsprincip.} Die Anzahl der so zu bildenden Zahlen \(\nu\) der Classe (I) ist unendlich und es giebt unter ihnen keine grösste. So widerspruchsvoll es daher wäre, von einer grössten Zahl der Classe (I) zu reden, hat es doch andrerseits nichts Anstössiges, sich eine \emph{neue} Zahl, wir wollen sie \(\omega\) nennen\Fn{Das Zeichen \(\infty\), welches ich in Nr. 2 dieses Aufsatzes (\Go{de-f-M17-357}{Bd. XVII, pag. 357}) gebraucht habe, ersetze ich von nun an durch \(\omega\), weil das Zeichen \(\infty\) schon vielfach zur Bezeichnung von unbestimmten Unendlichkeiten verwandt wird.}, zu denken, welche der Ausdruck dafür sein soll, dass der ganze Inbegriff (I) in seiner natürlichen Succession dem Gesetze nach gegeben sei. (Aehnlich wie \(\nu\) ein Ausdruck dafür ist, dass eine gewisse endliche Anzahl von Einheiten zu einem Ganzen vereiniget wird.) Es ist sogar erlaubt, sich die neugeschaffene Zahl \(\omega\) als \emph{Grenze} zu denken, welcher die Zahlen \(\nu\) zustreben, wenn darunter nichts Anderes verstanden wird, als dass \(\omega\) die \emph{erste} ganze Zahl sein soll, welche auf alle Zahlen \(\nu\) folgt, d. h. grösser zu nennen ist, als jede der Zahlen \(\nu\). Indem man auf die Setzung der Zahl \(\omega\) weitere Setzungen der Einheit folgen lässt, erhält man mit Hülfe des \emph{ersten} Erzeugungsprincips die weiteren Zahlen
\[\omega+1, \omega+2, \cdots, \omega+\nu, \cdots;\]
da man hierbei wieder zu keiner grössten Zahl kommt, so denkt man sich eine neue, die man \(2\omega\) nennen kann und welche die erste auf alle bisherigen Zahlen \(\nu\) und \(\omega+\nu\) folgende sein soll; wendet man auf die Zahl \(2\omega\) das \emph{erste} Erzeugungsprincip wiederholt an, so kommt man zu der Fortsetzung:
\[2\omega+1, 2\omega+2, \cdots 2\omega+\nu, \cdots\]
der bisherigen Zahlen.

Die logische Function, welche uns die beiden Zahlen \(\omega\) und \(2\omega\) geliefert hat, ist offenbar verschieden von dem \emph{ersten} Erzeugungsprincip, ich nenne sie das \emph{zweite Erzeugungsprincip} ganzer realer Zahlen und definire dasselbe näher dahin, dass --- wenn irgend eine bestimmte Succession definirter ganzer realer Zahlen vorliegt, von denen keine grösste existirt, auf Grund dieses zweiten Erzeugungsprincips eine neue Zahl geschaffen wird, welche als \emph{Grenze} jener Zahlen gedacht, d. h. als die ihnen allen nächst grössere Zahl definirt wird.

Durch combinirte Anwendung beider Erzeugungsprincipien erhält man daher successive die folgenden Fortsetzungen unserer bisher gewonnenen Zahlen:
\[\begin{gathered} 3\omega, 3\omega+1, \cdots, 3\omega+\nu, \cdots \\ \cdots \\ \mu\omega, \mu\omega+1, \cdots, \mu\omega+\nu, \cdots \\ \cdots \end{gathered}\]

\NFolio{M21b}{578}Doch wird auch hierdurch kein Abschluss erzielt, weil von den Zahlen \(\mu\omega+\nu\) gleichfalls keine die grösste ist.

Das zweite Erzeugungsprincip veranlasst uns daher zur Einführung einer auf alle Zahlen \(\mu\omega+\nu\) nächstfolgenden, die \(\omega^2\) genannt werden kann, an diese schliessen sich in bestimmter Succession Zahlen:
\[\lambda\omega^2+\mu\omega+\nu,\]
und man kommt dann unter Befolgung der beiden Erzeugungsprincipien offenbar zu Zahlen von folgender Form:
\[\nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}\cdots+\nu_{\mu-1}\omega+\nu_\mu;\text{\Sic{c127}}\]
doch treibt uns alsdann das zweite Erzeugungsprincip zum Setzen einer neuen Zahl, welche die diesen Zahlen allen nächst grössere sein soll und passend mit:
\[\omega^{\omega}\]
bezeichnet wird.

Die Bildung neuer Zahlen hat, wie man sieht, kein Ende; unter Befolgung der \emph{beiden} Erzeugungsprincipe erhält man immer wieder neue Zahlen und Zahlenreihen, die eine völlig bestimmte Succession haben.

Es wird daher zunächst der \emph{Anschein} erweckt, als ob wir uns bei dieser Bildungsweise neuer ganzer bestimmt-unendlicher Zahlen ins \emph{Grenzenlose} hin verlieren müssten, und dass wir ausser Stande seien, diesem endlosen Process einen \emph{gewissen vorläufigen} Abschluss zu geben, um dadurch eine ähnliche Beschränkung zu gewinnen, wie sie in Bezug auf die ältere Zahlenclasse (I) in gewissem Sinne thatsächlich vorhanden war; dort wurde nur von dem \emph{ersten} Erzeugungsprincip Gebrauch gemacht und somit ein Heraustreten aus der Reihe (I) unmöglich. Das \emph{zweite} Erzeugungsprincip musste aber nicht nur über das bisherige Zahlengebiet hinausführen, sondern erweist sich allerdings als ein Mittel, welches im Verein mit dem \emph{ersten} Erzeugungsprincip die Befähigung giebt, \emph{jede Schranke} in der Begriffsbildung der realen ganzen Zahlen zu \emph{durchbrechen.}

Bemerken wir nun aber, dass alle bisher erhaltenen Zahlen und die zunächst auf sie folgenden eine gewisse Bedingung erfüllen, so erweist sich diese Bedingung, \emph{wenn sie als Forderung an alle zunächst zu bildenden Zahlen gestellt wird}, als ein neues, zu jenen beiden hinzutretendes \emph{drittes} Princip, welches von mir \emph{Hemmungs- oder Beschränkungsprincip} genannt wird und das, wie ich zeigen werde, bewirkt, dass die mit seiner Hinzuziehung definirte zweite Zahlenclasse (II) nicht nur eine höhere Mächtigkeit erhält als (I), sondern sogar genau die \emph{nächst höhere}, also \emph{zweite Mächtigkeit.}

Die erwähnte Bedingung, welche jede der bisher definirten unendlichen Zahlen \(\alpha\), wie man sich sofort überzeugt, erfüllt, ist --- dass \NFolio{M21b}{579}die Menge der dieser Zahl in der Zahlenfolge vorausgegangenen Zahlen von der Mächtigkeit der ersten Zahlenclasse (I) ist. Nehmen wir z. B. die Zahl \(\omega^{\omega}\), so sind die ihr vorausgehenden in der Formel enthalten:
\[\nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_{\mu-1}\omega+\nu_\mu,\]
worin \(\mu,\penalty300  \nu_0,\penalty300  \nu_1,\penalty300  \cdots \nu_\mu\) alle endlichen, positiven, ganzen Zahlenwerthe mit Einschluss der Null und mit Ausschluss der Verbindung: \(\nu_0=\nu_1=\cdots=\nu_\mu=0\) anzunehmen haben.

Wie bekannt, lässt sich diese Menge in die Form einer einfach unendlichen Reihe bringen und hat also die Mächtigkeit von (I).

Da ferner eine jede Folge von Mengen, von denen jegliche die \emph{erste} Mächtigkeit hat, wenn jene Folge selbst von der \emph{ersten} Mächtigkeit ist, immer wieder eine Menge ergiebt, welche die Mächtigkeit von (I) hat, so ist klar, dass bei Fortsetzung unserer Zahlenfolge man \emph{wirklich zunächst immer wieder nur solche Zahlen} erhält, bei denen jene Bedingung \emph{thatsächlich} erfüllt ist.

Wir definiren daher die zweite Zahlenclasse (II) als \emph{den Inbegriff aller mit Hülfe der beiden Erzeugungsprincipe bildbaren, in bestimmter Succession fortschreitenden Zahlen \(\alpha\):}
\[\omega, \omega+1, \cdots, \nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_{\mu-1}\omega+\nu_\mu, \cdots, \omega^{\omega}, \cdots, \alpha\cdots\]
\emph{welche der Bedingung unterworfen sind, dass alle der Zahl \(\alpha\) voraufgehenden Zahlen, von \(1\) an, eine Menge von der Mächtigkeit der Zahlenclasse} (I) \emph{bilden.}

\Head{\SecMark{M21b-s12}{§ 12}§ 12.}
Das erste, was wir nun zu zeigen haben, ist der Satz, \emph{dass die neue Zahlenclasse} (II) \emph{eine Mächtigkeit hat, welche von derjenigen der ersten Zahlenclasse} (I) \emph{verschieden ist.}

Dieser Satz ergiebt sich aus dem folgenden Satze:

„Ist \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_\nu,\penalty300  \cdots\) \emph{irgend} eine die erste Mächtigkeit habende Menge von verschiedenen Zahlen der \emph{zweiten} Zahlenclasse (so dass wir befugt sind sie in jener einfachen Reihenform \((\alpha_\nu)\) anzunehmen), so ist entweder eine von ihnen die grösste, sie sei \(\gamma\), oder wenn dies nicht der Fall ist, so giebt es eine nicht unter den Zahlen \(\alpha_\nu\) vorkommende bestimmte Zahl \(\beta\) der zweiten Zahlenclasse (II), so dass \(\beta\) grösser ist als alle \(\alpha_\nu\), dass dagegen jede ganze Zahl \(\beta' < \beta\) von gewissen Zahlen der Reihe \((\alpha_\nu)\) in der Grösse übertroffen wird; die Zahlen \(\gamma\) resp. \(\beta\) können füglich die obere Grenze der Menge \((\alpha_\nu)\) genannt werden.“

Der Beweis dieses Satzes ist einfach folgender: sei \(\alpha_{\varkappa_2}\) in der Reihe \((\alpha_\nu)\) die zuerst vorkommende Zahl, welche grösser ist als \(\alpha_1\), \(\alpha_{\varkappa_3}\) die zuerst vorkommende, welche grösser als \(\alpha_{\varkappa_2}\) ist u. s. f.

\NFolio{M21b}{580}Man hat alsdann:
\[\begin{gathered} 1 < \varkappa_2 < \varkappa_3 < \varkappa_4 < \cdots \\ \alpha_1 < \alpha_{\varkappa_2} < \alpha_{\varkappa_3} < \alpha_{\varkappa_4} < \cdots \end{gathered}\]
und
\[\alpha_\nu < \alpha_{\varkappa_\lambda},\]
sobald
\[\nu < \varkappa_\lambda.\]

Hier kann es nun vorkommen, dass von einer gewissen Zahl \(\alpha_{\varkappa_\varrho}\) an alle in der Reihe \((\alpha_\nu)\) auf sie folgenden kleiner sind als sie; dann ist sie offenbar die grösste von allen und wir haben: \(\gamma = \alpha_{\varkappa_\varrho}\). Andernfalls denke man sich die Menge aller ganzen Zahlen von \(1\) an, die kleiner sind als \(\alpha_1\), füge zu dieser Menge zunächst die Menge aller ganzen Zahlen, welche \(\geqq \alpha_1\) und \(< \alpha_{\varkappa_2}\), alsdann die Menge aller Zahlen, welche \(\geqq \alpha_{\varkappa_2}\) und \(< \alpha_{\varkappa_3}\) u. s. f., so erhält man einen bestimmten Theil succedirender Zahlen unserer ersten beiden Zahlclassen und zwar ist diese Zahlenmenge offenbar von der \emph{ersten} Mächtigkeit und es existirt daher (der Definition von (II) zufolge) eine bestimmte Zahl \(\beta\) des Inbegriffes (II), welche die jenen Zahlen nächst grössere ist. Es ist also \(\beta > \alpha_{\varkappa_\lambda}\) und daher auch: \(\beta > \alpha_\nu\), weil \(\varkappa_\lambda\) immer so gross angenommen werden kann, dass es grösser wird als ein vorgegebenes \(\nu\) und weil alsdann: \(\alpha_\nu < \alpha_{\varkappa_\lambda}\).

Andrerseits sieht man leicht, dass jede Zahl \(\beta' < \beta\) von gewissen Zahlen \(\alpha_{k_\nu}\)\Sic{c128} der Grösse nach übertroffen wird; womit nun alle Theile des Satzes bewiesen sind.

Hieraus folgt nun der Satz, dass die Gesammtheit aller Zahlen der zweiten Zahlenclasse (II) nicht die Mächtigkeit von (I) hat; denn sonst würden wir uns den ganzen Inbegriff (II) in Form einer einfachen Reihe:
\[\alpha_1, \alpha_2, \cdots, \alpha_\nu, \cdots\]
denken können, die nach dem soeben bewiesenen Satze entweder ein grösstes Glied \(\gamma\) haben oder von einer gewissen Zahl \(\beta\) aus (II) hinsichtlich der Grösse aller ihrer Glieder \(\alpha_\nu\) übertroffen werden würde; im ersten Falle würde die zur Classe (II) gehörige Zahl \(\gamma+1\), im zweiten Falle die Zahl \(\beta\) einerseits zur Classe (II) gehörig sein, andrerseits nicht in der Reihe \((\alpha_\nu)\) vorkommen, was bei der vorausgesetzten Identität der Mengen (II) und \((\alpha_\nu)\) ein Widerspruch ist; folglich hat die Zahlenclasse (II) eine andere Mächtigkeit als die Zahlenclasse (I).

Dass von den beiden Mächtigkeiten der Zahlenclassen (I) und (II) wirklich die zweite die auf die erste \emph{nächst folgende} ist, d. h. dass zwischen beiden Mächtigkeiten keine anderen existiren, geht mit Bestimmtheit aus einem Satze hervor, den ich sogleich angeben und beweisen will.

\NFolio{M21b}{581}Werfen wir jedoch vorher einen Blick rückwärts und vergegenwärtigen uns die Mittel, welche sowohl zu einer Erweiterung des realen ganzen Zahlbegriffs, wie auch zu einer neuen von der ersten verschiedenen Mächtigkeit wohldefinirter Mengen geführt haben, so waren es drei hervorspringende, von einander zu unterscheidende logische Momente, die zur Wirksamkeit kamen. Es sind die \emph{beiden} oben definirten \emph{Erzeugungsprincipe} und ein zu diesen hinzukommendes \emph{Hemmungs-} oder \emph{Beschränkungsprincip}, welches in der Forderung besteht, nur dann mit Hülfe eines der beiden anderen Principe die Schöpfung einer neuen ganzen Zahl vorzunehmen, wenn die Gesammtheit aller voraufgegangenen Zahlen die Mächtigkeit einer, ihrem ganzen Umfange nach bereits verhandenen\Sic{c129}, definirten Zahlenclasse hat. Auf diesem Wege, mit Beobachtung dieser drei Principe kann man mit der grössten Sicherheit und Evidenz zu immer neuen Zahlenclassen und mit ihnen zu allen in der körperlichen und geistigen Natur vorkommenden, verschiedenen, successive aufsteigenden Mächtigkeiten gelangen und die hierbei erhaltenen neuen Zahlen sind dann immer durchaus von derselben concreten Bestimmtheit und gegenständlichen Realität wie die früheren; ich wüsste daher fürwahr nicht, was uns von dieser Thätigkeit des Bildens neuer Zahlen zurückhalten sollte, sobald es sich zeigt, dass für den Fortschritt der Wissenschaften die Einführung einer neuen von diesen unzähligen Zahlenclassen in die Betrachtungen wünschenswerth oder sogar unentbehrlich geworden ist.

\Head{\SecMark{M21b-s13}{§ 13}§ 13.}
Ich komme nun zu dem versprochenen Nachweise, dass die Mächtigkeiten von (I) und von (II) unmittelbar einander folgen, so dass keine anderen Mächtigkeiten dazwischen liegen.

Wenn man aus dem Inbegriffe (II) nach irgend einem Gesetze eine Menge \((\alpha')\) von verschiedenen Zahlen \(\alpha'\) auswählt, d. h. irgend eine in (II) enthaltene Menge \((\alpha')\) sich denkt, so hat eine solche Menge stets Eigenthümlichkeiten die sich in den folgenden Sätzen zum Ausdruck bringen lassen.

„Unter den Zahlen der Menge \((\alpha')\) giebt es immer eine \emph{kleinste.}“

„Hat man im Besonderen eine Folge von Zahlen des Inbegriffes (II): \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_\beta,\penalty300  \cdots\), die ihrer Grösse nach fortwährend abnehmen (so dass \(\alpha_\beta > \alpha_{\beta'}\) wenn \(\beta' > \beta\)), so bricht diese Reihe nothwendig mit einer endlichen Gliederzahl ab und schliesst mit der kleinsten der Zahlen; die Reihe kann keine unendliche sein.“

Es ist bemerkenswerth, dass dieser Satz, welcher, wenn die Zahlen \(\alpha_\beta\) endliche ganze Zahlen sind, unmittelbar klar ist, sich auch in dem Falle unendlicher Zahlen \(\alpha_\beta\) nachweisen lässt. In der That nach dem vorigen Satze, der aus der Definition der Zahlenreihe (II) sich leicht \NFolio{M21b}{582}ergiebt, ist unter den Zahlen \(\alpha_\nu\), wenn man nur diejenigen von ihnen ins Auge fasst, bei denen der Index \(\nu\) endlich ist, eine kleinste vorhanden; ist diese etwa \(= \alpha_\varrho\), so ist einleuchtend, dass, wegen \(\alpha_\nu > \alpha_{\nu+1}\), die Reihe \(\alpha_\nu\) und somit auch die ganze Reihe \(\alpha_\beta\) genau aus \(\varrho\) Gliedern bestehen muss, also eine endliche Reihe ist.

Nun erhält man folgenden Fundamentalsatz:

„Ist \((\alpha')\) irgend eine in dem Inbegriffe (II) enthaltene Zahlenmenge, so können nur folgende drei Fälle vorkommen: entweder \((\alpha')\) ist ein endlicher Inbegriff, d. h. besteht aus einer endlichen Anzahl von Zahlen, oder es hat \((\alpha')\) die Mächtigkeit erster Classe oder drittens es hat \((\alpha')\) die Mächtigkeit von (II); Quartum non datur.“

Der Beweis lässt sich folgendermaassen einfach führen: sei \(\Omega\) die erste Zahl der \emph{dritten} Zahlenclasse (III); es sind alsdann sämmtliche Zahlen \(\alpha'\) der Menge \((\alpha')\), weil letztere in (II) enthalten ist, kleiner als \(\Omega\).

Wir denken uns nun die Zahlen \(\alpha'\) ihrer Grösse nach geordnet; \(\alpha_\omega\) sei die kleinste unter ihnen, \(\alpha_{\omega+1}\) die nächst grössere u. s. f., so erhält man die Menge \((\alpha')\) in der Form einer „wohlgeordneten“ Menge \(\alpha_\beta\), wo \(\beta\) Zahlen unserer natürlichen erweiterten Zahlenreihe von \(\omega\) an durchläuft; offenbar bleibt hierbei \(\beta\) immer kleiner oder gleich \(\alpha_\beta\) und da \(\alpha_\beta < \Omega\), so ist also auch \(\beta < \Omega\). Die Zahl \(\beta\) kann also nicht über die Zahlenclasse (II) hinausgehen, sondern verharrt innerhalb des Gebietes derselben; es können daher nur drei Fälle stattfinden: entweder es bleibt \(\beta\) unterhalb einer angebbaren Zahl der Reihe \(\omega+\nu\), alsdann ist \((\alpha')\) eine endliche Menge; oder es nimmt \(\beta\) alle Werthe der Reihe \(\omega+\nu\) an, bleibt aber unterhalb einer angebbaren Zahl der Reihe (II), alsdann ist \((\alpha')\) offenbar eine Menge von der \emph{ersten} Mächtigkeit; oder drittens es nimmt \(\beta\) auch beliebig grosse Werthe in (II) an, alsdann durchläuft \(\beta\) \emph{alle} Zahlen von (II); in diesem letzten Falle hat der Inbegriff \((\alpha_\beta)\), d. h. die Menge \((\alpha')\) offenbar die Mächtigkeit von (II); w. z. b. w.

Als unmittelbares Ergebniss des soeben bewiesenen Satzes erscheinen nun die folgenden:

„Hat man irgend eine wohldefinirte Menge \(M\) von der Mächtigkeit der Zahlenclasse (II) und nimmt irgend eine unendliche Theilmenge \(M'\) von \(M\), so lässt sich der Inbegriff \(M'\) entweder in Form einer einfach unendlichen Reihe denken, oder es ist möglich die beiden Mengen \(M'\) und \(M\) gegenseitig eindeutig auf einander abzubilden.“

„Hat man irgend eine wohldefinirte Menge \(M\) von der zweiten Mächtigkeit, eine Theilmenge \(M'\) von \(M\) und eine Theilmenge \(M''\) von \(M'\) und weiss man, dass die letztere \(M''\) gegenseitig eindeutig abbildbar ist auf die erste \(M\), so ist immer auch die zweite \(M'\) gegenseitig eindeutig abbildbar auf die erste und daher auch auf die dritte.“

Ich spreche diesen letzten Satz hier, wegen des Zusammenhanges \NFolio{M21b}{583}mit den vorangehenden, unter der Voraussetzung aus, dass \(M\) die Mächtigkeit von (II) hat; offenbar ist er auch dann richtig, wenn \(M\) die Mächtigkeit von (I) hat; es scheint mir aber höchst bemerkenswerth und hebe ich es daher ausdrücklich hervor, dass dieser Satz \emph{allgemeine} Gültigkeit hat, gleichviel welche Mächtigkeit der Menge \(M\) zukommen mag. Darauf will ich in einer späteren Abhandlung näher eingehen und alsdann das eigenthümliche Interesse nachweisen, welches sich an diesen allgemeinen Satz knüpft.

\Head{\SecMark{M21b-s14}{§ 14}§ 14.}
Ich will nun noch zum Schlusse die Zahlen der zweiten Zahlenclasse (II) und die mit ihnen ausführbaren Operationen einer Betrachtung unterwerfen, wobei ich mich aber bei dieser Gelegenheit nur auf das Nächstliegende beschränken will, indem ich mir die Veröffentlichung eingehender Untersuchungen darüber auf später vorbehalte.

Die Operationen des Addirens und Multiplicirens habe ich in \Go{de-M21b-s1}{§ 1} allgemein definirt und gezeigt, dass sie für die unendlichen ganzen Zahlen im Allgemeinen \emph{nicht} dem commutativen, wohl aber dem associativen Gesetze unterworfen sind; dies gilt also im Besondern auch für die Zahlen der zweiten Zahlenclasse. Hinsichtlich des distributiven Gesetzes, so ist dasselbe nur in der folgenden Form allgemein gültig:
\[\begin{gathered} (\alpha+\beta)\gamma = \alpha\gamma+\beta\gamma \\ \text{(wo } \alpha+\beta, \alpha, \beta \text{ als Multiplicatoren auftreten),} \end{gathered}\]
wie man aus der inneren Anschauung unmittelbar erkennt.

Die Subtraction kann nach zwei Seiten hin betrachtet werden. Sind \(\alpha\) und \(\beta\) irgend zwei ganze Zahlen, \(\alpha < \beta\), so überzeugt man sich leicht, dass die Gleichung:
\[\alpha+\xi = \beta\]
immer eine und nur eine Auflösung nach \(\xi\) zulässt, wo, wenn \(\alpha\) und \(\beta\) Zahlen aus (II) sind, \(\xi\) eine Zahl aus (I) oder (II) sein wird. Diese Zahl \(\xi\) werde gleich \(\beta-\alpha\) gesetzt.

Betrachtet man hingegen die folgende Gleichung:
\[\xi+\alpha = \beta\]
so zeigt sich, dass dieselbe oft nach \(\xi\) gar nicht lösbar ist, z. B. tritt dieser Fall bei folgender Gleichung ein:
\[\xi+\omega = \omega+1.\]

Aber auch in denjenigen Fällen, wo die Gleichung: \(\xi+\alpha = \beta\) nach \(\xi\) lösbar ist, findet es sich oft, dass sie durch unendlich viele Zahlwerthe von \(\xi\) befriediget wird; von diesen verschiedenen Auflösungen wird aber immer eine die kleinste sein.

Für diese kleinste Wurzel der Gleichung:
\[\xi+\alpha = \beta,\] \NFolio{M21b}{584}falls letztere überhaupt lösbar ist, wählen wir die Bezeichnung \(\beta_{-\alpha}\), was also von \(\beta-\alpha\), welche letztere Zahl immer vorhanden ist wenn nur \(\alpha < \beta\), im Allgemeinen verschieden ist.

Besteht ferner zwischen drei ganzen Zahlen \(\beta\), \(\alpha\), \(\gamma\) die Gleichung:
\[\beta = \gamma\alpha,\]
(wo \(\gamma\) Multiplicator ist), so überzeugt man sich leicht, dass die Gleichung:
\[\beta = \xi\alpha\]
nach \(\xi\) keine andere Auflösung hat als \(\xi = \gamma\) und man bezeichnet in diesem Falle \(\gamma\) durch \(\frac{\beta}{\alpha}\).

Hingegen findet man, dass die Gleichung:
\[\beta = \alpha\xi\]
(wo \(\xi\) Multiplicandus ist), wenn sie überhaupt auflösbar nach \(\xi\) ist, oft mehrere und selbst unendlich viele Wurzeln hat, von denen aber eine immer die kleinste ist; diese kleinste der Gleichung: \(\beta = \alpha\xi\), falls letztere überhaupt auflösbar ist, genügende Wurzel werde mit:
\[\frac{\underline{\beta}}{\alpha}\]
bezeichnet.

Die Zahlen \(\alpha\) der zweiten Zahlenclasse sind zweierlei Art: 1) solche \(\alpha\), welche ein ihnen nächstvorangehendes Glied in der Reihe haben, welches alsdann \(\alpha_{-1}\) ist, diese Zahlen nenne ich von der ersten Art. 2) solche \(\alpha\), welche ein ihnen nächstvorangehendes Glied in der Reihe nicht haben, für welche also \(\alpha_{-1}\) nicht existirt; diese Zahlen nenne ich von der \emph{zweiten} Art. Die Zahlen \(\omega\), \(2\omega\), \(\omega^{\nu}+\omega\), \(\omega^{\omega}\) sind beispielsweise von der zweiten Art, dagegen \(\omega+1\), \(\omega^2+\omega+2\), \(\omega^{\omega}+3\) von der ersten Art sind.

Dem entsprechend zerfallen auch die Primzahlen der zweiten Zahlenclasse, welche ich allgemein in \Go{de-M21b-s1}{§ 1} definirt, in Primzahlen der zweiten und in solche der ersten Art.

Primzahlen der zweiten Art sind in der Reihenfolge ihres Auftretens in der Zahlenclasse (II) folgende:
\[\omega, \omega^{\omega}, \omega^{\omega^2}, \omega^{\omega^3}, \cdots,\]
so dass unter allen Zahlen der Form:
\[\varphi = \nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_{\mu-1}\omega+\nu_\mu\]
nur die \emph{eine} Primzahl \(\omega\) der \emph{zweiten} Art vorhanden ist; man schliesse aber nicht aus dieser verhältnissmässig spärlichen Vertheilung der Primzahlen zweiter Art, dass der Inbegriff von ihnen allen eine geringere Mächtigkeit habe als die Zahlenclasse (II) selbst; es findet sich, dass dieser Inbegriff dieselbe Mächtigkeit hat wie (II).

\NFolio{M21b}{585}Die Primzahlen erster Art sind zunächst:
\[\omega+1, \omega^2+1, \cdots, \omega^{\mu}+1, \cdots\]
Dieses sind die einzigen Primzahlen erster Art, welche unter den soeben mit \(\varphi\) bezeichneten Zahlen vorkommen; die Gesammtheit aller Primzahlen erster Art in (II) hat gleichfalls die Mächtigkeit von (II).

Die Primzahlen der zweiten Art haben eine Eigenschaft, welche ihnen einen ganz aparten Charakter giebt; ist \(\eta\) eine solche Primzahl (zweiter Art), so ist stets \(\eta\alpha = \eta\), wenn \(\alpha\) irgend eine Zahl kleiner als \(\eta\) ist; daraus folgt, dass, wenn \(\alpha\) und \(\beta\) irgend zwei Zahlen sind, die beide kleiner als \(\eta\), alsdann immer auch das Product \(\alpha\beta\) kleiner ist als \(\eta\).

Beschränken wir uns hier zunächst auf die Zahlen der zweiten Zahlenclasse, welche die Form \(\varphi\) haben, so finden sich für diese folgende Additions- und Multiplicationsregeln. Sei:
\[\begin{aligned} \varphi &= \nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_\mu \\ \psi &= \varrho_0\omega^{\lambda}+\varrho_1\omega^{\lambda-1}+\cdots+\varrho_\lambda, \end{aligned}\]
wo wir \(\nu_0\) und \(\varrho_0\) von Null verschieden voraussetzen.

\Head{\SecMark{M21b-h1301}{Addition}\emph{Addition.}}
1) Ist \(\mu < \lambda\), so hat man:
\[\varphi+\psi = \psi.\]

2) Ist \(\mu > \lambda\), so hat man:
\[\begin{aligned} \varphi+\psi = {} & \nu_0\omega^{\mu}+\cdots+\nu_{\mu-\lambda-1}\omega^{\lambda+1}+(\nu_{\mu-\lambda}+\varrho_0)\omega^{\lambda}+\varrho_1\omega^{\lambda-1} \\ & +\varrho_2\omega^{\lambda-2}+\cdots+\varrho_\lambda. \end{aligned}\]

3) Für \(\mu = \lambda\) ist:
\[\varphi+\psi = (\nu_0+\varrho_0)\omega^{\lambda}+\varrho_1\omega^{\lambda-1}+\cdots+\varrho_\lambda.\]

\Head{\SecMark{M21b-h1305}{Multiplication}\emph{Multiplication.}}
1) Ist \(\nu_\mu\) von Null verschieden, so hat man:
\[\varphi\psi = \nu_0\omega^{\mu+\lambda}+\nu_1\omega^{\mu+\lambda-1}+\cdots+\nu_{\mu-1}\omega^{\lambda+1}+\nu_\mu\varrho_0\omega^{\lambda}+\varrho_1\omega^{\lambda-1}+\cdots+\varrho_\lambda.\]
Falls \(\lambda = 0\) ist das letzte Glied rechterseits: \(\nu_\mu\varrho_0\).

2) Ist \(\nu_\mu = 0\), so hat man:
\[\varphi\psi = \nu_0\omega^{\mu+\lambda}+\nu_1\omega^{\mu+\lambda-1}+\cdots+\nu_{\mu-1}\omega^{\lambda+1} = \varphi\omega^{\lambda}.\]

Die Zerlegung einer Zahl \(\varphi\) in ihre Primfactoren ist folgende. Hat man:
\[\varphi = c_0\omega^{\mu}+c_1\omega^{\mu_1}+c_2\omega^{\mu_2}+\cdots+c_\sigma\omega^{\mu_\sigma}\]
wo
\[\mu > \mu_1 > \mu_2 > \cdots > \mu_\sigma\]
und
\[c_0, c_1, \cdots c_\sigma\] \NFolio{M21b}{586}von Null verschiedene positive endliche Zahlen sind, so ist:
\[\varphi = c_0(\omega^{\mu-\mu_1}+1)c_1(\omega^{\mu_1-\mu_2}+1)c_2\cdots c_{\sigma-1}(\omega^{\mu_{\sigma-1}-\mu_\sigma}+1)c_\sigma\omega^{\mu_\sigma};\]
denkt man sich noch \(c_0, c_1, \cdots c_{\sigma-1} c_\sigma\)\Sic{c130} nach den Regeln der ersten Zahlenclasse in Primfactoren zerlegt, so hat man alsdann die Zerlegung von \(\varphi\) in Primfactoren; denn die Factoren \(\omega^{\varkappa}+1\), und \(\omega\) sind, wie oben bemerkt, selbst Primzahlen. Diese Zerlegung von Zahlen der Form \(\varphi\) ist einzig bestimmt, auch hinsichtlich der Reihenfolge der Factoren, wenn man von der Commutabilität der Primfactoren innerhalb der einzelnen \(c\) abstrahirt und wenn bestimmt wird, dass der letzte Factor eine Potenz von \(\omega\) oder gleich Eins sein soll und dass \(\omega\) nur an der letzten Stelle Factor sein darf. Ueber die Verallgemeinerung dieser Zerlegung in Primfactoren auf beliebige Zahlen \(\alpha\) der zweiten Zahlenclasse (II) werde ich bei einer späteren Gelegenheit schreiben.

\ShortRule
\NFolio{M21b}{587}\Head{\SecMark{M21b-h1310}{Anmerkungen. Zu § 1}\Sp{Anmerkungen}.}
\Head{\SecMark{M21b-h1311}{Zu § 1}Zu § 1.}
\EndT{1}1) \emph{Mannichfaltigkeitslehre.} Mit diesem Worte bezeichne ich einen sehr viel umfassenden Lehrbegriff, den ich bisher nur in der speciellen Gestaltung einer arithmetischen oder geometrischen Mengenlehre auszubilden versucht habe. Unter einer Mannichfaltigkeit oder Menge verstehe ich nämlich allgemein jedes Viele, welches sich als Eines denken lässt, d. h. jeden Inbegriff bestimmter Elemente, welcher durch ein Gesetz zu einem Ganzen verbunden werden kann und ich glaube hiermit etwas zu definiren, was verwandt ist mit dem \Name{Platon}ischen εἶδος oder ἰδέα, wie auch mit dem, was \Name{Platon} in seinem Dialoge „Philebos oder das höchste Gut“ μικτόν nennt. Er setzt dieses dem ἄπειρον, d. h. dem Unbegrenzten, Unbestimmten, welches ich Uneigentlich-unendliches nenne, sowie dem πέρας d. h. der Grenze entgegen und erklärt es als ein geordnetes „Gemisch“ der beiden letzteren. Dass diese Begriffe \Name{Pythagoreischen} Ursprungs sind, deutet \Name{Platon} selbst an; man vergleiche A. \Name{Boeckh}, \Name{Philolaos} des \Name{Pythagoreers} Lehren. Berlin 1819.

\Head{\SecMark{M21b-h1313}{Zu § 4}Zu § 4.}
\EndT{2}2) \emph{Aristoteles.} Man vergleiche die Darstellung \Name{Zellers} in seinem grossen Werke: „Die Philosophie der Griechen\Sic{c131}, III. Aufl., II. Theil, 2. Abth. pag. 393 bis 403. Die Auffassung \Name{Platons} vom Unendlichen ist eine ganz andere, wie die des \Name{Aristoteles}; denn man vergleiche \Name{Zeller} II. Theil, 1. Abth. pag. 628--646. Ebenso finde ich für meine Auffassungen Berührungspunkte in der Philosophie des \Name{Nicolaus Cusanus}. Man vgl.: R. \Name{Zimmermann}, der \Name{Cardinal Nicolaus von Cusa} als Vorgänger \Name{Leibnizens} (Sitzungsberichte d. Wiener Akademie d. Wiss. Jahrg. 1852). Dasselbe bemerke ich in Beziehung auf \Name{Giordano Bruno}, den Nachfolger des \Name{Cusaners}. Man vergl. \Name{Brunnhofer}, \Name{Giordano Bruno's} Weltanschauung und Verhängniss. Leipzig 1882.

Ein wesentlicher Unterschied besteht aber darin, dass ich die verschiedenen Abstufungen des Eigentlich-unendlichen durch die Zahlenclassen (I), (II), (III) u. s. w. ein für allemal dem Begriffe nach fixire und es erst nun als Aufgabe betrachte, die Beziehungen der überendlichen Zahlen nicht nur mathematisch zu untersuchen, sondern auch allüberall, wo sie in der Natur vorkommen, nachzuweisen und zu verfolgen. Dass wir auf diesem Wege immer weiter, niemals an eine unübersteigbare Grenze, aber auch zu keinem auch nur angenäherten Erfassen des Absoluten gelangen werden, unterliegt für mich keinem Zweifel. Das Absolute kann nur anerkannt, aber nie erkannt, auch nicht annähernd erkannt werden. Denn wie man innerhalb der ersten Zahlenclasse (I) bei jeder noch so grossen endlichen Zahl immer dieselbe Mächtigkeit der ihr grösseren endlichen Zahlen vor sich hat, ebenso folgt auf jede noch so grosse überendliche Zahl irgend einer der höheren Zahlenclassen (II) oder (III) u. s. w. ein Inbegriff von Zahlen und Zahlenclassen, der an Mächtigkeit nicht das Mindeste eingebüsst hat gegen das Ganze des von \(1\) anfangenden absolut unendlichen Zahleninbegriffs. Es verhält sich damit ähnlich, wie \Name{Albrecht von Haller} von der Ewigkeit sagt: „ich \NFolio{M21b}{588}zieh' sie ab [die ungeheure Zahl] und Du [die Ewigkeit] liegst ganz vor mir.“ Die absolut unendliche Zahlenfolge erscheint mir daher in gewissem Sinne als ein geeignetes Symbol des Absoluten; wogegen die Unendlichkeit der ersten Zahlenclasse (I), welche bisher dazu allein gedient hat, mir, eben weil ich sie für eine fassbare Idee (nicht Vorstellung) halte, wie ein ganz verschwindendes Nichts im Vergleich mit Jener vorkommt. Bemerkenswerth erscheint mir auch dieses, dass jede der Zahlenclassen, also auch jede der Mächtigkeiten, einer ganz bestimmten Zahl des absolut-unendlichen Zahleninbegriffs zugeordnet ist und zwar so, dass auch zu jeder überendlichen Zahl \(\gamma\) eine Mächtigkeit vorhanden ist, welche die \(\gamma^{\text{te}}\) zu nennen ist; es bilden also auch die verschiedenen Mächtigkeiten eine absolutunendliche Folge. Dies ist um so merkwürdiger, als die Zahl \(\gamma\), welche die Ordnung einer Mächtigkeit angiebt (falls die Zahl \(\gamma\) eine ihr nächst vorangehende hat) zu den Zahlen derjenigen Zahlenclasse, welche diese Mächtigkeit hat, in einem Grössenverhältniss steht, dessen Kleinheit jeglicher Beschreibung spottet und dies umsomehr, je grösser \(\gamma\) angenommen wird.

\Head{\SecMark{M21b-h1316}{Zu § 5}Zu § 5.}
\EndT{3}3) \emph{determinari possunt.} Dem Unbestimmten, Veränderlichen, Uneigentlich-unendlichen, in welcher Form sie auch erscheinen, kann ich kein Sein zuschreiben, denn sie sind nichts als entweder Beziehungsbegriffe oder rein subjective Vorstellungen resp. Anschauungen (imaginationes), in keinem Falle adäquate Ideen. Wenn also nur das Uneigentlich-unendliche in dem Satze „infinitum actu non datur“ gemeint wäre, so könnte ich ihn unterschreiben, er wäre aber alsdann ein rein tautologischer. Der Sinn dieses Satzes scheint mir aber an den bezeichneten Quellen vielmehr der zu sein, dass durch ihn die Unmöglichkeit des begrifflichen Setzens einer bestimmten Unendlichkeit ausgesprochen werden soll und in dieser Bedeutung halte ich ihn für falsch.

\Head{\SecMark{M21b-h1318}{Zu § 7}Zu § 7.}
\EndT{4}4\Sic{c133} \emph{Realisten.} Man findet den positivistischen und realistischen Standpunkt in Bezug auf (\Sic{c132}das Unendliche beispielsweise in: \Name{Dühring}, natürliche Dialectik, Berlin 1865, pag. 109--135 und in v. \Name{Kirchmann}, Katechismus der Philosophie pag. 124 bis 130 auseinandergesetzt. Man vergleiche auch \Name{Ueberweg's} Anmerkungen zu \Name{Berkeley's} Abhandl. über d. Princ. der menschlichen Erkenntniss in v. \Name{Kirchmann's} philosophischer Bibliothek. Ich kann nur wiederholen, dass in der Würdigung des Uneigentlich-unendlichen ich im Wesentlichen mit allen diesen Autoren übereinstimme; der Differenzpunkt liegt nur darin, dass von ihnen dieses synkategorematische Unendliche für das einzige durch „Wendungen“ oder Begriffe, und hier sogar durch blosse Beziehungsbegriffe fassbare Unendliche angesehen wird. Die Beweise \Name{Dühring's} gegen das Eigentlich-unendliche könnten mit viel weniger Worten geführt werden und scheinen mir entweder darauf hinauszulaufen, dass die bestimmte endliche Zahl, wenn sie auch noch so gross gedacht wird, niemals eine unendliche sein kann, was aus ihrem Begriff unmittelbar folgt oder darauf, dass die veränderliche unbeschränkt grosse endliche Zahl nicht mit dem Prädicate der Bestimmtheit und daher auch nicht mit dem Prädicate des Seins gedacht werden kann, was wiederum aus dem Wesen der Veränderlichkeit unmittelbar sich ergiebt. Dass hiermit gegen die Denkbarkeit bestimmter überendlicher Zahlen nicht das Geringste ausgemacht sei, ist für mich nicht zweifelhaft; und dennoch werden jene Beweise für Beweise gegen die Realität überendlicher Zahlen gehalten. Mir erscheint diese Argumentation ähnlich wie wenn man daraus, dass es unzählig viele Intensitäten des Grünen giebt, schliessen wollte, \NFolio{M21b}{589}dass es kein Rothes geben könne. Merkwürdig ist es aber allerdings, dass \Name{Dühring} auf pag. 126 seiner Schrift selbst zugesteht, dass für die Erklärung der „Möglichkeit der unbeschränkten Synthesis“ ein Grund vorhanden sein muss, den er als „begreiflicher Weise völlig unbekannt“ bezeichnet. Hierin liegt, wie mir scheint, ein Widerspruch.

Ebenso finden wir aber auch, dass dem Idealismus nahestehende oder selbst ihm ganz huldigende Denker den bestimmt-unendlichen Zahlen jede Berechtigung versagen.

\Name{Chr. Sigwart} in seinem ausgezeichneten Werke: Logik, II. Bd. Die Methodenlehre (Tübingen 1878) argumentirt ganz ebenso wie \Name{Dühring} und sagt auf pag. 47: „eine unendliche Zahl ist eine Contradictio in adjecto“.

Aehnliches findet sich bei \Name{Kant} und J. F. \Name{Fries}; man vergleiche des letzteren: System der Metaphysik (Heidelberg 1824) in § 51 u. § 52. Auch die Philosophen der \Name{Hegel}'schen Schule lassen die eigentlich-unendlichen Zahlen nicht gelten; ich führe nur das verdienstvolle Werk von K. \Name{F}ischer an, sein System der Logik und Metaphysik oder Wissenschaftslehre, 2. Aufl. (Heidelberg 1865) pag. 275.

\Head{\SecMark{M21b-h1323}{Zu § 8}Zu § 8.}
\EndT{5}5) Was ich hier intrasubjective oder immanente Realität von Begriffen oder Ideen nenne, dürfte mit der Bestimmung „adäquat“ in derjenigen Bedeutung, wie dieses Wort von \Name{Spinoza} gebraucht wird, übereinstimmen, indem er sagt: Eth. pars II def. IV, „Per ideam adaequatam intelligo ideam, quae, quatenus in se sine relatione ad objectum consideratur, omnes verae ideae proprietates sive denominationes intrinsecas habet.“

\EndT{6}6) Diese Ueberzeugung stimmt im Wesentlichen sowohl mit den Grundsätzen des \Name{Platon}ischen Systems, wie auch mit einem wesentlichen Zuge des \Name{Spinoza}schen Systems überein; in ersterer Beziehung verweise ich auf \Name{Zeller}, Philos. d. Griechen, 3. Aufl. 2. Theil 1. Abth. pag. 541--602. Es heisst hier gleich im Anfange des Abschnittes: „Nur das begriffliche Wissen soll (nach Plato) eine wahre Erkenntniss gewähren. So viel aber unsern Vorstellungen Wahrheit zukommt --- diese Voraussetzung theilt Plato mit andern (Parmenides) --- ebensoviel muss ihrem Gegenstand Wirklichkeit zukommen, und umgekehrt. Was sich erkennen lässt, ist, was sich nicht erkennen lässt, ist nicht, und in demselben Masse, in dem etwas ist, ist es auch erkennbar.“

Hinsichtlich \Name{Spinozas} brauche ich nur an seinen Satz in Ethik, pars II, prop. VII zu erinnern: „ordo et connexio idearum idem est ac ordo et connexio rerum.“

Auch in der \Name{Leibniz}schen Philosophie lässt sich dasselbe erkenntnisstheoretische Princip nachweisen. Erst seit dem neueren Empirismus, Sensualismus und Skepticismus, sowie dem daraus hervorgegangenen \Name{Kant}ischen Kriticismus glaubt man die Quelle des Wissens und der Gewissheit in die Sinne oder doch in die sogenannten reinen Anschauungsformen der Vorstellungswelt verlegen und auf sie beschränken zu müssen; meiner Ueberzeugung nach liefern diese Elemente durchaus keine sichere Erkenntniss, weil letztere nur durch Begriffe und Ideen erhalten werden kann, die von äusserer Erfahrung höchstens angeregt, der Hauptsache nach durch innere Induction und Deduction gebildet werden als Etwas, was in uns gewissermassen schon lag und nur geweckt und zum Bewusstsein gebracht wird.

\Head{\SecMark{M21b-h1328}{Zu § 8, 7 und § 9, 8}Zu § 8, 7 und § 9, 8.}
\EndT{7}\EndT{8}Der Vorgang bei der correcten Bildung von Begriffen ist m. E. überall derselbe; man setzt ein eigenschaftsloses Ding, das zuerst nichts anderes ist, als ein \NFolio{M21b}{590}Name oder ein Zeichen \(A\) und giebt demselben ordnungsmässig verschiedene, selbst unendlich viele verständliche Prädicate, deren Bedeutung an bereits vorhandenen Ideen bekannt ist und die einander nicht widersprechen dürfen; dadurch werden die Beziehungen von \(A\) zu den bereits vorhandenen Begriffen und namentlich zu den verwandten bestimmt; ist man hiermit vollständig zu Ende, so sind alle Bedingungen zur Weckung des Begriffes \(A\), welcher in uns geschlummert, vorhanden und er tritt fertig ins Dasein, versehen mit der intrasubjectiven Realität, welche überall von Begriffen nur verlangt werden kann; seine transiente Bedeutung zu constatiren ist alsdann Sache der Metaphysik.

\Head{\SecMark{M21b-h1330}{Zu § 10}Zu § 10.}
\EndT{9}9) \Name{Thomas von Aquino}, Opuscula, XLII de natura generis, cap. 19 et 20; LII de natura loci; XXXII de natura materiae et de dimensionibus interminatis. Man vergleiche: C. \Name{Jourdin\Sic{c134}}, la Philosophie de Saint Thomas d'Aquin, pag. 303--329; K. \Name{Werner}, der heilige \Name{Thomas von Aquino} (Regensburg 1859), 2. Bd. p. 177--201.

\EndT{10}10) Selbst der Inbegriff aller stetigen, aber auch derjenige aller integrirbaren Functionen einer oder mehrerer Veränderlichen dürfte nur die Mächtigkeit der zweiten Zahlenclasse (II) haben; lässt man jedoch alle Beschränkungen fallen und betrachtet den Inbegriff aller stetigen und unstetigen Functionen einer oder mehrerer Veränderlichen, so hat diese Menge die Mächtigkeit der dritten Zahlenclasse (III).

\EndT{11}11) Von den perfecten Mengen lässt sich der Satz beweisen, dass sie die Mächtigkeit von (I) niemals haben.

Als ein Beispiel einer perfecten Punctmenge, die in keinem noch so kleinen Intervall überall dicht ist, führe ich den Inbegriff aller reellen Zahlen an, die in der Formel:
\[z = \frac{c_1}{3}+\frac{c_2}{3^2}+\cdots+\frac{c_\nu}{3^{\nu}}+\cdots\]
enthalten sind, wo die Coefficienten \(c_\nu\) nach Belieben die beiden Werthe \(o\)\Sic{c135} und \(2\) anzunehmen haben und die Reihe sowohl ans\Sic{c136} einer endlichen, wie aus einer unendlichen Anzahl von Gliedern bestehen kann.

\EndT{12}12) Man beachte, dass diese Definition eines Continuums frei ist von jedem Hinweis auf das, was man die Dimension eines stetigen Gebildes nennt; die Definition umfasst nämlich auch solche Continua, die aus zusammenhängenden Stücken verschiedener Dimension, wie Linien, Flächen, Körper etc. bestehen. Bei einer späteren Gelegenheit will ich zeigen, wie man von diesem allgemeinen Continuum zu den spezielleren Continuis mit bestimmter Dimension ordnungsmässig hinkommt. Ich weiss sehr wohl, dass das Wort „\emph{Continuum}“ in der Mathematik eine \emph{feste} Bedeutung bisher \emph{nicht} angenommen hat; es wird daher meine Definition desselben von Einigen als zu \emph{eng}, von Anderen als zu \emph{weit} beurtheilt werden; hoffentlich ist es mir gelungen, dabei die \emph{richtige Mitte} zu finden.

Nach meiner Auffassung kann unter einem \emph{Continuum nur} ein \emph{perfectes} und \emph{zusammenhängendes} Gebilde verstanden werden. Darnach sind beispielsweise eine gerade Strecke, welcher der eine oder beide Endpunkte fehlen, desgleichen eine Kreisfläche, von welcher die Begrenzung ausgeschlossen ist, keine \emph{vollkommenen} Continua; ich nenne derartige Punktmengen \emph{Semicontinua.}

Allgemein verstehe ich unter einem \emph{Semicontinuum} eine \emph{imperfecte}, \emph{zusammenhängende} und zur \emph{zweiten Classe} gehörige Punktmenge, welche so beschaffen ist, dass je zwei Punkte desselben\Sic{c137} durch ein \emph{vollkommenes} Continuum, welches ein Bestandtheil der Punktmenge ist, verbunden werden können. So ist z. B. der in \NFolio{M21b}{591}\Go{de-f-M20-119}{Bd. XX, pag. 119} der Math. Annalen von mir mit \(\mathfrak{A}\) bezeichnete Raum, welcher aus \(G_n\) durch Entfernung irgend einer Punktmenge \emph{erster} Mächtigkeit entsteht, ein \emph{Semicontinuum.}

Die \emph{Ableitung} einer zusammenhängenden Punktmenge ist \emph{stets} ein \emph{Continuum}, wobei es gleichgültig ist, ob die zusammenhängende Punktmenge die \emph{erste} oder \emph{zweite} Mächtigkeit hat.

Ist eine zusammenhängende Punktmenge von der \emph{ersten} Mächtigkeit, so kann ich sie \emph{weder} ein Continuum \emph{noch} ein Semicontinuum nennen.

Durch die von mir an die Spitze der Mannichfaltigkeitslehre gestellten Begriffe mache ich mich anheischig, die sämmtlichen Gebilde der algebraischen sowohl wie der transcendenten Geometrie nach allen ihren Möglichkeiten zu erforschen, wobei die Allgemeinheit und Schärfe der Resultate von keiner andern Methode übertroffen werden dürften.

\ShortRule
Bei dieser Gelegenheit möchte ich einige Druckfehler und Auslassungen in den früheren Nummern 1, 3, 4 dieses Aufsatzes berichtigen.

In No. 1. \Go{de-f-M15-6}{Bd. XV, pag. 6} in der 15. Z. v. o. l. „Reihe“ statt „Reihen“. In No. 3 \Go{de-f-M20-114}{Bd. XX, pag. 114} in d. 26. Z. v. o. ist zwischen „\(a\)“ und „Punkte“ der Relativsatz einzuschieben: „welches mit \(a\) gleiche Dimensionenzahl hat.“ In No. 4. \Go{de-f-M21a-56}{Bd. XXI, pag. 56} in der 1. Z. v. o. ist zw. die Worte „dagegen“ und „ausserhalb“ der Relativsatz einzuschieben: „falls nicht \(c\) und \(d\) isolirte Punkte von \(Q\) sind“; ebendas. in der 4. Z. ist zw. „\(d\)“ und „selbst“ der Satz einzufügen: „auch im letzteren Falle“.

Halle, October 1882.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{A02}{1}{1883c. Sur divers théorèmes}{1}
\Source{Acta Mathematica 2 (1883), pp. 409–414}
\NFolio{A02}{409}\ChapTitle{SUR DIVERS THÉORÈMES DE LA THÉORIE DES ENSEMBLES DE POINTS SITUES\Sic{c001} DANS UN ESPACE CONTINU A \(N\) DIMENSIONS.}
\Center{PREMIÈRE COMMUNICATION.}
\Center{Extrait d'une lettre adressée à l'éditeur}
\Center{PAR}
\Center{G. CANTOR.}
\noindent \ldots M'étant proposé de vous communiquer les démonstrations de plusieurs théorèmes, que j'ai trouvés dans la théorie des ensembles, je vous prie de me permettre de commencer par les trois suivants, \(A\), \(B\) et \(C\) dont j'ai fait mention dans le mémoire: »\emph{Grundlagen einer allgemeinen Mannichfaltigkeitslehre}, Leipzig 1883».

Comme j'aurai à citer ce travail en divers endroits, je prendrai la liberté de le désigner par les lettres »\emph{Gr}».

\emph{Théorème} \(A\). »Un ensemble de points \(P\) (situé dans un espace continu \(G_n\) à \(n\) dimensions) ayant la \emph{première puissance} ne peut jamais être un ensemble \emph{parfait}.»

\emph{Théorème} \(B\). »Le nombre \(\alpha\) appartenant à la \emph{première} ou à la \emph{seconde} classe de nombres, soit \(P\) un ensemble de points tel, que son \emph{ensemble dérivé} \(P^{(\alpha)}\) d'ordre \(\alpha\) s'évanouit, alors le \emph{premier ensemble dérivé} \(P^{(1)}\) de \(P\) et \emph{l'ensemble} \(P\) lui même sont de la \emph{première} puissance, sauf les cas où les ensembles \(P\) ou \(P^{(1)}\) sont finis.»

\emph{Théorème} \(C\). »\(P\) étant un ensemble de points tel, que son premier ensemble \emph{dérivé} \(P^{(1)}\) est de la première puissance, il existe des nombres \(\alpha\) de la \emph{première} ou de la \emph{seconde} classe de nombres tels, qu'on a identiquement:
\[P^{(\alpha)} \equiv 0,\]
et de tous ces nombres \(\alpha\) il y a un qui en est le plus petit.»

\NFolio{A02}{410}\emph{Démonstration du théorème} \(A\).

D'après »\emph{Gr}. § 10» j'appelle \emph{ensemble parfait de points} un ensemble \(S\) tel, que son premier dérivé \(S^{(1)}\) coïncide avec \(S\) lui même, en sorte que tout point \(s\) appartenant à \(S\) est un point-limite de \(S\) et qu'aussi tout point-limite \(s'\) de \(S\) est un point appartenant à \(S\).

Soient maintenant
\[p_1, p_2, p_3, \ldots, p_\nu, \ldots\]
les points qui constituent l'ensemble \(P\); nous pouvons les imaginer donnés en cette forme de série \((p_\nu)\), parce que \(P\) a d'après l'hypothèse, admise dans notre théorème, la \emph{première puissance}.

Nous admettons que chaque point \(p_\nu\) de \(P\) est un \emph{point-limite} de \(P\) et nous voulons en conclure l'existence de \emph{points-limites} de \(P\) qui n'appartiennent pas comme \emph{points} à \(P\); il en suivra que \(P\) ne peut pas être un ensemble parfait, car s'il en était ainsi, non seulement chaque \emph{point} de \(P\) devrait être un \emph{point-limite} de \(P\), mais aussi chaque \emph{point-limite} de \(P\) serait nécessairement un \emph{point appartenant} à \(P\).

Que l'on prenne \(p_1\) pour centre d'un ensemble continu à \((n - 1)\) dimensions, lieu des points de \(G_n\) qui ont la distance \(\varrho_1 = 1\) de \(p_1\); nous nommerons un tel ensemble une sphère de rayon \(\varrho_1\) et nous la désignerons ici par \(K_1\).

De tous les points de la suite \((p_\nu)\) qui suivent \(p_1\) soit \(p_{i_2}\) le premier qui tombe dans \emph{l'intérieur} de la sphère \(K_1\) (et il y en a dans l'intérieur de \(K_1\) un nombre infini, puisque le centre \(p_1\) est, comme nous avons admis, un \emph{point-limite} de \(P\)); nommons \(\sigma_1\) la distance des points \(p_1\) et \(p_{i_2}\) et prenons \(p_{i_2}\) comme centre d'une \emph{seconde} sphère \(K_2\), dont le rayon \(\varrho_2\) est déterminé par la condition d'être la plus petite des deux quantités:
\[\frac{1}{2}\sigma_1, \quad \frac{1}{2}(\varrho_1 - \sigma_1).\]
La sphère \(K_2\) est alors située toute entière à l'intérieur de \(K_1\) et les points:
\[p_1, p_2, \ldots, p_{i_2-1}\]
de la série \((p_\nu)\) sont situés tous en dehors de la sphère \(K_2\); le rayon \(\varrho_2\) de la dernière est, comme on voit, plus petit que \(\frac{1}{2}\).

\NFolio{A02}{411}De même soit \(p_{i_3}\) le premier point de la suite \((p_\nu)\) de tous ceux, qui suivent \(p_{i_2}\) et qui tombent dans l'intérieur de la sphère \(K_2\); il y en a un nombre infini, puisque \(p_{i_2}\) est supposé être point-limite de \(P\); nous désignons la distance des points \(p_{i_2}\) et \(p_{i_3}\) par \(\sigma_2\) et prenons \(p_{i_3}\) pour centre d'une troisième sphère \(K_3\), dont le rayon \(\varrho_3\) est déterminé par la condition d'être la plus petite des deux quantités:
\[\frac{1}{2}\sigma_2, \quad \frac{1}{2}(\varrho_2 - \sigma_2);\]
la sphère \(K_3\) est alors située tout entière à l'intérieur de \(K_2\) et les points:
\[p_1, p_2, \ldots p_{i_3-1}\]
de la série \((p_\nu)\) sont situés tous en dehors de la sphère \(K_3\); le rayon \(\varrho_3\) est évidemment plus petit que \(\frac{1}{4}\).

On voit donc ici une \emph{loi} d'après laquelle on peut former une suite infinie de sphères:
\[K_1, K_2, K_3, \ldots, K_\nu, \ldots\]
liée à une série déterminée de nombres entiers \(i_\nu\) croissants avec leurs indices, de sorte que l'on a:
\[1 < i_2 < i_3 < \ldots\]
Chaque sphère \(K_\nu\) est située toute entière à l'intérieur de la précédente \(K_{\nu-1}\)\Sic{c002}

Le centre \(p_{i_\nu}\) de la sphère \(K_\nu\) est défini par la condition qu'il est le premier point de la série \((p_\nu)\) de tous ceux qui suivent \(p_{i_{\nu-1}}\) et qui sont situés à l'intérieur de la sphère \(K_{\nu-1}\); le rayon \(\varrho_\nu\) de \(K_\nu\) est défini par la condition d'être le plus petit des deux nombres:
\[\frac{1}{2}\sigma_{\nu-1} \text{ et } \frac{1}{2}(\varrho_{\nu-1} - \sigma_{\nu-1}),\]
en désignant par \(\sigma_{\nu-1}\) la distance des points \(p_{i_{\nu-1}}\) et \(p_{i_\nu}\).

Les points \(p_1, p_2, \ldots p_{i_\nu-1}\) sont situés tous en dehors de la sphère \(K_\nu\); mais il y a un nombre infini de points de la série \((p_\nu)\), qui sont \NFolio{A02}{412}situés à l'intérieur de \(K_\nu\), puisque le centre \(p_{i_\nu}\) est, comme nous l'avons admis, un point-limite de \(P\). Comme on a évidemment
\[\varrho_\nu < \frac{1}{2^{\nu-1}},\]
les rayons des sphères \(K_\nu\) deviennent infiniment petits pour \(\nu = \infty\), et puisque les sphères \(K_\nu\) sont emboîtées de telle sorte que \(K_\nu\) est située à l'intérieur de \(K_{\nu-1}\), celle-ci à l'intérieur de \(K_{\nu-2}\) etc., on en conclut d'après un principe connu l'existence d'un point \(t\), dont s'approchent indéfiniment les centres \(p_{i_\nu}\) en sorte que l'on a
\[\lim_{\nu=\infty} p_{i_\nu} = t;\]
le point \(t\) est donc \emph{point-limite} de \(P\). Mais de plus on s'assure, que \(t\) n'est pas un \emph{point} appartenant à \(P\); car s'il l'était, on aurait \(t = p_n\) pour une certaine valeur de l'indice \(n\), équation \emph{impossible}, puisque \(t\) est situé à l'intérieur de la sphère \(K_\nu\), quelque grand que soit \(\nu\), quand au contraire on peut prendre \(\nu\) assez grand, savoir \(\nu > n\), de sorte que \(p_n\) tombe en dehors de la sphère \(K_\nu\).

Donc nous avons démontré, que \(P\) ne peut pas être un \emph{ensemble parfait}.

\emph{Démonstration du théorème} \(B\).

\(\alpha\) étant un nombre donné quelconque de la \emph{première} ou de la \emph{seconde} classe de nombres, on a, quel que soit l'ensemble \(P\), l'identité suivante:
\[P^{(1)} \equiv \sum_{\alpha'} (P^{(\alpha')} - P^{(\alpha'+1)}) + P^{(\alpha)} \tag{1}\]
dans laquelle \(\alpha'\) parcourt tous les nombres entiers positifs qui sont \emph{inférieurs} à \(\alpha\). La vérité de cette identité (1) découle facilement de la notion générale de \emph{l'ensemble dérivé} \(P^{(\alpha)}\) \emph{de l'ordre} \(\alpha\).

Lorsque \(\alpha\) est un nombre tel, qu'il existe un autre \(\underset{-1}{\alpha}\) qui précède \(\alpha\) immédiatement, alors \(P^{(\alpha)}\) est défini comme étant le \emph{premier ensemble dérivé} de \(P^{(\underset{-1}{\alpha})}\); mais lorsque \(\alpha\) est un nombre tel (comme par exemple \(\omega\) ou \(\omega^{\omega}\) ou \(\omega^{\omega^{\omega}} + \omega^2\)), qu'il n'a point de voisin qui le précède immédiatement, alors \(P^{(\alpha)}\) est défini comme étant le plus grand commun diviseur de tous les ensembles dérivés \(P^{(\alpha')}\), dont les ordres \(\alpha'\) sont \emph{inférieurs} à \(\alpha\).

\NFolio{A02}{413}D'après l'hypothèse admise dans notre théorème, \(P^{(\alpha)}\) s'évanouit, on a donc ici:
\[P^{(1)} \equiv \sum_{\alpha'} (P^{(\alpha')} - P^{(\alpha'+1)}).\]

Le nombre des valeurs de \(\alpha'\) est ou fini ou infini selon que \(\alpha\) appartient à la \emph{première} ou à la \emph{seconde} classe de nombres; mais dans le dernier cas l'ensemble des valeurs de \(\alpha'\) est de la \emph{première} puissance (Cf. la définition de la seconde classe de nombres dans \emph{Gr}. § 11).

Chaque terme
\[(P^{(\alpha')} - P^{(\alpha'+1)})\]
de notre somme est un ensemble de points appartenant à la catêgorie de ceux que j'appelle \emph{ensembles isolés} (voir Annales math. \Go{de-f-M21a-51}{T. 21 pag. 51}). Comme je l'ai démontré au même endroit, un ensemble \emph{infini} et \emph{isolé} est toujours de la \emph{première puissance}. Donc le terme
\[(P^{(\alpha')} - P^{(\alpha'+1)})\]
de notre somme est un ensemble ou fini, ou de la \emph{première puissance}. Par là on conclut facilement que \(P^{(1)}\) est aussi de la \emph{première puissance}, donc aussi \(P\) est de la première puissance, comme on le trouve démontré à l'endroit cité tout à l'heure.

\emph{Démonstration du théorème} \(C\).

En désignant par \(\Omega\) le premier nombre de la \emph{troisième} classe de nombres, on a, quel que soit l'ensemble \(P\), l'identité suivante:
\[P^{(1)} \equiv \sum_{\alpha} (P^{(\alpha)} - P^{(\alpha+1)}) + P^{(\Omega)}, \tag{2}\]
où \(\alpha\) parcourt tous les nombres entiers positifs de la \emph{première} et de la \emph{seconde} classe de nombres.

L'ensemble \(P\) est d'après l'hypothèse admise dans notre théorème tel, que son premier dérivé \(P^{(1)}\) ait la \emph{première puissance}; donc aussi les dérivés \(P^{(\alpha)}\), qui sont tous des diviseurs de \(P^{(1)}\), ont la même puissance, en tant qu'ils sont constitués par un nombre infini de points.

En nous appuyant maintenant sur le théorème \(A\), démontré plus haut, nous concluons que la différence:
\[(P^{(\alpha)} - P^{(\alpha+1)})\]
\emph{ne peut pas s'annuler tant que \(P^{(\alpha)}\) n'est pas zéro.}

\NFolio{A02}{414}Si donc tous les dérivés \(P^{(\alpha)}\) étaient \emph{différents} de zéro, tous les termes \((P^{(\alpha)} - P^{(\alpha+1)})\) de notre somme à droite de l'équation (2) le seraient de même et comme l'ensemble de ces \emph{termes} est de la \emph{seconde} puissance (Cf. \emph{Gr}. § 12), il s'ensuivrait à plus forte raison, que l'ensemble de points à droite de notre équation (2) serait d'une puissance \emph{non inférieure} à la \emph{seconde}; ce qui serait contraire à l'hypothèse, d'après laquelle l'ensemble \(P^{(1)}\) à gauche de l'équation (2) est supposé de la \emph{première} puissance. Donc les dérivés \(P^{(\alpha)}\) ne peuvent pas être tous différents de zéro, il existe donc des nombres \(\alpha\) de la \emph{première} ou de la \emph{seconde} classe de nombres tels que l'on a:
\[P^{(\alpha)} \equiv 0.\]

De ces nombres \(\alpha\) il y en a un, qui est le plus petit, comme il est facile de le voir.

Dans le mémoire »\emph{Gr}.» pag. 31, j'ai aussi indiqué une proposition se rapportant au cas où \(P^{(1)}\) n'est pas de la première puissance, et qui, dans la forme où je l'ai exprimée, n'est pas tout à fait juste dans sa généralité. Comme je l'ai trouvé alors, il existe sans doute, une seule décomposition:
\[P^{(1)} = R + S,\]
où \(S\) est un ensemble parfait, mais \(R\) un ensemble de la \emph{première} puissance. Si passant de là je dis que \(R\) est un ensemble réductible, ce n'est pas correct dans sa portée générale.

Monsieur \textsc{Bendixson} de Stockholm qui s'est occupé avec un succès distingué de l'examen de ma proposition, a trouvé que \(R\) est toujours tel que, pour un certain \(\gamma\) de la première ou de la seconde classe de nombres, on a l'équation:
\[\mathfrak{D}(R, R^{(\gamma)}) = 0.\]

Il résulte des communications que M. \textsc{Bendixson} a eu l'obligeance de me faire, qu'il a retrouvé d'une manière parfaitement indépendante mes développements d'alors concernant ce sujet, et qu'il les a complétés et rectifiés dans le sens indiqué. Sur ma demande, M. \textsc{Bendixson} a voulu bien rédiger ses recherches pour être publiées à la suite de cette communication.

Halle, le 22 Avril 1883.

\selectlanguage{german}\frenchspacing
\UnitStart{M23}{1}{1884a. Lineare Punktmannichfaltigkeiten, 6}{1}
\Source{Mathematische Annalen 23 (1884), pp. 453–488}
\NFolio{M23}{453}\ChapTitle{Ueber unendliche, lineare Punktmannichfaltigkeiten.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle.}
\Center{(Fortsetzung des Artikels in \Go{de-f-M21b-545}{Bd. XXI, pag. 545}.)}
\Head{\SecMark{M23-h1386}{Nr. 6. § 15}Nr. 6.}
\Head{\SecMark{M23-s15}{§ 15}§ 15.}
In Nr. 5 dieser Abhandlung habe ich an verschiedenen Stellen im Interesse des Zusammenhangs gewisse Sätze der Mengenlehre ausgesprochen, ohne mich auf deren Beweise damals einzulassen, weil im Plane jener Mittheilung andere Gegenstände den Vorzug eingehenderer Behandlung erfahren mussten. Ich will jetzt die sonach gebliebenen Lücken auszufüllen suchen und in dieser Nummer sowohl, wie in der bald nächstfolgenden die fehlenden Beweise geben, wobei ich mich aber nicht darauf beschränken, sondern auch Sätze entwickeln will, die zwar in diesen Zusammenhang gehören, in den früheren Nummern aber theils noch gar nicht erwähnt, theils nicht mit der erforderlichen Genauigkeit formulirt worden sind.

Den Anfang mache ich mit der folgenden einfachen und sehr allgemeinen Betrachtung.

Wenn ein \(n\)-dimensionaler Theil \(H\) eines nach \(n\) Dimensionen ausgedehnten, stetigen, ebenen Raumes \(G_n\) eine Punktmenge \(P\) enthält, wobei \(H\) auch der ganze Raum \(G_n\) selbst sein kann, und wir zerlegen den Raumtheil \(H\) nach einem bestimmten, im Uebrigen beliebig gelassenen Gesetze in eine endliche oder unendliche Anzahl getrennter, in sich zusammenhängender, \(n\)-dimensionaler Theile:
\[H_1, H_2, \ldots, H_\nu, \ldots\]
(deren \emph{Inbegriff}, wenn er unendlich ist, nach \Go{de-f-M20-117}{Bd. XX, pag. 117} stets von der \emph{ersten Mächtigkeit} ist und folglich in der Form jener einfach unendlichen Reihe \((H_\nu)\) gedacht werden kann), wobei die gegenseitigen Begrenzungen der aneinanderstossenden Theile gehörig \emph{vergeben} sind, (so dass ein und derselbe Punkt von \(H\) \emph{einem} und \emph{nur einem} der Theile \(H_\nu\) desselben angehört), so zerfällt die Punktmenge \(P\) in eine entsprechende Anzahl von \emph{Theilmengen:}
\[P_1, P_2, \ldots, P_\nu, \ldots,\] \NFolio{M23}{454}wobei \(P_\nu\) derjenige \emph{Theil} von \(P\) ist, welcher mit allen seinen Punkten dem Gebiete \(H_\nu\) angehört; es kann also unter Umständen \(P_\nu\) gleich \emph{Null} sein, falls kein Punkt von \(P\) in den Raumtheil \(H_\nu\) fällt.

Wir wollen nun mit dem Buchstaben \(\Upsilon\) \emph{irgend eine Eigenschaft} oder \emph{Beschaffenheit} bezeichnen, welche von Punktmengen innerhalb \(G_n\) ausgesagt werden \emph{kann und die nur an die folgenden Voraussetzungen geknüpft ist:}

1) falls \(P\) irgend eine, in einem \emph{ganz im Endlichen} liegenden \(n\)-dimensionalen Theil \(H\) von \(G_n\) befindliche Punktmenge \emph{von der Beschaffenheit} \(\Upsilon\) ist und man zerlegt das Gebiet \(H\) in der oben besprochenen Weise nach irgend einem Gesetze in eine \emph{endliche} Anzahl \(m\) von Theilgebieten:
\[H_1, H_2, \ldots, H_{m-1}, H_m,\]
wodurch \(P\) in die Theilmengen:
\[P_1, P_2, \ldots, P_{m-1}, P_m\]
zerfällt, so \emph{soll dieselbe Beschaffenheit} \(\Upsilon\) auch \emph{wenigstens einer} von den Theilmengen \(P_1,\penalty300  P_2,\penalty300  \ldots,\penalty300  P_{m-1},\penalty300  P_m\) zukommen;

2) ist \(P\) irgend eine Punktmenge innerhalb \(G_n\), \emph{welcher die Beschaffenheit} \(\Upsilon\) zukommt und \(Q\) eine \emph{beliebige} andere Punktmenge innerhalb \(G_n\), welche mit \(P\) \emph{keinen} Punkt \emph{gemeinsam} hat, so soll die Menge \(P + Q\) \emph{stets auch} die Beschaffenheit \(\Upsilon\) haben.

Als einfachstes Beispiel einer \emph{Beschaffenheit} von Punktmengen, welche den Charakter \(\Upsilon\) haben, führe ich diejenige Beschaffenheit einer unendlichen Punktmenge an, wonach sie aus \emph{unendlich viel} Punkten besteht; offenbar genügt diese Beschaffenheit den beiden \emph{soeben formulirten} Voraussetzungen. Es gilt nun folgender Satz:

\Sp{Theorem} I. \emph{Ist \(H\) irgend ein ganz im Endlichen liegender \(n\)-dimensionaler Theil von \(G_n\) und \(P\) eine in \(H\) enthaltene Punktmenge von der Beschaffenheit \(\Upsilon\), so giebt es wenigstens einen Punkt \(g\) von \(H\) in solcher Lage, dass, wenn \(K_n\) irgend eine \(n\)-dimensionale Vollkugel mit dem Mittelpunkt \(g\) ist, derjenige Bestandtheil von \(P\), welcher in das Gebiet \(K_n\) fällt, stets die Beschaffenheit \(\Upsilon\) hat, der Radius der Vollkugel \(K_n\) mag so klein genommen werden, wie man wolle.}

Zum Beweise dieses Satzes zerlegt man das \emph{ganz im Endlichen liegende} Gebiet \(H\) nach irgend einem Gesetze in eine \emph{endliche} Anzahl von \(n\)-dimensionalen Theilgebieten, in deren jedem sämmtliche Distanzen von je zwei Punkten kleiner sind als 1; dass solches immer thunlich ist, sieht man leicht ein; von den entsprechenden Theilmengen, in welche hierbei \(P\) zerfällt, muss wenigstens eine die Beschaffenheit \(\Upsilon\) haben (wegen der Voraussetzung 1)\Sic{c138}, man wähle in gesetzmässiger Weise eine von diesen Theilmengen und bezeichne sie mit \(P_{(1)}\), den entsprechenden Theil von \(H\), in welchem \(P_{(1)}\) liegt, nennen wir \(H_{(1)}\).

\NFolio{M23}{455}Nun zerlege man ebenso das Gebiet \(H_{(1)}\) nach irgend einem \emph{Gesetze} in eine \emph{endliche} Anzahl von \(n\)-dimensionalen Theilgebieten, in deren jedem sämmtliche Distanzen kleiner sind als \(\frac{1}{2}\); von den entsprechenden Theilmengen, in welche hierbei \(P_{(1)}\) zerfällt, werde in gesetzmässiger Weise \emph{eine} genommen, die die Beschaffenheit \(\Upsilon\) hat, wir nennen sie \(P_{(2)}\) und den entsprechenden Theil von \(H_{(1)}\), in welchem \(P_{(2)}\) liegt, nennen wir \(H_{(2)}\); so fahren wir fort und erhalten eine gesetzmässige, \emph{unendliche} Reihe von \(n\)-dimensionalen Theilgebieten
\[H_{(1)}, H_{(2)}, \ldots, H_{(\nu-1)}, H_{(\nu)}, \ldots\]
von denen jedes in den vorhergehenden enthalten ist und wo sämmtliche in \(H_\nu\)\Sic{c139} vorkommenden Distanzen kleiner sind als \(\frac{1}{\nu}\); gleichzeitig haben wir eine gesetzmässige unendliche Reihe von Punktmengen:
\[P_{(1)}, P_{(2)}, \ldots, P_{(\nu-1)}, P_{(\nu)}, \ldots\]
von denen jede ein Bestandtheil der vorhergehenden ist und stets die Beschaffenheit \(\Upsilon\) hat; \(P_{(\nu)}\) ist derjenige Bestandtheil von \(P\), welcher mit allen Punkten dem Gebiete \(H_{(\nu)}\) angehört.~---

Nach einem bekannten Satze der arithmetischen Analysis giebt es nun einen \emph{ganz bestimmten} Punkt \(g\) von \(H\), der \emph{allen} den Theilgebieten \(H_{(\nu)}\) \emph{zugleich} angehört und \emph{hieraus} erkennt man leicht, dass dieser Punkt \(g\) eine \emph{Lage} hat, wie sie in unserem Theorem beschrieben worden ist.

Ich bemerke, dass die hier angewandte Beweismethode, welche wohl schwerlich durch eine wesentlich andere ersetzt werden kann, ihrem Kerne nach sehr alt ist; in neuerer Zeit findet man sie unter Anderem in gewissen zahlentheoretischen Untersuchungen bei \Name{Lagrange}, \Name{Legendre} und \Name{Dirichlet}, in \Name{Cauchy's} \emph{Cours d'analyse} (Note troisième) und in einigen Abhandlungen von \Name{Weierstrass} und \Name{Bolzano}; es scheint mir daher nicht richtig, sie vorzugsweise oder ausschliesslich auf \Name{Bolzano} zurückzuführen, wie solches in neuerer Zeit beliebt worden ist.

Es verdient ferner bemerkt zu werden, dass unsere Beweismethode von einigen Geometern angegriffen wird. Die hierzu benutzten Argumente sind höchst subtil; sie haben Viele in Verlegenheit gesetzt, eingeschüchtert und verwirrt, denen die Aufrechterhaltung der Beweisführung von grösster Wichtigkeit gewesen wäre. Die vorgekommenen Einwände sind jedoch ihrem Wesen nach nicht neu, sondern haben die grösste Aehnlichkeit mit jenen Paralogismen, die \Name{Zeno von Elea} gebraucht hat, um die Möglichkeit der Bewegung oder der Vielheit der Dinge in Zweifel zu ziehen (vergl. Aristoteles, Physik VI, 9). Solche Erscheinungen lassen sich in fast jedem Zeitalter nachweisen; im siebenzehnten Jahrhundert beispielsweise lebte in \Sp{Paris} ein gewisser \Name{Chevalier} \NFolio{M23}{456}\Name{de Méré}, welcher durch seine \Sp{Sophismen}, neben anderen Ursachen, dazu beigetragen hat, einem der grössten Geister Frankreichs, \Name{Pascal} die Beschäftigung mit der Mathematik völlig zu verleiden. Man findet hierüber sehr interessante Details in \Name{Bayle's} Dictionnaire historique et critique, im Artikel über \Name{Zeno von Sidon} (Schüler des \Name{Apollodorus}, nicht zu verwechseln mit jenem \Name{Eleaten Zeno}). Dieser Epikureische Philosoph ist durch ein Werk berühmt geworden, worin er die Gültigkeit der mathematischen Beweise angriff. Er erscheint daher als Vorläufer einer Richtung, welche sich heutzutage selbst „\Sp{Metamathematik}“ nennt. Der Stoiker \Name{Posidonius} hat gegen ihn ein Werk geschrieben, um seine wider die Mathematik gerichteten Angriffe zu nichte zu machen. Beide Bücher sind verloren gegangen.

\ShortRule
Eine sehr umfassende \emph{Classe} von Punktmengen bilden diejenigen, welche die \emph{erste} Mächtigkeit haben und die ich auch in den Nummern 1--4 \emph{abzählbare} Mengen genannt habe. Die letztere Ausdrucksweise \emph{kann} zwar im engeren Sinne auch ferner beibehalten werden, um diese Mengen von denen \emph{höherer} Mächtigkeit zu unterscheiden, ich habe aber in Nr. 5 (\Go{de-f-M21b-550}{Bd. XXI, pag. 550}) \emph{gezeigt} und \emph{hervorgehoben}\Sic{c140} dass man strenggenommen auch von den Mengen \emph{zweiter}, \emph{dritter} oder \emph{höherer} Mächtigkeit \emph{immer} sagen kann, sie seien \emph{abzählbar;} der \emph{Unterschied} ist nur der, dass während die Mengen \emph{erster} Mächtigkeit nur \emph{durch} (\emph{mit Hülfe von}) Zahlen der \emph{zweiten} Zahlenclasse abgezählt werden können, die \emph{Abzählung} bei Mengen \emph{zweiter} Mächtigkeit \emph{nur durch} Zahlen der \emph{dritten} Zahlenclasse, bei Mengen \emph{dritter} Mächtigkeit \emph{nur durch} Zahlen der \emph{vierten} Zahlenclasse u. s. w. erfolgen kann.

Denkt man sich \emph{beispielsweise} den Inbegriff \((\varphi)\) aller rationalen Zahlen die \(\geqq 0\) und \(\leqq 1\) nach dem in Borchardt's J. \Go{de-f-C84-250}{Bd. 84, p. 250} angegebenen Gesetze in die Form einer einfach unendlichen Reihe:
\[(\varphi_1, \varphi_2, \ldots, \varphi_\nu, \ldots)\]
gebracht, so bildet er in dieser Form eine „\emph{wohlgeordnete Menge}“ deren \emph{Anzahl} (nach den Definitionen von Annalen \Go{de-f-M21b-548}{Bd. XXI, p. 548} und p. 576) \emph{gleich} \(\omega\) ist.

Schreibt man aber denselben Inbegriff etwa in den beiden anderen \emph{Formen wohlgeordneter} Mengen:
\[\begin{gathered} (\varphi_2, \varphi_3, \ldots, \varphi_{\nu+1}, \ldots, \varphi_1), \\ (\varphi_1, \varphi_3, \ldots, \varphi_{2\nu-1}, \ldots, \varphi_2, \varphi_4, \ldots, \varphi_{2\nu}, \ldots) \end{gathered}\]
so kommen ihm in \emph{Bezug} auf diese Formen resp. die \emph{Anzahlen} \(\omega + 1\) und \(2\omega\) zu; und wenn \(\alpha\) \emph{irgend} eine Zahl der \emph{zweiten} Zahlenclasse ist, so lassen sich unzählig viele \emph{wohlgeordnete} Mengen denken, die ihrem \emph{Bestande} nach völlig übereinstimmen und zusammenfallen mit dem Inbegriffe \((\varphi)\), aber ihrer \emph{Form} nach die \emph{vorgeschriebene} Zahl \(\alpha\) zur \emph{Anzahl} haben.

\NFolio{M23}{457}Durch Umformung einer \emph{wohlgeordneten} Menge wird, wie ich dies in Nr. 5 wegen seiner Wichtigkeit wiederholt hervorgehoben habe, \emph{nicht} ihre \emph{Mächtigkeit} geändert, wohl aber kann dadurch ihre \emph{Anzahl} eine andere werden.

Ganz ebenso lässt sich irgend eine Menge \((\psi)\) der \emph{zweiten Mächtigkeit zunächst} in die Form einer wohlgeordneten Menge:
\[(\psi_\omega, \psi_{\omega+1}, \ldots, \psi_\alpha, \ldots)\]
bringen, worin \(\alpha\) sämmtliche Zahlwerthe der \emph{zweiten} Zahlenclasse anzunehmen hat; in \emph{dieser} Form ist ihre \emph{Anzahl} gleich \(\Omega\), wo \(\Omega\) die \emph{erste}, d. h. \emph{kleinste} Zahl der \emph{dritten} Zahlenclasse ist; \emph{dieselbe} Menge \((\psi)\) lässt sich aber auch, wenn \(\mathrm{A}\) \emph{irgend} eine \emph{vorgegebene} Zahl der \emph{dritten} Zahlenclasse ist, auf unzählig viele Weisen in die Form einer \emph{wohlgeordneten Menge} bringen, welche \emph{durch} die Zahl \(\mathrm{A}\) \emph{abgezählt} wird, u. s. w.~---

Die \emph{Frage}, durch \emph{welche} Umformungen einer wohlgeordneten Menge ihre Anzahl \emph{geändert} wird, durch welche \emph{nicht}, lässt sich einfach so beantworten, dass diejenigen und nur diejenigen Umformungen die Anzahl \emph{ungeändert} lassen, welche sich zurückführen lassen auf eine endliche oder unendliche Menge von Transpositionen, d. h. von \emph{Vertauschungen je zweier Elemente.}~---

Ich will nun zwei Sätze über Punktmengen \emph{erster} Mächtigkeit formuliren, welche in der Mengenlehre häufig angewandt werden:

\Sp{Theorem} II. \emph{Ist eine im unendlichen Raume \(G_n\) verbreitete Punktmenge \(P\) so beschaffen, dass, wenn \(H\) irgend ein ganz im Endlichen befindlicher Theil von \(G_n\) ist, der zu \(H\) gehörige Bestandtheil von \(P\) endlich ist oder die \Sp{erste} Mächtigkeit besitzt, so hat auch \(P\) selbst die erste Mächtigkeit, (es sei denn, dass \(P\) endlich ist).}

Der Beweis kann auf verschiedene Weisen dadurch geführt werden, dass man \(G_n\) in eine unendliche Anzahl von gesonderten \(n\)-dimensionalen Theilen:
\[H_1, H_2, \ldots, H_\nu, \ldots\]
zerlegt, von denen jeder ganz im Endlichen liegt; dadurch zerfällt \(P\) in eine unendliche Anzahl von Theilmengen:
\[P_1, P_2, \ldots, P_\nu, \ldots;\]
da jede von diesen entweder endlich oder von der ersten Mächtigkeit ist, so gilt ein gleiches von ihrer Zusammenfassung, welche nichts anderes als \(P\) ist. (M. v. \Go{de-f-M20-117}{Bd. XX, pag. 117} oben).

\Sp{Theorem} III. \emph{Es sei \(Q\) irgend eine Punktmenge innerhalb \(G_n\), \(Q^{(1)}\) ihre erste Ableitung und \(R\) eine Punktmenge, welche mit \(Q\) und ebenso mit \(Q^{(1)}\) keinen Punkt gemeinsam und ausserdem eine solche Beschaffenheit hat, dass, wenn \(H\) irgend ein Theil von \(G_n\) ist, der weder Punkte von \(Q\) noch Punkte von \(Q^{(1)}\) enthält, alsdann der zum Gebiete \(H\)} \NFolio{M23}{458}\emph{gehörige Bestandtheil von \(R\) endlich ist oder die erste Mächtigkeit hat, so ist auch \(R\) selbst endlich oder von der ersten Mächtigkeit.}

\Sp{Beweis}. Sei \(\varrho\) irgend eine positive Grösse; um jeden Punkt \(q\) von \(\mathfrak{M}(Q, Q^{(1)})\) als Mittelpunkt werde eine \(n\)-dimensionale Vollkugel \(K(q, \varrho)\) gedacht, wobei wir die \((n - 1)\)-dimensionale Grenze derselben zu ihr mitrechnen. Diese sämmtlichen Vollkugeln \(K(q, \varrho)\) können theilweise in einander eindringen, bestimmen jedoch in ihrer \emph{Gesammtheit} einen \emph{gewissen} zusammenhängenden oder nicht zusammenhängenden \(n\)-dimensionalen Theil des Raumes \(G_n\); diesen Theil, nach der Ausdrucksweise von Nr. 2 d. Abh., Annalen \Go{de-f-M17-355}{Bd. XVII, pag. 355} das \emph{kleinste gemeinschaftliche Multiplum} aller \(K(q, \varrho)\) bei festem \(\varrho\), in Zeichen: \(\mathfrak{M}(K(q, \varrho))\) wollen wir \(\Pi(\varrho)\) und die Differenz \(G_n - \Pi(\varrho)\) wollen wir \(H(\varrho)\) nennen. \(H(\varrho)\) enthält alsdann weder Punkte von \(Q\), noch solche von \(Q^{(1)}\); ist \(\varrho' < \varrho\) so ist immer \(H(\varrho)\) ein Bestandtheil von \(H(\varrho')\).

Unter Umständen kann \(H(\varrho)\) gleich Null sein, man sieht aber in unserm Falle, wo \(R\) von Null verschieden ist und weder mit \(Q\) noch mit \(Q^{(1)}\) Punkte gemein hat, dass, wenn \(\varrho\) unter eine gewisse Grenze der Kleinheit sinkt, \(H(\varrho)\) ein von Null verschiedener, \(n\)-dimensionaler Theil von \(G_n\) ist, dem seiner Definition nach seine \emph{Grenze} nicht zugehörig anzusehen ist.

Man erkennt aber auch ferner, dass, wenn \(r\) \emph{irgend} ein Punkt von \(R\) ist, alsdann durch hinreichende Verkleinerung von \(\varrho\) immer bewirkt werden kann, dass dieser Punkt \(r\) zum Gebiete \(H(\varrho)\) gehört. Denn da \(R\) keinen Punkt mit \(Q\) und \(Q^{(1)}\) gemeinsam hat, so können an \(r\) Punkte von \(Q\) nicht beliebig nahe herantreten. Bezeichnet man daher mit \(\varepsilon(r)\) die \emph{untere} Grenze der Entfernungen zwischen \(r\) und den Punkten von \(Q\), \emph{so ist \(\varepsilon(r)\) von Null verschieden.}

Nimmt man nun \(\varrho < \varepsilon(r)\), so muss nothwendig der Punkt \(r\) ausserhalb des Gebietes \(\Pi(\varrho)\) liegen und daher zum Gebiete \(H(\varrho)\) gehören. Man denke sich nun folgende unendliche Reihe von Raumgebieten:
\[\begin{gathered} H(1), \quad \left(H\left(\frac{1}{2}\right) - H(1)\right), \quad \left(H\left(\frac{1}{3}\right) - H\left(\frac{1}{2}\right)\right), \ldots, \\ \left(H\left(\frac{1}{\nu}\right) - H\left(\frac{1}{\nu - 1}\right)\right), \ldots, \end{gathered}\]
so wird nach dem soeben Bewiesenen jeder Punkt \(r\) von \(R\) einem \emph{ganz bestimmten} von diesen Gebieten angehören. Der Bestandtheil \(R_\nu\) von \(R\), welcher einem beliebigen Gliede dieser Reihe:
\[\left(H\left(\frac{1}{\nu}\right) - H\left(\frac{1}{\nu - 1}\right)\right)\]
angehört, ist, weil das Gebiet:
\[H\left(\frac{1}{\nu}\right) - H\left(\frac{1}{\nu - 1}\right)\] \NFolio{M23}{459}keinen Punkt von \(Q\) oder \(Q^{(1)}\) enthält, der \emph{Voraussetzung} unseres Theorems gemäss, \emph{endlich} oder von der \emph{ersten Mächtigkeit.} Folglich ist auch \(R\), d. h. die Gesammtheit der Punkte von \(R_1,\penalty300  R_2,\penalty300  \ldots,\penalty300  R_\nu,\penalty300  \ldots\) \emph{endlich} oder \emph{von der ersten Mächtigkeit.} w. z. b. w.

\Head{\SecMark{M23-s16}{§ 16}§ 16.}
\Sp{Theorem} A\Fn{M. v. Acta math. t. II, pag. 409.}. \emph{Eine in einem stetigen, \(n\)-dimensionalen Gebiete \(G_n\) enthaltene Punktmenge \(P\) kann, wenn sie von der \Sp{ersten} Mächtigkeit ist, nie eine \Sp{perfecte} Punktmenge sein.}

\Sp{Beweis}. Unter einer \emph{perfecten} Punktmenge in einem stetigen Gebiete \(G_n\) verstehe ich eine Menge \(S\) von solcher Beschaffenheit, dass ihre \emph{erste Ableitung} \(S^{(1)}\) völlig mit ihr identisch ist, so dass:
\[S^{(1)} \equiv S.\]
In Folge dessen ist auch \emph{jede} höhere Ableitung \(S^{(\alpha)}\) von \(S\) mit \(S\) identisch.

Ist also \(s\) \emph{irgend} ein \emph{Punkt} einer \emph{perfecten} Menge \(S\), so ist \(s\) gleichzeitig ein \emph{Grenzpunkt} von \(S\) und ist \(s'\) \emph{irgend} ein \emph{Grenzpunkt} von \(S\), d. h. irgend ein \emph{Punkt} von \(S^{(1)}\), so ist \(s'\) gleichzeitig auch ein \emph{zu \(S\) gehöriger Punkt.}~---

Dies vorausgeschickt sei \(P\) irgend eine Punktmenge \emph{erster Mächtigkeit} innerhalb des Gebietes \(G_n\), so können wir uns die sämmtlichen Punkte \(p\) von \(P\) in die Form:
\[p_1, p_2, \ldots, p_\nu, \ldots\]
einer einfach unendlichen Reihe \((p_\nu)\) gebracht denken. Um nun zu zeigen, dass \(P\) \emph{nicht} eine \emph{perfecte} Menge sein kann, wollen wir voraussetzen, dass \emph{jeder} Punkt \(p_\nu\) von \(P\) ein \emph{Grenzpunkt} von \(P\) ist und \emph{alsdann beweisen}, dass immer gewisse andere \emph{Grenzpunkte} \(p'\) von \(P\) vorkommen müssen, die nicht zugleich \emph{Punkte} von \(P\) sind, oder, was dasselbe ist, die mit keinem der Punkte \(p_\nu\) zusammenfallen. Hiermit wird unser Theorem vollkommen bewiesen sein; denn wäre \(P\) eine \emph{perfecte} Menge, so müsste \emph{nicht nur} jeder Punkt \(p_\nu\) von \(P\) ein \emph{Grenzpunkt} von \(P\) sein, sondern es müsste auch umgekehrt \emph{jeder Grenzpunkt} \(p'\) von \(P\) ein zu \(P\) gehöriger Punkt \(p_\nu\) sein.

Man nehme \(p_1\) zum Mittelpunkt eines \emph{sphärischen Gebildes} von \((n - 1)\) Dimensionen innerhalb \(G_n\) und gebe demselben den Radius \(\varrho_1 = 1\); wir wollen dieses sphärische Gebilde mit \(K_1\) bezeichnen. Von allen Punkten der Reihe \((p_\nu)\), welche auf \(p_1\) folgen, sei \(p_{i_2}\) der erste (d. h. mit dem kleinsten Index versehene) von allen, die in das \emph{Innere} der Sphäre \(K_1\) fallen; dass solche Punkte in unzähliger Menge in der Reihe \((p_\nu)\) vorkommen, ist deshalb nothwendig, weil unserer obigen Voraussetzung nach \(p_1\) ein Grenzpunkt der Menge \((p_\nu)\) ist.

\NFolio{M23}{460}Wir bezeichnen mit \(\sigma_1\) den \emph{Abstand} der beiden Punkte \(p_1\) und \(p_{i_2}\) und nehmen \(p_{i_2}\) zum Mittelpunkt einer \emph{zweiten} Sphäre \(K_2\), deren Radius \(\varrho_2\) durch die Bedingung bestimmt ist, \emph{gleich} der \emph{kleinsten} von den beiden Grössen:
\[\frac{1}{2} \sigma_1 \text{ und } \frac{1}{2} (\varrho_1 - \sigma_1)\]
zu sein.

Es liegt alsdann die Sphäre \(K_2\) \emph{ganz} im \emph{Innern} von \(K_1\) und die Punkte: \(p_1,\penalty300  p_2,\penalty300  \ldots,\penalty300  p_{i_2-1}\) der Reihe \((p_\nu)\) liegen offenbar sämmtlich \emph{ausserhalb} der Sphäre \(K_2\); wir heben ferner hervor, dass der Radius \(\varrho_2\) von \(K_2\) kleiner ist als \(\frac{1}{2}\).

Ebenso sei \(p_{i_3}\) der erste unter den auf \(p_{i_2}\) folgenden Punkten der Reihe \((p_\nu)\), welcher in das \emph{Innere} der Sphäre \(K_2\) fällt; solcher Punkte von \((p_\nu)\), die in das Innere der Sphäre \(K_2\) fallen, giebt es nämlich unendlich viel, weil der Mittelpunkt \(p_{i_2}\) von \(K_2\) ein \emph{Grenzpunkt} der Menge \((p_\nu)\) sein soll; den \emph{Abstand} der beiden Punkte \(p_{i_2}\) und \(p_{i_3}\) nennen wir \(\sigma_2\) und nehmen \(p_{i_3}\) zum \emph{Mittelpunkt} einer \emph{dritten Sphäre} \(K_3\), deren Radius \(\varrho_3\) die \emph{kleinste} von den beiden Grössen:
\[\frac{1}{2} \sigma_2 \text{ und } \frac{1}{2} (\varrho_2 - \sigma_2)\]
ist. Die Sphäre \(K_3\) fällt alsdann \emph{ganz} in das \emph{Innere} der Sphäre \(K_2\) und die Punkte:
\[p_1, p_2, \ldots, p_{i_3-1}\]
der Reihe \((p_\nu)\) sind alle \emph{ausserhalb} der Sphäre \(K_3\) gelegen; der Radius \(\varrho_3\) von \(K_3\) ist offenbar kleiner als \(\frac{1}{4}\).

Nach dem schon hieraus \emph{sichtbaren Gesetze} wird eine \emph{unendliche} Reihe von Sphären:
\[K_1, K_2, \ldots, K_\nu, \ldots\]
erhalten, die in Beziehung steht zu einer bestimmten unendlichen Reihe von \emph{wachsenden ganzen} Zahlen:
\[1 < i_1 < i_2 < \cdots < i_\nu < i_{\nu+1} < \cdots\text{\Sic{c141}}\]

Jede Sphäre \(K_\nu\) fällt \emph{ganz} in das \emph{Innere} der vorangehenden Sphäre \(K_{\nu-1}\).

Das \emph{Centrum} \(p_{i_\nu}\) der Sphäre \(K_\nu\) ist definirt als der erste in der Reihe \((p_\nu)\) \emph{auf \(p_{i_{\nu-1}}\) folgende Punkt}, der in das Innere der Sphäre \(K_{\nu-1}\) zu liegen kommt (wobei wieder zu bemerken ist, dass \(p_{i_{\nu-1}}\), der Mittelpunkt von \(K_{\nu-1}\), ein \emph{Grenzpunkt} von \(P\) ist); der Radius \(\varrho_\nu\) der Sphäre \(K_\nu\) ist definirt als die \emph{kleinste} von beiden Grössen:
\[\frac{1}{2} \sigma_{\nu-1} \text{ und } \frac{1}{2} (\varrho_{\nu-1} - \sigma_{\nu-1}),\]
wobei \(\sigma_{\nu-1}\) die \emph{Distanz} der beiden Punkte \(p_{i_{\nu-1}}\) und \(p_{i_\nu}\) ist.

\NFolio{M23}{461}Die Punkte \(p_1,\penalty300  p_2,\penalty300  \ldots,\penalty300  p_{i_{\nu-1}}\)\Sic{c142} fallen, wie man leicht sieht, \emph{ausserhalb} der Sphäre \(K_\nu\) und man hat:
\[\varrho_\nu \leqq \frac{1}{2^{\nu-1}}.\]
Es \emph{werden} daher die Radien der Sphären \(K_\nu\) \emph{mit wachsendem \(\nu\) unendlich klein}; hieraus, und weil immer \(K_\nu\) \emph{ganz} in das Innere von \(K_{\nu-1}\) fällt, folgt nach einem bekannten Hauptsatze der Grössenlehre, dass die Mittelpunkte \(p_{i_\nu}\) der Sphäre \(K_\nu\) mit wachsendem \(\nu\) gegen einen bestimmten Grenzpunkt convergiren, den wir \(p'\) nennen wollen, so dass:
\[\lim_{\nu=\omega} (p_{i_\nu}) = p',\]
\(p'\) ist offenbar ein \emph{Grenzpunkt} von \(P\), weil die Punkte \(p_{i_\nu}\) sämmtlich zu \(P\) gehören. Andrerseits überzeugt man sich aber, dass \(p'\) \emph{nicht als Punkt zu \(P\) gehören kann;} denn sonst würde für einen gewissen Werth des Index \(n\) die Gleichung statthaben:
\[p' = p_n;\]
sie ist aus dem Grunde \emph{unmöglich}, weil \(p'\) in das \emph{Innere} der Sphären \(K_\nu\) fällt, wie gross auch \(\nu\) sei, dagegen \(p_n\) \emph{ausserhalb} der Sphären \(K_\nu\) liegt, sobald nur \(\nu > n\) genommen wird.

Auf solche Weise haben wir gezeigt, dass eine Punktmenge \(P\) von der \emph{ersten Mächtigkeit niemals} eine \emph{perfecte} Menge sein kann.

\Sp{Theorem} B. \emph{Ist \(\alpha\) irgend eine Zahl der \Sp{ersten} oder \Sp{zweiten} Zahlenclasse und \(P\) innerhalb \(G_n\) eine Punktmenge von solcher Beschaffenheit, dass:}
\[P^{(\alpha)} \equiv 0,\]
\emph{so ist \(P^{(1)}\) sowohl wie auch \(P\) von der ersten Mächtigkeit, es sei denn, dass \(P\) resp. \(P^{(1)}\) endliche Mengen sind.}

\Sp{Beweis}. Die \emph{erste} Ableitung einer Punktmenge \(P\) ist eine bestimmte neue Menge \(P^{(1)}\), nämlich die Menge \emph{aller} Grenzpunkte von \(P\); unter der \emph{zweiten} Ableitung \(P^{(2)}\) von \(P\) verstanden wir die \emph{erste} Ableitung von \(P^{(1)}\) und allgemein unter der \(\nu^{\text{ten}}\) Ableitung \(P^{(\nu)}\) die \emph{erste} Ableitung von \(P^{(\nu-1)}\).

Die Ableitung \(P^{(2)}\) ist, wie leicht zu sehen, stets mit allen ihren Punkten in \(P^{(1)}\) enthalten und allgemein ist \(P^{(\nu)}\) ein \emph{Bestandtheil} aller Ableitungen \(P^{(1)},\penalty300  P^{(2)},\penalty300  \ldots,\penalty300  P^{(\nu-1)}\), welche ihr vorangehen.

Wir sahen aber auch, dass die \emph{für die Erforschung der Natur einer Punktmenge \(P\) so wichtige Begriffsbildung} von Ableitungen verschiedener Ordnung durch die soeben erwähnten Ableitungen mit \emph{endlicher} Ordnungszahl \(\nu\) \emph{keineswegs} ihren Abschluss findet, dass es vielmehr im Allgemeinen \emph{nothwendig} ist, aus \(P\) \emph{abgeleitete} Mengen mit in die Betrachtung zu ziehen, welche sich \emph{naturgemäss} als Ableitungen der Menge \(P\) auffassen lassen, deren \emph{Ordnungen} durch bestimmte \NFolio{M23}{462}\emph{transfinite} Zahlen der \emph{zweiten}, \emph{dritten} Zahlenclasse u. s. w. characterisirt werden.

In Wirklichkeit stellt sich zwar, wie aus den später folgenden Theoremen aufs bestimmteste hervorgehen wird, die Sache so, dass bei den Punktmengen innerhalb eines beliebigen Gebietes \(G_n\) strenggenommen nur diejenigen \emph{Ableitungen} eine Rolle spielen, deren Ordnungszahl der \emph{ersten} oder \emph{zweiten} Zahlenclasse angehört. Es zeigt sich nämlich die \emph{höchst merkwürdige Thatsache}, dass für \emph{jede} Punktmenge \(P\) \emph{von einer gewissen Ordnungszahl \(\alpha\)} an, welche der \emph{ersten} oder \emph{zweiten} Zahlenclasse, jedoch \emph{keiner} höheren Zahlenclasse angehört, die Ableitung \(P^{(\alpha)}\) entweder 0 oder eine \emph{perfecte} Menge wird; daraus folgt, dass die Ableitungen höherer Ordnung als \(\alpha\) mit der Ableitung \(P^{(\alpha)}\) sämmtlich identisch sind, ihre Inbetrachtnahme daher \emph{überflüssig} wird.

Nichtsdestoweniger sind wir im Stande formell (d. h. dem Begriffe nach) Ableitungen einer Punktmenge \(P\) zu definiren, deren Ordnungszahlen \emph{beliebig hohen} Zahlenclassen angehören, vorausgesetzt, dass diese Zahlenclassen vorher ordnungsmässig definirt sind. --- Die Begriffe der Ableitungen mit \emph{transfiniter} Ordnungszahl ergeben sich \emph{successive in derselben Folge wie die transfiniten Zahlen selbst.}

Zunächst erhält man:
\[P^{(\omega)} \equiv \mathfrak{D}(P^{(1)}, P^{(2)}, \ldots, P^{(\nu)}, \ldots),\]
wo das Zeichen \(\mathfrak{D}\) die Bedeutung hat, welche ich ihm in \Go{de-f-M17-355}{Bd. XVII, pag. 355} gegeben habe.

Sodann erhalten wir \(P^{(\omega+1)}\) als die erste Ableitung von \(P^{(\omega)}\), \(P^{(\omega+2)}\) als die erste Ableitung von \(P^{(\omega+1)}\) u. s. w. Ist \(\gamma\) \emph{irgend eine transfinite} Zahl der \emph{zweiten} oder einer \emph{höheren} Zahlenclasse, so gründet sich der Begriff \(P^{(\gamma)}\) auf die Begriffe der Ableitungen von \emph{niedrigerer} Ordnung als \(\gamma\) wie folgt: ist \(\gamma\) eine transfinite Zahl der \emph{ersten} Art, d. h. eine solche Zahl, welche einen ihr \emph{nächst kleineren} Nachbar hat, den wir \(\gamma_{-1}\) nennen, so ist \(P^{(\gamma)}\) definirt als die \emph{erste Ableitung} von \(P^{(\gamma_{-1})}\); ist hingegen \(\gamma\) eine transfinite Zahl der \emph{zweiten} Art, d. h. eine solche Zahl, welche in der Reihe der ganzen Zahlen \emph{keinen nächst vorangehenden} Nachbar hat (wie beispielsweise die Zahlen \(\omega\), \(\omega^\omega\) oder \(\omega^{\omega^\omega} + \omega^2\)), so geschieht die Definition von \(P^{(\gamma)}\) mittelst der Formel:
\[P^{(\gamma)} \equiv \mathfrak{D}(P^{(1)}, P^{(2)}, \ldots, P^{(\gamma')}, \ldots),\]
worin \(\gamma'\) alle ganzen Zahlenwerthe, die \emph{kleiner} sind als \(\gamma\), zu erhalten hat.

Jedes \(P^{(\gamma)}\) wird daher ein bestimmter \emph{Bestandtheil} von \(P^{(\gamma')}\), falls \(\gamma' < \gamma\), so dass, unter letzterer Voraussetzung die Differenz:
\[P^{(\gamma')} - P^{(\gamma)}\]
gleichfalls die Bedeutung einer bestimmten in \(P^{(1)}\) enthaltenen Punktmenge hat, nämlich derjenigen Menge, welche übrig bleibt, wenn \NFolio{M23}{463}man von \(P^{(\gamma')}\) die sämmtlichen der Menge \(P^{(\gamma)}\) angehörigen Punkte entfernt.

Aus diesen Erklärungen ergiebt sich unmittelbar die Richtigkeit folgender Gleichung, die gültig ist für jede Zahl \(\gamma\), mag diese endlich oder überendlich sein:
\[P^{(1)} \equiv \sum_{\gamma'} (P^{(\gamma'} - P^{(\gamma'+1)}) + P^{(\gamma)},\text{\Sic{c143}} \tag{1}\]
wo \(\gamma'\) einen veränderlichen Index bedeutet, der alle ganzzahligen Werthe von 1 an zu erhalten hat, die kleiner sind als die \emph{gegebene} Zahl \(\gamma\).~---

Dies Alles vorausgeschickt, sei nun \(\alpha\) irgend eine ganze Zahl der \emph{ersten} oder \emph{zweiten} Zahlenclasse und \(P\) eine Punktmenge von solcher Beschaffenheit, dass:
\[P^{(\alpha)} \equiv 0.\]

Es soll gezeigt werden, dass \(P^{(1)}\) und daher auch \(P\) (vergl. \Go{de-f-M21a-53}{Bd. XXI, pag. 53}) von der \emph{ersten} Mächtigkeit sind.

Zu dem Ende wenden wir obige Formel (1) an, indem wir darin \(\gamma = \alpha\) voraussetzen und haben:
\[P^{(1)} \equiv \sum_{\alpha'} (P^{(\alpha')} - P^{(\alpha'+1)}),\]
wo \(\alpha'\) ein veränderlicher Index ist, der alle ganzen Zahlen von 1 an zu durchlaufen hat, die \emph{kleiner} sind als \(\alpha\).

Das auf der \emph{rechten} Seite eigentlich noch hinzukommende Glied \(P^{(\alpha)}\) fällt hier nämlich fort, weil es gleich 0 \emph{vorausgesetzt} ist.

\emph{Jedes} Glied unserer Summe auf der Rechten:
\[P^{(\alpha')} - P^{(\alpha'+1)}\]
bildet eine \emph{isolirte} Menge (vergl. \Go{de-f-M21a-51}{Bd. XXI, pag. 51}) und ist \emph{daher}, wie an der soeben citirten Stelle gezeigt worden ist, falls sie aus unendlich viel Punkten besteht, von der \emph{ersten Mächtigkeit.}

Der \emph{Inbegriff aller} Glieder unserer Summe ist gleichfalls (falls er nicht \emph{endlich} ist) von der \emph{ersten} Mächtigkeit, weil nach der Definition der \emph{zweiten} Zahlenclasse der Inbegriff aller Zahlen \(\alpha'\), welche kleiner sind als eine \emph{bestimmte} transfinite Zahl \(\alpha\) der zweiten Zahlenclasse die \emph{erste} Mächtigkeit hat. (M. vergl. \Go{de-f-M21b-579}{Bd. XXI, pag. 579}.)

Achtet man nun auf den in \Go{de-f-M20-117}{Bd. XX, pag. 117}, oben, angeführten Satz, so folgt aus dem eben gesagten unmittelbar, dass \(P^{(1)}\) und daher auch \(P\) von der \emph{ersten Mächtigkeit} sind, falls diese Mengen nicht aus einer \emph{endlichen} Anzahl von Punkten bestehen.~---

\Sp{Theorem} C. \emph{Ist \(P\) eine innerhalb \(G_n\) gelegene Punktmenge von solcher Beschaffenheit, dass ihre \Sp{erste} Ableitung \(P^{(1)}\) von der \Sp{ersten Mächtigkeit} ist, so giebt es immer Zahlen \(\gamma\) der \Sp{ersten} oder \Sp{zweiten}} \NFolio{M23}{464}\emph{Zahlenclasse derart, dass \(P^{(\gamma)}\) gleich Null wird und von allen solchen Zahlen \(\gamma\) giebt es eine kleinste \(\alpha\).}

\Sp{Beweis}. In der Formel (1) von \Go{de-M23-s16}{§ 16} werde die Zahl \(\gamma = \Omega\) gesetzt, wo unter \(\Omega\) die \emph{kleinste} Zahl der \emph{dritten} Zahlenclasse verstanden wird. (M. vergl. \Go{de-f-M21b-582}{Bd. XXI, pag. 582}).

Man hat alsdann:
\[P^{(1)} \equiv \sum_{\gamma} (P^{(\gamma)} - P^{(\gamma+1)}) + P^{(\Omega)}, \tag{2}\]
worin der Buchstabe \(\gamma\) \emph{alle} Zahlen der \emph{ersten} und \emph{zweiten} Zahlenclasse durchläuft.

In unserem Theorem wird vorausgesetzt, dass \(P^{(1)}\) von der \emph{ersten} Mächtigkeit sei; in Folge dessen sind alle höheren Ableitungen \(P^{(\gamma)}\), \emph{weil} sie in \(P^{(1)}\) \emph{aufgehen}, gleichfalls von der \emph{ersten} Mächtigkeit, wofern sie nicht aus einer \emph{endlichen} Anzahl von Punkten bestehen; es kann daher die Differenz:
\[(P^{(\gamma)} - P^{(\gamma+1)})\]
nicht anders gleich Null werden, als indem \(P^{(\gamma)}\) und daher auch \(P^{(\gamma+1)}\) Null werden; denn im andern Falle wäre \(P^{(\gamma)}\), wegen:
\[P^{(\gamma)} \equiv P^{(\gamma+1)}\]
eine \emph{perfecte} Menge, was dem \emph{Satze A} widersprechen würde.

Wären daher sämmtliche Ableitungen \(P^{(\gamma)}\), wie hoch wir auch \(\gamma\) innerhalb der \emph{ersten} oder der \emph{zweiten} Classe annehmen, von Null verschieden, so würden auch sämmtliche Glieder:
\[(P^{(\gamma)} - P^{(\gamma+1)})\]
der Summe auf der Rechten unserer Gleichung (2) von Null verschieden sein.

Der Inbegriff \emph{aller} dieser Glieder, oder, was dasselbe bedeutet, der Inbegriff aller \emph{ganzen} Zahlen der \emph{ersten} und \emph{zweiten} Zahlenclasse zusammengenommen hat die \emph{zweite} Mächtigkeit. (M. vergl. \Go{de-f-M21b-579}{Bd. XXI, pag. 579} u. f.) Wir würden daher auf der rechten Seite unserer Gleichung (2) eine Punktmenge stehen haben, die sicherlich von \emph{höherer} Mächtigkeit wäre, als die linke Seite unserer Gleichung, welche der Voraussetzung nach von der \emph{ersten} Mächtigkeit ist.

Es führt also die Annahme, dass sämmtliche Ableitungen \(P^{(\gamma)}\) (unter \(\gamma\) eine Zahl der \emph{ersten} oder \emph{zweiten} Zahlenclasse verstanden) von Null verschieden seien, zu einem \emph{offenbaren} Widerspruche mit der Voraussetzung, dass \(P^{(1)}\) die erste Mächtigkeit hat.

Daher \emph{muss} es Zahlen \(\gamma\) der \emph{ersten} oder \emph{zweiten} Zahlenclasse geben, so dass:
\[P^{(\gamma)} \equiv 0,\]
und von allen solchen Zahlen \(\gamma\) muss es eine kleinste \(\alpha\) geben, weil der \emph{allgemeine} Satz besteht, dass in jedem \emph{irgendwie definirten Inbegriffe} \NFolio{M23}{465}von ganzen Zahlen, die der ersten oder zweiten (oder auch einer höheren) Zahlenclasse angehören, ein \emph{Minimum}, d. h. eine Zahl vorhanden sein muss, die \emph{kleiner} ist, als alle übrigen Zahlen desselben Inbegriffes. (M. vergl. \Go{de-f-M21b-581}{Bd. XXI, pag. 581}).

\Sp{Theorem} D. \emph{Ist \(P\) eine innerhalb \(G_n\) gelegene Punktmenge von solcher Beschaffenheit, dass ihre erste Ableitung \(P^{(1)}\) eine höhere Mächtigkeit als die erste hat, so giebt es immer Punkte, welche allen Ableitungen \(P^{(\alpha)}\) zugleich angehören, wo \(\alpha\) irgend eine Zahl der ersten oder zweiten Zahlenclasse ist und der Inbegriff aller dieser Punkte, der nichts anderes ist als \(P^{(\Omega)}\), ist stets eine perfecte Punktmenge.}

\Sp{Beweis}. Dass es immer unter der gemachten Voraussetzung über \(P^{(1)}\) solche Punkte giebt, die gleichzeitig allen Ableitungen \(P^{(\alpha)}\) angehören, erkennt man aus Theorem I in \Go{de-M23-s15}{§ 15}, wenn man ausserdem Theorem B dieses Paragraphen berücksichtigt. In Folge des letzteren hat nämlich \(P\) die Beschaffenheit, dass alle ihre Ableitungen \(P^{(\alpha)}\), wie hoch wir auch \(\alpha\) in der zweiten Zahlenclasse annehmen, \emph{von Null verschieden sind.} Diese Beschaffenheit von \(P\) genügt den \emph{beiden} Voraussetzungen einer Beschaffenheit, welche in Theorem I durch den Buchstaben \(\Upsilon\) bezeichnet wurde; folglich giebt es nach diesem Satze \emph{wenigstens} einen Punkt, wir wollen ihn \(s\) nennen, von solcher Lage, dass wenn wir ihn zum Mittelpunkte einer Vollkugel \(K(\varrho)\) mit dem Radius \(\varrho\) nehmen, der \emph{Bestandtheil} \(P(\varrho)\) von \(P\), welcher in diese Vollkugel fällt, ebenfalls die Beschaffenheit hat, dass alle seine Ableitungen \(P^{(\alpha)}(\varrho)\) von Null verschieden sind, wie klein auch \(\varrho\) gewählt werden möge; ist daher \(\alpha\) irgend eine ganze, zur ersten oder zweiten Zahlenclasse gehörige Zahl, so ist (da \(P^{(\alpha)}(\varrho)\) ein Bestandtheil von \(P^{(\alpha)}\) und da es somit in jeder Nähe von \(s\) Punkte von \(P^{(\alpha)}\) giebt) \(s\) ein \emph{Grenzpunkt} von \(P^{(\alpha)}\), also ein \emph{Punkt} von \(P^{(\alpha+1)}\); nun ist aber \(P^{(\alpha+1)}\) ein Bestandtheil von \(P^{(\alpha)}\), daher also auch \(s\) ein Punkt von \(P^{(\alpha)}\). Der Punkt \(s\) gehört also allen Ableitungen \(P^{(\alpha)}\) zugleich an.

Fassen wir nun den Inbegriff \(S = P^{(\Omega)}\) aller Punkte \(s\) in's Auge, welche sämmtlichen Ableitungen \(P^{(\alpha)}\) zugleich angehören, so überzeugt man sich leicht, dass dieser Inbegriff \(S\) eine perfecte Menge bildet. In der That muss jeder Punkt \(s\) von \(S\) ein Grenzpunkt von \(S\) sein. Wäre dies nämlich nicht der Fall, so könnte man um \(s\) als Mittelpunkt eine Vollkugel \(K(\varrho, s)\) mit hinreichend kleinem Radius \(\varrho \leqq \varepsilon\) legen, so dass der Theil \(P^{(1)}(\varrho, s)\) von \(P^{(1)}\), welcher dieser Vollkugel angehört, eine Ableitung \(P^{(\Omega)}(\varrho, s)\) hat, die aus dem einzigen Punkte \(s\) besteht; es sei \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots,\penalty300  \varepsilon_\nu,\penalty300  \cdots\) eine Reihe von abnehmenden, beliebig klein werdenden Grössen, welche alle kleiner sind als \(\varepsilon\), so dass dem soeben gemeinten \(\varrho\) nach einander die Werthe \(\varepsilon,\penalty300  \varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots,\penalty300  \varepsilon_\nu,\penalty300  \cdots\) gegeben werden können; man hat alsdann:
\NFolio{M23}{466}\[\begin{aligned} P^{(1)}(\varepsilon, s) \equiv s &+ (P^{(1)}(\varepsilon, s) - P^{(1)}(\varepsilon_1, s)) + (P^{(1)}(\varepsilon_1, s) - P^{(1)}(\varepsilon_2 s)) + \cdots \\ &+ (P^{(1)}(\varepsilon_{\nu-1}, s) - P^{(1)}(\varepsilon_\nu, s)) + \cdots. \end{aligned}\text{\Sic{c144}} \tag{3}\]

Jedes der einzelnen Glieder auf der rechten Seite ist nun endlich oder von der ersten Mächtigkeit; denn die Menge
\[P^{(1)}(\varepsilon_{\nu-1}, s) - P^{(1)}(\varepsilon_\nu, s) = Q_\nu\]
ist so beschaffen, dass \(Q_\nu^{(\Omega)}\) gleich Null ist, weil sonst in das Innere der Vollkugeln \(K(\varrho, s)\) \((\varrho \leqq \varepsilon)\) ausser \(s\) noch andere Punkte von \(S\) fallen würden; \(Q_\nu\) kann daher nach dem vorher Bewiesenen keine höhere Mächtigkeit haben als die \emph{erste.}

Es müsste also auch wegen (3) \(P^{(1)}(\varepsilon, s)\) von keiner höheren als der ersten Mächtigkeit sein, was aber nach Theorem C unverträglich damit ist, dass \(P^{(\Omega)}(\varepsilon, s)\) von Null verschieden, nämlich gleich \(s\) ist.

Wir sehen daher, dass jeder Punkt \(s\) von \(S\) ein \emph{Grenzpunkt} von \(S\) ist.

Es ist aber auch jeder Grenzpunkt \(s'\) von \(S\) ein Punkt von \(S\), weil \(P^{(\Omega+1)}\) ein Bestandtheil von \(P^{(\Omega)}\) ist.

Somit ist gezeigt, dass \(S = P^{(\Omega)}\) eine \emph{perfecte} Menge ist.

\Sp{Theorem} E. \emph{Ist \(P\) eine innerhalb \(G_n\) gelegene Punktmenge von solcher Beschaffenheit, dass ihre erste Ableitung \(P^{(1)}\) eine höhere Mächtigkeit als die erste hat, und ist \(S = P^{(\Omega)}\) die perfecte Menge, deren Existenz in Theorem D ausgesprochen ist, so ist die Differenz:}
\[R \equiv P^{(1)} - S\]
\emph{stets eine Punktmenge von höchstens der ersten Mächtigkeit und wir können daher stets und nur auf eine Weise \(P^{(1)}\) in zwei Bestandtheile \(R\) und \(S\) zerlegen, so dass:}
\[P^{(1)} \equiv R + S,\]
\emph{wo \(S\) eine perfecte Punktmenge und \(R\) eine Punktmenge ist, die entweder endlich oder von der ersten Mächtigkeit ist.}

\Sp{Beweis}. Um die Richtigkeit dieses Satzes einzusehen, brauchen wir nur das Theorem III in \Go{de-M23-s15}{§ 15} und das soeben bewiesene Theorem D anzuwenden. Es hat hier nämlich \(R\), ihrer Bedeutung nach, \emph{keinen} Punkt mit \(S\) gemein und mithin, da \(S^{(1)} \equiv S\), auch keinen Punkt mit \(S^{(1)}\) gemein.

Wenn wir ferner irgend einen stetigen Theil \(H\) von \(G_n\) betrachten, der keinen Punkt von \(S\) und mithin auch keinen Punkt von \(S^{(1)} \equiv S\) enthält, so muss die Theilmenge von \(R\), wir wollen sie \(\bar{R}\) nennen, welche dem Gebiete \(H\) angehört, endlich oder von der ersten Mächtigkeit sein; denn wäre \(\bar{R}\) von einer höheren als der ersten Mächtigkeit, so wäre nach Theorem \emph{D} die Menge \(\bar{R}^{(\Omega)}\) von Null verschieden und es müssten also, da \(\bar{R}\) ein Bestandtheil von \(P^{(1)}\) und folglich \NFolio{M23}{467}\(\bar{R}^{(\Omega)}\) ein Bestandtheil von \(P^{(\Omega)} \equiv S\) ist, in dem Gebiete \(H\) Punkte der Menge \(S\) liegen, was unserer Voraussetzung nach nicht der Fall ist.

Es treffen also für unsere Menge \(R\) alle diejenigen Annahmen zu, welche im Theorem III in \Go{de-M23-s15}{§ 15} in Bezug auf die dort mit demselben Buchstaben \(R\) bezeichnete Menge gemacht worden sind, wobei wir nur an Stelle der dort mit \(Q\) bezeichneten Menge unsere Menge \(S\) zu setzen haben.

Wir schliessen daher, mit Hülfe von Theorem III, \Go{de-M23-s15}{§ 15}, dass unsere Menge \(R\) höchstens von der \emph{ersten} Mächtigkeit ist, was zu beweisen war.

\Sp{Theorem} F. \emph{Ist \(P\) innerhalb \(G_n\) eine beliebige Punktmenge von solcher Beschaffenheit, dass ihre erste Ableitung \(P^{(1)}\) eine höhere Mächtigkeit als die erste hat, so giebt es stets eine kleinste der ersten oder zweiten Zahlenclasse zugehörige Zahl \(\alpha\), so dass:}
\[P^{(\alpha)} \equiv P^{(\alpha+1)},\]
\emph{und es ist folglich bereits die \(\alpha^{\text{te}}\) Ableitung von \(P\), d. i. \(P^{(\alpha)}\) gleich der perfecten Menge \(P^{(\Omega)} \equiv S\).}

\Sp{Beweis}. Nach dem Vorhergehenden ist:
\[P^{(1)} \equiv R + S,\]
wo \(R\) von der \emph{ersten} Mächtigkeit und \(S\) gleich der perfecten Menge \(P^{(\Omega)}\) ist.

Nach Formel (2) dieses Paragraphen ist aber auch:
\[P^{(1)} \equiv \sum_{\gamma} (P^{(\gamma)} - P^{(\gamma+1)}) + P^{(\Omega)}.\]

Vergleichen wir diese beiden Ausdrücke von \(P^{(1)}\) und berücksichtigen, dass \(P^{(\Omega)} \equiv S\), so ergiebt sich für \(R\) der Ausdruck:
\[R \equiv \sum_{\gamma} (P^{(\gamma)} - P^{(\gamma+1)}), \tag{4}\]
wo der Buchstabe \(\gamma\) \emph{alle} Zahlen der \emph{ersten} und \emph{zweiten} Zahlenclasse zu durchlaufen hat.

Da \(R\) von der \emph{ersten} Mächtigkeit ist, dagegen die Menge der Glieder auf der rechten Seite von (3\Sic{c145}) die \emph{zweite Mächtigkeit} hat (c. Ann. \Go{de-f-M21b-579}{Bd. XXI, pag. 579}), so schliessen wir, dass es eine \emph{kleinste} der \emph{ersten} oder \emph{zweiten} Zahlenclasse angehörige Zahl \(\alpha\) geben muss, so dass:
\[P^{(\alpha)} \equiv P^{(\alpha+1)}.\]

Hieraus folgt, dass \(P^{(\alpha)}\) eine perfecte und daher mit \(P^{(\Omega)} \equiv S\) zusammenfallende Menge ist.

\ShortRule
Diese Sätze A, B, C, D, E, F sowohl, wie die hier entwickelten Beweise derselben waren mir zur Zeit der Abfassung von Nr. 5 dieser Abhandlung bekannt; indessen bin ich dort bei der Formulirung des \NFolio{M23}{468}Satzes E, auf pag. 575, Bd. XXI, etwas zu weit gegangen; so wie der Satz E dort steht, ist er nicht allgemein richtig. Aus dem Umstande nämlich, dass \(R\) höchstens von der ersten Mächtigkeit und gleichzeitig ein Bestandtheil von \(P^{(1)}\) ist, glaubte ich folgern zu dürfen, dass \(R\) die Ableitung eines gewissen Bestandtheiles von \(P\) wäre und schloss daraus mit Hülfe des Theorems C ganz richtig, dass es ein \(\alpha\) geben müsste, so dass \(R^{(\alpha)} \equiv 0\). Es zeigt sich nun aber, dass im Allgemeinen \(R\) nicht Ableitung einer andern Menge zu sein braucht.

Diese \emph{wichtige} Bemerkung ist zuerst von Herrn \Name{Ivar Bendixson} in Stockholm in einem an mich gerichteten Schreiben (v. Mai 1883) gemacht worden. Auf meinen Wunsch hat derselbe seine bei dieser Gelegenheit gefundenen Resultate, welche zum Theil mit den obigen Sätzen D, E, F übereinstimmen, ausgearbeitet und in Acta mathem. Bd. II, pag. 415 publicirt.

Da hiernach \(R^{(\gamma)}\) im Allgemeinen für keinen Werth von \(\gamma\) Null zu sein braucht, so ergab sich die Frage, durch \emph{welche Eigenschaft} die abzählbare Menge \(R\) sich von anderen Mengen der ersten Mächtigkeit unterscheide; die Beantwortung dieser Frage fand Herr \Name{Bendixson} in folgendem Theorem:

\Sp{Theorem} G. \emph{Ist \(R\) die in Theorem E vorkommende Menge erster Mächtigkeit, so giebt es eine kleinste der ersten oder zweiten Zahlenclasse angehörige Zahl \(\alpha\), so dass:}
\[\mathfrak{D}(R, R^{(\alpha)}) \equiv 0.\]

\Sp{Beweis}. Nach Theorem F giebt es ein \emph{kleinstes} \(\alpha\) der ersten oder zweiten Zahlenclasse, so dass:
\[P^{(\alpha)} \equiv P^{(\Omega)} \equiv S.\]

Nun hat \(R\) mit \(S\) keinen Punkt gemein, folglich ist auch:
\[\mathfrak{D}(R, P^{(\alpha)}) \equiv 0.\]

Da \(R\) ein Bestandtheil von \(P^{(1)}\), mithin \(R^{(\alpha)}\) ein Bestandtheil von \(P^{(\alpha)}\) ist, so hat man umsomehr auch:
\[\mathfrak{D}(R, R^{(\alpha)}) \equiv 0 \quad \text{q. e. d.}\]

An diese Theoreme knüpfen sich erläuternde und zusätzliche Bemerkungen.

Schon in Nr. 2 dieser Abh. (\Go{de-f-M17-358}{Bd. XVII, pag. 358}) habe ich auf den merkwürdigen Umstand hingewiesen, dass, wenn eine Punktmenge \(P\) so beschaffen ist, dass \(P^{(\omega)} \equiv 0\), es alsdann immer auch eine \emph{endliche} Zahl \(\nu\) giebt, so dass schon \(P^{(\nu)} \equiv 0\). Der hierin enthaltene Satz ist aber nur ein specieller Fall eines allgemeineren, welchen man wie folgt ausdrücken kann:

\emph{Ist \(\beta\) irgend eine zur zweiten Zahlenclasse gehörige Zahl der zweiten Art (d. h. eine Zahl, welche in zwei Factoren zerlegt werden kann,} \NFolio{M23}{469}\emph{von denen der Multiplicandus \(= \omega\) ist) und \(P\) eine Punktmenge von solcher Beschaffenheit, dass \(P^{(\beta)} \equiv 0\), so giebt es stets kleinere, zur ersten oder zweiten Zahlenclasse gehörige Zahlen \(\beta' < \beta\), so dass auch für sie: \(P^{(\beta')} \equiv 0\) ist.}

Um sich von der Richtigkeit dieses Satzes zu überzeugen, nehmen wir an, es sei zwar \(P^{(\beta)} \equiv 0\), dagegen \(P^{(\beta')}\) für jede Zahl \(\beta' < \beta\) von Null verschieden. Nach Theorem I des \Go{de-M23-s15}{§ 15} würde es einen Punkt \(g\) von solcher Lage geben, dass in jede Vollkugel \(K_n\) mit dem Mittelpunkte \(g\) und dem Radius \(\varrho\) eine Theilmenge \(P(\varrho)\) von \(P\) fiele, für welche ebenfalls alle Ableitungen \(P^{(\beta')}(\varrho)\), wenn \(\beta' < \beta\), von Null verschieden wären. Indem wir \(\varrho\) beliebig klein annehmen können, so folgt hieraus leicht, dass der Punkt \(g\) zu jeder der Ableitungen \(P^{(\beta')}\), wenn \(\beta' < \beta\), als Punkt gehören und mithin auch, wegen der Formel:
\[P^{(\beta)} \equiv \mathfrak{D}(P^{(1)}, P^{(2)}, \ldots, P^{(\beta')}, \ldots)\]
ein Punkt von \(P^{(\beta)}\) sein würde, was der Annahme widerspricht, wonach \(P^{(\beta)} \equiv 0\) ist. Folglich ist die gleichzeitig von uns gemachte Voraussetzung, dass alle \(P^{(\beta')}\) von Null verschieden seien, unstatthaft und es muss daher Zahlen \(\beta'\) geben, die kleiner sind als \(\beta\) und für welche \(P^{(\beta')}\) ebenfalls gleich Null ist.

Aus diesem Satze folgern wir, \emph{dass die in Theorem C mit \(\alpha\) bezeichnete Zahl stets von der \Sp{ersten} Art ist}, so dass eine ihr nächst kleinere Zahl \(\alpha_{-1}\) immer vorhanden ist; denn wäre \(\alpha\) von der \emph{zweiten} Art, so könnte nach dem soeben Bewiesenen \(\alpha\) nicht die \emph{kleinste} Zahl sein, für welche \(P^{(\alpha)} \equiv 0\) wäre. Es giebt also, falls \(P^{(1)}\) von der ersten Mächtigkeit ist, stets eine Zahl \(\alpha_{-1}\), so dass zwar \(P^{(\alpha_{-1})}\) von Null verschieden, dagegen \(P^{(\alpha)}\) oder was dasselbe ist \(P^{(\alpha_{-1}+1)}\) gleich Null ist.

\Head{\SecMark{M23-s17}{§ 17}§ 17.}
Um die Sätze der beiden vorangehenden Paragraphen noch weiter zu vervollständigen, sowie um neue Untersuchungen im Folgenden bequem ausführen zu können, ist es für mich unvermeidlich neue Definitionen sowohl wie Benennungen festzusetzen.

Zunächst will ich bemerken, dass es sich als zweckmässig erweist, das kleinste gemeinsame Multiplum mehrerer Mengen \(P_1, P_2, \ldots\) wofür wir bisher das Zeichen \(\mathfrak{M}(P_1, P_2, \ldots)\) (Ann. \Go{de-f-M17-355}{Bd. XVII, p. 355}) gebraucht haben, als Summe der einzelnen Mengen \(P_1, P_2, \ldots\) auch in denjenigen Fällen zu schreiben, wo die Mengen \(P_1, P_2, \ldots\) Punkte gemeinsam haben, wobei jeder gemeinsame Punkt nur \emph{einfach} der Menge \(\mathfrak{M}(P_1, P_2, \ldots)\) zugetheilt wird.

Wir haben also von jetzt ab in allen Fällen:
\[P_1 + P_2 + \cdots \equiv \mathfrak{M}(P_1, P_2, \ldots). \tag{1}\] \NFolio{M23}{470}Man überzeugt sich nämlich leicht, dass die gewöhnlichen Commutations- und Associationsregeln für die Summanden auch hier Gültigkeit haben. Nur muss beachtet werden, dass aus einer Gleichung:
\[P \equiv P_1 + P_2 + \cdots\]
die folgende:
\[P - P_1 \equiv P_2 + P_3 + \cdots\]
\emph{nur in dem Falle geschlossen werden kann, dass \(P_1\) mit keiner der übrigen \(P_2, P_3 \ldots\)\Sic{c146} gemeinsame Punkte hat.}

Wenn ferner die Summe (1) aus einer nur \emph{endlichen} Anzahl von Summanden besteht, sieht man ohne Schwierigkeit, dass immer folgende Regel für die Bildung der Ableitungen besteht:
\[(P_1 + P_2 + \cdots + P_\nu)^{(\alpha)} = P_1^{(\alpha)} + P_2^{(\alpha)} + \cdots + P_\nu^{(\alpha)}, \tag{2}\]
wo \(\alpha\) irgend eine endliche oder transfinite ganze Zahl bedeutet.

Diese Regel hört jedoch im Allgemeinen auf gültig zu sein, wenn die Anzahl der Theilmengen \(P_1, P_2, \ldots\) unendlich gross ist.~---

Wenn eine Punktmenge \(P\) so beschaffen ist, dass ihre Ableitung \(P^{(1)}\) in ihr als Divisor enthalten ist oder, was dasselbe ist, dass
\[\mathfrak{D}(P, P^{(1)}) \equiv P^{(1)},\]
so wollen wir \(P\) eine \emph{abgeschlossene} Menge nennen. Zu dieser Art von Mengen gehören beispielsweise die Mengen der singulären Punkte analytischer Functionen einer complexen Veränderlichen. Ferner entsteht aus jeder Menge \(P\) eine \emph{abgeschlossene:}
\[\mathfrak{M}(P, P^{(1)}) \equiv P + P^{(1)}.\]

\emph{Jede Menge, welche selbst erste Ableitung einer andern Menge ist, gehört auch, wie wir wissen, zu den abgeschlossenen Mengen.}

Dieser letztere Satz ist umkehrbar: \emph{jede abgeschlossene Menge lässt sich auf unzählig viele Weisen darstellen als die erste Ableitung einer andern Menge.}

In der That sei \(P\) eine abgeschlossene Menge, also \(P^{(1)}\) ein Bestandtheil von \(P\); wir setzen:
\[P \equiv Q + P^{(1)}.\]
Es ist dann \(Q\) eine \emph{isolirte} Menge und daher von der \emph{ersten} Mächtigkeit; es mögen die zu ihr gehörigen Punkte mit:
\[q_1, q_2, \ldots, q_\nu, \ldots\]
bezeichnet werden.

Sei \(\varrho_\nu\) die hier von Null verschiedene untere Grenze der Entfernungen des Punktes \(q_\nu\) von allen übrigen Punkten der Menge \(P\); um \(q_\nu\) als Mittelpunkt werde eine \(n\)-dimensionale Vollkugel \(K_\nu\) mit dem Radius \(\frac{\varrho_\nu}{2}\) geschlagen.

\NFolio{M23}{471}Die sämmtlichen Vollkugeln \(K_\nu\) liegen ausser einander und können sich höchstens berühren; in das Innere von \(K_\nu\) fällt kein anderer Punkt von \(P\), als ihr Mittelpunkt \(q_\nu\).

Man setze nun in jede dieser Vollkugeln \(K_\nu\) eine Punktmenge \(P_\nu\) deren Ableitung \(P_\nu^{(1)}\) aus dem einzigen Punkte \(q_\nu\) besteht und bilde folgende Menge:
\[M \equiv P^{(1)} + \Sigma P_\nu,\]
so hat \(M\), wie leicht zu erkennen, zur Ableitung die Menge \(P\), d. h. es ist:
\[M^{(1)} \equiv P.\]
Denn man hat:
\[P \equiv Q + P^{(1)}\]
und daher:
\[P^{(1)} \equiv Q^{(1)} + P^{(2)}\]
mithin:
\[P \equiv Q + Q^{(1)} + P^{(2)}\]
andererseits ist:
\[M^{(1)} \equiv P^{(2)} + (\Sigma P_\nu)^{(1)}.\]
Es ist aber, wie man leicht erkennt:
\[(\Sigma P_\nu)^{(1)} \equiv Q + Q^{(1)}\]
woraus der zu beweisende Satz folgt.

Aus unsern Sätzen C, D, E, F in \Go{de-M23-s16}{§ 16} ergeben sich daher folgende Sätze für \emph{abgeschlossene} Punktmengen:

\Sp{Theorem} C'. \emph{Ist \(P\) irgend eine abgeschlossene Punktmenge von der ersten Mächtigkeit, so giebt es immer eine kleinste der ersten oder zweiten Zahlenclasse zugehörige Zahl \(\alpha\), so dass \(P^{(\alpha)}\) gleich Null ist, oder was dasselbe heissen soll, solche Mengen sind immer reductibel.}

\Sp{Theorem} E'. \emph{Ist \(P\) eine abgeschlossene Punktmenge von höherer, als der ersten Mächtigkeit, so zerfällt \(P\) und zwar nur auf eine Weise in eine perfecte Menge \(S\) und eine Menge von der ersten Mächtigkeit \(R\), so dass}
\[P \equiv R + S\]
\emph{und es existirt eine kleinste der ersten oder zweiten Zahlenclasse zugehörige Zahl \(\alpha\), so dass \(P^{(\alpha)}\) gleich \(S\) wird.}

Es ist ferner wichtig den Fall ins Auge zu fassen, dass eine Menge \(P\) \emph{Divisor ihrer Ableitung \(P^{(1)}\) ist} oder, was dasselbe ist, dass
\[\mathfrak{D}(P, P^{(1)}) \equiv P;\]
unter solchen Umständen wollen wir \(P\) eine \emph{in sich dichte Menge} nennen.

\emph{Ist \(P\) irgend eine in sich dichte Menge, so ist ihre Ableitung \(P^{(1)}\) stets eine perfecte Menge.}

\NFolio{M23}{472}Denn einerseits ist ja \emph{immer} \(P^{(2)}\) Divisor von \(P^{(1)}\); in unserm Falle ist aber auch \(P^{(1)}\) Divisor von \(P^{(2)}\); denn schreiben wir:
\[P^{(1)} \equiv N + P,\]
so folgt daraus:
\[P^{(2)} \equiv N^{(1)} + P^{(1)};\]
d. h. \(P^{(1)}\) ist mit allen seinen Punkten in \(P^{(2)}\) enthalten. Folglich sind die beiden Mengen \(P^{(1)}\) und \(P^{(2)}\) identisch dieselben und es ist daher \(P^{(1)}\) eine \emph{perfecte} Menge.

Dann ist auch der Fall hervorzuheben, wo eine Menge \(P\) eine solche Beschaffenheit hat, dass \emph{kein} Bestandtheil d. h. \emph{keine} Theilmenge von \(P\) \emph{in sich dicht} ist; in diesem Falle nennen wir die Menge \(P\) eine \emph{separirte Menge.}

Die \emph{isolirten} Mengen bilden offenbar eine besondere Classe von \emph{separirten} Mengen. Ferner ist hervorzuheben, dass \emph{alle abgeschlossenen Mengen erster Mächtigkeit} separirte Mengen sind, weil sie sonst nicht \emph{reductibel} wären, und dass auch alle diejenigen Mengen erster Mächtigkeit, welche in den Theoremen E, E' und G (\Go{de-M23-s16}{§ 16}) vorkommen und dort mit \(R\) bezeichnet wurden, \emph{separirte} Mengen sind.

Würde nämlich \(R\) einen Bestandtheil \(M\) haben, welcher \emph{in sich dicht} ist, so würde \(R^{(\alpha)}\) den Bestandtheil \(M^{(1)}\) haben, weil \(M^{(1)}\) eine perfecte Menge ist, die in \emph{allen} Ableitungen von \(R\) erhalten bleibt; da zudem \(M\) als in sich dichte Menge ein Bestandtheil von \(M^{(1)}\) ist, so würde der Bestandtheil \(M\) von \(R\) ebenfalls in \(R^{(\alpha)}\) enthalten sein, was in Widerspruch zu dem \Name{Bendixson}schen Satze \emph{G} (\Go{de-M23-s16}{§ 16}) treten würde. Also hat \(R\) keinen Bestandtheil, welcher \emph{in sich dicht} ist, und es gehört also \(R\) immer zu der Classe der \emph{separirten Mengen.}

Zu den \emph{separirten} Mengen gehört auch \emph{immer}, was auch \(P\) sei, die Menge
\[P - \mathfrak{D}(P, P^{(\Omega)}),\]
von welcher man zugleich stets behaupten kann, dass sie von der ersten Mächtigkeit ist, was leicht mittelst des Theorems III in \Go{de-M23-s15}{§ 15} bewiesen wird. Auf die Frage ob eine \emph{separirte} Menge auch von höherer als der ersten Mächtigkeit sein kann, kommen wir später.

Der Begriff „\emph{in sich dicht}“ steht natürlich in einer gewissen Verwandtschaft zu dem schon früher oft von mir gebrauchten „\emph{überalldicht}“, umsomehr müssen wir sie auseinander halten und jeder Verwechslung zwischen ihnen vorbeugen.

Der Ausdruck „\emph{in sich dicht}“ bezeichnet \emph{für sich} eine bestimmte Beschaffenheit einer Menge; dagegen hat „\emph{überalldicht}“ an und für sich nicht die Bedeutung einer Mengenbeschaffenheit, sondern erlangt solche erst dadurch, dass man ihn in Verbindung mit einem bestimmten \(n\)- \NFolio{M23}{473}dimensionalen stetigen Bestandtheil \(H\) von \(G_n\) braucht, indem man von einer Menge \(P\) sagt, sie sei „\emph{überalldicht in \(H\)}“.

Macht man sich diesen wesentlichen Unterschied klar, so folgt von selbst, dass eine Menge \(P\) sehr wohl \emph{in sich dicht} sein kann, \emph{ohne} dass sie in irgend welchem Theilgebiete \(H\) von \(G_n\) \emph{überalldicht} wäre, und dass auch umgekehrt eine Menge \(P\) \emph{in einem Theilgebiete \(H\) überalldicht} sein kann, ohne dass sie \emph{in sich dicht} zu sein braucht, falls nämlich \(P\) auch ausserhalb des Gebietes \(H\) zugehörige Punkte besitzt.~---

Liegt andrerseits \(P\) ganz im Gebiete \(H\) und ist \emph{darin überalldicht}, so ist unmittelbar klar, dass in einem solchen Falle \(P\) auch \emph{in sich dicht} genannt werden muss.

\Head{\SecMark{M23-s18}{§ 18}§ 18.}
\emph{Jeder} Punktmenge \(P\) innerhalb \(G_n\), sie mag \emph{continuirlich} oder \emph{discontinuirlich} sein, kommt eine bestimmte \emph{nicht negative Zahlgrösse} zu, welche wir ihren \emph{Inhalt} oder ihr \emph{Volumen mit Bezug auf ihre Theilnehmerschaft an dem ebenen \(n\)-dimensionalen Raum \(G_n\)}, oder, wie wir uns kürzer ausdrücken wollen, \emph{mit Bezug auf \(G_n\)} nennen wollen. Diese Zahlgrösse ist in allen Fällen, in welchen man bisher von \emph{Volumen} oder \emph{Inhalt} gesprochen hat (wenn nämlich \(P\) ein aus einem oder mehreren \(n\)-dimensionalen Stücken bestehender Theil von \(G_n\) ist) \emph{gleich} dem \(n\)-fachen Integral:
\[\int \partial x_1 \partial x_2 \ldots \partial x_n,\]
wobei die Integration über alle Elemente des betreffenden Raumtheiles \(P\) ausgedehnt wird. Sie hat aber auch in \emph{allen anderen} Fällen ihre \emph{bestimmte Bedeutung} und einen \emph{einzigen Werth}. Wegen ihrer Abhängigkeit sowohl von \(P\), wie auch von dem ebenen Raume \(G_n\), in welchem \(P\) enthalten ist, wollen wir diese Zahlgrösse mit:
\[I(P \text{ in } G_n)\]
oder einfach mit:
\[I(P)\]
bezeichnen, letzteres in den Fällen, wo in der laufenden Betrachtung die Heranziehung mehrerer \emph{ebener} Räume \(G_n, G_m', \ldots\), denen \(P\) gemeinschaftlich angehören könnte, ausgeschlossen und daher eine Verwechselung nicht möglich ist. Zu dieser Verallgemeinerung des \emph{Inhaltsbegriffes} gelangt man durch die Betrachtung einer gewissen Function einer positiven unbeschränkten Variablen \(\varrho\), die wir \emph{die zu der gegebenen Punktmenge \(P\) mit Bezug auf \(G_n\) gehörige charakteristische Function nennen} und je nach Bedarf mit:
\NFolio{M23}{474}\[F(\varrho, P \text{ in } G_n)\]
oder, falls dies ausreicht, einfacher mit:
\[F(\varrho, P) = F(\varrho)\]
bezeichnen wollen.

Ist nämlich irgend eine \emph{ganz in das Endliche fallende} Punktmenge \(P\) innerhalb \(G_n\) gegeben, so bilde man um \emph{jeden} der abgeschlossenen Menge
\[\mathfrak{M}(P, P^{(1)}) \equiv P + P^{(1)}\]
zugehörigen Punkt \(p\) eine \(n\)-dimensionale Vollkugel mit dem Mittelpunkt \(p\) und dem Radius \(\varrho\); wir wollen sie, als Menge mit allen innern und auf der Begrenzung liegenden Punkten aufgefasst, mit:
\[K(\varrho, p)\]
bezeichnen.

Der Inbegriff \emph{aller} dieser Vollkugeln, welchen man erhält, indem man \(p\) \emph{alle} Punkte der Menge \(P + P^{(1)}\) durchlaufen lässt, hat nun ein bestimmtes kleinstes gemeinschaftliches Multiplum;\Sic{c147}
\[\sum_{p} K(\varrho, p),\]
welcher Punktmenge wir die Bezeichnung:
\[\Pi(\varrho, P \text{ in } G_n)\]
oder die einfachere:
\[\Pi(\varrho, P)\]
oder
\[\Pi(\varrho),\]
je nach Umständen geben wollen.

Diese Punktmenge \(\Pi(\varrho)\) ist nun, weil \(P\) ganz im \emph{Endlichen} liegend vorausgesetzt ist, wie man leicht sieht, immer ein aus einer \emph{endlichen Anzahl} von Stücken bestehender Theil des Raumes \(G_n\), wo \emph{jedes dieser Stücke ein \(n\)-dimensionales Continuum mit dazu gehöriger Begrenzung darstellt.} Es hat also das \(n\)-fache Integral
\[\int \partial x_1 \partial x_2 \ldots \partial x_n,\]
ausgeführt über alle Elemente des Raumtheiles \(\Pi(\varrho)\) einen bestimmten Werth, der sich mit \(\varrho\) ändert; diesen Werth nennen wir \(F(\varrho)\), so dass wir also folgende Definition der \emph{zu einer gegebenen Punktmenge \(P\) mit Bezug auf \(G_n\) gehörigen charakteristischen Function erhalten:}
\[F(\varrho, P \text{ in } G_n) = \int\limits_{(\Pi(\varrho, P \text{ in } G_n))} \partial x_1 \partial x_2 \ldots \partial x_n \tag{1}\]
Bemerken wir nun, dass \(F(\varrho)\), wie leicht erkannt wird, eine mit \(\varrho\) gleichzeitig abnehmende stetige Function von \(\varrho\) ist, deren Derivirte \(F'(\varrho)\) sogar auch eine ganz bestimmte Bedeutung hat, indem sie nämlich in gewissem Sinne den Inhalt der Begrenzung von \(\Pi(\varrho)\) \NFolio{M23}{475}ausdrückt, so folgt, dass mit beliebigem Abnehmen der Grösse \(\varrho\) die Function \(F(\varrho)\) sich einem bestimmten, nicht negativen Grenzwerth \(\Lim_{\varrho=0} F(\varrho)\) beliebig nähert; \emph{diesen Grenzwerth nennen wir den Inhalt oder das Volumen der Menge \(P\) mit Bezug auf den ebenen Raum \(G_n\)} und haben daher die Definitionsgleichung:
\[I(P \text{ in } G_n) = \Lim_{\varrho=0} F(\varrho, P \text{ in } G_n) \tag{2}\]
oder einfacher geschrieben:
\[I(P) = \Lim_{\varrho=0} F(\varrho).\]
Sind \(P\) und \(Q\) zwei Punktmengen von solcher Lagenbeziehung, \emph{dass völlig getrennte \(n\)-dimensionale Raumtheile \(H\) und \(H'\) angegeben werden können, so dass \(P\) ganz in \(H\), \(Q\) ganz in \(H'\) enthalten ist}, so gilt, wie leicht zu zeigen, der Satz, dass:
\[I(P + Q) = I(P) + I(Q).\]
Lässt man aber die gemachte Voraussetzung über \(P\) und \(Q\) fallen, so gilt dieser Satz im Allgemeinen \emph{nicht.}

Zunächst beweisen wir nun den \emph{Fundamentalsatz, dass der Inhalt einer Menge \(P\) stets gleich ist dem Inhalt ihrer Ableitung \(P^{(1)}\) mit Bezug auf denselben ebenen Raum \(G_n\), oder dass immer die Gleichung besteht:}
\[I(P \text{ in } G_n) = I(P^{(1)} \text{ in } G_n) \tag{3}\]
Der Beweis dafür wird wie folgt geführt: sei \(\varepsilon\) eine beliebige positive Grösse, die wir für's erste als gegeben ansehen, später aber gegen Null abnehmen lassen werden.

Sei ferner \(H\) ein ganz im Endlichen gelegener \(n\)-dimensionaler Theil von \(G_n\), der nur so gross anzunehmen ist, dass der Raumtheil \(\Pi(\varepsilon, P)\) und mithin auch die Mengen \(P\) und \(P^{(1)}\) ganz in ihn hineinfallen.

Wir wollen nun, während die zu \(P\) gehörige charakteristische Function mit \(F(\varrho)\) bezeichnet wird, die zu \(P^{(1)}\) gehörige charakteristische Function mit \(F_1(\varrho)\) bezeichnen, so dass also \(F_1(\varrho)\) genau geschrieben gleich ist \(F(\varrho, P^{(1)} \text{ in } G_n)\). Betrachten wir nun den Raumtheil \(\Pi(\varepsilon, P^{(1)})\), so ist derselbe enthalten in \(\Pi(\varepsilon, P)\) und daher auch in \(H\).

Der Raumtheil:
\[\Delta_1 \equiv H - \Pi(\varepsilon, P^{(1)})\]
wird nun sammt seiner Begrenzung höchstens eine \emph{endliche} Anzahl von Punkten der Menge \(P\) enthalten, weil in ihm kein \emph{einziger} Punkt der Menge \(P^{(1)}\) vorkommt. Wir wollen die Menge dieser in endlicher Anzahl vorkommenden Punkte mit \(Q_1\)\Sic{c148} bezeichnen.

Unter \(\varrho\) wollen wir nun eine positive Grösse verstehen, die kleiner als \(\varepsilon\) ist und gegen Null convergirt.

\NFolio{M23}{476}Wir haben alsdann erstens:
\[F(\varrho) - F_1(\varrho) \geqq 0,\]
weil \(\Pi(\varrho, P^{(1)})\) stets \emph{innerhalb} \(\Pi(\varrho, P)\) gelegen ist.

Andrerseits können wir \(\varrho\) immer \emph{so klein} nehmen, dass \(\Pi(\varrho, P - Q)\) ganz in den Raumtheil \(\Pi(\varepsilon, P^{(1)})\) zu liegen kommt, weil die Punkte der Menge \(P - Q\) nirgends der Begrenzung von \(\Pi(\varepsilon, P^{(1)})\) unendlich nahe kommen (sonst würde diese Begrenzung Punkte von \(P^{(1)}\) in sich haben, was ihrer Natur entgegen ist); von einem \emph{hinreichend kleinen} \(\varrho\) an ist also immer:
\[F(\varrho, P - Q) < F_1(\varepsilon).\]
Folglich haben wir:
\[F(\varrho) - F_1(\varrho) < (F_1(\varepsilon) - F_1(\varrho)) + (F(\varrho) - F(\varrho, P - Q))\]
während schon vorher gesehen wurde, dass:
\[F(\varrho) - F_1(\varrho) \geqq 0.\]
Nun haben aber die beiden Mengen \(P\) und \(P - Q\), weil sie sich nur um eine \emph{endliche} Anzahl von Punkten unterscheiden, \emph{gleiche} Inhalte, es wird also die Differenz \(F(\varrho) - F(\varrho, P - Q)\) mit ins unendliche abnehmendem \(\varrho\) selbst unendlich klein; wir schliessen daher aus den beiden soeben geschriebenen Ungleichungen, dass:
\[I(P) - I(P^{(1)})\]
seinem absoluten Betrage nach nicht grösser ist als:
\[F_1(\varepsilon) - I(P^{(1)}).\]
Hier ist \(\varepsilon\) eine ganz beliebige positive Grösse, die wir daher \emph{jetzt} auch gegen Null convergiren lassen können; unter solchen Verhältnissen nähert sich die letztere Differenz selbst der Null und es muss also \(I(P)\) gleich \(I(P^{(1)})\) sein, worin der zu beweisende Satz liegt.

Es besteht nun aber auch der allgemeinere Satz:

\emph{Ist \(\gamma\) irgend eine endliche oder der zweiten Zahlenclasse angehörige transfinite Zahl, \(P\) eine beliebige Punktmenge in \(G_n\), so ist immer}
\[I(P \text{ in } G_n) = I(P^{(\gamma)} \text{ in } G_n). \tag{4}\]
Zum Beweise wenden wir ein vollständiges Inductionsverfahren an; wir nehmen an, es sei bei \emph{jeder} Punktmenge \(P\) erwiesen, dass für \emph{alle Werthe von \(\gamma'\), die kleiner sind als ein gegebenes} der ersten oder zweiten Zahlenclasse angehöriges \(\gamma\), die Gleichung besteht:
\[I(P) = I(P^{(\gamma')})\]
und wollen nun zeigen, dass alsdann auch:
\[I(P) = I(P^{(\gamma)}).\]
In dem Falle, dass \(\gamma\) eine Zahl der \emph{ersten} Art ist, so dass eine ihr \emph{nächst} vorhergehende Zahl \(\gamma_{-1}\) existirt, hat dieses keine Schwierigkeit; denn da unter diesen Umständen
\NFolio{M23}{477}\[(P^{(\gamma_{-1})})^{(1)} = P^{(\gamma)},\]
so folgt aus dem soeben bewiesenen Satze:
\[I(P^{(\gamma_{-1})}) = I(P^{(\gamma)}),\]
und daher auch:
\[I(P) = I(P^{(\gamma)}).\]
Nehmen wir nun \emph{zweitens} an, es sei \(\gamma\) eine \emph{transfinite} Zahl der \emph{zweiten} Art.

Betrachten wir hier den Raumtheil:
\[\Pi(\varepsilon, P^{(\gamma)})\]
innerhalb \(H\) und bezeichnen die Differenz:
\[H - \Pi(\varepsilon, P^{(\gamma)})\]
mit \(\Delta_\gamma\).

Was die positive Grösse \(\varepsilon\) anbetrifft, so wollen wir sie nur so gewählt denken, dass auf die Begrenzung von \(\Pi(\varepsilon, P^{(\gamma)})\) \emph{kein einziger} Punkt der \emph{abzählbaren} Punktmenge \((P + P^{(1)}) - P^{(\gamma)}\) fällt; eine solche Wahl von \(\varepsilon\) und selbst \emph{unter jeder Kleinheitsgrenze} ist stets möglich, wie mit Anwendung meines in Ann. \Go{de-f-M15-5}{Bd. XV pag. 5} bewiesenen Satzes leicht erkannt wird.

In dem Raumtheil \(\Delta_\gamma\) ist ein gewisser, im Allgemeinen aus unendlich viel Punkten zusammengesetzter Bestandtheil von \(P + P^{(1)}\) enthalten, den wir \(Q_\gamma\) nennen wollen.

Die Menge \(Q_\gamma\) ist nun offenbar von der Art, dass \emph{ihre \(\gamma^{\text{te}}\) Ableitung Null} ist; denn sonst würde ausserhalb des Raumtheiles
\[\Pi(\varepsilon, P^{(\gamma)})\]
zum mindesten ein Punkt von \(P^{(\gamma)}\) liegen, was nicht der Fall ist.

Da \(\gamma\) eine transfinite Zahl der \emph{zweiten} Art ist, so muss es (s. \Go{de-M23-s16}{§ 16} gegen Schluss) sogar noch eine kleinere Zahl \(\bar{\gamma} < \gamma\) geben, so dass auch die \(\bar{\gamma}^{\text{te}}\) Ableitung von \(Q_\gamma\) gleich Null ist.

Da aber unser zu beweisende\Sic{c149} Satz als richtig vorausgesetzt wird für alle Punktmengen, also auch für \(Q_\gamma\), sofern nur \(\gamma' < \gamma\), so schliessen wir, dass:
\[I(Q_\gamma) = I(Q_\gamma^{(\bar{\gamma})}) = 0 \tag{5}\]
ist.

Da ferner die beiden Punktmengen \(Q_\gamma\) und \((P + P^{(1)}) - Q_\gamma\) derart ausser einander liegen, dass die eine in dem Raumtheil \(\Delta_\gamma\), die andere in dem davon gänzlich getrennten Raumtheile \(\Pi(\varepsilon - \varkappa, P^{(\gamma)})\) (für ein hinreichend kleines \(\varkappa\), wie sogleich gezeigt wird) liegt, so haben wir:
\[I(P) = I(P + P^{(1)}) = I((P + P^{(1)}) - Q_\gamma) + I(Q_\gamma)\]
und wegen \(I(Q_\gamma) = 0\):
\[I(P) = I((P + P^{(1)}) - Q_\gamma). \tag{6}\] \NFolio{M23}{478}Unter \(\varrho\) verstehen wir nun eine beliebige Grösse die kleiner ist als \(\varepsilon\) und ausserdem \emph{so klein} ist, dass \(\Pi(\varrho, (P + P^{(1)}) - Q_\gamma)\) ganz in den Raumtheil \(\Pi(\varepsilon, P^{(\gamma)})\) zu liegen kommt; letztere Bedingung ist erfüllbar, weil \(\varepsilon\) so gewählt worden ist, dass auf der Begrenzung von \(\Pi(\varepsilon, P^{(\gamma)})\) \emph{kein einziger} Punkt der Menge \((P + P^{(1)}) - P^{(\gamma)}\) liegt; dies hat zur Folge, dass die Punkte der Menge \(P + P^{(1)}\) \emph{nicht beliebig nahe} an diese Begrenzung heranrücken, weil diese sonst einen Punkt von \(P^{(\gamma)}\) in sich aufnehmen würde, was offenbar eine Unmöglichkeit ist, da \emph{alle} Punkte von \(P^{(\gamma)}\) zum \emph{mindesten} in der Entfernung \(\varepsilon\) von dieser Begrenzung abstehen.

Folglich haben wir für \emph{hinreichend kleine} Werthe von \(\varrho\):
\[F(\varrho, (P + P^{(1)}) - Q_\gamma) < F(\varepsilon, P^{(\gamma)})\]
mithin auch:
\[\begin{gathered} F(\varrho, P) - F(\varrho, P^{(\gamma)}) < (F(\varepsilon, P^{(\gamma)}) - F(\varrho, P^{(\gamma)})) \\ + \left(F(\varrho, P) - F(\varrho, (P + P^{(1)}) - Q_\gamma)\right). \end{gathered}\]
Anderseits ist offenbar:
\[F(\varrho, P) - F(\varrho, P^{(\gamma)}) \geqq 0.\]

Lassen wir nun \(\varrho\) unendlich klein werden, so folgt in Rücksicht auf (6), dass die Differenz:
\[I(P) - I(P^{(\gamma)})\]
ihrem absoluten Betrage nach nicht grösser ist als:
\[F(\varepsilon, P^{(\gamma)}) - I(P^{(\gamma)}).\]
Hier ist \(\varepsilon\) eine beliebige positive Grösse, die nur an gewisse Voraussetzungen geknüpft ist, \emph{welche jedoch ihre Kleinheit nicht beschränken:} lassen wir daher \(\varepsilon\) unendlich klein werden, so folgt, dass:
\[I(P) = I(P^{(\gamma)}).\]

Wir können daher den Satz (4) als durch \emph{vollständige} Induction bewiesen ansehen; aus ihm ergeben sich nun die Folgerungen:

I. \emph{Wenn \(P\) eine reductible Menge ist, so ist ihr Inhalt \(I(P)\) immer gleich Null.}

In der That giebt es in diesem Falle, ein kleinstes \(\alpha\), so dass:
\[P^{(\alpha)} \equiv 0;\]
folglich ist \(I(P^{(\alpha)})\) und daher auch \(I(P)\) gleich Null.

Dieser Satz ist eine Verallgemeinerung meines in Ann. \Go{de-f-M21a-54}{Bd. XXI, pag. 54} für \emph{lineare} reductible Mengen bewiesenen Satzes.

II. \emph{Wenn \(P\) nicht reductibel ist, so giebt es immer eine perfecte Menge \(S\), die denselben Inhalt hat, wie \(P\), so dass:}
\[I(P \text{ in } G_n) = I(S \text{ in } G_n). \tag{7}\] \NFolio{M23}{479}Denn nach Theorem \emph{E\Sic{c150}} in \Go{de-M23-s16}{§ 16} giebt es eine perfecte Menge \(S\), so dass für ein kleinstes der ersten oder zweiten Zahlenclasse angehöriges \(\alpha\):
\[P^{(\alpha)} \equiv S;\]
also haben wir nach (4):
\[I(P) = I(S).\]
Hieraus folgt, \emph{dass die Bestimmung der Inhalte von beliebigen Punktmengen immer zurückgeführt ist auf die Herstellung der Inhalte perfecter Punktmengen.}

In einer späteren Abhandlung werde ich das letztere Problem ausführlich in seiner Allgemeinheit behandeln und beschränke mich daher hier auf folgende Bemerkungen.

Bei einer perfecten Punktmenge kommt es oft vor, dass ihr Inhalt gleich Null ist, doch kann dies nur dann eintreten, wenn die perfecte Punktmenge in \emph{keinem} \(n\)-dimensionalen Theilgebiete von \(G_n\) \emph{überalldicht} ist.

Ein Beispiel von \emph{linearen} perfecten Punktmengen mit \emph{dem Inhalte Null} wird von mir in Ann. \Go{de-f-M21b-590}{Bd. XXI, pag. 590} angeführt. Aehnliche Beispiele lassen sich innerhalb \(G_n\) für \(n > 1\) leicht bilden.

Ist dagegen eine perfecte Punktmenge innerhalb eines gewissen \(n\)-dimensionalen Raumtheiles \(H\) \emph{überalldicht}, so ist ihr Inhalt offenbar von Null verschieden.

Andrerseits giebt es aber auch perfecte Mengen, die in \emph{keinem noch so kleinen \(n\)-dimensionalen Raumtheile überalldicht sind und deren Inhalt trotzdem einen von Null verschiedenen Werth hat.}

In den mathematisch-physikalischen Anwendungen der Mengenlehre, über welche ich demnächst die von mir angestellten Untersuchungen veröffentlichen werde, spielt ein noch allgemeinerer Begriff, als der hier mit \(I(P)\) bezeichnete, eine wesentliche Rolle.

Ist \(\varphi(x_1, x_2, \ldots x_n)\) irgend eine unbedingt integrirbare Function der \(n\) Coordinaten eines beliebigen Punktes von \(G_n\) und \(P\) irgend eine in \(G_n\), ganz im Endlichen gelegene Punktmenge, \(\Pi(\varrho, P \text{ in } G_n)\) der im Vorigen definirte Raumtheil, so stellt uns das Integral:
\[\int\limits_{(\Pi(\varrho, P \text{ in } G_n))} \varphi(x_1, x_2, \cdots, x_n) \partial x_1 \partial x_2 \cdots \partial x_n\]
eine stetige Function von \(\varrho\) dar, deren Grenzwerth für \(\Lim \varrho = 0\) eine von \(P\) sowohl wie von der Function \(\varphi(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\) abhängige Zahl liefert, die ich mit \(I(\varphi(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n),\penalty300  P \text{ in } G_n)\) oder kürzer mit \(I(\varphi(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n),\penalty300  P)\) bezeichne, so dass unser \(I(P)\) nichts andres ist als \(I(1, P)\).

\NFolio{M23}{480}\Head{\SecMark{M23-s19}{§ 19}§ 19.}
Wir wollen nun zu einer genaueren Untersuchung der \emph{perfecten Mengen} übergehen.

Da jede solche Punktmenge gewissermassen \emph{in sich begrenzt}, \emph{abgeschlossen} und \emph{vollendet} ist, so zeichnen sich die \emph{perfecten Mengen} vor allen anderen Gebilden durch besondere Eigenschaften aus.

Sie dürften aber auch noch aus dem Grunde eine generelle und ausführliche Behandlung verdienen, weil die sämmtlichen \emph{Continua}, wenn wir dieses Wort in dem Sinne nehmen, wie ich ihn in der vorigen Nummer dieser Abhandlung, in Ann. \Go{de-f-M21b-576}{Bd. XXI, pag. 576} gebraucht habe, zu ihnen gehören; denn unter einem \emph{Continuum} im \emph{eigentlichen Sinne} verstehe ich jede \emph{perfecte} Punktmenge, die \emph{in sich zusammenhängend} ist; was ich hierbei mit „\emph{zusammenhängend}“ sagen will, ist gleichfalls an der soeben erwähnten Stelle erklärt worden.

Alle \emph{übrigen} Continua, welche ich Ann. \Go{de-f-M21b-590}{Bd. XXI, pag. 590} \emph{Semicontinua} genannt habe, lassen sich gewissermassen durch \emph{Addition} und \emph{Subtraction} aus perfecten Punktmengen und aus solchen Punktmengen, die aus einer endlichen Anzahl von Punkten oder auch aus einer unendlichen Anzahl von der \emph{ersten Mächtigkeit} zusammengesetzt sind, herstellen; aus diesem Grunde scheint mir die Untersuchung der \emph{perfecten Continua} derjenigen der \emph{Semicontinua} vorangehen zu müssen.

Bei aller Verschiedenheit, welche wir in der \emph{reichhaltigen Classe} der \emph{perfecten Punktmengen} kennen lernen werden, indem sowohl in Ansehung ihres „\emph{Inhaltes}“ wie auch in Bezug auf ihre \emph{innere} und \emph{äussere Gestaltung} die merkwürdigsten und zum Theil seltsamsten Varietäten sich unter ihnen vorfinden, haben sie doch \emph{alle} ein \emph{Gemeinsames;} sie sind \emph{alle} von \emph{gleicher Mächtigkeit} und folglich, da die \emph{Continua} zu ihnen gehören, sind sie \emph{alle von der Mächtigkeit des Linearcontinuums}, also beispielsweise von der Mächtigkeit des \emph{Inbegriffs aller rationalen und irrationalen Zahlen, die grösser oder gleich Null und kleiner oder gleich Eins sind.}

In \Name{Borchardts} Journ. \Go{de-f-C84-242}{Bd. 84, pag. 242} ist bereits gezeigt worden, dass die Mächtigkeit \emph{\(n\)-dimensionaler Continua} dieselbe ist, wie die des \emph{eindimensionalen Linearcontinuums.} Wir werden im weiteren Verlaufe dieser Untersuchung diese merkwürdige Thatsache von Neuem zu bestätigen Veranlassung finden.

Zunächst aber will ich meine Betrachtungen wieder auf die linearen Punktmengen beschränken und einen Beweis für den Satz entwickeln, dass alle \emph{linearen perfecten Mengen gleiche Mächtigkeit} haben oder, was dasselbe heisst, dass je zwei solche Mengen in eine Beziehung zu einander gesetzt werden können, welcher gemäss gewissermassen \emph{die eine als eine eindeutige Function der andern} betrachtet werden kann.

Sei zunächst \(S\) eine \emph{lineare, perfecte, im Intervall} \((0 \ldots 1)\) \emph{eingeschlossene \NFolio{M23}{481}Punktmenge, welche in keinem noch so kleinen Intervall überalldicht ist und welcher die Punkte} 0 \emph{und} 1 \emph{zugehörig sind;} alle anderen \emph{in keinem noch so kleinen Intervalle überalldichten} Punktmengen lassen sich \emph{projectivisch} auf die soeben charakterisirten zurückführen; wenn also von \(S\) gezeigt sein wird, dass ihre Mächtigkeit gleich ist der Mächtigket\Sic{c151} des Linearcontinuums \((0 \ldots 1)\), so ist damit das gleiche bewiesen für alle linearen perfecten Mengen, \emph{die in keinem Intervalle überalldicht} sind.

Den einfachen Betrachtungen zufolge, welche in Ann. \Go{de-f-M21a-55}{Bd. XXI, pag. 55} und 56 angestellt worden sind, gehört zu unsrer Menge \(S\) eine \emph{bestimmte unendliche Menge von in} \((0 \ldots 1)\) \emph{enthaltenen}, völlig von einander getrennten \emph{Theilintervallen}, durch deren Endpunkte, welche zusammengenommen eine \emph{in sich dichte aber in keinem noch so kleinen Intervalle überalldichte} Punktmenge \emph{erster Mächtigkeit} bilden, die \emph{perfecte Menge \(S\) völlig bestimmt ist}, indem sie die \emph{erste Ableitung} von jener, welche wir \(J\) nennen wollen, darstellt, so dass:
\[S \equiv J^{(1)}. \tag{1}\]
\(S\) besteht sonach aus zwei zu unterscheidenden Bestandtheilen, nämlich aus \(J\) und aus einer \emph{andern in sich dichten aber in keinem noch so kleinen Intervalle überalldichten} Punktmenge, die wir \(L\) nennen wollen, so dass:
\[S \equiv J + L. \tag{2}\]
Diese letztere Menge \(L\) wird nämlich von allen \emph{Grenzpunkten} der Menge \(J\) gebildet, die nicht \(J\) selbst zugehörig sind.

Wir wollen uns jene Theilintervalle, deren Endpunkte die Menge \(J\) constituiren, ihrer \emph{Grösse} nach geordnet denken, so dass die \emph{kleineren} auf die \emph{grösseren} folgen und wenn gleich grosse unter ihnen vorkommen, die mehr nach links gelegenen früher geschrieben werden, als die mehr nach rechts fallenden; in \emph{dieser} Anordnung mögen sie folgende unendliche Reihe bilden:
\[(a_1 \ldots b_1), (a_2 \ldots b_2), \ldots, (a_\nu \ldots b_\nu) \ldots \tag{3}\]
Den Inbegriff aller Punkte \(a_\nu\) wollen wir mit \(\{a_\nu\}\), den aller Punkte \(b_\nu\) mit \(\{b_\nu\}\) bezeichnen und für einen beliebigen der zur Menge \(L\) gehörigen Punkte das Zeichen \(l\) wählen, so dass wir haben:
\[J \equiv \{a_\nu\} + \{b_\nu\}; \quad L \equiv \{l\}; \quad S \equiv \{a_\nu\} + \{b_\nu\} + \{l\}. \tag{4}\]
Ich will noch Folgendes aus dem Begriffe von \(S\) leicht sich Ergebende ausdrücklich hervorheben:

Die Endpunkte 0 und 1 gehören dem Bestandtheile \(L\) von \(S\) an; zwischen irgend zweien Intervallen \((a_\mu \ldots b_\mu)\) und \((a_\nu \ldots b_\nu)\) der Reihe (3) liegen immer unendlich viele andere Intervalle derselben Reihe; in jeder beliebigen Nähe eines einzelnen von den Punkten \(a_\nu\) oder \(b_\nu\) oder \(l\) liegen Intervalle der Reihe (3) von beliebiger Kleinheit.

\NFolio{M23}{482}Nachdem wir solchermaassen den Begriff unsrer Menge \(S\) vollständig analysirt haben, geben wir uns \emph{irgend eine abzählbare} lineare Punktmenge:
\[\varphi_1, \varphi_2, \ldots, \varphi_\nu, \ldots, \tag{5}\]
die nur folgenden Bedingungen unterworfen ist:

1) \emph{alle Punkte \(\varphi_\nu\) sind unter einander verschieden;}

2) \emph{sie fallen alle in das Intervall} \((0 \ldots 1)\);

3) \emph{die Endpunkte} 0 \emph{und} 1 \emph{dieses Intervalles gehören nicht zu der Menge \(\{\varphi_\nu\}\) und}

4) \emph{die Menge \(\{\varphi_\nu\}\) ist im Intervalle \((0 \ldots 1)\) überalldicht.}

Ich behaupte nun Folgendes:

\emph{zwischen der Punktmenge \(\{\varphi_\nu\}\) einerseits und der Intervallmenge \(\{(a_\nu \ldots b_\nu)\}\) andrerseits lässt sich immer eine solche, gesetzmässige, gegenseitig eindeutige und vollständige Correspondenz ihrer Elemente herstellen, dass, wenn \((a_\nu \ldots b_\nu)\) und \((a_\mu \ldots b_\mu)\) irgend zwei Intervalle der Intervallmenge, \(\varphi_{\varkappa_\nu}\) und \(\varphi_{\varkappa_\mu}\) die zu ihnen gehörigen Punkte der Punktmenge \(\{\varphi_\nu\}\) sind, alsdann stets \(\varphi_{\varkappa_\nu}\) links oder rechts von \(\varphi_{\varkappa_\mu}\) liegt, jenachdem das Intervall \((a_\nu \ldots b_\nu)\) links oder rechts von dem Intervalle \((a_\mu \ldots b_\mu)\) fällt, oder, was dasselbe heissen soll, dass die Lagenbeziehung der Punkte \(\varphi_{\varkappa_\nu}\) und \(\varphi_{\varkappa_\mu}\) stets dieselbe ist, wie die Lagenbeziehung der ihnen entsprechenden Intervalle \((a_\nu \ldots b_\nu)\) und \((a_\mu \ldots b_\mu)\).}

Um eine solche Beziehung zwischen den beiden Mengen \(\{\varphi_\nu\}\) und \(\{(a_\nu \ldots b_\nu)\}\) herzustellen, \emph{kann} man wie folgt verfahren:

man setze \(\varkappa_1 = 1\), d. h. man ordne dem Intervall \((a_1 \ldots b_1)\) den Punkt \(\varphi_1\) zu; dem Intervalle \((a_2 \ldots b_2)\) ordne man den mit \emph{kleinstem Index} versehenen, also bei Verfolgung der Reihe (5) \emph{zuerst} hervortretenden Punkt \(\varphi_{\varkappa_2}\) zu, der zu \(\varphi_1\) dieselbe Lagenbeziehung hat, wie das Intervall \((a_2 \ldots b_2)\) zum Intervall \((a_1 \ldots b_1)\); dem Intervalle \((a_3 \ldots b_3)\) ordne man den mit kleinstem Index versehenen, d. h. bei Verfolgung der Reihe (5) zuerst hervortretenden Punkt \(\varphi_{\varkappa_3}\) zu, der \emph{sowohl} zu \(\varphi_1\), wie auch zu \(\varphi_2\)\Sic{c152} dieselbe Lagenbeziehung hat, wie das Intervall \((a_3 \ldots b_3)\) respective zu den beiden Intervallen \((a_1 \ldots b_1)\) und \((a_2 \ldots b_2)\); nach diesem Gesetze gehen wir weiter, so dass, nachdem den \(\nu\) \emph{ersten} Intervallen der Reihe (3) die Punkte:
\[\varphi_{\varkappa_1}, \varphi_{\varkappa_2}, \ldots, \varphi_{\varkappa_\nu}\]
zugeordnet sind, welche unter einander dieselbe Lagenbeziehung erhalten, wie sie die entsprechenden Intervalle untereinander haben, alsdann dem nächst folgenden Intervall \((a_{\nu+1} \ldots b_{\nu+1})\) der Reihe (3) der mit dem \emph{kleinsten Index} versehene Punkt \(\varphi_{\varkappa_{\nu+1}}\) der Reihe (5) zugeordnet wird, welcher dieselbe Lagenbeziehung zu \emph{allen} Punkten \NFolio{M23}{483}\(\varphi_{\varkappa_1},\penalty300  \varphi_{\varkappa_2},\penalty300  \ldots,\penalty300  \varphi_{\varkappa_\nu}\) besitzt, wie sie das Intervall \((a_{\nu+1} \ldots b_{\nu+1})\) zu den entsprechenden Intervallen \((a_1 \ldots b_1),\penalty300  (a_2 \ldots b_2),\penalty300  \ldots,\penalty300  (a_\nu \ldots b_\nu)\) hat.

Klar ist zunächst.\Sic{c153} dass auf diese Weise \emph{allen} Intervallen der Reihe (3) \emph{bestimmte} Punkte der Reihe (5) zugeordnet werden; denn wegen des Ueberalldichtseins der Menge \(\{\varphi_\nu\}\) im Intervall \((0 \ldots 1)\) und weil die Endpunkte 0 und 1 nicht zu \(\{\varphi_\nu\}\) gehören, giebt es in dieser Reihe unendlich viele Punkte, die eine \emph{geforderte} Lagenbeziehung zu einer bestimmten endlichen Anzahl von Punkten derselben Menge \(\{\varphi_\nu\}\) besitzen und es erfährt daher der aus unsrer Regel resultirende Zuordnungsprocess \emph{keinen Stillstand.}

Die Punkte \(\varphi_{\varkappa_\nu}\) constituiren also eine gewisse in (5) enthaltene unendliche Reihe von Punkten:
\[\varphi_{\varkappa_1}, \varphi_{\varkappa_2}, \ldots, \varphi_{\varkappa_\nu}, \ldots \tag{6}\]
und die Zuordnung der beiden Mengen \(\{(a_\nu \ldots b_\nu)\}\) und \(\{\varphi_{\varkappa_\nu}\}\) würde den gestellten Anforderungen völlig entsprechen, wenn wir uns nur noch davon überzeugen könnten, dass auch umgekehrt in der Reihe (6) die Reihe (5) \emph{vollständig enthalten} ist, sich also von ihr \emph{nur durch eine andre Anordnung der Glieder unterscheidet;} dass dies nun wirklich der Fall, erhellt aus folgender Ueberlegung.

Denken wir uns es seien nach unsrer Regel die \(\nu\) ersten Zuordnungen ausgeführt und damit die \(\nu\) Punkte \(\varphi_{\varkappa_1}, \varphi_{\varkappa_2}, \ldots \varphi_{\varkappa_\nu}\) an die ersten \(\nu\) Intervalle der Reihe (3) derart vergeben, dass auf beiden Seiten gleiche Lagenbeziehung unter entsprechenden Elementen vorhanden ist. Von den \emph{übrig gebliebenen} Punkten unsrer Reihe (5) wird nun einer die unterste Stelle in dieser Reihe einnehmen oder, was dasselbe heisst, den kleinsten Index haben, wir nennen ihn \(\varphi_\varrho\); es giebt nun, wie aus der oben angestellten Analysirung des Begriffes \(S\) hervorgeht, unendlich viele Intervalle der Reihe (3), welche zu den \(\nu\) Intervallen \((a_1 \ldots b_1) \ldots (a_\nu \ldots b_\nu)\) \emph{genau dieselbe Lagenbeziehung haben}, wie der Punkt \(\varphi_\varrho\) zu den entsprechenden Punkten
\[\varphi_{\varkappa_1}, \varphi_{\varkappa_2}, \ldots, \varphi_{\varkappa_\nu};\]
unter diesen unendlich vielen Intervallen sei \((a_\sigma \ldots b_\sigma)\) dasjenige, dessen Index der kleinste von allen ist. Es ist \(\sigma > \nu\). Nach unsrer Regel muss nun offenbar bei der \(\sigma^{\text{ten}}\) Zuordnung der Punkt \(\varphi_\varrho\) an die Reihe kommen, d. h. es ist:
\[\varrho = \varkappa_\sigma \tag{7}\]
Nach der \(\sigma^{\text{ten}}\) Zuordnung sind alsdann jedenfalls \emph{zum Mindesten} die \(\varrho\) ersten Punkte der Reihe (5):
\[\varphi_1, \varphi_2, \ldots, \varphi_\varrho\]
\emph{alle} vergeben.

\NFolio{M23}{484}\(\varrho\) ist aber eine von \(\nu\) abhängige, während \(\nu\) wächst nicht abnehmende und mit ins Unendliche wachsendem \(\nu\) selbst eine über alle Grenzen hinaus wachsende Zahl. Folglich müssen nach unsrer Regel \emph{alle Glieder} unsrer Reihe (5) bei der Vergebung \emph{schliesslich an die Reihe kommen} und es ist daher die Reihe (5) vollständig in der Reihe (6) enthalten, diese beiden Reihen sind abgesehen von der Folge ihrer Glieder, identisch dieselben; es ist:
\[\{\varphi_\nu\} \equiv \{\varphi_{\varkappa_\nu}\}. \tag{8}\]
Wir wollen nun der grösseren Einfachheit halber schreiben:
\[\varphi_{\varkappa_\nu} = \psi_\nu. \tag{9}\]
Alsdann können wir das voraufgehende Resultat wie folgt ausdrücken:

\emph{Es lässt sich immer eine im Intervall \((0 \ldots 1)\) gelegene und darin überalldichte Punktmenge erster Mächtigkeit in folgender Reihenform aufstellen:}
\[\psi_1, \psi_2, \ldots, \psi_\nu, \ldots, \tag{10}\]
\emph{zu welcher die Endpunkte} 0 \emph{und} 1 \emph{des Intervalls \((0 \ldots 1)\) nicht gehören und die zu der in Reihenform} (3) \emph{gegebenen Intervallmenge:}
\[(a_1 \ldots b_1), (a_2 \ldots b_2), \ldots, (\alpha_\nu \ldots b_\nu), \ldots\text{\Sic{c154}} \tag{3}\]
\emph{ein solches Verhältniss hat, dass irgend je zwei Punkte von} (10) \emph{\(\psi_\nu\) und \(\psi_\mu\) stets dieselbe Lagenbeziehung zu einander haben, wie die entsprechenden Intervalle \((a_\nu \ldots b_\nu)\) und \((a_\mu \ldots b_\mu)\) der Reihe} (3); \emph{und zwar kann jede beliebige im Intervall \((0 \ldots 1)\) gelegene, darin überalldichte und die Punkte} 0 \emph{und} 1 \emph{nicht in sich aufnehmende Punktmenge erster Mächtigkeit in eine Reihenform gebracht werden, so dass sie in dieser Reihenform die Beschaffenheit unsrer Reihe} (10) \emph{annimmt.}

Wir wollen nun den Inbegriff aller derjenigen Punkte des Intervalles \((0 \ldots 1)\), welche nicht in der Menge \(\{\psi_\nu\}\) vorkommen, mit \(F\) und einen beliebigen Repräsentanten dieser letzteren Menge mit \(f\) bezeichnen, so dass:
\[F \equiv \{f\}, \quad (0 \ldots 1) \equiv \{\psi_\nu\} + \{f\}. \tag{11}\]
Die Menge \(F\) ist, wie ich in Borch. J. \Go{de-f-C84-254}{Bd. 84, pag. 254} gezeigt, von gleicher Mächtigkeit wie das Linearcontinuum \((0 \ldots 1)\) und daher (s. Ann. \Go{de-f-M15-5}{Bd. XV, pag. 5}) von höherer Mächtigkeit als der ersten.

Unsere perfecte Menge \(S\) ist nach (4) aus den drei Mengen \(\{a_\nu\}\), \(\{b_\nu\}\) und \(\{l\}\) zusammengesetzt; es war:
\[S \equiv \{a_\nu\} + \{b_\nu\} + \{l\}. \tag{4}\]
Schreiben wir nun die zweite Formel (11) wie folgt:
\[(0 \ldots 1) \equiv \{\psi_{2\nu}\} + \{\psi_{2\nu-1}\} + \{f\} \tag{12}\] \NFolio{M23}{485}so geht aus dem Vergleich dieser beiden Formeln nach Ann. \Go{de-f-M17-356}{Bd. XVII, pag. 356} hervor, dass wir zum Beweise unseres Satzes, dass \(S\) und \((0 \ldots 1)\) von gleicher Mächtigkeit sind, gelangen werden, wenn es uns möglich ist, zu zeigen, dass die beiden Mengen \(L\) und \(F\) gleiche Mächtigkeit haben; letzteres ist aber wirklich der Fall, wie wir nun leicht sehen können.

Ist \(f\) ein beliebiger Punkt von \(F\), so können wir, da die Menge \(\{\psi_\nu\}\) überalldicht ist, eine derselben zugehörige unendliche Reihe von Punkten aufstellen:
\[\psi_{\lambda_1}, \psi_{\lambda_2}, \ldots, \psi_{\lambda_\nu}, \ldots \tag{13}\]
so dass:
\[\Lim_{\nu=\infty} \psi_{\lambda_\nu} = f.\]
Diese Punktreihe bestimmt eine entsprechende Intervallreihe:
\[(a_{\lambda_1} \ldots b_{\lambda_1}). (a_{\lambda_2} \ldots b_{\lambda_2}), \ldots, (a_{\lambda_\nu} \ldots b_{\lambda_\nu}), \ldots\text{\Sic{c155}} \tag{14}\]
die sich nothwendig einem bestimmten Punkte \(l\) der Menge \(L\) als Grenze nähern.

Dass sie sich einem bestimmten Grenzpunkte nähern müssen, folgt leicht aus der Lagenbeziehung der beiden Reihen (10) und (3) und ebenso, dass dieser Grenzpunkt nicht etwa ein zu \(J\) gehöriger Punkt sein kann.

Nimmt man anstatt der Reihe (13) eine andere der Menge \(\{\psi_\nu\}\) angehörige Punktfolge, die sich aber demselben Punkt \(f\) als Grenzpunkt nähert, so kommt man zwar auch zu einer andern entsprechenden Intervallreihe an Stelle von (14), überzeugt sich aber ebenso leicht, dass diese keinen andern Grenzpunkt haben kann, als den schon gefundenen \(l\).

Geht man umgekehrt von einem beliebigen Punkt \(l\) der Menge \(L\) aus und wählt irgend eine Intervallreihe (14), die sich ihm als Grenzpunkt unendlich nähert, so kommt man mit Hülfe von (13) zu einem bestimmten zugehörigen Punkt \(f\) der Menge \(F\), welcher derselbe bleibt, sobald wir nur von ein und demselben Punkt \(l\) der Menge \(L\) ausgehen. Die sämmtlichen Punkte \(l\) unsrer Menge \(L\) sind also in gegenseitig eindeutige und vollständige Beziehung zu sämmtlichen Punkten \(f\) der Menge \(F\) gebracht, das heisst: die beiden Mengen \(L\) und \(F\) sind von gleicher Mächtigkeit, woraus, wie oben bemerkt, folgt, dass \emph{die gegebene perfecte lineare Menge \(S\) gleiche Mächtigkeit hat mit dem Linearcontinuum} \((0 \ldots 1)\).

\ShortRule
Im Vorhergehenden habe ich gezeigt, dass irgend eine perfecte lineare Menge, welche in keinem Intervall überalldicht ist, sich auf ein Linearcontinuum, z. B. auf das vollständige Intervall \((0 \ldots 1)\) vollständig mit \NFolio{M23}{486}gegenseitiger Eindeutigkeit beziehen lässt, folglich mit ihm von gleicher Mächtigkeit ist. Ich will nun zeigen, wie sich derselbe Satz in Bezug auf eine \emph{ganz beliebige} lineare perfecte Menge beweisen lässt.

Sei also jetzt \(S\) irgend eine derartige Punktmenge im Intervall \((- \infty \cdots + \infty)\).

Es werden im Allgemeinen gewisse, nicht aneinander grenzende, \emph{keiner Vergrösserung fähige} Intervalle vorhanden sein, in denen \(S\) \emph{überalldicht} ist und die folglich, da \(S\) \emph{perfect} ist, mit \emph{allen ihren Punkten} zu \(S\) gehören. Sie bilden zusammen eine Intervallmenge von der \emph{ersten} Mächtigkeit, wie Ann. \Go{de-f-M20-118}{Bd. XX, pag. 118} gezeigt worden ist.

Wir wollen diese Intervalle in irgend einer Ordnung als einfach unendliche Reihe gedacht, wie folgt schreiben:
\[(c_1 \ldots d_1), (c_2 \ldots d_2), \ldots, (c_\nu \ldots d_\nu), \ldots \tag{15}\]

Da wir sie so gross annehmen, dass sie bei keiner Vergrösserung die Beziehung zu \(S\) behalten würden, wonach \(S\) in ihnen überalldicht bleibt, so folgt daraus leicht, dass sie durch diese Bedingung für jedes \(S\) völlig bestimmt sind, dass sie nicht an einander grenzen und dass in dem Zwischenraum zwischen je zweien von ihnen die Menge \(S\) nicht überalldicht ist.

Ausser diesen Intervallen (15), welche mit ihrem vollen Punktbestand der Menge \(S\) angehören, wird im allgemeinen eine andere Intervallmenge existiren, welche, wenn sie aus unendlich vielen Intervallen besteht, ebenfalls die \emph{erste} Mächtigkeit hat und die gleichfalls durch die Menge \(S\) bestimmt ist; jedes dieser Intervalle soll einen \emph{perfecten Bestandtheil} von \(S\) enthalten, der in keinem Theilintervalle überalldicht ist und dem die Endpunkte des Intervalles zugehörig sind; auch sollen diese Intervalle so gross genommen werden, dass bei weiterer Vergrösserung sie aufhören würden in der angegebenen Beziehung zu \(S\) zu stehen. Diese \emph{zweite} Intervallmenge wollen wir mit:
\[(e_1 \ldots f_1), (e_2 \ldots f_2), \ldots, (e_\nu \ldots f_\nu), \ldots \tag{16}\]
bezeichnen.

Die in diesen Intervallen enthaltenen perfecten Bestandtheile von \(S\) wollen wir entsprechend mit:
\[S_1, S_2, \ldots, S_\nu, \ldots \tag{17}\]
bezeichnen.

Aus der Erklärung, welche wir gegeben haben, folgt ohne weiteres, dass die Intervalle von (1\Sic{c156}) \emph{höchstens} an ihren Endpunkten mit Intervallen der Reihe (2\Sic{c157}) zusammenstossen, im übrigen aber ganz ausserhalb derselben zu liegen kommen.

Wir haben nun folgende Zerlegung der perfecten Menge \(S\):
\[S \equiv \Sigma(c_\nu \ldots d_\nu) + \Sigma S_\nu. \tag{18}\] \NFolio{M23}{487}Zu bemerken ist hierbei, (da \(e_\nu\) und \(f_\nu\) immer Punkte von \(S_\nu\) sind und da es vorkommen kann, dass sich Intervalle in der Reihe (1\Sic{c159}) mit Intervallen der Reihe (2\Sic{c158}) berühren) dass Glieder der ersten Summe in unserer Gleichung (4\Sic{c160}) mit Gliedern der zweiten Summe einzelne Punkte gemein haben können; um die Zerlegung (4\Sic{c161}) der Menge \(S\) von dieser Unbequemlichkeit zu befreien, wollen wir mit \(\bar{S}_\nu\) diejenige Menge verstehen, welche aus \(S_\nu\) dadurch hervorgeht, dass wir davon den Punkt oder die beiden Punkte in Abzug bringen, welche \(S_\nu\) mit höchstens zwei Intervallen der Reihe (1\Sic{c162}) (nämlich nach links oder nach rechts hin) gemeinsam haben könnte, so dass \(S_\nu \equiv \bar{S}_\nu\) ist in allen Fällen, wo solche Berührungspunkte nicht existiren, dagegen in den übrigen Fällen entweder: \(S_\nu \equiv \bar{S}_\nu + e_\nu + f_\nu\), oder \(\equiv \bar{S}_\nu + e_\nu\) oder \(\equiv \bar{S}_\nu + f_\nu\) ist, jenachdem \(S_\nu\) zu beiden Seiten an Intervalle der Reihe (1\Sic{c163}) grenzt, oder nur zu ihrer Linken oder nur zu ihrer Rechten mit einem dieser Intervalle einen Punkt gemein hat.

Wir können nun offenbar auch schreiben:
\[S \equiv \Sigma(c_\nu \ldots d_\nu) + \Sigma \bar{S}_\nu, \tag{19}\]
und hier ist \(S\) in Bestandtheile \((c_\nu \ldots d_\nu)\) und \(\bar{S}_\nu\) zerlegt, die unter einander keinen Zusammenhang haben.

Jeder Bestandtheil \((c_\nu \ldots d_\nu)\) hat, weil er selbst ein Continuum ist, die Mächtigkeit von \((0 \ldots 1)\); das gleiche gilt aber auch, wie wir im Vorhergehenden bewiesen haben, von jedem Bestandtheil \(S_\nu\), folglich auch vom Bestandtheil \(\bar{S}_\nu\), da er aus \(S_\nu\) durch Abtrennung von höchstens zwei Punkten hervorgeht. (Letzteres ist leicht zu beweisen mit Anwendung der Methode, die ich in Borchardts Journal, \Go{de-f-C84-254}{Bd. 84, pag. 254} gebraucht habe).

So haben wir nun in Formel (19) \(S\) zerlegt in eine \emph{endliche} oder \emph{abzählbar unendliche} Anzahl von Theilmengen \((c_\nu \ldots d_\nu)\) und \(\bar{S}_\nu\), von welchen \emph{jede} die Mächtigkeit des Linearcontinuums hat.

Nach einem bekannten in Borchardts J., Bd. 84 bewiesenen Satze hat folglich auch die perfecte Menge \(S\) die Mächtigkeit von \((0 \ldots 1)\) und es haben daher \emph{alle} linearen \emph{perfecten} Mengen \emph{gleiche} Mächtigkeit.

In einem späteren Paragraphen will ich denselben Satz für perfecte Mengen beweisen, die einem Raum mit \(n\) Dimensionen angehören.

Zunächst will ich aber bei den \emph{linearen} Punktmengen stehen bleiben und zeigen, welcher Schluss sich aus dem soeben bewiesenen Satze auf die Mächtigkeiten der \emph{abgeschlossenen} linearen Mengen ziehen lässt.

Falls die \emph{abgeschlossene} lineare Menge \(P\) \emph{nicht} von der \emph{ersten} Mächtigkeit\Sic{c164}, d. h. in dem Falle, dass sie irreductibel ist, zerfällt sie nach dem Theorem E' in \Go{de-M23-s17}{§ 17} in eine bestimmte Menge \(R\) von der \emph{ersten} Mächtigkeit und in eine bestimmte perfecte Menge \(S\), so dass:
\NFolio{M23}{488}\[P \equiv R + S.\]
Schreiben wir \(R\) in der Form \(\{r_\nu\}\), so haben wir:
\[P \equiv \{r_\nu\} + S. \tag{20}\]

Sei \(\{\eta_\nu\}\) irgend eine im Intervall \((0 \ldots 1)\) enthaltene Punktmenge \emph{erster} Mächtigkeit, \(\{u\}\) die Menge der übrigen Punkte dieses Intervalles und \(\{\vartheta_\nu\}\) irgend eine in \(\{u\}\) enthaltene Punktmenge \emph{erster} Mächtigkeit, \(\{v\}\) der Inbegriff aller übrigen Punkte der Menge \(\{u\}\); wir haben alsdann:
\[\begin{aligned} (0 \ldots 1) &\equiv \{\eta_\nu\} + \{\vartheta_\nu\} + \{v\} \\ \{u\} &\equiv \{\vartheta_{2\nu}\} + \{\vartheta_{2\nu-1}\} + \{v\} \end{aligned}\]
und weil:
\[\{\eta_\nu\} \sim \{\vartheta_{2\nu}\}; \quad \{\vartheta_\nu\} \sim \{\vartheta_{2\nu-1}\}; \quad \{v\} \sim \{v\},\]
so folgt hieraus:
\[(0 \ldots 1) \sim \{u\},\]
mithin ist auch:
\[S \sim \{u\}. \tag{21}\]
Nun ist:
\[(0 \ldots 1) \equiv \{\eta_\nu\} + \{u\}. \tag{22}\]
Aus den Formeln (20), (21) und (22) folgt nun:
\[P \sim (0 \ldots 1), \tag{23}\]
d. h. wenn die abgeschlossene lineare Punktmenge \(P\) nicht die \emph{erste} Mächtigkeit hat, so hat sie die Mächtigkeit des Linearcontinuums.

Wir haben also folgenden Satz:

\emph{Eine unendliche abgeschlossene lineare Punktmenge hat entweder die erste Mächtigkeit oder sie hat die Mächtigkeit des Linearcontinuums, sie kann also entweder in der Form Funct. \((\nu)\) oder in der Form Funct. \((x)\) gedacht werden, wo \(\nu\) eine unbeschränkt veränderliche endliche ganze Zahl und \(x\) eine unbeschränkt veränderliche beliebige Zahl des Intervalls \((0 \ldots 1)\) ist.}

Dass dieser merkwürdige Satz eine weitere Gültigkeit auch für \emph{nicht abgeschlossene} lineare Punktmengen und ebenso auch für alle \(n\)-dimensionalen Punktmengen hat, wird in späteren Paragraphen bewiesen werden. (Vergl. Borchardts J., \Go{de-f-C84-257}{Bd. 84, pag. 257}).

Hieraus wird mit Hülfe der in \Go{de-f-M21b-582}{Bd. XXI, pag. 582} \emph{bewiesenen} Sätze geschlossen werden, dass das \emph{Linearcontinuum die Mächtigkeit der zweiten Zahlenclasse (II.) hat.}

\Sp{Halle}, 15. Novbr. 1883.

\Center{(Fortsetzung folgt).}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{A04}{1}{1884b. De la puissance des ensembles parfaits}{1}
\Source{Acta Mathematica 4 (1884), pp. 381–392}
\NFolio{A04}{381}\ChapTitle{DE LA PUISSANCE DES ENSEMBLES PARFAITS DE POINTS.}
\Center{Extrait d'une lettre adressée à l'éditeur}
\Center{PAR}
\Center{G. CANTOR}
\Center{à HALLE.}
\(\ldots\) Quant à mon théorème, qui exprime, que les ensembles \emph{parfaits} de points ont tous la même puissance, savoir la puissance du \emph{continu}, je prétends le démontrer, en me bornant d'abord aux ensembles parfaits linéaires,\Fn{M. I. \textsc{Bendixson} invité par M. \textsc{Cantor} à essayer de prouver ce même théorème, en a communiqué une démonstration à la séance du séminaire de l'université de Stockholm, le 21 Novembre 1883. Cette démonstration, qui a été trouvée sans que l'auteur ait eu connaissance des recherches que M. \textsc{Cantor} veut bien me permettre de publier ici, a été présentée à l'Académie royale des sciences de Stockholm, le 12 Décembre 1883. Elle se trouve dans \Sp{Bihang till Svenska Vetenskapsakademiens Handlingar}. La démonstration de M. \textsc{Bendixson} embrasse le cas d'un ensemble parfait de \(n\) dimensions. \NPar \emph{L'éditeur.}} comme il suit. Soit \(S\) un ensemble parfait de points quelconque, \emph{qui n'est condensé dans l'étendue d'aucun intervalle}, si petit qu'il soit; nous admettons, que \(S\) est contenu dans l'intervalle \((0\ldots 1)\), dont les points extrêmes \(0\) et \(1\) appartiennent a\Sic{c003} \(S\); il est évident que tous les autres cas, dans lesquels l'ensemble parfait n'est condensé dans l'étendue d'aucun intervalle, peuvent par projection être réduits à celui-ci.

Or, il existe d'après mes considérations dans \Sp{Acta mathematica} T. 2 pag. 378 un nombre infini d'intervalles distincts, tout à fait séparés l'un de l'autre, que nous nous représentons rangés suivant leur\Sic{c004} grandeurs, \NFolio{A04}{382}de sorte que les intervalles plus petits viennent après les plus grands; nous les désignons, dans cet ordre, par:
\[(a_1\ldots b_1), (a_2\ldots b_2), \ldots, (a_\nu\ldots b_\nu), \ldots; \tag{1}\]
ils sont par rapport à l'ensemble \(S\) tels que dans l'intérieur de chacun ne tombe aucun point de \(S\), tandis que leurs points extrêmes \(a_\nu\) et \(b_\nu\) en concurrence avec les autres points-limites de l'ensemble de points \(\{a_\nu, b_\nu\}\) appartiennent à \(S\) et le déterminent; nous désignons par \(g\) l'un quelconque de ces autres points-limites de \(\{a_\nu, b_\nu\}\), par \(\{g\}\) leur ensemble; nous avons:
\[S \equiv \{a_\nu\}+\{b_\nu\}+\{g\}. \tag{2}\]
En outre la série (1) d'intervalles est telle que l'espace entre deux d'entre eux \((a_\nu\ldots b_\nu)\) et \((a_\mu\ldots b_\mu)\) en contient toujours une infinité d'autres et que de plus, \((a_\rho\ldots b_\rho)\) étant un quelconque de ces intervalles, il y en a d'autres de la même série (1) qui se rapprochent infiniment soit du point \(a_\rho\), soit du point \(b_\rho\); car \(a_\rho\) et \(b_\rho\), comme appartenant comme \emph{points} à l'ensemble parfait \(S\), en sont aussi des \emph{points-limites.}

Cela établi, je prends un ensemble de la première puissance quelconque:
\[\varphi_1, \varphi_2, \ldots, \varphi_\nu, \ldots, \tag{3}\]
ensemble de points distincts et placés tous dans l'intervalle \((0\ldots 1)\), \emph{dans toute l'étendue duquel ils sont condensés}; seulement je suppose que ces points extrêmes \(0\) et \(1\) ne se trouvent pas entre les \(\varphi_\nu\).

Pour citer un exemple d'un ensemble tel qu'il nous le faut ici, je rappelle la forme de série, où j'ai mis l'ensemble de tous les nombres rationnels \(\geqq 0\) et \(\leqq 1\) dans \Sp{Acta mathematica} T. 2 pag. 319 et où pour notre but il faut supprimer seulement les deux premiers termes, qui y sont \(0\) et \(1\).

Mais je tiens à ce que la série (3) soit laissée dans toute sa généralité.

Voici maintenant ce que j'avance: \emph{l'ensemble de points \(\{\varphi_\nu\}\) et l'ensemble d'intervalles \(\{(a_\nu\ldots b_\nu)\}\) peuvent être associés avec un sens unique l'un à l'autre de sorte que, \((a_\nu\ldots b_\nu)\) et \((a_\mu\ldots b_\mu)\) étant deux intervalles quelconques appartenant à la série} (1), \emph{puis \(\varphi_{k_\nu}\) et \(\varphi_{k_\mu}\) étant les points correspondants de la série} (3), \emph{on a toujours le nombre \(\varphi_{k_\nu}\) plus petit ou plus grand que} \NFolio{A04}{383}\emph{\(\varphi_{k_\mu}\) selon que dans le segment \((0\ldots 1)\) l'intervalle \((a_\nu\ldots b_\nu)\) est placé avant l'intervalle \((a_\mu\ldots b_\mu)\) ou après lui.}\Fn{Il ne s'agit donc pas ici de la place \(\nu\) et \(\mu\) qu'occupent ces intervalles dans la série (1).}

Une telle correspondance des deux ensembles \(\{\varphi_\nu\}\) et \(\{(a_\nu\ldots b_\nu)\}\) se peut faire par exemple d'après la règle suivante:

Nous associons à l'intervalle \((a_1\ldots b_1)\) le point \(\varphi_1\), à l'intervalle \((a_2\ldots b_2)\) le terme au plus petit indice de la série (3), nous le désignons par \(\varphi_{k_2}\), qui a la même relation par rapport au plus ou moins avec \(\varphi_1\), que l'intervalle \((a_2\ldots b_2)\) avec \((a_1\ldots b_1)\) par rapport à leur placement dans le segment \((0\ldots 1)\); de plus nous associons à l'intervalle \((a_3\ldots b_3)\) le terme au plus petit indice, qui a la même relation par rapport au plus ou moins avec \(\varphi_1\) et avec \(\varphi_2\)\Sic{c005}, que l'intervalle \((a_3\ldots b_3)\) avec les intervalles \((a_1\ldots b_1)\) et \((a_2\ldots b_2)\) respectivement par rapport à leur placement dans le segment \((0\ldots 1)\).

Généralement nous associons à l'intervalle \((a_\nu\ldots b_\nu)\) le terme au plus petit indice de la série (3), nous le nommerons \(\varphi_{k_\nu}\), tel, qu'il a la même relation par rapport au plus ou moins avec tous les points \(\varphi_1,\penalty300  \varphi_{k_2},\penalty300  \ldots,\penalty300  \varphi_{k_{\nu-1}}\) dont il a été déjà disposé, que l'intervalle \((a_\nu\ldots b_\nu)\) avec les intervalles correspondants \((a_1\ldots b_1),\penalty300  (a_2\ldots b_2),\penalty300  \ldots,\penalty300  (a_{\nu-1}\ldots b_{\nu-1})\) par rapport à leur placement dans le segment \((0\ldots 1)\).

J'avance, que d'après cette règle \emph{les points \(\varphi_1,\penalty300  \varphi_2,\penalty300  \ldots,\penalty300  \varphi_\nu,\penalty300  \ldots\) de la suite} (3) \emph{seront successivement, quoique selon un ordre différent de la loi de la série} (3), \emph{associés} \textbf{tous} \emph{à des intervalles distincts de la série} (1); car à chaque relation par rapport au plus ou moins entre des points en nombre fini de la série (3) il se trouve plusieurs fois une rélation\Sic{c006} conforme par rapport à la place dans le segment \((0\ldots 1)\) entre des intervalles en même nombre de la série (1); cela tient à ce que l'ensemble \(S\) est un ensemble parfait qui n'est condensé dans aucun intervalle, quelque petit qu'il soit.

Pour simplifier nous poserons:
\[\varphi_1 = \psi_1; \varphi_{k_2} = \psi_2; \ldots; \varphi_{k_\nu} = \psi_\nu; \ldots\]
Par conséquent la série suivante:
\[\psi_1, \psi_2, \ldots, \psi_\nu, \ldots \tag{4}\] \NFolio{A04}{384}se compose absolument des mêmes éléments que la série (3); \emph{les deux séries} (3) \emph{et} (4) \emph{ne diffèrent que par rapport à la succession de leurs termes.}

La série (4) de points \(\psi_\nu\) a donc ce rapport remarquable avec la série (1) d'intervalles, que toutes les fois que \(\psi_\nu\) est plus petit ou plus grand que \(\psi_\mu\), aussi \(a_\nu\) et \(b_\nu\) sont respectivement plus petits ou plus grands que \(a_\mu\) et \(b_\mu\). Et je rappelle de nouveau que l'ensemble \(\{\psi_\nu\}\), puisqu'il coïncide avec l'ensemble donné \(\{\varphi_\nu\}\), à part la succession des termes, est condensé dans toute l'étendue du segment \((0\ldots 1)\) et que les points extrêmes de celui-ci, \(0\) et \(1\), n'appartiennent pas à cet ensemble.

Les conséquences d'une telle association des deux ensembles \(\{\psi_\nu\}\) et \(\{(a_\nu\ldots b_\nu)\}\) sont maintenant, comme il est \emph{facile} de le démontrer, les suivantes:

\emph{Si \((a_{\lambda_1}\ldots b_{\lambda_1}),\penalty300  (a_{\lambda_2}\ldots b_{\lambda_2}),\penalty300  \ldots,\penalty300  (a_{\lambda_\nu}\ldots b_{\lambda_\nu}),\penalty300  \ldots\) est une série quelconque d'intervalles appartenants à la série} (1), \emph{qui convergent infiniment soit vers le point \(a_\rho\), soit vers le point \(b_\rho\), alors la série correspondante de points \(\psi_{\lambda_1},\penalty300  \psi_{\lambda_2},\penalty300  \ldots,\penalty300  \psi_{\lambda_\nu},\penalty300  \ldots\), appartenants tous à la série} (4), \emph{converge infiniment vers le point \(\psi_\rho\), et réciproquement.}

\emph{Si \((a_{\lambda_1}\ldots b_{\lambda_1}),\penalty300  (a_{\lambda_2}\ldots b_{\lambda_2}),\penalty300  \ldots,\penalty300  (a_{\lambda_\nu}\ldots b_{\lambda_\nu}),\penalty300  \ldots\) est une série quelconque de la même espèce, mais telle, que ses termes convergent infiniment vers un point \(g\) de l'ensemble \(S\) (voir la formule} (2) \emph{et la signification de \(g\)), alors la série correspondante \(\psi_{\lambda_1},\penalty300  \psi_{\lambda_2},\penalty300  \ldots,\penalty300  \psi_{\lambda_\nu},\penalty300  \ldots\) à son tour converge infiniment vers un point déterminé du segment \((0\ldots 1)\), qui ne coïncide avec aucun point de la série} (3) \emph{ou} (4) \emph{et qui de plus est entièrement déterminé par \(g\); nous désignerons ce point correspondant à \(g\) par \(h\); réciproquement soit \(h\) un point quelconque du segment \((0\ldots 1)\), qui n'appartient pas à la série} (3) \emph{ou} (4) \emph{il détermine un point \(g\) de l'ensemble \(S\) différent des points \(a_\nu\) et \(b_\nu\); en sorte que les deux nombres variables \(g\) et \(h\) sont des fonctions à sens unique l'une de l'autre et que les ensembles \(\{g\}\) et \(\{h\}\) par suite sont certainement de la même puissance.}

De là suit la démonstration du théorème en question.

Car nous avons d'après la formule (2):
\[S \equiv \{a_\nu\}+\{b_\nu\}+\{g\}.\]

Puis il est évident que:
\[(0\ldots 1) \equiv \{\varphi_{2\nu}\}+\{\varphi_{2\nu-1}\}+\{h\}.\] \NFolio{A04}{385}Mais comme on a les formules suivantes:
\[\{a_\nu\} \sim \{\varphi_{2\nu}\}; \{b_\nu\} \sim \{\varphi_{2\nu-1}\} \text{ et } \{g\} \sim \{h\}\]
on conclut d'après le théorème (E) des \Sp{Acta Mathematica} T. 2 p. 318 la formule:
\[S \sim (0\ldots 1)\]
c'est à dire l'ensemble parfait \(S\) a la même puissance que le segment continu \((0\ldots 1)\); ce qui était à démontrer.

\ShortRule
\(\ldots\) Cette démonstration a l'avantage de nous dévoiler une grande classe remarquable de fonctions \emph{continues} d'une variable réelle \(x\), dont les propriétés donnent lieu à des recherches intéressantes, soit en les considérant d'après la définition, qui se rattache à notre développement, \emph{soit en tâchant de les mettre sous la forme de séries trigonométriques, qui certainement leur sont conformes, parce que ces fonctions continues ne jouissent pas d'un nombre infini de maxima et minima.}

En effet nous pouvons établir dans l'intervalle \((0\ldots 1)\) une fonction \(\psi(x)\) satisfaisant aux conditions suivantes:

Lorsque \(x\) est compris dans l'un quelconque des intervalles \((a_\nu\ldots b_\nu)\) c'est à dire pour \(a_\nu \leqq x \leqq b_\nu\) \(\psi(x)\) est égale à \(\psi_\nu\); lorsque \(x\) reçoit une valeur \(g\) qui s'obtient comme limite d'une série d'intervalles \((a_{\lambda_1}\ldots b_{\lambda_1}),\penalty300  \ldots,\penalty300  (a_{\lambda_\nu}\ldots b_{\lambda_\nu}),\penalty300  \ldots\) alors on définit:
\[\psi(g) = h = \lim_{\nu=\infty} \psi_{\lambda_\nu}. \tag{5}\]

\emph{Certe\Sic{c007}, la fonction \(\psi(x)\)}, d'après ce que nous avons vu, \emph{est une fonction continue, monotone}\Fn{C'est une \emph{expression} introduite par M. \textsc{Ch. Neumann} (voir \emph{Ueber die nach Kreis-, Kugel- und Cylinder-functionen fortschreitenden Entwickelungen.} Leipzig 1881, p. 26).} \emph{de la variable continue \(x\); lorsque \(x\) croît de \(0\) à \(1\), \(\psi(x)\) varie d'une manière continue sans diminuer de \(0\) à \(1\); son image} \NFolio{A04}{386}\emph{géométrique se compose d'un ensemble scalariforme de segments droits, tous parallèles à l'axe des \(x\) et de certains points interposés, qui font, que cette courbe devient un continu.} Un cas particulier de ces fonctions est déjà compris dans un exemple, que j'ai mentionné dans \Sp{Acta mathematica} T. 2, pag. 407. En posant:
\[z = \frac{c_1}{3}+\frac{c_2}{3^2}+\ldots+\frac{c_\rho}{3^{\rho}}+\ldots, \tag{6}\]
où les coefficients \(c_\mu\)\Sic{c008} peuvent prendre à volonté les deux valeurs \(0\) et \(2\) et où la série peut être composée d'un nombre fini ou infini de membres, l'ensemble \(\{z\}\) est un ensemble \emph{parfait} \(S\), situé dans l'intervalle \((0\ldots 1)\), les points extrêmes \(0\) et \(1\) appartiennent à cet ensemble \(\{z\}\); de plus l'ensemble \(\{z\} = S\) est ici tel, qu'il n'est condensé dans l'étendue d'aucun intervalle, si petit qu'il soit; enfin on peut aussi s'assurer, que cet ensemble \(S = \{z\}\) a une \emph{grandeur} \(\mathfrak{I}(S)\) (\emph{notion} que j'expliquerai à l'instant) égale à zéro.

Ici les points, que nous avons désignés par \(b_\nu\) résultent de la formule (6) pour \(z\) en prenant \(c_\rho = 0\) à partir d'un certain \(\rho\) plus grand que \(1\), en sorte que tous les \(b_\nu\) sont compris dans la formule:
\[b_\nu = \frac{c_1}{3}+\frac{c_2}{3^2}+\ldots+\frac{c_{\mu-1}}{3^{\mu-1}}+\frac{2}{3^{\mu}}. \tag{7}\]
Les points \(a_\nu\) résultent de la même formule pour \(z\), en prenant \(c_\rho\) à partir d'un certain \(\rho\) toujours égal à \(2\), en sorte qu'en vertu de l'équation:
\[1 = \frac{2}{3}+\frac{2}{3^2}+\frac{2}{3^3}+\ldots\]
on a, en prenant \(c_\mu = 0\), \(c_{\mu+1} = c_{\mu+2} = \ldots = 2\),
\[a_\nu = \frac{c_1}{3}+\frac{c_2}{3^2}+\ldots+\frac{c_{\mu-1}}{3^{\mu-1}}+\frac{1}{3^{\mu}}. \tag{8}\]
Joignons maintenant la variable \(z\) à une autre \(y\), définie par la formule:
\[y = \frac{1}{2}\left( \frac{c_1}{2}+\frac{c_2}{2^2}+\ldots+\frac{c_\rho}{2^{\rho}}+\ldots \right) \tag{9}\] \NFolio{A04}{387}dans laquelle nous convenons, que les coefficients \(c_\rho\) ont la même valeur que dans (6).

Par cette liaison \(y\) devient évidemment une fonction de \(z\), que nous appellons\Sic{c009} \(\psi(z)\). Remarquons maintenant que les deux valeurs de \(\psi(z)\) pour \(z = a_\nu\) et pour \(z = b_\nu\) deviennent égales, savoir:
\[\psi(a_\nu) = \psi(b_\nu) = \frac{1}{2}\left( \frac{c_1}{2^1}+\frac{c_2}{2^2}+\ldots+\frac{c_{\mu-1}}{2^{\mu-1}}+\frac{2}{2^{\mu}} \right).\]
De là resulte\Sic{c010} une fonction continue et monotone \(\psi(x)\) de la variable continue \(x\), définie de la manière suivante:

Pour \(a_\nu < x < b_\nu\) on pose: \(\psi(x) = \psi(a_\nu) = \psi(b_\nu)\), et pour \(x = z\) on a \(\psi(x) = y = \psi(z)\).

M. L. \textsc{Scheeffer} à Berlin a observé, que cette fonction \(\psi(x)\), ainsi que beaucoup d'autres, est en contradiction avec un théorème de M. \textsc{Harnack} (v. \Sp{Math. Annalen} Bd. 19, pag. 241, Lehrs. 5). En effet cette fonction \(\psi(x)\) a sa dérivée \(\psi'(x)\) égale a\Sic{c011} zéro pour toutes les valeurs de \(x\), à l'exception de ceux\Sic{c012}, que nous avons nommées \(z\); celles-ci constituent un ensemble parfait \(\{z\}\), dont la grandeur \(\mathfrak{I}(\{z\})\) est égale à zéro. Mais M. \textsc{Scheeffer} m'a aussi dit, qu'il pouvait remplacer ce théorème par un autre, qui serait exempt de doute; j'espère qu'il publiera bientôt dans les \Sp{Acta} ses recherches sur ce sujet aussi bien que sur diverses autres questions intéressantes, dont il s'occupe.

\ShortRule
\(\ldots\) Dans ce qui précède j'ai démontré, que tous les ensembles parfaits et linéaires de points, qui ne sont condensés dans aucune partie du segment, dans lequel ils sont placés, si petite qu'elle soit, sont de la même puissance que le continu linéaire.

Prenons maintenant un ensemble parfait et linéaire de points \(S\) \emph{quelconque}, placé dans l'intervalle \((-\omega\ldots+\omega)\) je dis qu'également cet ensemble \(S\) a la puissance du continu \((0\ldots 1)\).

En effet, comme nous avons déjà traité le cas, où l'ensemble \(S\) n'est condensé dans aucune partie continue du segment \((-\omega\ldots+\omega)\), prenons \NFolio{A04}{388}un intervalle quelconque \((c\ldots d)\), dans l'intérieur duquel \(S\) soit condensé partout. Tous les points de \((c\ldots d)\) appartiendront aussi à \(S\), parce que \(S\) est un ensemble parfait.

L'ensemble de points \((c\ldots d)\) est un système partiel de \(S\) et \(S\) un système partiel du segment \((-\omega\ldots+\omega)\). Comme l'ensemble \((c\ldots d)\) a la même puissance que l'ensemble \((-\omega\ldots+\omega)\), on en conclut aussi, que \(S\) a la même puissance que \((-\omega\ldots+\omega)\), c'est à dire la puissance de \((0\ldots 1)\); car on a le théorème général:

»\emph{Étant donné un ensemble bien défini \(M\) d'une puissance quelconque, un ensemble partiel \(M'\) pris dans \(M\) et un ensemble partiel \(M''\) pris dans \(M'\), si le dernier système \(M''\) possède la même puissance que le premier \(M\), l'ensemble moyen \(M'\) est aussi toujours de la même puissance que \(M\) et \(M''\).}» (Voir \Sp{Acta mathematica}, T. 2, pag. 392).

Lorsqu'un ensemble \(P\) est tel, que son premier ensemble dérivé \(P^{(1)}\) en est diviseur, je nomme \(P\) un \emph{ensemble fermé.}

Chaque ensemble \emph{fermé} \(P\) d'une puissance supérieure à la première se décompose, comme nous le savons, d'une seule manière en un ensemble \(R\) de la première puissance et en un ensemble parfait \(S\). On en conclut au moyen des théorèmes obtenus, le suivant: »\emph{Tous les ensembles fermés de points se divisent en deux classes, les uns sont de la première puissance, les autres ont la puissance du continu arithmétique.}» Dans une prochaine communication je montrerai que cette division en deux classes a aussi lieu pour les ensembles de points \emph{non fermés.} Par là nous arriverons à l'aide des principes du § 13 de mon mémoire dans \Sp{Acta mathematica} T. 2, pag. 390, à la détermination de la \emph{puissance} du \emph{continu arithmétique}, en démontrant qu'elle coïncide avec celle de la \emph{deuxième classe des nombres (II).}

\ShortRule
\(\ldots\) Il y a une \emph{notion} de \emph{volume} ou de \emph{grandeur}, qui se rapporte à tout ensemble \(P\), situé dans un espace plan \(G_n\) à \(n\) dimensions, que cet ensemble \(P\) soit continu ou non.

Dans le cas ou\Sic{c013} \(P\) se réduit à un ensemble continu à \(n\) dimensions, ou à un système de tels ensembles, cette notion se confond avec la notion ordinaire de volume.

\NFolio{A04}{389}Lorsque \(P\) est un continu à un nombre de dimensions plus petit que \(n\) la valeur du volume devient zéro; la même chose arrive lorsque \(P\) est tel que \(P^{(1)}\) a la première puissance et encore dans divers autres cas. Mais ce qui, au premier moment, paraîtra peut être\Sic{c014} étonnant, c'est que ce volume, je le désigne par \(\mathfrak{I}(P)\), a quelquefois une valeur différente de zéro pour des ensembles \(P\) contenus dans \(G_n\) de l'espèce de ceux, qui ne sont condensés dans aucune partie continue à \(n\) dimensions de \(G_n\), si petite qu'elle soit.

J'arrive à cette notion générale de \emph{volume} ou de \emph{grandeur} \(\mathfrak{I}(P)\) d'un ensemble \emph{quelconque} \(P\) contenu dans \(G_n\) en prenant \emph{chaque} point \(p\), qui appartient à \(P\) ou à \(P^{(1)}\), pour centre d'une sphère pleine à \(n\) dimensions au rayon \(\rho\), que nous appellerons \(K(p, \rho)\). Le plus petit multiple de tous\Sic{c015} ces sphères pleines \(K(p, \rho)\) (voir la définition du plus petit multiple, \Sp{Acta mathematica} T. 2, pag. 357) savoir:
\[\mathfrak{M}[K(p, \rho)],\]
(où \(\rho\) est une constante) constitue pour chaque valeur de \(\rho\) un ensemble qui se compose de pièces continues à \(n\) dimensions et dont le volume se détermine d'après les règles connues au moyen d'une intégrale \(n\)-tiple.

Soit \(f(\rho)\) la valeur de cette intégrale; \(f(\rho)\) est une fonction continue de \(\rho\), qui diminue avec \(\rho\); la limite de \(f(\rho)\), lorsque \(\rho\) converge vers zéro, me sert de définition du volume \(\mathfrak{I}(P)\); en sorte, que nous avons:
\[\mathfrak{I}(P) = \lim_{\rho=0} f(\rho). \tag{10}\]

\emph{Je fais remarquer expressément} que cette valeur du \emph{volume} ou de la \emph{grandeur} d'un ensemble quelconque \(P\) contenu dans un espace continu plan \(G_n\) à \(n\) dimensions est absolument dépendante de l'espace plan \(G_n\) même, duquel \(P\) est considéré comme une partie composante, et particulièrement du nombre \(n\); de sorte que, si l'on considère \emph{le même ensemble \(P\)} comme une partie constituante d'un autre espace continu plan \(H_m\) la valeur du volume de \(P\) par rapport à l'espace \(H_m\) est en général différente de celle, qui se rapporte au même ensemble \(P\), considéré comme partie constitutive de \(G_n\).

Un carré p. e. dont le côté est égal à l'unité, a sa \emph{grandeur} égale à zéro lorsqu'il est considéré comme partie constituante de l'espace à trois \NFolio{A04}{390}dimensions, mais il a la grandeur égale à \(1\), lorsqu'on le regarde comme partie d'un plan à deux dimensions. Cette notion générale de \emph{volume} ou de \emph{grandeur} m'est indispensable dans les recherches sur les \emph{dimensions} des \emph{ensembles continus}, que j'ai promises dans \Sp{Acta mathematica} T. 2, pag. 407 et que je vous enverrai plus tard pour votre journal.

En nous bornant ici aux ensembles \emph{linéaires} de points, compris dans l'intervalle \((0\ldots 1)\), le \emph{volume} ou la \emph{grandeur} d'un tel ensemble \(P\) se détermine facilement en suivant la méthode exposée dans \Sp{Acta mathematica} T. 2, pag. 378, où nous avons considéré des intervalles, désignés par \((c_\nu\ldots d_\nu)\) et liés d'après une loi manifeste à \(P\) et \(P^{(1)}\) ou, comme je l'ai exprimé là, à \(\mathfrak{M}(P, P^{(1)})\). Nous y avons posé:
\[\sum (d_\nu-c_\nu) = \sigma\]
où \(\sigma\) est une quantité déterminée positive \(\leqq 1\). Or dans notre cas on se convaincra facilement, que l'on a:
\[\mathfrak{I}(P) = 1-\sigma. \tag{11}\]

\ShortRule
\(\ldots\) Les ensembles linéaires parfaits de points \(S\), qui ne sont condensés dans aucun intervalle, si petit qu'il soit, ont en général une grandeur \(\mathfrak{I}(S)\) différente de zéro, mais il\Sic{c016} peuvent aussi avoir une grandeur \(\mathfrak{I}(S)\) égale à zéro.

Quant à ceux, pour lesquels \(\mathfrak{I}(S)\) est différent de zéro, ils peuvent être réduits par composition (addition) et à ceux pour lesquels \(\mathfrak{I}(S) = 0\) et à de tels ensembles parfaits, qui non seulement sont d'une grandeur différente de zéro, mais dont toutes les parties \emph{parfaites}, que l'on obtient en se bornant à des intervalles partiels de \((0\ldots 1)\), ont \emph{à leur tour} une grandeur différente de zéro.

Pour \emph{cette dernière classe} d'ensembles parfaits linéaires il y a une démonstration très simple du théorème démontré plus haut, que leur puissance est celle du continu.

\NFolio{A04}{391}En effet prenons un tel ensemble parfait \(S\) dans l'intervalle \((0\ldots 1)\) et supposons que les points extrêmes \(0\) et \(1\) appartiennent à \(S\); nous établissons d'abord la série (1) d'intervalles \((a_\nu\ldots b_\nu)\), appartenant dans le sens expliqué à l'ensemble parfait \(S\).

Soit \(x\) une grandeur quelconque \(> 0\) et \(\leqq 1\), nous désignons par \(S_x\) l'ensemble, qui est constitué par tous les points de \(S\), qui sont situés dans l'intervalle \((0\ldots x)\) et définissons une fonction \(\varphi(x)\) par les conditions suivantes:
\[\varphi(0) = 0, \quad \varphi(x) = \mathfrak{I}(S_x) \quad \text{ pour } x > 0 \text{ et } \leqq 1.\]
Cette fonction \(\varphi(x)\) est, comme on le voit sans peine, continue et monotone dans l'intervalle \((0\ldots 1)\); pour la valeur \(x = 1\) elle prend la valeur \(\varphi(1) = \mathfrak{I}(S) = c\), différente de zéro d'après l'hypothèse faite par rapport à \(S\). De plus, dans chacun des intervalles \((a_\nu\ldots b_\nu)\), c'est à dire pour \(a_\nu \leqq x \leqq b_\nu\) elle conserve une valeur constante \(\varphi(x) = \varphi(a_\nu) = \varphi(b_\nu)\); lorsque \(x\) est plus petit que \(a_\nu\) on a toujours \(\varphi(x) < \varphi(a_\nu)\), lorsque \(x\) est plus grand que \(b_\nu\) on a \(\varphi(x) > \varphi(b_\nu)\); \emph{cela tient à ce} que nous avons supposé un ensemble \(S\) tel que tout ensemble partiel parfait, que l'on obtient en se bornant à des intervalles partiels de \((0\ldots 1)\) est à son tour d'une \emph{grandeur} différente de zéro.

La fonction continue \(\varphi(x)\) prend toutes les valeurs entre \(0\) et \(c\); elle prend chaque valeur entre celles qui sont égales à \(\varphi(a_\nu) = \varphi(b_\nu)\) un nombre infini de fois, savoir pour tous les \(x\), qui sont \(\leqq a_\nu\)\Sic{c018} et \(\leqq b_\nu\); mais elle ne prend \emph{qu'une seule} fois chaque valeur \(h\) de l'intervalle \((0\ldots c)\), qui est différente des valeurs \(\varphi(a_\nu) = \varphi(b_\nu)\), pour une valeur \emph{distincte} \(g\) de \(x\), où \(g\) diffère de toutes les valeurs appartenant aux intervalles \((a_\nu\ldots b_\nu)\), soit des valeurs extrêmes \(a_\nu\) et \(b_\nu\) soit des intermédiares\Sic{c017}.

Et puisque à chacune de ces valeurs \(g\) de \(x\) il appartient une certaine valeur \(h = \varphi(g)\), différente des valeurs \(\varphi(a_\nu) = \varphi(b_\nu)\), et vice versa, on a comme dans notre première démonstration:
\[\{g\} \sim \{h\}\]
d'où l'on conclut comme plus haut, que la puissance de \(S\) est celle du continu \((0\ldots c)\).

\ShortRule
\NFolio{A04}{392}\(\ldots\) Après avoir obtenu ces résultats je suis revenu à mes recherches sur les séries trigonométriques, que j'ai publiées il y a maintenant treize ans et que j'avais laissées de côté depuis longtemps; non seulement je suis parvenu à démontrer, que le théorème \Sp{Acta mathematica} T. 2 pag. 348 reste juste, lorsque le système de points, que j'y ai désigné par \(P\), est tel, que son ensemble dérivé \(P^{(1)}\) a la première puissance, mais je possède maintenant même quelques résultats pour le cas ou\Sic{c019} \(P^{(1)}\) est d'une puissance plus grande que la première; je vous les enverrai une autre fois.

Halle, 15 Novembre 1883.

\selectlanguage{german}\frenchspacing
\UnitStart{R84}{1}{1884c. Besprechung: H. Cohen}{1}
\Source{Deutsche Litteraturzeitung 5 (1884), columns 266–268}
\NFolio{R84}{266}\Center{Philosophie.}
\noindent \textbf{Herm. Cohen}, Das Princip der Infinitesimalmethode und seine Geschichte. Ein Kapitel zur Grundlegung der Erkenntniskritik. Berlin, Dümmler, 1883. VII u. 162 S. gr. \(8^{\text{o}}\). M. 3,60.

Diese Schrift verfolgt den Zweck, den Begriff des Unendlichkleinen oder Differentials, welcher sich sowol in der Mathematik wie in deren Anwendungen auf Naturwissenschaft so erfolgreich bewährt hat, in das System des transcendentalen Idealismus hinein zu verarbeiten, ihn darin als einen unentbehrlichen, mit den Begriffen von »Qualität« und »Realität« aufs engste zusammenhängenden, aus einem »mechanischen Motiv« entsprungenen und als mit der »intensiven« oder, was dasselbe heißen soll, der »inextensiven« und »protensiven« Größe zusammenfallenden nachzuweisen.

Wer nur einigermaßen sowol mit der Natur des Gegenstandes wie auch mit der umfangreichen, die verschiedensten Gesichtspunkte repräsentierenden Litteratur desselben vertraut ist, wer die Unsicherheit und die Widersprüche kennt, die in den darauf bezüglichen Darstellungen selbst bei hervorragenden Mathematikern und nicht weniger bei namhaften Philosophen gefunden werden, der wird die Schwierigkeiten nicht übersehen, welche dem Verf. nicht nur in der eigentümlichen Beschaffenheit des Stoffes, sondern auch in der Vielheit der zu berücksichtigenden Anschauungen sich entgegen stellten. Dass derselbe durch seine Bekanntschaft mit den Werken der alten und der neueren Mathematiker und Physiker besonders dazu berufen scheint, die in der neueren Zeit nur zu sehr vernachlässigte Devise Platons: »Μηδεὶς ἀγεωμέτρητος εἰσίτω μοῦ τὴν στέγην« wider \NFolio{R84}{267}in ihr Recht zu setzen, haben wir bereits durch seine Abhandlung »Platons Ideenlehre und die Mathematik, 1878« erfahren. In der vorliegenden Schrift sehen wir die scharfsinnige und gelehrte Arbeit des consequent auf festem, unverrückbarem Standpunkte stehenden Kantianers, der es sich angelegen sein lässt, die das Differential betreffende Materie aus der umfangreichen mathematischen und naturwissenschaftlichen Litteratur zusammenzusuchen und sich anzueignen, in der Absicht ihr diejenige Gestaltung zu geben, welche dem vertretenen philosophischen System entspricht.

Der wissenschaftliche Wert dieses Versuches wird nicht bestritten, indem wir die wesentlichen Voraussetzungen des Verfs. ebenso wie seine Resultate als unzulässig erkennen.

Im Anschluss an Kant wird durchgehends die psychologische Grundlage des Zahlbegriffs von seinem wesentlichen, logischen Inhalt nicht gehörig unterschieden, woraus die irrige Grundansicht hervorgeht, dass »der Größenbegriff unbedingt die Zeit voraussetze«. Dasselbe könnte man mit gleicher Berechtigung von jedem andern Begriffe sagen, wenn man ihn nicht von dem Boden seiner psychologischen Geburtsstätte völlig loslöst. Die Berufung auf neuere mathematische Darstellungen, welche diese Meinung bestätigen sollen, beruht auf einem Misverständnis, weil der Ausdruck »innere Anschauung« hier in einer andern, rein logisch-metaphysischen Bedeutung gebraucht wird, und nicht im Sinne Kantischer transcendentaler Aesthetik.

Die neueren Forschungen haben gezeigt, dass der allgemeine Zahlbegriff unabhängig von der Zeit- und Raumanschauung zu begründen ist, sodass vielmehr umgekehrt Zeit und Raum ihre wesentlichsten Bestimmungsmomente aus dem arithmetischen Material der Gesammtheit aller rationalen und irrationalen Zahlen, deren Inbegriff das Zahlencontinuum heißt, geliehen bekommen. Jede besondere rationale oder irrationale Zahl ist sowol in sich wie auch in ihrem Verhältnis zu allen anderen rein begrifflich völlig bestimmt und begrenzt, sie stellt uns in gewissem Sinne eine Modification des \Sp{Seienden} dar. Was aber die sogenannten unendlich kleinen Zahlen oder Differentiale anbetrifft, so gehören sie nicht zu der Sphäre des \Sp{Seienden}, sondern sie sind nichts als Modi des \Sp{Nichtseienden}, \Sp{Veränderlichen} oder \Sp{Werdenden}. Daher können sie unter keinen Umständen als eigentliche Größen aufgefasst werden, wie dies hier geschieht, auch wenn sie nur die Bedeutung von sogenannten »intensiven« oder »protensiven« Größen erhalten sollen. Dies ist im Grunde auch die Ansicht von Leibniz, wie aus Erdmanns Ausgabe seiner philosophischen Werke S. 436 unzweideutig hervorgeht. Ganz ebenso verwart sich Gauß in einem Briefe an Schuhmacher\Sic{c273} den 12. Juli 1831 gegen die Auffassung der Differentiale als eigentlicher Größen; er sagt, dass bei ihnen »das Unendliche nur eine façon de parler« sei, »indem man eigentlich von Grenzen spricht, denen gewisse Verhältnisse so nahe kommen, als man will, während anderen ohne Einschränkung zu wachsen verstattet ist«. Freilich verfällt Gauß an derselben Stelle kurz vorher in einen andern, nicht weniger verhängnisvollen Irrtum, indem er unbedingt protestiert »gegen den Gebrauch einer unendlichen Größe, als einer \Sp{vollendeten}, welcher in der \NFolio{R84}{268}Mathematik \Sp{niemals} erlaubt ist«. Wer in der Geschichte der Wissenschaften orientiert ist, weiß, dass diese letztere Ansicht in fast allen Systemen die herschende und es daher nicht zu verwundern ist, sie von Gauß so nachdrucksvoll vertreten zu sehen. Da wir von der entgegengesetzten Ueberzeugung durchdrungen sind, so wollen wir vielmehr \Sp{nur dort} den Gebrauch des Vollendetunendlichen fern gehalten wissen, wo nachweisbar nichts anderes vorliegt, als ein veränderliches Endliche, wie \Sp{beispielsweise} bei den \Sp{Differentialen}.

Halle a. S.

\Right{\Name{Georg Cantor}.}
\selectlanguage{german}\frenchspacing
\UnitStart{R85}{1}{1885a. Besprechung: G. Frege}{1}
\Source{Deutsche Litteraturzeitung 6 (1885), columns 728–729}
\NFolio{R85}{728}\Center{Mathematische Wissenschaften.}
\noindent \textbf{G. Frege}, Die Grundlagen der Arithmetik. Eine logisch mathematische Untersuchung über den Begriff der Zahl. Breslau, Koebner, 1884. XIX u. 119 S. gr. \(8^{\text{o}}\). M. 2,80.

Der Zweck dieses Schriftchens, die Grundlagen der Arithmetik einer erneuten Untersuchung zu unterwerfen, ist ein löblicher, denn es unterliegt keinem Zweifel, dass dieser Zweig der Mathematik, welcher allen anderen mathematischen Disciplinen zur Basis dient, eine weit tiefere Erforschung seiner Grundbegriffe und Methoden verlangt, als sie ihm bisher im allgemeinen zu Teil geworden ist. Auch muss anerkannt werden, dass der Verf. den richtigen Gesichtspunkt erfasst hat, indem er die Forderung aufstellt, dass sowol die räumliche wie die zeitliche Anschauung und ebenso alle psychologischen Momente von den arithmetischen Begriffen und Grundsätzen fern gehalten werden müssen, weil nur auf diesem Wege ihre streng logische Reinheit und damit die Berechtigung gewonnen werden kann, das Hilfsmittel der Arithmetik auf die anschaulichen Erkenntnisobjecte anzuwenden.

Den weitaus grösten Raum widmet der Verf. einer von diesem Gesichtspunkt aus unternommenen kritischen Beleuchtung von bisherigen, auf die Begründung der Arithmetik hinzielenden Versuchen; die Ausstellungen, welche er den bezüglichen Lehren Kants, Stuart Mills und Anderer entgegensetzt, sind meist zutreffend und können der Beachtung empfohlen werden.

Weniger erfolgreich dagegen scheint mir sein eigener Versuch zu sein, den Zahlbegriff streng zu begründen. Der Verf. kommt nemlich auf den unglücklichen Gedanken --- und es scheint, dass er dabei einer Andeutung Ueberwegs in dessen »System der Logik« § 53 gefolgt ist ---, dasjenige, was in der Schullogik der »Umfang eines Begriffes« genannt wird, zur Grundlage des Zahlbegriffs zu nehmen; er übersieht ganz, dass der »Umfang eines Begriffs« quantitativ im allgemeinen etwas völlig Unbestimmtes ist; nur in gewissen Fällen ist der »Umfang eines Begriffs« quantitativ bestimmt, dann kommt ihm allerdings, wenn er endlich ist, eine bestimmte Zahl und, falls er unendlich ist, eine bestimmte Mächtigkeit zu. Für eine derartige quantitative Bestimmung des »Umfangs eines Begriffs« müssen aber die Begriffe »Zahl« und »Mächtigkeit« vorher, von anderer Seite her bereits gegeben sein und es ist eine \Sp{Verkehrung des Richtigen}, wenn man unternimmt, die letzteren Begriffe auf den Begriff »Umfang eines Begriffs« zu gründen.

Wenn dem Verf. diese Sachlage entgangen ist, so muss dies wol dem Umstand zugeschrieben werden, dass sein principieller Irrtum allerdings ziemlich versteckt in der Umhüllung seiner äußerst subtilen Distinctionen verborgen liegt.

Ich halte es daher auch nicht für zutreffend, wenn der Verf. in § 85 die Meinung ausspricht, dasjenige, was ich »Mächtigkeit« nenne, stimme mit dem überein, was er »Anzahl« nennt. Ich nenne »Mächtigkeit eines \NFolio{R85}{729}Inbegriffs oder einer Menge von Elementen« (wobei letztere gleich- oder ungleichartig, einfach oder zusammengesetzt sein können) denjenigen Allgemeinbegriff, unter welchen alle Mengen, welche der gegebenen Menge äquivalent sind, und nur diese fallen. Zwei Mengen werden hierbei »äquivalent« genannt, wenn sie sich gegenseitig eindeutig, Element für Element, einander zuordnen lassen.

Ein Anderes ist, was ich »Anzahl oder Ordnungszahl« nenne; ich schreibe sie nur »wol geordneten Mengen« zu, und zwar verstehe ich unter der »Anzahl oder Ordnungszahl einer wol geordneten Menge« denjenigen Allgemeinbegriff, unter welchen alle wol geordneten Mengen, welche der gegebenen ähnlich sind, und nur diese fallen«\Sic{c274}. »Aehnlich« nenne ich zwei wol geordnete Mengen, wenn sie sich gegenseitig eindeutig, Element für Element, unter Warung der gegebenen Elementenfolge auf beiden Seiten, auf einander abbilden lassen. Bei endlichen Mengen fallen die beiden Momente »Mächtigkeit« und »Anzahl« gewissermaßen zusammen, weil eine endliche Menge in jeder Anordnung ihrer Elemente als »wol geordnete Menge« eine und dieselbe Ordnungszahl hat; dagegen tritt bei unendlichen Mengen der Unterschied von »Mächtigkeit« und »Ordnungszahl« aufs stärkste zu Tage, wie dies in meinem Schriftchen »Grundlagen einer allgemeinen Manigfaltigkeitslehre«, Leipzig 1883, deutlich gezeigt worden ist.

Was der Verf. gegen meinen Gebrauch des Wortes »Anzahl« sagt, erscheint wenig begründet; er beruft sich auf den populären Sprachgebrauch, der bei Fixierung wissenschaftlicher Begriffe überhaupt nicht maßgebend sein darf, im vorliegenden Falle aber, wo er sich doch wol nur auf endliche Mengen bezieht, durch die bei mir vollzogene Verschärfung des Anzahlbegriffs kaum verletzt sein dürfte.

Halle a. S.

\Right{\Name{Georg Cantor}.}
\selectlanguage{german}\frenchspacing
\UnitStart{A07}{1}{1885b. Verschiedene Theoreme}{1}
\Source{Acta Mathematica 7 (1885), pp. 105–124}
\NFolio{A07}{105}\ChapTitle{ÜBER VERSCHIEDENE THEOREME AUS DER THEORIE DER PUNCTMENGEN IN EINEM \(n\)-FACH AUSGEDEHNTEN STETIGEN RAUME \(G_n\).}
\Center{ZWEITE MITTHEILUNG \Fn{Fortsetzung des Aufsatzes in \Sp{Acta mathematica}, \Go{de-f-A02-409}{T. 2, p. 409}.}}
\Center{VON}
\Center{GEORG CANTOR}
\Center{in \Sp{HALLE}.}
Indem ich die weitere Darstellung meiner Untersuchungen über Punctmengen beginne, will ich \emph{zunächst} in \Go{de-A07-s1}{§ 1} kurz diejenigen hierher gehörigen Sätze anführen, welche theils schon in einer Abhandlung sich vorfinden, die ich im XXIII\(^{\text{ten}}\) Bande der \Sp{Mathematischen Annalen}, p. 453 veröffentlicht habe, theils auch in Aufsätzen der Herren \textsc{Bendixson} und \textsc{Phragmén} (\Sp{Acta mathematica}, T. 2, p. 415 und T. 5, p. 47) von anderen Gesichtspuncten aus behandelt worden sind. Dabei möchte ich mich auf eine einfache Erklärung und Formulirung der in Betracht kommenden Theoreme und auf eine Andeutung ihrer Beweise beschränken; denn die ausführliche Entwickelung kann in der erwähnten \Sp{Annalen}arbeit gefunden werden.

\Head{\SecMark{A07-s1}{§ 1}§ 1.}
Es ist eine sehr häufig in der Punctmengenlehre auftretende Erscheinung, dass \emph{Eigenschaften} von Punctmengen in Betracht kommen, die den folgenden \emph{beiden} Bedingungen genügen:

\NFolio{A07}{106}\emph{Erstens:} wenn \(P\) \emph{irgend} eine mit der \emph{betreffenden Eigenschaft} behaftete Punctmenge innerhalb eines Gebietes \(H\) von \(G_n\) bedeutet, wo \(H\) \emph{ganz} im Endlichen liegt, und man zerlegt \(H\) \emph{mit gehöriger Vertheilung der Begrenzungsstücke} in eine \emph{endliche} Anzahl von \emph{Theilgebieten} \(H_1\), \(H_2\), \ldots, \(H_m\), in welche resp. die \emph{Theilmengen} \(P_1\), \(P_2\), \ldots, \(P_m\) von \(P\) fallen, so hat \emph{immer mindestens eine} von diesen \emph{Theilmengen} ebenfalls die \emph{betreffende Eigenschaft.}

\emph{Zweitens:} ist \(P\) \emph{irgend} eine mit der \emph{betreffenden} Eigenschaft begabte Punctmenge, so hat immer auch \(P + Q\) \emph{dieselbe} Eigenschaft, was auch \(Q\) sei.

Ich will nun unter \(\Upsilon\) \emph{irgend eine Punctmengenbeschaffenheit} verstehen, welche diesen \emph{beiden} Bedingungen genügt; dann gilt der folgende allgemeine Satz:

\textbf{Theorem I.} \emph{»Ist \(H\) irgend ein ganz im Endlichen liegender continuirlicher Theil von \(G_n\) und \(P\) eine in \(H\) enthaltene Punctmenge mit der Eigenschaft \(\Upsilon\), so giebt es wenigstens einen Punct \(g\) von \(H\) in solcher Lage, dass, wenn \(K(\varrho)\) die \(n\)-dimensionale Vollkugel mit dem Mittelpunct \(g\) und dem Radius \(\varrho\) ist, derjenige Bestandtheil von \(P\), welcher in das Gebiet \(K(\varrho)\) fällt, stets die Eigenschaft \(\Upsilon\) hat, der Radius \(\varrho\) der Vollkugel mag so klein genommen werden, wie man wolle.»}

Unter einer \emph{abgeschlossenen} Punctmenge (ensemble fermé) verstehe ich eine solche \(P\), bei welcher die Bedingung erfüllt ist:
\[\mathfrak{D}(P, P^{(1)}) = P^{(1)}. \tag{1}\]
Dagegen nenne ich eine Punctmenge \(P\) \emph{insichdicht} (ensemble condensé en soi) wenn bei ihr die Gleichung erfüllt ist:
\[\mathfrak{D}(P, P^{(1)}) = P. \tag{2}\]
Ist eine Punctmenge so beschaffen, dass sie \emph{keinen insichdichten} Bestandtheil hat, so nenne ich sie eine \emph{separirte} Punctmenge.

Zur Erläuterung dieser Definitionen führe ich an, dass jede \emph{perfecte} Punctmenge \emph{sowohl abgeschlossen, wie} auch \emph{insichdicht} ist, dass die \emph{Ableitung} einer \emph{insichdichten} Punctmenge stets \emph{perfect} ist und dass die \emph{isolirten} Punctmengen eine besondere Art von \emph{separirten} Mengen bilden; auch sind alle \emph{abgeschlossenen} Punctmengen \emph{erster} Mächtigkeit (wegen Theorem A) ebensowohl, \NFolio{A07}{107}wie alle Mengen der Form \(P - \mathfrak{D}(P, P^{(\Omega)})\) \emph{separirte} Mengen; letztere Behauptung kann leicht mit Hülfe des gleich folgenden Theorems III bewiesen werden. Im weiteren Verlauf dieser Arbeit wird sich der Satz ergeben, dass \emph{alle separirten} Mengen höchstens von der \emph{ersten} Mächtigkeit sind.

\textbf{Theorem II.} \emph{»Ist eine in \(G_n\) vorkommende Punctmenge \(P\) so beschaffen, dass, wenn \(H\) ein ganz im Endlichen befindlicher Theil von \(G_n\) ist, alsdann immer der in \(H\) enthaltene Bestandtheil von \(P\) endlich ist oder die erste Mächtigkeit besitzt, so ist \(P\) selbst entweder endlich oder von der ersten Mächtigkeit.»}

\textbf{Theorem III.} \emph{»Es sei \(Q\) irgend eine abgeschlossene Punctmenge und \(R\) eine Punctmenge von solcher Beschaffenheit, dass erstens \(R\) keinen Punct mit \(Q\) gemein hat, wie auch zweitens, dass, wenn \(H\) irgend ein stetiger Bestandtheil von \(G_n\) ist, in den kein einziger Punct von \(Q\) fällt, alsdann der zum Gebiete \(H\) gehörige Bestandtheil von \(R\) endlich ist oder die erste Mächtigkeit hat, so ist auch \(R\) selbst höchstens von der ersten Mächtigkeit.»}

Zum Beweise des letzteren Theorems bediene ich mich eines \(n\)-fach ausgedehnten, aus einem oder mehreren getrennten \emph{stetigen Theilen} bestehenden Raumtheils, den ich mit:
\[\Pi(\varrho, Q)\]
bezeichne, weil er sowohl von einer beliebigen positiven Grösse \(\varrho\), wie auch von der abgeschlossenen Menge \(Q\) abhängt; er geht dadurch aus der Menge \(Q\) hervor, dass man \emph{sämmtliche} \(n\)-dimensionalen Vollkugeln vom Radius \(\varrho\) zusammennimmt, deren \emph{Centra} zu \(Q\) gehörige Puncte sind. Wegen der in Bezug auf \(R\) gemachten Voraussetzungen fällt in den Raumtheil:
\[G_n - \Pi(\varrho, Q),\]
wie klein auch \(\varrho\) sei, stets ein Bestandtheil von \(R\), der höchstens die \emph{erste} Mächtigkeit hat und andererseits kann \(\varrho\) immer so klein gewählt werden, dass dieser Raumtheil \(G_n - \Pi(\varrho, Q)\) einen beliebig vorher ins Auge gefassten Punct \(r\) von \(R\) enthält, da sonst dieser Punct auch der \emph{abgeschlossenen} Menge \(Q\) angehören würde. Daraus schliesst man leicht, indem man \(\varrho\) unendlich klein werden lässt, dass \(R\) selbst \emph{höchstens} die erste Mächtigkeit besitzt.

\textbf{Theorem D.} \emph{»Ist \(P\) eine innerhalb \(G_n\) gelegene Punctmenge von solcher} \NFolio{A07}{108}\emph{Beschaffenheit, dass ihre erste Ableitung \(P^{(1)}\) eine höhere Mächtigkeit hat, als die erste, so giebt es immer Puncte, welche allen Ableitungen \(P^{(\alpha)}\) zugleich angehören, wo \(\alpha\) irgend eine Zahl der ersten oder zweiten Zahlenclasse ist und der Inbegriff aller dieser Puncte, der nichts Anderes ist als \(P^{(\Omega)}\), ist stets eine perfecte Menge.»}

\textbf{Theorem E.} \emph{»Ist \(P\) von derselben Beschaffenheit wie in Theorem D und ist \(S = P^{(\Omega)}\) die perfecte Menge, deren Existenz in Theorem D ausgesprochen ist, so ist die Differenz:}
\[R = P^{(1)} - S\]
\emph{stets höchstens von der ersten Mächtigkeit und es lässt sich daher die erste Ableitung \(P^{(1)}\) einer solchen Punctmenge \(P\) in zwei Bestandtheile \(R\) und \(S\) zerlegen, derart dass:}
\[P^{(1)} = R + S\]
\emph{wo \(R\) höchstens von der ersten Mächtigkeit und \(S\) eine perfecte Menge ist.»}

\textbf{Theorem F.} \emph{»Ist \(P\) von derselben Beschaffenheit wie in den Theoremen D und E, so giebt es stets eine kleinste der ersten oder zweiten Zahlenclasse zugehörige Zahl \(\alpha\), so dass:}
\[P^{(\alpha)} = P^{(\alpha+1)} = P^{(\alpha+\lambda)}\]
\emph{wo \(\lambda\) eine ganz beliebige endliche oder transfinite Zahl ist und es ist also bereits die \(\alpha^{\text{te}}\) Ableitung von \(P\) gleich der perfecten Menge \(S\), d. h. man hat:}
\[P^{(\alpha)} = P^{(\Omega)} = S.\text{»}\]

\textbf{Theorem G.} \emph{»Ist \(R\) die in Theorem E vorkommende Menge, \(\alpha\) die in Theorem F so bezeichnete Zahl, so ist immer:}
\[\mathfrak{D}(R, R^{(\alpha)}) = 0\]
\emph{und umsomehr:}
\[\mathfrak{D}(R, R^{(\Omega)}) = 0.\text{»}\]

Dieses letzte Theorem G rührt von Herrn \textsc{Bendixson} her. Die Beweise dieser Sätze D, E, F, G beruhen sowohl auf den Theoremen I und III, wie auch auf den früher gebrachten Theoremen A, B, C; die Ausführung hiervon findet sich in den \Sp{Mathematischen Annalen}, Bd. XXIII.

Die Ableitung \(P^{(1)}\) und daher auch alle höheren Ableitungen \emph{irgend einer} Punctmenge \(P\) sind stets \emph{abgeschlossene} Mengen und es lässt sich \NFolio{A07}{109}leicht auch das Umgekehrte beweisen, dass \emph{jede abgeschlossene} Menge als die \emph{erste} (oder auch höhere) Ableitung von anderen Mengen dargestellt werden kann (\Sp{Mathematische Annalen}, \Go{de-f-M23-470}{Bd. XXIII, p. 470}); daher sind wir im Stande auf Grund unserer Theoreme Folgendes über die \emph{abgeschlossenen} Mengen zu behaupten:

\textbf{Theorem H.} \emph{»Ist \(P\) irgend eine abgeschlossene Punctmenge, so besteht dieselbe immer aus zwei wesentlich verschiedenen, getrennten Bestandtheilen \(R\) und \(S\) (von welchen einer auch Null sein kann), so dass:}
\[P = R + S, \tag{3}\]
\emph{wo \(R\) eine separirte Menge und höchstens von der ersten Mächtigkeit, während \(S\), falls sie nicht gleich Null, eine perfecte Menge und daher} (\Sp{Acta mathematica}, \Go{de-f-A04-381}{T. 4, p. 381})\Fn{Man vergleiche auch: I. \textsc{Bendixson}, \emph{Sur la puissance des ensembles parfaits de points} (\Sp{Bihang till Svenska Vetenskapsakademiens handlingar} Bd. 9, N\(^{\text{o}}\) 6, 1884).} \emph{von der Mächtigkeit des Linearcontinuums ist. Falls die abgeschlossene Menge \(P\) endlich oder von der ersten Mächtigkeit ist, verschwindet der Theil \(S\) und man hat alsdann von einem gewissen kleinsten \(\alpha\) der ersten oder zweiten Zahlenclasse an (welches kleinste \(\alpha\) stets von der ersten Art ist);\Sic{c020}}
\[P^{(\alpha)} = 0.\]
\emph{Ist aber die abgeschlossene Menge \(P\) von höherer als der ersten Mächtigkeit, so ist \(S\) immer eine von Null verschiedene perfecte Menge und man hat von einem gewissen kleinsten \(\alpha\) der ersten oder zweiten Zahlenclasse an:}
\[P^{(\alpha)} = P^{(\alpha+\lambda)} = S\]
\emph{und somit auch:}
\[P^{(\Omega)} = S.\]
\emph{Die separirte Menge \(R\) hat dabei die Eigenschaft, dass:}
\[\mathfrak{D}(R, R^{(\alpha)}) = \mathfrak{D}(R, R^{(\Omega)}) = 0.\]
\emph{Alle abgeschlossenen unendlichen Punctmengen sind entweder von der ersten Mächtigkeit oder von der Mächtigkeit des Linearcontinuums} (\Sp{Mathematische Annalen}, \Go{de-f-M23-488}{Bd. XXIII, p. 488}).»

Ich will nun im Folgenden zeigen, wie sich alle diese Sätze auf \emph{beliebige}, also auch auf \emph{nicht abgeschlossene} Punctmengen \emph{verallgemeinern} lassen.

\NFolio{A07}{110}\Head{\SecMark{A07-s2}{§ 2}§ 2.}
Ist eine \emph{insichdichte} Punctmenge \(P\) so beschaffen, dass der in hinreichend nahe Umgebung (d. h. Vollkugel mit dem betreffenden Punct als Centrum) jedes ihrer Puncte fallende Bestandtheil derselben \emph{stets}, d. h. für \emph{alle} ihre Puncte \emph{eine und dieselbe Mächtigkeit} hat, so wollen wir eine solche insichdichte Menge eine \emph{homogene} Punctmenge nennen und wenn jene Mächtigkeit die \(\alpha^{\text{te}}\) ist, so möge \(P\) eine \emph{homogene Punctmenge \(\alpha^{\text{ter}}\) Ordnung} heissen. Es ist leicht zu zeigen, dass eine homogene Menge \(\alpha^{\text{ter}}\) Ordnung immer selbst von der \(\alpha^{\text{ten}}\) Mächtigkeit ist.

So ist z. B. die Menge \emph{aller rationalen} Zahlen eine \emph{homogene} Menge \emph{erster} Ordnung, die Menge \emph{aller irrationalen} Zahlen aber eine \emph{homogene} Menge von der \emph{Mächtigkeit des Linearcontinuums.}

Sei nun \(P\) eine \emph{ganz beliebige} Punctmenge innerhalb \(G_n\). Sie wird aus \emph{zweierlei} Puncten bestehen; die \emph{ersteren} liegen so, dass in \emph{hinreichend naher} Umgebung von ihnen keine anderen Puncte von \(P\) fallen, es sind dies sogenannte \emph{isolirte} Puncte von \(P\); die \emph{anderen} Puncte von \(P\) sind \emph{gleichzeitig Grenzpuncte} von \(P\), gehören also auch als \emph{Puncte} zu \(P^{(1)}\).

Den Inbegriff der \emph{ersteren} wollen wir mit \(Pa\) bezeichnen und die \emph{Adhärenz} von \(P\) nennen; der Inbegriff der letzteren werde mit \(Pc\) bezeichnet und heisse die \emph{Cohärenz} von \(P\).

Wir haben alsdann:
\[Pc = \mathfrak{D}(P, P^{(1)}) \tag{4}\]
\[P = Pa + Pc. \tag{5}\]
\(Pa\) und \(Pc\) sind also bestimmte Theile von \(P\).

\(Pa\) ist immer eine \emph{isolirte} Menge oder Null; \(Pc\) braucht weder das eine noch das andere zu sein, auch ist klar, dass \emph{jeder insichdichte Bestandtheil von \(P\) zugleich Bestandtheil von \(Pc\) ist und dass \(Pc\) dann und nur dann gleich \(P\) (daher \(Pa = 0\) und umgekehrt) ist, wenn \(P\) eine insichdichte Menge ist.}

Auf \(Pc\) können wir dieselbe Zerlegung anwenden und haben, wenn \(Pcc\) mit \(Pc^2\) bezeichnet wird:
\[Pc = Pca + Pc^2; \quad P = Pa + Pca + Pc^2.\] \NFolio{A07}{111}Wird die \(\nu\)-malige wiederholte Anwendung der \emph{Operation} \(c\) auf \(P\) mit \(Pc^{\nu}\) bezeichnet, so hat man auch:
\[P = Pa + Pca + Pc^2a + \ldots + Pc^{\nu-1}a + Pc^{\nu}.\]
\(Pc^{\nu}\) heisse die \(\nu^{\text{te}}\) \emph{Cohärenz} von \(P\).

Es lässt sich nun aber auch auf Grund \emph{vollständiger Induction} der Begriff der \(\gamma^{\text{ten}}\) \emph{Cohärenz} von \(P\) definiren, wo \(\gamma\) eine beliebige \emph{transfinite} Zahl ist.

Bedeutet \(\gamma\) eine \emph{transfinite} Zahl der \emph{ersten} Art, so definirt man:
\[Pc^{\gamma} = (Pc^{\gamma-1})c. \tag{6}\]
Ist aber \(\gamma\) eine \emph{transfinite} Zahl der \emph{zweiten} Art, so sei:
\[Pc^{\gamma} = \mathfrak{D}(\ldots, Pc^{\gamma'}, \ldots) \tag{7}\]
wo \(\gamma'\) \emph{alle} Zahlen zu durchlaufen hat, die kleiner sind als \(\gamma\). Zum Verständniss der letzten Gleichung (7) beachte man, dass \emph{stets} \(Pc^{\gamma'}\) \emph{ganz} in \(Pc^{\gamma''}\) enthalten ist, wenn \(\gamma'' < \gamma'\) ist.

Nach diesen Festsetzungen besteht für alle Zahlenpaare \(\gamma\) und \(\delta\) die Gleichung:
\[(Pc^{\gamma})c^{\delta} = Pc^{\gamma+\delta} \tag{8}\]
und, was auch \(\gamma\) für eine \emph{finite} oder \emph{transfinite} Zahl sei, wie leicht zu beweisen, das folgende Theorem:
\[P = \sum_{\gamma'=0,1,\ldots<\gamma} Pc^{\gamma'}a + Pc^{\gamma}. \tag{9}\]
Hier haben die verschiedenen Bestandtheile der rechten Seite \(Pc^{\gamma'}a\) und \(Pc^{\gamma}\) unter einander keinen Zusammenhang, d. h. keine gemeinschaftlichen Puncte; jedes Glied \(Pc^{\gamma'}a\) stellt als \emph{Adhärenz} von \(Pc^{\gamma'}\) eine \emph{isolirte} Menge dar, die Summe \(\sum_{\gamma'=0,1,\ldots<\gamma} Pc^{\gamma'}a\) \emph{selbst} ist offenbar immer eine \emph{separirte} Menge, weil \emph{jeder insichdichte} Bestandtheil von \(P\) auch Bestandtheil von \(Pc^{\gamma}\) ist, mithin jene Summe \emph{keinen insichdichten} Bestandtheil haben kann.

Es soll nun bewiesen werden, \emph{»das\Sic{c021} wenn \(P\) eine separirte Menge ist, alsdann eine der ersten oder zweiten Zahlenclasse angehörige kleinste Zahl \(\alpha\) existirt, so dass: \(Pc^{\alpha} = 0\) und daher auch \(Pc^{\alpha+\lambda} = 0\), dass aber wenn \(P\)} \NFolio{A07}{112}\emph{nicht eine separirte Menge ist, alsdann eine ebensolche Zahl \(\alpha\) in der ersten oder zweiten Zahlenclasse vorhanden ist, so dass \(Pc^{\alpha}\), und daher auch \(Pc^{\alpha+\lambda}\) eine \Sp{insichdichte} Menge ist.»}

Den \emph{Beweis} des zuletzt behaupteten Satzes führen wir wie folgt.

\(1^{\text{o}}\). Betrachten wir \emph{zuerst} den Fall, \emph{dass \(P\) von der ersten Mächtigkeit} ist und wenden den in (9) ausgesprochenen Satz für \(\gamma = \Omega\) an, wo \(\Omega\) die \emph{kleinste} Zahl der \emph{dritten} Zahlenclasse ist, so haben wir:
\[P = \sum_{\gamma'=0,1,2,\ldots,\omega,\ldots<\Omega} Pc^{\gamma'}a + Pc^{\Omega}.\]
Wären nun auf der rechten Seite alle Glieder \(Pc^{\gamma'}a\) von Null verschieden, so hätte diese Seite unsrer Gleichung \emph{zum Mindesten die zweite Mächtigkeit}, das gleiche würde also auch von der linken Seite, d. h. von \(P\) gelten, gegen unsere Voraussetzung, dass \(P\) die \emph{erste} Mächtigkeit besitzt. Es muss also Zahlen \(\gamma'\) und unter ihnen eine \emph{kleinste} \(\alpha\) geben (denn es ist eine Eigenthümlichkeit der \emph{ganzen} Zahlen, dass \emph{jeder} Inbegriff von solchen, möge er aus \emph{endlichen} oder \emph{transfiniten} Zahlen bestehen, ein \emph{Minimum} besitzt), so dass:
\[Pc^{\alpha}a = 0.\]
Nun ist aber:
\[Pc^{\alpha} = Pc^{\alpha}a + Pc^{\alpha+1},\]
daher:
\[Pc^{\alpha} = Pc^{\alpha+1} = (Pc^{\alpha})c.\]
Ist hier \(Pc^{\alpha}\) von Null verschieden, so folgt aus der letzten Gleichung, dass \(Pc^{\alpha}\) und daher auch \(Pc^{\alpha+\lambda}\) eine \emph{insichdichte} Menge ist. Ist \(P\) eine separirte Menge, so kann nicht \(Pc^{\alpha}\) eine insichdichte Menge sein und ist folglich \emph{Null}; ist aber \(P\) keine separirte Menge, so kann \(Pc^{\alpha}\) nicht Null sein und ist folglich \emph{insichdicht.}

\(2^{\text{o}}\). Gehen wir nun zu der Annahme über, \emph{dass \(P\) eine höhere Mächtigkeit hat, als die erste.}

Die \emph{Eigenschaft} eine \emph{höhere} Mächtigkeit, als die \emph{erste} zu haben, genügt den \emph{beiden} Bedingungen, welche wir zu \emph{Anfang} dieser Arbeit angeführt haben, sie ist also eine solche, auf welche das Theorem I Anwendung findet, worin wir daher unter \(\Upsilon\) die soeben characterisirte \emph{Mengenbeschaffenheit} uns denken können. Wenn man ausserdem noch das Theorem II berücksichtigt, so folgt, dass im Raum \(G_n\) Puncte \(q\) vorhanden sein müssen derart, dass in \emph{jede} um \(q\) als Mittelpunct mit dem Radius \(\varrho\) beschriebene \NFolio{A07}{113}\(n\)-dimensionale Vollkugel \(K(\varrho)\) ein Bestandtheil von \(P\) fällt, welcher eine \emph{höhere} Mächtigkeit hat, als die \emph{erste.} Bezeichnen wir den \emph{Inbegriff aller dieser Puncte} \(q\) mit \(Q\), so sieht man leicht dass \(Q\) eine \emph{abgeschlossene} Menge ist; denn jeder \emph{Grenzpunct} von \(Q\) erfüllt dieselbe Bedingung, wie diejenige ist, durch welche wir die Puncte \(q\) definirt haben, er gehört also selbst zu \(Q\).

Die beiden Mengen \(P\) und \(Q\) müssen nun \emph{gemeinschaftliche} Puncte haben, oder mit anderen Worten, es ist \(\mathfrak{D}(P, Q)\) \emph{von Null verschieden.}

Dies folgt aus Theorem III, wenn wir darin an die Stelle der mit \(R\) bezeichneten Menge unsere Menge \(P\) setzen, während die dort mit \(Q\) bezeichnete die Bedeutung der uns \emph{hier vorliegenden} Menge \(Q\) erhält.

Betrachten wir nämlich einen stetigen Theil \(H\) von \(G_n\), in den \emph{kein} Punct von \(Q\) fällt, so wird \emph{der in das Gebiet \(H\) fallende Bestandtheil \(P_1\) von \(P\) höchstens von der ersten Mächtigkeit sein;} denn wäre \(P_1\) von \emph{höherer} Mächtigkeit, so würde es nach dem \emph{soeben Bewiesenen} eine Menge \(Q_1\) geben, die zu \(P_1\) dasselbe Verhältniss hat, wie \(Q\) zu \(P\) und es würde offenbar \(Q_1\) ein Bestandtheil von \(Q\) sein, der ganz innerhalb des Gebietes \(H\) läge, gegen die Voraussetzung, welche mit Bezug auf \(H\) gemacht worden ist.

Wäre also \(\mathfrak{D}(P, Q) = 0\), so wären \emph{beide} Bedingungen, denen das Theorem III unterliegt, erfüllt und wir würden daraus schliessen können, dass \(P\) selbst eine Menge von \emph{höchstens der ersten} Mächtigkeit sei, während wir es doch hier mit einer Menge \(P\) von \emph{höherer} Mächtigkeit zu thun haben. \emph{Also ist \(\mathfrak{D}(P, Q)\) von Null verschieden.}

Fassen wir nun die Menge \(\mathfrak{D}(P, Q)\) näher ins Auge und bezeichnen sie mit \(V\). Sie besteht aus den zu \(P\) gehörigen Puncten \(v\), die eine solche Lage haben, dass in \emph{jeder} Umgebung von \(v\) Puncte von \(P\) liegen, deren Inbegriff von \emph{höherer} Mächtigkeit ist, als von der ersten. \emph{Kein Punct} \(v\) von \(V\) ist ein \emph{isolirter} Punct von \(V\) und \(P\); denn umgeben wir \(v\) als Mittelpunct mit einer beliebigen Vollkugel \(K(\varrho)\), so fällt in dieselbe ein Bestandtheil \(V_1\) von \(P\), der von \emph{höherer} als der \emph{ersten} Mächtigkeit ist; das letztere können wir auch von der Menge \(V_1 - v\) sagen, die aus \(V_1\) hervorgeht, wenn man von letzterer den \emph{einzigen} Punct \(v\) in Abzug bringt; daher muss es nach dem vorhin für \(P\) Bewiesenen auch unter den Puncten von \(V_1 - v\) \emph{solche} geben, dass die in jede Umgebung von ihnen fallenden Bestandtheile von \(V_1 - v\) eine \emph{höhere} als die \emph{erste} Mächtigkeit \NFolio{A07}{114}besitzen und letztere Puncte sind offenbar auch Puncte von \(V\). Man sieht also, dass wenn ein beliebiger Punct \(v\) als Mittelpunct mit einer Vollkugel \(K(\varrho)\) von beliebig kleinem Radius \(\varrho\) umgeben wird, in das Innere dieser Vollkugel noch \emph{andere} Puncte von \(V\) hinein fallen, als \(v\); es ist also \(v\) sicherlich \emph{kein isolirter} Punct von \(V\).

Da nun bewiesen ist, dass \emph{jeder} Punct \(v\) von \(V\) ein \emph{Grenzpunct} von \(V\) ist, so ist \(V\) eine \emph{insichdichte Menge.}

Wir sehen daher, dass jede Punctmenge \(P\) von \emph{höherer als der ersten} Mächtigkeit einen \emph{bestimmten insichdichten Bestandtheil} \(V\) besitzt, der aus \emph{allen Puncten} \(v\) von \(P\) zusammengesetzt ist, welche eine solche Lage haben, dass in jede um \(v\) als Centrum beschriebene Vollkugel \(K(\varrho)\) ein Bestandtheil von \(P\) hinein fällt, der von \emph{höherer als der ersten Mächtigkeit} ist.

Daraus folgt zunächst, dass eine \emph{separirte unendliche Menge stets von der ersten Mächtigkeit} ist; denn wir nannten \emph{separirte} Menge eine solche, die \emph{keinen insichdichten} Bestandtheil hat; wäre sie von \emph{höherer} als der \emph{ersten Mächtigkeit,} so müsste sie nach dem soeben Bewiesenen einen \emph{insichdichten} Bestandtheil besitzen. Bei dieser Gelegenheit möchte ich erwähnen, dass auch Herr \textsc{Bendixson}, wie ich von ihm brieflich erfahren, einen ähnlichen Beweis dieses letzteren Satzes gefunden hat, nachdem ich ihn zur Untersuchung dieser Frage angeregt hatte. Kehren wir nun unter der \emph{vorliegenden Annahme}, dass \(P\) von \emph{höherer} Mächtigkeit, als der \emph{ersten} ist, zu der Gleichung (9) zurück und setzen auch hier \(\gamma = \Omega\), betrachten also die folgende Gleichung:
\[P = \sum_{\gamma'=0,1,\ldots,\omega,\ldots<\Omega} Pc^{\gamma'}a + Pc^{\Omega}.\]
Der Bestandtheil \(\sum_{\gamma'=0,1,\ldots,\omega,\ldots<\Omega} Pc^{\gamma'}a\) der rechten Seite, welchen wir \(R\) nennen wollen, stellt, wie schon früher hervorgehoben worden ist, eine \emph{separirte} Menge vor, weil jeder \emph{insichdichte} Bestandtheil von \(P\) auch in \emph{jeder Cohärenz} von \(P\), also auch in \(Pc^{\Omega}\) enthalten ist; jeder \emph{insichdichte} Bestandtheil von \(R\) wäre auch ein solcher von \(P\), und daher auch von \(Pc^{\Omega}\), was dadurch ausgeschlossen ist, dass \(\mathfrak{D}(R, Pc^{\Omega}) = 0\) ist.

\(R\) als \emph{separirte} Menge hat, wie wir gesehen, höchstens die \emph{erste} Mächtigkeit.

Nun ist:
\[R = \sum_{\gamma'=0,1,\ldots,\omega,\ldots<\Omega} Pc^{\gamma'}a \tag{10}\] \NFolio{A07}{115}und wir schliessen aus dieser Gleichung, dass unter den Gliedern \(Pc^{\gamma'}a\) der rechten Seite solche vorhanden sein müssen, welche verschwinden, weil sonst \(R\) von \emph{höherer als der ersten Mächtigkeit} sein würde. Ist darnach \(\alpha\) die \emph{kleinste} der \emph{ersten} oder \emph{zweiten} Zahlenclasse angehörige Zahl, für welche:
\[Pc^{\alpha}a = 0,\]
so folgt daraus, dass:
\[Pc^{\alpha} = (Pc^{\alpha})c.\]
Hier ist der Fall \(Pc^{\alpha} = 0\) ausgeschlossen, weil \(Pc^{\alpha}\) \emph{zum Mindesten} aus dem \emph{insichdichten} Bestandtheil \(V\) von \(P\) besteht; also ist \(Pc^{\alpha}\) und daher auch \(Pc^{\alpha+\lambda} = Pc^{\Omega}\) eine \emph{insichdichte} Menge.

Der mit \(V\) bezeichnete \emph{insichdichte} Bestandtheil von \(P\), dessen Existenz in dem Falle nachgewiesen ist, dass \(P\) eine höhere Mächtigkeit, als die \emph{erste} hat, ist Bestandtheil der \emph{insichdichten} Menge \(Pc^{\alpha} = Pc^{\Omega}\); bezeichnen wir nun den Inbegriff \emph{aller} übrigen Puncte von \(Pc^{\alpha}\) mit \(U\), derart dass:
\[Pc^{\alpha} = Pc^{\Omega} = U + V, \tag{11}\]
so sieht man leicht, \emph{dass \(U\) nur Null} oder eine \emph{homogene} Menge \emph{erster Ordnung} sein kann. Denn in \emph{jeder} Nähe eines Punctes \(u\) von \(U\) fallen, da \(Pc^{\alpha}\) \emph{insichdicht} ist, unendlich viele Puncte von \(Pc^{\alpha}\); diese können aber in \emph{hinreichender} Nähe nur dem Theil \(U\), nicht aber dem Theil \(V\) angehören, weil sonst \(u\) nach der Definition von \(V\) ein Punct der letzteren Menge sein würde; es liegen also in \emph{jeder} Umgebung von \(u\) andere Puncte von \(U\), deren Inbegriff aber \emph{keine} höhere Mächtigkeit, als die \emph{erste} haben kann, weil sonst ebenfalls \(u\) zu \(V\) gehören würde.

Bemerken wir noch, dass wir wegen \(Pc^{\alpha}a = Pc^{\alpha+\lambda}a = 0\) die Gleichung (10) wie folgt schreiben können:
\[R = \sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a \tag{12}\]
und fassen die gewonnenen Resultate in Folgendem zusammen.

\textbf{Theorem J.} \emph{»Ist \(P\) eine separirte unendliche Menge, so ist sie von der ersten Mächtigkeit und es giebt eine kleinste Zahl \Sic{c022}der ersten oder zweiten Zahlenclasse, so dass:}
\[Pc^{\alpha} = 0;\] \NFolio{A07}{116}\emph{man hat also in diesem Falle (wegen (9), wenn darin \(\gamma = \alpha\) gesetzt wird):}
\[P = \sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a.\text{»}\]

\textbf{Theorem K.} \emph{»Ist \(P\) von der ersten Mächtigkeit, ohne jedoch eine separirte Menge zu sein, so giebt es eine der ersten oder zweiten Zahlenclasse angehörige kleinste Zahl \(\alpha\), so dass \(Pc^{\alpha}\) eine homogene Menge erster Ordnung wird; bezeichnen wir diese mit \(U\) und \(\sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a\) mit \(R\), so ist \(R\) entweder Null oder eine separirte Menge und man hat:}
\[P = R + U.\]
\emph{Dabei ist:}
\[\mathfrak{D}(R, U^{(1)}) = 0.\text{»}\]

Die letzte Behauptung hat ihren Grund darin, dass, wenn ein Punct \(r\) von \(R\) zu \(U^{(1)}\) gehören würde, \(r + U\) ebenso wie \(U\) eine \emph{insichdichte} Menge und somit ein Bestandtheil von \(U = Pc^{\alpha}\) wäre.

\textbf{Theorem L.} \emph{»Ist \(P\) von höherer als der ersten Mächtigkeit, so giebt es eine der ersten oder zweiten Zahlenclasse angehörige kleinste Zahl \(\alpha\), derart dass \(Pc^{\alpha}\) eine insichdichte Menge ist; letztere besteht aus einem Bestandtheil \(V\), welcher insichdicht ist und alle Puncte von \(P\) umfasst, welche so liegen, dass in jeder Umgebung von ihnen Bestandtheile von \(P\) enthalten sind, die von höherer als der ersten Mächtigkeit sind und aus einem Bestandtheil \(U\), der, falls er nicht Null ist, aus der Zusammensetzung der übrigen Puncte von \(Pc^{\alpha}\) besteht und eine homogene Menge erster Ordnung bildet; wird die Summe \(\sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a\) mit \(R\) bezeichnet, so ist \(R\) entweder Null oder eine separirte Menge und man hat:}
\[P = R + U + V.\]
\emph{Dabei ist:}
\[\mathfrak{D}(R, U^{(1)}) = 0; \quad \mathfrak{D}(R, V^{(1)}) = 0; \quad \mathfrak{D}(U, V^{(1)}) = 0.\text{»}\]

Die letzten Relationen werden ganz ebenso bewiesen, wie die entsprechende Behauptung in Theorem K.

\NFolio{A07}{117}\Head{\SecMark{A07-s3}{§ 3}§ 3.}
Die in \Go{de-A07-s2}{§ 2} nachgewiesenen wesentlich verschiedenen und auseinander fallenden Bestandtheile einer \emph{beliebigen} Punctmenge \(P\) scheinen mir wichtig genug, um besondere \emph{Bezeichnungen} und \emph{Namen} zu rechtfertigen.

Wir wollen \(R\) den \emph{Rest} oder das \emph{Residuum} von \(P\) nennen und mit \(Pr\) bezeichnen, dagegen heisse \(Pc^{\Omega} = U + V\) die \emph{totale Inhärenz} von \(P\) und werde mit \(Pi\) bezeichnet, so dass man hat:
\[Pr = \sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a \tag{13}\]
\[Pi = Pc^{\alpha} = Pc^{\Omega} \tag{14}\]
\[P = Pr + Pi. \tag{15}\]
\(U\) heisse die \emph{Inhärenz erster Ordnung} von \(P\) oder auch die \emph{erste Inhärenz} von \(P\) und es werde dafür das Zeichen \(Pi_1\) gebraucht.

Was nun die \emph{insichdichte} Menge \(V\) anbetrifft, so sieht man zwar aus \Go{de-A07-s2}{§ 2} leicht: sie ist derart, dass in jeder Nähe \emph{jedes} ihrer Puncte \(v\) eine höhere Mächtigkeit, als die erste, von Puncten, nicht bloss der Menge \(P\), \emph{sondern von \(V\) selbst} liegen, indessen steht zunächst noch nicht fest, dass sie stets eine \emph{homogene} Menge ist, falls sie nicht verschwindet; dies wird erst dann sicher gestellt sein, wenn wir gezeigt haben werden, dass bei den \emph{Punctmengen innerhalb \(G_n\) keine höhere Mächtigkeit} vorkommen kann, als die \emph{zweite;} denn sobald dies bewiesen wäre, würde daraus folgen, dass \(V\), falls sie nicht verschwindet, eine \emph{homogene Menge zweiter Ordnung} ist. Indem wir also fürs Erste die Möglichkeit des Vorkommens \emph{höherer Mächtigkeiten,} als der \emph{zweiten} zu berücksichtigen haben, ergiebt sich hier allgemein Folgendes.

Ist \(v\) irgend ein Punct von \(V\) und ist \(\varrho_1\), \(\varrho_2\), \ldots, \(\varrho_\nu\), \ldots irgend eine Reihe von positiven Grössen, derart dass:
\[\varrho_\nu > \varrho_{\nu+1} \text{ und } \lim_{\nu=\infty} \varrho_\nu = 0,\]
und bezeichnet man mit \(V_\nu\) den Theil von \(V\) welcher in die um \(v\) als \emph{Mittelpunct} beschriebene Vollkugel \(K(\varrho_\nu)\) fällt, mit \(\alpha_\nu\) die \emph{Ordnungszahl} \NFolio{A07}{118}der \emph{Mächtigkeit} von \(V_\nu\), so ist klar, dass \(\alpha_\nu\) \emph{nicht kleiner} sein kann, als \(\alpha_{\nu+1}\), dass also:
\[\alpha_\nu \geqq \alpha_{\nu+1};\]
denn \(V_{\nu+1}\) ist ein \emph{Theil} von \(V_\nu\).

Wir haben also eine einfach unendliche Reihe von \emph{endlichen} oder \emph{transfiniten ganzen} Zahlen \(\alpha_\nu\), welche mit wachsendem \(\nu\) \emph{nicht} zunehmen; von einer \emph{solchen} Reihe \emph{ganzer} Zahlen ist aber \emph{leicht} zu zeigen, dass ihre Glieder von einem Gewissen\Sic{c023} \(\nu = \nu_0\) an \emph{alle einander gleich} sein müssen, so dass:
\[\alpha_{\nu_0} = \alpha_{\nu_0+1} = \alpha_{\nu_0+2} = \ldots\]
Man setze den gemeinsamen Werth aller dieser Zahlen \(= \beta\).

Wir sehen also, dass \(V_{\nu_0}\), \(V_{\nu_0+1}\), \(V_{\nu_0+2}\), \ldots \emph{alle} von der \(\beta^{\text{ten}}\) Mächtigkeit sind und erkennen daraus leicht, dass wenn \(\varrho \leqq \varrho_{\nu_0}\), derjenige Bestandtheil von \(V\), welcher in die um \(v\) als \emph{Mittelpunct} beschriebene Vollkugel \(K(\varrho)\) fällt, \emph{immer} die \(\beta^{\text{te}}\) \emph{Mächtigkeit} hat; denn, da \(\varrho\) seiner Grösse nach zwischen zwei bestimmte Glieder der Reihe \(\varrho_{\nu_0}\), \(\varrho_{\nu_0+1}\), \(\varrho_{\nu_0+2}\), \ldots fällt, so stösst man ebensowohl bei der Annahme, dass die Mächtigkeit des bezeichneten Theils von \(V\) \emph{grösser} als \(\beta\), wie auch, dass sie \emph{kleiner} als \(\beta\) sei, auf einen Widerspruch.

Wir sehen hieraus, dass zu jedem Punct \(v\) von \(V\) eine ganz bestimmte \emph{endliche} oder \emph{überendliche} Zahl \(\beta\) gehört, derart, dass für \emph{hinreichend kleine} Werthe von \(\varrho\) der in die, um \(v\) als \emph{Centrum} beschriebene Vollkugel \(K(\varrho)\) fallende Bestandtheil von \(V\) die \(\beta^{\text{te}}\) \emph{Mächtigkeit} hat; wir wollen daher auch \(\beta\) die zum Puncte \(v\) gehörige \emph{Ordnungszahl} und \(v\) einen \emph{Punct \(\beta^{\text{ter}}\) Ordnung von \(V\) oder \(P\)} nennen.

Der Inbegriff \emph{aller} Puncte \(\beta^{\text{ter}}\) \emph{Ordnung} von \(V\), falls solche überhaupt vorhanden sind, bildet, wie leicht zu sehen, eine \emph{homogene Punctmenge \(\beta^{\text{ter}}\) Ordnung} und \emph{Mächtigkeit}, welche wir die \(\beta^{\text{te}}\) \emph{Inhärenz} oder die \emph{Inhärenz \(\beta^{\text{ter}}\) Ordnung} von \(P\) nennen und mit \(Pi_\beta\) bezeichnen.

Wir haben nun:
\[V = \sum_{\beta=2,3,\ldots} Pi_\beta, \tag{16}\]
wo auf der Rechten die einzelnen Glieder auch Null sein können und \(\beta\) \emph{alle endlichen} und \emph{überendlichen} ganzen Zahlen, die grösser als 1 sind zu durchlaufen hat.

\NFolio{A07}{119}Da nun nach (14) \(Pi = Pc^{\Omega} = U + V\) und \(U = Pi_1\), so können wir schreiben:
\[Pi = \sum_{\beta=1,2,\ldots} Pi_\beta, \tag{17}\]
wo hier \(\beta\) alle positiven ganzen Zahlen von 1 an zu durchlaufen hat. Zwischen den verschiedenen von uns nachgewiesenen Bestandtheilen einer Punctmenge herrschen allgemein Beziehungen, die hervorgehoben zu werden verdienen.

Betrachten wir zuerst die Definitionen von \(Pa\) und \(Pc\), wie sie uns in den Formeln (4) und (5) entgegentreten, so sehen wir, dass:
\[\mathfrak{D}(Pa, Pc) = 0, \tag{18}\]
\[\mathfrak{D}[Pa, (Pa)^{(1)}] = 0, \tag{19}\]
\[\mathfrak{D}[Pa, (Pc)^{(1)}] = 0, \tag{20}\]
(18) sagt aus, dass die beiden Mengen \(Pa\) und \(Pc\) völlig getrennt (zusammenhangslos) sind, d. h. keine ihnen gemeinsam angehörigen Puncte haben; (19) besagt, dass \(Pa\) eine \emph{isolirte} Menge ist, (20) lässt erkennen, dass \(Pa\) auch keinen Punct hat, der Grenzpunct von \(Pc\) wäre.

Die \emph{isolirten} Puncte von \(P\) bilden \(Pa\), wir wollen sie \emph{Puncte \(0^{\text{ter}}\) Art von \(P\)} nennen; die \emph{isolirten} Puncte von \(Pc\) bilden \(Pca\), wir wollen sie \emph{Puncte \(1^{\text{ter}}\) Art von \(P\)} nennen.

Allgemein wollen wir die Puncte der \emph{isolirten} Menge \(Pc^{\alpha'}a\) \emph{Puncte \({\alpha'}^{\text{ter}}\) Art von \(P\)} nennen.

Die aus (13), (15) und (17) hervorgehende Formel:
\[P = \sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a + \sum_{\beta=1,2,\ldots} Pi_\beta \tag{21}\]
zeigt, dass ein beliebiger Punct \(p\) von \(P\) entweder einem Bestandtheil \(Pc^{\alpha'}a\) von \(P\) angehört, dann ist \(p\) ein \emph{Punct \({\alpha'}^{\text{ter}}\) Art von \(P\)} und \(\alpha'\) ist eine bestimmte Zahl der \emph{ersten} oder \emph{zweiten} Zahlenclasse, kleiner als \(\alpha\) oder \(0\), oder es gehört \(p\) einem Bestandtheil \(Pi_\beta\) von \(P\) an und ist alsdann ein \emph{Punct \(\beta^{\text{ter}}\) Ordnung von \(P\)}. Die \emph{sämmtlichen} Puncte \({\alpha'}^{\text{ter}}\) \emph{Art} von \(P\) bilden daher, wenn überhaupt welche vorhanden sind, eine \emph{isolirte} Menge, die sämmtlichen Puncte \(\beta^{\text{ter}}\) \emph{Ordnung} von \(P\) bilden dagegen, falls es deren überhaupt giebt, eine \emph{homogene} Menge \(\beta^{\text{ter}}\) Ordnung.

\NFolio{A07}{120}Man kann die in \(Pr\) enthaltenen Puncte \emph{Artpuncte} von \(P\) und die in \(Pi\) vorkommenden Puncte \emph{Ordnungspuncte} von \(P\) nennen.

Aus der \emph{Abwesenheit} von Puncten \({\alpha'}^{\text{ter}}\) Art von \(P\) folgt auch das \emph{Nichtvorhandensein} von Puncten \((\alpha' + \lambda)^{\text{ter}}\) Art, wo \(\lambda\) eine beliebige Zahl der ersten oder zweiten Zahlenclasse ist; denn, wenn \(Pc^{\alpha'}a = 0\), so ist \(Pc^{\alpha'}\) entweder \emph{Null} oder eine \emph{insichdichte} Menge und es ist daher allgemein: \(Pc^{\alpha'+\lambda} = Pc^{\alpha'}\) und \(Pc^{\alpha'+\lambda}a = 0\). Daher zeigt \emph{umgekehrt} das \emph{Vorhandensein} von Puncten \({\alpha'}^{\text{ter}}\) Art auch \emph{immer} das \emph{Vorhandensein} von Puncten \emph{jeder niedrigeren} Art an.

Dagegen hat die \emph{Abwesenheit} oder das \emph{Vorhandensein} von Puncten \(\beta^{\text{ter}}\) \emph{Ordnung} keinerlei Einfluss auf das \emph{Vorkommen} oder \emph{Nichtvorkommen} von \emph{Ordnungspuncten} mit \emph{andrer} Ordnungszahl oder von \emph{Artpuncten.}

Wenden wir die Relation (20) auf \(Pc^{\alpha'}\) an Stelle von \(P\) an, so haben wir:
\[\mathfrak{D}[Pc^{\alpha'}a, (Pc^{\alpha'})^{(1)}] = 0. \tag{22}\]
Nun ist aber sowohl \(Pc^{\alpha'+\lambda}a\), wie auch \(Pi_\beta\) Bestandtheil von \(Pc^{\alpha'}\); wir haben also auch:
\[\mathfrak{D}[Pc^{\alpha'}a, (Pc^{\alpha'+\lambda}a)^{(1)}] = 0 \tag{23}\]
\[\mathfrak{D}[Pc^{\alpha'}a, (Pi_\beta)^{(1)}] = 0. \tag{24}\]
So sehen wir, dass der Bestandtheil \(Pc^{\alpha'}a\) von \(P\) weder \emph{Grenzpuncte} von \(Pc^{\alpha'+\lambda}a\), noch \emph{Grenzpuncte} von \(Pi_\beta\) zu \emph{Puncten} hat.

\emph{Alle Puncte} der rechten Seite von (21), \emph{mit Ausnahme der im ersten Gliede \(Pa\) enthaltenen}, sind zugleich \emph{Grenzpuncte} von \(P\) und man ist daher berechtigt, wenn \(\alpha' > 0\), einen \emph{Punct} \({\alpha'}^{\text{ter}}\) Art von \(P\) auch \emph{Grenzpunct} \({\alpha'}^{\text{ter}}\) Art von \(P\) und einen \emph{Punct} \(\beta^{\text{ter}}\) Ordnung von \(P\) auch \emph{Grenzpunct} \(\beta^{\text{ter}}\) Ordnung von \(P\) zu nennen; nur die Puncte \(0^{\text{ter}}\) \emph{Art} von \(P\) können \emph{nicht} zugleich \emph{Grenzpuncte von \(P\)} heissen, weil sie \emph{isolirte Puncte} von \(P\) sind.

\(Pc^{\alpha'}\) können wir offenbar characterisiren als den Inbegriff sowohl \emph{aller Artpuncte von \(P\), deren Artzahl} \(\geqq \alpha'\), wie auch \emph{aller Ordnungspuncte} von \(P\); \(Pi = V = Pc^{\Omega}\)\Sic{c024} ist der Inbegriff \emph{aller Ordnungspuncte von \(P\).}

Was nun das Verhältniss der \emph{Inhärenzen} zu einander sowohl, wie zu \NFolio{A07}{121}dem \emph{Rest} von \(P\) anbetrifft, so können wir allgemein darüber Folgendes behaupten:
\[\mathfrak{D}[Pr, (Pi)^{(1)}] = 0 \tag{25}\]
und daher ist auch:
\[\mathfrak{D}[Pr, (Pi_\beta)^{(1)}] = 0. \tag{26}\]
Denn da \(Pi\) eine \emph{insichdichte} Menge ist, so ist auch \(Pi + Z\) eine \emph{insichdichte} Menge, falls \(Z\) irgend ein Bestandtheil von \((Pi)^{(1)}\) ist; wäre also \(\mathfrak{D}[Pr, (Pi)^{(1)}]\) von Null verschieden und bezeichnen wir diese Menge mit \(Z\), so würde \(Pi + Z\) ein \emph{insichdichter} Bestandtheil von \(P\) und daher auch von \(Pi = Pc^{\Omega}\) sein, während doch \(Z\) als Bestandtheil von \(Pr\) nicht in \(Pi\) enthalten sein kann.

Ferner können wir sagen, dass:
\[\mathfrak{D}[Pi_\beta, (Pi_{\beta'})^{(1)}] = 0 \tag{27}\]
\emph{vorausgesetzt, dass:} \(\beta' > \beta\).

Denn jeder \emph{Grenzpunct} von \(Pi_{\beta'}\) ist, falls er \emph{Punct} von \(P\) ist, nothwendig ein \emph{Ordnungspunct} von \(P\) von \emph{mindestens} der \({\beta'}^{\text{ten}}\) Ordnung, kann also nicht \emph{Punct} von \(Pi_\beta\) sein, da alle Puncte von \(Pi_\beta\) \emph{Puncte} \(\beta^{\text{ter}}\) Ordnung von \(P\) sind und \(\beta < \beta'\) angenommen ist.

Es liessen sich unsere Betrachtungen noch nach mancher Richtung vervollständigen, was für eine spätere Gelegenheit vorbehalten bleibt.

\ShortRule
Ich will nun zeigen, wie unsere früheren Theoreme, die wir im Theorem H zusammengezogen haben, sich aus den neuen Resultaten ergeben, sobald man nur die Menge \(P\) als \emph{abgeschlossen} voraussetzt.

Unter einer \emph{abgeschlossenen} Menge verstanden wir nach (1) eine solche \(P\), deren Ableitung \(P^{(1)}\) \emph{ganz} in ihr enthalten ist, so dass:
\[\mathfrak{D}(P, P^{(1)}) = P^{(1)}.\]
Es fällt daher bei \emph{abgeschlossenen} Mengen, nach (4), die \emph{erste Cohärenz} von \(P\), die wir \(Pc\) nennen, mit der \emph{ersten Ableitung} zusammen; wir haben:
\[Pc = P^{(1)}, \tag{28}\]
\emph{vorausgesetzt}, dass \(P\) \emph{abgeschlossen} ist.

\NFolio{A07}{122}Nun wissen wir aber, dass auch \emph{alle} Ableitungen \(P^{(\gamma)}\) \emph{abgeschlossene} Mengen sind, woraus folgt, dass \emph{allgemein} in unserm Fall:
\[Pc^{\gamma} = P^{(\gamma)}, \tag{29}\]
und daher:
\[Pc^{\gamma}a = P^{(\gamma)} - P^{(\gamma+1)}, \tag{30}\]
wo für \(\gamma = 0\) unter \(P^{(0)}\) nichts anderes als \(P\) zu verstehen ist.

Endlich haben wir hier:
\[Pi = Pc^{\Omega} = P^{(\Omega)}. \tag{31}\]
\(P^{(\Omega)}\) ist daher, falls sie nicht Null ist, eine \emph{insichdichte} Menge, und da sie ausserdem als \emph{Ableitung} von \(P\) eine \emph{abgeschlossene} Menge ist, so folgt hieraus, dass \(P^{(\Omega)}\), falls sie nicht verschwindet, eine \emph{perfecte} Menge ist.

Man sieht also, dass im vorliegenden Falle der Bestandtheil \(U = Pi_1\) von \(Pi\) \emph{stets verschwindet} und dass daher \(Pi\) sich auf \(V\) reducirt; denn, da \(Pi\) eine \emph{perfecte} Menge ist, so ist nach Theorem A der Bestandtheil von \(Pi\), welcher in eine Vollkugel fällt, die einen Punct von \(Pi\) umgiebt, stets von \emph{höherer} als der \emph{ersten} Mächtigkeit; es kann also \emph{kein} Punct von \(Pi\) ein Punct \emph{erster} Ordnung sein.

Daher ist jede \emph{abgeschlossene} Menge \emph{erster} Mächtigkeit eine \emph{separirte} Menge. Je nachdem nun die \emph{abgeschlossene} Menge \(P\) von der \emph{ersten} oder von \emph{höherer} Mächtigkeit ist, ergeben sich aus den Theoremen J und L und den auf sie folgenden Resultaten die verschiedenen Behauptungen in Theorem H.

\ShortRule
Die im Vorstehenden zu einer Art von Abschluss gelangten Untersuchungen über \emph{Punctmengen} habe ich von Anfang an nicht bloss aus speculativem Interesse, sondern zugleich im Hinblick auf Anwendungen unternommen, welche ich mir davon in der \emph{mathematischen Physik} und in anderen Wissenschaften versprach.

Die \emph{Hypothesen}, welche den meisten theoretischen Untersuchungen über \emph{Naturerscheinungen} zu Grunde gelegt werden, haben mich niemals sehr befriedigt und ich glaubte dies dem Umstande zuschreiben zu müssen, dass die \emph{Theoretiker} zumeist entweder über die \emph{letzten} Elemente der \emph{Materie} \NFolio{A07}{123}eine völlige Unbestimmtheit herrschen lassen oder dass sie dieselben als sogenannte \emph{Atome} von zwar \emph{sehr kleinem} aber doch \emph{nicht gänzlich verschwindendem Rauminhalte} annehmen. Mir unterlag es keinem Zweifel, dass, um zu einer befriedigenderen \emph{Naturerklärung} zu gelangen, die letzten oder eigentlichen \emph{einfachen} Elemente der Materie in \emph{actual unendlicher Zahl} vorauszusetzen und in Bezug auf das \emph{Räumliche} als \emph{völlig ausdehnungslos} und \emph{streng punctuell} zu betrachten sind; ich wurde in dieser Ansicht bestärkt, indem ich bemerkte, dass in der neueren Zeit so hervorragende \emph{Physiker}, wie \textsc{Faraday}, \textsc{Ampère}, \textsc{Wilh. Weber} und von \emph{Mathematikern} neben Anderen \textsc{Cauchy} dieselbe Überzeugung vertreten haben.

Um aber diese \emph{Grundanschauung} zur Durchführung bringen zu können, schienen mir allgemeine Untersuchungen über \emph{Punctmengen}, wie ich sie angestellt habe, vorhergehen zu müssen. Ich nenne im Anschluss an \textsc{Leibniz} die \emph{einfachen} Elemente der Natur, aus deren Zusammensetzung in gewissem Sinne die \emph{Materie} hervorgeht, \emph{Monaden} oder \emph{Einheiten} (man vergleiche namentlich die beiden \textsc{Leibniz}'schen Abhandlungen: »\emph{La Monadologie}», Edit. \textsc{Erdmann}, p. 705 oder Edit. \textsc{Dutens}, T. II, p. 20 und »\emph{Principes de la nature et de la grâce, fondés en raison}», Edit. \textsc{Erdmann}, p. 714 und Edit. \textsc{Dutens}, T. II, p. 32) und gehe von der Ansicht aus, mit welcher ich mich in Übereinstimmung mit der heutigen Physik zu befinden glaube, dass \emph{zwei specifisch verschiedene, auf einander wirkende Materien} und demgemäss auch \emph{zwei} verschiedene Classen von \emph{Monaden} neben einander zu Grunde zu legen sind, die \emph{Körpermaterie} und die \emph{Aethermaterie}, die \emph{Körpermonaden} und die \emph{Aethermonaden}, indem diese beiden \emph{Substrate} zur \emph{Erklärung} der \emph{bisher beobachteten sinnfälligen Erscheinungen} auszureichen scheinen.

Auf diesem Standpuncte ergiebt sich als die \emph{erste Frage}, woran aber weder \textsc{Leibniz} noch die Späteren gedacht haben, welche \emph{Mächtigkeiten} jenen beiden Materien in Ansehung ihrer Elemente, sofern sie als \emph{Mengen} von \emph{Körper-} resp. \emph{Aethermonaden} zu betrachten sind, zukommen; in dieser Beziehung habe ich mir schon vor Jahren die \emph{Hypothese} gebildet, dass die \emph{Mächtigkeit} der \emph{Körpermaterie} diejenige ist, welche ich in meinen Untersuchungen die \emph{erste} Mächtigkeit nenne, dass dagegen die \emph{Mächtigkeit} der \emph{Aethermaterie} die \emph{zweite} ist.

Für diese Ansicht und Meinung lassen sich \emph{sehr viele} Gründe ins Feld führen, wie ich bei einer späteren Gelegenheit auseinandersetzen will; \NFolio{A07}{124}nehmen wir sie vorläufig an, so müssen wir uns in jedem \emph{Zeitmoment} die \emph{Körpermaterie} (sei es im ganzen Weltraume \(G_3\), sei es in irgend einem abgegrenzten Theil \(H_3\) derselben\Sic{c025}) unter dem \emph{Bilde} einer Punctmenge \(P\) von der ersten Mächtigkeit, die \emph{Aethermaterie} in demselben Raume unter dem \emph{Bilde} einer \emph{daneben} bestehenden Punctmenge \(Q\) von der \emph{zweiten} Mächtigkeit denken, und diese beiden Punctmengen \(P\) und \(Q\) wären gewissermaassen als Functionen der \emph{Zeit} zu betrachten. Aus den Untersuchungen des \Go{de-A07-s2}{§ 2} folgt aber, dass:
\[P = Pr + Pi_1,\]
wo \(Pr\) die \emph{separirte} Menge ist, welche wir den \emph{Rest} von \(P\) genannt und wo \(Pi_1\), wenn sie nicht verschwindet, die \emph{erste Inhärenz} von \(P\), eine \emph{homogene} Punctmenge \emph{erster} Ordnung ist; die \emph{übrigen Inhärenzen} fallen hier fort, weil \(P\) die \emph{erste} Mächtigkeit hat. Ebenso haben wir:
\[Q = Qr + Qi_1 + Qi_2\]
da \(Q\) von der \emph{zweiten} Mächtigkeit ist und somit \emph{höhere Inhärenzen,} als die \emph{zweite} hier nicht vorkommen.

Es wird sich zunächst darum handeln, zu entscheiden, ob vielleicht den \emph{fünf} wesentlich verschiedenen Bestandtheilen, in welche hiernach die \emph{Körper-} und \emph{Aethermaterie} in jedem Zeitmoment getrennt erscheint und etwa auch den verschiedenen Theilen, in welche \(Pr\) und \(Qr\) nach (13) zerfallen, auch wesentlich verschiedene \emph{Erscheinungs-} und \emph{Wirkungsweisen} der Materie, wie: \emph{Aggregatzustände, chemische Unterschiede, Licht} und \emph{Wärme, Electricität} und \emph{Magnetismus} entsprechen mögen.

Ich möchte jedoch die Vermuthungen, welche ich in dieser Beziehung habe, nicht früher in bestimmter Form aussprechen, als bis eine genauere Prüfung derselben stattgefunden haben wird.

Halle, d. 29 Jan. 1885.

\selectlanguage{german}\frenchspacing
\UnitStart{S85}{1}{1885c. Ludwig Scheeffer}{1}
\Source{Bibliotheca Mathematica 1885, pp. 197–199; given here after the collected edition of 1932, pp. 368–369}
\NFolio{Z32}{368}\ChapTitle{Ludwig Scheeffer (Nekrolog).}
Die mathematische Wissenschaft hat in diesem Jahre den Verlust eines ihrer tüchtigsten jüngeren Arbeiter zu beklagen gehabt, den ein frühzeitiger Tod aus seiner vielversprechenden wissenschaftlichen Tätigkeit herausgerissen hat.

\Name{Karl Ludwig Scheeffer} war geboren in Königsberg i. Pr. den 1. Juni 1859, hatte dort und zuletzt in Berlin die Gymnasialbildung erhalten und studierte seit Ostern 1876 in Heidelberg, Leipzig, Berlin Mathematik. Am 1. März 1880 promovierte er in Berlin mit einer Arbeit: \emph{Über Bewegungen starrer Punktsysteme in einer ebenen \(n\)-fachen Mannigfaltigkeit}, hatte jedoch keine Neigung für die Universitätskarriere, da er die Einseitigkeit der Mathematik fürchtete, obgleich er andererseits sich aus vollster Überzeugung dieser Wissenschaft gewidmet hatte. Er machte daher im Laufe des folgenden Jahres das Examen \emph{pro facultate docendi} (in Mathematik, Physik, philosophischer Propädeutik und beschreibenden Naturwissenschaften), und absolvierte von Ostern 1881 bis 1882 sein pädagogisches Probejahr am Friedrich-Wilhelms-Gymnasium zu Berlin (Schellbachsches Seminar). Während der Zeit keimte bei ihm das Bewußtsein, dennoch zum höheren [akademischen] Lehrfache berufen zu sein und er ging, nachdem er den Sommer 1882 seiner Gesundheit wegen in den Alpen zugebracht hatte, mit Mut ans Werk. Er wählte München, weil die Nähe der Gebirgsnatur, die er über alles liebte, ihn lockte, und habilitierte sich dort (gegen Ostern 1884). Nur noch ein weiteres Jahr vergönnte ihm das Schicksal für seine wissenschaftliche Tätigkeit, dann raffte ihn der Tod dahin. Von einer Ferienreise, die er nach Italien machte, zurückgekehrt, wurde er vom Typhus ergriffen, dem er am 11. Juni 1885 erlag, nach eben vollendetem \(26^{\text{ten}}\) Lebensjahre.

Es möge hier eine Aufzählung seiner mathematischen Publikationen, abgesehen von der bereits erwähnten Inauguralschrift, folgen:

1. Über einige bestimmte Integrale betrachtet als Funktionen eines komplexen Parameters. Berlin, Dreijer 1883.

\(4^{0}\), 21 p. --- Habilitationsschrift (München).

2. Beweis des Laurent'schen Satzes.

Acta Mathem. \textbf{4}, 375--380 (1884).

3. Allgemeine Untersuchungen über Rektifikation der Kurven.

Acta Mathem. \textbf{5}, 49--82 (1884).

\NFolio{Z32}{369}4. Zur Theorie der stetigen Funktionen einer reellen Veränderlichen.

Acta Mathem. \textbf{5}, 1884, 183--194, 279--296.

5. Zur Theorie der Funktionen
\[\Gamma(z), \quad Q(z), \quad P(z).\]

Journ. für Mathem. \textbf{97}, 1884, 230--241.

6. Über die Bedeutung der Begriffe „Maximum und Minimum“ in der Variationsrechnung.

Berichte d. Sächs. Gesellsch. d. Wissensch. (Math. Kl.) 1885, 92--105. Abgedruckt: Mathem. Ann. \textbf{26}, 1885, 197--208.

7. Die Maxima und Minima der einfachen Integrale zwischen festen Grenzen.

Mathem. Ann. \textbf{25}, 1885, 522--595.

Außer diesen zu Lebzeiten des Verfassers erschienenen Abhandlungen ist noch eine Arbeit desselben über Maxima und Minima von Funktionen zweier Veränderlicher vorhanden, welche demnächst, einem Wunsche des Verstorbenen gemäß, in dem \emph{Journal für die reine und angewandte Mathematik} herausgegeben werden soll.

Aus diesen Anführungen geht bereits hervor, daß der Verfasser sich durch eine seltene Vielseitigkeit auszeichnete; das genauere Studium seiner Arbeiten läßt aber auch den Schluß auf eine eminente Beanlagung ihres Autors zu.

Eine gründliche Gelehrsamkeit, verbunden mit Reichtum an eigenen Gedanken, welche mit musterhafter Einfachheit, Klarheit und Eleganz der Sprache zur Darstellung kommen, bildet das wesentliche Merkmal seiner Produktionen. Von den schönen Resultaten, zu welchen ihn seine mit eisernem Fleiß gepflogenen Untersuchungen geführt haben, möge hier der in Nr. 4 gelieferte Beweis für den folgenden Satz hervorgehoben werden:

„Wenn man von einer stetigen Funktion einer Veränderlichen weiß, daß ihr Differentialquotient Null ist für alle Werte eines Intervalls, mit \emph{Ausnahme derjenigen, welche irgendeiner gegebenen unendlichen Punktmenge erster Mächtigkeit entsprechen}, so folgt hieraus, daß die Funktion in dem gedachten Intervalle eine Konstante ist.“

Schließlich sei es gestattet, auf die Nr. 6 und 7 seiner Arbeiten noch besonders aufmerksam zu machen, weil darin einige neue und entwicklungsfähige Ideen der Variationsrechnung zugeführt zu sein scheinen.

\selectlanguage{german}\frenchspacing
\UnitStart{P88}{1}{1886. Standpunkte: das actuale Unendliche}{1}
\Source{Zeitschrift für Philosophie und philosophische Kritik 88 (1886), pp. 224–233}
\NFolio{P88}{224}\ChapTitle{Über die verschiedenen Standpunkte in Bezug auf das actuale Unendliche.}
\Center{Von}
\Center{Georg Cantor}
\Center{in Halle.}
\Center{(Aus einem Schreiben des Verf. an Herrn G. \Name{Eneström} in Stockholm vom 4. Nov. 1885.)}
\noindent \ldots Ihr heute in meine Hände gelangter Brief vom 31. Oct. d. J. enthält folgende Frage: „Avez vous vu et étudié l'écrit de l'Abbé \Name{Moigno} intitulé: „„Impossibilité du nombre actuellement infini; la science dans ses rapports avec la foi.““ (Paris, Gauthier-Villars, 1884)?“ Allerdings habe ich mir dieses Schriftchen vor einigen Wochen verschafft. Was \Name{Moigno} hier über die angebliche Unmöglichkeit der actual unendlichen Zahlen sagt und die Nutzanwendung, welche er von diesem falschen Satze auf die Begründung gewisser Glaubenslehren macht, ist mir dem Wesentlichen nach bereits aus \Name{Cauchy's}: „Sept leçons de physique générale“ (Paris, Gauthier-Villars, 1868) bekannt gewesen. \Name{Cauchy} scheint zu dieser für einen Mathematiker höchst seltsamen Speculation durch das Studium des P. \Name{Gerdil} geführt worden zu sein. Letzterer (Hyacinth, Sigmund, 1718--1802.) war eine hochgestellte, sehr respectable Persönlichkeit und ein angesehener Philosoph, der als Professor eine Zeit lang in Turin wirkte, später Erzieher des nachmaligen Königs \Name{Karl Emanuel} IV. von Piemont, dann vom Papst \Name{Pius} VI. 1776 nach Rom berufen, zu mancherlei Geschäften des heil. Stuhles gebraucht und endlich zum Bischof von Ostia, wie auch zum Cardinal erhoben wurde. Ihnen wird er vielleicht als Verfasser einiger Arbeiten über Geometrie und über historische Gegenstände bekannt sein. \Name{Cauchy} nimmt pag. 26 Bezug auf eine Abhandlung \Name{Gerdil's}, welche den Titel führt: „Essai d'une démonstration mathématique contre l'existence éternelle de la matière et du mouvement, déduite de l'impossibilité démontrée d'une suite actuellement infinie de termes, soit permanents, soit successifs.“ \NFolio{P88}{225}(Opere edite ed inedite del cardinale Giacinto Sigismondo Gerdil, t. IV, p. 261, Rome 1806). Derselbe Gegenstand findet sich auch von ihm dargestellt in: „Mémoire de l'infini absolu considéré dans la grandeur“ (ibid. t. V. p. 1, Rome 1807).

Ich stehe durchaus nicht in principiellem Gegensatz zu diesen Autoren, sofern sie eine Harmonie zwischen Glauben und Wissen erstreben, halte aber das Mittel, dessen sie sich hier dazu bedienen, für ein gänzlich verfehltes.

Wenn die Glaubenssätze zu ihrer Stütze eines so \Sp{grundfalschen} Satzes, wie derjenige von der Unmöglichkeit actual unendlicher Zahlen (der in der bekannten Formulirung: „numerus infinitus repugnat“ uralt ist; neuerdings findet er sich z. B. bei \Name{Tongiorgi}: „Instit. philos. t. II, l. 3, a. 4, pr. 10“ in der Form: „Multitudo actu infinita repugnat“; auch u. a. bei \Name{Chr. Sigwart}: „Logik, Bd. II. p. 47, Tübingen 1878“ und bei K. \Name{F}ischer: „System der Logik und Metaphysik oder Wissenschaftslehre p. 275, Heidelberg 1865\Sic{c193} kann er gefunden werden) bedürften, so wäre es mit ihnen sehr schlecht bestellt und es scheint mir höchst bemerkenswert, daß der heil. \Name{Thomas von Aquino} in I p, q. 2, a. 3 seiner „Summa theologica“, wo er mit fünf Argumenten die Existenz Gottes beweist, von diesem fehlerhaften Satze \Sp{keinen} Gebrauch macht, obwohl er im Übrigen kein Gegner desselben ist; jedenfalls erschien er ihm für diesen Zweck doch zu unsicher. (M. vergl. \Name{Constantin Gutberlet}: „Das Unendliche metaphysisch und mathematisch betrachtet, p. 9, Mainz 1878“)\Sic{c194} So hoch ich \Name{Cauchy} als Mathematiker und Physiker schätze, so sympathisch mir seine Frömmigkeit ist und so sehr mir im Besondern auch jene „Sept Leçons de physique générale“, abgesehen von dem in Rede stehenden Irrtum gefallen, muß ich doch entschieden gegen seine Autorität protestiren da, wo er gefehlt hat.

Es sind jetzt gerade zwei Jahre her, daß mich Herr \Name{Rudolf Lipschitz} in Bonn auf eine gewisse Stelle im Briefwechsel zwischen \Name{Gauß} und \Name{Schumacher} aufmerksam machte, wo ersterer gegen \Sp{jede} Heranziehung des Actual-Unendlichen in die Mathematik sich ausspricht (Brief v. 12. Juli 1831); ich habe ausführlich geantwortet \NFolio{P88}{226}und die Autorität von \Name{Gauß}, welche ich in allen anderen Beziehungen so hoch halte, \Sp{in diesem Punkte} abgelehnt, sowie ich heute das Zeugnis \Name{Cauchy's} und wie ich in meinem Schriftchen: „Grundlagen einer allgemeinen Mannigfaltigkeitslehre, Leipzig 1883“ u. a. auch die Autorität \Name{Leibnizens}, der in dieser Frage eine merkwürdige Inconsequenz begangen hat, zurückweise.

Wenn Sie sich das soeben genannte Schriftchen (nicht die Übersetzung in den Acta mathematica t. II, wo nur ein Teil davon abgedruckt ist) genauer ansehen wollten, so würden Sie finden, daß ich in den §§ 4--8 im Grunde auf alle Einwürfe geantwortet habe, welche wider die Einführung actual unendlicher Zahlen gemacht werden können. Sind mir auch damals die erwähnten Schriften von \Name{Gerdil}, \Name{Cauchy} nnd\Sic{c195} \Name{Moigno} über unsern Gegenstand noch nicht bekannt gewesen, so werden doch die betreffenden Scheingründe dieser Autoren ebensowohl getroffen, wie die petitiones principii der von mir dort so reichlich angeführten Philosophen.

\Sp{Alle sogenannten Beweise wider die Möglichkeit actual unendlicher Zahlen sind, wie in jedem Falle besonders gezeigt und auch aus allgemeinen Gründen geschlossen werden kann, der Hauptsache nach dadurch fehlerhaft und darin liegt ihr πρῶτον ψεῦδος, daß sie von vornherein den in Frage stehenden Zahlen alle Eigenschaften der endlichen Zahlen zumuten oder vielmehr aufdringen, während die unendlichen Zahlen doch andrerseits, wenn sie überhaupt in irgend einer Form denkbar sein sollen, durch ihren Gegensatz zu den endlichen Zahlen ein ganz neues Zahlengeschlecht constituiren müssen, dessen Beschaffenheit von der Natur der Dinge durchaus abhängig und Gegenstand der Forschung, nicht aber unserer Willkühr oder unserer Vorurteile ist.}

\Name{Pascal} hat, wie ich erst kürzlich gesehen, das Bedenkliche, wenn nicht Widersinnige solcher Deductionen, wie sie uns bei den \NFolio{P88}{227}genannten Schriftstellern begegnen, wohl erkannt und er spricht sich deshalb auch, ebenso wie sein Freund \Name{Antoine Arnauld} für die actual unendlichen Zahlen aus, nur daß er aus einem andern widerlegbaren Grunde, auf den ich hier nicht näher eingehen will, den menschlichen Geist in Hinsicht seiner Auffassungskraft des Actual-Unendlichen zu gering schätzt. (M. v. \Name{Pascal}, Oeuvres complètes, t. I p. 302--303, Paris, Hachette \& Co. 1877; ferner: Logique de Port-Royal, ed. par C. \Name{Jourdin}, \(4^{\text{e}}\) partie, chap. 1, Paris, Hachette \& Co. 1877).

Wenn man die verschiedenen Ansichten, welche sich in Bezug auf unsern Gegenstand, das \Sp{Actual-Unendliche} (im folgenden, Kürze halber mit A.-U. bezeichnet), im Laufe der Geschichte geltend gemacht haben, übersichtlich gruppiren will, so bieten sich dazu mehrere Gesichtspunkte dar, von denen ich heute nur einen hervorheben möchte.

Man kann nämlich das A.-U. in \Sp{drei Hauptbeziehungen} in Frage stellen; \Sp{erstens} sofern es \Sp{in Deo extramundano aeterno omnipotenti sive natura naturante}, wo es das \Sp{Absolute} heißt, \Sp{zweitens} sofern es \Sp{in concreto seu in natura naturata} vorkommt, wo ich es \Sp{Transfinitum} nenne und \Sp{drittens} kann das A.-U. \Sp{in abstracto} in Frage gezogen werden, d. h. sofern es von der menschlichen Erkenn nis\Sic{c196} in Form von \Sp{actual-unendlichen}, oder wie ich sie genannt habe, von \Sp{transfiniten Zahlen} oder in der noch allgemeineren Form der \Sp{transfiniten Ordnungstypen} (ἀριθμοὶ νοητοὶ oder εἰδητικοί) aufgefaßt werden könne.

Sehen wir zunächst von dem \Sp{ersten} dieser drei Probleme ab und beschränken uns auf die beiden letzteren, so ergeben sich von selbst \Sp{vier verschiedene Standpunkte}, welche auch wirklich in Vergangenheit und Gegenwart sich vertreten finden.

Man kann \Sp{erstens} das A.-U. sowohl \Sp{in concreto}, wie auch \Sp{in abstracto} verwerfen, wie dies z. B. von \Name{Gerdil}, \Name{Cauchy}, \Name{Moigno} in den angeführten Schriften, von Herrn \Name{Ch. Renouvier} (M. vergl. dessen: Esquisse d'une classification systématique des doctrines philosophiques, t. I. pag. 100, Paris, \NFolio{P88}{228}au Bureau de la Critique philosophique, 1885) und von allen sogenannten \Sp{Positivisten} und deren Verwandten geschieht.

\Sp{Zweitens} kann man das A.-U. \Sp{in concreto} bejahen, dagegen \Sp{in abstracto} verwerfen; dieser Standpunkt findet sich, wie ich in meinen „Grundlagen, pag. 16“ hervorhob, bei Descartes, Spinoza, Leibniz, Locke und vielen Anderen. Soll ich auch hier einen neueren Autor nennen, so erwähne ich \Name{Hermann Lotze}, der in einem Aufsatze betitelt: „L'Infini actuel est-il contradictoire? Réponse à Monsieur Renouvier“ in der Revue philos. de \Name{Ribot}, t. IX, 1880 das A.-U. in concreto verteidigt; die Replik \Name{Renouviers} findet sich in demselben Bande dieser Zeitschrift.

Es kann \Sp{drittens} das A.-U. \Sp{in abstracto} bejaht, dagegen \Sp{in concreto} verneint werden; auf diesem Standpunkt befindet sich ein Teil der \Sp{Neuscholastiker}, während ein andrer, und vielleicht der größere Teil dieser, durch die Encyclica Leo's XIII, vom 4. August 1879: „De philosophia Christiana ad mentem Sancti Thomae Aquinatis Doctoris Angelici in scholis catholicis instauranda“ mächtig angespornten Schule den ersten dieser vier Standpunkte noch zu verteidigen sucht.

Endlich kann \Sp{viertens} das A.-U. sowohl \Sp{in concreto}, wie auch \Sp{in abstracto} bejaht werden; auf diesem Boden, den ich für den \Sp{einzig richtigen} halte, stehen nur Wenige; vielleicht bin ich der zeitlich erste, der diesen Standpunkt mit voller Bestimmtheit und in allen seinen Konsequenzen vertritt, doch das weiß ich sicher, daß ich nicht der Letzte sein werde, der ihn verteidigt!

Wird auch die Stellung der Philosophen zu dem Problem des A.-U. \Sp{in Deo} berücksichtigt, so erhält man eine Classification der Schulen in \Sp{acht Standpunkte}, welche merkwürdigerweise sämtlich vertreten zu sein scheinen. Eine Schwierigkeit der Einordnung in diese \Sp{acht} Klassen könnte sich nur bei denjenigen Autoren ergeben, welche in Bezug auf eine oder mehrere der \Sp{drei} das A.-U. betreffenden Fragen keine bestimmte Position genommen haben.

\NFolio{P88}{229}Daß das sogenannte \Sp{potenziale} oder \Sp{synkategorematische Unendliche} (Indefinitum) zu keiner derartigen Einteilung Veranlassung giebt, hat darin seinen Grund, daß es ausschließlich als \Sp{Beziehungsbegriff}, als \Sp{Hülfsvorstellung} unseres Denkens Bedeutung hat, für sich aber keine \Sp{Idee} bezeichnet; in jener Rolle hat es allerdings durch die von \Name{Leibniz} und \Name{Newton} erfundene Differential- und Integralrechnung seinen großen Wert als Erkenntnismittel und Instrument unseres Geistes bewiesen; eine weitergehende Bedeutung kann dasselbe nicht für sich in Anspruch nehmen.

Vielleicht sind Sie zu Ihrer Fragestellung durch eine Bemerkung in meinem Aufsatze „Über verschiedene Theoreme aus der Theorie der Punktmengen“ in Acta mathemathica\Sic{c197}, t. VII, p. 123 veranlaßt worden, wo ich unter Anderen \Name{Cauchy} als Gewährsmann für meine Ansicht in Bezug auf die \Sp{Constitution der Materie} genannt; ich habe hierbei besonders denjenigen Bestandteil meiner Hypothese im Auge gehabt, in welchem ich die \Sp{strenge räumliche Punktualität} oder \Sp{Ausdehnungslosigkeit der letzten Elemente}, wie sie nach dem Vorgange \Name{Leibnizens} auch von dem Pater \Name{Boscovich}, in dessen Schrift: „Theoria philosophiae naturalis redacta ad unicam legem virium in natura existentium, Venetiis, 1763“ gelehrt wurde, behaupte; und allerdings findet sich diese Ansicht von \Name{Cauchy} in seinen „Sept leçons“ und vor ihm von \Name{André Marie Ampère} (Cours du collège de France 1835--1836), nach ihm von \Name{de Saint-Venant} (M. vergl. dessen: „Mémoire sur la question de savoir s'il existe des masses continues, et sur la nature probable des dernières particules des corps“. Bulletin de la Société philomatique de Paris, 20 Janvier 1844; ebenso dessen größere Arbeit in den Annales de la Société scientifique de Bruxelles, \(2^{\text{e}}\) année), bei uns in Deutschland vornehmlich von H. \Name{Lotze} (M. vergl. dessen „Mikrokosmos“, Bd. I) und von G. \Name{Th. Fechner} (M. vergl. dessen: „Über die physikalische und philosophische Atomenlehre“, Leipzig, 1864) meisterhaft verteidigt. Dagegen kann ich nicht in Abrede stellen, daß \Name{Cauchy} wenigstens \NFolio{P88}{230}in jenem Schriftchen (und wohl auch die übrigen zuletzt genannten Autoren, mit Ausnahme von Leibniz) gegen den zweiten Bestandteil meiner Hypothese, die \Sp{actual-unendliche Zahl der letzten Elemente} polemisiren; mit welchem Rechte ist von mir oben gezeigt worden. Daß \Name{Cauchy} jedoch \Sp{bei anderen Gelegenheiten} dieser, das A.-U. betreffenden Meinung nicht treu geblieben ist, wie es ja auch nicht anders sein konnte, will ich später einmal nachweisen. \ldots

Trotz wesentlicher Verschiedenheit der Begriffe des \Sp{potenzialen} und \Sp{actualen} Unendlichen, indem ersteres eine \Sp{veränderliche} endliche, über alle endliche Grenzen hinaus \Sp{wachsende} Größe, letzteres ein \Sp{in sich festes}, \Sp{constantes}, jedoch jenseits aller endlichen Größen liegendes Quantum bedeutet, tritt doch leider nur zu oft der Fall ein, daß das eine mit dem andern verwechselt wird. So beruht z. B. die nicht selten vorkommende Auffassung der \Sp{Differentiale}, als wären sie \Sp{bestimmte} unendlich kleine Größen (während sie doch nur \Sp{veränderliche}, beliebig klein anzunehmende Hülfsgrößen sind, die aus den Endresultaten der Rechnungen gänzlich verschwinden und darum schon von \Name{Leibniz} als bloße \Sp{Fictionen} characterisirt werden, z. B. in der Erdmann'schen Ausgabe, pag. 436), auf einer Verwechselung jener Begriffe. Wenn aber aus einer berechtigten Abneigung gegen solches \Sp{illegitime} A. U. sich in breiten Schichten der Wissenschaft, unter dem Einflusse der modernen epikureisch-materialistischen Zeitrichtung, ein gewisser \Sp{Horror Infiniti} ausgebildet hat, der in dem erwähnten Schreiben von \Name{Gauß} seinen klassischen Ausdruck und Rückhalt gefunden, so scheint mir die damit verbundene unkritische Ablehnung des \Sp{legitimen} A. U. kein geringeres Vergehen wider die Natur der Dinge zu sein, die man zu nehmen hat, wie sie sind, und es läßt sich dieses Verhalten auch als eine Art \Sp{Kurzsichtigkeit} auffassen, welche die Möglichkeit raubt, das A. U. zu sehen, obwohl es in seinem höchsten, absoluten Träger uns geschaffen hat und erhält und in seinen secundären, transfiniten Formen uns allüberall umgiebt und sogar unserm Geiste selbst innewohnt.

\NFolio{P88}{231}Eine \Sp{andere} häufige \Sp{Verwechselung} geschieht mit den beiden Formen des \Sp{actualen} Unendlichen, indem nämlich das \Sp{Transfinite} mit dem \Sp{Absoluten} vermengt wird, während doch diese Begriffe streng geschieden sind, insofern ersteres ein \Sp{zwar Unendliches}, aber doch \Sp{noch Vermehrbares}, das letztere aber wesentlich als \Sp{unvermehrbar} und daher mathematisch \Sp{undeterminirbar} zu denken ist; diesem Fehler begegnen wir z. B. im \Sp{Pantheismus} und er bildet die \Sp{Achillesferse} der \Sp{Ethik Spinoza's}, von welcher zwar F. H. \Name{Jacobi} behauptet hat, daß sie mit Vernunftgründen nicht zu widerlegen sei. Auch bemerkt man, daß sich seit \Name{Kant} die falsche Vorstellung unter den Philosophen einbürgert, als sei das \Sp{Absolute} die ideale Grenze des \Sp{Endlichen}, während in Wahrheit diese Grenze nur als ein \Sp{Transfinitum} und zwar als das \Sp{Minimum alles Transfiniten} (entsprechend der von mir mit \(\omega\) bezeichneten, \Sp{kleinsten} überendlichen Zahl) gedacht werden kann. Ohne ernste kritische Vorerörterung wird der Unendlichkeitsbegriff von \Name{Kant} in dessen „Kritik der reinen Vernunft“, in dem Kapitel über die „Antinomien der reinen Vernunft“ an \Sp{vier} Fragen behandelt, um den Nachweis zu liefern, daß sie mit gleicher Strenge \Sp{bejaht} und \Sp{verneint} werden können. Es dürfte kaum jemals, selbst bei Mitberücksichtigung der Pyrrhonischen und Akademischen Skepsis, mit welcher \Name{Kant} so viele Berührungspuncte hat, mehr zur Discreditirung der menschlichen Vernunft und ihrer Fähigkeiten geschehen sein, als mit diesem Abschnitt der „kritischen Transcendentalphilosophie“. Ich werde gelegentlich zeigen, daß es diesem Autor nur durch einen \Sp{vagen}, \Sp{distinctionslosen} Gebrauch des Unendlichkeitsbegriffs (wenn unter solchen Verhältnissen überhaupt noch von Begriffen die Rede sein kann) gelungen ist, seinen Antinomien Geltung zu verschaffen, und dies auch nur bei denen, die gleich ihm einer gründlichen mathematischen Behandlung solcher Fragen gern ausweichen.

Hier möchte ich auch auf \Sp{zwei} Angriffe antworten, welche gegen meine Arbeiten unternommen worden sind.

\NFolio{P88}{232}\Name{Herbart} faßt bekanntlich die Definition des Unendlichen so, daß unter sie nur das \Sp{potenziale Unendliche} fallen kann, um darauf einen sogenannten Beweis zu gründen, daß das A. U. in sich widersprechend sei. Er hätte mit \Sp{demselben Rechte} den Kegelschnitt als eine Curve definiren können, deren Puncte von einem Centrum alle gleich weit abstehen, um darauf fußend, gegen \Name{Apollonios von Perga} den Satz zu vertreten: „Es giebt keine anderen Kegelschnitte als den \Sp{Kreis} und, was Du da \Sp{Ellipse}, \Sp{Hyperbel} und \Sp{Parabel} nennst, sind widerspruchsvolle Begriffe.“ Von solcher Waare sind die Einwände, welche die Herren \Name{Herbartianer} gegen meine „Grundlagen“ vorgebracht haben. (M. vergl. Zeitschr. f. exakte Philos. von Th. Allihn und A\Sic{c198}. Flügel, Bd. XII, pag. 389.)

Herr W. \Name{Wundt} nimmt in \Sp{zweien} seiner Schriften, in seiner „Logik, Bd. II“, sowie in der Abhandlung: „Kant's kosmologische Antinomien und das Problem der Unendlichkeit, Philos. Studien, Bd. II“, wenn auch in eigenartiger Weise Bezug auf meine Arbeiten und es treten bei ihm die \Sp{von mir eingeführten} Worte „transfinit = überendlich“ des öfteren hervor; doch kann ich nicht finden, daß er mich richtig verstanden habe.

In dem \Sp{ersteren} Werke stellt z. B. der ganze Satz, pag. 127, unten, welcher anfängt mit den Worten: „Wenn wir eine \ldots“ das genaue \Sp{Gegenteil vom Richtigen} dar. Auch werden die Begriffe des \Sp{potenzialen} und \Sp{actualen Unendlichen} (welche ich in meinen „Grundlagen“ \Sp{Uneigentlich-Unendliches} und \Sp{Eigentlich-Unendliches} genannt habe) von ihm ganz falsch bestimmt. Die Zusammenstellung mit \Name{Hegel} muß gleichfalls als unzutreffend abgelehnt werden. Der \Sp{pantheistische Hegel} kennt keine wesentlichen Unterschiede im A. U., während es doch gerade das mir Eigentümliche ist, solche Unterschiede, die ich fand, scharf hervorgehoben und durch Aufdeckung des \Sp{fundamentalen} Gegensatzes von „\Sp{Mächtigkeit}“ und „\Sp{Ordnungszahl}“ bei Mengen, den Herr Wundt ganz übersehen zu haben scheint, obgleich er fast auf jeder Seite meiner Arbeiten zur Geltung kommt, streng mathematisch ausgebildet zu haben. Ebensowenig \NFolio{P88}{233}Ähnlichkeit haben meine Untersuchungen mit den „metamathematischen“, mit denen sie gleichwohl von Herrn \Name{Wundt} in eine Linie gestellt werden. Die Begriffsschwankungen und die damit zusammenhängende Verwirrung, welche seit ohngefähr \Sp{hundert} Jahren zuerst vom fernen Osten Deutschlands her in die Philosophie hineingetragen wurden, zeigen sich nirgends deutlicher, als in den das \Sp{Unendliche} betreffenden Fragen, wie aus unzählig vielen sei es \Sp{kriticistisch} oder \Sp{positivistisch}, \Sp{psychologistisch} oder \Sp{philologistisch} gehaltenen Publicationen unsrer heutigen philosophischen Literatur hervorgeht. Nicht unerwähnt kann es daher bleiben, daß Herr \Name{Wundt} das Wort: „Infinitum“ ausschließlich in der Bedeutung des potenzialen Unendlichen gebrauchen will. Nun ist aber dieses Wort von \Sp{altersher ganz allgemein} auf den positivsten aller Begriffe, den Gottes, bezogen worden; man muß über den sonderlichen Einfall staunen, wonach das Wort „Infinitum“ fortan nur in dem allereingeschränktesten, synkategorematischen Sinne verwandt werden solle.

\selectlanguage{german}\frenchspacing
\UnitStart{P91a}{1}{1887a. Lehre vom Transfiniten, I–VIII}{1}
\Source{Zeitschrift für Philosophie und philosophische Kritik 91 (1887), pp. 81–125}
\NFolio{P91a}{81}\ChapTitle{Mitteilungen zur Lehre vom Transfiniten.}
\Center{\Sp{Von}}
\Center{Georg Cantor.}
In einem Aufsatze des 88. Bds. dieser Zeitschrift (pag. 224) habe ich, veranlaßt durch gewisse, gegen die Möglichkeit der unendlichen Zahlen geschriebene ältere und neuere Arbeiten, den Versuch gemacht, die sich an das actuale Unendliche knüpfenden Fragen nach ihren obersten Scheidungen, von dem allgemeinsten Gesichtspunkte aus abzugrenzen, um auf diese Weise eine Übersicht der hauptsächlichsten Positionen zu gewinnen, welche in Bezug auf diesen Gegenstand eingenommen werden können. Es wurde das A.-U. nach \Sp{drei} Beziehungen unterschieden: \Sp{erstens} sofern es in der höchsten Vollkommenheit, im völlig unabhängigen, außerweltlichen Sein, \Sp{in Deo} realisirt ist, wo ich es \Sp{Absolutunendliches} \NFolio{P91a}{82}oder kurzweg \Sp{Absolutes} nenne; \Sp{zweitens} sofern es in der abhängigen, creatürlichen Welt vertreten ist; \Sp{drittens} sofern es als mathematische Größe, Zahl oder Ordnungstypus vom Denken \Sp{in abstracto} aufgefaßt werden kann. In den \Sp{beiden} letzten Beziehungen, wo es offenbar als beschränktes, noch weiterer Vermehrung fähiges und \Sp{insofern dem Endlichen verwandtes} A.-U. sich darstellt, nenne ich es \Sp{Transfinitum} und setze es dem \Sp{Absoluten} strengstens entgegen.

In jeder von den drei Beziehungen kann die Möglichkeit des actualen Unendlichen bejaht oder verneint werden; daraus folgen im Ganzen \Sp{acht} verschiedene Standpunkte, die sämmtlich in der Philosophie vertreten sind und von welchen ich denjenigen einnehme, der \Sp{unbedingt affirmativ} ist, \Sp{inbezug auf alle drei Rücksichten}.

Liegt es besonders der \Sp{speculativen Theologie} ob, dem \Sp{Absolutunendlichen} nachzuforschen und Dasjenige zu bestimmen, was menschlicherseits von ihm gesagt werden kann, so fallen andrerseits die auf das \Sp{Transfinite} hingerichteten Fragen hauptsächlich in die Gebiete der \Sp{Metaphysik} und der \Sp{Mathematik}; sie sind es vorzugsweise, mit denen ich mich seit Jahren beschäftige.

Da ich das Glück hatte, darüber mit mehreren Gelehrten, welche meinen Arbeiten ein freundliches Interesse gewidmet, zu correspondiren und mir hierbei Gelegenheit geworden ist, das bisher Veröffentlichte in gemeinverständlicher Weise zu erläutern und aufzuklären, so meine ich in diesem, aus lebendigem Wechselverkehr hervorgegangenen Material geeignete Anknüpfungspunkte für weitere, ein größeres Publikum interessirende Ausführungen zu besitzen. Ich möchte daher zunächst im Folgenden mehrere dieser von mir geschriebenen Briefe veröffentlichen, ohne wesentliche Änderungen an ihnen vorzunehmen. Wo es jedoch mir nöthig erscheinen wird, will ich in Noten unter dem Text Erklärungen dazu geben.

Zu den Briefen I, III, IV und VIII möchte ich Folgendes als Einleitung vorausschicken.

Ad I und VIII. Hier findet sich die von mir seit etwa \Sp{vier} Jahren vertretene und in meinen Vorlesungen vielfach ausgebildete \NFolio{P91a}{83}Auffassungsweise der \Sp{ganzen Zahlen} und \Sp{Ordnungstypen} als \Sp{Universalien}, die sich auf \Sp{Mengen} beziehen und aus ihnen sich ergeben, wenn von der \Sp{Beschaffenheit der Elemente abstrahirt} wird. Jede Menge wohlunterschiedener Dinge kann \Sp{als ein einheitliches Ding für sich} angesehen werden, in welchem jene Dinge Bestandteile oder constitutive Elemente sind. Abstrahirt man \Sp{sowohl} von der Beschaffenheit der Elemente, \Sp{wie auch} von der Ordnung des Gegebenseins, so erhält man die \Sp{Cardinalzahl} oder \Sp{Mächtigkeit} der Menge, einen Allgemeinbegriff, in welchem die Elemente, als sogenannte Einsen, gewissermaßen organisch in einander derartig zu einem einheitlichen Ganzen verwachsen sind, daß keine vor den anderen ein bevorzugtes Rangverhältnis hat. Daraus ergiebt sich bei eingehender Erwägung, daß zweien verschiedenen Mengen dann und nur dann eine und dieselbe Cardinalzahl zukommt, wenn sie das zu einander sind, was ich \Sp{aequivalent} nenne und \Sp{es liegt kein Widerspruch} vor, wenn, wie dies bei \Sp{unendlichen} Mengen häufig eintritt, zwei Mengen, von denen die eine ein \Sp{Teil} oder \Sp{Bestandteil} der andern ist, \Sp{völlig gleiche} Cardinalzahl haben. In dem \Sp{Verkennen dieser Thatsache} sehe ich das Haupthindernis, welches der Einführung unendlicher Zahlen von altersher entgegengebracht worden ist.

Wird jener Abstraktionsakt an einer gegebenen, nach einer oder mehreren Beziehungen (Dimensionen) geordneten Menge nur inbezug auf die Beschaffenheit der Elemente vorgenommen, so daß die Rangordnung, in welcher sie zu einander stehen, auch im Allgemeinbegriff beibehalten bleibt, der auf solche Weise gewissermaßen eine, aus verschiedenen Einsen, welche eine bestimmte Rangordnung, nach einer oder nach mehreren Beziehungen, untereinander bewahren, hervorgehende einheitliche organische Bildung wird, so hat man damit ein solches universale welches von mir im Allgemeinen \Sp{Ordnungstypus} oder \Sp{Idealzahl}, in dem besonderen Falle wohlgeordneter Mengen aber \Sp{Ordnungszahl} genannt wird\Fn{M. v. \Name{Gutberlet}; das Problem des Unendlichen, diese Zeitschr. Bd. 88, pag. 183.}; \NFolio{P91a}{84}letztere stimmt überein mit dem, was ich früher (Grundl. e. allg. Mannigfaltigkeitslehre, Leipzig 1883) „Anzahl einer wohlgeordneten Menge“ genannt habe. Zweien geordneten Mengen kommt dann und nur dann \Sp{ein und derselbe Ordnungstypus} zu, wenn sie zu einander im Verhältnis der \Sp{Äehnlichkeit\Sic{c199}} oder \Sp{Conformität} stehen, welches Verhältnis genau definirt werden wird.

Hier sind die \Sp{Wurzeln} aufgedeckt, aus welchen sich der \Sp{Organismus} der transfiniten \Sp{Typentheorie} oder Theorie der \Sp{Idealzahlen} und im Besondern der transfiniten \Sp{Ordnungszahlen} mit logischer Nothwendigkeit herausentwickelt und den ich, in systematischer Gestalt, bald hoffe publiciren zu können.

In einer Recension, die ich für die „Deutsche Litteraturzeitung“ (v. 16. Mai 1885) zu liefern hatte, habe ich die Bestimmungen über \Sp{Cardinal-} und \Sp{Ordnungszahl} wie folgt formulirt: „Ich nenne Mächtigkeit eines Inbegriffs oder einer Menge von Elementen (wobei letztere gleich- oder ungleichartig, einfach oder zusammengesetzt sein können) denjenigen Allgemeinbegriff, unter welchen alle Mengen, welche der gegebenen Menge aequivalent sind, und nur diese fallen. Zwei Mengen werden hierbei aequivalent genannt, wenn sie sich gegenseitig eindeutig, Element für Element, einander zuordnen lassen. Ein Anderes ist, was ich,\Sic{c200} ‚Anzahl oder Ordnungszahl‘ nenne; ich schreibe sie nur ‚wohlgeordneten Mengen‘ zu, und zwar verstehe ich unter der ‚Anzahl oder Ordnungszahl einer gegebenen wohlgeordneten Menge‘ denjenigen Allgemeinbegriff, unter welchen alle wohlgeordneten Mengen, welche der gegebenen ähnlich sind, und nur diese fallen. ‚Ähnlich‘ nenne ich zwei wohlgeordnete Mengen, wenn sie sich gegenseitig eindeutig und vollständig, unter Wahrung der gegebenen Elementenfolge auf beiden Seiten, auf einander abbilden lassen. Bei \Sp{endlichen} Mengen fallen die beiden Momente ‚Mächtigkeit‘ und ‚Anzahl‘ gewissermaßen zusammen, weil eine endliche Menge in jeder Anordnung ihrer Elemente als ‚wohlgeordnete‘ Menge eine und dieselbe Ordnungszahl hat; dagegen tritt bei unendlichen Mengen der Unterschied von ‚Mächtigkeit‘ und ‚Ordnungszahl‘ aufs stärkste \NFolio{P91a}{85}zu Tage, wie dies in meinem Schriftchen ‚Grundl. e. allgem. Mannigfaltigkeitslehre, Leipzig 1883‘ gezeigt worden ist.“

Die Cardinalzahlen sowohl, wie die Ordnungstypen sind \Sp{einfache} Begriffsbildungen; jede von ihnen ist eine \Sp{wahre Einheit} (μονάς), weil in ihr eine Vielheit und Mannigfaltigkeit von \Sp{Einsen einheitlich} verbunden ist.

Die Elemente der uns gegenüberstehenden Menge \(M\) sind getrennt vorzustellen; in dem intellectualen Abbilde \(\bar{M}\) derselben (siehe Abschn. VIII, Nr. 9 dieses Aufsatzes) welches ich ihren Ordnungstypus nenne, sind dagegen die Einsen zu einem Organismus vereinigt. In gewissem Sinne läßt sich jeder Ordnungstypus als ein compositum aus \Sp{Materie} und \Sp{Form} ansehen; die darin enthaltenen, begrifflich unterschiedenen Einsen liefern die \Sp{Materie}, während die unter diesen bestehende Ordnung das der \Sp{Form} Entsprechende ist.

Sehen wir uns die Definition bei \Name{Euclides} für die endliche Cardinalzahl an, so muß zunächst \Sp{anerkannt} werden, daß er die Zahl, ebenso wie wir es thun, \Sp{ihrem wahren Ursprung gemäß}, auf die \Sp{Menge} bezieht und aus der Zahl nicht etwa ein bloßes „Zeichen“ macht, das \Sp{Einzeldingen} beim subjectiven Zählprozeß beigelegt wird. Es heißt in seinen Elementen, lib. VII: Μονάς ἐστιν, καθ' ἣν ἕκαστον τῶν ὄντων ἓν λέγεται und: Ἀριθμὸς δὲ τὸ ἐκ μονάδων συνκείμενον\Sic{c201} πλῆθος.

Dann scheint es mir aber, daß er die \Sp{Einsen} in der Zahl ebenso getrennt wähnt, wie die Elemente in der discreten Menge, auf welche sie sich bezieht. Wenigstens fehlt in der Euclidischen Definition der ausdrückliche Hinweis auf den \Sp{einheitlichen Character} der Zahl, welcher ihr \Sp{durchaus wesentlich} ist.

Es ist nicht überflüssig, wenn ich hervorhebe, daß der Begriff der Ordnungszahl, wie er vorhin bestimmt worden ist, in dem Falle endlicher Ordnungszahlen durchaus nicht zusammenfällt mit dem, was man gewöhnlich „Ordinalzahlwörter“ (erstes, zweites etc.) nennt; diese sind nichts als Bezeichnungen für den Ordnungsrang der Elemente einer wohlgeordneten Menge und ergeben sich \Sp{ohne Weiteres} durch Anknüpfung an \Sp{unsere Ordnungszahlen}, \NFolio{P91a}{86}indem das \Sp{letzte} Element einer endlichen wohlgeordneten Menge als das \(n\)te in der vorliegenden Reihenfolge bezeichnet wird, wenn \(n\) die derselben wohlgeordneten Menge zukommende Ordnungszahl vorstellt.

Während so von meinem Standpunkte aus die „Ordinalzahlwörter“ als das \Sp{Letzte} und \Sp{Unwesentlichste} in der wissenschaftlichen Theorie der Zahlen sich ergeben, werden sie in zwei kürzlich publicirten Arbeiten zum Ausgangspunkt für die Entwickelung des Zahlbegriffs genommen. Es geschieht dies in den zwei Abhandlungen, welche Herr H. v. \Name{Helmholtz} und Herr L. \Name{Kronecker} in der Sammlung „Philosophische Aufsätze. Eduard Zeller zu seinem fünfzigjährigen Doktor-Jubiläum gewidmet. Leipzig, bei Fues, 1887“ haben drucken lassen\Fn{Beide Autoren nennen „Ordnungszahl“ das, was ich „Ordinalzahlwort“ nenne, während bei mir das Wort „Ordnungszahl“ eine andere Bedeutung hat. Ich würde meine „Ordnungszahl“ mit „numerus ordinarius“, dagegen das „Ordinalzahlwort“ mit „nota ordinalis“ übersetzen. Diese \Sp{notae ordinales} sind es, welche nach den beiden genannten Autoren das Wesen der Zahlen bestimmen sollen.}. Sie vertreten den extremen empiristisch-psychologischen Standpunkt mit einer Härte, die man nicht für möglich halten möchte, wenn sie nicht, in Fleisch und Blut zweimal verkörpert, hier entgegen träte. Es wäre irrtümlich, wollte man glauben, der Gegensatz dieser Auffassungen und der meinigen wäre etwa der von \Sp{Nominalismus} oder \Sp{Conceptualismus} einerseits, zum maßvollen \Sp{aristotelischen Realismus} andererseits, den ich vertrete; vielmehr ist es \Sp{höchst instruktiv}.\Sic{c202} sich zu überzeugen, daß bei diesen beiden Forschern die Zahlen in erster Linie \Sp{Zeichen}, aber nicht etwa Zeichen für Begriffe, die sich auf Mengen beziehen, sondern \Sp{Zeichen für die beim subjektiven Zählprozeß gezählten Dinge} sein sollen. Es versteht sich daher von selbst, daß, meinem Standpunkte gegenüber, der Gedankengang dieser Arbeiten als ein vollendetes \Sp{Hysteron-Proteron} sich darstellt.

In eben solchem Gegensatz stehen sie aber auch zu den, die Zahlen betreffenden Auffassungen, welche wir im griechischen Altertum, \NFolio{P91a}{87}nicht nur bei Philosophen, sondern auch bei Mathematikern finden. Die oben angeführte Definition des \Name{Euclides} ist ein Beleg hierfür und inbezug auf \Name{Platon} und \Name{Aristoteles} bedarf es kaum einer Hervorhebung.

Welche Stellung man nun aber auch zu den Alten einnehmen mag, so dürfte es Jedermann von vornherein unwahrscheinlich vorkommen, daß die Besten unter ihnen sich bei den einfachsten, bestimmtesten und allgemein bekanntesten Dingen von der Wahrheit sehr weit entfernt haben sollten und daß erst im 19. Jahrhundert nach Chr. die richtige Erkenntnis über diesen Gegenstand eingetreten wäre. Und allerdings hat ja auch in der grauen Vorzeit eine \Sp{Secte} bestanden, an welche man durch die Arbeiten der Herren v. \Name{Helmholtz} und \Name{Kronecker} lebhaft erinnert wird; es ist die \Sp{antike Skepsis} und ich verweise dazu, was im Besonderen die Zahlen angeht, auf des \Name{Sextus Empiricus} Pyrrhoniarum Hypotyposeon, Lib. 3, cap. 18. Doch auch aus dem „Jahrhundert der Aufklärung“, welches auf die vornehmen und gelehrten Akademien einen so nachhaltigen, immer noch fortbestehenden Einfluß geübt hat, ist ein vorzüglich gearbeitetes Werk zu verzeichnen, welches sogar von einem Mitgliede der \Sp{Berliner Akademie der Wissenschaften} geschrieben worden ist:

\Name{Louis Bertrand}, Développement nouveau de la partie élémentaire des Mathématiques; Génève\Sic{c203}; aux dépens de l'Auteur; 1778.

Das Titelblatt dieser zweibändigen Schrift zeigt einen Kupferstich; im Vordergrunde ein Schäfer, der seine heimkehrende Herde mustert, im Hintergrunde ein Jäger, dessen Pfeil den ausgedehnten Raum durchfliegt; dazu das Motto: Tu Pastor numeros, extensi tu rationes Pandito Venator.

Gleich das erste Kapitel fängt so an: „Dans les commencemens, les hommes furent chasseurs ou bergers. \Sp{Ces derniers eurent d'abord occassion\Sic{c204} de compter}: il leur importait de ne pas perdre leurs bestiaux; et pour cela il fallait s'assurer le soir si tous étaient revenus du pâturage: celui qui n'en aurait que quatre ou cinq, aurait pu voir d'un \NFolio{P91a}{88}coup d'oeil si tous étaient rentrés; \Sp{mais un coup d'oeil n'aurait pas suffi à celui qui en aurait eu vingt}. Considérant donc ces bestiaux revenant \Sp{les uns après les autres}, il aurait imaginé \Sp{une suite de mots} en pareil nombre, et \Sp{gardant ces mots dans sa mémoire} il les aurait répétées\Sic{c205} le lendemain à mesure que ses bestiaux seraient rentrés; afin d'être sûr, s'ils eussent cessé d'entrer avant qu'il eût achevé ses mots, \Sp{qu'autant qu'il lui restait de mots à prononcer, autant il lui manquait des bestiaux} etc.“

Man sieht, es ist, mutatis mutandis, dasselbe Zahlenprinzip, wie bei den Herren v. \Name{Helmholtz} und \Name{Kronecker}; es handelt sich also hier nicht um etwas Neues, sondern nur, wie so oft, wieder um „alte, verkannte Wahrheit“ (Ben Akiba).

Übrigens tritt auch bei beiden Gelehrten das \Sp{gegnerische Motiv} wider das actuale Unendliche offen zu Tage und da anerkanntermaßen selbst die „\Sp{endlichen}“ Irrationalzahlen ohne \Sp{entschiedene} Heranziehung actual-unendlicher Mengen wissenschaftlich-streng \Sp{nicht} zu begründen sind\Fn{M. vergl. meine „Grundlagen“ pag. 21 und den letzten Abschnitt meiner Abh. in: Bihang till K. Svenska Vet.-Akad\Sic{c206} Handlingar. Bd. 11, No. 19.)\Sic{c207}}, so sind die Bestrebungen bei beiden, namentlich bei Herrn \Name{Kronecker} mit unerbittlicher Folgerichtigkeit und Strenge darauf gerichtet, die seit \Name{Pythagoras} und \Name{Platon} allgemein anerkannten Irrationalzahlen, mit Hilfe, ihm geeignet scheinender, künstlich ausgedachter Subsidiärtheorien durchaus „unnötig“ und überflüssig zu machen\Fn{M. vergl. Kronecker, Crelle J., Bd. 99, pag. 336 und Molk's Abh. in Acta mathematica, Bd. VI.} --- anstatt sie naturgemäß zu erforschen und zu erklären. So sehen wir die in Deutschland, als Reaction gegen den überspannten Kant-Fichte-Hegel-Schelling'schen Idealismus eingetretene, jetzt herrschende und mächtige \Sp{akademisch-positivistische Skepsis} endlich auch bei der \Sp{Arithmetik} angelangt, wo sie, mit der äußersten, für sie selbst vielleicht verhängnisvollsten Consequenz, die letzten, ihr \NFolio{P91a}{89}noch möglichen Folgerungen zu ziehen scheint. Denn was sollte ihr, nach Aufgebot \Sp{solchen} Scharfsinns und \Sp{solcher} Kräfte, zu ihrer Vollendung noch fehlen?

Eine eingehende Würdigung der beiden Arbeiten liegt nicht in meiner Absicht; es läßt sich annehmen, daß, entsprechend der Dignität ihrer Verfasser, auch \Sp{Andere} sie berücksichtigen und prüfen werden. Nur wenige Bemerkungen mögen mir noch erlaubt sein.

Die Arbeit des Herrn Kronecker (Philos. Aufsätze, pag. 263) beschränkt sich auf die Elemente der Zahlentheorie, steht aber in engem Zusammenhang mit seinen früheren, algebraischen und zahlentheoretischen Untersuchungen und kann daher wohl auch nur in diesem Zusammenhang vollständig gewürdigt werden. Einige Andeutungen des Aufsatzes geben der Erwartung Raum, daß die Theorie später in extenso weitergeführt werden soll. Man wird erst dann ein abschließendes Urteil über sein System fällen können, wenn die Beziehung seiner Zahlen zu der Geometrie und Mechanik hergestellt erscheinen wird. So lange dies nicht der Fall ist, wird ein Zweifel an der Brauchbarkeit seiner Theorie Jedermann erlaubt sein. Ich glaube sogar ohne jeden Zweifel vorhersagen zu können, daß es ihm nicht möglich sein wird, mit dem „ideellen Vorrat“ (pag. 266) seiner „Bezeichnungen“ den \Sp{actual unendlichen Punktvorrat} des räumlichen und zeitlichen Continuums „vollständig und auf die einfachste Weise zu beschreiben“ (diese Ausdrucksweise bezieht sich auf G. Kirchhoff, Vorl. üb. math. Phys., 1. Vorl.; Kronecker, Crelle J., Bd. 92, pag. 93) und zwar hängt diese meine Überzeugung damit zusammen, daß ich im Jahre 1873 den Satz bewiesen habe: die Mächtigkeit eines Continuums ist höher, als die Mächtigkeit des Inbegriffs aller endlichen, ganzen Zahlen (M. v. Crelle J., \Go{de-f-C77-258}{Bd. 77, pag. 258} ff.).

In der Einleitung des Kroneckerschen Aufsatzes (Phil. Aufs. pag. 264) kommt ein kleines parodirtes Gedicht von \Name{Schiller} (Archimedes und der Jüngling) zum Abdruck, welches der „ewigen Zahl“ gewidmet ist. Wenn, wie hier und in der v. \Name{Helmholtz}schen Arbeit, die ursprüngliche Bedeutung der Zahlen auf bloße „Zahlzeichen“ herabgedrückt werden soll, so will mir ihr Zusammenhang \NFolio{P91a}{90}mit der „Ewigkeit“ nicht recht einleuchten, weil ich bei diesem Worte stets die unübertroffene Definition des \Name{Boethius} (De consolatione philosophiae, lib. 5, prosa 6) im Sinne habe.

Zum Schluß hebe ich hervor, daß mir der Beweis des Hauptsatzes (pag. 268) in dem Kroneckerschen Gedankengange nicht stringent zu sein scheint; es soll dort gezeigt werden, daß die „Anzahl“ von der beim Zählen befolgten Ordnung unabhängig ist. Wenn man den Beweis genau verfolgt, so findet sich, daß darin, in andrer Form, derselbe Satz vorausgesetzt und gebraucht wird, welcher bewiesen werden soll; es liegt also das Versehen einer petitio principii vor.

Bei dieser Gelegenheit möchte ich mir erlauben, ein andres Versehen zu berichtigen, welches Herr \Name{Kronecker} gegenüber meinem verewigten Freunde und Kollegen \Name{Eduard Heine} begangen hat. Letzterer wird in Crelle J., Bd. 99, pag. 336, Jahrg. 1886 hauptsächlich verantwortlich gemacht für die, von ihm, in der Abhandlung „Elemente der Funktionentheorie“, Crelle J., Bd. 74, Jahrg. 1872)\Sic{c208}, auf Grund des Begriffs der „Fundamentalreihe“ (welchen Herr \Name{Heine} „Zahlenreihe“ nennt) entwickelte Theorie der Irrationalzahlen, obgleich Herr \Name{Heine} in der Einleitung seiner Arbeit ausdrücklich gesagt hat, daß er den Grundgedanken von mir „entlehnt“ habe, und daß er mir für „mündliche Mitteilungen verpflichtet“ sei, welche einen „bedeutenden Einfluß“ auf die Gestaltung seiner Arbeit ausgeübt hätten. Gleichzeitig erschien von mir in Bd. V der „Mathematischen Annalen“, in demselben Jahre 1872, eine Arbeit unter dem Titel: „Über die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen“, darin ich die wesentlichen Punkte meiner Theorie der Irrationalzahlen kurz entwickelt habe; auch bin ich später noch einmal in den „Grundlagen“, pag. 23 auf diesen Gegenstand zurückgekommen. Ich muß also die Verantwortung für die, von Herrn Kronecker so schwer angegriffene Theorie für \Sp{mich} in Anspruch nehmen, indem ich den seligen Herrn \Name{Heine} von der vermeintlichen, seitens des Herrn Kronecker ihm zugeschriebenen Hauptschuld hiermit entlaste.

\NFolio{P91a}{91}Ad III und IV. Von \Sp{theologischer} Seite ist mir eingewendet worden, daß dasjenige, was ich Transfinitum in natura naturata nannte, (M. v. diese Z. \Go{de-f-P88-227}{Bd. 88, pag. 227}) „sich nicht verteidigen ließe und in einem gewissen Sinne“, den ich jedoch dem Begriffe „nicht zu geben schiene“, „den Irrtum des Pantheismus enthalten würde.“ Auf dieses Bedenken antwortete ich mit dem Briefe III, auf welchen hin ich die Gunst eines ausführlichen, an mich gerichteten Schreibens erfuhr, welches ich mir erlaube hier wörtlich, unter Weglassung einiger Epitheta höflich-verbindlichen Charakters, abzudrucken.

Es wurde mir auf den Brief III Folgendes geantwortet:

„Aus Ihrem Aufsatze\Fn{Es ist dies ein Separatabdruck der zweiten Hälfte meines in d. Z. Bd. 88 publicirten Aufsatzes, von den Worten an: „Trotz wesentl. Verschiedenheit etc.“, auf pag. 230.}, „zum Problem des A.-U.“ ersehe ich zu meiner Genugthuung, wie Sie das Absolut Unendliche und das, was Sie das \Sp{Act. Unendliche} im Geschaffenen nennen, sehr wohl unterscheiden. Da sie\Sic{c209} das letztere für ein „\Sp{noch Vermehrbares}“ (natürlich in indefinitum, d. h. ohne je ein nicht mehr Vermehrbares werden zu können) ausdrücklich erklären und dem Absoluten als „wesentlich Unvermehrbaren“ entgegenstellen, was selbstverständlich ebenso von der Möglichkeit und Unmöglichkeit der Verkleinerung oder Abnahme gelten muß; so sind die beiden Begriffe des Absolut-Unendlichen und des Actual-Unendlichen im Geschaffenen oder Transfinitum wesentlich verschieden, so daß man im Vergleiche beider nur das Eine als \Sp{eigentlich Unendliches}, das andere als uneigentlich und aequivoce Unendliches bezeichnen muß. So aufgefaßt liegt, soweit ich bis jetzt sehe, in Ihrem Begriffe des Transfinitum keine Gefahr für religiöse Wahrheiten. Jedoch in einem gehen Sie ganz gewiß irre gegen die unzweifelhafte Wahrheit; dieser Irrtum folgt aber nicht aus Ihrem Begriffe des Transfinitum, sondern aus der mangelhaften Auffassung des Absoluten. In Ihrem werten Schreiben an mich sagen Sie nämlich erstens richtig (vorausgesetzt, daß Ihr Begriff des Transfinitum nicht bloß religiös unverfänglich, sondern auch \Sp{wahr} \NFolio{P91a}{92}ist, worüber ich nicht urteile), ein Beweis geht vom Gottesbegriffe aus und schließt zunächst aus der höchsten Vollkommenheit Gottes Wesens auf die Möglichkeit der Schöpfung eines Transfinitum ordinatum. In der Voraussetzung, daß Ihr Transfinitum \Sp{actuale} in sich keinen Widerspruch enthält, ist Ihr Schluß auf die \Sp{Möglichkeit der Schöpfung} eines Transfinitum aus dem Begriffe von Gottes Allmacht ganz richtig. Allein zu meinem Bedauren\Sic{c210} gehen Sie weiter und schließen ‚aus seiner Allgüte und Herrlichkeit \Sp{auf die Notwendigkeit} einer thatsächlich erfolgten Schöpfung des Transfinitum'. Gerade weil Gott an sich das absolute unendliche Gut und die absolute Herrlichkeit ist, welchem Gute und welcher Herrlichkeit nichts zuwachsen und nichts abgehen kann, ist die \Sp{Notwendigkeit} einer Schöpfung, welche immer diese sein mag, ein Widerspruch, und die \Sp{Freiheit} der Schöpfung eine ebenso notwendige Vollkommenheit Gottes, wie alle seine anderen Vollkommenheiten, oder besser, Gottes unendliche Vollkommenheit ist (nach unseren notwendigen Unterscheidungen) ebenso \Sp{Freiheit}, als Allmacht, Weisheit, Gerechtigkeit etc. Nach Ihrem Schlusse auf die \Sp{Notwendigkeit} einer Schöpfung des Transfinitum, müßten Sie noch viel weiter gehen. Ihr Transfinitum actuale ist ein Vermehrbares; nun wenn Gottes unendliche Güte und Herrlichkeit die Schöpfung des Transfinitum überhaupt mit Notwendigkeit fordert, so folgt, aus ganz demselben Grunde der Unendlichkeit seiner Güte und Herrlichkeit, die Notwendigkeit der Vermehrung bis es nicht mehr vermehrbar wäre, was Ihrem eigenen Begriffe des Transfinitum widerspricht. Mit andern Worten: wer die Notwendigkeit einer Schöpfung aus der Unendlichkeit der Güte und Herrlichkeit Gottes erschließt, der muß behaupten, daß alles Erschaffenbare wirklich von Ewigkeit erschaffen ist; und daß es vor Gottes Auge kein Mögliches giebt, das seine Allmacht ins Dasein rufen könnte. Diese ihre\Sic{c211} unglückliche Meinung von der Notwenwendigkeit\Sic{c212} der Schöpfung wird Ihnen auch in Ihrer Bekämpfung der Pantheisten sehr hinderlich sein und wenigstens die Überzeugungskraft Ihrer Beweise abschwächen. Ich habe mich bei diesem Punkte so lange aufgehalten, weil ich innigst wünsche, daß Ihr \NFolio{P91a}{93}Scharfsinn sich freimachte von einem so verhängnisvollen Irrtum, dem freilich manche Andere, selbst solche, die sich für rechtgläubig halten, verfallen sind.“

Mit Allem, was in diesem Schreiben steht, stimme ich vollkommen überein, wie aus den wenigen Zeilen, welche unter V abgedruckt sind, hervorgeht. Denn da für mich die absolute Freiheit Gottes außer Frage stand, so war die „Notwendigkeit“ an der betreffenden Stelle des Briefes IV meinerseits nicht so verstanden, wie es hier vorausgesetzt und mit Recht bekämpft wird. Macht man sich aber mit dem richtigen Sinn meiner Argumentation genauer vertraut, so scheint, wie ich bei einer späteren Gelegenheit erklären will, der in IV versuchsweise angedeutete apriorische Beweis für die thatsächlich \Sp{erfolgte} Schöpfung einer transfiniten Welt eine weitere Erwägung und Prüfung zu verdienen.

\Head{\SecMark{P91a-h1870}{I}I.\Fn{Dieser Brief ist vor drei Jahren, am 15. Febr. 1884, an Herrn Prof. Dr. \Name{Kurd Laßwitz} in Gotha geschrieben worden. Er giebt im Wesentlichen den Inhalt eines Vortrags wieder, welchen ich im September 1883 in der mathematischen Section der Naturforscherversammlung in Freiburg (Baden) gehalten habe. Infolge dieses Vortrags erhielt ich bald darauf einen Brief von Herrn R. Lipschitz (welchen ich in Bd. 88, p. 225 d. Z. erwähnt habe), worin mich dieser ausgezeichnete Mathematiker auf die Correspondenz (v. 12. Juli 1831) zwischen \Name{Gauß} und \Name{Schumacher} aufmerksam macht, in welcher sich \Name{Gauß} gegen jede Hereinziehung des actualen Unendlichen in die Mathematik ausspricht.}}
Unter \Sp{Mächtigkeit} oder \Sp{Cardinalzahl} einer Menge \(M\) (die aus wohlunterschiedenen, begrifflich getrennten Elementen \(m, m', \ldots\) besteht und insofern bestimmt und abgegrenzt ist) verstehe ich den Allgemeinbegriff oder Gattungsbegriff (universale), welchen man erhält, indem man bei der Menge sowohl von der Beschaffenheit ihrer Elemente, wie auch von allen Beziehungen, welche die Elemente, sei es unter einander, sei es zu anderen Dingen haben, also im Besondern auch von der Ordnung, welche unter den Elementen herrschen mag, abstrahirt und nur auf das reflectirt, was allen Mengen gemeinsam ist, die mit \(M\) \Sp{äquivalent} sind. Ich nenne aber zwei Mengen \(M\) und \(N\) \Sp{äquivalent}, \NFolio{P91a}{94}wenn sie sich gegenseitig eindeutig Element für Element einander zuordnen lassen (M. v. Borchardt's Journal \Go{de-f-C84-242}{Bd. 84 pag. 242}). Daher bediene ich mich auch des kürzeren Ausdrucks \Sp{Valenz} für Mächtigkeit oder Cardinalzahl. Von Mengen gleicher Valenz sage ich sie gehören zu derselben Mächtigkeitsklasse. \Sp{Valenz} einer Menge \(M\) ist also der Allgemeinbegriff unter dem alle Mengen derselben Klasse wie \(M\) stehen.

Eine der wichtigsten Aufgaben der Mengenlehre, welche ich der Hauptsache nach in der Abhandlung „Grundlagen einer allgemeinen Mannigfaltigkeitslehre, Leipzig 1883“ gelöst zu haben glaube, besteht in der Forderung, die verschiedenen Valenzen oder Mächtigkeiten der, in der Gesamtnatur, soweit sie sich unsrer Erkenntnis aufschließt, vorkommenden Mannigfaltigkeiten zu bestimmen; dazu bin ich durch die Ausbildung des allgemeinen \Sp{Anzahlbegriffs wohlgeordneter Mengen} oder, was dasselbe bedeutet, des \Sp{Ordnungszahlbegriffs},\Fn{Der Begriff \Sp{Ordnungszahl} ist ein besonderer Fall des Begriffes \Sp{Ordnungstypus}, welcher sich in derselben Weise auf jede \Sp{einfach} oder \Sp{mehrfach geordnete} Menge bezieht, wie die Ordnungszahl auf eine \Sp{wohlgeordnete} Menge. Herr C. Gutberlet hat, auf meinen Wunsch, hierauf Bezügliches nach einem Manuscript von mir in seinen Aufsatz (d. Z. Bd\Sic{c214} 88, pag. 183) eingefügt.} gelangt.

Die Definition dessen, was ich unter einer \Sp{wohlgeordneten} Menge \(\mathfrak{M}\) verstehe, findet sich in den „Grundlagen“ pag\Sic{c213} 4.

Zwei \Sp{wohlgeordnete} Mengen \(\mathfrak{M}\) und \(\mathfrak{N}\) nenne ich von gleichem \Sp{Typus} oder auch \Sp{einander ähnlich}, wenn sie sich gegenseitig eindeutig \Sp{derart} auf einander beziehen lassen, daß wenn \(m\) und \(m'\) irgend zwei Elemente der ersten, \(n\) und \(n'\) die entsprechenden Elemente der anderen sind, \Sp{alsdann} immer das Rangverhältnis von \(m'\) zu \(m\) dasselbe ist wie das Rangverhältnis von \(n'\) zu \(n\). Ich sage auch von zwei solchen \Sp{wohlgeordneten} Mengen \(\mathfrak{M}\) und \(\mathfrak{N}\), daß sie \Sp{auf einander abzählbar} sind.

So sind beispielsweise die wohlgeordneten Mengen:
\[(a, a', a'') \text{ und } (b, b', b'')\]
ebenso aber auch die wohlgeordneten Mengen:
\NFolio{P91a}{95}\[(a, a', a'' \ldots a^{(\nu)} \ldots) \text{ und } (b, b', b'' \ldots b,^{(\nu)} \ldots)\text{\Sic{c216}}\]
und auch
\[(a, a', a'' \ldots a,^{(\nu)} \ldots c, c', c'') \text{ und } (b, b', b'' \ldots b^{(\nu)} \ldots d, d', d'')\text{\Sic{c217}}\]
von gleichem Typus oder, was dasselbe heißt, auf einander abzählbar.

Unter \Sp{Anzahl} oder \Sp{Ordnungszahl} einer wohlgeordneten Menge \(\mathfrak{M}\) verstehe ich den \Sp{Allgemeinbegriff}, (Gattungsbegriff, universale) welchen man erhält, indem man bei der wohlgeordneten Menge \(\mathfrak{M}\) von der Beschaffenheit uud\Sic{c215} Bezeichnung ihrer Elemente abstrahirt und nur auf die Rangordnung reflectirt, durch welche die Elemente in Beziehung zu einander stehen; die \Sp{Anzahl} oder \Sp{Ordnungszahl} von \(\mathfrak{M}\) ist also sämtlichen wohlgeordneten Mengen \Sp{desselben Typus} gemeinsam, gewissermaßen dasjenige, was ihnen allen immanent ist. Hier tritt uns die Aufgabe entgegen, die in der Natur vorkommenden Ordnungszahlen oder Anzahlen wohlgeordneter Mengen zu bestimmen und sachgemäß mit Hilfe geeigneter Zeichen zu unterscheiden. Dazu führen folgende Definitionen und Sätze:

Seien \(\mathfrak{M}\) und \(\mathfrak{N}\) irgend zwei \Sp{wohlgeordnete Mengen}, \(\alpha\) und \(\beta\) die zu ihnen gehörigen Ordnungszahlen; es ist immer
\[\mathfrak{M} \text{ vereinigt mit darauf folgendem } \mathfrak{N}\]
wieder eine \Sp{wohlgeordnete Menge von bestimmtem} Typus, die zugehörige Ordnungszahl sei \(\gamma\). Wir definiren \(\gamma\) als die Summe von \(\alpha\) und \(\beta\), \(\gamma = \alpha + \beta\), und nennen \(\alpha\) den Augend, \(\beta\) den Addend dieser Summe. Sind \(\alpha\) und \(\beta\) irgend zwei verschiedene, d. h. verschiedenen Typen entsprechende Ordnungszahlen, so kann bewiesen werden, daß \Sp{entweder} die Gleichung \(\beta = \alpha + \xi\), oder die Gleichung \(\alpha = \beta + \xi\) nach \(\xi\) (d. h. nach dem \Sp{Addenden}) und zwar nur auf eine Weise auflösbar ist; im ersten Falle nennen wir \(\alpha\) kleiner als \(\beta\), im zweiten \(\alpha\) größer als \(\beta\); \(\xi\) wird die Differenz beider Zahlen genannt; im ersteren Falle ist \(\xi = \beta - \alpha\), im zweiten \(\xi = \alpha - \beta\).

Man beweist leicht, daß wenn \(\alpha < \beta\), \(\beta < \gamma\) alsdann auch \(\alpha < \gamma\). Ferner zeigt man, daß immer das Associationsgesetz besteht:
\[(\alpha + \beta) + \gamma = \alpha + (\beta + \gamma)\]

\NFolio{P91a}{96}Ähnlich wird das Produkt zweier Ordnungszahlen definirt, wobei aber zwischen \Sp{Multiplikator} und \Sp{Multiplikandus} wohl zu unterscheiden ist, denn im Allgemeinen ist \(\alpha \cdot \beta\) von \(\beta \cdot \alpha\) verschieden. Dagegen beweist man auch hier, ich möchte fast sagen, mit einem Blick, daß:
\[(\alpha \cdot \beta) \cdot \gamma = \alpha . (\beta \cdot \gamma) \text{ (Associations-Gesetz.)}\]
sowie auch, daß:
\[\alpha . (\beta + \gamma) = \alpha\beta + \alpha\gamma \text{ (Distributions-Gesetz mit } \alpha \text{ als Multiplicandus.)}\]

Ich habe in den „Grundlagen“ den Multiplikator \Sp{links}, den Multiplikandus \Sp{rechts} geschrieben; es hat sich mir aber gezeigt, daß der entgegengesetzte Gebrauch, den \Sp{Multiplikandus links zuerst} und \Sp{dann rechts den Multiplikator} zu schreiben, für die weitere Entwickelung der transfiniten Ordnungszahlenlehre der zweckmäßigere, ja fast unentbehrliche ist; aus diesem Grunde kehre ich also die betreffende Schreibweise der „Grundlagen“, soweit sie sich auf \Sp{Produkte} bezieht, von jetzt ab \Sp{immer um}. Von der Wichtigkeit dieser Änderung überzeugt man sich, sobald man transfinite Ordnungszahlen der Form \(\alpha^{\beta}\) in Betracht zieht, für welche nach \Sp{dieser} Schreibweise das allgemeine Gesetz gilt: \(\alpha^{\beta} \cdot \alpha^{\gamma} = \alpha^{\beta + \gamma}\). Dieses selbe Gesetz würde aber nach dem Schreibmodus der „Grundlagen“ die abstoßende Form annehmen:
\[\alpha^{\beta} \cdot \alpha^{\gamma} = \alpha^{\gamma + \beta}.\]

Ich hebe noch folgendes hervor: wenn in einer wohlgeordneten Menge \(\mathfrak{M}\) irgend zwei Elemente \(m\) und \(m'\) ihre Plätze in der gesamten Rangordnung wechseln, so wird dadurch der Typus nicht verändert, also auch nicht die Anzahl oder Ordnungszahl. Daraus folgt, daß \Sp{solche Umformungen} einer wohlgeordneten Menge die \Sp{Anzahl} derselben ungeändert lassen, welche sich auf eine endliche oder unendliche Folge von \Sp{Transpositionen} von je zwei Elementen zurückführen lassen. Da nun bei einer \Sp{endlichen} Menge, wenn der Inbegriff ihrer Elemente derselbe bleibt, \Sp{jede} Umformung sich auf eine Folge von Transpositionen zurückführen läßt, so liegt hierin der Grund, \NFolio{P91a}{97}warum bei \Sp{endlichen} Mengen Ordnungszahl und Cardinalzahl gewissermaßen zusammenfallen, indem hier Mengen derselben Valenz in jeder Form, als wohlgeordnete Mengen gedacht, immer eine und dieselbe Ordnungszahl haben. Bei unendlichen Mengen tritt jedoch der Unterschied von \Sp{Cardinalzahl} und \Sp{Ordnungszahl} auf das \Sp{Entschiedenste} alsbald hervor. Ebenso hängen mit jenem Umstande bei \Sp{endlichen} Mengen die Commutationsgesetze der Addition und Multiplikation zusammen, indem daraus sehr leicht bewiesen wird, daß, wenn \(\mu\) und \(\nu\) zwei endliche Ordnungszahlen sind, alsdann stets: \(\mu + \nu = \nu + \mu\) und \(\mu \cdot \nu = \nu \cdot \mu\).

Für die kleinste transfinite Ordnungszahl, es ist diejenige welche den wohlgeordneten Mengen vom Typus:
\[(a, a' a'' \ldots, a^{(\nu)}, \ldots)\text{\Sic{c218}}\]
entspricht, muß ein neues Zeichen genommen werden, ich habe dazu den letzten Buchstaben des griechischen Alphabets \(\omega\) gewählt.

Unter Ordnungszahlen der \Sp{zweiten} Zahlenklasse verstehe ich diejenigen Zahlen, welche zu wohlgeordneten Mengen von der Mächtigkeit der \Sp{ersten} Zahlenklasse \(1, 2, 3 \ldots \nu \ldots\) gehören; dieser Inbegriff der\Sic{c219} Ordnungszahlen konstituirt eine \Sp{neue} Valenz und zwar die auf die vorhergehende Valenz \Sp{nächstfolgende}, wie ich streng gezeigt habe (Grundlagen p. 35--38). Und derselbe Gedankengang führt uns zu höheren Zahlenklassen und zu den ihnen zukommenden höheren Valenzen. --- Das ist eine wunderbare, ins Große gehende Harmonie, deren genaue Durchführung das Thema der transfiniten Zahlenlehre ist.

Ich glaubte dies Alles, in der gedrängten Kürze freilich, vorausschicken zu müssen, um auf einige Bemerkungen, die ich in Ihrem Schreiben finde, eingehen zu können. Zunächst mache ich auf die \Sp{Allgemeinheit}, \Sp{Schärfe} und \Sp{Bestimmtheit} meiner Zahldefinitionen aufmerksam; sie sind \Sp{gleichlautend}, gleichviel ob sie auf \Sp{endliche} oder auf \Sp{unendliche} Mengen bezogen werden. Jede transfinite Zahl der zweiten Zahlenklasse z. B. hat ihrer Definition nach \Sp{dieselbe Bestimmtheit, dieselbe Vollendung in sich wie jede endliche Zahl}.

\NFolio{P91a}{98}Der Begriff \(\omega\) beispielsweise enthält \Sp{nichts Schwankendes}, nichts \Sp{Unbestimmtes}, \Sp{nichts veränderliches}, \Sp{nichts potenzielles}, er ist kein ἄπειρον, sondern ein ἀφωρισμένον und das Gleiche gilt von allen andern transfiniten Zahlen. Er bildet ebenso wie jede endliche Zahl z. B. 7 oder 3 einen \Sp{Gegensatz} zu den unbestimmten Zeichen \(x\), \(a\), \(b\) der Buchstabenrechnung, mit welchen \Sp{Sie} unzutreffenderweise die transfiniten Zahlen in Ihrem Schreiben vergleichen. Sie weichen hierbei von dem Sinn, welchen die transfiniten Zahlen bei mir haben, ebenso ab, wie es Herr \Name{Wundt} in der Auffassung gethan hat, welche sich über diesen Gegenstand in seiner Methodenlehre, Logik. Bd. II, pag. 126--129 findet. \Name{Wundt's} Auseinandersetzung zeigt, daß er sich des fundamentalen Unterschieds von Uneigentlichunendlichem \(=\) veränderlichem Endlichem \(=\) synkategorematice infinitum (ἄπειρον) einerseits und Eigentlichunendlichem \(=\) Transfinitum \(=\) Vollendetunendlichem \(=\) \Sp{Unendlichseiendem} \(=\) kategorematice infinitum (ἀφωρισμένον) andrerseits nicht klar und deutlich bewußt ist; sonst würde er nicht \Sp{jenes} ebensowohl, wie \Sp{dieses} als \Sp{Grenze} bezeichnen; Grenze ist immer an sich etwas \Sp{festes}, \Sp{unveränderliches}, daher kann von den beiden Unendlichkeitsbegriffen nur das \Sp{Transfinitum} als \Sp{seiend} und unter Umständen und in gewissem Sinne auch als \Sp{feste Grenze} gedacht werden. Daher irrt \Name{Wundt} auch darin, wenn er glaubt, das Transfinitum habe keine physikalische Bedeutung, wohl aber das potenziale Unendliche; streng genommen ist das \Sp{Gegenteil} hiervon richtig, weil das potenziale Unendliche nur Hilfs- und Beziehungsbegriff ist und stets auf ein zu Grunde liegendes \Sp{transfinitum} hinweist, ohne welches es weder sein noch gedacht werden kann. Der Unterschied von Uneigentlichunendlichem und Eigentlichunendlichem ist von den Philosophen sehr frühe, d. h. schon von den alten Griechen erkannt worden, freilich nicht überall mit gleicher Klarheit; ebenso findet man ihn bei den Neueren, mit Ausnahme vielleicht von Kant, Herbart und den Materialisten, Empiristen, Positivisten etc. deutlich ausgesprochen. Doch verdient hierbei \Name{Hegel} nicht, wie Wundt zu meinen scheint, eine besondere Erwähnung, \NFolio{P91a}{99}zumal bei Hegel Alles widerspruchsvoll, dunkel und confuse ist, ja sogar der \Sp{Widerspruch}, als hervortretendes Element seiner Philosophie von ihm selbst zum charakteristischen Eigentum seiner Denkweise erhoben worden ist, um welches ich wenigstens ihn \Sp{nicht} beneide. Dazu kommt, daß, was \Name{Hegel} etwa Zutreffendes über den hier erörterten Unterschied gesagt haben mag, wie so manches andere bei ihm, dem \Name{Spinoza} entlehnt ist. Bei allen Philosophen fehlt jedoch das \Sp{Princip des Unterschiedes} im Transfinitum, welches zu verschiedenen transfiniten Zahlen und zu verschiedenen Mächtigkeiten führt. Die meisten verwechseln sogar das Transfinitum mit dem \Sp{unterschiedslosen höchsten Einen}, mit dem Absoluten, dem absoluten Maximum, welches natürlich keiner Determination zugänglich und daher der Mathematik nicht unterworfen ist.

Ganz unzutreffend ist in der Wundt'schen Kritik auch die Zusammenstellung der neueren sogen. „metamathematischen“ Speculationen mit meinen Arbeiten, sie haben nicht die geringste Ähnlichkeit und keine eigentliche Berührung, auch darf das Transfinitum \Sp{nicht} als „transscendent“ (d. h. doch wohl die menschlichen Verstandeskräfte übersteigend) bezeichnet werden.

In der Ballauf'schen Recension\Fn{Zeitschrift f. exacte Philosophie Bd. 12 p. 375.}, die namentlich in den Noten der Redaction das Maximum des Unzutreffenden erreicht, ist \Sp{nicht einmal} die letzte, \Sp{witzig sein sollende} Wendung am Schlusse richtig, sondern beruht auf einem offenbaren Irrtum. Wenn wir eine, von \(A\) anfangende unendliche Grade \(AO\) haben und wir setzen an ihren Anfang \(A\) die endliche Strecke \(BA\), so erhalten wir wieder eine unendliche von \(B\) ausgehende Grade \(BO\), in welcher das hinzukommende gerade Stück nicht die geringste Änderung in Bezug auf die „Größe“ hervorgebracht hat, was daraus erkannt wird, daß man die neue Grade zur völligen Congruenz mit der alten bringen kann; der Gewinn, den sie durch das hinzugekommene Stück \(BA\) erhalten hat, ist zwar real vorhanden und unbestreitbar, \Sp{verschwindet} aber völlig wenn man blos auf das den \NFolio{P91a}{100}beiden Linien \(AO\) und \(BO\) anhaftende \Sp{Accidens} der Größe achtet. Wer hier wie überhaupt bei actual unendlichen Quantitäten einen Verstoß gegen das Widerspruchsprincip findet, irrt durchaus, indem er den abstractiven Character der „Größe“ aus dem Auge verliert und sie fälschlich mit der substanziellen Entität des vorliegenden Quantums identificirt\Fn{Auf diesen Irrtum gründen viele ihre sogenannten Beweise für die Unmöglichkeit actual unendlicher Quantitäten oder Zahlen; man vergleiche beispielsweise: Ch. \Name{Renouvier}, Esquisse d'une classification systematique\Sic{c221} des doctrines philosophiques t. I. p. 100. Paris 1885. Salv. \Name{Tongiorgi}. Inst. philos. ed. X, t. II. ontol. § 350; \(3^{\text{o}}\). T. \Name{Pesch}. Inst. phil\Sic{c222} nat. § 412; \(1^{\text{o}}\), \(2^{\text{o}}\), \(3^{\text{o}}\), \(4^{\text{o}}\).}. In ein ähnliches Versehen scheint aber auch Wundt pag. 128 geraten zu sein. Es bedarf also keiner weiteren Rechtfertigung, daß ich in den „Grundlagen“ gleich im Anfang zwei toto genere von einander verschiedene Begriffe unterscheide, welche ich das Uneigentlichunendliche und das Eigentlichunendliche nenne; sie müssen als in \Sp{keiner} Weise vereinbar oder verwandt angesehen werden. Die so oft zu allen Zeiten zugelassene Vereinigung oder Vermengung dieser beiden völlig disparaten Begriffe enthält meiner festen Überzeugung nach die Ursache unzähliger Irrtümer; im Besonderen sehe ich aber hier den Grund, warum man nicht schon früher die \Sp{transfiniten Zahlen entdeckt hat}.

Um diese Verwechselung von vornherein auszuschließen, bezeichne ich die kleinste transfinite Zahl mit einem, von dem gewöhnlichen, dem Sinne des Uneigentlichunendlichen entsprechenden Zeichen \(\infty\), verschiedenen Zeichen, nämlich mit \(\omega\).

Allerdings kann \(\omega\) gewissermaßen als die Grenze angesehen werden, welcher die veränderliche endliche ganze Zahl \(\nu\) zustrebt, doch nur in dem Sinne, daß \(\omega\) die \Sp{kleinste} transfinite Ordnungs-Zahl d. h. die kleinste \Sp{festbestimmte} Zahl ist, welche größer ist, als \Sp{alle} endlichen Zahlen \(\nu\); ganz ebenso wie \(\sqrt{2}\) die Grenze von gewissen veränderlichen, wachsenden, rationalen Zahlen ist, nur daß hier noch dies hinzukommt, daß die Differenz von \(\sqrt{2}\) und diesen Nährungsbrüchen\Sic{c220} beliebig klein wird, wogegen \(\omega - \nu\) immer gleich \(\omega\) ist; dieser Unterschied ändert aber \Sp{nichts} daran, daß \(\omega\) \NFolio{P91a}{101}als ebenso bestimmt und vollendet anzusehn ist, wie \(\sqrt{2}\), und ändert auch nichts daran, daß \(\omega\) ebensowenig Spuren der ihm zustrebenden Zahlen \(\nu\) an sich hat, wie \(\sqrt{2}\) irgend etwas von den rationalen Näherungsbrüchen.

Die transfiniten Zahlen sind in gewissem Sinne selbst \Sp{neue Irrationalitäten} und in der That ist die in meinen Augen beste Methode die \Sp{endlichen} Irrationalzahlen zu definiren, ganz ähnlich, ja ich möchte sogar sagen im Princip dieselbe, wie meine oben beschriebene Methode der Einführung transfiniter Zahlen. Man kann unbedingt sagen: die transfiniten Zahlen \Sp{stehen oder fallen} mit den endlichen Irrationalzahlen; sie gleichen einander ihrem innersten Wesen nach; denn jene, wie diese, sind bestimmt abgegrenzte Gestaltungen oder Modificationen (ἀφωρισμένα)\Fn{M. v. Conimbricenses Phys. Lib. III, cap. 8, quaest. 1, art. 1.} des actualen Unendlichen.

\Head{\SecMark{P91a-h1891}{II}II.\Fn{Dieses Schreiben ist an Herrn Prof. Gutberlet in Fulda gerichtet worden und trägt das Datum v. 24. Januar 1886.}}
So wenig es meinen Neigungen entspricht, Anderer Ansichten zu kritisiren, habe ich doch, in Anbetracht der Wichtigkeit des Gegenstandes und auf Ihren ausdrücklichen, wiederholt kundgegebenen Wunsch hin, mir die, in Ihrem Aufsatze\Fn{Zeitschr. für Philos. u. philos. Kritik von Fichte u. Ulrici. 88. Bd., S. 199.} „Das Problem des Unendlichen“ angegebenen Gründe gegen das „Infinitum actuale existens seu in concreto“, welche Ihrer Meinung nach nicht gleichermaßen gegen das „Inf. act. possibile“ anwendbar wären, genau angesehen und gefunden, daß auch hier wieder, wie in allen dasselbe Ziel verfolgenden Beweisen, ein versteckter Zirkelschluß zu Grunde liegt. In meinem Briefe an Herrn G. Eneström habe ich gesagt, daß alle sogen. Beweise gegen die act. unendl. Zahlen auf einem πρῶτον ψεῦδος beruhen, über das man sich nicht volle Rechenschaft giebt, welches aber, in jedem mir vorliegenden Falle nachzuweisen, ich mich anheischig mache; es besteht darin, daß man von vornherein der act\Sic{c223} unendl. Größe \NFolio{P91a}{102}sämtliche Eigenschaften der endlichen Größe zumutet, woraus leicht ein Widerspruch mit ihrem Nichtendlichsein gefolgert wird. Damit glaubt man dann einen Beweis für ihre Unmöglichkeit fertig zu haben, während man sich doch in Wahrheit nur im Zirkel bewegt hat. Ganz die nämliche Überzeugung habe ich in Bezug auf alle Beweisversuche, durch welche das A.-U. in concreto seu in natura creata bestritten werden soll; nur daß sich hier noch andere, weit gewichtigere Gründe hinzufügen lassen, die aus der absoluten Omnipotenz Gottes fließen und denen gegenüber jede Negation der Möglichkeit eines „Transfinitum seu Infinitum actuale creatum“ wie eine Verletzung jenes Attributes der Gottheit erscheint. Ich will jedoch das letztere Argument heute nicht weiter ausführen, weil es genügen wird, an Ihrem Beweise dasjenige hervorzuheben, was, entsprechend meiner vorhin ausgesprochenen Überzeugung und meiner unmaßgeblichen Meinung nach, daran unrichtig ist.

Ihre Überlegung lautet wörtlich wie folgt: „An dieser Stelle glaube ich aber den Nachweis führen zu sollen, daß eine act. unendl. Größe nicht existiren kann. Wenn eine unendl. Linie, ein unendlich langer Draht existirte, so könnte man an der Stelle, wo er mich streift, ein endliches Stück herausschneiden und sodann die beiden übrig bleibenden Stücke zusammenziehen und wieder miteinander verbinden. Nun ist aber keines der beiden Stücke mehr unendlich; denn beide sind aus der Unendlichkeit herausgerückt, beiden fehlt gerade so viel von der Unendlichkeit, als sie durch die Annäherung nach der Mitte hin verschoben worden sind. Beide sind also nach der Seite der Unendlichkeit hin begrenzt und ebenso begrenzt nach der Mitte. Eine Linie mag nun allerdings nach der einen Seite begrenzt und doch nach der andern unendlich sein, ist sie aber nach beiden Seiten begrenzt, dann ist sie ganz gewiß endlich. Sind aber die beiden Stücke endlich, dann auch die ganze Linie, und wenn sie jetzt, nach der Wegnahme eines endlichen Zwischenstückes, als endlich sich herausstellt, so war sie es auch mit diesem endlichen Zwischenstück, denn zwei Endliche machen kein Unendliches“.

In dieser Argumentation erkenne ich den Fehler, daß die Eigenschaften einer endlichen starren Linie ohne Weiteres auf eine \NFolio{P91a}{103}unendl. starre Linie übertragen werden, deren Eigenschaften von der Natur des Unendlichen abhängen. 

Wenn Sie eine endliche Gerade \(AB\) in ihrer Richtung so verrücken, daß ihr Anfangspunkt \(A\) um das Stück \(AA'=1\) nach \(A'\) geschoben wird, so ist dies nur so möglich, daß \Sp{jeder andre ihrer Punkte}, z. B. \(M\) nach \(M'\) um ein gleiches Stück \(MM'=1\) und \Sp{im Besonderen auch der Endpunkt \(B\)} um das Stück \(BB'=1\) nach \(B'\) verrückt wird.

\Drawing{P91a_103}
Denken wir uns aber statt der endlichen Linie \(AB\) in derselben Richtung und mit demselben Anfangspunkte eine act. unendliche Linie \(AO\), die ihren Zielpunkt \(O\) im Unendlichen hat, so gilt zwar auch, daß jeder im Endlichen liegende Punkt \(M\) um \(MM'=1\) nach \(M'\) gerückt wird, falls \(A\) nach \(A'\) kommt, \Sp{wer sagt Ihnen aber, daß hier auch das Gleiche gilt vom unendlich fernen Zielpunkt \(O\)?}

Ganz im Gegenteil führt letztere Annahme, wie Sie selbst gezeigt haben, zu einem Widerspruch; dieser Widerspruch berechtigt aber nicht, wie Sie annehmen, zur Leugnung der Möglichkeit der Existenz einer actual unendl. Geraden \(AO\), sondern er führt zu der nichts Widersprechendes involvirenden Eigenschaft der act. unendl. Geraden \(AO\), daß, während \Sp{alle anderen} Punkte \(M\), \(A\), \(B\) der Geraden \(AO\) um ein gleiches Stück \(MM'=AA'=BB'=1\) nach links gezogen werden, \Sp{allein der unendlich ferne Punkt \(O\) fest an seinem Platze bleibt}, d. h. auf diesem Wege aus der unendlichen Entfernung gar nicht ins Endliche gebracht werden kann, \Sp{auch dann nicht}, wenn Sie zur Hypothese einer unendlichen Zugkraft greifen wollen.

Da die gedachte act. unendl. Gerade \(AO\), ihrer Größe nach, der von mir mit \(\omega\) bezeichneten \Sp{kleinsten} transfiniten Ordnungszahl entspricht, so läßt sich das soeben Behauptete auch in der bekannten, nicht den geringsten Widerspruch involvirenden Gleichung \(1+\omega=\omega\) wiederfinden, wo auf der linken Seite \(1=A'A\) die Bedeutung des \Sp{Augendus}, \(\omega=AO\) die des \NFolio{P91a}{104}\Sp{Addendus} hat. Dagegen ist allerdings \(\omega+1\), wo \(\omega\) als \Sp{Augendus}, \(1\) als \Sp{Addendus} figuriren, wie aus den Principien meiner „Grundlagen“ geschlossen wird, eine von \(\omega\) \Sp{verschiedene} transfinite Zahl, nämlich die auf die kleinste \(\omega\) \Sp{nächstfolgende ganze transfinite} Orduungszahl\Sic{c224}; letzteres hat aber auf Ihr Exempel keine Anwendung, da bei Ihnen der \Sp{Augendus} eine endliche und im Endlichen liegende Größe \(A'A=1\), der Addendus \(AO=\omega\) eine act. unendliche ist.

Da ich denselben Gegenstand von anderen Gesichtspunkten aus in einem dieser Tage von mir geschriebenen Briefe besprochen habe, so möchte ich Ihnen beifolgende Abschrift eines Auszuges\Fn{Siehe unten III.} davon verehren, mit dem Wunsche, daß Sie mir sowohl über das Vorliegende, wie auch über das in dem soeben erwähnten Briefe Gesagte Ihre Meinung gefälligst schreiben mögen.\Fn{Inbetreff vorstehender Ausführung läßt sich, wie es scheint, Folgendes bemerken. Eben weil die zu verrückende Linie als \Sp{starr} vorausgesetzt ist, so muß mit Verschiebung von \(A\) nach \(A'\) \Sp{jeder} Punkt der Linie um ebensoviel verschoben werden, und somit auch der unendlich ferne Endpunkt \(O\). Die Unendlichkeit könnte nur dann eine Unmöglichkeit des Verschiebens bedingen, wenn die ziehende Kraft wohl zur Verschiebung eines endlichen, nicht aber eines unendlichen Drahtes ausreichte. Aber darum können wir eine unendliche Zugkraft voraussetzen.\NPar Nun kann man allerdings dagegen einwenden, daß wegen der \Sp{metaphysischen} Unmöglichkeit, eine unendliche Linie in die Endlichkeit hereinzuziehen, die Ausführung trotz der Erfüllung aller \Sp{physischen} Bedingungen, selbst unter Voraussetzung eines unendlich starken Einflusses, doch nicht möglich wird. Wir befinden uns hier in demselben Falle, den Suarez bei der Annahme einer ewigen (unveränderlichen) Welt voraussetzt. Feuer, so meint er, in Ewigkeit an Werg angelegt, würde dieses trotz seiner großen Verbrennbarkeit, nicht entzünden können. Denn der Verbrennungsprozeß von einigen Minuten müßte ein Stück von der Ewigkeit abschneiden und so dieselbe endlich machen. \NPar Ich glaube aber kaum, daß Jemand sich dazu verstehen wird, zu denken, daß das Feuer das Werg ewig unversehrt lasse. Darum muß eben die Annahme einer ewigen mit Veränderungen verbundenen Welt als unstatthaft bezeichnet werden. Ähnliches scheint auch von dem unendlichen Draht zu gelten. (Anm. des Herrn Prof. Gutberlet.)}

Es war meine Absicht, diesem heutigen Schreiben noch einige andere Erinnerungen und Bedenken sowohl mit Bezug auf die in Ihrem Aufsatz vorkommenden Schlüsse, wie auch über Verschiedenes in Ihrer Schrift: „Das Unendliche mathem. und metaph. betrachtet“ beizufügen; doch halten mich andere Obliegenheiten davon ab, so daß ich mir diese Aufgabe für das nächste Mal zurücklege \ldots

\NFolio{P91a}{105}\Head{\SecMark{P91a-h1902}{III}III.\Fn{Die folgenden zwei Briefe (III und IV) v. 22. und 29. Januar 1886 waren an einen großen Theologen gerichtet; derselbe ist, wie ich mit Schmerz erwähne, am 11. December 1886 in die Ewigkeit abgerufen.}}
Die Zeilen, welche Ew. \ldots am 25. Dezember 1885 an mich zu richten die Güte hatten, enthalten einige Zweifel in Bezug auf die philosophische Grundlage meiner, Ihnen zur Prüfung übersandten Arbeiten; vermutlich sind es gewisse von mir gebrauchte Worte, deren Bedeutung ich nicht genauer erklärt habe, welche meine Meinung nicht ganz bestimmt erscheinen lassen, und ich möchte mir daher erlauben, mich in Kürze genauer auszusprechen.

Die in meinem kleinen Aufsatze: „Über die verschiedenen Standpunkte inbezug auf das actuale Unendliche“ vorkommenden Ausdrücke „Natura naturans“ und „Natura naturata“ gebrauche ich in derselben Bedeutung, welche ihnen die Thomisten gegeben haben, so daß der \Sp{erstere} Ausdruck Gott als den, außerhalb der aus Nichts von ihm geschaffenen Substanzen stehenden Schöpfer und Erhalter derselben, der letztere aber die durch ihn geschaffene Welt bezeichnet. Dementsprechend unterscheide ich ein „Infinitum aeternum increatum sive Absolutum“, das sich auf Gott und seine Attribute bezieht, und ein „Infinitum creatum sive Transfinitum“, das überall dort ausgesagt wird, wo in der Natura creata ein actual Unendliches constatirt werden muß, wie beispielsweise in Beziehung auf die, meiner festen Überzeugung nach, actual unendliche Zahl der geschaffenen Einzelwesen, sowohl im Weltall, wie auch schon auf unserer Erde und, aller Wahrscheinlichkeit nach, selbst in jedem noch so kleinen, ausgedehnten Theil des Raumes, worin ich mit \Name{Leibnitz} ganz übereinstimme (Epistola ad Foucher, t. 2 operum ed. Dutens, p. I pag. 243).

\NFolio{P91a}{106}Obwohl ich weiß, daß die Lehre vom „Infinitum creatum“, zwar nicht von allen, doch von den meisten Kirchenlehrern bekämpft wird und im Besonderen auch vom großen S. Thomas Aquinatus in seiner S. theol. p. 1. q\Sic{c225} 7. a. 4 gewisse Meinungen dagegen angeführt werden, so sind doch die Gründe, welche in dieser Frage im Verlauf zwanzigjähriger Forschung, ich kann sagen wider Willen, weil im Gegensatz zu von mir stets hochgehaltener Tradition, von Innen her sich mir aufgedrängt und mich gewissermaßen gefangen genommen haben, stärker als Alles, was ich bisher dagegen gesagt fand, obgleich ich es in weitem Umfange geprüft habe. Auch glaube ich, daß die Worte der heil. Schrift, wie z. B. Sap. c. 11. v. 21: „Omnia in pondere, numero et mensura disposuisti.“, in denen ein Widerspruch gegen die actual unendlichen Zahlen vermutet wurde, diesen Sinn nicht haben; denn, gesetzt den Fall, es gäbe, wie ich bewiesen zu haben glaube, actual unendliche „Mächtigkeiten“, d. h. Cardinalzahlen und actual unendliche „Anzahlen wohlgeordneter Mengen“ d. h. Ordnungszahlen (welche zwei Begriffe, wie ich gefunden habe, bei actual unendlichen Mengen außerordentlich verschieden sind, während bei endlichen Mengen ihr Unterschied kaum bemerkbar ist), so würden ganz sicherlich auch diese transfiniten Zahlen in jenem heiligen Ausspruche mitgemeint sein und es darf daher, meines Erachtens, derselbe nicht als Argument gegen die actual unendlichen Zahlen genommen werden, wenn ein Cirkelschluß vermieden werden soll.

Daß aber ein „Infinitum creatum“ als existent angenommen werden muß, läßt sich mehrfach beweisen. Um Ew. \ldots nicht zu lange aufzuhalten, möchte ich mich in dieser Sache auf zwei kurze Andeutungen beschränken.

Ein Beweis geht vom Gottesbegriff aus und schließt zunächst aus der höchsten Vollkommenheit Gottes Wesens auf die Möglichkeit der Schöpfung eines Transfinitum ordinatum, sodann aus seiner Allgüte und Herrlichkeit auf die Notwendigkeit der thatsächlich erfolgten Schöpfung eines Transfinitum. Ein anderer Beweis zeigt a posteriori, daß die Annahme eines Transfinitum in natura naturata eine bessere, weil vollkommnere Erklärung der Phänomene, \NFolio{P91a}{107}im Besondern der Organismen und der psychischen Erscheinungen ermöglicht, als die entgegengesetzte Hypothese. \ldots

\ShortRule
\Head{\SecMark{P91a-h1909}{IV}IV.}
\ldots Ew. \ldots sage ich meinen herzlichsten Dank für die Ausführungen des gütigen Schreibens vom 26. Januar 1886, denen ich mit voller Überzeugung zustimme; denn in der kurzen Andeutung meines Briefes vom 22. ds. war es an der betreffenden Stelle nicht meine Meinung, von einer objektiven, metaphysischen Notwendigkeit zum Schöpfungsakt, welcher Gott, der \Sp{absolut Freie} unterworfen gewesen wäre, zu sprechen, sondern ich wollte nur auf eine gewisse subjektive Notwendigkeit \Sp{für uns} hinweisen, aus Gottes Allgüte und Herrlichkeit auf die thatsächlich \Sp{erfolgte} (\Sp{nicht} a parte Dei \Sp{zu erfolgende}) Schöpfung, \Sp{nicht blos} eines \Sp{Finitum ordinatum}, \Sp{sondern} eines \Sp{Transfinitum ordinatum} zu schließen. \ldots

\Head{\SecMark{P91a-h1911}{V}V.\Fn{Dieser Brief, datirt v. 28. Febr. 1886, ist an Prof. Dr. med. A. Eulenburg in Berlin gerichtet.}}
Mit Vergnügen entnehme ich Ihrem Schreiben vom 23. ds., daß Sie dem Gegenstand meiner Untersuchungen ein Interesse zuwenden, für welches mein Dank um so größer ist, je seltener es mir von namhaften Naturforschern und Ärzten entgegengebracht wird; denn in diesen Kreisen ist das, was ich „horror infiniti“ nenne, nach den verschiedensten Beziehungen und aus den mannigfaltigsten Ursachen, im Allgemeinen ein tief eingewurzeltes Übel.

Fassen wir die Definitionen des potenzialen und actualen Unendlichen scharf ins Auge, so dürften die Schwierigkeiten, von denen Sie mir schreiben, bald beseitigt sein.

I. Das P.-U.\Fn{d. h. das potenziale Unendliche (ἄπειρον).} wird vorzugsweise dort ausgesagt, wo eine unbestimmte, \Sp{veränderliche endliche} Größe vorkommt, \NFolio{P91a}{108}die entweder über alle endlichen Grenzen hinaus wächst (unter diesem Bilde denken wir uns z. B. die sogenannte Zeit, von einem bestimmten Anfangsmomente an gezählt) oder unter jede endliche Grenze der Kleinheit abnimmt (was z. B. die legitime Vorstellung eines sogenannten Differentials ist); allgemeiner spreche ich von einem P.-U. überall da, wo eine \Sp{unbestimmte} Größe in Betracht kommt, die unzählig vieler Bestimmungen fähig ist.

II. Unter einem A.-U.\Fn{d. h. das actuale Unendliche (ἀφωρισμένον).} ist dagegen ein Quantum zu verstehen, das einerseits \Sp{nicht veränderlich}, sondern vielmehr in allen seinen Teilen fest und bestimmt, eine richtige \Sp{Constante} ist, zugleich aber andrerseits \Sp{jede endliche Größe} derselben Art an Größe übertrifft. Als Beispiel führe ich die Gesamtheit, den Inbegriff \Sp{aller} endlichen ganzen positiven Zahlen an; diese Menge ist \Sp{ein Ding für sich} und bildet, ganz abgesehen von der natürlichen Folge der dazu gehörigen Zahlen, ein in allen Teilen festes, bestimmtes Quantum, ein ἀφωρισμένον, das offenbar größer zu nennen ist, als jede endliche Anzahl.\Fn{Man vergleiche die hiermit übereinstimmende Auffassung der ganzen Zahlenreihe als actual unendliches Quantum bei S. Augustin, De civitate Dei, lib. XII, cap. 19: Contra eos, qui dicunt ea, quae infinita sunt, nec Dei posse scientia conprehendi.} Ein anderes Beispiel ist die Gesamtheit \Sp{aller} Punkte, die auf einem gegebenen Kreise (oder irgend einer andern bestimmten Curve) liegen. Ein drittes Beispiel ist die Gesamtheit aller streng punktartig vorzustellender Monaden, welche zum Phänomen eines vorliegenden Naturkörpers als constitutive Bestandteile beitragen.

Aus der Definition I folgt, daß Sie vollkommen Recht haben, wenn Sie fragen: „wäre es nicht besser, für das P.-U. den Ausdruck \Sp{Unendliches} ganz fallen zu lassen?“

Allerdings ist das P.-U. eigentlich kein Unendliches, darum habe ich es in meinen „Grundlagen“ \Sp{uneigentliches} Unendliches genannt. Doch wird es schwer sein, den betreffenden Gebrauch zu beseitigen, um so schwerer, als das P.-U. der leichtere, angenehmere, oberflächlichere, unselbständigere Begriff und die schmeichlerische \NFolio{P91a}{109}Illusion zumeist mit ihm verknüpft ist, als hätte man daran was Rechtes, was richtig Unendliches; während doch in Wahrheit das P.-U. nur eine geborgte Realität hat, indem es stets auf ein A.-U. hinweist, durch welches es erst möglich wird. Daher das dem P.-U. von den Scholastikern zutreffend gegebene Epitheton: συνκατηγορηματικως\Sic{c226}.

Sehen wir uns ferner die Definition II an, so folgt zunächst, daß daraus \Sp{mit nichten} geschlossen werden kann, als ob das A.-U\Sic{c227} seiner Größe nach \Sp{unvermehrbar sein müsse}; eine irrige Annahme, die nicht nur in der \Sp{alten} und in der sich an sie anschließenden \Sp{scholastischen}, sondern auch in der \Sp{neueren} und \Sp{neuesten} Philosophie, man kann fast sagen, allgemein verbreitet ist. Vielmehr sind wir hier genötigt, eine \Sp{fundamentale Distinction} zu machen, indem wir unterscheiden:

II\(^{\text{a}}\) Vermehrbares A.-U. oder \Sp{Transfinitum}.

II\(^{\text{b}}\) Unvermehrbares A.-U. oder \Sp{Absolutum}.

Die vorhin für das A.-U. angeführten drei Beispiele gehören sämtlich in die Klasse II\(^{\text{a}}\) des Transfiniten. Ebenso gehört hierher \Sp{die kleinste überendliche Ordnungszahl}, welche ich mit \(\omega\) bezeichne; denn sie kann zur nächst größeren Ordnungszahl \(\omega + 1\), diese wieder zu \(\omega + 2\) u. s. w. vergrößert resp. vermehrt werden. Aber auch die \Sp{kleinste actual unendliche Mächtigkeit oder Cardinalzahl} ist ein Transfinitum, und das gleiche gilt von der nächst größeren Cardinalzahl u. s. w.

Das \Sp{Transfinite} mit seiner Fülle von Gestaltungen und Gestalten weist mit Notwendigkeit auf ein \Sp{Absolutes} hin, auf das „wahrhaft Unendliche“, an dessen Größe keinerlei Hinzufügung oder Abnahme statt haben kann und welches daher quantitativ als \Sp{absolutes} Maximum anzusehen ist. Letzteres übersteigt gewissermaßen die menschliche Fassungskraft und entzieht sich namentlich mathematischer Determination; wogegen das \Sp{Transfinite} nicht nur das weite Gebiet des Möglichen in Gottes Erkenntnis erfüllt, sondern auch ein reiches, stets zunehmendes Feld idealer Forschung darbietet und meiner Überzeugung nach auch in der Welt des Geschaffenen bis zu einem gewissen Grade und in verschiedenen \NFolio{P91a}{110}Beziehungen zur Wirklichkeit und Existenz gelangt, um die Herrlichkeit des Schöpfers, nach dessen absolut freiem Ratschluß, stärker zum Ausdrucke zu bringen, als es durch eine bloß „endliche Welt“ hätte geschehen können. Dies wird aber auf allgemeine Anerkennung noch lange zu warten haben, zumal bei den \Sp{Theologen}, so wertvoll auch diese Erkenntnis als Hilfsmittel zur Förderung der von ihnen vertretenen Sache (der Religion) sich erweisen würde.

Endlich habe ich Ihnen noch zu erklären, in welchem Sinne ich das \Sp{Minimum} des Transfiniten als \Sp{Grenze des wachsenden Endlichen} auffasse\Sic{c228} Dazu beachte man, daß der Begriff „Grenze“ im Gebiete \Sp{endlicher} Zahlen \Sp{zwei} wesentliche Merkmale hat, welche hier reciprok auseinander folgen. Die Zahl 1 z. B. ist die Grenze der Zahlen \(z_{\nu} = 1 - \frac{1}{\nu}\) (wo \(\nu\) eine veränderliche endliche ganze, über alle endliche Grenzen hinaus wachsende Zahl bedeutet) und bietet \Sp{als Grenze} folgende zwei \Sp{auseinander ableitbare} Merkmale dar.

\Sp{Erstens} ist die Differenz \(1 - z_{\nu} = \frac{1}{\nu}\) eine unendlich klein werdende Größe, d. h. die Zahlen \(z_{\nu}\) \Sp{nähern} sich der Grenze 1 bis zu beliebiger Nähe.

\Sp{Zweitens} ist 1 die \Sp{kleinste von allen Zahlgrößen, welche größer sind, als alle Größen} \(z_{\nu}\); denn nimmt man irgend eine Größe \(1 - \varepsilon\), die kleiner ist als 1, so wird \(1 - \varepsilon\) zwar größer sein, als einige der \(z_{\nu}\); aber von einem gewissen \(\nu\) an, nämlich für \(\nu > \frac{1}{\varepsilon}\), wird immer \(z_{\nu} > 1 - \varepsilon\) sein; es ist also 1 das \Sp{Minimum} aller Zahlgrößen, die größer sind als alle \(z_{\nu}\).

Von diesen zwei Merkmalen charakterisirt, wie gesagt, jedes für sich vollständig die \Sp{endliche} Zahl 1 als \Sp{Grenze} der veränderlichen Größe \(z_{\nu} = 1 - \frac{1}{\nu}\).

\NFolio{P91a}{111}Will man nun den Begriff der Grenze auch auf transfinite Grenzen ausdehnen, so dient dazu nur \Sp{das zweite} der soeben angeführten Merkmale, das erste muß hier fallen gelassen werden, weil es nur für endliche Grenzen Bedeutung, für transfinite aber keinen Sinn hat.

Darnach nenne ich beispielsweise \(\omega\) die Grenze der endlichen wachsenden ganzen Zahlen \(\nu\), weil \(\omega\) die \Sp{kleinste} von allen Zahlen ist, die größer sind, als alle endlichen Zahlen \(\nu\); genau ebenso wie 1 als die kleinste von allen Zahlen gefunden wird, die größer sind als alle Größen \(z_{\nu} = 1 - \frac{1}{\nu}\); jede kleinere Zahl, als \(\omega\), ist eine endliche Zahl und wird von anderen endlichen Zahlen \(\nu\) der Größe nach übertroffen. Dagegen ist hier \(\omega - \nu\) stets gleich \(\omega\) und man kann hier also nicht sagen, daß die wachsenden endlichen Zahlen \(\nu\) ihrem Ziele \(\omega\) beliebig nahe kommen; vielmehr bleibt jede noch so große Zahl \(\nu\) von \(\omega\) \Sp{ebensoweit} entfernt wie die kleinste endliche Zahl.

Es tritt hier besonders deutlich der überaus wichtige und entscheidende Umstand hervor, daß meine kleinste transfinite Ordnungszahl \(\omega\) und folglich auch alle größeren Ordnungszahlen \Sp{gänzlich außerhalb} der \Sp{endlosen Zahlenreihe} 1, 2, 3 u. s. w\Sic{c229} liegen. Das \(\omega\) ist \Sp{nicht} etwa \Sp{Maximum} der endlichen Zahlen (ein solches giebt es ja nicht) sondern \(\omega\) ist das \Sp{Minimum aller unendlichen} Ordnungszahlen. Es war das unglückliche Versehen \Name{Fontenelle's}\Fn{Man vergl. \Name{Fontenelle}, Élémens de la Géometrie\Sic{c230} de l'infini. Paris 1727.}, das Transfinite \Sp{innerhalb} der Zahlenreihe \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu,\penalty300  \ldots\), wenn auch gewissermaßen am Schluß derselben (der ihr aber ja fehlt) zu suchen; indem er auf diese Weise seinen unendlichen Zahlen von vornherein einen unlöslichen Widerspruch mitgab, war das Schicksal seiner unfruchtbaren Theorie entschieden; sie mußte vor einer durchaus berechtigten Kritik\Fn{Man vergl. \Name{Maclaurin}, Traité des Fluxions. Traduction du R. P. Pezenas, Paris 1749; t. I introduction pag. XLI; ferner: \Name{Gerdil}, opere edite ed ined. Rome 1806. t. IV, pag. 261; t. V, p. 1.} das \NFolio{P91a}{112}Feld räumen. Wenn aber letztere durch die Todtgeburt der \Name{Fontenelle}schen unendlichen Zahlen sich außerdem verleiten ließ, über die actual unendlichen Zahlen ganz allgemein den Stab zu brechen, so weiß ich, daß sie ihrerseits durch die Thatsache meiner, von der Fontenelleschen total verschiedenen, vollständig widerspruchsfreien Theorie \Sp{widerlegt ist}.

\Head{\SecMark{P91a-h1930}{VI}VI.\Fn{Das Folgende findet sich fast übereinstimmend in zwei Briefen; der eine vom 13. Mai 1887 ist an Herrn Gymnasiallehrer F. \Name{Goldscheider} in Berlin, der andere v. 16. Mai 1887 an Herrn Professor Dr. K. \Name{Weierstraß} von mir geschrieben worden.}}
Sie erwähnen in Ihrem Schreiben die Frage über die actual \Sp{unendlich kleinen} Größen. An mehreren Stellen meiner Arbeiten werden Sie die Ansicht ausgesprochen finden, daß dies \Sp{unmögliche}, d. h. \Sp{in sich widersprechende} Gedankendinge sind und ich habe schon in meinem Schriftchen „Grundlagen e. allg. Mannigfaltigkeitslehre“ pag. 8 im § 4, wenn auch damals noch mit einer gewissen Reserve, angedeutet, daß die strenge Begründung dieser Position aus der Theorie der transfiniten Zahlen herzuleiten wäre. Erst in diesem Winter fand sich die Zeit dazu, meine diesen Gegenstand betreffenden Ideen in die Gestalt eines förmlichen Beweises zu bringen. Es handelt sich um den Satz:

„\Sp{Von Null verschiedene lineare Zahlgrößen \(\zeta\) (d. h. kurz gesagt, solche Zahlgrößen, welche sich unter dem Bilde begrenzter geradliniger stetiger Strecken vorstellen lassen), welche kleiner wären, als jede noch so kleine endliche Zahlgröße, giebt es nicht, d. h. sie widersprechen dem Begriff der linearen Zahlgröße.}“ Der Gedankengang meines Beweises ist einfach folgender: ich gehe von der \Sp{Voraussetzung} einer linearen Größe \(\zeta\) aus, die so klein sei, daß ihr \(n\)-faches:
\[\zeta \cdot n\]
für \Sp{jede noch so große endliche ganze Zahl} \(n\) kleiner ist als die Einheit und beweise nun aus dem Begriff der linearen \NFolio{P91a}{113}Größe und mit Hilfe gewisser Sätze der transfiniten Zahlenlehre, daß alsdann auch:
\[\zeta . \nu\]
kleiner ist, als \Sp{jede noch so kleine endliche Größe}, wenn \(\nu\) irgend eine noch so große \Sp{transfinite} Ordnungszahl (d. h. Anzahl oder Typus einer wohlgeordneten Menge) aus irgend einer noch so hohen Zahlenklasse bedeutet. Dies heißt aber doch, daß \(\zeta\) \Sp{auch durch keine noch so kräftige actual unendliche} Vervielfachung \Sp{endlich} gemacht werden, also sicherlich nicht \Sp{Element} endlicher Größen sein kann. Somit widerspricht die gemachte Voraussetzung dem Begriff linearer Größen, welcher derartig ist, daß nach ihm jede lineare Größe als integrirender Teil von anderen, im besonderen von endlichen linearen Größen gedacht werden muß. Es bleibt also nichts übrig, als die Voraussetzung fallen zu lassen, wonach es eine Größe \(\zeta\) gäbe, die für jede endliche ganze Zahl \(n\) kleiner wäre als \(\frac{1}{n}\) und hiermit ist unser Satz bewiesen.

Es scheint mir dies eine wichtige Anwendung der transfiniten Zahlenlehre zu sein, ein Resultat, welches alte, weit verbreitete und tiefwurzelnde Vorurteile zu beseitigen geeignet ist.

\Sp{Die Thatsache der actual unendlich großen Zahlen ist also so wenig ein Grund für die Existenz actual unendlich kleiner Größen, daß vielmehr gerade mit Hülfe der ersteren die Unmöglichkeit der letzteren bewiesen wird.}

Ich glaube auch nicht, daß man dieses Resultat auf anderem Wege \Sp{voll} und \Sp{streng} zu erreichen im Stande ist.

Das \Sp{Bedürfnis} unseres Satzes ist besonders einleuchtend gegenüber neueren Versuchen von O. \Name{Stolz} und P. \Name{Dubois-Reymond}, welche darauf ausgehen, die Berechtigung actual unendlich kleiner Größen aus dem sogenannten „Archimedischen Axiom“ abzuleiten. (M. v. O. \Name{Stolz}, Math. Annalen Bd. XVIII, pag. 269; ferner seine Aufsätze in den Berichten des naturw. medizin. Vereines in Innsbruck, Jahrgänge 1881--82 und 1884; sie sind \NFolio{P91a}{114}betitelt: „Zur Geometrie der Alten, insbesondere über ein Axiom des Archimedes“ und: „Die unendlich kleinen Größen“; endlich vergleiche man desselben Autors: „Vorlesungen über allgemeine Arithmetik“, Leipzig 1885, I. Theil, pag. 205.)

\Name{Archimedes} scheint nämlich zuerst darauf aufmerksam geworden zu sein, daß der in \Name{Euclid's} Elementen gebrauchte Satz, wonach aus jeder noch so kleinen begrenzten geradlinigen Strecke durch \Sp{endliche, hinreichend große} Vervielfachung \Sp{beliebig große endliche} Strecken erzeugt werden können, eines Beweises bedürftig sei und er glaubte darum diesen Satz als „Annahme“ (λαμβανόμενον) bezeichnen zu sollen.

(M. v. \Sp{Eucl. Elem}. lib. V, def. 4: λόγον ἔχειν πρὸς ἄλληλα μεγέθη λέγεται, ἃ δύναται πολλαπλασιαζόμενα ἀλλήλων ὑπερέχειν; ferner insbesondere Elem. lib. X, pr. 1. \Name{Archimedes}: de sphaera et cylindro I, postul. 5 und die Vorrede zu seiner Schrift: de quadratura parabolae.)

Nun ist der Gedankengang jener Autoren (O. Stolz a. a. O.) der, daß wenn man dieses vermeintliche „Axiom“ fallen ließe, daraus ein Recht auf actual unendlichkleine Größen, welche dort „Momente“ genannt werden, hervorgehen würde. Aber aus dem oben von mir angeführten Satze folgt, wenn er auf geradlinige stetige Strecken angewandt wird, unmittelbar die \Sp{Nothwendigkeit der Euclidischen Annahme}. Also ist das sogenannte „Archimedische Axiom“ \Sp{gar kein Axiom, sondern ein, aus dem linearen Größenbegriff mit logischem Zwang folgender Satz}.

\Head{\SecMark{P91a-h1940}{VII}VII.\Fn{Dieser Brief ist im Mai 1886 an Herrn \Name{Guilio\Sic{c231} Vivanti} in \Sp{Mantua} gerichtet worden. Sein Inhalt ist in den letzten Abschnitt des Aufsatzes: Über die verschiedenen Ansichten inbezug auf die actualunendlichen Zahlen in Bihang till.\Sic{c232} K. Svenska Vet. Akad. Handlingar, Bd. 11, No. 19 aufgenommen worden.}}
Wenn man sich über den Ursprung des weitverbreiteten Vorurteils gegen das actuale Unendliche, des horror infiniti in der Mathematik volle Rechenschaft geben will, so muß man vor Allem \NFolio{P91a}{115}den Gegensatz scharf in's Auge fassen, der zwischen dem actualen und potenzialen Unendlichen besteht. Während das potenziale Unendliche nichts anderes bedeutet, als eine unbestimmte, stets endlich bleibende, veränderliche Größe, die Werte anzunehmen hat, welche entweder kleiner werden, als jede noch so kleine, oder größer werden, als jede noch so große endliche Grenze, bezieht sich das actuale Unendliche auf ein in sich festes, constantes Quantum, das größer ist, als jede endliche Größe derselben Art. So stellt uns beispielsweise eine veränderliche Größe \(x\), die nacheinander die verschiedenen endlichen ganzen Zahlwerthe \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  \nu,\penalty300  \ldots\) anzunehmen hat, ein potenziales Unendliches vor, wogegen die durch ein Gesetz begrifflich durchaus bestimmte Menge \((\nu)\) aller ganzen endlichen Zahlen \(\nu\) das einfachste Beispiel eines actualunendlichen Quantums darbietet.

Die wesentliche Verschiedenheit, welche hiernach zwischen den Begriffen des potenzialen und actualen Unendlichen besteht, hat es merkwürdigerweise nicht verhindert, daß in der Entwickelung der neueren Mathematik mehrfach Verwechselungen beider Ideen vorgekommen sind, derart, daß in Fällen, wo nur ein potenziales Unendliches vorliegt, fälschlich ein Actualunendliches angenommen wird oder daß umgekehrt, Begriffe, welche nur vom Gesichtspunkte des actualen Unendlichen einen Sinn haben, für ein potenziales Unendliches gehalten werden.

Beide Arten der Verwechselung müssen als Irrtümer betrachtet werden.

Die erste tritt unter Anderem dort auf, wo man, wie es z. B. \Name{Poisson} (Traité de Mécanique, 2:e édit. t. I, p. 14) gethan hat, die sogenannten Differentiale als actualunendlichkleine Größen auffaßt, obgleich sie nur die Deutung veränderlicher, beliebig klein anzunehmender Hülfsgrößen zulassen, wie schon von beiden Entdeckern der Infinitesimalrechnung, \Name{Newton} und \Name{Leibniz} bestimmt ausgesprochen worden ist. Dieser Irrtum kann, Dank Ausbildung der sogenannten Grenzmethode, an welcher die französischen Mathematiker, unter Führung des großen \Name{Cauchy}, so ruhmvoll beteiligt sind, wohl als überwunden angesehen werden.

\NFolio{P91a}{116}Umsomehr scheint mir aber in der Gegenwart die Gefahr des andern Fehlers zu drohen, welcher darin besteht, von dem Actualunendlichen nichts wissen zu wollen und es auch dort zu verläugnen, wo keine Möglichkeit vorhanden ist, ohne einen richtigen Gebrauch desselben den Dingen auf den Grund zu kommen.

Hier ist in erster Linie die Theorie der irrationalen Zahlgrößen anzuführen, deren Begründung nicht durchführbar ist, ohne daß das A.-U. in irgend einer Form herangezogen wird. Daß diese Heranziehung auf mehreren Wegen geschehen kann, findet sich in § 9 der „\Sp{Grundlagen einer allgemeinen Mannigfaltigkeitslehre}“ kurz auseinander gesetzt. Ich habe mich dazu schon früher (Math. Annalen, \Go{de-f-M05a-123}{Bd. 5, p. 123}) besonderer actualunendlicher Mengen rationaler Zahlen bedient, welche ich \Sp{Fundamentalreihen} nenne. Herr E. \Name{Heine} ist mir darin gefolgt (Borchardts Journ. Bd. 74, p. 172); seine Abweichungen beziehen sich nur auf die Ausdrucksweise, in der Sache stimmt er mit mir ganz überein. Ich erwähne hier den eigentümlichen, meines Erachtens rückschrittlichen Versuch des Herrn \Name{Molk} (Acta math. t. VI), die irrationalen Zahlen gänzlich aus dem Gebiet der höheren Arithmetik zu vertreiben; Herr \Name{Kronecker} geht sogar noch weiter und will diese Zahlen auch in der Functionentheorie nicht dulden, aus welcher er sie \Sp{durch höchst künstliche Subsidiärtheorien} zu verdrängen sucht; es bleibt abzuwarten, welchen Erfolg diese Bestrebungen haben werden.

Man kann aber noch aus einem andern Gesichtspunkte das Vorkommen des Actualunendlichen und seine Unentbehrlichkeit sowohl in der Analysis, wie auch in der Zahlentheorie und Algebra unwiderleglich darthun. Unterliegt es nämlich keinem Zweifel, daß wir die \Sp{veränderlichen} Größen im Sinne des potenzialen Unendlichen nicht missen können, so läßt sich daraus auch die Notwendigkeit des actualen Unendlichen folgendermaßen beweisen. Damit eine solche veränderliche Größe in einer mathematischen Betrachtung verwertbar sei, muß strenggenommen das „Gebiet“ ihrer Veränderlichkeit durch eine Definition vorher bekannt sein; dieses „Gebiet“ kann aber nicht selbst wieder etwas Veränderliches sein, da sonst jede feste \NFolio{P91a}{117}Unterlage der Betrachtung fehlen würde; also ist dieses „Gebiet“ eine bestimmte actualunendliche Wertmenge.

So setzt jedes potenziale Unendliche, soll es streng mathematisch verwendbar sein, ein Actualunendliches voraus.

Diese „Gebiete der Veränderlichkeit“ sind die eigentlichen Grundlagen der Analysis sowohl, wie der Arithmetik und sie verdienen es daher in hohem Grade, selbst zum Gegenstand von Untersuchungen genommen zu werden, wie dies von mir in der „Mengenlehre“ (théorie des ensembles) geschehen ist.

Hat aber hiermit das Actualunendliche in Form actualunendlicher \Sp{Mengen} sein Bürgerrecht in der Mathematik geltend gemacht, so ist die Forderung eine unabweisliche geworden, auch den actualunendlichen \Sp{Zahlbegriff} durch geeignete \Sp{naturgemäße Abstractionen} auszubilden, ähnlich wie die endlichen Zahlbegriffe, das Material der bisherigen Arithmetik, durch Abstraction aus endlichen Mengen gewonnen worden sind. Dieser Gedankengang hat mich auf die \Sp{transfinite Zahlenlehre} geführt, deren Anfänge sich in den „Grundlagen einer allgemeinen Mannigfaltigkeitslehre“ vorfinden.

\Head{\SecMark{P91a-h1951}{VIII}VIII.\Fn{Dieser Abschnitt VIII giebt einen kurzen Abriß der Fundamente der \Sp{Theorie der Ordnungstypen}; er ist der Hauptsache nach vor bald drei Jahren verfaßt worden und schon damals zur Aufnahme in ein andres Journal bestimmt gewesen. Nachdem der erste Bogen bereits gesetzt war, machten sich, zu meiner Überraschung, Opportunitätsrücksichten geltend, die mich bestimmten, den Aufsatz zurückzuziehen. Habent sua fata libelli. \NPar In diesem Hefte kommen die acht ersten Nummern dieses Abschnitts VIII zum Abdruck, die übrigen Nummern, sowie die folgenden Abschnitte dieser Publikation sollen in einem der nächsten Hefte dieser Zeitschrift folgen.}}
1. Abstrahiren wir bei einer gegebenen Menge \(M\), welche aus bestimmten, wohlunterschiedenen concreten Dingen oder abstracten Begriffen, welche Elemente der Menge genannt werden, besteht und als ein Ding für sich gedacht wird, sowohl von der Beschaffenheit der Elemente, wie auch von der Ordnung ihres Gegebenseins, so entsteht in uns ein bestimmter Allgemeinbegriff (universale, \NFolio{P91a}{118}unum versus alia, in der Bedeutung: unum aptum inesse multis)\Fn{M. v. P. \Name{Matth. Liberatore} S. J., Inst. philos., 2a ed. novae formae, Prati 1883; vol. 1, Logica pars II, 104. Allen welche, gern oder ungern, sich ein getreues Bild von der thomistischen Philosophie verschaffen wollen, kann ich dieses billige Werk (2 vol. 8 frcs., 50 cent.) als die, m. E., vorzüglichste Einführung in dieses System empfehlen. Von demselben Autor existiren noch: ein kürzeres einbändiges Handbuch: Comp. Logicae et Metaphysicae, 2a ed., Napoli 1869 (4 frcs., 30 Cent.) und andere geistvolle, sorgfältigst gearbeitete Schriften.}, den ich die Mächtigkeit von \(M\) oder die der Menge \(M\) zukommende \Sp{Cardinalzahl} nenne. Ich setze fest, daß \(\bar{\bar{M}}\) ein Zeichen für die Mächtigkeit von \(M\) sei. Die \Sp{zwei} Striche über dem \(M\) sollen andeuten, daß an \(M\) ein \Sp{zweifacher} Abstraktionsact vollzogen ist, sowohl in Bezug auf die Beschaffenheit der Elemente, wie auch in Bezug auf ihre Ordnung zu einander. In No. 9 wird uns die Bezeichnung \(\bar{M}\) mit \Sp{nur} einem Strich für dasjenige universale begegnen, welches aus \(M\) hervorgeht, wenn daran nur die erstere Art der Abstraction ausgeübt wird. Die Elemente behalten hierbei auch im Begriff diejenige Ordnung zu einander, mit welcher sie in concreto in \(M\) gedacht werden; so wird dasjenige gewonnen werden, was ich den \Sp{Ordnungstypus} von \(M\) nenne. Zunächst bleiben wir jedoch bei den \Sp{Cardinalzahlen}.

2. Zwei bestimmte Mengen \(M\) und \(M_1\) nennen wir \Sp{aequivalent} (in Zeichen: \(M \sim M_1\)), wenn es möglich ist, dieselben gesetzmäßig, gegenseitig eindeutig und vollständig, Element für Element, einander zuzuordnen. (M. v. Crelle J. \Go{de-f-C84-242}{Bd. 84, pag. 242}; Math. Ann. \Go{de-f-M15-3}{Bd. 15, pag. 3}; Acta math. Bd. 2, pag. 311.)

Ist \(M \sim M_1\) und \(M_1 \sim M_2\), so ist auch \(M \sim M_2\).

\Sp{Beispiele}. a) Die Menge der \Sp{Regenbogenfarben} (Roth, Orange, Gelb, Grün, Blau, Indigo, Violett,) und die Menge der \Sp{Tonstufen} (C, D, E, F, G, A, H) sind aequivalente Mengen und stehen beide unter dem Allgemeinbegriff \Sp{Sieben}.

b) Die Menge der \Sp{Finger} meiner \Sp{beiden Hände} und die Menge der \Sp{Punkte} in dem sogen. \Sp{arithmetischen Dreieck} \(\TenPoints\) (M. v. \Name{Pascal}, Oeuvres compl. Paris, 1877, Hachette \& Cie., \NFolio{P91a}{119}tom. III, pag. 243: Traité du triangle arithmetique\Sic{c233}) sind aequivalent; ihnen kommt die Cardinalzahl \Sp{Zehn} zu.

c) Die actual unendliche Menge \((\nu)\) aller positiven, endlichen ganzen Zahlen \(\nu\) ist aeq. der Menge \((\mu + \nu i)\) aller complexen ganzen Zahlen von der Form \(\mu + \nu i\), wo \(\mu\) und \(\nu\) unabhängig von einander alle ganzzahligen positiven Werthe erhalten; diese beiden Mengen sind aeq. der Menge \(\left(\frac{\mu}{\nu}\right)\) aller positiven reellen\Sic{c234} Zahlen \(\frac{\mu}{\nu}\), wo \(\mu\) und \(\nu\) relativ prim zu einander seien; letzteres erscheint um so merkwürdiger, als die den rationalen Zahlen entsprechenden sog. rationalen Punkte einer Geraden in dieser „überall-dicht“ liegen (M. v. Math. Ann. \Go{de-f-M15-2}{Bd. 15 pag. 2}), während die den ganzen Zahlen \(\nu\) entsprechenden Punkte der Geraden in Abständen von der Größe der zu Grunde gelegten Längeneinheit auf einander folgen. Aber auch der Inbegriff aller sog. algebraischen Zahlen hat, wie ich bewiesen habe, \Sp{nur} die Mächtigkeit des Inbegriffs \((\nu)\), welches die \Sp{kleinste} Mächtigkeit ist von allen, die bei actual unendlichen Mengen überhaupt vorkommen. (M. v. Crelle J. \Go{de-f-C77-258}{Bd. 77, pag. 258}; \Go{de-f-C84-243}{Bd. 84, pag. 243}, 250; Math. Ann. \Go{de-f-M15-3}{Bd. 15, pag. 3} und 4; \Go{de-f-M20-114}{Bd. 20, pag. 114}; Acta math. Bd. 2, pag. 312, 319.)

d) Dagegen ist die Menge \Sp{aller} reellen (d. h. der rationalen und irrationalen, der algebraischen und transcendenten) Zahlgrößen \Sp{nicht} aeq. der Menge \((\nu)\), wie ich zuerst in Bd. 77 von Crelle's J., pag. 259, f. f. und später noch einmal in Bd. 15 der Math. Ann. pag. 5 und in Acta math. Bd. 2, pag. 306, f. f. bewiesen habe. Wohl ist aber auch der nicht weniger merkwürdige Satz von mir bewiesen worden, daß sogen. \(n\)-dimensionale stetige Gebilde hinsichtlich ihres Punktbestandes \Sp{aequivalent} sind dem Linearcontinuum, also mit diesem \Sp{gleiche}, von \(\overline{\overline{(\nu)}}\) verschiedene Mächtigkeit haben. (M. v. Crelle J. \Go{de-f-C84-254}{Bd. 84, pag. 254}, f. f., Acta math. Bd. 2, pag. 314, f. f.)

3. Aus No. 1 und 2 wird bewiesen, daß aequivalente Mengen immer eine und dieselbe Mächtigkeit oder Cardinalzahl haben \NFolio{P91a}{120}und daß auch umgekehrt Mengen von derselben Cardinalzahl aequivalent sind. In Zeichen können wir diesen Doppelsatz so formuliren: Ist \(M \sim M_1\), so ist auch \(\bar{\bar{M}} = \bar{\bar{M}}_1\) und umgekehrt.

Die Kenntnis nur eines \Sp{Zuordnungsgesetzes} für zwei Mengen \(M\) und \(M_1\) \Sp{genügt}, um die Aequivalenz derselben zu constatiren; doch giebt es immer viele, im Allgemeinen sogar unzählig viele Zuordnungsgesetze, durch welche zwei aequivalente Mengen in gegenseitig eindeutige und vollständige Beziehung zu einander gebracht werden können.

\Sic{c235}Steht es nach irgend einem Beweise fest, daß zwei gegebene Mengen \(M\) und \(N\) \Sp{nicht} aequivalent sind, so tritt einer von folgenden zwei Fällen ein; \Sp{entweder} es läßt sich aus \(N\) ein Bestandteil \(N'\) absondern, so daß \(M \sim N'\) oder es läßt sich aus \(M\) ein Bestandteil \(M'\) absondern, so daß \(M' \sim N\). Im \Sp{ersten} Falle heißt \(\bar{\bar{M}}\) kleiner als \(\bar{\bar{N}}\), im \Sp{zweiten} nennen wir \(\bar{\bar{M}}\) größer als \(\bar{\bar{N}}\).

Hier kann nicht genug betont werden, daß das exclusive Verhalten der beiden Fälle, welches der Definition des Größer- und Kleinerseins bei \Sp{Cardinalzahlen} zu Grunde liegt, wesentlich von der gemachten Voraussetzung abhängt, daß \(M\) und \(N\) \Sp{nicht} gleiche Mächtigkeit haben. Sind nämlich die beiden Mengen aequivalent, dann kann es sehr wohl vorkommen, daß Bestandteile \(M'\) und \(N'\) derselben existiren, für welche sowohl \(\bar{\bar{M}} = \overline{\overline{N'}}\), wie auch \(\overline{\overline{M'}} = \bar{\bar{N}}\). Man hat den Satz: sind \(M\) und \(N\) zwei solche Mengen, daß Bestandteile \(M'\) und \(N'\) von ihnen abgesondert werden können, von denen sich zeigen läßt, daß \(\bar{\bar{M}} = \overline{\overline{N'}}\) und \(\bar{\bar{M}}' = \bar{\bar{N}}\), so sind \(M\) und \(N\) aequivalente Mengen.

5. Die durch Vereinigung zweier Mengen \(M\) und \(N\) hervorgehende Menge werde mit \(M + N\) bezeichnet, wo später das Nähere über die Ordnung der Elemente in dieser neuen Menge gesagt werden wird, auf welche Ordnung es ja hier, bei den Cardinalzahlen, nicht ankommt. Hat man zwei andere Mengen \(M'\) und \(N'\), so daß \(M \sim M'\) und \(N \sim N'\), so sieht man leicht, daß auch \(M + N \sim M' + N'\).

Auf diesen Satz wird die Definition der \Sp{Summe} zweier und folglich auch mehrerer \Sp{Cardinalzahlen} oder \Sp{Mächtigkeiten} \NFolio{P91a}{121}gegründet: ist \(\mathfrak{a} = \bar{\bar{M}}\) und \(\mathfrak{b} = \bar{\bar{N}}\), so versteht man unter \(\mathfrak{a} + \mathfrak{b}\) diejenige Cardinalzahl, welche der Menge \(M + N\) zukommt, d. h. man definirt:
\[\mathfrak{a} + \mathfrak{b} = \overline{\overline{M + N}}.\]

Das \Sp{commutative} Gesetz (\(\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a}\)) und das \Sp{associative} Gesetz (\(\mathfrak{a} + (\mathfrak{b} + \mathfrak{c}) = (\mathfrak{a} + \mathfrak{b}) + \mathfrak{c}\)) bedürfen, wie bei \Sic{c236}man sich leicht überzeugt, \Sp{hier bei den Cardinalzahlen keiner weitläufigen Beweise}, weil die Cardinalzahl durch den Abstractionsakt, welcher sie liefert (m. v. No. 1), von vornherein von der Ordnung ihrer Elemente \Sp{unabhängig ist}.

6. Sind \(M\) und \(N\) zwei Mengen, so verstehe man unter \(M . N\) irgend eine dritte Menge, die dadurch aus \(N\) hervorgeht, daß man \Sp{an Stelle jedes} einzelnen Elementes von \(N\) je eine Menge setzt, die aequivalent ist der Menge \(M\); über die Ordnung der Elemente dieser neuen Menge wird erst in No. 11. eine Bestimmung getroffen werden; hier kommt es darauf nicht an. Man beweist nun sehr leicht, daß \Sp{alle} nach dem bezeichneten Modus zu gewinnenden Mengen \(M . N\) untereinander aequivalent sind und gründet hierauf die Definition des Produkts zweier Cardinalzahlen. Ist \(\mathfrak{a}\) die Mächtigkeit von \(M\), \(\mathfrak{b}\) die von \(N\), so definirt man:
\[\mathfrak{a} . \mathfrak{b} = \overline{\overline{M . N}}.\]
\(\mathfrak{a}\) heißt der \Sp{Multiplicandus}, \(\mathfrak{b}\) der \Sp{Multiplicator} in diesem Produkt.

Auch hier wird leicht bewiesen, daß das \Sp{commutative} Gesetz: \(\mathfrak{a} . \mathfrak{b} = \mathfrak{b} . \mathfrak{a}\) und das \Sp{associative} Gesetz: \(\mathfrak{a} . (\mathfrak{b} . \mathfrak{c}) = (\mathfrak{a} . \mathfrak{b}) . \mathfrak{c}\) für \Sp{Mächtigkeiten} oder \Sp{Cardinalzahlen} allgemeine Gültigkeit haben. Ebenso besteht, wie man leicht zeigen kann, das \Sp{distributive} Gesetz: \(\mathfrak{a} (\mathfrak{b} + \mathfrak{c}) = \mathfrak{a}\mathfrak{b} + \mathfrak{a}\mathfrak{c}\).

7. Alles Vorangehende bezieht sich gleichmäßig auf \Sp{endliche} sowohl, wie auch auf \Sp{actual unendliche} Mengen und Cardinalzahlen.

Für \Sp{endliche} Mengen läßt sich nun \Sp{weiter beweisen}, daß, wenn von drei \Sp{endlichen} Cardinalzahlen \(\mathfrak{a}\), \(\mathfrak{b}\) und \(\mathfrak{c}\) die letztere gleich ist der Summe der beiden ersteren, \(\mathfrak{a} + \mathfrak{b} = \mathfrak{c}\), alsdann \NFolio{P91a}{122}niemals \(\mathfrak{c}\) gleich einem der Summanden \(\mathfrak{a}\) und \(\mathfrak{b}\) sein kann. Wenn aber von der Voraussetzung der \Sp{Endlichkeit} bei den drei Zahlen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) abgesehen wird, so hört dieser Satz auf richtig zu sein und darin liegt der \Sp{tiefste} Grund der \Sp{wesentlichen Verschiedenheit} zwischen \Sp{endlichen} und \Sp{actual unendlichen} Zahlen und Mengen, einer Verschiedenheit, welche so groß ist, daß man die Berechtigung hat, die unendlichen Zahlen ein \Sp{ganz neues Zahlengeschlecht} zu nennen.

Hier liegt nun \Sp{der große Stein des Anstoßes}, den von Alters her Philosophen und Mathematiker nicht haben wegräumen können und der die meisten von ihnen bestimmt hat, allen Versuchen, die Lehre vom Unendlichen einen weiteren Schritt vorwärts zu bringen, standhaft und hartnäckig, mit aller Zähigkeit eines uralten und, wenn auch falschen, doch darum nicht weniger fest eingewurzelten Prinzips entgegenzutreten. \Sp{Man täuschte sich mit der Annahme, es sei ein Widerspruch, wenn einer unendlichen Menge \(M\) dieselbe Zahl zukommt, wie einem Bestandteil \(M'\) von \(M\)}. Daß diese Annahme auf einem Trugschluß beruht, kann wie folgt bewiesen werden. Ist etwa \(M = M' + M''\), so ist die Behauptung, der Menge \(M\) komme dieselbe Cardinalzahl zu, wie der Menge \(M'\), nach Nr. 1 \Sp{gleichbedeutend} mit dem Satze: die Mengen \(M\) und \(M'\) stehen unter einem und demselben Allgemeinbegriff, der durch Abstraction von der Beschaffenheit und der Anordnung ihrer Elemente gewonnen wird; mit anderen Worten, es wird mit jener Behauptung gesagt, daß \(\bar{\bar{M}} = \overline{\overline{M'}}\) ist. Seit wann wäre aber ein Widerspruch darin zu sehen, daß der Bestandteil eines Ganzen, nach irgend einer Hinsicht, unter einem und demselben „universale“ steht, wie das Ganze? Man erwidert vielleicht hierauf, es sei wohl im Allgemeinen zuzugeben, daß ein Ganzes und sein Bestandteil unter einem und demselben „universale“ stehen können, allein hier handle es sich um eine besondere Art von Allgemeinbegriffen, um \Sp{Zahlen} und bei \Sp{Zahlen} treffe dies nicht zu. Dann könnte meinerseits verlangt werden, daß für letztere Behauptung, wonach bei den Zahlen in der bezeichneten Richtung ein Ausnahmefall stattfände, der Beweis \NFolio{P91a}{123}gebracht werde. Es mag ja sein, daß man ihn hier und da versuchen wird. \Sp{Gelingen} wird er aber \Sp{nur dann}, wenn stillschweigend die Voraussetzung hinzugenommen wird, daß es sich um endliche Mengen handle; und diese Voraussetzung ist es ja gerade, welche hier vermieden werden muß. Um aber nach meinen Kräften \Sp{unnützen} Bemühungen, die sich nur im Kreise bewegen würden, vorzubeugen, will ich die Sache noch stärker beleuchten und bemerke: die Behauptung, der Menge \(M\) komme dieselbe Cardinalzahl zu, wie ihrem Bestandteil \(M'\), \Sp{ist nicht gleichbedeutend} mit der Aussage, \Sp{daß den concreten Mengen \(M\) und \(M'\) eine und dieselbe Realität zukomme}; denn wenn auch an den zugehörigen Allgemeinbegriffen \(\bar{\bar{M}}\) und \(\overline{\overline{M'}}\) die Bedingung des Gleichseins erfüllt ist, \Sp{so ist damit schlechterdings nicht der vorausgesetzten Thatsache widersprochen, daß die Menge \(M\) sowohl die Realität von \(M'\), wie auch diejenige von \(M''\) umfaßt}. Sind nicht \Sp{eine Menge} und \Sp{die zu ihr gehörige Cardinalzahl} ganz verschiedene Dinge? Steht uns nicht \Sp{erstere} als Objekt \Sp{gegenüber}, wogegen letztere ein abstractes Bild davon \Sp{in unserm} Geiste ist? Der alte, so oft wiederholte Satz: „Totum est majus sua parte“ darf ohne Beweis nur inbezug auf die, dem Ganzen und dem Teile zugrunde liegenden \Sp{Entitäten} zugestanden werden; \Sp{dann} und \Sp{nur dann} ist er eine unmittelbare Folge aus den Begriffen „totum“ und „pars“. Leider ist jedoch dieses „Axiom“ unzählig oft\Fn{Ich führe im Folgenden eine, im Verhältnis zum vorhandenen Material, verschwindende Zahl von Autoren an, welche das hier charakterisirte Versehen begangen zu haben scheinen und infolge dessen als Gegner der act. unendl. Zahlen zu bezeichnen sind: \NPar \Name{Fullerton}, the conception of the infinite, Philadelphia, 1887 chap. 2. \NPar \Name{Renouvier}, Esq. d'une classif. syst. d. doctr. philos., Paris 1885, t. 1, pag. 100. \NPar \Name{Moigno}, Imposs. d. nombre act. inf., Paris 1884. Hier werden \Name{Galilei, Gerdil, Toricelli\Sic{c237}, Guldin, Cavalieri, Newton, Leibniz} als solche angeführt, welche sogen. Beweise gegen die Möglichkeit act. unendl. Zahlen geführt hätten. \NPar \Name{Cauchy}, Sept leçons d. phys. gén. Paris 1868, pag. 23. \NPar Salv. Tongiorgi, S. J. Inst. phil. Paris. ed. 10a, t. 2, Ont. § 350 ff. \NPar \Name{Sanseverino}, Él. d. l. phil. chrétienne, Avignon 1876, t. 2e, Ontol. § 252. \NPar \Name{Tilm. Pesch}, S. J. Inst,\Sic{c238} phil. nat. Freiburg 1880, § 412. \NPar \Name{Card. Th. Maria Zigliara}, O. P. Summa phil. Ed. 5a. Vol. 1, Ont. Lib. 2, cap. 3, art. 5, II. \NPar \Name{Card. Gerdil}, Op. ed. et ined. Rom 1806, t. 4, pag. 261; t. 5, p. 1. \NPar \Name{Leibniz}, Ed. Erdmann, pag. 138, 244, 236. \NPar \Name{Goudin}, O. P. Phil. juxta D. Thomae dogm. Paris 1851, t. 2, pag. 189. \NPar \Name{Bened. Pererius}, S. J., De comm. omn. rer. nat. princ. et affect. Lugduni, 1585, lib. 10, cap. 9.}, ohne jede \NFolio{P91a}{124}Begründung und unter Vernachlässigung der notwendigen Distinction zwischen „Realität“ und „Größe resp. Zahl“ einer Menge, gerade in derjenigen Bedeutung gebraucht worden, in welcher es im \Sp{Allgemeinen falsch} wird, sobald es sich um \Sp{actual unendliche} Mengen handelt und in welcher es für \Sp{endliche} Mengen nur aus dem Grunde richtig ist, weil man hier im Stande ist, es als richtig zu beweisen. Ein Beispiel möge Alles erläutern.

Sei \(M\) die Gesamtheit \((\nu)\) aller endlichen Zahlen \(\nu\), \(M'\) die Gesamtheit \((2\nu)\) aller geraden Zahlen \(2\nu\). Hier ist unbedingt richtig, daß \(M\) seiner Entität nach \Sp{reicher} ist, als \(M'\); enthält doch \(M\) außer den geraden Zahlen, aus welchen \(M'\) besteht, noch außerdem alle ungeraden Zahlen \(M''\). Andererseits ist ebenso unbedingt richtig, daß den beiden Mengen \(M\) und \(M'\) nach Nr. 2 und 3 \Sp{dieselbe} Cardinalzahl zukommt. Beides ist sicher und keines steht dem andern im Wege, wenn man nur auf die Distinction von \Sp{Realität} und \Sp{Zahl} achtet. Man muß also sagen: \Sp{die Menge \(M\) hat mehr Realität wie \(M'\), weil sie \(M'\) und außerdem \(M''\) als Bestandteile enthält; die den beiden Mengen \(M\) und \(M'\) zukommenden Cardinalzahlen sind aber gleich}. Wann endlich werden alle Denker diese so einfachen und einleuchtenden Wahrheiten (gewiß nicht zu ihrem Nachteile) anerkennen?

8. Nach den Auseinandersetzungen und Erklärungen der vorigen Nummer wird man an Sätzen, wie etwa die folgenden:
\NFolio{P91a}{125}\[\mathfrak{a} + \bar{\nu} = \mathfrak{a}; \quad \mathfrak{a} . \bar{\nu} = \mathfrak{a}; \quad \mathfrak{a}^{\bar{\nu}} = \mathfrak{a}\]
(wo \(\bar{\nu}\) die Bedeutung irgend einer \Sp{endlichen}, \(\mathfrak{a}\) die Bedeutung irgend einer \Sp{transfiniten Cardinalzahl} hat), ich sage, man wird an solchen Sätzen keinen Anstoß mehr nehmen können, falls man gegen sie nicht\Sic{c239} Anderes vorzubringen findet, als daß sie mit den hergebrachten Sätzen für \Sp{nur endliche} Zahlen nicht übereinstimmen. Denn, wie schon gesagt, es handelt sich bei unsern \Sp{transfiniten} Zahlen um ein \Sp{neues Zahlengeschlecht}, dessen Beschaffenheit man zu erforschen, nicht aber nach dem Recept von Vorurteilen eigenmächtig zu präpariren hat. Jene Sätze, sowie alle anderen, die ich in diesem kurzen Abriß nicht anführen kann, haben ihren \Sp{festen Bestand durch die logische Kraft von Beweisen, die, von den vorher gegebenen, nicht willkürlichen oder gekünstelten, sondern aus dem Quell naturgemäßer Abstraction entsprungenen Definitionen ausgehend, mit Hilfe von Syllogismen zum Ziele gelangen}. Es empfiehlt sich dabei namentlich, diejenigen Methoden weiter auszubilden, welche in Crelle J. \Go{de-f-C84-253}{Bd. 84, pag. 253}, Acta math. \Go{de-f-A04-381}{Bd. 4, pag. 381}, \Go{de-f-A07-105}{Bd. 7, pag. 105}, Math. Ann. \Go{de-f-M23-453}{Bd. 23, pag. 453} eingeführt worden sind.

\selectlanguage{german}\frenchspacing
\UnitStart{P91b}{1}{1887b. Lehre vom Transfiniten, VIII}{1}
\Source{Zeitschrift für Philosophie und philosophische Kritik 91 (1887), pp. 252–270}
\NFolio{P91b}{252}\ChapTitle{Mitteilungen zur Lehre vom Transfiniten.}
\Center{Von}
\Center{Georg Cantor.}
\Center{(Fortsetzung.\Fn{Vergl. das erste Heft dieses 91. Bandes p. 81. Die weiteren Abteilungen dieses Aufsatzes sind für die nächsten Bände d. Z. in Aussicht genommen. Ich mache auf folgende Druckfehler in der \Sp{ersten} Abteilung aufmerksam. Pag. 97, Z. 16. v. u. l. \Sp{von} st. \Sp{der}. Pag. 120, Z. 10 v. o. setze man an den Anfang die Zahl 4, weil hier die vierte Nummer des Abschn. VIII beginnt. Pag. 121, Z .\Sic{c240}7 v. o. ist d. Wort \Sp{bei} zu streichen.})}
Es sollen hier zunächst mehrere Ausführungen publizirt werden, welche sich an den Text des ersten Artikels unmittelbar anschließen und zu dessen Verständnis beitragen möchten. Sie mußten damals wegen Raummangel ausgeschieden werden, mit der Bestimmung, sie nachträglich zu bringen. Ich werde hierbei stets vorher die Stellen genau bezeichnen, an welche die betreffenden Zusätze anknüpfen.

Ad p. 85, Z. 8 v. u.

Dem hier hervorgehobenen Bedürfnis, den organischen innerlich-einheitlichen Charakter der Zahl betont zu sehen, scheint \Name{Nikomachus} mehr entgegenzukommen, wenn es bei ihm (Arith. intr. I, 7, 1) heißt: Ἀριθμός ἐστι πλῆθος ὡρισμένον ἢ μονάδων σύστημα ἢ ποσότητος \Sp{χύμα} (von χέω, gießen) ἐκ μονάδων συγκείμενον. Und \Name{Boetius}, inst. arithm. I, 3 sagt: numerus est unitatum collectio, vel quantitatis acervus ex unitatibus profusus. Leibniz drückt sich im Jahre 1666, in der Schrift: Dissertatio de arte combinatoria, im Prooemium, als er in seinem Entwicklungsgange der Philosophie der Vorzeit noch näher stand, über den Zahlbegriff wie folgt aus: „Omnis \Sp{relatio} aut est \Sp{unio} aut \Sp{convenientia}. In unione autem res, inter quas haec relatio est, dicuntur \Sp{partes}, sumtae cum unione, \Sp{totum}. Hoc contingit quoties plura simul tanquam \Sp{unum} supponimus. \Sp{Unum} autem esse intelligitur quicquid \Sp{uno actu intellectus}, s. simul, cogitamus, v. g. quemadmodum numerum aliquem quantumlibet magnum, saepe caeca quadam cogitatione simul apprehendimus, cyphras nempe in charta \NFolio{P91b}{253}legendo, cui explicate intuendo ne Methusalae quidem aetas suffectura sit. Abstractum autem ab uno est unitas, \Sp{ipsumque totum abstractum ex unitatibus, seu totalitas dicitur numerus}.\Sic{c241} \Sp{Schon nach drei} Jahren findet sich von demselben Autor in einem Brief an Thomasius (Edit. Erdmann p. 53) die \Sp{bedenkliche} Erklärung: „numerum definio unum, et unum, et unum etc., seu unitates.“ Die Addition von Einsen kann aber niemals zur Definition einer Zahl dienen, weil hier die Angabe der Hauptsache, nämlich \Sp{wie oft} die Einsen addirt werden sollen, nicht ohne die zu definirende Zahl selbst erfolgen kann. Dies beweist, daß die Zahl, durch einen einzigen Abstraktionsakt gewonnen, nur als organische Einheit von Einsen zu erklären ist. Daraus folgt ferner, wie grundfalsch es ist, den Zahlbegriff vom Zeitbegriff oder der sogen. Zeitanschauung abhängig machen zu wollen. Es ist dies in der neueren Philosophie seit ihrer Fortbildung durch \Name{Kant} vielfach geschehen; Sir \Name{William Rowan Hamilton} hat beispielsweise die Arithmetik als „The science of pure time“ erklärt und viele Andere thun dasselbe. Sie könnten \Sp{mit genau demselben Recht jede andere Wissenschaft}, z. B. die Geometrie als „the sc. of pure time“ ausgeben, weil wir bei der Bildung geometrischer oder sonstiger \Sp{Begriffe} subjektiv nicht weniger auf die „Zeit“, als die Existenzform des diesseitigen Lebens, angewiesen sind, wie bei der Aneignung der arithmetischen Begriffe.

Ad pag. 99, Z. 13 v. u.

Ich habe von dieser Besprechung den Eindruck gewonnen, daß der Kritiker, welcher in mehreren Beziehungen meine Gedanken sehr gut verstanden hat, durch den Terrorismus der Schulführer zu einer viel schärferen Stellungnahme wider mich gezwungen worden ist, als mit seinen eigenen Überzeugungen verträglich scheint. Dies tritt in auffälligster Weise p. 389 hervor, wo die Redaktion (Theod. Allihn und Otto Flügel) seiner freien, unbefangenen Überlegung plötzlich in die Zügel fällt, um die Ärmste in das dunkle, unterirdische Gefängnis der Herbart'schen Dogmatik, wohin kein erlösender Lichtstrahl dringt, zurückzuführen. Dem in dieser Note \NFolio{P91b}{254}unter dem Text von der Redaktion Gesagten können zwei Antworten nicht erspart bleiben. \Sp{Erstens} scheint sie meine Arbeit nicht gelesen zu haben, denn sie nimmt nicht Rücksicht darauf, daß ich in den „Grundlagen“ das potenziale Unendliche, welches ich Uneigentlich-unendliches, von dem aktualen Unendlichen, welches ich Eigentlich-unendliches dort nannte, strengstens unterscheide. Herbart und seine Schüler erkennen nur das \Sp{erstere} an, geben ihm allein den Namen des Unendlichen und wissen nichts vom Transfiniten. Dagegen wäre formell nichts einzuwenden, non cuivis homini contingit adire Corinthum, und es wäre für ihren Sprachgebrauch allerdings eine contradictio in terminis, dem Unendlichen das Prädikat des Bestimmtseins zu erteilen. Wie läßt sich aber der \Sp{mir} gemachte Vorwurf formell rechtfertigen, wonach \Sp{ich} die Prädikate des Bestimmtseins und des Unbestimmtseins hätte vereinigen wollen, um daraus ein „Unbestimmtes Bestimmtes“ zu machen, da ich doch gerade im Gegenteil das Potenzialunendliche vom Transfiniten so streng getrennt habe, daß sie überall als toto genere Verschiedenes bei mir erscheinen? Die \Sp{andre} Antwort ist materieller Art und trifft mehr den Meister, als dessen unglückliche Schüler. Nach \Name{Herbart} IV, 88 ff. soll der Begriff des Unendlichen „\Sp{auf einer wandelbaren Grenze}, welche in jedem Augenblick weiter fortgeschoben werden kann, bezw. muß“ beruhen. „Von dieser \Sp{Wandelbarkeit} der Grenze absehen, heißt den Begriff des Unendlichen aufheben, heißt nichts Unendliches, sondern Endliches denken. Von dieser \Sp{Wandelbarkeit der Grenze} oder der beständigen Möglichkeit des Fortschreitens sieht man aber ab, sobald man das Unendliche als fertig oder als real vorhanden setzt, man setzt dann eben nicht mehr eine unendliche, sondern eine endliche Menge. Es handelt sich hierbei gar nicht um die subjektive Unfähigkeit, die außerstande ist, jemals mit dem Geschäft des Zählens oder Setzens zu Ende zu kommen, sondern um den Begriff des Unendlichen selbst, dessen wesentliches, nicht wegzudenkendes Merkmal eben jene \Sp{wandelbare Grenze, jenseits deren immer noch etwas zu finden ist}. Inbetreff des Zählens läßt sich das eben Gesagte \NFolio{P91b}{255}auch dahin aussprechen: bei jeder endlichen Menge von Dingen, wie groß dieselbe auch sein mag, bietet sich sofort die Möglichkeit des objektiven Zählens dar [wenn die Menge etwa tausendmalmillionen Gegenstände umfaßt, so möchte ich bezweifeln, daß es den Herren Redakteuren \Sp{möglich} sein wird, die objektive Zählung \Sp{sofort} auszuführen; Anm. d. Verf.]. Hingegen ist bei einer \Sp{unendlichen} Menge [also doch eine gewisse Anerkennung der unendlichen Menge!] die Möglichkeit des Zählens schlechthin ausgeschlossen [was in dem hier gemeinten Sinne von Niemandem bezweifelt wird], weil eben das \Sp{wahrhaft Unendliche nur als ein Unbestimmtes, Unfertiges gefaßt werden kann}. [Also das „wahrhaft Unendliche“ soll schlechter sein, als das Endliche!?] U. s. w.“ Ist es den Herren gänzlich aus der Erinnerung gekommen, daß, von den Reisen abgesehen, die in der Phantasie oder im Traume ausgeführt zu werden pflegen, daß, sage ich, zum sicheren Wandeln oder Wandern \Sp{fester Grund und Boden} und ein \Sp{geebneter Weg} unbedingt erforderlich sind, ein Weg, der nirgends abbricht, sondern überall, wohin die Reise führt, gangbar sein und bleiben muß? Ist denn die Mahnung, welche Heinrich Hoffmann in seinem „Struwelpeter“ (Frankfurt a. Main, bei Loening) mit dem „Hans guck in die Luft“ so deutlich uns Allen zu Gemüte geführt hat, nur an den Herren Herbartianern ohne jeden Eindruck geblieben? Die weite Reise, welche \Name{Herbart} seiner „\Sp{wandelbaren Grenze}“ vorschreibt, ist \Sp{eingestandenermaßen nicht} auf einen endlichen Weg beschränkt; so muß denn ihr \Sp{Weg} ein \Sp{unendlicher}, und zwar, weil er \Sp{seinerseits nichts Wandelndes}, sondern überall fest ist, ein \Sp{aktualunendlicher Weg} sein. Es fordert also \Sp{jedes potenziale Unendliche} (die wandelnde Grenze) ein \Sp{Transfinitum} (den sichern Weg zum Wandeln) \Sp{und kann ohne letzteres nicht gedacht werden} (M. vergl. hiermit Abschn. V und VII dieser Abhandlung). Da wir uns aber durch unsre Arbeiten der breiten Heerstraße des Transfiniten versichert, sie wohl fundirt und sorgsam gepflastert haben, so öffnen wir sie dem Verkehr und stellen sie, als eiserne Grundlage, nutzbar allen Freunden des potenzialen \NFolio{P91b}{256}Unendlichen, im Besonderen aber der wanderlustigen Herbart'schen „Grenze“ bereitwilligst zur Verfügung; gern und ruhig überlassen wir die Rastlose der Eintönigkeit ihres durchaus nicht beneidenswerten Geschicks; wandle sie nur immer weiter, es wird ihr von nun an nie mehr der Boden unter den Füßen schwinden. Glück auf die Reise!

Ad.\Sic{c243} pag. 100, Note u. d. Text.

Bei dieser Gelegenheit erlaube ich mir noch auf andere Versehen aufmerksam zu machen, welche sich bei letzteren beiden Autoren, sowie auch bei vielen Anderen finden. Tongiorgi sagt in ontol. § 349, prop. 9: „Danturne in eadam\Sic{c242} linea puncta, quae ab X actu infinite distent, an non? \Sp{Si non dantur haec puncta, linea est finita}.“ Ebenso behauptet \Name{Pesch}, § 425, arg. 3, \(1^{\text{o}}\); „\Sp{Linea autem cujus omnia puncta inter se distantiam habent finitam, ipsa finita est}.“ Während im Vordersatz das \Sp{Endlichsein} in \Sp{distributiver} Bedeutung \Sp{secundum partes} vorausgesetzt wird, schließt man im Nachsatz, ohne jede Berechtigung, auf das \Sp{End}lichsein im kollektiven Sinne \Sp{quoad totum}; was sich, nach S. Th. Aq. Opusc. de fallaciis, cap. XI., als \Sp{fallacia secundum quid et simpliciter} zu erkennen giebt.

Betrachten wir ferner bei Tongiorgi § 350; \(2^{\text{o}}\) (Pesch, § 412, \(3^{\text{o}}\), \(4^{\text{o}}\)) folgende Argumentation: „Supponatur ex unitatum accumulatione multitudo infinita. Haec erit numerus infinitus, aequabitque \Sp{numerum qui ipsum immediate praecedit}, unitate adjecta. Iam \Sp{numerus praecedens} eratne infinitus, an vero non erat? Infinitum illum dicere non potes; nam crescere adhuc poterat, ac reipsa crevit additione unitatis. Erat ergo finitus, et unitate addita, factus est infinitus. Nimirum ex duobus finitis infinitum emersit; id quod absurdum est.“ Hier wird fälschlich vorausgesetzt, eine aktualunendliche Zahl müsse notwendig (weil man bei endlichen Zahlen daran gewöhnt ist) eine ihr zunächst vorhergehende ganze Zahl haben, aus welcher sie durch Hinzufügung einer Eins hervorginge. Diese Voraussetzung ist beispielsweise weder an der kleinsten Kardinalzahl \(\bar{\omega}\), noch an der kleinsten Ordnungszahl \(\omega\) erfüllt; ihnen gehen resp. die endlichen \NFolio{P91b}{257}Kardinalzahlen, von denen keine die größte ist und die endlichen Ordnungszahlen, welche auch kein Maximum haben, voran; es wäre also eine widersinnige Annahme, von einer der Kardinalzahl \(\bar{\omega}\) nächst vorhergehenden Kardinalzahl oder von einer der Ordnungszahl \(\omega\) nächst kleineren Ordnungszahl zu reden. Von falschen Prämissen kann aber keine wahre Folge erwartet werden. Des Weiteren wird aber auch angenommen, daß ein Unendliches keiner Vermehrung fähig sei, was in jedem Falle, wo ein Transfinitum vorliegt, nicht richtig ist. Die ganze Argumentation muß also für immer verworfen werden.

Herr Gutberlet sucht in seinem Werke „das Unendliche metaph. und mathem. betrachtet, Mainz 1878“ p. 18 dieselbe Beweisführung dadurch zu widerlegen, daß er, ähnlich wie es schon \Name{Leibniz} gethan, die \Sp{unendliche} „\Sp{Zahl}“ preisgiebt, dagegen die unendliche „Menge“ zu retten sucht. Es kann aber, m. E., den Gegnern des Transfiniten kein größerer Gefallen geschehen, als mit dieser Wendung; denn unendliche Zahl und Menge sind unlösbar mit einander verknüpft; giebt man die eine auf, so hat man kein Recht mehr auf die andere. Ebensowenig kann ich mich damit einverstanden erklären, daß Gutberlet, verleitet durch zweideutige Erklärungen bei \Name{Leibniz} und \Name{Newton} und unter Berufung auf neuere „mathematische Autoritäten“, wie \Name{Lübsen}, \Name{Klügel}, R. \Name{Hoppe}, aus den „Differentialen“ (welche nur als beliebig klein \Sp{werdende} Größen aufzufassen sind und die alle die \Sp{Null} zur gemeinschaftlichen Grenze haben; m. vergl. die Abschnitte VI und VII dieses Aufsatzes), indem er unzulässige Divisionen fingirt, Stützen für das A.-U. zu gewinnen sucht. Er wird in dieser Beziehung von dem R. P. T. Pesch (Inst. phil. nat. §§ 421, 422) mit den zutreffendsten Gründen widerlegt.

Umsomehr muß rühmend hervorgehoben werden, daß Herr Prof. Gutberlet mit Nachdruck und Erfolg (1. Abth. 1. Abschn. §§ 3, 5 und 6 seines Werkes) auf die Abhängigkeit des potenzialen Unendlichen von einem zugrunde liegenden A.-U. hinweist; mit Recht wird von ihm betont, daß a parte rei eigentlich gar kein potenziales Unendliches existirt; was auch von Stöckl, der das P.-U. für ein ens rationis erklärt, anerkannt worden ist.

\NFolio{P91b}{258}Dagegen finde ich aber an verschiedenen Stellen bei Gutberlet (z. B. p. 45 seines Werkes) die durchaus unhaltbare Thesis ausgesprochen, daß „im Begriffe der unendlich gedachten Größe der Ausschluß aller Möglichkeit der Vermehrung“ liege. Dies kann nur inbezug auf das Absolutunendliche zugestanden werden, das Transfinite, obgleich als bestimmt und größer als jedes Endliche gefaßt, teilt mit dem Endlichen den Charakter unbeschränkter Vermehrbarkeit.

Das durch Gelehrsamkeit und Scharfsinn ausgezeichnete Werk des R. P. Tilm. Pesch veranlaßt mich, was seinen dem Unendlichen gewidmeten Abschnitt betrifft, zu noch einer Bemerkung.

Der Verf. legt in § 403 seiner Untersuchung \Sp{zwei} verschiedene Definitionen des Unendlichen zugrunde, die er promiscue in seinen Beweisen benutzt, ohne den Nachweis geführt zu haben, daß sie sich auf Wechselbegriffe bezögen. Dies ist sicherlich schon formell unzulässig; im vorliegenden Fall würde aber sogar der Versuch eines Beweises für die Korrelation der beiden Begriffe zur Überzeugung geführt haben, daß es sich dabei um zwei toto genere verschiedene Dinge handelt. Die \Sp{erste} Definition: „infinitum illud dicitur, cujus aliquid semper est extra“ (Aristoteles phys. l. 3, c. 4, 203a 20\Sic{c246}) paßt eigentlich nur auf das ἄπειρον oder potenziale Unendliche; die zweite Definition: „infinitum id est, quo non sit majus nec esse posit\Sic{c244}“ (welche sich übrigens in dem von Pesch angeführten Arist. l. 1 de coelo c. 5 \Sp{nicht} findet) entspricht dagegen nur dem Absolutunendlichen. Das Transfinitum ist also in diesem Werke ganz unberücksichtigt geblieben.

Ad p. 101, erste Note u. d. Text.

Diese Stelle bezieht sich auf Aristoteles Φγ 8 · \(208^{\text{a}}\) 6, wo dem ἄπειρον δυνάμει ein ἄπειρον ἁς\Sic{c245} ἀφωρισμένον entgegengestellt und, wie ich gelegentlich in extenso beweisen werde, mit gänzlich unzureichenden Gründen bekämpft wird. M. v. auch S. Thomas in phys. III, lectio 13. Die Gründe des Stagiriten beweisen nichts Anderes, als daß die Argumente, welche die alten Naturphilosophen für die \Sp{notwendige} Existenz eines ἄπειρον ἀφωρισμένον vorgebracht haben, nicht zwingend sind; \Sp{er beweist aber} \NFolio{P91b}{259}\Sp{nicht die Unmöglichkeit} eines existirenden ἄπειρον ἀφωρισμένον; mit anderen Worten, \Sp{er beweist nicht}, daß letzterer Begriff, wenn man ihn als Transfinitum faßt, ein widersprechender sei und es würde ihm solches auch schwer, oder, richtiger gesagt, unmöglich gewesen sein.

Ad p. 108, zweite Note u. d. Text.

Wegen der großen Bedeutung, welche diese Stelle des \Name{Augustin} für meinen Standpunkt hat, will ich sie wörtlich hier aufnehmen und behalte mir vor, dieselbe bei einer späteren Gelegenheit ausführlich zu besprechen. Das Kapitel lautet: „Illud autem aliud quod dicunt, nec Dei scientia quae infinita sunt posse conprehendi: restat eis, ut dicere audeant atque huic se voragini profundae inpietatis inmergant, quod non omnes numeros Deus noverit. Eos quippe infinitos esse, certissimum est; quoniam in quocumque numero finem faciendum putaveris, idem ipse, non dico uno addito augeri, sed quamlibet sit magnus et quamlibet ingentem multitudinem continens, in ipsa ratione atque scientia numerorum non solum duplicari, verum etiam multiplicari potest. \Sp{Ita vero suis quisque numerus proprietatibus terminatur, ut nullus eorum par esse cuicumque alteri possit}. \Sp{Ergo et dispares inter se atque diversi sunt, et singuli quique finiti sunt, et omnes infiniti sunt}. Itane numeros propter infinitatem nescit omnes Deus, et usque ad quandam summam numerorum scientia Dei pervenit, ceteros ignorat? \Sp{Quis hoc etiam dementissimus dixerit}? Nec audebunt isti contemnere numeros et eos dicere ad Dei scientiam non pertinere, apud quos Plato Deum magna auctoritate commendat numeris mundum fabricantem. Et apud nos Deo dictum \Sp{legitur}: \Sp{Omnia in mensura et numero et pondere disposuisti} (Sap. 11, 21); de quo et propheta dicit: \Sp{Qui profert numerose saeculum} (Esai. 40, 26) et Salvator in evangelio: \Name{Capilli}, inquit, \Sp{vestri omnes numerati sunt} (Mt. 10, 30). Absit itaque ut dubitemus, quod ei notus sit omnis numerus, \Sp{cujus intelligentiae} [absolutae], \NFolio{P91b}{260}sicut in psalmo canitur, \Sp{non est numerus} (Ps. 147, 5). Infinitas itaque numeri, quamvis infinitorum numerorum nullus sit numerus [finitus], non est tamen inconprehensibilis ei, cujus intelligentiae [absolutae] non est numerus. Quapropter si, quidquid scientia conprehenditur, scientis conprehensione finitur: profecto et \Sp{omnis infinitas} quodam ineffabili modo Deo [de] finita [ἀφωρισμένον] est, quia scientiae ipsius inconprehensibilis non est. Quare si infinitas numerorum scientiae Dei, qua conprehenditur, esse non potest in [de] finita: qui tandem nos sumus homunculi, qui ejus scientiae limites figere praesumamus, dicentes quod, nisi eisdem circuitibus temporum eadem temporalia repetantur, non potest Deus cuncta quae facit vel praescire ut faciat, vel scire cum fecerit? cujus sapientia \Sp{simpliciter multiplex} et \Sp{uniformiter multiformis} tam inconprehensibili conprehensione omnia inconprehensibilia conprehendit, ut, \Sp{quaecumque nova et dissimilia consequentia praecedentibus si semper facere vellet, inordinata et inprovisa habere non posset, nec ea provideret ex proximo tempore, sed aeterna praescientia contineret}.“ An einzelnen Stellen habe ich, durch Klammern erkenntliche Einschaltungen zu machen mir erlaubt, die den Sinn, welchen die betreffenden Worte an den betreffenden Stellen bei S. Augustin m. Erachtens nach haben, deutlicher hervortreten lassen. Energischer, als dies hier von S. Augustin geschieht, kann das \Sp{Transfinitum} nicht verlangt, vollkommener nicht begründet und verteidigt werden. Denn, daß es sich bei der unendlichen Menge \((\nu)\) aller endlichen ganzen Zahlen \(\nu\) nicht um das Absolutunendliche (\(\text{II}^{\text{b}}\)) handelt, wird wohl von Niemandem in Zweifel gezogen werden.

Indem nun der h. Augustin die totale, intuitive Perzeption der Menge \((\nu)\), „quodam ineffabili modo“, a parte Dei behauptet, erkennt er zugleich diese Menge \Sp{formaliter} als ein aktualunendliches Ganzes, als ein \Sp{Transfinitum} an und wir sind gezwungen, ihm darin zu folgen. An dieser Stelle wird nun aber möglicherweise der Einwand erhoben werden, daß, wenn wir auch \NFolio{P91b}{261}genötiget sind, die Menge \((\nu)\) als ein kategorematisches Unendliches anzusehen, es uns andrerseits nicht erlaubt ist, die dieser Menge entsprechende Ordnungszahl \(\omega\), oder die ihr zukommende Kardinalzahl \(\bar{\omega}\) in Betracht zu ziehen und zwar sei uns dies aus dem Grunde nicht erlaubt, weil \Sp{wir}, bei der Beschränktheit unsres Wesens, nicht imstande sind, alle die unendlich vielen zur Menge \((\nu)\) gehörigen Zahlindividuen \(\nu\) uno intuitu aktuell zu denken. Ich möchte nun aber Denjenigen sehen, der etwa bei der \Sp{endlichen} Zahl „Tausendmal Million“, oder selbst bei noch viel kleineren Zahlen alle darin vorkommenden Einheiten uno intuitu, distinkt und präzise sich vorstellen kann. Ein Solcher lebt heutiges Tages unter uns ganz sicherlich \Sp{nicht}. Und trotzdem haben wir das Recht, die endlichen Zahlen, auch wenn sie noch so groß sind, als Gegenstände \Sp{der diskursiven}, \Sp{menschlichen} Erkenntnis anzusehen und sie wissenschaftlich nach ihrer Beschaffenheit zu untersuchen; \Sp{dasselbe Recht steht uns auch inbezug auf die transfiniten Zahlen} zu. Jenem Einwand gegenüber giebt es also nur eine Antwort: die Bedingung, welche Ihr selbst, sogar an den \Sp{kleinen}, \Sp{endlichen} Zahlen, nicht zu erfüllen und zu leisten imstande seid, dieselbe mutet Ihr uns zu, inbezug auf die \Sp{unendlichen} Zahlen! Ist ein unbilligeres Verlangen von Menschen an Menschen jemals gestellt worden? Nach unsrer Organisation sind wir nur selten im Besitz eines Begriffes, von dem wir sagen könnten, daß er ein „conceptus rei proprius ex propriis“ wäre, indem wir durch ihn eine Sache adäquat, ohne Hilfe einer Negation, eines Symbols oder Beispiels, so auffassen und erkennen, wie sie an und für sich ist. Vielmehr sind wir beim Erkennen zumeist auf einen „conceptus proprius ex communibus“ angewiesen, welcher uns befähigt ein Ding aus allgemeinen Prädikaten und mit Hilfe von Vergleichungen, Ausschließungen, Symbolen oder Beispielen derartig zu bestimmen, daß es von jedem andern Ding wohlunterschieden ist. Man vergleiche z. B. die Methode, nach welcher ich in den „Grundlagen“ (1883) und schon früher in den „Mathem. Annalen, Bd. V“ (1871\Sic{c247}) die \Sp{irrationalen} Zahlgrößen definirt habe. Ich gehe nun \Sp{so weit}, \Sp{unbedingt \NFolio{P91b}{262}zu behaupten}, daß diese zweite Art der Bestimmung und Abgrenzung von Dingen für die \Sp{kleineren transfiniten Zahlen} (z. B. für \(\omega\) oder \(\omega + 1\) oder \(\omega^{\nu}\), bei kleiner endlicher ganzer Zahl \(\nu\)) eine \Sp{unvergleichlich einfachere}, \Sp{bequemere} und \Sp{leichtere} ist, als für sehr große \Sp{endliche} Zahlen, bei denen wir gleichwohl auch nur auf dasselbe, unserer unvollkommenen Natur entsprechende Hilfsmittel angewiesen sind.

Im Gegensatz zu \Name{Augustin} findet sich bei \Name{Origenes} eine entschiedene Stellungnahme gegen das Aktualunendliche und er geht hierin so weit, daß es fast scheinen möchte, er wolle selbst die Unendlichkeit Gottes nicht behauptet wissen. Denn er sagt, man dürfe nicht durch einen falschen Euphemismus (εὐφημίας χάριν) die Begrenzung (circumscriptio = περιγραφὴ) der göttlichen Kraft leugnen. Ich erinnere daran, daß πέρας im Griechischen Ziel, Grenze und Vollendung zugleich bedeutet: mit dem ἄπειρον verbindet sich daher eigentlich der Begriff des Unbestimmten, Unvollkommenen. Auch im Lateinischen kommt infinitum in dem Sinne „unbestimmt“ bei Cicero und Quintilian vor (z. B. infinitior distributio partium, ein logischer Fehler in der Rede; infinitas quaestiones, ungenau bestimmte Fragen etc.). Auch finis bezeichnet, wie πέρας, die Vollendung, so in dem bekannten Titel des \Name{Ciceron}. Werkes de finibus bonorum, bei \Name{Tacitus} finis aequi juris etc.

In \Name{Origenes}, de principiis (περί\Sic{c248} ἀρχῶν), ed. Redepenning (In den griechisch enthaltenen Fragmenten p. 10, in der Übersetzung des \Name{Rufinus} p. 214) heißt es wörtlich: „--- intueamur creaturae initium, quodcunque illud initium creantis Dei mens potuerit intueri. In illo ergo initio putandum est tantum numerum rationabilium creaturarum, vel intellectualium, vel quoquomodo appellandae sunt, quas mentes superius diximus, fecisse Deum quantum sufficere posse prospexit. Certum est quippe quod praefinito aliquo apud se numero eas fecit: \Sp{non enim, ut quidam volunt, finem putandum est non habere creaturas; quia ubi finis non est, nec conprehensio ulla nec circumscriptio esse potest}. [Es ist \Sp{höchst wahrscheinlich}, daß \Sp{jene} Auseinandersetzung \NFolio{P91b}{263}bei Augustin im \Sp{durchaus bewußten} Gegensatz zu dieser Stelle bei Origines\Sic{c252} geschrieben worden ist.] \Sp{Quod si fuerit, utique nec contineri vel dispensari a Deo, quae facta sunt, poterunt}. Naturaliter nempe quidquid infinitum (\Sic{c254}Origines\Sic{c253} hat immer nur das ἄπειρον im Auge und sagt, wenn die göttliche Kraft ἄπειρος wäre, könnte Gott sich selbst nicht erkennen] fuerit, et incomprehensibile erit. Porro autem, sicut scriptura dicit: „In numero et mensura uuiversa\Sic{c249}“ (Sap. 11, 21) condidit Deus, et idcirco numerus quidem recte adaptabitur rationabilibus creaturis, vel mentibus, ut tantae sint, quantae a providentia Dei dispensari, regi et contineri possint. Mensura vero materiae corporali consequenter aptabitur: quam utique tantam a Deo esse creatam credendum est, quantum sibi sciret ad ornatum mundi posset sufficere (gr. τοσαύτην ὕλην ὅσην ἠδύνατο κατακοσμῆσαι).“ Ich habe diese \Sp{tiefsinnige} Betrachtung des \Name{Origenes} vollständig reproduzirt, weil ich in ihr den \Sp{Ursprung} für die, wie ich anerkennen muß, \Sp{bedeutendsten} und \Sp{inhaltvollsten} Argumente erblicke, welche gegen das Transfinitum zur Geltung gebracht worden sind. Man findet dieselben oft wiederholt; ich will sie in der vollendetsten Form, die ihnen gegeben worden ist, hier anführen. In der S. Thomas'schen Summa theol. I, p\Sic{c251}. 7, a. 4 heißt es: „1) Multitudinem actu infinitam dari, impossible\Sic{c250} est, quia omnem multitudinem oportet esse in \Sp{aliqua specie} multitudinis. \Sp{Species autem multitudinis sunt secundum species numerorum}. \Sp{Nulla autem species numeri est infinita}; quia quilibet numerus est multitudo mensurata per unum. Unde impossibile est esse multitudinem infinitam actu; sive per se, sive per accidens. 2) Item omnis multitudo in rerum natura existens est creata; et omne creatum \Sp{sub aliqua certa intentione} creantis comprehenditur, \Sp{non enim in vanum agens aliquod operatur}. Unde necesse est quod sub certo numero omnia creata comprehendantur. Impossibile est ergo esse multitudinem infinitam in actu, etiam per accidens.“

\NFolio{P91b}{264}Dies sind die beiden gewichtigsten Gründe, welche im Lauf der Zeiten gegen das Transfinitum vorgeführt worden sind; alle anderen Argumente, die man ausgesprochen findet, lassen sich verhältnismäßig leicht \Sp{negativ} entkräften, indem man bemerkt daß,\Sic{c255} sie auf einem Fehler im Schließen beruhen. \Sp{Diese beiden Gründe} dagegen sind \Sp{sehr wohl} fundirt und konnten \Sp{nur positiv} gelöst und erledigt werden, \Sp{indem man bewies und zeigte, daß die transfiniten Zahlen und Ordnungstypen im Reiche des Möglichen ebensowohl existiren, wie die endlichen Zahlen und daß im Transfiniten sogar ein weitaus größerer Reichtum an Formen und an} „\Sp{species numerorum}“ \Sp{vorhanden und gewissermaßen aufgespeichert ist, als in dem verhältnismäßig kleinen Felde des unbeschränkten Endlichen}. \Sp{Daher standen die transfiniten Species den Intentionen des Schöpfers und seiner absolut unermeßlichen Willenskraft ganz ebenso verfügbar zu Gebote, wie die endlichen Zahlen}. Man möchte glauben, daß S. Thomas diesen Zusammenhang geahnt oder sogar gekannt und durchschaut und eben darum es verschmäht hat, die anderen, \Sp{federleichten} Argumente gegen die aktualunendlichen Größen und Zahlen, welche sich u. A. auch in den Schriften seines Lehrers \Name{Albertus Magnus} finden, zu reproduziren. Er blieb und bestand \Sp{mit großem Recht} auf jenen \Sp{inhaltsvollen} und \Sp{gewichtigen zwei} Gründen, die \Sp{nur positiv} gelöst werden konnten; gab aber die übrigen Gründe durchaus gern auf, in dem berühmten Ausruf gegen die Murmurantes: „\Sp{Praeterea adhuc non est demonstratum, quod Deus non possit facere ut sint infinita actu}“. (Opusc. de aeternitate mundi.)

Ad p. 109, Z. 11 v. o.

Da ich seit vier Jahren, nach Publikation der „Grundlagen“, Zeit gefunden habe, mich in der Litteratur der alten und der scholastischen Philosophie etwas genauer umzusehen, so weiß ich nun auch, daß das A.-U. in natura creata zu allen Zeiten seine Verteidiger \NFolio{P91b}{265}innerhalb der christlichen Spekulation gehabt hat. Durch Bayle's Diktionnaire bin ich vor etwa drei Jahren u. A. auf den hervorragenden Franziskanermönch R. P. \Name{Emanuel Maignan} aus Toulouse (Cursus philosophicus, Lugduni, 1673) aufmerksam geworden, der dem kategorematischen Unendlichen eine sehr weite Sphäre zuweist. Darin schließt sich ihm an sein Schüler, der Franziskaner R. P. \Name{Joh. Saguens} (M. v. dessen Werk: De perfectionibus divinis, Coloniae 1718). Von den Nominalisten (im Anschluß an \Name{Avicenna}) soll der weitaus größte Teil die „unendliche Zahl“ behauptet haben. Dasselbe wird den \Sp{Scotisten} nachgesagt. Der R. P. T. \Name{Pesch} führt in seinen inst. phil. nat. § 409 unter den Verteidigern der Möglichkeit der unendlichen Zahlen auch folgende Autoren an: \Name{Gabriel Vasquez} (Comm. in Summ. p. 1, d. 26, c. 1), \Name{Hurtado} (Phys. d. 13, § 16), \Name{Arriaga} (Phys. d. 13, n. 32) und \Name{Oviedo} (Phys. controv. 14, punct. 4, n. 6; punct. 5). Einen vermittelnden Standpunkt findet man bei den \Name{Conimbricenses} (Phys. l. 3, c. 8, q. 2) und bei \Sp{Amicus} (Phys. tr. 18, q. 6, dub. 2).

Ad p. 120, Z. 3 v. o.

Die Cardinalzahl \(\bar{\bar{M}}\) einer Menge \(M\) bleibt nach 1 ungeändert dieselbe, wenn an Stelle der Elemente \(m,\penalty300  m',\penalty300  m'',\penalty300  \ldots\) von \(M\) andere Dinge substituirt werden. Ist nun \(M \sim M_1\), so existirt ein Zuordnungsgesetz, durch welches den Elementen \(m,\penalty300  m',\penalty300  m'',\penalty300  \ldots\) von \(M\) die Elemente \(m_1,\penalty300  m_1',\penalty300  m_1'',\penalty300  \ldots\) von \(M_1\) entsprechen; man kann sich an die Stelle der Elemente \(m,\penalty300  m',\penalty300  m'',\penalty300  \ldots\) in \(M\) mit einem Male die Elemente \(m_1,\penalty300  m_1',\penalty300  m_1'',\penalty300  \ldots\) von \(M_1\) substituirt denken; dadurch geht die Menge \(M\) in \(M_1\) über und da bei diesem Übergange an der Cardinalzahl nichts geändert wird, so ist: \(\bar{\bar{M}}_1 = \bar{\bar{M}}\).

Die Umkehrung dieses Satzes ergiebt sich aus der Bemerkung, daß zwischen den Elementen einer Menge \(M\) und den Einsen ihrer Cardinalzahl \(\bar{\bar{M}}\) ein gegenseitig eindeutiges und vollständiges Zuordnungsverhältnis besteht; so daß wir sagen können, es ist: \(M \sim \bar{\bar{M}}\). Hat man daher zwei Mengen \(M\) und \(M_1\) mit \NFolio{P91b}{266}\Sp{gleicher} Cardinalzahl, so ist letztere sowohl der Menge \(M\), wie auch der Menge \(M_1\) äquivalent; folglich sind auch \(M\) und \(M_1\) äquivalent; denn es besteht der Satz: sind zwei Mengen einer dritten äquivalent, so sind sie auch untereinander äquivalent.

Ad p. 122, Z. 1 v. o.

Der Beweis dieses Satzes muß sorgfältigst geführt werden; denn gerade wegen seiner fundamentalen Einfachheit und weil er für selbstverständlich gehalten wird, liegt hier die Gefahr einer Erschleichung besonders nahe.

Sein Sinn ist dieser: ist \(M\) eine \Sp{endliche} Menge, \(M'\) ein Bestandteil von \(M\), so sind \(M\) und \(M'\) \Sp{nicht} äquivalent.

Unter einer \Sp{endlichen} Menge verstehen wir eine solche \(M\), welche aus \Sp{einem} ursprünglichen Element durch successive Hinzufügung neuer Elemente derartig hervorgeht, daß auch \Sp{rückwärts} aus \(M\) durch \Sp{successive} Entfernung der Elemente \Sp{in umgekehrter Ordnung} das ursprüngliche Element gewonnen werden kann.

Ich schicke folgenden allgemeinen, höchst einleuchtenden \Sp{Hilfssatz} voraus: sind irgend zwei Mengen \(M\) und \(N\) äquivalent, so können sie (im Allgemeinen auf viele Weisen) so in gegenseitig eindeutige und vollständige Zuordnung gebracht werden, daß bei \Sp{dieser} Zuordnung einem beliebig vorgegebenen Elemente \(m\) von \(M\) ein ebenso beliebig gewähltes Element \(n\) von \(N\) entspricht.

Und nun wird zum Beweise des in Rede stehenden Satzes ein \Sp{vollständiges Induktionsverfahren} eingeleitet.

Man setze eine Menge \(M\) voraus, welche keinem ihrer Bestandteile äquivalent ist; ich will zeigen, daß alsdann auch die aus \(M\) durch Hinzufügung \Sp{eines} neuen Elements \(l\) hervorgehende Menge \(M + l\) \Sp{dieselbe Eigenschaft} hat, mit keinem \Sp{ihrer} Bestandteile äquivalent zu sein. Sei \(N\) irgend ein Bestandteil von \(M + l\), so kann er zwei Fälle darbieten. 1) Es gehört das Element \(l\) mit zu \(N\), so daß \(N = N' + l\). \(N'\) ist dann offenbar auch Bestandteil von \(M\). Wäre nun \(N \sim M + l\), so könnte nach obigem \Sp{Hilfssatze} zwischen den Mengen \(N\) und \(M + l\) eine solche gegenseitig eindeutige und vollständige Korrespondenz hergestellt \NFolio{P91b}{267}werden, daß das Element \(l\) von \(N\) dem Element \(l\) von \(M + l\) entspricht; durch diese Zuordnung würde auch eine Zuordnung zwischen \(N'\) und \(M\) hergestellt sein und es wäre \(M\) seinem Bestandteil \(N'\) äquivalent, gegen unsere Voraussetzung. 2) Es gehört \(l\) nicht mit zu \(N\); dann ist \(N\) nicht nur Bestandteil von \(M + l\), sondern auch von \(M\). Wäre in diesem Falle \(N \sim M + l\), so nehme man \Sp{irgend eine} gegenseitig eindeutige und vollständige Zuordnung der beiden Mengen \(M + l\) und \(N\) und es möge bei derselben dem Elemente \(l\) von \(M + l\) das Element \(n\) von \(N\) entsprechen. Ist \(N = N' + n\), so wäre durch diese Zuordnung auch eine gegenseitig eindeutige und vollständige Korrespondenz zwischen \(N'\) und \(M\) hergestellt, was, da auch hier \(N'\) Bestandteil von \(M\) ist, gegen die gemachte Voraussetzung streitet, wonach \(M\) keinem ihrer Bestandteile äquivalent ist.

Der in Rede stehende Satz ist unmittelbar einleuchtend für den Fall einer aus zwei Elementen bestehenden Menge. Vermöge des soeben Bewiesenen wird die Richtigkeit desselben auf \Sp{jede endliche} Menge übertragen.

Als \Sp{durchaus wesentliches} Merkmal \Sp{endlicher} Mengen muß es angesehen werden, daß eine solche \Sp{keinem ihrer Bestandteile} äquivalent ist. Denn eine aktual unendliche Menge ist \Sp{immer} so beschaffen, daß auf mehrfache Weise ein Bestandteil von ihr bezeichnet werden kann, der ihr äquivalent ist.

Ad p. 125, Z. 20 v. o.

In den Nummern 1--8 dieses Abschnittes sind die Fundamente der allgemeinen, finiten sowohl wie transfiniten, Kardinalzahlenlehre in möglichster Kürze gelegt\Sic{c256} Zur Vervollständigung will ich noch Einiges inbezug auf die \Sp{endlichen} Kardinalzahlen hinzufügen. Unter einer \Sp{endlichen} Kardinalzahl verstehe ich eine solche, welche einer \Sp{endlichen} Menge in der Weise entspricht, wie dies in den Nummern 1--3 erklärt worden ist. Was hierbei unter einer \Sp{endlichen Menge} verstanden werden muß, findet sich in der Note zu Nr. 7, pag. 51\Sic{c257}. Hiernach hebe ich zunächst hervor, daß jede endliche (ebenso wie jede transfinite) Kardinalzahl für sich eine \Sp{durchaus unabhängige} ideale Existenz \NFolio{P91b}{268}und Stellung hat mit Bezug auf alle die anderen Kardinalzahlen. Zur Bildung des Allgemeinbegriffs „fünf“ bedarf es \Sp{nur} einer Menge (z. B. der vollzähligen Finger meiner rechten Hand), welcher diese Kardinalzahl zukommt; der Abstraktionsakt mit Bezug auf die Beschaffenheit und Ordnung, in welcher diese wohlunterschiedenen Dinge mir entgegentreten, bewirkt oder vielmehr weckt in meinem Geiste den Begriff „fünf“. Es ist also die „fünf“ an und für sich unabhängig von der „vier“ oder „drei“ und von irgend welcher andern Zahl. Jede Zahl ist ihrem Wesen nach ein \Sp{einfacher} Begriff, in welchem eine Mannigfaltigkeit von Einsen organisch-einheitlich \Sp{in spezieller Weise} zusammengefaßt ist, so daß darin die verschiedenen Einsen, sowie auch die aus ihrer teilweisen Zusammenfassung hervorgehenden Zahlen \Sp{virtuelle} Bestandteile sind. Der Umstand, daß, nach der in Nr. 5 gegebenen Summendefinition, die Gleichung:
\[\bar{5} = \bar{2} + \bar{3}\]
besteht, \Sp{darf uns nicht zu der Annahme verleiten}, als seien in dem Begriff \(\bar{5}\) die Begriffe \(\bar{2}\) und \(\bar{3}\) als Teile \Sp{real} enthalten; wäre dies der Fall, so würde nimmermehr \(\bar{5}\) auch \(= \bar{1} + \bar{4}\) sein können. Wohl aber lassen sich \(\bar{1}\), \(\bar{2}\), \(\bar{3}\) und \(\bar{4}\) als \Sp{virtuelle Bestandteile} von \(\bar{5}\) bezeichnen, wenn hierunter nichts Anderes verstanden wird, als daß in jeder \Sp{konkreten} Menge \(M\) von der Kardinalzahl \(\bar{5}\) sich Teilmengen \(M'\) vorfinden, denen die Kardinalzahlen \(\bar{1}\), \(\bar{2}\), \(\bar{3}\) oder \(\bar{4}\) entsprechen. Jene Gleichung hat also die Bedeutung einer bestimmten \Sp{idealen Beziehung} der drei für sich bestehenden Kardinalzahlen \(\bar{2}\), \(\bar{3}\) und \(\bar{5}\) und dieser idealen Beziehung entspricht als Korrelat die \Sp{Thatsache}, daß jede \Sp{konkrete} Menge von der Kardinalzahl \(\bar{5}\) aus zwei Teilmengen \Sp{real} zusammengesetzt werden kann, welchen die Kardinalzahlen \(\bar{2}\) und \(\bar{3}\) entsprechen.

\Sp{Analog sind alle zwischen Kardinalzahlen bestehenden, auf Grund der Definitionen in Nr.} 1--6 \Sp{aufgebauten Gleichungen und Ungleichheiten zu deuten; sie stellen feste ideale Beziehungen und Gesetze unter Zahlbegriffen dar, die ihr Korrelat und in} \NFolio{P91b}{269}\Sp{gewissem Sinne, nämlich für unsre menschliche Erkenntnisweise, ihr Fundament in bestimmten Beziehungen konkreter Mengen haben}.

Unter den gesetzmäßigen Beziehungen, welche, in mannichfaltigst umschlungener Verkettung, das Reich der endlichen Kardinalzahlen zu einem idealen, organischen Ganzen verbinden, verdient diejenige zunächst hervorgehoben \Sic{c258}werden, durch welche wir, nach der in Nr. 4 gegebenen Definition (man berücksichtige hierbei auch die Note, pag. 50\Sic{c259}, zu Nr. 7), von \Sp{je zwei verschiedenen} Kardinalzahlen \(\mathfrak{a}\) und \(\mathfrak{b}\) die eine als die kleinere, die andre als die größere zu bezeichnen haben. Hat man noch eine dritte \(\mathfrak{c}\), so beweist man leicht, daß, wenn: \(\mathfrak{a} < \mathfrak{b}\) und \(\mathfrak{b} < \mathfrak{c}\), alsdann auch immer \(\mathfrak{a} < \mathfrak{c}\) ist.

Die \Sp{Gesamtheit aller endlichen Kardinalzahlen} bildet also, wenn in ihr die kleineren Zahlen einen niedrigeren Rang erhalten, als die größeren, \Sp{in dieser Rangordnung} das, was ich eine \Sp{einfach geordnete Menge} nenne. Doch noch mehr; sie stellt sich uns in \Sp{dieser Rangordnung} als eine \Sp{wohlgeordnete Menge} (M. v. Grundlagen e. allg. Mannigfaltigkeitslehre, pag. 4) vor. Denn wir haben hier ein \Sp{dem Rang nach niedrigstes Element}, die kleinste Kardinalzahl \(\bar{1}\) und eine, auf jede endliche Kardinalzahl \(\bar{\nu}\), \Sp{dem Range}, d. h. hier der Größe nach, nächstfolgende endliche Kardinalzahl \(\bar{\nu} + \bar{1}\). So erhalten wir die \Sp{Gesamtheit aller endlichen Kardinalzahlen} in der sogenannten \Sp{natürlichen endlosen Folge}:
\[\bar{1}, \bar{2}, \bar{3}, \ldots, \bar{\nu}, \ldots,\]
in welcher Folge sie eine \Sp{wohlgeordnete Menge vom Ordnungstypus} \(\omega\) darstellt.

Die Endlosigkeit dieser Folge giebt den Beweis, daß die Gesamtheit aller endlichen \Sp{Zahlen}, als \Sp{ein Ding für sich} betrachtet, eine \Sp{aktual unendliche Menge}, ein \Sp{Transfinitum}, ist. \Sp{Denn für die Behauptung, daß eine Menge aktual unendlich sei, ist die Bestimmtheit aller ihrer Elemente, sowie das Größersein der Anzahl \NFolio{P91b}{270}derselben im Vergleich mit jeder endlichen Zahl das allein Wesentliche; nicht aber ist erforderlich, daß die Menge in irgend einer Form durch ein letztes, zu ihr gehöriges Glied begrenzt sei}. \Sp{Abgegrenzt ist eine Menge vollkommen schon dadurch, daß alles zu ihr Gehörige in sich bestimmt und von allem nicht zu ihr Gehörigen wohl unterschieden ist}. Dies stimmt vollkommen mit demjenigen überein, was S. Augustin, in dem, pag. 32\Sic{c260} abgedruckten Kapitel seiner Hauptschrift de Civitate Dei, lib. XII, cap. 19 sagt: „Ita vero suis quisque numerus proprietatibus terminatur, ut nullus eorum par esse cuicumque alteri possit. Ergo et dispares inter se atque diversi sunt, et \Sp{singuli quique finiti sunt, et omnes infiniti sunt}.“

Bietet sich solcherweise die Anordnung: \(\bar{1},\penalty300  \bar{2},\penalty300  \bar{3},\penalty300  \ldots,\penalty300  \bar{\nu},\penalty300  \ldots\) der endlichen Kardinalzahlen wie von \Sp{selbst} dar und ist dies der Grund, warum sie allgemein die Benennung der „natürlichen Folge der ganzen Zahlen“ erhalten hat, so darf darum nicht übersehen werden, daß diese gesetzmäßige Repräsentation der Menge \((\bar{\nu})\), bei der vorhin hervorgehobenen \Sp{idealen Unabhängigkeit jeder Zahl von allen anderen und wegen der Mannichfaltigkeit von Beziehungen der Zahlen untereinander, nur eine von unzählig vielen möglichen gesetzmäßigen Zusammenfassungen und Anordnungen aller endlichen Kardinalzahlen} ist; so daß es in gewissem Sinne wohl als willkürlich bezeichnet werden muß, wenn gerade diese, \Sp{auf die Größenbeziehung basirende} Rangordnung der endlichen Kardinalzahlen die „natürliche Folge“ derselben genannt worden ist. Später werden wir sehen, daß auch die Gesamtheit \Sp{aller Kardinalzahlen oder Mächtigkeiten} (der endlichen und der überendlichen), wenn man sie sich nach ihrer Größe geordnet denkt, eine \Sp{wohlgeordnete} Menge bildet.

\selectlanguage{german}\frenchspacing
\UnitStart{P92}{1}{1888. Lehre vom Transfiniten, Schluß}{1}
\Source{Zeitschrift für Philosophie und philosophische Kritik 92 (1888), pp. 240–265}
\NFolio{P92}{240}\ChapTitle{Mitteilungen zur Lehre vom Transfiniten.}
\Center{Von}
\Center{Georg Cantor.}
\Center{(Fortsetzung des Abschnittes VIII und Schluß des Aufsatzes.\Fn{Vergl. \Go{de-f-P91a-81}{Bd. 91, p. 81} u. 252.})}
Um die \Sp{Kardinalzahlenlehre}, für welche in den acht ersten Nummern dieses Abschnitts VIII die obersten Begriffsbestimmungen gegeben worden sind, in das Gebiet des \Sp{Transfiniten} sicher hinüberzuführen und dort zu strenger Ausbildung zu bringen, ist man, wie ich im Abschnitt I angedeutet habe, auf die Heranziehung der transfiniten \Sp{Ordnungszahlen} angewiesen, welche selbst nur spezielle Formen der \Sp{Ordnungstypen} oder \Sp{Idealzahlen} (ἀριθμοὶ νοηθοὶ\Sic{c261} oder εἰδητικοὶ) sind. Die transfiniten \Sp{Ordnungszahlen} sind nämlich nichts Anderes, als Typen derjenigen unendlichen einfach geordneten Mengen, welche von mir wohlgeordnete Mengen genannt worden sind. (M. v. Grundlagen e. allg. Mannigfaltigkeitsl. p. 4.) In den folgenden Nummern dieses Abschnittes VIII. entwickele ich daher zunächst die Prinzipien der allgemeinen Theorie der Ordnungstypen und es sollen alsdann in einem spätern Aufsatze die Grundzüge der speziellen Theorie der Ordnungszahlen, nebst ihrer Anwendung auf die Kardinalzahlenlehre folgen.

\ShortRule
9. Stellen wir uns, wie in Nr. 1 dieses Abschnitts, eine bestimmte Menge \(M\) vor, die aus gegebenen, wohlunterschiedenen Elementen \(E,\penalty300  E',\penalty300  E'',\penalty300  \ldots\) besteht, welche konkrete Dinge oder abstrakte Begriffe (letztere aber, ebenso wie jene, im Sinne von uns gegenüberstehenden Objekten gedacht) sein können; sie mögen nach \(n\)\Fn{\(n\) hat hier die Bedeutung einer endlichen Kardinalzahl, mit Einschluß von \(n = 1\).} von einander unabhängigen Beziehungen, welche ich \Sp{Richtungen} (dieses Wort nicht bloß im geometrischen, sondern in allgemeinerem Sinne verstanden) nennen will, \Sp{geordnet} sein. Diese \(n\) Richtungen mögen als \(1^{\text{te}}\)., \(2^{\text{te}}\)., \(\ldots\), \(\nu^{\text{te}}\)., \(\ldots\) \(n^{\text{te}}\). Richtung \NFolio{P92}{241}unterschieden werden. Eine solche Menge \(M\) nennen wir eine \(n\)-\Sp{fach geordnete Menge}.

Zum genauen Verständnis dieses Begriffs heben wir die folgenden Eigenschaften und Bestimmungen desselben hervor.

Sind \(E\) und \(E'\) \Sp{irgend zwei} Elemente von \(M\), so besteht unter ihnen \Sp{nach jeder der} \(n\) \Sp{Richtungen} ein bestimmtes Verhältnis des \Sp{niederen}, \Sp{gleichen} oder \Sp{höheren Ranges} (des πρότερον καὶ ὕστερον κατά\Sic{c262} τάξιν). Bedienen wir uns der gebräuchlichen Bezeichnungen \(<, =, >\) für das Kleiner-, Gleich- und Größersein zur Andeutung dieser drei \Sp{Rangverhältnisse}, so wird also, wenn \(\nu\) eine der Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots n\) bedeutet, nach der \(\nu^{\text{ten}}\) Richtung \(E\) entweder \(<\), oder \(=\), oder \(>\) als \(E'\) sein. Für \Sp{verschiedene} Richtungen kann das Rangverhältnis von \(E\) zu \(E'\) übereinstimmen oder differiren.

Sind \(E\), \(E'\) und \(E''\) \Sp{irgend welche} drei Elemente von \(M\) und bestehen nach der \(\nu^{\text{ten}}\) Richtung die Beziehungen:
\[E \leqq E' \text{ und } E' \leqq E'',\]
so ist \Sp{nach derselben} \(\nu^{\text{ten}}\) Richtung auch immer:
\[E \leqq E'',\]
wobei hier das Zeichen \(=\),\Sic{c263} \Sp{dann und nur dann} gültig ist, wenn es in den \Sp{beiden} vorangehenden Relationen Geltung hat.

Dies sind die Voraussetzungen, unter denen ich eine gegebene Menge \(M\) eine \(n\)-\Sp{fach geordnete Menge mit Bezug auf jene} \(n\) \Sp{Ordnungsrichtungen, letztere in einer bestimmten Reihenfolge als} \(1^{\text{te}}\), \(2^{\text{te}}\), \(\ldots\) \(n^{\text{te}}\) \Sp{Richtung gedacht}, nenne.

Zur Erläuterung führe ich einige Beispiele von mehrfach geordneten Mengen an, bei denen die Rangordnung der Elemente nach mehreren Richtungen durch \Sp{Natur} oder \Sp{Kunst} gegeben ist.

\Sp{Erstes Beispiel}. Im \Sp{Raume} seien \(m\) bestimmte Punkte irgend wie gelegen. Bezieht man sie in der üblichen Weise auf ein dreiaxiges, orthogonales Koordinatensystem, setzt die \(x\)-axe als erste, die \(y\)-axe als zweite und die \(z\)-axe als dritte Ordnungsrichtung fest und läßt demgemäß das Rangverhältnis von je zwei Punkten \(E\) und \(E'\) nach der \(1^{\text{ten}}\), \(2^{\text{ten}}\) und \(3^{\text{ten}}\) Richtung durch die \NFolio{P92}{242}Größenbeziehung resp. ihrer Koordinaten \(x\) und \(x'\), \(y\) und \(y'\), \(z\) und \(z'\) bestimmt sein, so ist hiermit unser aus \(m\) Punkten bestehendes Punktsystem als eine \Sp{dreifach geordnete Menge} aufgefaßt. Auf die Entfernungen und sonstigen geometrischen Beziehungen der \(m\) Punkte kommt es bei dieser Auffassung gar nicht an; nur die gegenseitige Rangordnung der \(m\) Punkte nach den drei Ordnungsrichtungen ist hier wesentlich.

\Sp{Zweites Beispiel}\Sic{c264} Ebenso lassen sich \(m\) Punkte in einer \Sp{Ebene}, unter Zugrundelegung eines zweiaxigen orthogonalen Koordinatensystems als eine \Sp{zweifach geordnete Menge} auffassen, wobei wiederum die Entfernungen und sonstigen geometrischen Beziehungen der \(m\) Punkte nicht in Betracht kommen.

\Sp{Drittes Beispiel}. Man nehme ein \Sp{Tonstück}, sei es eine einfache Melodie oder ein komplizirtes musikalisches Kunstwerk, etwa eine Symphonie oder ein Oratorium. Dasselbe setzt sich aus einer bestimmten Zahl \(m\) verschiedener Töne zusammen, die nach vier von einander unabhängigen Richtungen geordnet sind.

Als \Sp{erste} Richtung nehme man die \Sp{Folge} der Töne in der \Sp{Zeit}; in dieser Beziehung erhalten die beiden Töne \(E\) und \(E'\) gleichen Rang, wenn sie gleichzeitig erfolgen oder, wie man sich ausdrückt, einem Akkord angehören, andernfalls \(E\) einen niederen oder höheren Rang als \(E'\) hat, je nachdem \(E\) früher oder später als \(E'\) eintritt.

Die \Sp{zweite} Richtung werde von der \Sp{Dauer}, welche jeder Ton für sich in der Zeit hat, bestimmt, so daß in dieser Beziehung zwei Töne \(E\) und \(E'\) gleichen Rang erhalten, wenn sie gleiche Dauer haben, wogegen der Rang von \(E\) hier niedriger oder höher ist, als der von \(E'\), je nachdem die Dauer von \(E\) kleiner oder größer ist, als die von \(E'\).

Die \Sp{dritte} Richtung sei durch die \Sp{Höhe} der Töne gegeben, so daß hier \(E\) und \(E'\) gleichen Rang haben, wenn sie von gleicher Höhe sind, hingegen \(E\) niederen oder höheren Rang als \(E'\) erhält, je nachdem \(E\) tiefer oder höher ist als \(E'\).

Endlich werde die \Sp{vierte} Ordnungsrichtung in analogem Sinne durch die \Sp{Intensität} der Töne bestimmt. So aufgefaßt \NFolio{P92}{243}stellt demnach jedes Tonstück eine \Sp{vierfach geordnete Menge} vor.

\Sp{Viertes Beispiel}. Betrachten wir ein Gemälde und fassen darin \(m\) bestimmte Punkte ins Auge, etwa so viele und solche, daß sie in der Entfernung, von welcher aus das Bild gesehen wird, den Eindruck des kontinuirlichen Ganzen hervorbringen. Beziehen wir das Bild auf eine horizontale und vertikale Richtung, als auf ein zweiaxiges Koordinatensystem, so läßt es sich nach folgenden Gesichtspunkten als eine \Sp{vierfach geordnete Menge} auffassen.

Die \(x\)-koordinaten mögen zur Bestimmung der \Sp{ersten}, die \(y\)-koordinaten zur Bestimmung der \Sp{zweiten} Ordnungsrichtung dienen. Die \Sp{dritte} Richtung werde durch die \Sp{Farbe} der Punkte gegeben, so daß zwei Punkte \(E\) und \(E'\) in dieser Richtung gleichen Rang haben, wenn sie von gleicher Farbe sind, dagegen \(E\) niedrigeren oder höheren Rang als \(E'\) einnimmt, je nachdem der Farbe von \(E\) eine kleinere oder größere Wellenlänge entspricht, als derjenigen von \(E'\). Endlich bestimme die \Sp{Farbenintensität} der \(m\) Punkte die \Sp{vierte} Ordnungsrichtung.

In diesen vier Beispielen haben wir \Sp{endliche}, d. h. aus einer endlichen Zahl von Elementen zusammengesetzte mehrfach geordnete Mengen in Betracht gezogen. Unser Begriff bezieht sich aber auch auf Mengen mit einer \Sp{unendlichen Zahl} von Elementen; es handelt sich dann jedoch immer nur um \Sp{Aktualunendliches}, da nur solche Mengen ein Interesse für uns haben, die in sich bestimmt sind und von welchen daher sämtliche Elemente als fertig zusammen bestehend gedacht werden müssen. Das potenziale Unendliche kommt hier nicht zur Geltung, weil es, seinem Begriffe nach, nur auf unbestimmte, resp. veränderliche Dinge bezogen werden kann.

So können wir beispielsweise \Sp{alle} diejenigen Punkte des Raumes in's Auge fassen, bei denen, unter Zugrundelegung eines dreiaxigen, orthogonalen Koordinatensystems, alle drei Koordinaten rationales Verhältnis zur Längeneinheit haben; sie bilden, wenn, wie im ersten Beispiel, die Größe ihrer Koordinaten zur Bestimmung \NFolio{P92}{244}ihrer Rangordnung verwendet wird, eine bestimmte \Sp{dreifach geordnete aktualunendliche Punktmenge}.

Nach diesen Erläuterungen gehe ich ohne Weiteres zur Erklärung dessen über, was ich den \Sp{Ordnungstypus} oder die \Sp{Idealzahl} einer geordneten Menge nenne.

\Sp{Sei} \(M\) \Sp{irgend eine bestimmte, aus einer endlichen oder aktual unendlichen Zahl von Elementen} \(E,\penalty300  E',\penalty300  E'',\penalty300  \ldots\) \Sp{bestehende} \(n\)-\Sp{fach geordnete Menge}. \Sp{Abstrahiren wir an ihr von der Beschaffenheit der Elemente, unter Beibehaltung ihrer Rangordnung nach den} \(n\) \Sp{verschiedenen Richtungen, so wird in uns ein intellektuales Bild, ein Allgemeinbegriff (universale) erzeugt, welchen ich den der Menge} \(M\) \Sp{zukommenden} \(n\)-\Sp{fachen Ordnungstypus oder auch die der Menge} \(M\) \Sp{entsprechende Idealzahl nenne und mit} \(\bar{M}\) \Sp{bezeichne}.

Es entspricht also jedem Punktsystem im Raume (im Sinne des 1. Beispiels) ein dreifacher, jedem Punktsystem in der Ebene (im Sinne des 2. Beispiels) ein zweifacher, jeder Punktmenge in der geraden Linie ein einfacher \Sp{bestimmter} Ordnungstypus, während einem Tonstück (unserm 3. Beispiel gemäß) und einem Gemälde (in der Auffassung unseres 4. Beispiels) bestimmte vierfache Ordnungstypen zukommen. Ist es daher nicht undenkbar, daß einem Tonstück und einem Gemälde zufällig ein und derselbe Ordnungstypus zu Grunde liege, so sieht man hieraus, wie unter Umständen die heterogensten Dinge durch das \Sp{gemeinsame Band der Idealzahlen} verbunden sein können.

10. Fassen wir den aus einer geordneten Menge \(M\) vermöge des beschriebenen Abstraktionsakts gewonnenen Ordnungstypus \(\bar{M}\) genauer in's Auge.

Den einzelnen Elementen \(E,\penalty300  E',\penalty300  E'',\penalty300  \ldots\) der Menge \(M\) entsprechen in ihrem Ordnungstypus \(\bar{M}\) lauter \Sp{Einsen} \(e = 1\), \(e' = 1\), \(e'' = 1, \ldots\), die als solche zwar alle gleich sind, sich aber durch ihre Stellung innerhalb des Ordnungstypus \(\bar{M}\) von einander \NFolio{P92}{245}unterscheiden; es herrscht unter ihnen dieselbe Rangordnung wie unter den Elementen der Menge \(M\).

Wir haben uns daher unter einem \(n\)-fachen Ordnungstypus das \Sp{ideale Paradigma} einer \(n\)-fach geordneten Menge, gewissermaßen eine \(n\)-\Sp{dimensionale ganze reale Zahl}, d. h. eine begriffliche, organisch-einheitliche Zusammenfassung von \Sp{Einsen} \(e = 1\), \(e' = 1\), \(e'' = 1, \ldots\) zu denken, die nach \(n\) verschiedenen und von einander unabhängigen Beziehungen, welche auch hier Richtungen genannt werden sollen, geordnet sind. Nimmt man \Sp{irgend welche} zwei von diesen Einsen \(e\) und \(e'\), so hat nach der \(\nu^{\text{ten}}\) Richtung (für \(\nu = 1, 2, \ldots n\)) \(e\) entweder gleichen Rang mit \(e'\), oder es ist der Rang von \(e\) niedriger, oder er ist höher, wie derjenige von \(e'\). Das Rangverhältnis derselben zwei Einsen \(e\) und \(e'\) kann nach der \(\nu^{\text{ten}}\) und nach einer andern \(\mu^{\text{ten}}\) Richtung übereinstimmen oder differiren. Sind \(e\), \(e'\), \(e''\) \Sp{irgend welche} drei jener Einsen und hat man nach der \(\nu^{\text{ten}}\) Richtung:
\[e \leqq e' \text{ und } e' \leqq e'',\]
so ist nach derselben \(\nu^{\text{ten}}\) Richtung:
\[e \leqq e'',\]
wo das Zeichen \(=\) dann und nur dann gilt, wenn in \Sp{beiden} vorangehenden Relationen das Zeichen \(=\) Geltung hat.\Fn{Ich erinnere daran, daß hier (M. v. Nr. 9) die Zeichen \(<\), \(=\) und \(>\) zur Angabe von \Sp{Rangverhältnissen} verwandt werden.}

Ich nenne den Ordnungstypus einen \Sp{reinen Ordnungstypus}, wenn \Sp{je zwei} seiner Einsen \(e\) und \(e'\) \Sp{zum wenigsten nach einer} der \(n\) Richtungen \Sp{verschiedenen Rang} haben.

Andernfalls nenne ich ihn einen \Sp{gemischten Ordnungstypus}; bei diesem vereinigen sich die Einsen zu bestimmten Gruppen, so daß die einer und derselben Gruppe angehörigen Einsen \Sp{nach allen} \(n\) \Sp{Richtungen} gleichen Rang haben und daher zu einer \Sp{bestimmten Kardinalzahl} zusammenfließen, während die, verschiedenen Gruppen angehörigen Einsen zum wenigsten nach einer der \(n\) Richtungen verschiedenen Rang haben.

\NFolio{P92}{246}\Sp{Jeder gemischte Ordnungstypus geht folglich aus einem bestimmten reinen Ordnungstypus dadurch hervor, daß in letzteren\Sic{c265} an Stelle der Einsen gewisse Kardinalzahlen substituirt werden}.

Es erhebt sich nun die Frage, \Sp{wann} zwei verschiedene \(n\)-fach geordnete Mengen \(M\) und \(N\) \Sp{einen und denselben Ordnungstypus} haben und \Sp{wann nicht}? Zur Beantwortung derselben bedienen wir uns des Beziehungsbegriffs der \Sp{Ähnlichkeit geordneter Mengen}.

\Sp{Zwei} \(n\)-\Sp{fach geordnete Mengen} \(M\) \Sp{und} \(N\) \Sp{werden ähnlich genannt, wenn es möglich ist, sie gegenseitig eindeutig und vollständig, Element für Element, einander so zuzuordnen, daß, wenn} \(E\) \Sp{und} \(E'\) \Sp{irgend zwei Elemente von} \(M\), \(F\) \Sp{und} \(F'\) \Sp{die beiden entsprechenden Elemente von} \(N\) \Sp{sind, alsdann für} \(\nu = 1, 2, \ldots n\) \Sp{das Rangverhältnis von} \(E\) \Sp{zu} \(E'\) \Sp{nach der} \(\nu^{\text{ten}}\) \Sp{Richtung innerhalb der Menge} \(M\) \Sp{genau dasselbe ist, wie das Rangverhältnis von} \(F\) \Sp{zu} \(F'\) \Sp{nach der} \(\nu^{\text{ten}}\) \Sp{Richtung innerhalb der Menge} \(N\). \Sp{Wir wollen eine derartige Zuordnung von zwei einander ähnlichen Mengen eine Abbildung der einen auf die andere nennen}.

Die Ähnlichkeit zweier Mengen \(M\) und \(N\) werde durch folgende Formel ausgedrückt:
\[M \simeq N\]

Wir können nun die aufgeworfene Frage durch folgenden Satz beantworten:

\Sp{Zwei} \(n\)-\Sp{fach geordnete Mengen} \(M\) \Sp{und} \(N\) \Sp{haben dann und nur dann einen und denselben Ordnungstypus, wenn sie ähnlich sind; in Zeichen: wenn} \(M \simeq N\), \Sp{so ist} \(\bar{M} = \bar{N}\) \Sp{und umgekehrt: wenn} \(\bar{M} = \bar{N}\), \Sp{so ist} \(M \simeq N\).

Beide Teile dieses Doppelsatzes ergeben sich leicht durch Zurückgehen auf die Begriffe des Ordnungstypus und der Ähnlichkeit geordneter Mengen in analoger Weise, wie wir in Nr. 3 dieses \NFolio{P92}{247}Abschnitts VIII den Satz bewiesen haben, daß zwei Mengen dann und nur dann gleiche Kardinalzahl haben, wenn sie äquivalent sind.

\Sp{Der Ordnungstypus einer gegebenen} \(n\)-\Sp{fach geordneten Menge} \(M\) \Sp{ist also derjenige Allgemeinbegriff, unter welchem die Menge} \(M\) \Sp{und alle ihr ähnlichen Mengen stehen, der aber sonst keine anderen Dinge unter sich begreift, so daß sein Umfang durch} \(M\) \Sp{und die} \(M\) \Sp{ähnlichen Mengen genau bestimmt ist}.

Die Ähnlichkeit zweier Mengen \(M\) und \(N\) begründet, wie man unmittelbar sieht (V. Nr. 2) auch ihre Äquivalenz, während umgekehrt äquivalente Mengen nicht ähnlich zu sein brauchen.

Wir können daher sagen:

\Sp{Haben zwei geordnete Mengen} \(M\) \Sp{und} \(N\) \Sp{einen und denselben Ordnungstypus, so kommt ihnen auch immer eine und dieselbe Kardinalzahl zu; in Zeichen: ist} \(\bar{M} = \bar{N}\), \Sp{so hat man auch}: \(\bar{\bar{M}} = \bar{\bar{N}}\).

Die Kardinalzahl einer geordneten Menge \(M\) ist daher immer auch die Kardinalzahl ihres Ordnungstypus \(\bar{M}\) und geht aus letzterem durch die Abstraktion von der eigentümlichen Rangordnung seiner Einsen hervor. Ist \(\alpha\) ein Zeichen für den Ordnungstypus \(\bar{M}\), so sei \(\bar{\alpha}\) ein Zeichen für die Kardinalzahl \(\bar{\bar{M}}\). In diesem Sinne haben wir in den Nummern 1--8 dieses Abschnitts die Zeichen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  \nu,\penalty300  \ldots\) für die endlichen \Sp{Ordnungszahlen}, dagegen die Zeichen \(\bar{1},\penalty300  \bar{2},\penalty300  \bar{3},\penalty300  \ldots,\penalty300  \bar{\nu},\penalty300  \ldots\) für die endlichen \Sp{Kardinalzahlen} gebraucht.

Je nachdem die Kardinalzahl einer Menge endlich oder transfinit ist, nennen wir die Menge selbst und ihren Ordnungstypus endlich oder transfinit.

Bei zwei \Sp{transfiniten} \(n\)-fach geordneten Mengen kann es, wenn sie ähnlich sind, vorkommen, daß es nicht bloß eine Abbildung der einen auf die andere, sondern deren mehrere, ja sogar unendlich viele Abbildungen derselben zwei ähnlichen Mengen auf einander giebt; in diesen Fällen läßt jede Menge des entsprechenden Ordnungstypus sich in mehrfacher Weise auf sich selbst abbilden \NFolio{P92}{248}und ebenso können wir von dem betreffenden Ordnungstypus sagen, daß er sich selbst auf mehrfache Weise ähnlich ist. Hat man es mit \Sp{endlichen} \(n\)-fach geordneten Mengen von \Sp{reinem} Ordnungstypus zu thun, so existirt für je zwei ähnliche Mengen immer nur \Sp{eine einzige Abbildung}. Diese Eigenschaft ist jedoch nicht auf endliche Mengen beschränkt; es giebt auch Klassen von transfiniten geordneten Mengen, die \Sp{nur eine} Abbildung von zwei ähnlichen Mengen zulassen und dazu gehören beispielsweise alle diejenigen \Sp{einfach geordneten} Mengen, welche ich \Sp{wohlgeordnete Mengen}\Fn{M. v. Grundlagen e. allg. Mannigfaltigkeitslehre, p. 4.} genannt habe.

11. Ein \(n\)-facher Typus \(\alpha\) setzt sich, wie wir in Nr. 10 sahen, aus gewissen Einsen \(e,\penalty300  e',\penalty300  e'',\penalty300  \ldots\) zusammen, die nach \(n\) Richtungen ein bestimmtes Rangverhältnis zu einander haben. Faßt man nicht alle, sondern nur einen gewissen Teil von diesen Einsen in's Auge, so bestimmt derselbe für sich in der vorliegenden Rangordnung ebenfalls einen Typus \(\gamma\), den wir als Teil von \(\alpha\) (allerdings nur im virtuellen Sinne verstanden) ansehen können. So enthält also jeder Typus \(\alpha\) andere Typen \(\gamma,\penalty300  \gamma',\penalty300  \gamma'',\penalty300  \ldots\) als virtuelle \Sp{Teile}, welche gewissermaßen teils aus einander fallen, teils in einander eindringen. Die Mannigfaltigkeit von Beziehungen zwischen dem Ganzen und den Teilen ist bei den Typen eine so große, daß es gerathen scheint, sich zunächst auf die Betrachtung der einfachsten Verhältnisse zu beschränken; sie hängen mit den Operationen des \Sp{Addirens} und \Sp{Multiplicirens} von zwei \(n\)-fachen Typen \(\alpha\) und \(\beta\) zusammen und diese will ich jetzt mit der unerläßlichen Ausführlichkeit erklären.

a) \Sp{Definition von} \(\alpha + \beta\). Wir denken uns zwei Mengen \(M\) und \(N\), denen die Typen \(\bar{M} = \alpha\), \(\bar{N} = \beta\) zukommen und setzen aus ihnen eine neue geordnete Menge, die wir mit \(M + N\) bezeichnen, zusammen, und zwar mit folgenden Bestimmungen über die Rangordnung der Elemente. Die Elemente von \(M\) mögen innerhalb \(M + N\) \Sp{unter einander} dieselbe Rangordnung nach allen \(n\) Richtungen behalten, welche sie in \(M\) hatten; ebenso mögen \NFolio{P92}{249}die Elemente von \(N\) innerhalb \(M + N\) \Sp{unter einander} dieselbe Rangordnung nach allen \(n\) Richtungen bewahren, welche ihnen in \(N\) zukam; endlich mögen in \(M + N\) alle Elemente von \(N\) nach jeder der \(n\) Richtungen höheren Rang haben, als alle Elemente von \(M\).

Alle Mengen \(M + N\), welche diesen Anforderungen genügen, sind offenbar unter einander ähnliche \(n\)-fach geordnete Mengen, und bestimmen denjenigen Typus, den wir als die Summe \(\alpha + \beta\) betrachten wollen. Wir haben also folgende Definitionsgleichung:
\[\alpha + \beta = \overline{M + N},\]
und es heißt hier \(\alpha\) der \Sp{Augendus}, \(\beta\) der \Sp{Addendus}.

Darnach beweist man leicht die Gültigkeit des \Sp{associativen} Gesetzes:
\[\alpha + (\beta + \gamma) = (\alpha + \beta) + \gamma.\]

Das kommutative Gesetz hat dagegen hier keine allgemeine Herrschaft; abgesehen von Ausnahmen, sind \(\alpha + \beta\) und \(\beta + \alpha\) verschiedene Typen.

Man bemerke noch, daß die Kardinalzahl von \(\alpha + \beta\) gleich ist der Summe der Kardinalzahlen von \(\alpha\) und \(\beta\) (M. v. Nr. 5); in Zeichen:
\[\overline{\alpha + \beta} = \bar{\alpha} + \bar{\beta}.\]

b) \Sp{Definition von} \(\alpha \cdot \beta\). Man lege eine Menge \(N\) vom Typus \(\beta\) zu Grunde, so daß \(\bar{N} = \beta\), und bezeichne die Elemente, aus denen \(N\) besteht, mit \(F_1,\penalty300  F_2,\penalty300  \ldots,\penalty300  F_\lambda,\penalty300  \ldots\)

Ferner seien \(M_1,\penalty300  M_2,\penalty300  \ldots,\penalty300  M_\lambda,\penalty300  \ldots\) lauter Mengen vom Typus \(\alpha\), so daß:
\[\bar{M}_1 = \bar{M}_2 = \ldots = \bar{M}_\lambda = \ldots = \alpha.\]

Diese einander ähnlichen Mengen denken wir uns auf einander abgebildet; es seien:
\[\begin{aligned} & E_{1,1}, E_{1,2}, \ldots, E_{1,\mu}, \ldots \text{ die Elemente von } M_1 \\ & E_{2,1}, E_{2,2}, \ldots, E_{2,\mu}, \ldots \text{ die Elemente von } M_2 \\ & \ldots \\ & E_{\lambda,1}, E_{\lambda,2}, \ldots, E_{\lambda,\mu}, \ldots \text{ die Elemente von } M_\lambda, \ldots \end{aligned}\]
und zwar mögen
\[E_{1,\mu}, E_{2,\mu}, \ldots, E_{\lambda,\mu}, \ldots\]
bei den zu Grunde gelegten Abbildungen einander entsprechende Elemente von \(M_1,\penalty300  M_2,\penalty300  \ldots,\penalty300  M_\lambda,\penalty300  \ldots\) sein.

\NFolio{P92}{250}Es werde nun eine neue Menge, die ich mit \(M \cdot N\) bezeichne, aus \(N\) dadurch gebildet, daß darin an Stelle der \Sp{Elemente} \(F_1,\penalty300  F_2,\penalty300  \ldots,\penalty300  F_\lambda,\penalty300  \ldots\) resp. die \Sp{Mengen} \(M_1,\penalty300  M_2,\penalty300  \ldots,\penalty300  M_\lambda,\penalty300  \ldots\) substituirt werden, wobei die Rangordnung folgenden Bestimmungen unterworfen sei. Alle Elemente \(E_{\lambda,\mu},\penalty300  E_{\lambda,\mu'}\) \Sp{einer und derselben} Menge \(M_\lambda\) mögen innerhalb \(M \cdot N\) \Sp{unter einander nach allen} \(n\) \Sp{Richtungen} dasselbe Rangverhältnis behalten, welches sie in \(M_\lambda\) hatten. Für zwei Elemente \(E_{\varkappa,\mu}\) und \(E_{\lambda,\mu'}\), welche zwei verschiedenen Mengen \(M_\varkappa\) und \(M_\lambda\) angehören, muß dagegen eine Unterscheidung gemacht werden: 1) Haben \(F_\varkappa\) und \(F_\lambda\) innerhalb \(N\) nach der \(\nu^{\text{ten}}\) Richtung verschiedenen Rang, so sei die Rangbeziehung von \(E_{\varkappa,\mu}\) zu \(E_{\lambda,\mu'}\) innerhalb \(M \cdot N\) in der \(\nu^{\text{ten}}\) Richtung dieselbe, wie die von \(F_\varkappa\) zu \(F_\lambda\) innerhalb \(N\) nach der \(\nu^{\text{ten}}\) Richtung. 2) Haben \(F_\varkappa\) und \(F_\lambda\) innerhalb \(N\) nach der \(\nu^{\text{ten}}\) Richtung gleichen Rang, so sei das Rangverhältnis von \(E_{\varkappa,\mu}\) zu \(E_{\lambda,\mu'}\) innerhalb \(M \cdot N\) in der \(\nu^{\text{ten}}\) Richtung dasselbe, wie das von \(E_{\varkappa,\mu}\) zu \(E_{\varkappa,\mu'}\) innerhalb \(M_\varkappa\) oder, was wegen der Abbildung von \(M_\varkappa\) auf \(M_\lambda\) dasselbe bedeutet, wie das von \(E_{\lambda,\mu}\) zu \(E_{\lambda,\mu'}\) innerhalb \(M_\lambda\) nach der \(\nu^{\text{ten}}\) Richtung.

Man überzeugt sich leicht, daß alle nach dieser Vorschrift gebildeten \(n\)-fach geordneten Mengen \(M \cdot N\) unter einander ähnlich sind, und es gilt dies im Besondern auch, wenn statt der zu Grunde gelegten Abbildungen der Mengen \(M_1,\penalty300  M_2,\penalty300  \ldots,\penalty300  M_\lambda,\penalty300  \ldots\) andere Abbildungen derselben vorausgesetzt werden, falls deren mehrere möglich sind.

Mit der Menge \(M \cdot N\) ist also ein bestimmter Typus gegeben und dieser ist es, der das Produkt aus dem \Sp{Multiplikandus} \(\alpha\) in den \Sp{Multiplikator} \(\beta\) genannt werden soll. Wir haben also folgende Definition:
\[\alpha \cdot \beta = \overline{M \cdot N}.\]

Man beweist auch hier das \Sp{associative} Gesetz:
\[\alpha \cdot (\beta \cdot \gamma) = (\alpha \cdot \beta) \cdot \gamma,\]
während \(\alpha \cdot \beta\) im Allgemeinen von \(\beta \cdot \alpha\) verschieden ist.

Auch hat man das \Sp{distributive} Gesetz:
\NFolio{P92}{251}\[\alpha \cdot (\beta + \gamma) = \alpha \cdot \beta + \alpha \cdot \gamma\]
mit \(\alpha\) als \Sp{Multiplikandus}.

Ferner sieht man, im Hinblick auf Nr. 6, daß die Kardinalzahl des Produkts zweier Typen gleich ist dem Produkt aus den Kardinalzahlen der beiden Faktoren; in Zeichen:
\[\overline{\alpha \cdot \beta} = \bar{\alpha} \cdot \bar{\beta}.\]
Ist ein Typus \(\pi\) nicht anders als Produkt zweier Typen \(\alpha\) und \(\beta\) darstellbar, als daß der \Sp{Multiplikator} \(\beta\) dem Typus \(\pi\) selbst oder der Eins im \(n\)-fachen Ordnungssystem gleich ist, so nennen wir \(\pi\) einen \Sp{Primtypus}.

12. Mit einem gegebenen \(n\)-fachen Typus \(\alpha\) hängen gewisse andere Typen eng zusammen, welche ich die mit \(\alpha\) \Sp{konjugirten Typen} nenne.

Man kann die dem Typus \(\alpha\) eigene Rangordnung so verändern, daß sämtliche Rangbeziehungen der Einsen \(e,\penalty300  e',\penalty300  e'',\penalty300  \ldots\) mit Bezug auf die \(\mu^{\text{te}}\) und \(\nu^{\text{te}}\) Richtung mit einander vertauscht, nach allen anderen Richtungen aber erhalten bleiben.

Zwei Einsen \(e\) und \(e'\) haben demnach im transformirten Typus nach der \(\mu^{\text{ten}}\) und \(\nu^{\text{ten}}\) Richtung dieselben Rangbeziehungen, welche ihnen in \(\alpha\) resp. nach der \(\nu^{\text{ten}}\) und \(\mu^{\text{ten}}\) Richtung zukommen, während nach den anderen \(n - 2\) Richtungen keine Änderung in der Rangordnung der Einsen eintritt. Diese Transformation nennen wir die \Sp{Vertauschungstransformation mit Bezug auf die} \(\mu^{\text{te}}\) \Sp{und} \(\nu^{\text{te}}\) \Sp{Richtung}.

Solcher Vertauschungstransformationen giebt es \(n \frac{(n - 1)}{2}\); ihre wiederholte Anwendung liefert, wenn der Typus \(\alpha\) mitgezählt wird, im Ganzen \(\Pi n = 1. 2. 3 \ldots n\) im Allgemeinen verschiedene konjugirte Typen.

Es läßt sich aber auch aus \(\alpha\) dadurch ein im Allgemeinen neuer Typus herstellen, daß alle Rangverhältnisse mit Bezug auf die \(\nu^{\text{te}}\) Richtung \Sp{umgekehrt}, mit Bezug auf die anderen Richtungen aber konservirt werden. Zwei Einsen \(e\) und \(e'\) haben hier im transformirten Typus mit Bezug auf die \(\nu^{\text{te}}\) Richtung das entgegengesetzte Rangverhältnis von demjenigen, welches sie nach derselben \NFolio{P92}{252}\(\nu^{\text{ten}}\) Richtung in \(\alpha\) haben; kommt den Einsen \(e\) und \(e'\) in \(\alpha\) gleicher Rang in der \(\nu^{\text{ten}}\) Richtung zu, so bleibt er natürlich bei der Transformation erhalten; nach allen übrigen Richtungen sind die Rangbeziehungen von \(e\) und \(e'\) in beiden Typen dieselben. Diese Transformation nennen wir \Sp{Umkehrtransformation mit Bezug auf die} \(\nu^{\text{te}}\) \Sp{Richtung}. Solcher Umkehrtransformationen giebt es \(n\); ihre successive Anwendung liefert, wenn \(\alpha\) mitgezählt wird, im Ganzen \(2^n\) verschiedene konjugirte Typen.

Setzt man die Vertauschungstransformationen und die Umkehrtransformationen beliebig zusammen, so erhält man, mit Einschluß von \(\alpha\), im Ganzen \(2^n \cdot \Pi n\) im Allgemeinen verschiedene konjugirte Typen. In besonderen Fällen reduziren sich dieselben auf eine geringere Zahl, unter Umständen sind sie sogar alle gleich.

13. Beschränken wir unsere weiteren Betrachtungen zunächst auf \Sp{endliche} \(n\)-fache Typen, d. h. auf solche, bei denen die zugehörige Kardinalzahl \(m\) \Sp{endlich} ist.

Die \Sp{reinen} einfachen Typen \((n = 1)\) fallen hier mit den \Sp{endlichen} Ordnungszahlen \(1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \ldots\) zusammen, weil die \Sp{endlichen einfach} geordneten Mengen von \Sp{reinem} Typus zugleich immer wohlgeordnete Mengen (M. v. über diesen Begriff: Grundl. e. allg. Mannigfaltigkeit. p. 4.) sind, deren Typen ich allgemein \Sp{Ordnungszahlen} nenne. Zu jeder endlichen Kardinalzahl \(m\) giebt es nur einen einzigen \Sp{reinen} einfachen Typus, d. h. \Sp{nur eine} Ordnungszahl; es hängt dies unmittelbar mit dem in Nr. 7 bewiesenen Satz zusammen, wonach eine \Sp{endliche Menge} niemals einem ihrer Bestandteile äquivalent ist.

Die Anzahl \Sp{aller} einfachen Typen \((n = 1)\), d. h. der reinen und der gemischten, von gegebener Kardinalzahl \(m\) ist hingegen, wie man sich leicht überzeugt, gleich \(2^{m-1}\).

Fassen wir jetzt die \Sp{zweifachen} Typen \((n = 2)\) von endlicher Kardinalzahl \(m\) näher in's Auge.

Ein solcher Typus \(\alpha\) besteht (M. v. Nr. 10) aus \(m\) \Sp{Einsen}, die nach zwei von einander unabhängigen Richtungen eine bestimmte Rangordnung haben.

\NFolio{P92}{253}Es mögen diese \(m\) Einsen im Ganzen \(s\) verschiedene Rangstufen nach der \Sp{ersten} Richtung haben und \(t\) sei die Anzahl der verschiedenen Rangstufen nach der \Sp{zweiten} Richtung.

Die verschiedenen Rangstufen erster Richtung wollen wir als \(1^{\text{te}}\), \(2^{\text{te}}\), \(\ldots\) \(s^{\text{te}}\) Rangstufe unterscheiden und zwar so, daß die \(1^{\text{te}}\) Rangstufe alle Einsen von \(\alpha\) umfaßt, welche den niedrigsten Rang nach der ersten Richtung haben, die zweite alle Einsen enthält, welche den nächst höheren Rang nach der ersten Richtung haben u. s. w.; auch werde mit \(g_1\) die Anzahl der verschiedenen Einsen bezeichnet, welche nach der ersten Richtung den ersten Rang haben, mit \(g_2\) die Anzahl der Einsen zweiten Ranges u. s. w., mit \(g_s\) die Anzahl der Einsen \(s^{\text{ten}}\) Ranges in Bezug auf die erste Richtung.

Ganz analog unterscheiden wir \(1^{\text{te}}\), \(2^{\text{te}}\), \(\ldots\) \(t^{\text{te}}\) Rangstufe zweiter Richtung und bezeichnen mit \(h_1, h_2, \ldots h_t\) die Anzahlen der Einsen, welche resp. den \(1^{\text{ten}}\), \(2^{\text{ten}}\), \(\ldots\) \(t^{\text{ten}}\) Rang nach der zweiten Richtung haben.

So entsprechen jedem Typus \(\alpha\) gewisse \Sp{positive} ganze Zahlen \(s,\penalty300  t,\penalty300  g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  h_1,\penalty300  h_2,\penalty300  \ldots h_t\). Ihrer Bedeutung nach sind sie alle \(\leqq m\) und man hat immer:
\[g_1 + g_2 + \ldots + g_s = h_1 + h_2 + \ldots + h_t = m \tag{1}\]

Zur vollständigen Bestimmung des zweifachen Typus \(\alpha\) führen wir ein System von \(s. t\) Größen \(k_{\mu,\nu}\) ein, wo der Index \(\mu\) die Werte \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots s\), der Index \(\nu\) die Werte \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots t\) erhält und zwar habe \(k_{\mu,\nu}\) die Bedeutung der Anzahl derjenigen Einsen in \(\alpha\), welche den \(\mu^{\text{ten}}\) Rang nach der ersten und den \(\nu^{\text{ten}}\) Rang nach der zweiten Richtung haben; falls solche Einsen in \(\alpha\) nicht vorhanden sind, habe \(k_{\mu,\nu}\) den Wert Null.

Wir wollen das so bestimmte System:
\[\begin{vmatrix} k_{1,t}, & k_{2,t}, & \ldots, & k_{s,t} \\ k_{1,t-1}, & k_{2,t-1}, & \ldots, & k_{s,t-1} \\ \ldots & \ldots & \ldots & \ldots \\ \ldots & \ldots & \ldots & \ldots \\ k_{1,2}, & k_{2,2}, & \ldots, & k_{s,2} \\ k_{1,1}, & k_{2,1}, & \ldots, & k_{s,1} \end{vmatrix} \tag{2}\]
die \Sp{Charakteristik} von \(\alpha\) nennen.

\NFolio{P92}{254}Ist \(\alpha\) ein \Sp{reiner} Typus, so haben die Größen \(k_{\mu,\nu}\) nur die Werte 0 und 1; bei \Sp{gemischten} Typen \(\alpha\) kommt unter den Größen \(k_{\mu,\nu}\) wenigstens eine vor, die größer ist als 1.

Es bestehen hier folgende Gleichungen, die sich unmittelbar aus der Bedeutung der darin vorkommenden Buchstaben ergeben:
\[\left.\begin{aligned} \sum_{\substack{\mu = 1, 2, \ldots s \\ \nu = 1, 2, \ldots t}} k_{\mu,\nu} &= m \\ \sum_{\nu = 1, 2, \ldots t} k_{\mu,\nu} &= g_\mu \\ \sum_{\mu = 1, 2, \ldots s} k_{\mu,\nu} &= h_\nu \end{aligned}\right\} \tag{3}\]
Es stellt daher das System (2) von \Sp{nicht negativen} ganzen Zahlen \(k_{\mu,\nu}\) \Sp{dann und nur dann} die \Sp{Charakteristik} eines zweifachen Typus \(\alpha\) vor, wenn die daraus nach (3) resultirenden Summen \(m\), \(g_\mu\) und \(h_\nu\) \Sp{von Null verschiedene} positive ganze Zahlen sind, wie aus dem Sinn von \(m\), \(g_\mu\) und \(h_\nu\) sich ergiebt.

Unsere Aufgabe sei nun die Bestimmung der \Sp{Anzahl aller reinen zweifachen Ordnungstypen von gegebener Kardinalzahl} \(m\); diese Anzahl, als Funktion von \(m\) gedacht, werde mit \(\Phi(m)\) bezeichnet.

Vordem ich die Lösung entwickele, möchte ich in der folgenden Tafel\Fn{Ich verdanke die zweckmäßige Herstellung derselben Herrn Dr. H. Wiener, Privatdocenten der Mathematik an der Universität in Halle.} die verschiedenen zweifachen \Sp{reinen} Typen für \(m = 1, 2\) und 3 veranschaulichen, deren es für \(m = 1\) \Sp{einen}: \(\alpha_1\), für \(m = 2\) \Sp{vier}: \(\beta_1,\penalty300  \beta_2,\penalty300  \beta_3,\penalty300  \beta_4\), für \(m = 3\) \Sp{vierundzwanzig}: \(\gamma_1\) bis \(\gamma_{24}\) giebt. Sie sind durch \Sp{Punktmengen} in der Ebene dargestellt, welche wir in dem Sinne als zweifach geordnete Mengen aufzufassen haben, daß die erste Ordnungsrichtung durch die horizontale Richtung von links nach rechts, die zweite Ordnungsrichtnng\Sic{c266} durch die vertikale Richtung von unten nach oben bestimmt sind. Jeder \Sp{Punkt} repräsentirt eine \Sp{Eins} in dem betreffenden Ordnungstypus. Punkten, welche auf einer und derselben Vertikalen liegen, \NFolio{P92}{255}entsprechen im Typus Einsen, die nach der ersten Richtung gleichen Rang haben; liegen aber zwei Punkte nicht auf einer Vertikalen, \NFolio{P92}{256}so hat von den beiden durch sie dargestellten Einsen diejenige den niedrigeren Rang in der ersten Ordnungsrichtung, welche dem, links vom andern gelegenen Punkte entspricht. Ebenso haben Einsen, denen Punkte auf einer und derselben Horizontalen entsprechen, im Typus gleichen Rang nach der zweiten Ordnungsrichtung, wogegen von zwei Einsen, deren entsprechende Punkte nicht auf einer und derselben Horizontalen liegen, diejenige den niedrigeren Rang nach der zweiten Ordnungsrichtung hat, für welche der entsprechende Punkt der niedriger in der Ebene gelegene ist.

\Drawing{P92_255}
Zur Erläuterung der Zahlen \(s,\penalty300  t,\penalty300  g,\penalty300  h\) bemerke ich, daß: in \(\alpha_1\): \(s = 1\), \(t = 1\), in \(\beta_1\): \(s = 2\), \(t = 1\), in \(\beta_2\): \(s = 1\), \(t = 2\), in \(\beta_3\) und \(\beta_4\): \(s = 2\), \(t = 2\), in \(\gamma_1\): \(s = 3\), \(t = 1\), in \(\gamma_2\): \(s = 1\), \(t = 3\), in \(\gamma_3\) bis \(\gamma_6\): \(s = 2\), \(t = 2\), in \(\gamma_7\) bis \(\gamma_{12}\): \(s = 3\), \(t = 2\), in \(\gamma_{13}\) bis \(\gamma_{18}\): \(s = 2\), \(t = 3\), in \(\gamma_{19}\) bis \(\gamma_{24}\): \(s = 3\), \(t = 3\) ist. Ferner hat man beispielsweise in \(\gamma_6\): \(g_1 = 2\), \(g_2 = 1\), \(h_1 = 1\), \(h_2 = 2\), in \(\gamma_{19}\) bis \(\gamma_{24}\): \(g_1 = g_2 = g_3 = h_1 = h_2 = h_3 = 1\).

Die vier letzten Reihen in unsrer Tafel mögen die in Nr. 11 erklärten Operationen der \Sp{Addition} und \Sp{Multiplikation} von Typen veranschaulichen.

Es werde nun mit \(\varphi'(g_1,\penalty300  g_2,\penalty300  \ldots,\penalty300  g_s,\penalty300  t)\) die Anzahl der \Sp{reinen} zweifachen Typen bezeichnet, in welchen \(s\) und \(t\) (beide \(\leqq m\)) sowohl, wie auch \(g_1, g_2, \ldots g_s\) gegebene positive Werte haben, bei denen die Bedingungsgleichung (1) erfüllt sei. Dann setzt sich offenbar \(\Phi(m)\) nach folgender Formel zusammen:
\[\Phi(m) = \sum_{\substack{g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2, \ldots m \\ t = 1, 2, \ldots m}} \varphi'(g_1, g_2, \ldots, g_s, t) \tag{4}\]

Die Summation ist hier so zu verstehen, daß den Buchstaben \(s\) und \(t\) alle Werte von 1 bis \(m\) beizulegen sind und bei jedem Wertepaar \(s, t\) die Buchstaben \(g_1, g_2, \ldots g_s\) alle \Sp{positiven} Wertsysteme zu durchlaufen haben, die der Bedingungsgleichung (1) genügen.

\(\varphi'(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) ist nach (3) die Anzahl der Lösungssysteme \((k_{\mu,\nu})\), welche folgenden \(s\) Gleichungen:
\NFolio{P92}{257}\[\left.\begin{aligned} k_{1,1} + k_{1,2} + \ldots + k_{1,t} &= g_1 \\ k_{2,1} + k_{2,2} + \ldots + k_{2,t} &= g_2 \\ \ldots \\ k_{s,1} + k_{s,2} + \ldots + k_{s,t} &= g_s \end{aligned}\right\} \tag{5}\]
sowie auch den \(t\) \Sp{Nebenbedingungen}:
\[h_1 > 0, h_2 > 0, \ldots h_t > 0 \tag{6}\]
genügen, wobei die \(s . t\) Unbekannten \(k_{\mu,\nu}\) \Sp{nur die Werte} 0 und 1 erhalten dürfen und wo die \(h_\nu\) die Bedeutung der in (3) geschriebenen Summen haben.

Sei \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) die Anzahl der Lösungssysteme \((k_{\mu,\nu})\) für dasselbe Gleichungssystem (5), \Sp{wenn die Nebenbedingungen} (6) \Sp{fallen gelassen werden}; diese Anzahl ist, weil hier die Gleichungen (5) unabhängig von einander aufzulösen sind, gleich dem \Sp{Produkt} aus den Anzahlen der Lösungen, welche die einzelnen Gleichungen (5), jede für sich, haben.

Die Anzahl der Lösungssysteme einer Gleichung von der Form:
\[k_1 + k_2 + \ldots + k_t = g\]
in ganzen Zahlen \(k_1, k_2, \ldots k_t\), welche nur die Werte 0 und 1 annehmen dürfen, ist gleich dem Binomialcoefficienten:
\[\binom{t}{g} = \frac{t (t - 1) (t - 2) \ldots (t - g + 1)}{1. 2. 3. \ldots g.} \tag{7}\]

Man hat folglich:
\[\varphi(g_1, g_2, \ldots g_s, t) = \binom{t}{g_1} \cdot \binom{t}{g_2} \cdots \binom{t}{g_s} \tag{8}\]

Zwischen den Functionen \(\varphi\) und \(\varphi'\) besteht aber folgende Beziehung:
\[\varphi(g_1, g_2, \ldots g_s, t) = \sum_{\nu = 0, 1, 2, \ldots, t - 1.} \binom{t}{\nu} \cdot \varphi'(g_1, g_2, \ldots g_s, t - \nu) \tag{9}\]

Das allgemeine Glied dieser Summe ist nämlich gleich der Anzahl derjenigen Lösungssysteme von (5), für welche \(\nu\) der Summen \(h_1, h_2, \ldots h_t\) den Wert Null, die übrigen \(t - \nu\) dieser Summen aber von Null verschiedene Werte haben; summirt man daher von \(\nu = 0\) bis \(\nu = t - 1\), so erhält man als Resultat die Anzahl \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\).

\NFolio{P92}{258}Aus (9) ergiebt sich leicht, wenn man darin \(t = 1,\penalty300  2,\penalty300  3,\penalty300  \ldots m\) setzt und diese \(m\) Gleichungen nach den Werten der Function \(\varphi'\) auflöst, folgende Umkehrung:
\[\varphi'(g_1, g_2, \ldots g_s, t) = \sum_{\nu = 1, 2, \ldots t - 1.} (-1)^{\nu} \binom{t}{\nu} \cdot \varphi(g_1, g_2, \ldots g_s, t - \nu)\text{\Sic{c267}} \tag{10}\]

Wird dieser Wert von \(\varphi'\) in die Formel (4) eingesetzt, nachdem vorher der Buchstabe \(t\) in \(t'\) verwandelt worden ist, so erhält man:
\[\Phi(m) = \sum_{\substack{\nu = 0, 1, 2, \ldots t' - 1 \\ g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2, \ldots m \\ t' = 1, 2, \ldots m}} (-1)^{\nu} \binom{t'}{\nu} \cdot \varphi(g_1, g_2, \ldots g_s, t' - \nu)\]

Fassen wir hier diejenigen Glieder zusammen, in denen \(t' - \nu\) einen und denselben Wert \(t\) hat, so erhält der Coefficient von \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) folgenden Wert:
\[\sum_{\nu = 0, 1, 2, \ldots m - t} (-1)^{\nu} \binom{t + \nu}{\nu} = (-1)^{m - t} C(m, t),\]
wo demnach wegen \(\binom{t + \nu}{\nu} = \binom{t + \nu}{t}\) die hier eingeführte Function \(C(m, t)\) durch folgende Gleichung definirt ist:
\[C(m, t) = \binom{m}{t} - \binom{m - 1}{t} + \binom{m - 2}{t} - \ldots (-1)^{m - t} \binom{t}{t} \tag{11}\]

Wir haben daher:
\[\Phi(m) = \sum_{\substack{g_1 + g_2 + \ldots g_s = m \\ s = 1, 2, \ldots m \\ t = 1, 2, \ldots m}} (-1)^{m - t} C(m, t) \cdot \varphi(g_1, g_2, \ldots g_s, t)\]
Wird also folgende Function:
\[D(m, t) = \sum_{\substack{g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2, \ldots m}} \varphi(g_1, g_2, \ldots g_s, t) \tag{12}\]
in die Betrachtung eingeführt, so haben wir:
\[\Phi(m) = \sum_{t = 1, 2, \ldots m} (-1)^{m - t} C(m, t) \cdot D(m, t) \tag{13}\] \NFolio{P92}{259}Hiermit ist die gesuchte Function \(\Phi(m)\) auf die beiden Functionen \(C(m, t)\) und \(D(m, t)\), welche durch die Formeln (11) und (12) definirt sind, zurückgeführt.

Zur praktischen Berechnung bieten sich Rekursionsformeln dar.

Für \(C(m, t)\) beweist man leicht die Funktionalgleichung:
\[C(m + 1, t + 1) = C(m, t + 1) + C(m, t) \tag{14}\]

Man hat außerdem für diese Function die Werte:
\[\left.\begin{aligned} & C(2m, 1) = m; \quad C(2m + 1, 1) = m + 1; \\ & C(m, m) = 1; \quad C(m, t) = 0, \text{ wenn } t > m \end{aligned}\right\} \tag{15}\]

Daraus ergiebt sich folgende Tabelle für \(C(m, t)\), die leicht zu vervollständigen ist:
\[\begin{array}{c|c|c|c|c|c|c|c} m = \quad t = & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 1 & 1 & & & & & & \\ \hline 2 & 1 & 1 & & & & & \\ \hline 3 & 2 & 2 & 1 & & & & \\ \hline 4 & 2 & 4 & 3 & 1 & & & \\ \hline 5 & 3 & 6 & 7 & 4 & 1 & & \\ \hline 6 & 3 & 9 & 13 & 11 & 5 & 1 & \\ \hline & & & & & & & \end{array}\]
Andererseits haben wir nach (12):
\[D(m + 1, t) = \sum_{\substack{g_0 + g_1 + \ldots + g_s = m + 1 \\ s = 0, 1, 2, \ldots m}} \varphi(g_0, g_1, \ldots g_s, t)\]

Für \(s = 0\), \(g_0 = m + 1\) nimmt das allgemeine Glied der letzten Summe den Wert \(\binom{t}{m + 1}\) an; man kann daher, unter Berücksichtigung des Umstandes, daß \(g_1, g_2, \ldots g_s\) positiv sind und daher \(s \leqq m + 1 - g_0\) sein muß, schreiben:
\[D(m + 1, t) = \binom{t}{m + 1} + \sum_{\substack{g_1 + g_2 + \ldots + g_s = m + 1 - g_0 \\ s = 1, 2, 3, \ldots, m + 1 - g_0 \\ g_0 = 1, 2, 3, \ldots m}} \binom{t}{g_0} \varphi(g_1 g_2, \ldots g_s, t)\text{\Sic{c268}}\]

\NFolio{P92}{260}Also ist:
\[D(m + 1, t) = \binom{t}{m + 1} + \binom{t}{m} D(1, t) + \binom{t}{m - 1} D(2, t) + \ldots + \binom{t}{1} D(m, t)\]

Setzt man daher fest, daß:
\[D(0, t) = 1 \tag{16}\]
sei, so hat man folgende Rekursionsformel:
\[D(m + 1, t) = \binom{t}{1} D(m, t) + \binom{t}{2} D(m - 1, t) + \ldots + \binom{t}{m + 1} D(0, t) \tag{17}\]
Man bemerke noch, daß stets:
\[D(m, 1) = 1 \tag{18}\]
ist.

Um hieraus \(D(m, t)\) zu berechnen, bedürfen wir der folgenden Tafel für den Binomialcoefficienten \(\binom{t}{m}\):
\[\begin{array}{c|c|c|c|c|c|c|c} m = \quad t = & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 0 & 1 & 1 & 1 & 1 & 1 & 1 & \\ \hline 1 & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 2 & & 1 & 3 & 6 & 10 & 15 & \\ \hline 3 & & & 1 & 4 & 10 & 20 & \\ \hline 4 & & & & 1 & 5 & 15 & \\ \hline 5 & & & & & 1 & 6 & \\ \hline 6 & & & & & & 1 & \\ \hline & & & & & & & \end{array}\]
So gewinnt man folgende zu vervollständigende Tafel für \(D(m, t)\):
\[\begin{array}{c|c|c|c|c|c|c|c} m = \quad t = & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 0 & 1 & 1 & 1 & 1 & 1 & 1 & \\ \hline 1 & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 2 & 1 & 5 & 12 & 22 & 35 & 51 & \\ \hline 3 & 1 & 12 & 46 & 116 & 235 & 416 & \\ \hline 4 & 1 & 29 & 177 & 613 & 1580 & 3396 & \\ \hline 5 & 1 & 70 & 681 & 3240 & 10626 & 27732 & \\ \hline 6 & 1 & 169 & 2620 & 17124 & 71460 & 226454 & \\ \hline & & & & & & & \end{array}\]

\NFolio{P92}{261}Mit Hülfe dieser Tabellen ergeben sich aus (13) folgende Werte der Funktion \(\Phi(m)\):
\[\begin{gathered} \Phi(1) = 1; \quad \Phi(2) = 4; \quad \Phi(3) = 24; \quad \Phi(4) = 196; \\ \Phi(5) = 2016; \quad \Phi(6) = 24976. \end{gathered}\]
Dies sind für \(m = 1\) bis 6 die Anzahlen der \Sp{reinen} zweifachen Ordnungstypen. Handelt es sich aber um die Anzahl \Sp{aller} zweifachen Ordnungstypen (der reinen und der gemischten) bei gegebener Kardinalzahl \(m\), welche wir mit \(\Psi(m)\) bezeichnen wollen, so kann derselbe Weg eingeschlagen werden, wie für die Berechnung von \(\Phi(m)\).

Das Gleichungssystem (5) wird jetzt so aufzulösen sein, daß die Unbekannten \(k_{\mu,\nu}\) nicht bloß die Werte 0 und 1, sondern beliebige nicht negative ganzzahlige Werte annehmen dürfen.

An die Stelle der Funktion \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) tritt hier eine andere, die wir \(\psi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) nennen wollen und welche durch die Gleichung definiert ist:
\[\psi(g_1, g_2, \ldots g_s, t) = \binom{t + g_1 - 1}{g_1} \cdot \binom{t + g_2 - 1}{g_2} \cdots \binom{t + g_s - 1}{g_s} \tag{19}\]
Versteht man daher unter \(E(m, t)\) folgende Funktion:
\[E(m, t) = \sum_{\substack{g_1 + g_2 + \ldots + g^s = m \\ s = 1, 2, \ldots m}} \psi(g_1, g_2, \ldots g_s, t)\text{\Sic{c269}} \tag{20}\]
so hat man:
\[\Psi(m) = \sum_{t = 1, 2, \ldots m} (-1)^{m - t} C(m, t) E(m, t) \tag{21}\]
Es besteht aber auch ein einfacher Zusammenhang zwischen \(\Phi(m)\) und \(\Psi(m)\), der durch Zurückgehen auf die Bedeutung dieser Anzahlen direkt geschlossen wird, in Gestalt folgender Gleichungen:
\[\Psi(m) = \Phi(m) + \binom{m - 1}{1} \Phi(m - 1) + \binom{m - 1}{2} \Phi(m - 2) + \ldots + \binom{m - 1}{m - 2} \Phi(2) + \Phi(1) \tag{22}\]
\[\Phi(m) = \Psi(m) - \binom{m - 1}{1} \Psi(m - 1) + \binom{m - 1}{2} \Psi(m - 2) + \ldots + (-1)^{m - 2} \binom{m - 1}{m - 2} \Psi(2) + (-1)^{m - 1} \Psi(1) \tag{23}\]

Aus (22) erhält man mit Hülfe der gefundenen Werte von \(\Phi(m)\):
\[\begin{gathered} \Psi(1) = 1; \quad \Psi(2) = 5; \quad \Psi(3) = 33; \quad \Psi(4) = 281; \\ \Psi(5) = 2961; \quad \Psi(6) = 37277. \end{gathered}\]

\NFolio{P92}{262}14. Das Verfahren, durch welches wir die Anzahlen \(\Phi(m)\) und \(\Psi(m)\) der \Sp{zweifachen} Ordnungstypen in Nr. 13 bestimmt haben, läßt sich auch auf ein beliebiges \(n\) übertragen.

Es werde mit \(\Phi(m, n)\) die Anzahl der \Sp{reinen}, mit \(\Psi(m, n)\) die Anzahl der \Sp{reinen und gemischten} \(n\)-fachen Ordnungstypen von der Kardinalzahl \(m\) bezeichnet.

In einem \(n\)-fachen Typus \(\alpha\) sind die Einsen nach \(n\) verschiedenen von einander unabhängigen Richtungen, welche von uns als \(1^{\text{te}}\), \(2^{\text{te}}\), \(\ldots\) \(\nu^{\text{te}}\), \(\ldots\) \(n^{\text{te}}\) Richtung unterschieden werden, geordnet.

Wir bezeichnen mit \(s_\nu\) die Anzahl der verschiedenen in \(\alpha\) vorkommenden \Sp{Rangstufen} nach der \(\nu^{\text{ten}}\) Richtung.

\(g_{\nu,\mu}\) sei die Anzahl der verschiedenen Einsen in \(\alpha\), welche den \(\mu^{\text{ten}}\) Rang nach der \(\nu^{\text{ten}}\) Richtung einnehmen; es erhält daher der Index \(\mu\) die Werte \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots s_\nu\).

Alle \(s_\nu\) und \(g_{\nu,\mu}\) sind \Sp{positive} ganze Zahlen \(\leqq m\) und man hat für \Sp{jedes bestimmte} \(\nu = 1,\penalty300  2,\penalty300  3,\penalty300  \ldots n\):
\[\sum_{\mu = 1, 2, \ldots s_\nu} g_{\nu,\mu} = m \tag{24}\]

Unter der \Sp{Charakteristik} des Typus \(\alpha\) verstehen wir ein System von \(s_1 . s_2 \ldots s_n\) Zahlen:
\[\left| k_{\lambda_1, \lambda_2, \ldots, \lambda_n} \right| \tag{25}\]
wo der Index \(\lambda_\nu\) die Werte \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots s_\nu\) anzunehmen hat und zwar hat \(k_{\lambda_1, \lambda_2, \ldots \lambda_n}\) die Bedeutung der Anzahl aller in \(\alpha\) vorkommenden Einsen, welche nach der ersten Richtung den \(\lambda_1^{\text{ten}}\), nach der zweiten Richtung den \(\lambda_2^{\text{ten}}\), u. s. w., nach der \(n^{\text{ten}}\) Richtung den \(\lambda_n^{\text{ten}}\) Rang einnehmen; falls solche Einsen in \(\alpha\) nicht existieren, soll \(k_{\lambda_1, \lambda_2, \ldots \lambda_n}\) den Wert Null haben. Ist \(\alpha\) ein \Sp{reiner} Typus, so kommen den Größen \(k\) nur die Werte 0 und 1 zu.

Aus der Bedeutung der Größen \(k\) und \(g\) folgen unmittelbar die Gleichungen:
\[\sum_{\substack{\lambda_1 = 1, 2, \ldots s_1 \\ \lambda_2 = 1, 2, \ldots s_2 \\ \ldots \\ \lambda_n = 1, 2, \ldots s_n}} k_{\lambda_1, \lambda_2, \ldots \lambda_n} = m \tag{26}\] \NFolio{P92}{263}und:
\[\sum k_{\lambda_1, \lambda_2, \ldots, \lambda_\nu, \ldots \lambda_n} = g_{\nu, \lambda_\nu} \tag{27}\]
wo die Summierung sich über alle Werte der Indices \(\lambda_1, \ldots \lambda_n\) zu erstrecken hat, \Sp{mit Ausnahme} des Index \(\lambda_\nu\), der bei der Summation einen \Sp{konstanten Wert} der Reihe \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots s_\nu\) behält.

Das System (25) von \Sp{nicht negativen} ganzen Zahlen \(k_{\lambda_1, \lambda_2, \ldots \lambda_n}\) bildet \Sp{dann und nur dann} die Charakteristik eines bestimmten \(n\)-fachen Typus \(\alpha\), wenn die aus ihnen nach (26) und (27) resultierenden Summen \(m\), \(g_{\nu,\mu}\) \Sp{von Null verschiedene positive} ganze Zahlen sind.

In der nun folgenden Betrachtung spielt die \Sp{erste} der \(n\) Ordnungsrichtungen eine bevorzugte Rolle und wir wollen daher für die sich auf sie beziehenden Größen einfachere Bezeichnungen einführen. Wir setzen:
\[s_1 = s, g_{1,1} = g_1, g_{1,2} = g_2, \ldots g_{1,s}, = g_s.\text{\Sic{c270}}\]

Es sei \(\varphi'(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  s_2,\penalty300  s_3,\penalty300  \ldots s_n)\) die Anzahl der \Sp{reinen} \(n\)-fachen Typen, für welche die Größen \(s, s_2, \ldots s_n\) bestimmte positive ganzzahlige Werte \(\leqq m\) und ebenso \(g_1, g_2, \ldots g_s\) bestimmte der Gleichung:
\[g_1 + g_2 + \ldots + g_s = m\]
genügende positive ganzzahlige Werte haben.

Man hat alsdann:
\[\Phi(m, n) = \sum_{\substack{g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2 \ldots m \\ s_2 = 1, 2 \ldots m \\ \ldots \\ s_n = 1, 2, \ldots m}} \varphi'(g_1, g_2, \ldots g_s, s_2, s_3, \ldots s_n) \tag{28}\]

Die Funktion \(\varphi'\) läßt sich nun, wie die in Nr. 13 mit demselben Zeichen vorkommende, auf die durch Formel (8) definierte Funktion \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) zurückführen; setzen wir die Bezeichnungen:
\[s_2 = t_1, s_3 = t_2, \ldots s_n = t_{n - 1}\]
fest, so besteht die Gleichung:
\[\begin{aligned} &\varphi'(g_1, g_2, \ldots g_s, t_1, t_2, \ldots t_{n - 1}) \\ &\quad = \sum_{\substack{\mu_1 = 0, 1, \ldots t_1 \\ \mu_2 = 0, 1, \ldots t_2 \\ \mu_{n - 1} = 0, 1, \ldots t_{n - 1}}} (-1)^{\mu_1 + \mu_2 + \ldots + \mu_{n - 1}} \binom{t_1}{\mu_1} \cdot \binom{t_2}{\mu_2} \cdots \binom{t_{n - 1}}{\mu_{n - 1}} \varphi(g_1, g_2, \ldots, g_s, t) \end{aligned}\tag{29}\] \NFolio{P92}{264}In dieser Summe hat der Buchstabe \(t\) die Bedeutung \(t = (t_1 - \mu_1). (t_2 - \mu_2) \ldots (t_{n - 1} - \mu_{n - 1})\). Wird dieser Wert in (28) eingesetzt, so erhält man, wenn \(t'_1, t'_2, \ldots t'^{n - 1}\)\Sic{c271} an Stelle von \(t_1, t_2, \ldots t_{n - 1}\), \(t'\) an Stelle von \(t\) gesetzt werden:
\[\begin{aligned} &\Phi(m, n) = \sum_{\begin{array}{ll} \mu_1 = 0, 1, \ldots t'_1 & g_1 + g_2 + \ldots + g_s = m \\ \mu_2 = 0, 1, \ldots t'_2 & s = 1, 2 \ldots m \\ \ldots & t'_1 = 1, 2, \ldots m \\ \mu_{n - 1} = 0, 1, \ldots t'_{n - 1} & t'_{n - 1} = 1, 2 \ldots m \end{array}} (-1)^{\mu_1 + \mu_2 + \ldots + \mu_{n - 1}} \\ &\qquad\qquad \binom{t'_1}{\mu_1} \binom{t'_2}{\mu_2} \ldots \binom{t'_{n - 1}}{\mu_{n - 1}} \varphi(g_1, g_2, \ldots g_s, t')\end{aligned}\]
Es ist hier \(t' = (t'_1 - \mu_1) (t'_2 - \mu_2) \ldots (t'_{n - 1} - \mu_{n - 1})\).

Fassen wir diejenigen Glieder zusammen, in welchen \(t'_1 - \mu_1, t'_2 - \mu_2, \ldots t'_{n - 1} - \mu_{n - 1}\) entsprechend die bestimmten Werte \(t_1, t_2, \ldots t_{n - 1}\) haben, so erhält der Coefficient von \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  (t_1 . t_2 \ldots t_{n - 1}))\) den Wert:
\[(-1)^{m(n - 1) - t_1 - t_2 - \ldots - t_{n - 1}} C(m, t_1) . C(m, t_2) \ldots C(m, t_{n - 1}).\]

Führen wir daher folgende Funktion ein:
\[C(m, n, t) = \sum_{t_1 . t_2 \ldots t_{n - 1} = t} (-1)^{m(n - 1) - t_1 - t_2 - \ldots - t_{n - 1}} C(m, t_1) . C(m, t_2) \ldots C(m, t_{n - 1}) \tag{30}\]
wo \(t_1, t_2, \ldots t_{n - 1}\) alle positiven ganzzahligen Wertsysteme anzunehmen haben, bei denen die Gleichung:
\[t_1 . t_2 \ldots t_{n - 1} = t \tag{31}\]
mit den Nebenbedingungen:
\[t_1 \leqq m, t_2 \leqq m, \ldots t_{n - 1} \leqq m \tag{32}\]
erfüllt ist, so ergiebt sich ohne Weiteres die Formel:
\[\Phi(m, n) = \sum_{t = 1, 2, 3, \ldots m^{n - 1}} C(m, n, t) . D(m, t) \tag{33}\]

Für den Fall \(n = 2\) ist \(C(m,\penalty300  2,\penalty300  t) = (-1)^{m - t} C(m,\penalty300  t)\) und es geht die Formel (32\Sic{c272}) in die Formel (13) für \(\Phi(m)\) über.

Ebenso findet man:
\[\Psi(m, n) = \sum_{t = 1, 2, 3, \ldots m^{n - 1}} C(m, n, t) . E(m, t) \tag{34}\]

\NFolio{P92}{265}Auch bestehen zwischen \(\Phi(m, n)\) und \(\Psi(m, n)\) die Gleichungen:
\[\Psi(m, n) = \Phi(m, n) + \binom{m - 1}{1} \Phi(m - 1, n) + \binom{m - 1}{2} \Phi(m - 2, n) + \ldots + \binom{m - 1}{m - 2} \Phi(2, n) + \Phi(1, n) \tag{35}\]
\[\begin{aligned} \Phi(m, n) = {} & \Psi(m, n) - \binom{m - 1}{1} \Psi(m - 1, n) + \binom{m - 1}{2} \Psi(m - 2, n) \\ & - \ldots (-1)^{m - 2} \binom{m - 1}{m - 2} \Psi(2, n) + (-1)^{m - 1} \Psi(1, n) \end{aligned}\tag{36}\]

\selectlanguage{german}\frenchspacing
\UnitStart{M33}{1}{1889. Bemerkung: Irrationalzahlen}{1}
\Source{Mathematische Annalen 33 (1889), p. 476}
\NFolio{M33}{476}\ChapTitle{Bemerkung mit Bezug auf den Aufsatz: Zur Weierstrass'-Cantor'schen Theorie der Irrationalzahlen in Math. Annalen Bd. XXXIII, p. 154.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a./S.}
Es möge mir gestattet sein, nur \emph{ganz kurz} auf die Bedenken zu antworten, welche Herr \Name{Illigens} in Bezug auf meine Theorie der Irrationalzahlen ausgesprochen hat. Seine Einwände scheinen mir alle darauf hinaus zu laufen, dass den mit Hülfe von sogenannten Fundamentalreihen eingeführten irrationalen Zahlbegriffen \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots\) die Bedeutung einer anschaulichen \emph{Vielheit} nicht zugesprochen werden könne. Darin hat er gewiss Recht; es ist aber auch weder von mir, noch von Anderen jemals behauptet worden, dass die Zeichen \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots\) \emph{concrete} Grössen, im eigentlichen Wortsinne seien. Als \emph{abstracte Gedankendinge} sind sie nur Grössen im uneigentlichen oder übertragenen Sinne des Wortes. Für \emph{entscheidend} muss hier angesehen werden, dass man, wie jeder mit meiner Theorie Vertraute weiss, mit Hülfe dieser abstracten Grössen \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots\) \emph{eigentliche concrete} Grössen, z. B. geometrische Strecken u. s. w. quantitativ genau zu bestimmen im Stande ist (M. v. Math. Ann. \Go{de-f-M05a-127}{Bd. V, p. 127}). Wenn dies gehörig berücksichtigt wird, so fallen alle von Herrn I. gemachten Einwände in Bezug auf die in \emph{übertragenem Sinne} gebrauchten Bezeichnungen des „Grösser“, „Kleiner“ und „Gleichseins“ der verschiedenen Zahlgrössen und ebensowenig wird man Anstoss daran nehmen können, eine Zahlgrösse \(b\) in \emph{übertragenem Wortsinne} als Grenze der Glieder der ihr zugehörigen Fundamentalreihe zu bezeichnen.

Dass es aber Herrn I. selbst, welcher am Schlusse seines Aufsatzes ausdrücklich die Irrationalzahlen anerkennt, an einer Definition der letzteren fehlt, erkennt man aus seiner Auflösung der Gleichung \(x^2 = 3\), welche vermeintlich durch \(\sqrt{3}\) geschieht; während offenbar \(\sqrt{3}\) nichts anderes ist, als eine Umschreibung der aufgeworfenen Frage: eine Zahl zu suchen, deren Quadrat \(3\) ist. \(\sqrt{3}\) ist also nur ein Zeichen für eine Zahl, welche erst noch gefunden werden soll, nicht aber deren Definition. Letztere wird jedoch in meiner Weise, etwa durch:
\[(1 \cdot 7, 1 \cdot 73, 1 \cdot 732, \cdots)\]
befriedigend gegeben.

\Sp{Halle}, im Januar 1889.

\selectlanguage{german}\frenchspacing
\UnitStart{J01}{1}{1892. Eine elementare Frage}{1}
\Source{Jahresbericht der Deutschen Mathematiker-Vereinigung 1 (1892), pp. 75–78}
\NFolio{J01}{75}\ChapTitle{Ueber eine elementare Frage der Mannigfaltigkeitslehre.}
\Center{Von}
\Center{\textbf{Georg Cantor} (Halle a. S.).}
In dem Aufsatze, betitelt: Ueber eine Eigenschaft des Inbegriffs aller reellen algebraischen Zahlen (Journ. für Math. \Go{de-f-C77-258}{Bd. 77, S. 258}), findet sich wohl zum ersten Male ein Beweis für den Satz, dass es unendliche Mannigfaltigkeiten giebt, die sich nicht gegenseitig eindeutig auf die Gesamtheit aller endlichen ganzen Zahlen \(1\), \(2\), \(3\), \ldots, \(\nu\), \ldots beziehen lassen, oder, wie ich mich auszudrücken pflege, die nicht die Mächtigkeit der Zahlenreihe \(1\), \(2\), \(3\), \ldots, \(\nu\), \ldots haben. Aus dem in § 2 Bewiesenen folgt nämlich ohne weiteres, dass beispielsweise die Gesamtheit aller reellen Zahlen eines beliebigen Intervalles \((\alpha\ldots\beta)\) sich nicht in der Reihenform:
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots\]
vorstellen lässt.

Es lässt sich aber von jenem Satze ein viel einfacherer Beweis liefern, der unabhängig von der Betrachtung der Irrationalzahlen ist.

Sind nämlich \(m\) und \(w\) irgend zwei einander ausschliessende Charaktere, so betrachten wir einen Inbegriff \(M\) von Elementen;
\[E = (x_1, x_2, \ldots, x_\nu, \ldots),\] \NFolio{J01}{76}welche von unendlich vielen Coordinaten \(x_1\), \(x_2\), \ldots, \(x_\nu\), \ldots abhängen, wo jede dieser Coordinaten entweder \(m\) oder \(w\) ist. \(M\) sei die Gesamtheit aller Elemente \(E\).

Zu den Elementen von \(M\) gehören beispielsweise die folgenden drei:
\[\begin{aligned} E^{\text{I}} &= (m, m, m, m, \ldots), \\ E^{\text{II}} &= (w, w, w, w, \ldots), \\ E^{\text{III}} &= (m, w, m, w, \ldots). \end{aligned}\]
Ich behaupte nun, dass eine solche Mannigfaltigkeit \(M\) nicht die Mächtigkeit der Reihe \(1\), \(2\), \ldots, \(\nu\), \ldots hat.

Dies geht aus folgendem Satze hervor:

„Ist \(E_1\), \(E_2\), \ldots, \(E_\nu\), \ldots irgend eine einfach unendliche Reihe von Elementen der Mannigfaltigkeit \(M\), so giebt es stets ein Element \(E_0\) von \(M\), welches mit keinem \(E_\nu\) übereinstimmt.“

Zum Beweise sei:
\[\begin{aligned} E_1 &= (a_{1,1}, a_{1,2}, \ldots, a_{1,\nu}, \ldots), \\ E_2 &= (a_{2,1}, a_{2,2}, \ldots, a_{2,\nu}, \ldots), \\ &\ldots \\ E_\mu &= (a_{\mu,1}, a_{\mu,2}, \ldots, a_{\mu,\nu}, \ldots). \\ &\ldots \end{aligned}\]
Hier sind die \(a_{\mu,\nu}\) in bestimmter Weise \(m\) oder \(w\). Es werde nun eine Reihe \(b_1\), \(b_2\), \ldots, \(b_\nu\), \ldots, so definirt, dass \(b_\nu\) auch nur gleich \(m\) oder \(w\) und von \(a_{\nu,\nu}\) verschieden sei.

Ist also \(a_{\nu,\nu} = m\), so ist \(b_\nu = w\), und ist \(a_{\nu,\nu} = w\), so ist \(b_\nu = m\).

Betrachten wir alsdann das Element:
\[E_0 = (b_1, b_2, b_3, \ldots)\]
von \(M\), so sieht man ohne weiteres, dass die Gleichung:
\[E_0 = E_\mu\]
für keinen positiven ganzzahligen Wert von \(\mu\) erfüllt sein kann, da sonst für das betreffende \(\mu\) und für alle ganzzahligen Werte von \(\nu\):
\[b_\nu = a_{\mu,\nu},\]
also auch im besondern:
\[b_\mu = a_{\mu,\mu}\]
wäre, was durch die Definition von \(b_\nu\) ausgeschlossen ist. Aus diesem Satze folgt unmittelbar, dass die Gesamtheit aller Elemente von \(M\) sich nicht in die Reihenform: \(E_1\), \(E_2\), \ldots, \(E_\nu\), \ldots bringen lässt, da wir sonst vor dem Widerspruch stehen würden, dass ein Ding \(E_0\) sowohl Element von \(M\), wie auch nicht Element von \(M\) wäre.

Dieser Beweis erscheint nicht nur wegen seiner grossen Einfachheit, \NFolio{J01}{77}sondern namentlich auch aus dem Grunde bemerkenswert, weil das darin befolgte Princip sich ohne weiteres auf den allgemeinen Satz ausdehnen lässt, dass die Mächtigkeiten wohldefinirter Mannigfaltigkeiten kein Maximum haben oder, was dasselbe ist, dass jeder gegebenen Mannigfaltigkeit \(L\) eine andere \(M\) an die Seite gestellt werden kann, welche von stärkerer Mächtigkeit ist als \(L\).

Sei beispielsweise \(L\) ein Linearcontinuum, etwa der Inbegriff aller reellen Zahlgrössen \(z\), die \(\geqq 0\) und \(\leqq 1\) sind.

Man verstehe unter \(M\) den Inbegriff aller eindeutigen Functionen \(f(x)\), welche nur die beiden Werte \(0\) oder \(1\) annehmen, während \(x\) alle reellen Werte, die \(\geqq 0\) und \(\leqq 1\) sind, durchläuft.

Dass \(M\) keine kleinere Mächtigkeit hat als \(L\), folgt daraus, dass sich Teilmengen von \(M\) angeben lassen, welche dieselbe Mächtigkeit haben, wie \(L\), z. B. die Teilmenge, welche aus allen Functionen von \(x\) besteht, die für einen einzigen Wert \(x_0\) von \(x\) den Wert \(1\), für alle andern Werte von \(x\) den Wert \(0\) haben.

Es hat aber auch \(M\) nicht gleiche Mächtigkeit mit \(L\), da sich sonst die Mannigfaltigkeit \(M\) in gegenseitig eindeutige Beziehung zu der Veränderlichen \(z\) bringen liesse, und es könnte \(M\) in der Form einer eindeutigen Function der beiden Veränderlichen \(x\) und \(z\):
\[\varphi(x, z)\]
gedacht werden, so dass durch jede Specialisirung von \(z\) ein Element \(f(x) = \varphi(x, z)\) von \(M\) erhalten wird und auch umgekehrt jedes Element \(f(x)\) von \(M\) aus \(\varphi(x, z)\) durch eine einzige bestimmte Specialisirung von \(z\) hervorgeht. Dies führt aber zu einem Widerspruch. Denn versteht man unter \(g(x)\) diejenige eindeutige Function von \(x\), welche nur die Werte \(0\) oder \(1\) annimmt und für jeden Wert von \(x\) von \(\varphi(x, x)\) verschieden ist, so ist einerseits \(g(x)\) ein Element von \(M\), andererseits kann \(g(x)\) durch keine Specialisirung \(z = z_0\) aus \(\varphi(x, z)\) hervorgehen, weil \(\varphi(z_0, z_0)\) von \(g(z_0)\) verschieden ist.

Ist somit die Mächtigkeit von \(M\) weder kleiner noch gleich derjenigen von \(L\), so folgt, dass sie grösser ist als die Mächtigkeit von \(L\). (Vgl. Crelle's Journal, \Go{de-f-C84-242}{Bd. 84 S. 242}.)

Ich habe bereits in den „Grundlagen einer allgemeinen Mannigfaltigkeitslehre“ (Leipzig 1883; Math. Annalen Bd. 21) durch ganz andere Hülfsmittel gezeigt, dass die Mächtigkeiten kein Maximum haben; dort wurde sogar bewiesen, dass der Inbegriff aller Mächtigkeiten, wenn wir letztere ihrer Grösse nach geordnet denken, eine „wohlgeordnete Menge“ bildet, so dass es in der Natur zu jeder Mächtigkeit eine nächst grössere \NFolio{J01}{78}giebt, aber auch auf jede ohne Ende steigende Menge von Mächtigkeiten eine nächst grössere folgt.

Die „Mächtigkeiten“ repräsentiren die einzige und notwendige Verallgemeinerung der endlichen „Cardinalzahlen“, sie sind nichts anderes als die actual-unendlich-grossen Cardinalzahlen, und es kommt ihnen dieselbe Realität und Bestimmtheit zu, wie jenen; nur dass die gesetzmässigen Beziehungen unter ihnen, die auf sie bezügliche „Zahlentheorie“ zum Teil eine andersartige ist, wie im Gebiete des Endlichen.

Die weitere Erschliessung dieses Feldes ist Aufgabe der Zukunft.

\selectlanguage{german}\frenchspacing
\UnitStart{M46}{1}{1895a. Transfinite Mengenlehre, 1}{1}
\Source{Mathematische Annalen 46 (1895), pp. 481–512}
\NFolio{M46}{481}\ChapTitle{Beiträge zur Begründung der transfiniten Mengenlehre.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a./S.}
\Center{(Erster Artikel.)}
\ShortRule
\Center{„Hypotheses non fingo.“}
\Center{„Neque enim leges intellectui aut rebus damus ad arbitrium nostrum, sed tanquam scribae fideles ab ipsius naturae voce latas et prolatas excipimus et describimus.“}
\Center{„Veniet tempus, quo ista quae nunc latent, in lucem dies extrahat et longioris aevi diligentia.“}
\Head{\SecMark{M46-s1}{§ 1. Der Mächtigkeitsbegriff oder die Cardinalzahl}§ 1.}
\Head{Der Mächtigkeitsbegriff oder die Cardinalzahl.}
Unter einer ‚Menge‘ verstehen wir jede Zusammenfassung \(M\) von bestimmten wohlunterschiedenen Objecten \(m\) unsrer Anschauung oder unseres Denkens (welche die ‚Elemente‘ von \(M\) genannt werden) zu einem Ganzen.

In Zeichen drücken wir dies so aus:
\[M = \{m\}. \tag{1}\]
Die Vereinigung mehrerer Mengen \(M,\penalty300  N,\penalty300  P,\penalty300  \ldots\), die keine gemeinsamen Elemente haben, zu einer einzigen bezeichnen wir mit
\[(M, N, P, \ldots). \tag{2}\]
Die Elemente dieser Menge sind also die Elemente von \(M\), von \(N\), von \(P\) etc. zusammengenommen.

‚Theil‘ oder ‚Theilmenge‘ einer Menge \(M\) nennen wir jede \emph{andere} Menge \(M_1\), deren Elemente zugleich Elemente von \(M\) sind.

Ist \(M_2\) ein Theil von \(M_1\), \(M_1\) ein Theil von \(M\), so ist auch \(M_2\) ein Theil von \(M\).

Jeder Menge \(M\) kommt eine bestimmte ‚Mächtigkeit‘ zu, welche wir auch ihre ‚Cardinalzahl‘ nennen.

\emph{‚Mächtigkeit‘ oder ‚Cardinalzahl‘ von \(M\) nennen wir den Allgemeinbegriff, welcher mit Hülfe unseres activen Denkvermögens dadurch aus der Menge \(M\) hervorgeht, dass von der Beschaffenheit ihrer verschiedenen Elemente \(m\) und von der Ordnung ihres Gegebenseins abstrahirt wird.}

\NFolio{M46}{482}Das Resultat dieses zweifachen Abstractionsacts, die Cardinalzahl oder Mächtigkeit von \(M\), bezeichnen wir mit
\[\bar{\bar{M}}. \tag{3}\]

Da aus jedem einzelnen Elemente \(m\), wenn man von seiner Beschaffenheit absieht, eine ‚Eins‘ wird, so ist die Cardinalzahl \(\bar{\bar{M}}\) selbst eine bestimmte aus lauter Einsen zusammengesetzte Menge, die als intellectuelles Abbild oder Projection der gegebenen Menge \(M\) in unserm Geiste Existenz hat.

\emph{Zwei Mengen \(M\) und \(N\) nennen wir ‚äquivalent‘ und bezeichnen dies mit}
\[M \sim N \text{ \emph{oder} } N \sim M, \tag{4}\]
\emph{wenn es möglich ist, dieselben gesetzmässig in eine derartige Beziehung zu einander zu setzen, dass jedem Element der einen von ihnen ein und nur ein Element der andern entspricht.}

Jedem Theil \(M_1\) von \(M\) entspricht alsdann ein bestimmter äquivalenter Theil \(N_1\) von \(N\) und umgekehrt.

Hat man ein solches Zuordnungsgesetz zweier äquivalenten Mengen, so lässt sich dasselbe (abgesehen von dem Falle, dass jede von ihnen aus nur einem Elemente besteht) mannigfach modificiren. Namentlich kann stets die Vorsorge getroffen werden, dass einem besonderen Elemente \(m_0\) von \(M\) irgend ein besonderes Element \(n_0\) von \(N\) entspricht. Denn entsprechen bei dem anfänglichen Gesetze die Elemente \(m_0\) und \(n_0\) noch nicht einander, vielmehr dem Elemente \(m_0\) von \(M\) das Element \(n_1\) von \(N\), dem Elemente \(n_0\) von \(N\) das Element \(m_1\) von \(M\), so nehme man das modificirte Gesetz, wonach \(m_0\) und \(n_0\) und ebenso \(m_1\) und \(n_1\) entsprechende Elemente beider Mengen werden, an den übrigen Elementen jedoch das erste Gesetz erhalten bleibt. Hierdurch ist jener Zweck erreicht.

\emph{Jede Menge ist sich selbst äquivalent:}
\[M \sim M. \tag{5}\]
\emph{Sind zwei Mengen einer dritten äquivalent, so sind sie auch unter einander äquivalent:}
\[\text{\emph{aus} } M \sim P \text{ \emph{und} } N \sim P \text{ \emph{folgt} } M \sim N. \tag{6}\]

Von fundamentaler Bedeutung ist es, \emph{dass zwei Mengen \(M\) und \(N\) dann und nur dann dieselbe Cardinalzahl haben, wenn sie äquivalent sind:}
\[\text{\emph{aus} } M \sim N \text{ \emph{folgt} } \bar{\bar{M}} = \bar{\bar{N}}, \tag{7}\]
\emph{und}
\[\text{\emph{aus} } \bar{\bar{M}} = \bar{\bar{N}} \text{ \emph{folgt} } M \sim N. \tag{8}\]
\emph{Die Aequivalenz von Mengen bildet also das nothwendige und untrügliche Criterium für die Gleichheit ihrer Cardinalzahlen.}

\NFolio{M46}{483}In der That bleibt nach der obigen Definition der Mächtigkeit die Cardinalzahl \(\bar{\bar{M}}\) ungeändert, wenn an Stelle eines Elementes oder auch an Stelle mehrerer, selbst aller Elemente \(m\) von \(M\) je ein anderes Ding substituirt wird.

Ist nun \(M \sim N\), so liegt ein Zuordnungsgesetz zu Grunde, durch welches \(M\) und \(N\) gegenseitig eindeutig auf einander bezogen sind; dabei entspreche dem Elemente \(m\) von \(M\) das Element \(n\) von \(N\). Wir können uns alsdann an Stelle jedes Elementes \(m\) von \(M\) das entsprechende Element \(n\) von \(N\) substituirt denken, und es verwandelt sich dabei \(M\) in \(N\) ohne Aenderung der Cardinalzahl; es ist folglich
\[\bar{\bar{M}} = \bar{\bar{N}}.\]

Die Umkehrung des Satzes ergiebt sich aus der Bemerkung, dass zwischen den Elementen von \(M\) und den verschiedenen Einsen ihrer Cardinalzahl \(\bar{\bar{M}}\) ein gegenseitig eindeutiges Zuordnungsverhältniss besteht. Denn es wächst gewissermassen, wie wir sahen, \(\bar{\bar{M}}\) so aus \(M\) heraus, dass dabei aus jedem Elemente \(m\) von \(M\) eine besondere Eins von \(\bar{\bar{M}}\) wird. Wir können daher sagen, dass
\[M \sim \bar{\bar{M}}. \tag{9}\]
Ebenso ist \(N \sim \bar{\bar{N}}\). Ist also \(\bar{\bar{M}} = \bar{\bar{N}}\), so folgt nach (6) \(M \sim N\).

Wir heben noch den aus dem Begriff der Aequivalenz unmittelbar folgenden Satz hervor:

\emph{Sind \(M,\penalty300  N,\penalty300  P,\penalty300  \ldots\) Mengen, die keine gemeinsamen Elemente haben, \(M',\penalty300  N',\penalty300  P',\penalty300  \ldots\) ebensolche jenen entsprechende Mengen, und ist}
\[M \sim M', N \sim N', P \sim P', \ldots,\]
\emph{so ist auch immer}
\[(M, N, P, \ldots) \sim (M', N', P', \ldots).\]

\Head{\SecMark{M46-s2}{§ 2. Das ‚Grösser‘ und ‚Kleiner‘ bei Mächtigkeiten}§ 2.}
\Head{Das ‚Grösser‘ und ‚Kleiner‘ bei Mächtigkeiten.}
Sind bei zwei Mengen \(M\) und \(N\) mit den Cardinalzahlen \(\mathfrak{a} = \bar{\bar{M}}\) und \(\mathfrak{b} = \bar{\bar{N}}\) die \emph{zwei} Bedingungen erfüllt:

1) \emph{es giebt keinen Theil von \(M\), der mit \(N\) äquivalent ist,}

2) \emph{es giebt einen Theil \(N_1\) von \(N\), so dass \(N_1 \sim M\),} so ist zunächst ersichtlich, dass dieselben erfüllt bleiben, wenn in ihnen \(M\) und \(N\) durch zwei denselben äquivalente Mengen \(M'\) und \(N'\) ersetzt werden; \emph{sie drücken daher eine bestimmte Beziehung der Cardinalzahlen \(\mathfrak{a}\) und \(\mathfrak{b}\) zu einander aus.}

\NFolio{M46}{484}Ferner \emph{ist die Aequivalenz von \(M\) und \(N\), also die Gleichheit von \(\mathfrak{a}\) und \(\mathfrak{b}\) ausgeschlossen;} denn wäre \(M \sim N\), so hätte man, weil \(N_1 \sim M\), auch \(N_1 \sim N\) und es müsste wegen \(M \sim N\) auch ein Theil \(M_1\) von \(M\) existiren, so dass \(M_1 \sim M\), also auch \(M_1 \sim N\) wäre, was der Bedingung 1) widerspricht.

Drittens \emph{ist die Beziehung von \(\mathfrak{a}\) zu \(\mathfrak{b}\) eine solche, dass sie dieselbe Beziehung von \(\mathfrak{b}\) zu \(\mathfrak{a}\) unmöglich macht;} denn wenn in 1) und 2) die Rollen von \(M\) und \(N\) vertauscht werden, so entstehen daraus zwei Bedingungen, die jenen contradictorisch entgegengesetzt sind.

\emph{Wir drücken die durch} 1) \emph{und} 2) \emph{charakterisirte Beziehung von \(\mathfrak{a}\) zu \(\mathfrak{b}\) so aus, dass wir sagen: \(\mathfrak{a}\) ist kleiner als \(\mathfrak{b}\) oder auch \(\mathfrak{b}\) ist grösser als \(\mathfrak{a}\),} in Zeichen:
\[\mathfrak{a} < \mathfrak{b} \text{ oder } \mathfrak{b} > \mathfrak{a}. \tag{1}\]
Man beweist leicht, dass
\[\text{wenn } \mathfrak{a} < \mathfrak{b}, \quad \mathfrak{b} < \mathfrak{c}, \text{ dann immer } \mathfrak{a} < \mathfrak{c}. \tag{2}\]
Ebenso folgt ohne Weiteres aus jener Definition, dass, \emph{wenn \(P_1\) Theil einer Menge \(P\) ist, aus \(\mathfrak{a} < \bar{\bar{P}}_1\) immer auch \(\mathfrak{a} < \bar{\bar{P}}\) und aus \(\bar{\bar{P}} < \mathfrak{b}\) immer auch \(\bar{\bar{P}}_1 < \mathfrak{b}\) sich ergiebt.}

Wir haben gesehen, dass von den drei Beziehungen
\[\mathfrak{a} = \mathfrak{b}, \quad \mathfrak{a} < \mathfrak{b}, \quad \mathfrak{b} < \mathfrak{a}\]
jede einzelne die beiden anderen ausschliesst.

\emph{Dagegen versteht es sich keineswegs von selbst und dürfte an dieser Stelle unseres Gedankenganges kaum zu beweisen sein, dass bei irgend zwei Cardinalzahlen \(\mathfrak{a}\) und \(\mathfrak{b}\) eine von jenen drei Beziehungen nothwendig realisirt sein müsse.}

Erst später, wenn wir einen Ueberblick über die aufsteigende Folge der transfiniten Cardinalzahlen und eine Einsicht in ihren Zusammenhang gewonnen haben werden, wird sich die Wahrheit des Satzes ergeben:

A. \emph{„Sind \(\mathfrak{a}\) und \(\mathfrak{b}\) zwei beliebige Cardinalzahlen, so ist entweder \(\mathfrak{a} = \mathfrak{b}\) oder \(\mathfrak{a} < \mathfrak{b}\) oder \(\mathfrak{a} > \mathfrak{b}\).“}

Auf's Einfachste lassen sich aus diesem Satze die folgenden ableiten, von denen wir aber vorläufig keinerlei Gebrauch machen dürfen:

B. \emph{„Sind zwei Mengen \(M\) und \(N\) so beschaffen, dass \(M\) mit einem Theil \(N_1\) von \(N\) und \(N\) mit einem Theil \(M_1\) von \(M\) äquivalent ist, so sind auch \(M\) und \(N\) äquivalent.“}

C. \emph{„Ist \(M_1\) ein Theil einer Menge \(M\), \(M_2\) ein Theil der Menge \(M_1\), und sind die Mengen \(M\) und \(M_2\) äquivalent, so ist auch \(M_1\) den Mengen \(M\) und \(M_2\) äquivalent.“}

D. \emph{„Ist bei zwei Mengen \(M\) und \(N\) die Bedingung erfüllt, dass \(N\) weder mit \(M\) selbst, noch mit einem Theile von \(M\) äquivalent ist, so giebt es einen Theil \(N_1\) von \(N\), der mit \(M\) äquivalent ist.“}

E. \emph{„Sind zwei Mengen \(M\) und \(N\) nicht äquivalent, und giebt es einen Theil \(N_1\) von \(N\), der mit \(M\) äquivalent ist, so ist kein Theil von \(M\) mit \(N\) äquivalent.“}

\NFolio{M46}{485}\Head{\SecMark{M46-s3}{§ 3. Die Addition und Multiplication von Mächtigkeiten}§ 3.}
\Head{Die Addition und Multiplication von Mächtigkeiten.}
Die Vereinigung zweier Mengen \(M\) und \(N\), die keine gemeinschaftlichen Elemente haben, wurde in \Go{de-M46-s1}{§ 1}, (2) mit \((M, N)\) bezeichnet. Wir nennen sie die \emph{‚Vereinigungsmenge von \(M\) und \(N\)‘}.

Sind \(M', N'\) zwei andere Mengen ohne gemeinschaftliche Elemente, und ist \(M \sim M', N \sim N'\), so sahen wir, dass auch
\[(M, N) \sim (M', N').\]
Daraus folgt, dass die Cardinalzahl von \((M, N)\) nur von den Cardinalzahlen \(\bar{\bar{M}} = \mathfrak{a}\) und \(\bar{\bar{N}} = \mathfrak{b}\) abhängt.

Dies führt zur Definition der Summe von \(\mathfrak{a}\) und \(\mathfrak{b}\), indem wir setzen:
\[\mathfrak{a} + \mathfrak{b} = (\overline{\overline{M, N}}). \tag{1}\]
Da im Mächtigkeitsbegriff von der Ordnung der Elemente abstrahirt ist, so folgt ohne Weiteres
\[\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a} \tag{2}\]
und für je drei Cardinalzahlen \(\mathfrak{a}, \mathfrak{b}, \mathfrak{c}\)
\[\mathfrak{a} + (\mathfrak{b} + \mathfrak{c}) = (\mathfrak{a} + \mathfrak{b}) + \mathfrak{c}. \tag{3}\]
Wir kommen zur Multiplication.

Jedes Element \(m\) einer Menge \(M\) lässt sich mit jedem Elemente \(n\) einer andern Menge \(N\) zu einem neuen Elemente \((m, n)\) verbinden; für die Menge aller dieser Verbindungen \((m, n)\) setzen wir die Bezeichnung \((M . N)\) fest. Wir nennen sie die \emph{‚Verbindungsmenge von \(M\) und \(N\)‘}. Es ist also
\[(M . N) = \{(m, n)\}. \tag{4}\]
Man überzeugt sich, dass auch die Mächtigkeit von \((M . N)\) nur von den Mächtigkeiten \(\bar{\bar{M}} = \mathfrak{a}\), \(\bar{\bar{N}} = \mathfrak{b}\) abhängt; denn ersetzt man die Mengen \(M\) und \(N\) durch die ihnen äquivalenten Mengen
\[M' = \{m'\} \text{ und } N' = \{n'\}\]
und betrachtet man \(m, m'\) sowie \(n, n'\) als zugeordnete Elemente, so wird die Menge
\[(M' . N') = \{(m', n')\}\]
dadurch in ein gegenseitig eindeutiges Zuordnungsverhältniss zu \((M . N)\) gebracht, dass man \((m, n)\) und \((m', n')\) als einander entsprechende Elemente ansieht; es ist also
\[(M' . N') \sim (M . N). \tag{5}\]

Wir definiren nun das Product \(\mathfrak{a} . \mathfrak{b}\) durch die Gleichung
\[\mathfrak{a} . \mathfrak{b} = (\overline{\overline{M . N}}). \tag{6}\] \NFolio{M46}{486}Eine Menge mit der Cardinalzahl \(\mathfrak{a} . \mathfrak{b}\) lässt sich aus zwei Mengen \(M\) und \(N\) mit den Cardinalzahlen \(\mathfrak{a}\) und \(\mathfrak{b}\) auch nach folgender Regel herstellen: man gehe von der Menge \(N\) aus und ersetze in ihr jedes Element \(n\) durch eine Menge \(M_n \sim M\); fasst man die Elemente aller dieser Mengen \(M_n\) zu einem Ganzen \(S\) zusammen, so sieht man leicht, dass
\[S \sim (M . N), \tag{7}\]
folglich
\[\bar{\bar{S}} = \mathfrak{a} . \mathfrak{b}.\]
Denn wird bei irgend einem zu Grunde liegenden Zuordnungsgesetze der beiden äquivalenten Mengen \(M\) und \(M_n\) das dem Elemente \(m\) von \(M\) entsprechende Element von \(M_n\) mit \(m_n\) bezeichnet, so hat man:
\[S = \{m_n\}, \tag{8}\]
und es lassen sich daher die Mengen \(S\) und \((M . N)\) dadurch gegenseitig eindeutig auf einander beziehen, dass \(m_n\) und \((m, n)\) als entsprechende Elemente angesehen werden.

Aus unseren Definitionen folgen leicht die Sätze:
\[\mathfrak{a} . \mathfrak{b} = \mathfrak{b} . \mathfrak{a}, \tag{9}\]
\[\mathfrak{a} . (\mathfrak{b} . \mathfrak{c}) = (\mathfrak{a} . \mathfrak{b}) . \mathfrak{c}, \tag{10}\]
\[\mathfrak{a}(\mathfrak{b} + \mathfrak{c}) = \mathfrak{a}\mathfrak{b} + \mathfrak{a}\mathfrak{c}, \tag{11}\]
weil
\[\begin{gathered} (M . N) \sim (N . M), \\ \left(M . (N . P)\right) \sim \left((M . N) . P\right), \\ \left(M . (N, P)\right) \sim \left((M . N), (M . P)\right). \end{gathered}\]
\emph{Addition und Multiplication von Mächtigkeiten unterliegen also allgemein dem commutativen, associativen und distributiven Gesetze.}

\Head{\SecMark{M46-s4}{§ 4. Die Potenzirung von Mächtigkeiten}§ 4.}
\Head{Die Potenzirung von Mächtigkeiten.}
Unter einer \emph{‚Belegung der Menge \(N\) mit Elementen der Menge \(M\)‘} oder einfacher ausgedrückt, unter einer \emph{‚Belegung von \(N\) mit \(M\)‘} verstehen wir ein Gesetz, durch welches mit jedem Elemente \(n\) von \(N\) je ein bestimmtes Element von \(M\) verbunden ist, wobei ein und dasselbe Element von \(M\) wiederholt zur Anwendung kommen kann. Das mit \(n\) verbundene Element von \(M\) ist gewissermassen eine eindeutige Function von \(n\) und kann etwa mit \(f(n)\) bezeichnet werden; sie heisse ‚\emph{Belegungsfunction} von \(n\)‘; die entsprechende Belegung von \(N\) werde \(f(N)\) genannt.

\NFolio{M46}{487}Zwei Belegungen \(f_1(N)\) und \(f_2(N)\) heissen dann und nur dann gleich, wenn \emph{für alle Elemente \(n\) von \(N\)} die Gleichung erfüllt ist:
\[f_1(n) = f_2(n), \tag{1}\]
so dass, wenn auch nur für ein einziges besonderes Element \(n = n_0\) diese Gleichung nicht besteht, \(f_1(N)\) und \(f_2(N)\) als verschiedene Belegungen von \(N\) charakterisirt sind.

Beispielsweise kann, wenn \(m_0\) ein besonderes Element von \(M\) ist, festgesetzt sein, dass für alle \(n\)
\[f(n) = m_0\]
sei; dieses Gesetz constituirt eine besondere Belegung von \(N\) mit \(M\).

Eine andere Art von Belegungen ergiebt sich, wenn \(m_0\) und \(m_1\) zwei verschiedene besondere Elemente von \(M\) sind, \(n_0\) ein besonderes Element von \(N\) ist, durch die Festsetzung:
\[\begin{gathered} f(n_0) = m_0, \\ f(n) = m_1 \end{gathered}\]
für alle \(n\), die von \(n_0\) verschieden sind.

Die Gesammtheit aller verschiedenen Belegungen von \(N\) mit \(M\) bildet eine bestimmte Menge mit den Elementen \(f(N)\); wir nennen sie die \emph{‚Belegungsmenge von \(N\) mit \(M\)‘} und bezeichnen sie durch \((N | M)\). Es ist also:
\[(N | M) = \{f(N)\}. \tag{2}\]
Ist \(M \sim M'\) und \(N \sim N'\), so findet man leicht, dass auch
\[(N | M) \sim (N' | M'). \tag{3}\]
Die Cardinalzahl von \((N | M)\) hängt also nur von den Cardinalzahlen \(\bar{\bar{M}} = \mathfrak{a}\) und \(\bar{\bar{N}} = \mathfrak{b}\) ab; sie dient uns zur Definition der Potenz \(\mathfrak{a}^{\mathfrak{b}}\):
\[\mathfrak{a}^{\mathfrak{b}} = (\overline{\overline{N | M}}). \tag{4}\]
Für drei beliebige Mengen \(M\), \(N\) und \(P\) beweist man leicht die Sätze:
\[\left((N | M) . (P | M)\right) \sim \left((N, P) | M\right), \tag{5}\]
\[\left((P | M) . (P | N)\right) \sim \left(P | (M . N)\right), \tag{6}\]
\[\left(P | (N | M)\right) \sim \left((P . N) | M\right), \tag{7}\]
aus denen, wenn \(\bar{\bar{P}} = \mathfrak{c}\) gesetzt wird, auf Grund von (4) und im Hinblick auf \Go{de-M46-s3}{§ 3}, die für drei beliebige Cardinalzahlen \(\mathfrak{a}\), \(\mathfrak{b}\) und \(\mathfrak{c}\) gültigen Sätze sich ergeben:
\[\mathfrak{a}^{\mathfrak{b}} . \mathfrak{a}^{\mathfrak{c}} = \mathfrak{a}^{\mathfrak{b} + \mathfrak{c}}, \tag{8}\]
\[\mathfrak{a}^{\mathfrak{c}} . \mathfrak{b}^{\mathfrak{c}} = (\mathfrak{a} . \mathfrak{b})^{\mathfrak{c}}, \tag{9}\]
\[(\mathfrak{a}^{\mathfrak{b}})^{\mathfrak{c}} = \mathfrak{a}^{\mathfrak{b} \cdot \mathfrak{c}}. \tag{10}\]

\NFolio{M46}{488}Wie inhaltreich und weittragend diese einfachen auf die Mächtigkeiten ausgedehnten Formeln sind, erkennt man an folgendem Beispiel:

Bezeichnen wir die Mächtigkeit des Linearcontinuums \(X\) (d. h. des Inbegriffs \(X\) aller reellen Zahlen \(x\), die \(\geqq 0\) und \(\leqq 1\) sind) mit \(\mathfrak{o}\), so überzeugt man sich leicht, dass sie sich unter anderm durch die Formel
\[\mathfrak{o} = 2^{\aleph_0} \tag{11}\]
darstellen lässt, wo über die Bedeutung von \(\aleph_0\) der \Go{de-M46-s6}{§ 6} Aufschluss giebt.

In der That ist \(2^{\aleph_0}\) nach (4) nichts anderes als die Mächtigkeit aller Darstellungen
\[x = \frac{f(1)}{2} + \frac{f(2)}{2^2} + \cdots + \frac{f(\nu)}{2^\nu} + \cdots \quad (\text{wo } f(\nu) = 0 \text{ oder } 1) \tag{12}\]
der Zahlen \(x\) im Zweiersystem. Beachten wir hierbei, dass jede Zahl \(x\) nur einmal zur Darstellung kommt, mit Ausnahme der Zahlen \(x = \frac{2\nu + 1}{2^\mu} < 1\), die zweimal dargestellt werden, so haben wir, wenn wir die „abzählbare“ Gesammtheit der letzteren mit \(\{s_\nu\}\) bezeichnen, zunächst
\[2^{\aleph_0} = \overline{\overline{(\{s_\nu\}, X)}}.\]
Hebt man aus \(X\) irgend eine „abzählbare“ Menge \(\{t_\nu\}\) heraus und bezeichnet den Rest mit \(X_1\), so ist
\[\begin{gathered} X = (\{t_\nu\}, X_1) = (\{t_{2\nu-1}\}, \{t_{2\nu}\}, X_1), \\ (\{s_\nu\}, X) = (\{s_\nu\}, \{t_\nu\}, X_1), \\ \{t_{2\nu-1}\} \sim \{s_\nu\}, \quad \{t_{2\nu}\} \sim \{t_\nu\}, \quad X_1 \sim X_1, \end{gathered}\]
mithin
\[X \sim (\{s_\nu\}, X),\]
also (\Go{de-M46-s1}{§ 1})
\[2^{\aleph_0} = \bar{\bar{X}} = \mathfrak{o}.\]

Aus (11) folgt durch Quadriren (nach \Go{de-M46-s6}{§ 6}, (6))
\[\mathfrak{o} \cdot \mathfrak{o} = 2^{\aleph_0} \cdot 2^{\aleph_0} = 2^{\aleph_0 + \aleph_0} = 2^{\aleph_0} = \mathfrak{o}\]
und hieraus durch fortgesetzte Multiplication mit \(\mathfrak{o}\)
\[\mathfrak{o}^\nu = \mathfrak{o}, \tag{13}\]
wo \(\nu\) irgend eine endliche Cardinalzahl ist.

Erhebt man beide Seiten von (11) zur Potenz \(\aleph_0\), so erhält man
\[\mathfrak{o}^{\aleph_0} = \left(2^{\aleph_0}\right)^{\aleph_0} = 2^{\aleph_0 \cdot \aleph_0}.\]
Da aber nach \Go{de-M46-s6}{§ 6}, (8) \(\aleph_0 \cdot \aleph_0 = \aleph_0\), so ist
\[\mathfrak{o}^{\aleph_0} = \mathfrak{o}. \tag{14}\]
Die Formeln (13) und (14) haben aber keine andere Bedeutung als diese: „Das \(\nu\)-dimensionale sowohl, wie das \(\aleph_0\)-dimensionale Continuum haben die Mächtigkeit des eindimensionalen Continuums.“ Es wird also \emph{der ganze Inhalt} der Arbeit im \(84^{\text{ten}}\) Bande des Crelle'schen Journals, pag. 242 \emph{mit diesen wenigen Strichen} aus den \emph{Grundformeln des Rechnens mit Mächtigkeiten} rein algebraisch abgeleitet.

\NFolio{M46}{489}\Head{\SecMark{M46-s5}{§ 5. Die endlichen Cardinalzahlen}§ 5.}
\Head{Die endlichen Cardinalzahlen.}
Es soll zunächst gezeigt werden, wie die dargelegten Principien, auf welchen später die Lehre von den actual unendlichen oder transfiniten Cardinalzahlen aufgebaut werden soll, auch die natürlichste, kürzeste und strengste Begründung der endlichen Zahlenlehre liefern.

Einem einzelnen Ding \(e_0\), wenn wir es unter den Begriff einer Menge \(E_0 = (e_0)\) subsumiren, entspricht als Cardinalzahl das, was wir ‚Eins‘ nennen und mit \(1\) bezeichnen; wir haben:
\[1 = \bar{\bar{E}}_0. \tag{1}\]
Man vereinige nun mit \(E_0\) ein anderes Ding \(e_1\), die Vereinigungsmenge heisse \(E_1\), so dass
\[E_1 = (E_0, e_1) = (e_0, e_1). \tag{2}\]
Die Cardinalzahl von \(E_1\) heisst ‚Zwei‘ und wird mit \(2\) bezeichnet
\[2 = \bar{\bar{E}}_1. \tag{3}\]

Durch Hinzufügung neuer Elemente erhalten wir die Reihe der Mengen
\[E_2 = (E_1, e_2), \quad E_3 = (E_2, e_3), \ldots,\]
welche in unbegrenzter Folge uns successive die übrigen, mit \(3,\penalty300  4,\penalty300  5,\penalty300  \ldots\) bezeichneten, sogenannten \emph{endlichen Cardinalzahlen} liefern. Die hierbei vorkommende hülfsweise Verwendung derselben Zahlen als Indices rechtfertigt sich daraus, dass eine Zahl erst dann in dieser Bedeutung gebraucht wird, nachdem sie als Cardinalzahl definirt worden ist. Wir haben, wenn unter \(\nu - 1\) die der Zahl \(\nu\) in jener Reihe nächstvorangehende verstanden wird,
\[\nu = \bar{\bar{E}}_{\nu-1}, \tag{4}\]
\[E_\nu = (E_{\nu-1}, e_\nu) = (e_0, e_1, \ldots e_\nu). \tag{5}\]
Aus der Summendefinition in \Go{de-M46-s3}{§ 3} folgt:
\[\bar{\bar{E}}_\nu = \bar{\bar{E}}_{\nu-1} + 1, \tag{6}\]
d. h. jede endliche Cardinalzahl (ausser \(1\)) ist die Summe aus der nächst vorhergehenden und \(1\).

Bei unserm Gedankengange treten nun folgende drei Sätze in den Vordergrund:

A. \emph{„Die Glieder der unbegrenzten Reihe endlicher Cardinalzahlen}
\[1, 2, 3, \ldots \nu, \ldots\]
\emph{sind alle unter einander verschieden} (d. h. die in \Go{de-M46-s1}{§ 1} aufgestellte Aequivalenzbedingung ist an den entsprechenden Mengen nicht erfüllt)“.

\NFolio{M46}{490}B. \emph{„Jede dieser Zahlen \(\nu\) ist grösser, als die ihr vorangehenden und kleiner, als die auf sie folgenden} (\Go{de-M46-s2}{§ 2}).“

C. \emph{„Es giebt keine Cardinalzahlen, welche ihrer Grösse nach zwischen zwei benachbarten \(\nu\) und \(\nu + 1\) lägen} (\Go{de-M46-s2}{§ 2}).“

Die Beweise dieser Sätze stützen wir auf die zwei folgenden D und E, welche daher zunächst zu erhärten sind.

D. \emph{„Ist \(M\) eine Menge von solcher Beschaffenheit, dass sie mit keiner von ihren Theilmengen gleiche Mächtigkeit hat, so hat auch die Menge \((M, e)\), welche aus \(M\) durch Hinzufügung eines einzigen neuen Elementes \(e\) hervorgeht, dieselbe Beschaffenheit, mit keiner von ihren Theilmengen gleiche Mächtigkeit zu haben.“}

E. \emph{„Ist \(N\) eine Menge mit der endlichen Cardinalzahl \(\nu\), \(N_1\) irgend eine Theilmenge von \(N\), so ist die Cardinalzahl von \(N_1\) gleich einer der vorangehenden Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu - 1\).“}

\Sp{Beweis von} D. Nehmen wir an, es hätte die Menge \((M, e)\) mit einer ihrer Theilmengen, wir wollen sie \(N\) nennen, gleiche Mächtigkeit, so sind zwei Fälle zu unterscheiden, die beide auf einen Widerspruch führen:

1) Die Menge \(N\) enthält \(e\) als Element; es sei \(N = (M_1, e)\); dann ist \(M_1\) ein Theil von \(M\), weil \(N\) ein Theil von \((M, e)\) ist. Wie wir in \Go{de-M46-s1}{§ 1} sahen, lässt sich das Zuordnungsgesetz der beiden äquivalenten Mengen \((M, e)\) und \((M_1, e)\) so modificiren, dass das Element \(e\) der einen demselben Element \(e\) der andern entspricht; alsdann sind von selbst auch \(M\) und \(M_1\) gegenseitig eindeutig auf einander bezogen. Dies streitet aber gegen die Voraussetzung, dass \(M\) mit seinem Theile \(M_1\) nicht gleiche Mächtigkeit hat.

2) Die Theilmenge \(N\) von \((M, e)\) enthält \(e\) nicht als Element, so ist \(N\) entweder \(M\) oder ein Theil von \(M\). Bei dem zu Grunde liegenden Zuordnungsgesetze zwischen \((M, e)\) und \(N\) möge das Element \(e\) der ersteren dem Elemente \(f\) der letzteren entsprechen. Sei \(N = (M_1, f)\); dann wird gleichzeitig die Menge \(M\) in gegenseitig eindeutige Beziehung zu \(M_1\) gesetzt sein; \(M_1\) ist aber als Theil von \(N\) jedenfalls auch ein Theil von \(M\). Es wäre auch hier \(M\) einem seiner Theile äquivalent, gegen die Voraussetzung.

\Sp{Beweis von} E. Es werde die Richtigkeit des Satzes bis zu einem gewissen \(\nu\) vorausgesetzt und dann auf die Gültigkeit für das nächstfolgende \(\nu + 1\) wie folgt geschlossen.

Als Menge mit der Cardinalzahl \(\nu + 1\) werde \(E_\nu = (e_0, e_1, \ldots e_\nu)\) zu Grunde gelegt; ist der Satz für diese richtig, so folgt ohne Weiteres (\Go{de-M46-s1}{§ 1}) auch seine Gültigkeit für jede andere Menge mit derselben Cardinalzahl \(\nu + 1\). Sei \(E'\) irgend ein Theil von \(E_\nu\); wir unterscheiden folgende Fälle:

1) \(E'\) enthält \(e_\nu\) nicht als Element, dann ist \(E\)\Sic{c165} entweder \(E_{\nu-1}\) \NFolio{M46}{491}oder ein Theil von \(E_{\nu-1}\), hat also zur Cardinalzahl entweder \(\nu\) oder eine der Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu - 1\), weil wir ja unsern Satz als richtig für die Menge \(E_{\nu-1}\) mit der Cardinalzahl \(\nu\) voraussetzen.

2) \(E'\) besteht aus dem einzigen Element \(e_\nu\), dann ist \(\overline{\overline{E'}} = 1\).

3) \(E'\) besteht aus \(e_\nu\) und einer Menge \(E''\), so dass \(E' = (E'', e_\nu)\)\Sic{c166} \(E''\) ist ein Theil von \(E_{\nu-1}\), hat also vorausgesetztermassen zur Cardinalzahl eine der Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu - 1\).

Nun ist aber \(\overline{\overline{E'}} = \overline{\overline{E''}} + 1\), daher hat \(E'\) zur Cardinalzahl eine der Zahlen \(2, 3, \ldots \nu\).

\Sp{Beweis von} A. Jede der von uns mit \(E_\nu\) bezeichneten Mengen hat die Beschaffenheit, mit keiner ihrer Theilmengen äquivalent zu sein. Denn nimmt man an, dass dies für ein gewisses \(\nu\) richtig sei, so folgt aus dem Satze D dasselbe für das nächstfolgende \(\nu + 1\).

Für \(\nu = 1\) erkennt man aber unmittelbar, dass die Menge \(E_1 = (e_0, e_1)\) keiner ihrer Theilmengen, die hier \((e_0)\) und \((e_1)\) sind, äquivalent ist.

Betrachten wir nun irgend zwei Zahlen \(\mu\) und \(\nu\) der Reihe \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots\) und ist \(\mu\) die frühere, \(\nu\) die spätere, so ist \(E_{\mu-1}\) eine Theilmenge von \(E_{\nu-1}\); es sind daher \(E_{\mu-1}\) und \(E_{\nu-1}\) nicht äquivalent; die zugehörigen Cardinalzahlen \(\mu = \bar{\bar{E}}_{\mu-1}\) und \(\nu = \bar{\bar{E}}_{\nu-1}\) sind somit nicht gleich.

\Sp{Beweis von} B. Ist von den beiden endlichen Cardinalzahlen \(\mu\) und \(\nu\) die erste die frühere, die zweite die spätere, so ist \(\mu < \nu\). Denn betrachten wir die beiden Mengen \(M = E_{\mu-1}\) und \(N = E_{\nu-1}\), so ist an ihnen jede der beiden Bedingungen in \Go{de-M46-s2}{§ 2} für \(\bar{\bar{M}} < \bar{\bar{N}}\) erfüllt. Die Bedingung 1) ist erfüllt, weil nach Satz E eine Theilmenge von \(M = E_{\mu-1}\) nur eine von den Cardinalzahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \mu - 1\) haben, also der Menge \(N = E_{\nu-1}\) nach Satz A nicht äquivalent sein kann. Die Bedingung 2) ist erfüllt, weil hier \(M\) selbst ein Theil von \(N\) ist.

\Sp{Beweis von} C. Sei \(\mathfrak{a}\) eine Cardinalzahl, die kleiner ist als \(\nu + 1\). Wegen der Bedingung 2) des \Go{de-M46-s2}{§ 2} giebt es eine Theilmenge von \(E_\nu\) mit der Cardinalzahl \(\mathfrak{a}\). Nach Satz E kommt einer Theilmenge von \(E_\nu\) nur eine der Cardinalzahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu\) zu.

Es ist also \(\mathfrak{a}\) gleich einer von den Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu\).

Nach Satz B ist keine von diesen grösser als \(\nu\).

Folglich giebt es keine Cardinalzahl \(\mathfrak{a}\), die kleiner als \(\nu + 1\) und grösser als \(\nu\) wäre.~---

Von Bedeutung für das Spätere ist folgender Satz:

F. \emph{„Ist \(K\) irgend eine Menge von verschiedenen endlichen Cardinalzahlen, so giebt es unter ihnen eine \(\varkappa_1\), die kleiner als die übrigen, also die kleinste von allen ist.“}

\NFolio{M46}{492}\Sp{Beweis}. Die Menge \(K\) enthält entweder die Zahl \(1\), dann ist diese die kleinste, \(\varkappa_1 = 1\); oder nicht. Im letzteren Falle sei \(J\) der Inbegriff \emph{aller} derjenigen Cardinalzahlen unsrer Reihe \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots\), welche kleiner sind, als die in \(K\) vorkommenden. Gehört eine Zahl \(\nu\) zu \(J\), so gehören auch alle Zahlen \(< \nu\) zu \(J\). Es muss aber \(J\) ein Element \(\nu_1\) haben, so dass \(\nu_1 + 1\) und folglich auch alle grösseren Zahlen nicht zu \(J\) gehören, weil sonst \(J\) die Gesammtheit aller endlichen Zahlen umfassen würde, während doch die zu \(K\) gehörigen Zahlen nicht in \(J\) enthalten sind. \(J\) ist also nichts anderes als der Abschnitt \((1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu_1)\). Die Zahl \(\nu_1 + 1 = \varkappa_1\) ist nothwendig ein Element von \(K\) und kleiner als die übrigen.

Aus F schliesst man auf:

G. \emph{„Jede Menge \(K = \{\varkappa\}\) von verschiedenen endlichen Cardinalzahlen lässt sich in die Reihenform}
\[K = (\varkappa_1, \varkappa_2, \varkappa_3, \ldots)\]
\emph{bringen, so dass}
\[\varkappa_1 < \varkappa_2 < \varkappa_3 \ldots.\text{“}\]

\Head{\SecMark{M46-s6}{§ 6. Die kleinste transfinite Cardinalzahl Alef-null}§ 6.}
\Head{Die kleinste transfinite Cardinalzahl Alef-null.}
Die Mengen mit endlicher Cardinalzahl heissen \emph{‚endliche Mengen‘}, alle anderen wollen wir \emph{‚transfinite Mengen‘} und die ihnen zukommenden Cardinalzahlen \emph{‚transfinite Cardinalzahlen‘} nennen.

Die Gesammtheit \emph{aller endlichen Cardinalzahlen \(\nu\)} bietet uns das nächstliegende Beispiel einer transfiniten Menge; wir nennen die ihr zukommende Cardinalzahl (\Go{de-M46-s1}{§ 1}) \emph{‚Alef-null‘}, in Zeichen \(\aleph_0\), definiren also
\[\aleph_0 = \overline{\overline{\{\nu\}}}. \tag{1}\]
Dass \(\aleph_0\) eine \emph{transfinite} Zahl, d. h. \emph{keiner endlichen} Zahl \(\mu\) \emph{gleich} ist, folgt aus der einfachen Thatsache, dass, wenn zu der Menge \(\{\nu\}\) ein neues Element \(e_0\) hinzugefügt wird, die Vereinigungsmenge \((\{\nu\}, e_0)\) der ursprünglichen \(\{\nu\}\) äquivalent ist. Denn es lässt sich zwischen beiden die gegenseitig eindeutige Beziehung denken, wonach dem Elemente \(e_0\) der ersten das Element \(1\) der zweiten, dem Element \(\nu\) der ersten das Element \(\nu + 1\) der andern entspricht. Nach \Go{de-M46-s3}{§ 3} haben wir daher:
\[\aleph_0 + 1 = \aleph_0. \tag{2}\]
In \Go{de-M46-s5}{§ 5} wurde aber gezeigt, dass \(\mu + 1\) stets von \(\mu\) verschieden ist, daher ist \(\aleph_0\) keiner endlichen Zahl \(\mu\) gleich.

\emph{Die Zahl \(\aleph_0\) ist grösser als jede endliche Zahl \(\mu\):}
\[\aleph_0 > \mu. \tag{3}\] \NFolio{M46}{493}Dies folgt im Hinblick auf § 3\Sic{c167} daraus, dass \(\mu = (\overline{\overline{1, 2, 3, \ldots \mu}})\), kein Theil der Menge \((1,\penalty300  2,\penalty300  3,\penalty300  \ldots \mu)\) äquivalent der Menge \(\{\nu\}\) und dass \((1,\penalty300  2,\penalty300  3,\penalty300  \ldots \mu)\) selbst ein Theil von \(\{\nu\}\) ist.

Andrerseits ist \(\aleph_0\) \emph{die kleinste transfinite Cardinalzahl.}

Ist \(\mathfrak{a}\) irgend eine von \(\aleph_0\) verschiedene transfinite Cardinalzahl, so ist immer
\[\aleph_0 < \mathfrak{a}. \tag{4}\]
Dies beruht auf folgenden Sätzen:

A. \emph{„Jede transfinite Menge \(T\) hat Theilmengen mit der Cardinalzahl \(\aleph_0\)“.}

\Sp{Beweis}. Hat man nach irgend einer Regel eine endliche Zahl von Elementen \(t_1, t_2, \ldots t_{\nu-1}\) aus \(T\) entfernt, so bleibt stets die Möglichkeit, ein ferneres Element \(t_\nu\) herauszunehmen. Die Menge \(\{t_\nu\}\), worin \(\nu\) eine beliebige endliche Cardinalzahl bedeutet, ist eine Theilmenge von \(T\) mit der Cardinalzahl \(\aleph_0\), weil \(\{t_\nu\} \sim \{\nu\}\) (\Go{de-M46-s1}{§ 1}).

B. \emph{„Ist \(S\) eine transfinite Menge mit der Cardinalzahl \(\aleph_0\), \(S_1\) irgend eine transfinite Theilmenge von \(S\), so ist auch \(\bar{\bar{S}}_1 = \aleph_0\).“}

\Sp{Beweis}. Vorausgesetzt ist, dass \(S \sim \{\nu\}\); bezeichnen wir, unter Zugrundelegung eines Zuordnungsgesetzes zwischen diesen beiden Mengen, mit \(s_\nu\) dasjenige Element von \(S\), welches dem Elemente \(\nu\) von \(\{\nu\}\) entspricht, so ist
\[S = \{s_\nu\}.\]
Die Theilmenge \(S_1\) von \(S\) besteht aus gewissen Elementen \(s_\varkappa\) von \(S\) und die Gesammtheit aller Zahlen \(\varkappa\) bildet einen transfiniten Theil \(K\) der Menge \(\{\nu\}\). Nach Satz G, \Go{de-M46-s5}{§ 5} lässt sich die Menge \(K\) in die Reihenform bringen
\[K = \{\varkappa_\nu\},\]
wo
\[\varkappa_\nu < \varkappa_{\nu+1},\]
folglich ist auch
\[S_1 = \{s_{\varkappa_\nu}\}.\]
Daraus folgt, dass \(S_1 \sim S\), mithin \(\bar{\bar{S}}_1 = \aleph_0\).~---

Aus A und B ergiebt sich die Formel (4) im Hinblick auf \Go{de-M46-s2}{§ 2}.

Aus (2) schliesst man durch Hinzufügung von \(1\) auf beiden Seiten
\[\aleph_0 + 2 = \aleph_0 + 1 = \aleph_0,\]
und indem man diese Betrachtung wiederholt,
\[\aleph_0 + \nu = \aleph_0. \tag{5}\]
Wir haben aber auch
\[\aleph_0 + \aleph_0 = \aleph_0. \tag{6}\] \NFolio{M46}{494}Denn nach (1) \Go{de-M46-s3}{§ 3} ist \(\aleph_0 + \aleph_0\) die Cardinalzahl \((\overline{\overline{\{a_\nu\}, \{b_\nu\}}})\), weil
\[\overline{\overline{\{a_\nu\}}} = \overline{\overline{\{b_\nu\}}} = \aleph_0.\]

Nun hat man offenbar
\[\begin{gathered} \{\nu\} = (\{2\nu - 1\}, \{2\nu\}), \\ (\{2\nu - 1\}, \{2\nu\}) \sim (\{a_\nu\}, \{b_\nu\}), \end{gathered}\]
also
\[(\overline{\overline{\{a_\nu\}, \{b_\nu\}}}) = \overline{\overline{\{\nu\}}} = \aleph_0.\]
Die Gleichung (6) kann auch so geschrieben werden:
\[\aleph_0 \cdot 2 = \aleph_0\]
und, indem man zu beiden Seiten wiederholt \(\aleph_0\) addirt, findet man, dass
\[\aleph_0 \cdot \nu = \nu \cdot \aleph_0 = \aleph_0. \tag{7}\]
Wir haben aber auch
\[\aleph_0 \cdot \aleph_0 = \aleph_0. \tag{8}\]

\Sp{Beweis}. Nach (6) des \Go{de-M46-s3}{§ 3} ist \(\aleph_0 \cdot \aleph_0\) die der Verbindungsmenge
\[\{(\mu, \nu)\}\]
zukommende Cardinalzahl, wo \(\mu\) und \(\nu\) unabhängig von einander zwei beliebige endliche Cardinalzahlen sind. Ist auch \(\lambda\) Repräsentant einer beliebigen endlichen Cardinalzahl (so dass \(\{\lambda\}\), \(\{\mu\}\) und \(\{\nu\}\) nur verschiedene Bezeichnungen für dieselbe Gesammtheit aller endlichen Cardinalzahlen sind), so haben wir zu zeigen, dass
\[\{(\mu, \nu)\} \sim \{\lambda\}.\]
Bezeichnen wir \(\mu + \nu\) mit \(\varrho\), so nimmt \(\varrho\) die sämmtlichen Zahlenwerthe \(2,\penalty300  3,\penalty300  4,\penalty300  \ldots\) an, und es giebt im Ganzen \(\varrho - 1\) Elemente \((\mu, \nu)\), für welche \(\mu + \nu = \varrho\), nämlich diese:
\[(1, \varrho - 1), (2, \varrho - 2), \ldots (\varrho - 1, 1).\]
In dieser Reihenfolge denke man sich zuerst das eine Element \((1, 1)\) gesetzt, für welches \(\varrho = 2\), dann die beiden Elemente, für welche \(\varrho = 3\), dann die drei Elemente, für welche \(\varrho = 4\) u. s. w., so erhält man sämmtliche Elemente \((\mu, \nu)\) in einfacher Reihenform:
\[(1, 1); \quad (1, 2), (2, 1); \quad (1, 3), (2, 2), (3, 1); \quad (1, 4), (2, 3), \ldots,\]
und zwar kommt hier, wie man leicht sieht, das Element \((\mu, \nu)\) an die \(\lambda^{\text{te}}\) Stelle, wo
\[\lambda = \mu + \frac{(\mu + \nu - 1)(\mu + \nu - 2)}{2}. \tag{9}\]
\(\lambda\) nimmt jeden Zahlwerth \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots\) einmal an; es besteht also vermöge (9) eine gegenseitig eindeutige Beziehung zwischen den beiden Mengen \(\{\lambda\}\) und \(\{(\mu, \nu)\}\).~---

\NFolio{M46}{495}Werden die beiden Seiten der Gleichung (8) mit \(\aleph_0\) multiplicirt, so erhält man \(\aleph_0^3 = \aleph_0^2 = \aleph_0\) und durch wiederholte Multiplication mit \(\aleph_0\) die für jede endliche Cardinalzahl \(\nu\) gültige Gleichung:
\[\aleph_0^\nu = \aleph_0. \tag{10}\]

Die Sätze E und A des \Go{de-M46-s5}{§ 5} führen zu dem Satze über \emph{endliche} Mengen:

C. \emph{„Jede endliche Menge \(E\) ist so beschaffen, dass sie mit keiner von ihren Theilmengen äquivalent ist.“}

Diesem Satz steht scharf der folgende für \emph{transfinite} Mengen gegenüber:

D. \emph{„Jede transfinite Menge \(T\) ist so beschaffen, dass sie Theilmengen \(T_1\) hat, die ihr äquivalent sind.“}

\Sp{Beweis}. Nach Satz A dieses Paragraphen giebt es eine Theilmenge \(S = \{t_\nu\}\) von \(T\) mit der Cardinalzahl \(\aleph_0\). Sei \(T = (S, U)\), so dass \(U\) aus denjenigen Elementen von \(T\) zusammengesetzt ist, welche von den Elementen \(t_\nu\) verschieden sind. Setzen wir \(S_1 = \{t_{\nu+1}\}\), \(T_1 = (S_1, U)\), so ist \(T_1\) eine Theilmenge von \(T\) und zwar die durch Fortlassung des einzigen Elementes \(t_1\) aus \(T\) hervorgehende. Da \(S \sim S_1\) (Satz B dieses Paragraphen) und \(U \sim U\), so ist auch (\Go{de-M46-s1}{§ 1}) \(T \sim T_1\).

In diesen Sätzen C und D tritt die wesentliche Verschiedenheit von endlichen und transfiniten Mengen am Deutlichsten zu Tage, auf welche bereits im Jahre 1877 im \(84^{\text{sten}}\) Bande des Crelle'schen Journals pag. 242 hingewiesen wurde.

Nachdem wir die kleinste transfinite Cardinalzahl \(\aleph_0\) eingeführt und ihre nächstliegenden Eigenschaften abgeleitet haben, entsteht die Frage nach den höheren Cardinalzahlen und ihrem Hervorgang aus \(\aleph_0\).

Es soll gezeigt werden, dass die transfiniten Cardinalzahlen sich nach ihrer Grösse ordnen lassen und in dieser Ordnung, wie die endlichen, jedoch in einem erweiterten Sinne, eine \emph{‚wohlgeordnete Menge‘} bilden.

Aus \(\aleph_0\) geht nach einem bestimmten Gesetze die \emph{nächstgrössere} Cardinalzahl \(\aleph_1\), aus dieser nach demselben Gesetze die \emph{nächstgrössere} \(\aleph_2\) hervor und so geht es weiter.

Aber auch die unbegrenzte Folge der Cardinalzahlen
\[\aleph_0, \aleph_1, \aleph_2, \ldots, \aleph_\nu, \ldots\]
erschöpft nicht den Begriff der transfiniten Cardinalzahl. Es wird die Existenz einer Cardinalzahl nachgewiesen werden, die wir mit \(\aleph_\omega\) bezeichnen und welche sich als die zu \emph{allen} \(\aleph_\nu\) \emph{nächstgrössere} ausweist; aus ihr geht in derselben Weise wie \(\aleph_1\) aus \(\aleph_0\) eine nächstgrössere \(\aleph_{\omega+1}\) hervor und so geht es ohne Ende fort.

\NFolio{M46}{496}Zu \emph{jeder transfiniten Cardinalzahl} \(\mathfrak{a}\) giebt es eine nach einheitlichem Gesetz aus ihr hervorgehende \emph{nächstgrössere;} aber auch zu jeder unbegrenzt aufsteigenden wohlgeordneten Menge \(\{\mathfrak{a}\}\) von transfiniten Cardinalzahlen \(\mathfrak{a}\) giebt es eine \emph{nächstgrössere}, einheitlich daraus hervorgehende.

Zur strengen Begründung dieses im Jahre 1882 gefundenen und in dem Schriftchen „Grundlagen einer allgemeinen Mannigfaltigkeitslehre, Leipzig 1883“, sowie im XXI. Bande der Math. Annalen ausgesprochenen Sachverhaltes bedienen wir uns der sogenannten \emph{‚Ordnungstypen‘}, deren Theorie wir zunächst in den folgenden Paragraphen auseinander zu setzen haben.~---

\Head{\SecMark{M46-s7}{§ 7. Die Ordnungstypen einfach geordneter Mengen}§ 7.}
\Head{Die Ordnungstypen einfach geordneter Mengen.}
Eine Menge \(M\) nennen wir \emph{‚einfach geordnet‘}, wenn unter ihren Elementen \(m\) eine bestimmte \emph{‚Rangordnung‘} herrscht, in welcher von je zwei beliebigen Elementen \(m_1\) und \(m_2\) das eine den \emph{‚niedrigeren‘}, das andere den \emph{‚höheren‘} Rang einnimmt und zwar so, dass wenn von drei Elementen \(m_1\), \(m_2\) und \(m_3\) etwa \(m_1\) dem Range nach niedriger ist als \(m_2\), dieses niedriger als \(m_3\), alsdann auch immer \(m_1\) niedrigeren Rang hat als \(m_3\).

Die Beziehung zweier Elemente \(m_1\) und \(m_2\), bei welcher \(m_1\) den niedrigeren, \(m_2\) den höheren Rang in der gegebenen Rangordnung hat, soll durch die Formeln ausgedrückt werden
\[m_1 \prec m_2, \quad m_2 \succ m_1. \tag{1}\]
So ist beispielsweise jede in einer unendlichen Geraden definirte Punktmenge \(P\) eine einfach geordnete Menge, wenn von zwei zu ihr gehörigen Punkten \(p_1\) und \(p_2\) demjenigen der niedrigere Rang zugewiesen wird, dessen Coordinate (unter Zugrundelegung eines Nullpunktes und einer positiven Richtung) die kleinere ist.~---

Es leuchtet ein, dass eine und dieselbe Menge nach den verschiedensten Gesetzen ‚einfach geordnet‘ werden kann. Nehmen wir zum Beispiel die Menge \(R\) aller positiven rationalen Zahlen \(\frac{p}{q}\) (wo \(p\) und \(q\) theilerfremd seien), die grösser als \(0\) und kleiner als \(1\) sind, so hat man einmal ihre ‚natürliche‘ Rangordnung der Grösse nach. Dann lassen sie sich aber auch etwa so ordnen (und in dieser Ordnung wollen wir die Menge mit \(R_0\) bezeichnen), dass von zwei Zahlen \(\frac{p_1}{q_1}\) und \(\frac{p_2}{q_2}\), bei denen die Summen \(p_1 + q_1\) und \(p_2 + q_2\) verschiedene Werthe haben, diejenige Zahl den niedrigeren Rang erhält, für welche die betreffende Summe die kleinere ist, und dass wenn \(p_1 + q_1 = p_2 + q_2\), alsdann die kleinere der beiden rationalen Zahlen die niedrigere sei.

\NFolio{M46}{497}In dieser Rangordnung hat unsere Menge, da zu einem und demselben Werth von \(p + q\) immer nur eine endliche Anzahl von verschiedenen rationalen Zahlen \(\frac{p}{q}\) gehört, offenbar die Form
\[R_0 = (r_1, r_2, \cdots, r_\nu, \cdots) = \left(\frac{1}{2}, \frac{1}{3}, \frac{1}{4}, \frac{2}{3}, \frac{1}{5}, \frac{1}{6}, \frac{2}{5}, \frac{3}{4}, \cdots\right),\]
wo
\[r_\nu \prec r_{\nu+1}. \text{ --- }\]

Stets also, wenn wir von einer \emph{einfach geordneten} Menge \(M\) sprechen, denken wir uns eine \emph{bestimmte Rangordnung} ihrer Elemente in dem erklärten Sinne zu Grunde gelegt.~---

Es giebt zweifach, dreifach, \(\nu\)-fach, \(\mathfrak{a}\)-fach geordnete Mengen, von diesen sehen wir aber vorläufig in unserer Untersuchung ab. Daher sei es uns auch erlaubt, im Folgenden den kürzeren Ausdruck ‚geordnete Menge‘ zu gebrauchen, während wir die ‚einfach geordnete Menge‘ im Sinne haben.~---

Jeder geordneten Menge \(M\) kommt ein bestimmter \emph{‚Ordnungstypus‘} oder kürzer ein bestimmter \emph{‚Typus‘} zu, den wir mit
\[\bar{M} \tag{2}\]
bezeichnen wollen; hierunter verstehen wir \emph{den Allgemeinbegriff, welcher sich aus \(M\) ergiebt, wenn wir nur von der Beschaffenheit der Elemente \(m\) abstrahiren, die Rangordnung unter ihnen aber beibehalten.}

Darnach ist der Ordnungstypus \(\bar{M}\) \emph{selbst eine geordnete Menge}, deren Elemente \emph{lauter Einsen} sind, die dieselbe Rangordnung unter einander haben, wie die entsprechenden Elemente von \(M\), aus denen sie durch Abstraction hervorgegangen sind.

Zwei geordnete Mengen \(M\) und \(N\) nennen wir \emph{‚ähnlich‘}, wenn sie sich gegenseitig eindeutig einander so zuordnen lassen, dass wenn \(m_1\) und \(m_2\) irgend zwei Elemente von \(M\), \(n_1\) und \(n_2\) die entsprechenden Elemente von \(N\) sind, alsdann immer die Rangbeziehung von \(m_1\) zu \(m_2\) innerhalb \(M\) dieselbe ist, wie die von \(n_1\) zu \(n_2\) innerhalb \(N\). Eine solche Zuordnung ähnlicher Mengen nennen wir eine ‚Abbildung‘ derselben auf einander. Dabei entspricht jeder Theilmenge \(M_1\) von \(M\) (die offenbar auch als geordnete Menge erscheint) eine ihr ähnliche Theilmenge \(N_1\) von \(N\).

Die Aehnlichkeit zweier geordneten Mengen \(M\) und \(N\) drücken wir durch die Formel aus:
\[M \simeq N. \tag{3}\]

\emph{Jede geordnete Menge ist sich selbst ähnlich.}

\emph{Sind zwei geordnete Mengen einer dritten ähnlich, so sind sie auch einander ähnlich.}

\NFolio{M46}{498}Eine einfache Ueberlegung zeigt, dass \emph{zwei geordnete Mengen dann und nur dann denselben Ordnungstypus haben, wenn sie ähnlich sind, so dass von den beiden Formeln}
\[\bar{M} = \bar{N}, \quad M \simeq N \tag{4}\]
\emph{immer die eine eine Folge der andern ist.}

Abstrahirt man an einem Ordnungstypus \(\bar{M}\) auch noch von der Rangordnung der Elemente, so erhält man (\Go{de-M46-s1}{§ 1}) die Cardinalzahl \(\bar{\bar{M}}\) der geordneten Menge \(M\), welche zugleich Cardinalzahl des Ordnungstypus \(\bar{M}\) ist.

Aus \(\bar{M} = \bar{N}\) folgt immer \(\bar{\bar{M}} = \bar{\bar{N}}\), d. h. geordnete Mengen von gleichem Typus haben immer dieselbe Mächtigkeit oder Cardinalzahl; die Aehnlichkeit geordneter Mengen begründet stets ihre Aequivalenz. Hingegen können zwei geordnete Mengen äquivalent sein, ohne ähnlich zu sein.

Wir werden zur Bezeichnung der Ordnungstypen die kleinen Buchstaben des griechischen Alphabets gebrauchen.

Ist \(\alpha\) ein Ordnungstypus, so verstehen wir unter
\[\bar{\alpha} \tag{5}\]
die zugehörige Cardinalzahl.

Die Ordnungstypen endlicher einfach geordneter Mengen bieten kein besonderes Interesse. Denn man überzeugt sich leicht, dass für eine und dieselbe endliche Cardinalzahl \(\nu\) alle einfach geordneten Mengen einander ähnlich sind, also einen und denselben Typus haben. Die endlichen einfachen Ordnungstypen sind daher denselben Gesetzen unterworfen wie die endlichen Cardinalzahlen, und es wird erlaubt sein, für sie dieselben Zeichen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  \nu,\penalty300  \ldots\) zu gebrauchen, wenn sie auch begrifflich von den Cardinalzahlen verschieden sind.

Ganz anders verhält es sich mit den \emph{transfiniten Ordnungstypen;} denn zu einer und derselben transfiniten Cardinalzahl giebt es unzählig viele verschiedene Typen einfach geordneter Mengen, die in ihrer Gesammtheit eine besondere \emph{‚Typenclasse‘} constituiren.

Jede dieser Typenclassen ist also bestimmt durch die transfinite Cardinalzahl \(\mathfrak{a}\), welche allen einzelnen zur Classe gehörigen Typen gemeinsam ist; wir nennen sie daher kurz Typenclasse \([\mathfrak{a}]\).

Diejenige von ihnen, welche sich uns naturgemäss zuerst darbietet, und deren vollständige Erforschung daher auch das nächste besondere Ziel der transfiniten Mengenlehre sein muss, ist die Typenclasse \([\aleph_0]\), welche alle Typen mit der kleinsten transfiniten Cardinalzahl \(\aleph_0\) umfasst.

Wir haben zu unterscheiden von der Cardinalzahl \(\mathfrak{a}\), welche die Typenclasse \([\mathfrak{a}]\) \emph{bestimmt}, diejenige Cardinalzahl \(\mathfrak{a}'\), welche \emph{ihrerseits} \NFolio{M46}{499}\emph{durch die Typenclasse \([\mathfrak{a}]\) bestimmt ist;} es ist die Cardinalzahl, welche (\Go{de-M46-s1}{§ 1}) der Typenclasse \([\mathfrak{a}]\) zukommt, sofern sie eine \emph{wohldefinirte Menge} darstellt, \emph{deren Elemente die sämmtlichen Typen \(\alpha\) mit der Cardinalzahl \(\mathfrak{a}\) sind.} Wir werden sehen, dass \(\mathfrak{a}'\) von \(\mathfrak{a}\) verschieden und zwar immer grösser als \(\mathfrak{a}\) ist.~---

Werden in einer geordneten Menge \(M\) alle Rangbeziehungen ihrer Elemente umgekehrt, so dass überall aus dem ‚niedriger‘ ein ‚höher‘ und aus dem ‚höher‘ ein ‚niedriger‘ wird, so erhält man wieder eine geordnete Menge, die wir mit
\[{}^{*}M \tag{6}\]
bezeichnen und die \emph{‚inverse‘} von \(M\) nennen wollen.

Den Ordnungstypus von \({}^{*}M\) bezeichnen wir, wenn \(\alpha = \bar{M}\) ist, mit
\[{}^{*}\alpha. \tag{7}\]
Es kann vorkommen, dass \({}^{*}\alpha = \alpha\), wie z. B. bei den endlichen Typen oder bei dem Typus der Menge \(R\) aller rationalen Zahlen, die grösser als \(0\) und kleiner als \(1\) sind, in ihrer natürlichen Rangordnung, den wir unter der Bezeichnung \(\eta\) untersuchen werden.

Wir bemerken ferner, dass zwei ähnliche geordnete Mengen entweder auf eine einzige Weise oder auf mehrere Weisen auf einander abgebildet werden können; im ersten Falle ist der betreffende Typus sich selbst nur auf eine Weise ähnlich, im andern auf mehrere Weisen.

So sind nicht nur alle endlichen Typen, sondern die Typen der transfiniten ‚wohlgeordneten Mengen‘, welche uns später beschäftigen werden und die wir transfinite Ordnungszahlen nennen, von der Art, nur eine einzige Abbildung auf sich selbst zuzulassen. Dagegen ist jener Typus \(\eta\) sich selbst auf unzählig viele Weisen ähnlich.

Wir wollen diesen Unterschied an zwei einfachen Beispielen verdeutlichen.

Unter \(\omega\) verstehen wir den Typus einer wohlgeordneten Menge
\[(e_1, e_2, \ldots, e_\nu, \ldots),\]
in welcher
\[e_\nu \prec e_{\nu+1}\]
und wo \(\nu\) Repräsentant aller endlichen Cardinalzahlen ist.

Eine andere wohlgeordnete Menge
\[(f_1, f_2, \ldots, f_\nu, \ldots)\]
mit der Bedingung
\[f_\nu \prec f_{\nu+1}\]
vom nämlichen Typus \(\omega\) kann offenbar auf jene nur so ‚abgebildet‘ werden, dass \(e_\nu\) und \(f_\nu\) entsprechende Elemente sind. Denn das dem Range nach niedrigste Element \(e_1\) der ersten muss bei der Abbildung dem niedrigsten Element \(f_1\) der zweiten, das dem Range nach auf \(e_1\) nächstfolgende \(e_2\) dem auf \(f_1\) nächstfolgenden \(f_2\) u. s. w. zugeordnet werden.

\NFolio{M46}{500}Jede andere gegenseitig eindeutige Zuordnung der beiden äquivalenten Mengen \(\{e_\nu\}\) und \(\{f_\nu\}\) ist keine ‚Abbildung‘ in dem Sinne, wie wir ihn oben für die Typentheorie fixirt haben.

Nehmen wir dagegen eine geordnete Menge von der Form
\[\{e_{\nu'}\},\]
wo \(\nu'\) Repräsentant aller positiven und negativen endlichen ganzen Zahlen mit Einschluss der \(0\) ist und wo ebenfalls
\[e_{\nu'} \prec e_{\nu'+1}.\]

Diese Menge hat kein dem Range nach niedrigstes und kein höchstes Element. Ihr Typus ist nach der Summendefinition, die im \Go{de-M46-s8}{§ 8} gegeben werden wird, dieser:
\[{}^{*}\omega + \omega.\]
Er ist sich selbst auf unzählig viele Weisen ähnlich.

Denn betrachten wir eine Menge von demselben Typus
\[\{f_{\nu'}\},\]
wo
\[f_{\nu'} \prec f_{\nu'+1},\]
so können die beiden geordneten Mengen so aufeinander abgebildet werden, dass, unter \(\nu_0'\) eine bestimmte der Zahlen \(\nu'\) verstanden, dem Elemente \(e_{\nu'}\) der ersten das Element \(f_{\nu_0'+\nu'}\) der zweiten entspricht. Bei der Willkürlichkeit von \(\nu_0'\) haben wir also hier unendlich viele Abbildungen.

Der hier entwickelte Begriff des „Ordnungstypus“ umfasst, wenn er in gleicher Weise auf „mehrfach geordnete Mengen“ übertragen wird, neben dem in \Go{de-M46-s1}{§ 1} eingeführten Begriff der „Cardinalzahl oder Mächtigkeit“, alles „Anzahlmässige“, das überhaupt denkbar ist und lässt in diesem Sinne keine weitere Verallgemeinerung zu. Er enthält nichts Willkürliches, sondern ist die naturgemässe Erweiterung des Anzahlbegriffs. \emph{Es verdient besonders betont zu werden, dass das Gleichheitskriterium} (4) \emph{mit absoluter Nothwendigkeit aus dem Begriffe des Ordnungstypus folgt und daher keinerlei Abänderung zulässt.} In dem Verkennen dieses Sachverhaltes ist die Hauptursache der schweren Irrthümer zu erblicken, welche sich in dem Werke des Herrn G. \Name{Veronese} „Grundzüge der Geometrie“ finden (Deutsch von A. Schepp, Leipzig 1894).

Auf pag. 30 wird dort die „Anzahl oder Zahl einer geordneten Gruppe“ ganz in Uebereinstimmung mit dem, was wir „Ordnungstypus einer einfach geordneten Menge“ genannt haben, erklärt. (Zur Lehre vom Transfiniten, Halle 1890, pag. 68--75, Abdruck aus der Ztschr. f. Philos. u. philos. Kritik, vom Jahre 1887).

\NFolio{M46}{501}Dem Kriterium der Gleichheit vermeint aber Herr V. einen Zusatz geben zu müssen. Er sagt pag. 31: „Zahlen, deren Einheiten sich eindeutig und in derselben Ordnung entsprechen \emph{und von denen die eine nicht ein Theil der andern oder einem Theil der andern gleich ist}, sind gleich.“\Fn{In der italienischen Originalausgabe (pag. 27) lautet diese Stelle wörtlich: „Numeri le unità dei quali si corrispondono univocamente e nel medesimo ordine, e di cui l'uno non è parte o uguale ad una parte dell' altro, sono uguali.“}

Diese Definition der Gleichheit enthält einen \emph{Cirkel} und wird daher zu einem \emph{Nonsens.}

Was heisst denn in seinem Zusatz \emph{„einem Theil der andern nicht gleich“}?

Um diese Frage zu beantworten, muss man vor allem wissen, wann zwei Zahlen gleich oder nicht gleich sind. \emph{Es setzt also seine Definition der Gleichheit} (abgesehen von ihrer Willkürlichkeit) \emph{eine Definition der Gleichheit voraus, die wiederum eine Definition der Gleichheit voraussetzt, bei welcher man von neuem wissen muss, was gleich und ungleich ist, u. s. w., u. s. w., in infinitum.}

Nachdem Herr V. auf solche Weise das unentbehrliche Fundament für die Vergleichung von Zahlen so zu sagen \emph{freiwillig preisgegeben} hat, darf man sich über die Regellosigkeit nicht wundern, in welcher er des Weiteren mit seinen pseudotransfiniten Zahlen operirt und den letzteren Eigenschaften zuschreibt, die sie aus dem einfachen Grunde nicht besitzen können, weil sie, in der von ihm fingirten Form, selbst keinerlei Existenz, es sei denn auf dem Papiere, haben. Auch wird hiermit die auffallende Aehnlichkeit verständlich, welche seinen Zahlbildungen mit den höchst absurden „unendlichen Zahlen“ \Name{Fontenelle's} in dessen „Géometrie\Sic{c168} de L'Infini, Paris 1727“ anhaftet.

Kürzlich hat auch Herr W. \Name{Killing} in dem „Index lectionum“ der Akademie in Münster (für 1895--96) seinen Bedenken gegen die Grundlage des Veronese'schen Buches dankenswerthen Ausdruck gegeben.

\Head{\SecMark{M46-s8}{§ 8. Addition und Multiplication von Ordnungstypen}§ 8.}
\Head{Addition und Multiplication von Ordnungstypen.}
Die Vereinigungsmenge \((M, N)\) zweier Mengen \(M\) und \(N\) lässt sich, wenn die letzteren geordnet sind, selbst als eine geordnete Menge auffassen, in welcher die Rangbeziehungen der Elemente von \(M\) unter einander, ebenso die Rangbeziehungen der Elemente von \(N\) unter einander dieselben wie in \(M\) resp. \(N\) geblieben sind, dagegen alle Elemente von \(M\) niedrigeren Rang als alle Elemente von \(N\) haben. Sind \(M'\) und \(N'\) zwei andere geordnete Mengen, \(M \simeq M'\), \(N \simeq N'\), \NFolio{M46}{502}so ist auch \((M, N) \simeq (M', N')\); der Ordnungstypus von \((M, N)\) hängt also nur von den Ordnungstypen \(\bar{M} = \alpha\), \(\bar{N} = \beta\) ab; wir definiren also:
\[\alpha + \beta = \overline{(M, N)}. \tag{1}\]
In der Summe \(\alpha + \beta\) heisst \(\alpha\) der \emph{‚Augendus‘}, \(\beta\) der \emph{‚Addendus‘}.

Für drei beliebige Typen beweist man leicht das associative Gesetz
\[\alpha + (\beta + \gamma) = (\alpha + \beta) + \gamma. \tag{2}\]
Dagegen ist das commutative Gesetz bei der Addition von Typen im Allgemeinen nicht gültig. Wir sehen dies bereits am folgenden einfachen Beispiel.

Ist \(\omega\) der im \Go{de-M46-s7}{§ 7} bereits erwähnte Typus der wohlgeordneten Menge
\[E = (e_1, e_2, \ldots, e_\nu, \ldots), \quad e_\nu \prec e_{\nu+1}\]
so ist \(1 + \omega\) nicht gleich \(\omega + 1\).

Denn ist \(f\) ein neues Element, so hat man nach (1)
\[\begin{gathered} 1 + \omega = \overline{(f, E)}, \\ \omega + 1 = \overline{(E, f)}. \end{gathered}\]

Die Menge
\[(f, E) = (f, e_1, e_2, \ldots, e_\nu, \ldots)\]
ist aber der Menge \(E\) ähnlich, folglich
\[1 + \omega = \omega.\]

Dagegen sind die Mengen \(E\) und \((E, f)\) nicht ähnlich, weil erstere kein dem Range nach höchstes Glied, letztere aber das höchste Glied \(f\) hat. \(\omega + 1\) ist also von \(\omega = 1 + \omega\) verschieden.

Aus zwei geordneten Mengen \(M\) und \(N\) mit den Typen \(\alpha\) und \(\beta\) lässt sich eine geordnete Menge \(S\) dadurch herstellen, dass in \(N\) an Stelle jedes Elementes \(n\) eine geordnete Menge \(M_n\) substituirt wird, welche denselben Typus \(\alpha\) wie \(M\) hat, also
\[\bar{M}_n = \alpha, \tag{3}\]
und dass über die Rangordnung in
\[S = \{M_n\} \tag{4}\]
folgende Bestimmungen getroffen werden:

1) je zwei Elemente von \(S\), welche einer und derselben Menge \(M_n\) angehören, behalten in \(S\) dieselbe Rangbeziehung wie in \(M_n\),

2) je zwei Elemente von \(S\), welche zwei verschiedenen Mengen \(M_{n_1}\) und \(M_{n_2}\) angehören, erhalten in \(S\) die Rangbeziehung, welche \(n_1\) und \(n_2\) in \(N\) haben.

Der Ordnungstypus von \(S\) hängt, wie leicht zu sehen, nur von den Typen \(\alpha\) und \(\beta\) ab; wir definiren:
\[\alpha \cdot \beta = \bar{S}. \tag{5}\] \NFolio{M46}{503}In diesem Producte heisst \(\alpha\) der \emph{‚Multiplicandus‘} und \(\beta\) der \emph{‚Multiplicator‘}.

Unter Zugrundelegung irgend einer \emph{Abbildung} von \(M\) auf \(M_n\) sei \(m_n\) das dem Elemente \(m\) von \(M\) entsprechende Element von \(M_n\).

Wir können dann auch schreiben
\[S = \{m_n\}. \tag{6}\]

Nehmen wir eine dritte geordnete Menge \(P = \{p\}\) mit dem Ordnungstypus \(\bar{P} = \gamma\) hinzu, so ist nach (5)
\[\begin{gathered} \alpha \cdot \beta = \overline{\{m_n\}}, \quad \beta \cdot \gamma = \overline{\{n_p\}}, \quad (\alpha \cdot \beta) \cdot \gamma = \overline{\{(m_n)_p\}}, \\ \alpha \cdot (\beta \cdot \gamma) = \overline{\{m_{(n_p)}\}}. \end{gathered}\]
Die beiden geordneten Mengen \(\{(m_n)_p\}\) und \(\{m_{(n_p)}\}\) sind aber ähnlich und werden auf einander abgebildet, indem man ihre Elemente \((m_n)_p\) und \(m_{(n_p)}\) als entsprechende ansieht.

Es besteht folglich für drei Typen \(\alpha\), \(\beta\) und \(\gamma\) das \emph{associative Gesetz}
\[(\alpha \cdot \beta) \cdot \gamma = \alpha \cdot (\beta \cdot \gamma). \tag{7}\]
Aus (1) und (5) folgt auch leicht das \emph{distributive Gesetz}
\[\alpha \cdot (\beta + \gamma) = \alpha \cdot \beta + \alpha \cdot \gamma \tag{8}\]
jedoch nur in dieser Form, wo \emph{der zweigliedrige Factor die Rolle des Multiplicators} hat.

Dagegen hat bei Typen das \emph{commutative Gesetz} ebensowenig bei der Multiplication wie bei der Addition allgemeine Geltung.

Beispielsweise sind \(2 . \omega\) und \(\omega . 2\) verschiedene Typen; denn nach (5) ist
\[2 . \omega = \overline{(e_1, f_1; e_2, f_2; \ldots; e_\nu, f_\nu; \ldots)} = \omega;\]
dagegen ist
\[\omega \cdot 2 = \overline{(e_1, e_2, \ldots, e_\nu, \ldots; f_1, f_2, \ldots, f_\nu, \ldots)}\]
offenbar von \(\omega\) verschieden.

Vergleicht man die in \Go{de-M46-s3}{§ 3} gegebenen Definitionen der Elementaroperationen für Cardinalzahlen mit den hier aufgestellten für Ordnungstypen, so erkennt man leicht, dass die Cardinalzahl der Summe zweier Typen gleich ist der Summe der Cardinalzahlen der einzelnen Typen und dass die Cardinalzahl des Products zweier Typen gleich ist dem Product der Cardinalzahlen der einzelnen Typen.

Jede aus den beiden Elementaroperationen hervorgehende Gleichung zwischen Ordnungstypen bleibt also auch richtig, wenn man darin sämmtliche Typen durch ihre Cardinalzahlen ersetzt.

\NFolio{M46}{504}\Head{\SecMark{M46-s9}{§ 9. Der Ordnungstypus η der Menge R aller rationalen Zahlen, die grösser als 0 und kleiner als 1 sind, in ihrer natürlichen Rangordnung}§ 9.}
\Head{Der Ordnungstypus \(\eta\) der Menge \(R\) aller rationalen Zahlen, die grösser als \(0\) und kleiner als \(1\) sind, in ihrer natürlichen Rangordnung.}
Unter \(R\) verstehen wir, wie in \Go{de-M46-s7}{§ 7}, das System aller rationalen Zahlen \(\frac{p}{q}\) (\(p\) und \(q\) als theilerfremd gedacht) die \(> 0\) und \(< 1\), \emph{in ihrer natürlichen Rangordnung}, wo die Grösse der Zahl ihren Rang bestimmt. Den Ordnungstypus von \(R\) bezeichnen wir mit \(\eta\):
\[\eta = \bar{R}. \tag{1}\]
Wir haben aber dort dieselbe Menge auch in eine andere Rangordnung gesetzt, in welcher wir sie \(R_0\) nennen, wobei in erster Linie die Grösse von \(p + q\), in zweiter Linie, nämlich bei rationalen Zahlen, für welche \(p + q\) denselben Werth hat, die Grösse von \(\frac{p}{q}\) selbst den Rang bestimmt. \(R_0\) hat die Form einer wohlgeordneten Menge vom Typus \(\omega\):
\[R_0 = (r_1, r_2, \ldots, r_\nu, \ldots), \text{ wo } r_\nu \prec r_{\nu+1}, \tag{2}\]
\[\bar{R}_0 = \omega. \tag{3}\]
\(R\) und \(R_0\) haben, weil sie sich nur in der Rangordnung der Elemente unterscheiden, dieselbe Cardinalzahl, und da offenbar \(\bar{\bar{R}}_0 = \aleph_0\), so ist auch
\[\bar{\bar{R}} = \bar{\eta} = \aleph_0. \tag{4}\]
Der Typus \(\eta\) gehört also in die Typenclasse \([\aleph_0]\).

Wir bemerken zweitens, dass in \(R\) weder ein dem Range nach niedrigstes, noch ein dem Range nach höchstes Element vorkommt.

Drittens hat \(R\) die Eigenschaft, dass \emph{zwischen} je zweien seiner Elemente dem Range nach andere liegen; diese Beschaffenheit drücken wir mit den Worten aus: \emph{\(R\) ist ‚überalldicht‘}.

Es soll nun gezeigt werden, dass diese drei Merkmale den Typus \(\eta\) von \(R\) kennzeichnen, so dass folgender Satz besteht:

„Hat man eine einfach geordnete Menge \(M\), welche die drei Bedingungen erfüllt:

1) \(\bar{\bar{M}} = \aleph_0\).

2) \(M\) hat kein dem Range nach niedrigstes und kein höchstes Element.

3) \(M\) ist überalldicht, so ist der Ordnungstypus von \(M\) gleich \(\eta\):
\[\bar{M} = \eta.\text{“}\]

\Sp{Beweis}. Wegen der Bedingung 1) lässt sich \(M\) in die Form \NFolio{M46}{505}einer wohlgeordneten Menge vom Typus \(\omega\) bringen; in einer solchen Form zu Grunde gelegt, bezeichnen wir \(M\) mit \(M_0\) und setzen
\[M_0 = (m_1, m_2, \ldots, m_\nu, \ldots). \tag{5}\]

Wir haben nun zu zeigen, dass
\[M \simeq R. \tag{6}\]
D. h. es muss bewiesen werden, dass sich \(M\) auf \(R\) \emph{abbilden} lässt, so dass das Rangverhältniss je zweier Elemente in \(M\) dasselbe ist, wie das Rangverhältniss der beiden entsprechenden Elemente in \(R\).

Das Element \(r_1\) in \(R\) möge dem Elemente \(m_1\) in \(M\) zugeordnet werden.

\(r_2\) hat eine bestimmte Rangbeziehung zu \(r_1\) in \(R\); wegen der Bedingung 2) giebt es unzählig viele Elemente \(m_\nu\) von \(M\), welche zu \(m_1\) dieselbe Rangbeziehung in \(M\) haben, wie \(r_2\) zu \(r_1\) in \(R\); \emph{von ihnen} wählen wir dasjenige, welches in \(M_0\) den kleinsten Index hat, es sei \(m_{\iota_2}\) und ordnen es dem \(r_2\) zu.

\(r_3\) hat in \(R\) bestimmte Rangbeziehungen zu \(r_1\) und \(r_2\); wegen der Bedingungen 2) und 3) giebt es unzählig viele Elemente \(m_\nu\) von \(M\), welche in \(M\) zu \(m_1\) und \(m_{\iota_2}\) dieselben Rangbeziehungen haben, wie \(r_3\) zu \(r_1\) und \(r_2\) in \(R\); wir wählen dasjenige von ihnen, es sei \(m_{\iota_3}\), welches in \(M_0\) den kleinsten Index hat, dieses ordnen wir dem \(r_3\) zu.

Nach diesem Gesetze denken wir uns das Zuordnungsverfahren fortgesetzt; sind den \(\nu\) Elementen
\[r_1, r_2, r_3, \ldots, r_\nu\]
von \(R\) bestimmte Elemente
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_\nu}\]
von \(M\) als Bilder zugewiesen, welche in \(M\) dieselben Rangbeziehungen unter einander haben wie die entsprechenden in \(R\), so werde dem Elemente \(r_{\nu+1}\) von \(R\) das in \(M_0\) mit dem kleinsten Index versehene Element \(m_{\iota_{\nu+1}}\) von \(M\) als Bild zugewiesen, welches zu
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_\nu}\]
dieselben Rangbeziehungen in \(M\) hat, wie \(r_{\nu+1}\) zu \(r_1,\penalty300  r_2,\penalty300  \ldots,\penalty300  r_\nu\) in \(R\).

Wir haben auf diese Weise \emph{allen} Elementen \(r_\nu\) von \(R\) bestimmte Elemente \(m_{\iota_\nu}\) von \(M\) als Bilder zugewiesen und die Elemente \(m_{\iota_\nu}\) haben in \(M\) dieselbe Rangordnung wie die entsprechenden Elemente \(r_\nu\) in \(R\).

Es muss aber noch gezeigt werden, dass die Elemente \(m_{\iota_\nu}\) \emph{alle Elemente \(m_\nu\) von \(M\)} umfassen oder, was dasselbe ist, dass die Reihe
\[1, \iota_2, \iota_3, \ldots, \iota_\nu, \ldots\] \NFolio{M46}{506}nur eine \emph{Permutation} der Reihe
\[1, 2, 3, \ldots, \nu, \ldots\]
ist.

Dies beweisen wir durch eine \emph{vollständige Induction}, indem wir zeigen, dass \emph{wenn} die Elemente \(m_1,\penalty300  m_2,\penalty300  \ldots,\penalty300  m_\nu\) bei der Abbildung zur Geltung kommen, \emph{dasselbe auch bei dem folgenden Elemente \(m_{\nu+1}\) der Fall ist.}

Sei \(\lambda\) so gross, dass unter den Elementen
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_\lambda}\]
die Elemente
\[m_1, m_2, \ldots, m_\nu,\]
(welche vorausgesetztermassen zur Abbildung gelangen) vorkommen. Es kann sein, dass sich auch \(m_{\nu+1}\) darunter vorfindet; dann kommt \(m_{\nu+1}\) bei der Abbildung zur Geltung.

\emph{Findet sich aber \(m_{\nu+1}\) nicht unter den Elementen}
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_\lambda},\]
so hat \(m_{\nu+1}\) zu diesen Elementen innerhalb \(M\) eine bestimmte Rangstellung; dieselbe Rangstellung zu \(r_1,\penalty300  r_2,\penalty300  \ldots,\penalty300  r_\lambda\) in \(R\) haben unzählig viele Elemente von \(R\), unter ihnen sei das in \(R_0\) mit dem kleinsten Index versehene \(r_{\lambda+\sigma}\).

Dann hat \(m_{\nu+1}\), wie man sich leicht überzeugt, auch zu
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_{\lambda+\sigma-1}}\]
dieselbe Rangstellung in \(M\), wie \(r_{\lambda+\sigma}\) zu
\[r_1, r_2, \ldots, r_{\lambda+\sigma-1}\]
in \(R\). Da \(m_1,\penalty300  m_2,\penalty300  \ldots,\penalty300  m_\nu\) bereits zur Abbildung gelangt sind, so ist \(m_{\nu+1}\) das mit dem kleinsten Index in \(M_0\) versehene Element, welches diese Rangstellung zu
\[m_1, m_{\iota_2}, \ldots, m_{\iota_{\lambda+\sigma-1}}\]
hat. Folglich ist nach unserm Zuordnungsgesetze
\[m_{\iota_{\lambda+\sigma}} = m_{\nu+1}.\]

Es kommt also auch in diesem Falle das Element \(m_{\nu+1}\) bei der Abbildung zur Geltung und zwar ist \(r_{\lambda+\sigma}\) das ihm zugeordnete Element von \(R\).

So sehen wir, dass durch unsern Zuordnungsmodus \emph{die ganze Menge \(M\)} auf \emph{die ganze Menge \(R\)} abgebildet wird; \(M\) und \(R\) sind ähnliche Mengen, w. z. b. w.

\ShortRule
Aus dem soeben bewiesenen Satze ergeben sich beispielsweise die folgenden:

\NFolio{M46}{507}„\(\eta\) ist der Ordnungstypus der Menge aller negativen und positiven rationalen Zahlen, mit Einschluss der Null, in ihrer natürlichen Rangordnung.“

„\(\eta\) ist der Ordnungstypus der Menge aller rationalen Zahlen, welche grösser als \(a\) und kleiner als \(b\) sind, in ihrer natürlichen Rangordnung, wo \(a\) und \(b\) irgend zwei reelle Zahlen sind, \(a < b\).“

„\(\eta\) ist der Ordnungstypus der Menge aller reellen algebraischen Zahlen in ihrer natürlichen Rangordnung.“

„\(\eta\) ist der Ordnungstypus der Menge aller reellen algebraischen Zahlen, welche grösser als \(a\) und kleiner als \(b\) sind, in ihrer natürlichen Rangordnung, wo \(a\) und \(b\) irgend zwei reelle Zahlen sind, \(a < b\).“

Denn alle diese geordneten Mengen erfüllen die drei in unserm Satze für \(M\) geforderten Bedingungen (M. v. Crelle's Journal \Go{de-f-C77-258}{Bd. 77, pag. 258}).

Betrachten wir ferner nach den in \Go{de-M46-s8}{§ 8} gegebenen Definitionen Mengen mit den Typen \(\eta + \eta\), \(\eta\eta\), \((1 + \eta)\eta\), \((\eta + 1)\eta\), \((1 + \eta + 1)\eta\)\Sic{c169} so finden sich auch bei ihnen jene drei Bedingungen erfüllt. Wir haben somit die Sätze:
\[\eta + \eta = \eta, \tag{7}\]
\[\eta\eta = \eta, \tag{8}\]
\[(1 + \eta)\eta = \eta, \tag{9}\]
\[(\eta + 1)\eta = \eta, \tag{10}\]
\[(1 + \eta + 1)\eta = \eta. \tag{11}\]

Die wiederholte Anwendung von (7) und (8) giebt für jede endliche Zahl \(\nu\):
\[\eta \cdot \nu = \eta, \tag{12}\]
\[\eta^\nu = \eta. \tag{13}\]
Dagegen sind, wie man leicht sieht, für \(\nu > 1\), die Typen \(1 + \eta\), \(\eta + 1\), \(\nu \cdot \eta\), \(1 + \eta + 1\) sowohl unter sich, wie auch von \(\eta\) verschieden. Andrerseits ist
\[\eta + 1 + \eta = \eta, \tag{14}\]
dagegen \(\eta + \nu + \eta\) für \(\nu > 1\) von \(\eta\) verschieden.

Endlich verdient hervorgehoben zu werden, dass
\[{}^{*}\eta = \eta. \tag{15}\]

\NFolio{M46}{508}\Head{\SecMark{M46-s10}{§ 10. Die in einer transfiniten geordneten Menge enthaltenen Fundamentalreihen}§ 10.}
\Head{Die in einer transfiniten geordneten Menge enthaltenen Fundamentalreihen.}
Legen wir irgend eine einfach geordnete transfinite Menge \(M\) zu Grunde. Jede Theilmenge von \(M\) ist selbst eine geordnete Menge. Für das Studium des Typus \(\bar{M}\) scheinen diejenigen Theilmengen von \(M\), denen die Typen \(\omega\) und \({}^{*}\omega\) zukommen, besonders werthvoll zu sein; wir nennen sie \emph{‚in \(M\) enthaltene Fundamentalreihen erster Ordnung‘} und zwar die ersteren (vom Typus \(\omega\)) \emph{‚steigende‘}, die anderen (vom Typus \({}^{*}\omega\)) \emph{‚fallende‘}.

Da wir uns auf die Betrachtung von Fundamentalreihen \emph{erster Ordnung} beschränken (in späteren Untersuchungen werden auch solche \emph{höherer Ordnung} zur Geltung kommen), so wollen wir sie hier einfach \emph{‚Fundamentalreihen‘} nennen.

Eine ‚steigende Fundamentalreihe‘ hat also die Form
\[\{a_\nu\}, \text{ wo } a_\nu \prec a_{\nu+1}, \tag{1}\]
eine ‚fallende Fundamentalreihe‘ ist von der Form
\[\{b_\nu\}, \text{ wo } b_\nu \succ b_{\nu+1}. \tag{2}\]
\(\nu\) hat überall in unseren Betrachtungen (sowie auch \(\varkappa, \lambda, \mu\)) die Bedeutung einer beliebigen endlichen Cardinalzahl oder auch eines endlichen Typus resp. einer endlichen Ordnungszahl.

Zwei in \(M\) enthaltene steigende Fundamentalreihen \(\{a_\nu\}\) und \(\{a_\nu'\}\) nennen wir \emph{‚zusammengehörig‘}, in Zeichen
\[\{a_\nu\} \parallel \{a_\nu'\}, \tag{3}\]
wenn sowohl zu jedem Elemente \(a_\nu\) Elemente \(a_\lambda'\) existiren, so dass
\[a_\nu \prec a_\lambda',\]
wie auch zu jedem Elemente \(a_\nu'\) Elemente \(a_\mu\) vorhanden sind, so dass
\[a_\nu' \prec a_\mu.\]

Zwei in \(M\) enthaltene fallende Fundamentalreihen \(\{b_\nu\}\) und \(\{b_\nu'\}\) heissen \emph{‚zusammengehörig‘}, in Zeichen
\[\{b_\nu\} \parallel \{b_\nu'\}, \tag{4}\]
wenn zu jedem Elemente \(b_\nu\) Elemente \(b_\lambda'\) vorhanden sind, so dass
\[b_\nu \succ b_\lambda',\]
und zu jedem Elemente \(b_\nu'\) Elemente \(b_\mu\) existiren, so dass
\[b_\nu' \succ b_\mu.\]

Eine steigende Fundamentalreihe \(\{a_\nu\}\) und eine fallende \(\{b_\nu\}\) nennen wir dann \emph{‚zusammengehörig‘}, in Zeichen
\NFolio{M46}{509}\[\{a_\nu\} \parallel \{b_\nu\}, \tag{5}\]
wenn 1) für alle \(\nu\) und \(\mu\)
\[a_\nu \prec b_\mu\]
und 2) in \(M\) \emph{höchstens ein} Element \(m_0\) (also entweder nur eines oder gar kein solches) existirt, so dass für alle \(\nu\)
\[a_\nu \prec m_0 \prec b_\nu.\]

Es bestehen dann die Sätze:

A. \emph{„Sind zwei Fundamentalreihen zusammengehörig mit einer dritten, so sind sie auch unter einander zusammengehörig.“}

B. \emph{„Zwei gleichgerichtete Fundamentalreihen, von denen die eine Theilmenge der andern ist, sind stets zusammengehörig.“}

Existirt in \(M\) ein Element \(m_0\), welches zu der steigenden Fundamentalreihe \(\{a_\nu\}\) eine solche Stellung hat, dass

1) für jedes \(\nu\)
\[a_\nu \prec m_0,\]

2) für jedes Element \(m\) von \(M\) das \(\prec m_0\), eine gewisse Zahl \(\nu_0\) existirt, so dass
\[a_\nu \succ m, \text{ für } \nu \eqqgtr \nu_0,\]
so wollen wir \(m_0\) \emph{‚Grenzelement von \(\{a_\nu\}\) in \(M\)‘} und zugleich ein \emph{‚Hauptelement von \(M\)‘} nennen.

Ebenso nennen wir auch \(m_0\) ein \emph{‚Hauptelement von \(M\)‘} und zugleich \emph{‚Grenzelement von \(\{b_\nu\}\) in \(M\)‘}, wenn die Bedingungen erfüllt sind:

1) für jedes \(\nu\)
\[b_\nu \succ m_0,\]

2) für jedes Element \(m\) von \(M\), das \(\succ m_0\), existirt eine gewisse Zahl \(\nu_0\), so dass
\[b_\nu \prec m, \text{ für } \nu \eqqgtr \nu_0.\]

Eine Fundamentalreihe kann \emph{nie mehr als ein} Grenzelement in \(M\) haben; \(M\) aber hat im Allgemeinen viele Hauptelemente.

Man überzeugt sich von der Wahrheit folgender Sätze:

C. \emph{„Hat eine Fundamentalreihe ein Grenzelement in \(M\), so haben alle mit ihr zusammengehörigen Fundamentalreihen dasselbe Grenzelement in \(M\).“}

D. \emph{„Haben zwei Fundamentalreihen (gleichgerichtete oder verschiedengerichtete) ein und dasselbe Grenzelement in \(M\), so sind sie zusammengehörig.“}

Sind \(M\) und \(M'\) zwei ähnliche geordnete Mengen, so dass
\[\bar{M} = \overline{M'}, \tag{6}\]
und legt man \emph{irgend eine Abbildung} der beiden Mengen zu Grunde, so gelten, wie man leicht sieht, folgende Sätze:

\NFolio{M46}{510}E. \emph{„Jeder Fundamentalreihe in \(M\) entspricht als Bild eine Fundamentalreihe in \(M'\) und umgekehrt; jeder steigenden eine steigende, jeder fallenden eine fallende; zusammengehörigen Fundamentalreihen in \(M\) entsprechen als Bilder zusammengehörige Fundamentalreihen in \(M'\) und umgekehrt.“}

F. \emph{„Gehört zu einer Fundamentalreihe in \(M\) ein Grenzelement in \(M\), so gehört auch zu der entsprechenden Fundamentalreihe in \(M'\) ein Grenzelement in \(M'\) und umgekehrt; und diese beiden Grenzelemente sind Bilder von einander bei der Abbildung.“}

G. \emph{„Den Hauptelementen von \(M\) entsprechen als Bilder Hauptelemente von \(M'\) und umgekehrt.“}

Besteht eine Menge \(M\) aus lauter Hauptelementen, so dass jedes ihrer Elemente ein Hauptelement ist, so nennen wir sie eine \emph{‚insichdichte Menge.“\Sic{c170}}

Giebt es zu jeder Fundamentalreihe in \(M\) ein Grenzelement in \(M\), so nennen wir \(M\) eine \emph{‚abgeschlossene Menge‘}.

Eine Menge, die sowohl ‚insichdicht‘, wie auch ‚abgeschlossen‘ ist, heisse eine \emph{‚perfecte Menge‘}.

Hat eine Menge eins von diesen drei Prädicaten, so kommt dasselbe Prädicat auch jeder ähnlichen Menge zu; es lassen sich dieselben Prädicate daher auch den entsprechenden Ordnungstypen zuschreiben, und es giebt somit \emph{‚insichdichte Typen‘}, \emph{‚abgeschlossene Typen‘}, \emph{‚perfecte Typen‘}, desgleichen auch \emph{‚überalldichte Typen‘} (\Go{de-M46-s9}{§ 9}).

So ist z. B. \(\eta\) ein ‚insichdichter‘ Typus; wie in \Go{de-M46-s9}{§ 9} gezeigt, ist er auch ‚überalldicht‘, aber nicht ‚abgeschlossen‘.

\(\omega\) und \({}^{*}\omega\) haben keine Hauptelemente (Haupteinsen); dagegen haben \(\omega + \nu\) und \(\nu + {}^{*}\omega\) je ein Hauptelement und sind ‚abgeschlossene‘ Typen.

Der Typus \(\omega \cdot 3\) hat zwei Hauptelemente, ist aber nicht ‚abgeschlossen‘; der Typus \(\omega \cdot 3 + \nu\) hat drei Hauptelemente und ist ‚abgeschlossen‘.

\Head{\SecMark{M46-s11}{§ 11. Der Ordnungstypus θ des Linearcontinuums X}§ 11.}
\Head{Der Ordnungstypus \(\theta\) des Linearcontinuums \(X\).}
Wir wenden uns zur Untersuchung des Ordnungstypus der Menge \(X = \{x\}\) aller reellen Zahlen \(x\), die \(\geqq 0\) und \(\leqq 1\) sind, in ihrer natürlichen Rangordnung, so dass bei zwei beliebigen Elementen \(x\) und \(x'\) derselben
\[x \prec x', \text{ falls } x < x'. \tag{1}\]
Die Bezeichnung dieses Typus sei
\[\bar{X} = \theta. \tag{1}\]

\NFolio{M46}{511}Aus den Elementen der rationalen und irrationalen Zahlenlehre weiss man, dass jede Fundamentalreihe \(\{x_\nu\}\) in \(X\) ein Grenzelement \(x_0\) in \(X\) hat, und dass auch umgekehrt jedes Element \(x\) von \(X\) Grenzelement von zusammengehörigen Fundamentalreihen in \(X\) ist. Somit ist \(X\) eine \emph{‚perfecte Menge‘}, \(\theta\) ein \emph{‚perfecter Typus‘}.

Damit ist \(\theta\) aber noch nicht ausreichend charakterisirt, wir haben vielmehr noch folgende Eigenschaft von \(X\) ins Auge zu fassen:

\(X\) \emph{enthält} die in \Go{de-M46-s9}{§ 9} untersuchte Menge \(R\) vom Ordnungstypus \(\eta\) als Theilmenge und zwar \emph{im Besondern so, dass zwischen je zwei beliebigen Elementen \(x_0\)} und \(x_1\) von \(X\) Elemente von \(R\) dem Range nach liegen.

Es soll nun gezeigt werden, dass \emph{diese Merkmale zusammengenommen} in erschöpfender Weise den Ordnungstypus \(\theta\) des Linearcontinuums \(X\) kennzeichnen, so dass der Satz gilt:

\emph{„Hat eine geordnete Menge \(M\) ein solches Gepräge, dass sie} 1) \emph{‚perfect‘ ist,} 2) \emph{in ihr eine Menge \(S\) mit der Cardinalzahl \(\bar{\bar{S}} = \aleph_0\) enthalten ist, welche zu \(M\) in der Beziehung steht, dass zwischen je zwei beliebigen Elementen \(m_0\) und \(m_1\) von \(M\) Elemente von \(S\) dem Range nach liegen, so ist \(\bar{M} = \theta\).“}

\Sp{Beweis}. Sollte \(S\) ein niedrigstes oder ein höchstes Element haben, so würden sie wegen 2) auch denselben Charakter als Elemente von \(M\) tragen; wir könnten sie alsdann von \(S\) entfernen, ohne dass diese Menge dadurch die in 2) ausgedrückte Beziehung zu \(M\) verliert.

Wir setzen daher \(S\) von vornherein ohne niedrigstes und höchstes Element voraus; \(S\) hat alsdann nach \Go{de-M46-s9}{§ 9} den Ordnungstypus \(\eta\).

Denn da \(S\) ein Theil von \(M\) ist, so müssen nach 2) zwischen je zwei beliebigen Elementen \(s_0\) und \(s_1\) von \(S\) dem Range nach andere Elemente von \(S\) liegen. Ausserdem haben wir nach 2) \(\bar{\bar{S}} = \aleph_0\).

Die beiden Mengen \(S\) und \(R\) sind daher einander \emph{‚ähnlich‘},
\[S \simeq R. \tag{2}\]
Wir denken uns irgend eine \emph{‚Abbildung‘} von \(R\) auf \(S\) zu Grunde gelegt und behaupten, dass dieselbe zugleich eine bestimmte \emph{‚Abbildung‘} von \(X\) auf \(M\) ergiebt, und zwar in folgender Weise:

Alle Elemente von \(X\), die gleichzeitig der Menge \(R\) angehören, mögen als Bilder denjenigen Elementen von \(M\) entsprechen, welche zugleich Elemente von \(S\) sind und bei der vorausgesetzten Abbildung von \(R\) auf \(S\) jenen Elementen von \(R\) entsprechen.

Ist aber \(x_0\) ein nicht zu \(R\) gehöriges Element von \(X\), so lässt sich dasselbe als Grenzelement einer in \(X\) enthaltenen Fundamentalreihe \(\{x_\nu\}\) ansehen, welche durch eine in \(R\) enthaltene mit ihr zusammengehörige Fundamentalreihe \(\{r_{\varkappa_\nu}\}\) ersetzt werden kann. Der \NFolio{M46}{512}letzteren entspricht als Bild eine Fundamentalreihe \(\{s_{\lambda_\nu}\}\) in \(S\) und \(M\), welche wegen 1) von einem Elemente \(m_0\) in \(M\) begrenzt wird, das nicht zu \(S\) gehört. (F, \Go{de-M46-s10}{§ 10}). Dieses Element \(m_0\) in \(M\) (welches dasselbe bleibt, wenn an Stelle der Fundamentalreihen \(\{x_\nu\}\) und \(\{r_{\varkappa_\nu}\}\) andere von demselben Elemente \(x_0\) in \(X\) begrenzte gedacht werden, [E, C, D, \Go{de-M46-s10}{§ 10}]) gelte als Bild von \(x_0\) in \(X\). Umgekehrt gehört zu jedem Elemente \(m_0\) von \(M\), welches nicht in \(S\) vorkommt, ein ganz bestimmtes Element \(x_0\) von \(X\), welches nicht zu \(R\) gehört und von welchem \(m_0\) das Bild ist.

Auf diese Weise ist zwischen \(X\) und \(M\) eine gegenseitig eindeutige Beziehung hergestellt, von der zu zeigen ist, dass sie eine ‚Abbildung‘ dieser Mengen begründet.

Dies steht von vornherein für diejenigen Elemente von \(X\) und \(M\) fest, welche gleichzeitig den Mengen \(R\) resp. \(S\) angehören.

Vergleichen wir ein Element \(r\) von \(R\) mit einem nicht zu \(R\) gehörigen Elemente \(x_0\) von \(X\); die zugehörigen Elemente von \(M\) seien \(s\) und \(m_0\).

Ist \(r < x_0\), so giebt es eine steigende Fundamentalreihe \(\{r_{\varkappa_\nu}\}\), welche von \(x_0\) begrenzt wird, und es ist von einem gewissen \(\nu_0\) an
\[r < r_{\varkappa_\nu} \text{ für } \nu \eqqgtr \nu_0.\]
Das Bild von \(\{r_{\varkappa_\nu}\}\) in \(M\) ist eine steigende Fundamentalreihe \(\{s_{\lambda_\nu}\}\), welch ein\Sic{c171} \(M\) von \(m_0\) begrenzt wird, und man hat (\Go{de-M46-s10}{§ 10}) erstens \(s_{\lambda_\nu} \prec m_0\) für jedes \(\nu\) und andrerseits \(s \prec s_{\lambda_\nu}\), für \(\nu \eqqgtr \nu_0\), daher (\Go{de-M46-s7}{§ 7}) \(s \prec m_0\).

Ist \(r > x_0\), so schliesst man ähnlich, dass \(s \succ m_0\).

Betrachten wir endlich zwei nicht zu \(R\) gehörige Elemente \(x_0\) und \(x_0'\) und die ihnen in \(M\) entsprechenden Elemente \(m_0\) und \(m_0'\), so zeigt man durch eine analoge Betrachtung, dass wenn \(x_0 < x_0'\), alsdann \(m_0 \prec m_0'\).

Damit wäre der Beweis der Aehnlichkeit von \(X\) und \(M\) erbracht, und es ist daher
\[\bar{M} = \theta.\]

\Sp{Halle}, März 1895.

\selectlanguage{german}\frenchspacing
\UnitStart{R95}{1}{1895b. Sui numeri transfiniti}{1}
\Source{Rivista di Matematica 5 (1895), pp. 104–109}
\NFolio{R95}{104}\ChapTitle{Sui numeri transfiniti}
\Center{\emph{Estratto d'una lettera di Georg Cantor a G. Vivanti} - \(13^{\text{ten}}\) Dec. 1893}
\(\ldots\) Ich will mich nun heute mit jenen älteren Autoren beschäftigen, weil Sie mir schreiben, dass nach Ihrer Auffassung « die Ordnungen des Unendlichwerdens der Functionen eine Klasse eindimensionaler Grössen begründeten, welche unendlich kleine und unendlich grosse Elemente einschliessen ».

Und Sie fügen hinzu: « Es ist also ausser Zweifel, dass Ihre [d. h. meine] Behauptungen sich nicht auf den allgemeinsten Grössenbegriff beziehen können etc.»

Lassen Sie uns nun einmal zusehen, ob ich wirklich gegen den \emph{allgemeinsten Grössenbegriff} gesündigt habe.

Schon vor nicht ganz fünfundzwanzig Jahren machte ich beim Erscheinen der ersten Auflage von Thomae's « Abriss einer Theorie der Complexen Functionen und der Thetafunctionen. Halle, bei Nebert » die Bemerkung (und ich wundere mich dass dieselbe nicht seitdem auch von Anderen gemacht worden ist), dass seine Einführung von Ordnungsgrössen des Null-, und Unendlichwerdens von Functionen, \emph{die nicht wie eine Potenz \(x^{\alpha}\) mit reellem, rationalen oder irrationalen Exponenten \(\alpha\) Null oder Unendlich werden}, auf einer \emph{flagranten petitio principii} beruht.

Ich habe die \(2^{\text{te}}\) Auflage dieses Werkes (vom Jahre 1873) vor mir, wo auf pag. 9 jene Ordnungsgrössen wie folgt eingeführt werden: (NB. statt \(x\) braucht er den Buchstaben \(\delta\)) « Lässt sich eine Zahl \(\alpha\) von der Beschaffenheit finden, dass für abnehmende \(x\): \(\Lim_{x=0} (f(y + x) - f(y) : x^{\alpha})\)\Sic{c275} einer \emph{endlichen von Null verschiedenen Zahl \(A\)} gleich wird, so kann \(\alpha\) das Maass der Stetigkeit von \(f(y)\) an jener Stelle \(y\) genannt werden. Es bilden dann diese Maasse der Stetigkeit, oder, was dasselbe ist, die Ordnungen des Verschwindens einer Function ein \emph{stetiges Grössengebiet einer Ausdehnung, welches unendlich viel dichter ist, als das Gebiet der in dieser Mannigfaltigkeit \NFolio{R95}{105}mitenthaltenen gemeinen reellen Zahlen}, wenn man die Ordnung \(x^{1}\) als Maasseinheit der Ordnungen nimmt, so dass \(x^{\alpha}\) die \(\alpha^{\text{te}}\) Ordnung ist und diese Ordnung ein bestimmtes Einzelnes (Element) in dieser Mannigfaltigkeit bedeutet. Lassen wir diese Ordnung der Zahl \(\alpha\) entsprechen, so entspricht die Ordnung von \(\frac{1}{\lg(x)}\) einer Zahl, die kleiner als jede angebbare Zahl und doch die Null nicht ist. »

Ich bleibe hierbei stehen, weil es die Grundlage für das Folgende im Thomaeschen Buche ist, und sage: hier wird die \emph{Voraussetzung} gemacht, dass es in einem hypothetisch gedachten erweiterten Zahlengebiete eine Grösse (Thomae bezeichnet sie mit \(\lg\); ich will sie \(j\) nennen) giebt, die sich als Ordnungsgrösse des Nullwerdens zu \(\frac{1}{\lg(x)}\) genau ebenso verhält, wie sich die Grösse \(\alpha\) zu \(x^{\alpha}\) verhält.

\emph{Würde eine solche Grösse \(j\) existiren}, so müsste sie kleiner sein, als jede noch so kleine Grösse des gemeinen reellen Grössengebiets.

Es hängt also die Berechtigung der Einführung dieser Grösse \(j\) \emph{zunächst} von der Frage ab, ob es überhaupt lineare Grössen giebt, die nicht Null und doch kleiner als jede noch so kleine reelle Grösse sind, d. h. \emph{ob es actual unendlich kleine Grössen resp. Segmente im Gebiete des Möglichen giebt.}

Ist diese Frage unbedingt zu verneinen (wie ich es bewiesen habe) so \emph{darf unter keinen Umständen von Ordnungsgrössen des Unendlichkleinwerdens bei Functionen gesprochen werden, die nicht wie eine Potenz \(x^{\alpha}\) Null werden, wo \(\alpha\) eine positive reelle Grösse bedeutet.}

Während also \emph{Thomae}, \emph{Du Bois}, \emph{Stolz} etc. etc. durch jene Betrachtung die Einführung der \emph{infinitesimi} glauben rechtfertigen zu können, verhält es sich vielmehr in Wahrheit so, \emph{dass ihre ganze Theorie von den neuen Ordnungsgrössen in der Luft schwebt oder vielmehr ein} Nonsens \emph{ist, falls es im Gebiete des Möglichen (dies ist der Sinn, in welchem ich das Wort} « Natur » \emph{im weitesten Sinne brauche) keine actual unendlich kleinen Grössen giebt.}

Sie sehen also, dass der \emph{vitiöse Zirkel} im Gedankengange dieser Herren nichts zu wünschen übrig lässt.

Ich gehe aber \emph{noch weiter} und \emph{behaupte}:

\emph{Selbst wenn es in der weiten Natur, d. h. im Gebiete des Möglichen, actual unendlich kleine Grössen geben würde (was ja bekanntlich nicht der Fall ist), so würde es doch unter ihnen} keine \emph{solche Grösse \(j\) geben, wie sie Herr Thomae braucht.}

\NFolio{R95}{106}Denn diese Grösse \(j\) müsste ja die Eigenschaft haben, dass:
\[\Lim_{x=0} \frac{1}{\lg(x)} : x^{j} = A\]
wäre, \emph{wo \(A\) eine endliche von Null verschiedene reelle Grösse wäre.}

Da aber \(j\) kleiner wäre, als jede noch so kleine reelle Grösse, so lässt sich leicht zeigen, dass \emph{fur\Sic{c276} jedes noch so kleine reelle \(x\)}, die Ungleichheit bestehten\Sic{c277} würde
\[x^{j} > \frac{1}{2}.\]

Denn denken wir uns die positive Grösse \(x\) als \emph{gegeben}; so existirt unter \emph{den reellen Grössen} immer eine \emph{so kleine} Grösse \(\delta\), dass:
\[x^{\delta} > \frac{1}{2};\]
da aber \(j < \delta\), so müsste umsomehr auch \(x^{j} > \frac{1}{2}\) sein.

Daher wäre
\[\Lim_{x=0} \frac{1}{\lg(x)} : x^{j} = 0,\]
was der gemachten Annahme, dass \(A\) von Null verschieden ist, widerspricht.

Wollte man trotz alle dem die « Ordnungszahlen » von der Familie \(j\) noch \emph{Grössen} heissen (was ich nicht mitmache, sondern Anderen überlasse) so müsste man sie nothwendig \emph{papierene Grössen} nennen, weil sie, wie ich soeben gezeigt habe, gar keine andere Existenz haben als \emph{auf dem Papiere ihrer Entdecker und Anhänger.}

Professor \emph{Paul Du Bois Reymond} (und mit ihm Herr \emph{Stolz}) macht sich aber noch eines andern Versehens schuldig, welches ihn zur Gründung seines « Infinitärcalcüls » verführt hat.

Denken wir uns unter \(x\) eine über alle Grenzen wachsende positive veränderliche Grösse und unter \(f(x), f_1(x), \ldots\) \emph{monoton} (d. h. ohne Maxima und Minima) positiv in's Unendliche wachsende stetige Functionen von \(x\).

Jeder solchen Function entspricht bekanntlich nach Du Bois Reymond eine bestimmte Ordnungsgrösse \(j, j_1, \ldots\) und diese Ordnungsgrössen bilden zusammen die « infinitäre Pantachie », von welcher unser Linearcontinuum nur ein schwacher Bestandtheil sein soll.

\NFolio{R95}{107}Es werden zwei Functionen \(f(x)\), \(f_1(x)\) von ihm infinitär \emph{gleich} genannt: \(f(x) \asymp f_1(x)\) wenn \(\frac{f(x)}{f_1(x)}\) zwischen zwei endlichen von Null verschiedenen positiven Grenzen \(A\) u. \(B\) bleibt.

Es wird \(f(x)\) infinitär kleiner als \(f_1(x)\) genannt, in Zeichen \(f(x) \prec f_1(x)\), wenn:
\[\Lim_{x=\infty} \frac{f(x)}{f_1(x)} = 0\]
und es wird endlich \(f(x)\) infinitär grösser als \(f_1(x)\) gesetzt, in Zeichen \(f(x) \succ f_1(x)\), wenn:
\[\Lim_{x=\infty} \frac{f_1(x)}{f(x)} = 0.\]
Diesen drei Fallen\Sic{c278} entsprechend definirt er: \(j = j_1\); \(j < j_1\) und \(j > j_1\).

Es lassen sich aber mit Leichtigkeit \emph{monotone stetige} Functionen \(f_1(x)\) bilden, die schon mit Bezug auf die einfachste Function \(f(x) = x\) \emph{keinem der drei von ihm statuirten Kriterien} des infinitären Gleich-, Kleiner- und Grössersein\Sic{c280} genügen, so dass von den zu ihnen gehörigen Ordnungsgrössen \(j_1\) weder gesagt werden könnte, dass sie gleich 1, noch dass sie \(> 1\), noch dass sie \(< 1\) sind.

Kann man solche Dinge noch Grössen nennen?

Sie sehen also, dass auch die « infinitäre Pantachie » des Herrn \emph{Du Bois Reymond} als papierene Grösse in den \emph{Papierkorb} gehört!

Um Ihnen ein solches Beispiel monotoner stetiger Functionen \(f_1(x)\) vorzuführen, betrachte ich den folgenden Hülfssatz (welchen Sie sich leicht beweisen werden) als zugestanden.

Sind
\[\begin{gathered} x_1, x_2, \ldots x_v, \ldots \\ y_1, x_2, \ldots y_v, \ldots \end{gathered}\text{\Sic{c279}}\]
zwei unendliche Reihen reeller positiver Grössen, welche monoton mit \(v\) in's Unendliche wachsen, so dass:
\[x_{v+1} > x_v, y_{v+1} > y_v\]
und:
\[\Lim_{v=\infty} \frac{1}{x_v} = \Lim_{v=\infty} \frac{1}{y_v} = 0\]
so giebt es \emph{monotone stetige mit Ableitungen beliebig hoher Ordnung} versehene Functionen \(f_1(x)\), welche die Bedingung erfüllen, dass für jedes \(v\):
\[f_1(x_v) = y_v.\]

\NFolio{R95}{108}Wenden Sie diesen Hülfssatz auf folgende zwei Reihen an:
\[\begin{gathered} x_1 = 1; \quad x_2 = 4; \quad x_3 = 5; \quad x_4 = 33; \quad x_5 = 34; \quad x_6 = 412; \quad x_7 = 413; \quad x_8 = 8265; \\ y_1 = 1; \quad y_2 = 2; \quad y_3 = 10; \quad y_4 = 11; \quad y_5 = 102; \quad y_6 = 103; \quad y_7 = 1652; \quad y_8 = 1653; \end{gathered}\]
wobei das Gesetz dieser beiden Reihen in den folgenden Formeln liegt:
\[x_{2v+1} = x_{2v} + 1; \quad y_{2v} = y_{2v-1} + 1; \quad \frac{y_{2v}}{x_{2v}} = \frac{1}{v+1}; \quad \frac{y_{2v-1}}{x_{2v-1}} = v,\]
so erhalten Sie eine monotone stetige Function \(f_1(x)\), welche so beschaffen ist, dass:
\[\Lim_{v=\infty} \frac{f_1(x_{2v})}{x_{2v}} = \Lim_{v=\infty} \frac{x_{2v-1}}{f_1(x_{2v-1})} = 0.\]
Der Quotient \(\frac{f_1(x)}{x}\) nimmt also mit in's Unendliche wachsendem \(x\) sowohl Werthe an die kleiner sind, als jede noch so kleine, wie auch solche die grösser sind, als jede noch so grosse endliche Grösse.

Bin ich also im Unrecht, wenn ich die Thomae-Du Bois Reymond-Stolzschen infinitären Ordnungsgrössen auf eine Stufe mit den \emph{kreisförmigen Quadraten} und \emph{quadratförmigen Kreisen} stelle? Mit den actual unendlich kleinen Segmenten des Herrn Prof. \emph{Veronese} sieht es aber leider nicht besser aus!

Ich kann Ihnen nur empfehlen sich das Buch \emph{Fontenelle'}s « Géomètrie\Sic{c281} de l'Infini » zu verschaffen, welches seiner geistvollen und inhaltreichen philosophischen Vorrede wegen volle Beachtung verdient; die mathematische Grundlage des Werkes ist aber durchaus \emph{absurd}! Vergleichen Sie seine Theorie mit derjenigen des Herrn Veronese und Sie werden die Uebereinstimmung Beider bestätigt finden.

\ShortRule
\Center{\emph{Lettera di Georg Cantor a G. Peano.}}
Herrn Professor Doct. G. Peano in Turin.

\Right{\emph{Halle a. d. S. 20 Juli 1895.}}
Sehr geehrter Herr College,

Die deutsche Bearbeitung der « Grundzüge der Geometrie » des Herrn Professors G. Veronese (Leipzig 1894, bei B. G. Teubner) setzt mich in die Lage, den Punct zu bezeichnen, aus welchem die \emph{Unzulässigkeit} seiner transfiniten Zahlbildungen auf's Einleuchtendste hervorgeht.

\NFolio{R95}{109}Im \(3^{\text{ten}}\) Cap. der Einleitung § 45 (pag. 30) sagt er in der Def. II was er unter « Zahl oder Anzahl einer geordneten Gruppe » verstehen will. Es ist \emph{genau Dasselbe}, was ich « Ordnungstypus einer einfach geordneten Menge » nenne. (Zur Lehre vom Transfiniten, Halle 1890, pag. 71-74). Ich schliesse dort \emph{mit absoluter Nothwendigkeit und ohne jede Hypothese} auf das folgende Kriterium der « Gleichheit: ».\Sic{c284}

« Zwei einfach geordnete Mengen haben dann und nur dann einen und denselben Ordnungstypus, wenn sie « ähnlich » sind ».

Herr Veronese glaubt seinerseits dieser Bedingung einen \emph{Zuzatz\Sic{c282}} geben zu müssen, indem er sagt (pag. 31) « Zahlen, deren Einheiten sich eindeutig und in derselben Ordnung entsprechen (NB. « Aehnlichkeit ») \emph{und von denen die eine nicht Theil der andern oder einem Theil der andern gleich ist}, sind gleich ».

Hierdurch wird aber seine Definition \emph{völlig nichts sagend} und ein \emph{monströser Cirkel.}

Was heisst denn in jenem Zusatz, dass die eine Zahl \emph{keinem Theil der andern gleich} sein soll?

Um diese Frage zu beantworten, muss man doch \emph{vorher} wissen, \emph{wann} zwei Zahlen gleich oder ungleich sind!

\emph{Es setzt also seine Definition der Gleichheit eine Definition der Gleichheit voraus, die wiederum eine Definition der Gleichheit voraussetzt, bei welcher man von Neuem wissen muss, was gleich ist, u. s. w., u. s. w. in infinitum.}

Da hiernach Herr Veronese \emph{durch seinen willkürlichen Zusatz} das unentberliche\Sic{c283} Fundament für die Vergleichung von Zahlen \emph{freiwillig preisgegeben hat}, so ist es nicht mehr verwunderlich, wenn er seinen pseudo-transfiniten Zahlen im Weiteren Eigenschaften zuschreibt, die sie aus dem einfachen Grunde nicht besitzen können, weil sie selbst keinerlei Existenz, es sei denn auf dem Papiere, haben. Es fehlt daher auch \emph{allen Folgerungen}, welche er an \emph{seine} pseudo-transfiniten Zahlbildungen knüpft, die wissenschaftliche Berechtigung.

Genehmigen Sie, Herr College den Ausdruck meiner Hochachtung.

\Right{\textsc{Georg Cantor.}}
\selectlanguage{german}\frenchspacing
\UnitStart{M49}{1}{1897. Transfinite Mengenlehre, 2}{1}
\Source{Mathematische Annalen 49 (1897), pp. 207–246}
\NFolio{M49}{207}\ChapTitle{Beiträge zur Begründung der transfiniten Mengenlehre.}
\Center{Von}
\Center{\textsc{Georg Cantor} in Halle a/S.}
\Center{(Zweiter Artikel.)}
\Head{\SecMark{M49-s12}{§ 12. Die wohlgeordneten Mengen}§ 12.}
\Head{Die wohlgeordneten Mengen.}
Unter den einfach geordneten Mengen gebührt den \emph{wohlgeordneten Mengen} eine ausgezeichnete Stelle; ihre Ordnungstypen, die wir ‚\emph{Ordnungszahlen}‘ nennen, bilden das natürliche Material für eine genaue Definition der höheren transfiniten Cardinalzahlen oder Mächtigkeiten, einer Definition, die durchaus conform ist derjenigen, welche uns für die kleinste transfinite Cardinalzahl \emph{Alef-null} durch das System aller endlichen Zahlen \(\nu\) geliefert worden ist (\Go{de-M46-s6}{§ 6}).

‚\emph{Wohlgeordnet}‘ nennen wir eine einfach geordnete Menge \(F\) (\Go{de-M46-s7}{§ 7}), wenn ihre Elemente \(f\) von einem niedersten \(f_1\) an \emph{in bestimmter Succession aufsteigen}, so dass folgende zwei Bedingungen erfüllt sind:

I. „\emph{Es giebt in \(F\) ein dem Range nach niederstes Element \(f_1\)}“.

II. „\emph{Ist \(F'\) irgend eine Theilmenge von \(F\) und besitzt \(F\) ein oder mehrere Elemente höheren Ranges als alle Elemente von \(F'\), so existirt ein Element \(f'\) von \(F\), welches auf die Gesammtheit \(F'\) zunächst folgt, so dass keine Elemente in \(F\) vorkommen, die ihrem Range nach zwischen \(F'\) und \(f'\) fallen.}“\Fn{Es stimmt diese Definition der ‚wohlgeordneten Menge‘, abgesehen vom Wortlaut, durchaus mit derjenigen überein, welche in Bd. XXI der Math. Ann. pag. 548 (Grundlagen e. allg. Mannigfaltigkeitslehre pag. 4) eingeführt wurde.}

Im Besondern folgt auf jedes einzelne Element \(f\) von \(F\), \emph{falls es nicht das höchste ist}, ein bestimmtes anderes Element \(f'\) dem Range nach als \emph{nächsthöheres}; dies ergiebt sich aus der Bedingung II, wenn man für \(F'\) das einzelne Element \(f\) setzt. Ist ferner beispielsweise in \(F\) eine unendliche Reihe auf einander folgender Elemente
\[e' \prec e'' \prec e''' \cdots e^{(\nu)} \prec e^{(\nu+1)} \cdots\]
enthalten, doch so, dass es in \(F\) auch solche Elemente giebt, die \NFolio{M49}{208}höheren Rang haben \emph{als alle} \(e^{(\nu)}\), so muss nach der Bedingung II, wenn man darin für \(F'\) die Gesammtheit \(\{e^{(\nu)}\}\) setzt, ein Element \(f'\) existiren, so dass nicht nur
\[f' \succ e^{(\nu)}\]
für alle Werthe von \(\nu\), sondern dass es auch \emph{kein Element \(g\)} in \(F\) giebt, welches den beiden Bedingungen genügt
\[\begin{gathered} g \prec f', \\ g \succ e^{(\nu)} \end{gathered}\]
für alle Werthe von \(\nu\).

So sind z. B. die drei Mengen
\[\begin{gathered} (a_1, a_2, \ldots a_\nu, \ldots), \\ (a_1, a_2, \ldots a_\nu, \ldots b_1, b_2, \ldots b_\mu, \ldots), \\ (a_1, a_2, \ldots a_\nu, \ldots b_1, b_2, \ldots b_\mu, \ldots c_1, c_2, c_3) \end{gathered}\]
wo
\[a_\nu \prec a_{\nu+1} \prec b_\mu \prec b_{\mu+1} \prec c_1 \prec c_2 \prec c_3\]
\emph{wohlgeordnet.} Die beiden ersten haben kein höchstes Element, die dritte hat das höchste Element \(c_3\); in der zweiten und dritten folgt auf sämmtliche Elemente \(a_\nu\) zunächst \(b_1\), in der dritten auf sämmtliche Elemente \(a_\nu\) und \(b_\mu\) zunächst \(c_1\).

Im Folgenden wollen wir die in \Go{de-M46-s7}{§ 7} erklärten Zeichen \(\prec\) und \(\succ\), welche dort zum Ausdruck der Rangbeziehung je zweier Elemente gebraucht wurden, auf Gruppen von Elementen ausdehnen, so dass die Formeln
\[\begin{gathered} M \prec N, \\ M \succ N \end{gathered}\]
der Ausdruck dafür seien, dass in einer vorliegenden Rangordnung alle Elemente der Menge \(M\) niederen resp. höheren Rang haben, als alle Elemente der Menge \(N\).

\ShortRule
A. „\emph{Jede Theilmenge \(F_1\) einer wohlgeordneten Menge \(F\) hat ein niederstes Element.}“

\Sp{Beweis}. Gehört das niederste Element \(f_1\) von \(F\) zu \(F_1\), so ist es zugleich das niederste Element von \(F_1\).

Andernfalls sei \(F'\) die Gesammtheit aller Elemente von \(F\), welche niederen Rang haben als alle Elemente von \(F_1\), so ist eben deshalb kein Element von \(F\) zwischen \(F'\) und \(F_1\) gelegen.

Folgt also \(f'\) (nach II) zunächst auf \(F'\)\Sic{c172} so gehört es nothwendig zu \(F_1\) und nimmt hier den niedersten Rang ein.

B. „\emph{Ist eine einfach geordnete Menge \(F\) so beschaffen, dass sowohl \(F\), wie auch jede ihrer Theilmengen ein niederstes Element haben, so ist \(F\) eine wohlgeordnete Menge.}“

\NFolio{M49}{209}\Sp{Beweis}. Da \(F\) ein niederstes Element hat, so ist die Bedingung I erfüllt.

Sei \(F'\) eine Theilmenge von \(F\) derart, dass es in \(F\) ein oder mehrere Elemente \(\succ F'\) giebt; \(F_1\) sei die Gesammtheit aller dieser Elemente und \(f'\) das niederste Element von \(F_1\), so ist offenbar \(f'\) das auf \(F'\) zunächst folgende Element von \(F\). Somit ist auch die Bedingung II erfüllt und es ist daher \(F\) eine wohlgeordnete Menge.

C. „\emph{Jede Theilmenge \(F'\) einer wohlgeordneten Menge \(F\) ist gleichfalls eine wohlgeordnete Menge.}“

\Sp{Beweis}. Nach Satz A hat \(F'\) sowohl, wie jede Theilmenge \(F''\) von \(F'\) (da sie zugleich Theilmenge von \(F\) ist) ein niederstes Element; daher ist nach Satz B \(F'\) eine wohlgeordnete Menge.

D. „\emph{Jede einer wohlgeordneten Menge \(F\) ähnliche Menge \(G\) ist gleichfalls eine wohlgeordnete Menge.}“

\Sp{Beweis}. Ist \(M\) eine Menge, welche ein niederstes Element besitzt, so hat, wie aus dem Begriffe der Aehnlichkeit (\Go{de-M46-s7}{§ 7}) unmittelbar folgt, auch jede ihr ähnliche Menge \(N\) ein niederstes Element.

Da nun \(G \simeq F\) sein soll und \(F\) als wohlgeordnete Menge ein niederstes Element hat, so gilt dasselbe von \(G\).

Ebenso hat jede Theilmenge \(G'\) von \(G\) ein niederstes Element; denn bei einer Abbildung von \(G\) auf \(F\) entspricht der Menge \(G'\) als Bild eine Theilmenge \(F'\) von \(F\), so dass
\[G' \simeq F'.\]
\(F'\) hat aber nach Satz A ein niederstes Element, daher auch \(G'\). Es haben also sowohl \(G\), wie auch jede Theilmenge \(G'\) von \(G\) ein niederstes Element; nach Satz B ist daher \(G\) eine wohlgeordnete Menge.

E. „\emph{Werden in einer wohlgeordnete\Sic{c173} Menge \(G\) an Stelle ihrer Elemente \(g\) wohlgeordnete Mengen substituirt in dem Sinne, dass wenn \(F_g\) und \(F_{g'}\) die an Stelle der beiden Elemente \(g\) und \(g'\) tretenden wohlgeordneten Mengen sind und \(g \prec g'\), alsdann auch \(F_g \prec F_{g'}\), so ist die auf diese Weise durch Zusammensetzung aus den Elementen sämmtlicher Mengen \(F_g\) hervorgehende Menge \(H\) eine wohlgeordnete.}“

\Sp{Beweis}. Sowohl \(H\), wie auch jede Theilmenge \(H_1\) von \(H\) haben ein niederstes Element, was nach Satz B \(H\) als wohlgeordnete Menge kennzeichnet. Ist nämlich \(g_1\) das niederste Element von \(G\), so ist das niederste Element von \(F_{g_1}\) zugleich niederstes Element von \(H\). Hat man ferner eine Theilmenge \(H_1\) von \(H\), so gehören ihre Elemente zu bestimmten Mengen \(F_g\), die znsammengenommen\Sic{c174} eine Theilmenge der aus den Elementen \(F_g\) bestehenden, der Menge \(G\) ähnlichen wohlgeordneten Menge \(\{F_g\}\) bilden; ist etwa \(F_{g_0}\) das niederste Element dieser Theilmenge, so ist das niederste Element der in \(F_{g_0}\) enthaltenen Theilmenge von \(H_1\) zugleich niederstes Element von \(H_1\).

\NFolio{M49}{210}\Head{\SecMark{M49-s13}{§ 13. Die Abschnitte wohlgeordneter Mengen}§ 13.}
\Head{Die Abschnitte wohlgeordneter Mengen.}
Ist \(f\) irgend ein \emph{vom Anfangselement \(f_1\) verschiedenes} Element der wohlgeordneten Menge \(F\), so wollen wir die Menge \(A\) aller Elemente von \(F\), welche \(\prec f\), einen ‚\emph{Abschnitt von \(F\)}‘ und zwar den \emph{durch das Element \(f\) bestimmten} Abschnitt von \(F\) nennen. Dagegen heisse die Menge \(R\) aller übrigen Elemente von \(F\) \emph{mit Einschluss von \(f\)} ein ‚\emph{Rest von \(F\)}‘ und zwar der \emph{durch das Element \(f\) bestimmte} Rest von \(F\). Die Mengen \(A\) und \(R\) sind nach Satz C, \Go{de-M49-s12}{§ 12} \emph{wohlgeordnet}, und wir können nach \Go{de-M46-s8}{§ 8} und \Go{de-M49-s12}{§ 12} schreiben:
\[F = (A, R), \tag{1}\]
\[R = (f, R'), \tag{2}\]
\[A \prec R. \tag{3}\]
\(R'\) ist der auf das Anfangselement \(f\) folgende Theil von \(R\) und reducirt sich auf \(0\), falls \(R\) ausser \(f\) kein anderes Element hat.

Nehmen wir als Beispiel die wohlgeordnete Menge
\[F = (a_1, a_2, \ldots a_\nu, \ldots b_1, b_2, \ldots b_\mu, \ldots c_1, c_2, c_3),\]
so sind hier durch das Element \(a_3\) der Abschnitt
\[(a_1, a_2)\]
und der zugehörige Rest
\[(a_3, a_4, \ldots a_{\nu+2}, \ldots b_1, b_2, \ldots b_\mu, \ldots c_1, c_2, c_3),\]
durch das Element \(b_1\) der Abschnitt
\[(a_1, a_2, \ldots a_\nu, \ldots)\]
und der zugehörige Rest
\[(b_1, b_2, \ldots b_\mu, \ldots c_1, c_2, c_3),\]
durch das Element \(c_2\) der Abschnitt
\[(a_1, a_2, \ldots a_\nu, \ldots b_1, b_2, \ldots b_\mu, \ldots c_1)\]
und der zugehörige Rest
\[(c_2, c_3)\]
bestimmt.

Sind \(A\) und \(A'\) zwei Abschnitte von \(F\), \(f\) und \(f'\) die sie bestimmenden Elemente und ist
\[f' \prec f \tag{4}\]
so ist \(A'\) auch Abschnitt von \(A\).

Wir nennen \(A'\) den \emph{kleineren}, \(A\) den \emph{grösseren} Abschnitt von \(F\):
\[A' < A. \tag{5}\]
Dementsprechend können wir auch von jedem \(A\) von \(F\) sagen, dass er kleiner ist als \(F\) selbst:
\[A < F. \tag{6}\]

\ShortRule
\NFolio{M49}{211}A. „\emph{Sind zwei ähnliche wohlgeordnete Mengen \(F\) und \(G\) auf einander abgebildet, so entspricht jedem Abschnitt \(A\) von \(F\) ein ähnlicher Abschnitt \(B\) von \(G\), und jedem Abschnitt \(B\) von \(G\) ein ähnlicher Abschnitt \(A\) von \(F\), und die Elemente \(f\) und \(g\) von \(F\) und \(G\), durch welche die einander zugeordneten Abschnitte \(A\) und \(B\) bestimmt sind, entsprechen einander ebenfalls bei der Abbildung.}“

\Sp{Beweis}. Hat man zwei ähnliche einfach geordnete Mengen \(M\) und \(N\) auf einander abgebildet, sind \(m\) und \(n\) zwei zugeordnete Elemente und ist \(M'\) die Menge aller Elemente von \(M\), welche \(\prec m\), \(N'\) die Menge aller Elemente von \(N\), welche \(\prec n\), so entsprechen bei der Abbildung \(M'\) und \(N'\) einander. Denn jedem Element \(m'\) von \(M\), das \(\prec m\), muss (\Go{de-M46-s7}{§ 7}) ein Element \(n'\) von \(N\) entsprechen, das \(\prec n\) und umgekehrt.

Wendet man diesen allgemeinen Satz auf die wohlgeordneten Mengen \(F\) und \(G\) an, so erhält man das zu Beweisende.

B. „\emph{Eine wohlgeordnete Menge \(F\) ist keinem ihrer Abschnitte \(A\) ähnlich.}“

\Sp{Beweis}. Nehmen wir an, es sei \(F \simeq A\), so denken wir uns eine Abbildung von \(F\) auf \(A\) hergestellt. Nach Satz A entspricht alsdann dem Abschnitt \(A\) von \(F\) als Bild ein Abschnitt \(A'\) von \(A\), so dass \(A' \simeq A\). Es wäre also auch \(A' \simeq F\) und es ist \(A' < A\). Aus \(A'\) würde sich in derselben Weise ein kleinerer Abschnitt \(A''\) von \(F\) ergeben, so dass \(A'' \simeq F\) und \(A'' < A'\) u. s. w.

Wir erhielten so eine \emph{nothwendig unendliche} Reihe
\[A > A' > A'' \ldots A^{(\nu)} > A^{(\nu+1)}, \ldots\]
von stets kleiner werdenden Abschnitten von \(F\), die alle der Menge \(F\) ähnlich wären.

Bezeichnen wir mit \(f,\penalty300  f',\penalty300  f'',\penalty300  \ldots f^{(\nu)},\penalty300  \ldots\) die diese Abschnitte bestimmenden Elemente von \(F\), so wäre
\[f \succ f' \succ f'' \ldots f^{(\nu)} \succ f^{(\nu+1)}, \ldots.\]
Wir würden also eine \emph{unendliche} Theilmenge
\[(f, f', f'', \ldots f^{(\nu)}, \ldots)\]
von \(F\) haben, in welcher \emph{kein Element den niedersten Rang} einnimmt.

Solche Theilmengen von \(F\) sind aber nach Satz A, \Go{de-M49-s12}{§ 12} \emph{nicht möglich.} Die Annahme einer Abbildung von \(F\) auf einen ihrer Abschnitte führt also zu einem Widerspruch, und es ist daher die Menge \(F\) keinem ihrer Abschnitte ähnlich.

\ShortRule
Ist auch nach Satz B eine wohlgeordnete Menge \(F\) keinem ihrer \emph{Abschnitte} ähnlich, so giebt es doch immer, wenn \(F\) \emph{unendlich} ist, \NFolio{M49}{212}\emph{andere Theilmengen} von \(F\), welchen \(F\) ähnlich ist. So ist z. B. die Menge
\[F = (a_1, a_2, \ldots a_\nu, \ldots)\]
jedem ihrer Reste
\[(a_{\varkappa+1}, a_{\varkappa+2}, \ldots a_{\varkappa+\nu}, \ldots)\]
ähnlich. Es ist daher von Bedeutung, dass wir dem Satz B auch noch folgenden an die Seite stellen können:

C. „\emph{Eine wohlgeordnete Menge \(F\) ist keiner Theilmenge irgend eines ihrer Abschnitte \(A\) ähnlich.}“

\Sp{Beweis}. Nehmen wir an, es sei \(F'\) Theilmenge eines Abschnittes \(A\) von \(F\) und \(F' \simeq F\). Wir denken uns eine Abbildung von \(F\) auf \(F'\) zu Grunde gelegt; dabei wird nach Satz A dem Abschnitte \(A\) von \(F\) ein Abschnitt \(F''\) der wohlgeordneten Menge \(F'\) als Bild entsprechen; dieser Abschnitt werde durch das Element \(f'\) von \(F'\) bestimmt. Es ist \(f'\) auch Element von \(A\) und bestimmt einen Abschnitt \(A'\) von \(A\), von welchem \(F''\) eine Theilmenge ist.

Die Annahme einer Theilmenge \(F'\) eines Abschnittes \(A\) von \(F\), so dass \(F' \simeq F\), führt uns daher zu einer Theilmenge \(F''\) eines Abschnittes \(A'\) von \(A\), so dass \(F'' \simeq A\).

Dieselbe Schlussweise ergiebt eine Theilmenge \(F'''\) eines Abschnittes \(A''\) von \(A'\), so dass \(F''' \simeq A'\). Und wir erhalten so fortgehend, wie im Beweise des Satzes B, eine \emph{nothwendig unendliche} Reihe immer kleiner werdender Abschnitte von \(F\)
\[A > A' > A'' \ldots A^{(\nu)} > A^{(\nu+1)} \ldots\]
und damit die \emph{unendliche} Reihe der diese Abschnitte bestimmenden Elemente
\[f \succ f' \succ f'' \ldots f^{(\nu)} \succ f^{(\nu+1)} \ldots\]
in welcher kein niederstes Element vorhanden wäre, was nach dem Satze A, \Go{de-M49-s12}{§ 12} unmöglich ist. Es giebt daher keine Theilmenge \(F'\) eines Abschnittes \(A\) von \(F\), so dass \(F' \simeq F\).~---

D. „\emph{Zwei verschiedene Abschnitte \(A\) und \(A'\) einer wohlgeordneten Menge \(F\) sind nicht einander ähnlich.}“

\Sp{Beweis}. Ist \(A' < A\), so ist \(A'\) auch Abschnitt der wohlgeordneten Menge \(A\), kann daher nach Satz B nicht \(A\) ähnlich sein.

E. „\emph{Zwei ähnliche wohlgeordnete Mengen \(F\) uud\Sic{c175} \(G\) lassen sich nur auf eine \Sp{einzige} Weise auf einander abbilden.}“

\Sp{Beweis}. Setzen wir zwei verschiedene Abbildungen von \(F\) auf \(G\) voraus und sei \(f\) ein Element von \(F\), dem bei den beiden Abbildungen verschiedene Bilder \(g\) und \(g'\) in \(G\) entsprächen. \(A\) sei der Abschnitt von \(F\), der durch \(f\) bestimmt ist, \(B\) und \(B'\) seien die Abschnitte von \(G\), die durch \(g\) und \(g'\) bestimmt sind. Nach Satz A ist sowohl \(A \simeq B\), \NFolio{M49}{213}wie auch \(A \simeq B'\), und es wäre daher auch \(B \simeq B'\), was gegen den Satz D streitet.~---

F. „\emph{Sind \(F\) und \(G\) zwei wohlgeordnete Mengen, so kann ein Abschnitt \(A\) von \(F\) \Sp{höchstens einen} ihm ähnlichen Abschnitt \(B\) in \(G\) haben.}“

\Sp{Beweis}. Würde der Abschnitt \(A\) von \(F\) zwei ihm ähnliche Abschnitte \(B\) und \(B'\) in \(G\) haben, so wären auch \(B\) und \(B'\) ähnlich, was nach Satz D unmöglich ist.~---

G. „\emph{Sind \(A\) und \(B\) ähnliche Abschnitte zweier wohlgeordneter Mengen \(F\) und \(G\), so giebt es auch zu jedem kleineren Abschnitt \(A' < A\) von \(F\) einen ähnlichen Abschnitt \(B' < B\) von \(G\) und zu jedem kleineren Abschnitt \(B' < B\) von \(G\) einen ähnlichen Abschnitt \(A' < A\) von \(F\).}“

\Sp{Beweis} folgt aus Satz A, wenn derselbe auf die ähnlichen Mengen \(A\) und \(B\) angewandt wird.

H. „\emph{Sind \(A\) und \(A'\) zwei Abschnitte einer wohlgeordneten Menge \(F\), \(B\) und \(B'\) ihnen ähnliche Abschnitte einer wohlgeordneten Menge \(G\), und ist \(A' < A\), so ist \(B' < B\).\Sic{c176}}

\Sp{Beweis} folgt aus den Sätzen F und G.

I. „\emph{Ist ein Abschnitt \(B\) einer wohlgeordneten Menge \(G\) keinem Abschnitt einer wohlgeordneten Menge \(F\) ähnlich, so ist sowohl jeder Abschnitt \(B' > B\) von \(G\) als auch \(G\) selbst weder einem Abschnitt von \(F\) noch \(F\) selbst ähnlich.}“

\Sp{Beweis} folgt aus Satz G.

K. „\emph{Giebt es zu jedem Abschnitt \(A\) einer wohlgeordneten Menge \(F\) einen ihm ähnlichen Abschnitt \(B\) einer andern wohlgeordneten Menge \(G\), aber auch umgekehrt zu jedem Abschnitt \(B\) von \(G\) einen ihm ähnlichen Abschnitt \(A\) von \(F\), so ist \(F \simeq G\).}“

\Sp{Beweis}. Wir können \(F\) und \(G\) nach folgendem Gesetz auf einander abbilden: das niederste Element \(f_1\) von \(F\) entspreche dem niedersten Element \(g_1\) von \(G\). Ist \(f \succ f_1\) irgend ein anderes Element von \(F\), so bestimmt es einen Abschnitt \(A\) von \(F\); zu diesem gehört der Voraussetzung nach ein bestimmter ähnlicher Abschnitt \(B\) von \(G\); das den Abschnitt \(B\) bestimmende Element \(g\) von \(G\) sei das Bild von \(f\). Und ist \(g\) irgend ein Element von \(G\), das \(\succ g_1\), so bestimmt es einen Abschnitt \(B\) von \(G\), zu dem voraussetzungsgemäss ein ähnlicher Abschnitt \(A\) von \(F\) gehört; das Element \(f\), welches diesen Abschnitt \(A\) bestimmt, sei das Bild von \(g\).

Dass die auf diese Weise definirte gegenseitig eindeutige Zuordnung von \(F\) und \(G\) eine \emph{Abbildung} im Sinne von \Go{de-M46-s7}{§ 7} ist, folgt leicht.

Sind nämlich \(f\) und \(f'\) zwei beliebige Elemente von \(F\), \(g\) und \(g'\) \NFolio{M49}{214}die ihnen entsprechenden Elemente von \(G\), \(A\) und \(A'\) die durch \(f\) und \(f'\), \(B\) und \(B'\) die durch \(g\) und \(g'\) bestimmten Abschnitte, und ist etwa
\[f' \prec f,\]
so ist
\[A' < A;\]
nach Satz H ist daher auch
\[B' < B\]
und folglich
\[g' \prec g.\]

L. „\emph{Giebt es zu jedem Abschnitt \(A\) einer wohlgeordneten Menge \(F\) einen ihm ähnlichen Abschnitt \(B\) einer andern wohlgeordneten Menge \(G\), ist hingegen mindestens ein Abschnitt von \(G\) vorhanden, zu dem es keinen ähnlichen Abschnitt von \(F\) giebt, so existirt ein bestimmter Abschnitt \(B_1\) von \(G\), so dass \(B_1 \simeq F\).}“

\Sp{Beweis}. Wir fassen die Gesammtheit aller Abschnitte von \(G\) ins Auge, zu denen es keine ähnlichen Abschnitte in \(F\) giebt; unter ihnen muss es einen \emph{kleinsten} Abschnitt geben, den wir \(B_1\) nennen. Dies folgt daraus, dass nach Satz A, \Go{de-M49-s12}{§ 12} die Menge der alle diese Abschnitte bestimmenden Elemente ein niederstes Element besitzt; der durch letzteres bestimmte Abschnitt \(B_1\) von \(G\) ist der kleinste aus jener Gesammtheit. Nach Satz I ist \emph{jeder} Abschnitt von \(G\), der \(> B_1\) ist, derartig, dass zu ihm kein ähnlicher Abschnitt in \(F\) vorhanden ist, es müssen daher die Abschnitte \(B\) von \(G\), welchen ähnliche Abschnitte von \(F\) gegenüberstehen, alle \(< B_1\) sein, und zwar gehört zu jedem Abschnitt \(B < B_1\) ein ähnlicher Abschnitt \(A\) von \(F\), weil eben \(B_1\) der kleinste Abschnitt von \(G\) ist unter denen, welchen keine ähnlichen Abschnitte in \(F\) entsprechen.

Somit giebt es zu jedem Abschnitt \(A\) von \(F\) einen ähnlichen Abschnitt \(B\) von \(B_1\) und zu jedem Abschnitt \(B\) von \(B_1\) einen ähnlichen Abschnitt \(A\) von \(F\); nach Satz K ist daher
\[F \simeq B_1. \text{ --- }\]

M. „\emph{Hat die wohlgeordnete Menge \(G\) mindestens einen Abschnitt, zu dem kein ähnlicher Abschnitt in der wohlgeordneten Menge \(F\) vorhanden ist, so muss jeder Abschnitt \(A\) von \(F\) einen ihm ähnlichen Abschnitt \(B\) in \(G\) haben.}“

\Sp{Beweis}. Sei \(B_1\) der kleinste Abschnitt in \(G\) von allen, zu denen keine ähnlichen in \(F\) vorhanden sind. (M. s. den Beweis von L). Würde es Abschnitte in \(F\) geben, denen keine ähnlichen Abschnitte in \(G\) gegenüberstehen, so würde auch unter diesen einer der kleinste sein, wir nennen ihn \(A_1\). Zu jedem Abschnitt von \(A_1\) würde alsdann ein ähnlicher Abschnitt von \(B_1\) und zu jedem Abschnitt von \(B_1\) ein ähnlicher Abschnitt von \(A_1\) existiren. Nach Satz K wäre daher
\[B_1 \simeq A_1.\] \NFolio{M49}{215}Dies widerspricht aber dem, dass zu \(B_1\) kein ähnlicher Abschnitt in \(F\) vorhanden ist. Es kann daher in \(F\) keinen Abschnitt geben, dem nicht ein ähnlicher in \(G\) gegenübersteht.~---

N. „\emph{Sind \(F\) und \(G\) zwei beliebige wohlgeordnete Mengen, so sind entweder} 1) \emph{\(F\) und \(G\) einander ähnlich, oder es giebt} 2) \emph{einen bestimmten Abschnitt \(B_1\) von \(G\), welcher \(F\) ähnlich ist, oder es giebt} 3) \emph{einen bestimmten Abschnitt \(A_1\) von \(F\), welcher \(G\) ähnlich ist; und jeder dieser drei Fälle schliesst die Möglichkeit der beiden anderen aus.}“

\Sp{Beweis}. Das Verhalten von \(F\) zu \(G\) kann ein \emph{dreifaches} sein.

1) Es gehört zu jedem Abschnitte \(A\) von \(F\) ein ähnlicher Abschnitt \(B\) von \(G\) und umgekehrt zu jedem Abschnitte \(B\) von \(G\) ein ähnlicher Abschnitt \(A\) von \(F\).

2) es gehört zu jedem Abschnitt \(A\) von \(F\) ein ähnlicher Abschnitt \(B\) von \(G\), dagegen giebt es mindestens einen Abschnitt von \(G\), dem kein ähnlicher Abschnitt in \(F\) entspricht.

3) Es gehört zu jedem Abschnitt \(B\) von \(G\) ein ähnlicher Abschnitt \(A\) von \(F\), dagegen giebt es mindestens einen Abschnitt von \(F\), dem kein ähnlicher Abschnitt in \(G\) entspricht.

Der Fall, dass es sowohl einen Abschnitt von \(F\), dem kein ähnlicher in \(G\) entspricht, wie auch einen Abschnitt von \(G\) giebt, dem kein ähnlicher in \(F\) entspricht, ist nicht möglich; er wird durch den Satz M ausgeschlossen.

Nach Satz K ist im \emph{ersten} Falle
\[F \simeq G.\]
Nach Satz L giebt es im \emph{zweiten} Falle einen bestimmten Abschnitt \(B_1\) von \(B\)\Sic{c177}, so dass
\[B_1 \simeq F,\]
und im \emph{dritten} Falle einen bestimmten Abschnitt \(A_1\) von \(F\), so dass
\[A_1 \simeq G.\]

Es kann aber nicht gleichzeitig \(F \simeq G\) und \(F \simeq B_1\) sein, da alsdann auch \(G \simeq B_1\) wäre, gegen den Satz B, und aus demselben Grunde kann nicht gleichzeitig \(F \simeq G\) und \(G \simeq A_1\) sein.

Aber auch das Zusammenbestehen von \(F \simeq B_1\) und \(G \simeq A_1\) ist unmöglich; denn nach Satz A würde aus \(F \simeq B_1\) die Existenz eines Abschnitts \(B_1'\) von \(B_1\) folgen, so dass \(A_1 \simeq B_1'\). Es wäre daher auch \(G \simeq B_1'\) gegen den Satz B.~---

O. „\emph{Ist eine Theilmenge \(F'\) einer wohlgeordneten Menge \(F\) keinem Abschnitt von \(F\) ähnlich, so ist sie \(F\) selbst ähnlich.}“

\Sp{Beweis}. \(F'\) ist eine wohlgeordnete Menge nach Satz C, \Go{de-M49-s12}{§ 12}. Wäre \(F'\) weder einem Abschnitt von \(F\) noch \(F\) selbst ähnlich, so gäbe es nach Satz N einen Abschnitt \(F_1'\) von \(F'\), der \(F\) ähnlich wäre. \(F_1'\) ist aber eine Theilmenge desjenigen Abschnitts \(A\) von \(F\), der \NFolio{M49}{216}durch dasselbe Element bestimmt ist, wie der Abschnitt \(F_1'\) von \(F'\). Es müsste also die Menge \(F\) einer Theilmenge eines ihrer Abschnitte ähnlich sein, was dem Satz C widerspricht.

\Head{\SecMark{M49-s14}{§ 14. Die Ordnungszahlen wohlgeordneter Mengen}§ 14.}
\Head{Die Ordnungszahlen wohlgeordneter Mengen.}
Nach \Go{de-M46-s7}{§ 7} hat jede einfach geordnete Menge \(M\) einen bestimmten \emph{Ordnungstypus} \(\bar{M}\); es ist dies der Allgemeinbegriff, welcher sich aus \(M\) ergiebt, wenn unter Festhaltung der Rangordnung ihrer Elemente von der Beschaffenheit der letzteren abstrahirt wird, so dass aus ihnen lauter Einsen werden, die in einem bestimmten Rangverhältniss zu einander stehen. \emph{Allen einander ähnlichen Mengen, und nur solchen, kommt ein und derselbe Ordnungstypus zu.}

Den Ordnungstypus einer wohlgeordneten Menge \(F\) nennen wir die ihr zukommende ‚\emph{Ordnungszahl}‘.

Sind \(\alpha\) und \(\beta\) zwei beliebige \emph{Ordnungszahlen}, so können sie ein \emph{dreifaches} Verhalten zu einander haben. Sind nämlich \(F\) und \(G\) zwei wohlgeordnete Mengen derart, dass
\[\bar{F} = \alpha, \quad \bar{G} = \beta,\]
so sind nach dem Satze N, \Go{de-M49-s13}{§ 13} \emph{drei} sich gegenseitig ausschliessende Fälle möglich:

1)
\[F \simeq G.\]

2) Es giebt einen bestimmten Abschnitt \(B_1\) von \(G\), so dass
\[F \simeq B_1.\]

3) Es giebt einen bestimmten Abschnitt \(A_1\) von \(F\), so dass
\[G \simeq A_1.\]

Wie man leicht sieht, bleibt jeder dieser drei Fälle bestehen, wenn \(F\) und \(G\) durch ihnen ähnliche Mengen \(F'\) und \(G'\) ersetzt werden; demnach haben wir es auch mit drei sich gegenseitig ausschliessenden Beziehungen der Typen \(\alpha\) und \(\beta\) zu einander zu thun.

\emph{Im \Sp{ersten} Falle ist \(\alpha = \beta\); im zweiten sagen wir, dass \(\alpha < \beta\), im \Sp{dritten}, dass \(\alpha > \beta\).}

Wir haben also den Satz:

A. „\emph{Sind \(\alpha\) und \(\beta\) zwei beliebige Ordnungszahlen, so ist entweder \(\alpha = \beta\), oder \(\alpha < \beta\), oder \(\alpha > \beta\).}“

Aus der Erklärung des Kleiner- und Grösserseins folgt leicht:

B. „\emph{Hat man drei Ordnungszahlen \(\alpha, \beta, \gamma\) und ist \(\alpha < \beta\), \(\beta < \gamma\), so ist auch \(\alpha < \gamma\).}“

Die Ordnungszahlen bilden also in ihrer \emph{Grössenordnung} eine einfach geordnete Menge; später wird sich zeigen, dass es eine \emph{wohlgeordnete} Menge ist.~---

\NFolio{M49}{217}Die in \Go{de-M46-s8}{§ 8} definirten Operationen der \emph{Addition} und \emph{Multiplication} von Ordnungstypen beliebiger einfach geordneter Mengen sind natürlich auch auf die Ordnungszahlen anwendbar.

Ist \(\alpha = \bar{F}\), \(\beta = \bar{G}\), wo \(F\) und \(G\) zwei wohlgeordnete Mengen sind, so ist
\[\alpha + \beta = \overline{(F, G)}. \tag{1}\]

Die Vereinigungsmenge \((F, G)\) ist offenbar auch eine wohlgeordnete Menge; wir haben also den Satz:

C. „\emph{Die Summe zweier Ordnungszahlen ist ebenfalls eine Ordnungszahl.}“

In der Summe \(\alpha + \beta\) heisst \(\alpha\) der ‚\emph{Augendus}‘, \(\beta\) der ‚\emph{Addendus}‘.

Da \(F\) ein \emph{Abschnitt} von \((F, G)\), so hat man stets:
\[\alpha < \alpha + \beta. \tag{2}\]
Hingegen ist \(G\) nicht ein \emph{Abschnitt}, sondern ein \emph{Rest} von \((F, G)\), kann daher, wie wir in \Go{de-M49-s13}{§ 13} sahen, der Menge \((F, G)\) ähnlich sein; trifft dies nicht ein, so ist \(G\) nach Satz O, \Go{de-M49-s13}{§ 13} einem Abschnitt von \((F, G)\) ähnlich. Es ist also
\[\beta \leqq \alpha + \beta. \tag{3}\]

Sonach haben wir:

D. „\emph{Die Summe zweier Ordnungszahlen ist stets grösser als der Augendus, dagegen grösser oder gleich dem Addendus. Hat man \(\alpha + \beta = \alpha + \gamma\), so folgt hieraus immer, dass \(\beta = \gamma\).}“

\emph{Im Allgemeinen sind \(\alpha + \beta\) und \(\beta + \alpha\) nicht gleich.} Dagegen hat man, wenn \(\gamma\) eine dritte Ordnungszahl ist
\[(\alpha + \beta) + \gamma = \alpha + (\beta + \gamma). \tag{4}\]
D. h.

E. „\emph{Bei der Addition von Ordnungszahlen ist das associative Gesetz gültig.}“

Substituirt man in der Menge \(G\) vom Typus \(\beta\) für \emph{jedes} Element \(g\) je eine Menge \(F_g\) vom Typus \(\alpha\), so erhält man nach Satz E, \Go{de-M49-s12}{§ 12} eine \emph{wohlgeordnete} Menge \(H\), deren Typus durch die Typen \(\alpha\) und \(\beta\) völlig bestimmt und das \emph{Product} \(\alpha . \beta\) genannt wird:
\[\bar{F}_g = \alpha, \tag{5}\]
\[\alpha . \beta = \bar{H}. \tag{6}\]

F. „\emph{Das Product zweier Ordnungszahlen ist ebenfalls eine Ordnungszahl.}“

In dem Product \(\alpha . \beta\) heisst \(\alpha\) der ‚\emph{Multiplicandus}‘, \(\beta\) der ‚\emph{Multiplicator}‘.

\emph{Im Allgemeinen sind \(\alpha . \beta\) und \(\beta . \alpha\) nicht gleich.} Man hat aber (\Go{de-M46-s8}{§ 8})
\[(\alpha . \beta) . \gamma = \alpha . (\beta . \gamma). \tag{7}\]
D. h.

\NFolio{M49}{218}G. „\emph{Bei der Multiplication von Ordnungszahlen gilt das associative Gesetz.}“

Das \emph{distributive} Gesetz hat im Allgemeinen (\Go{de-M46-s8}{§ 8}) nur in folgender Form hier Gültigkeit
\[\alpha . (\beta + \gamma) = \alpha . \beta + \alpha . \gamma. \tag{8}\]

In Bezug auf die Grösse des Products gilt, wie man leicht sieht, der Satz:

H. „\emph{Ist der Multiplicator grösser als \(1\), so ist das Product zweier Ordnungszahlen stets grösser als der Multiplicandus, dagegen grösser oder gleich dem Multiplicator. Hat man \(\alpha\beta = \alpha\gamma\), so folgt hieraus immer, dass \(\beta = \gamma\).}“

Andrerseits ist offenbar:
\[\alpha . 1 = 1 . \alpha = \alpha. \tag{9}\]
Es kommt hier noch die Operation der \emph{Subtraction} hinzu. Sind \(\alpha\) und \(\beta\) zwei Ordnungszahlen und \(\alpha < \beta\), so existirt immer eine bestimmte Ordnungszahl, die wir \(\beta - \alpha\) nennen, welche der Gleichung genügt
\[\alpha + (\beta - \alpha) = \beta. \tag{10}\]
Denn ist \(\bar{G} = \beta\), so hat \(G\) einen Abschnitt \(B\), so dass \(\bar{B} = \alpha\); den zugehörigen Rest nennen wir \(S\) und haben
\[\begin{gathered} G = (B, S), \\ \beta = \alpha + \bar{S}, \end{gathered}\]
also
\[\beta - \alpha = \bar{S}. \tag{11}\]

Die Bestimmtheit von \(\beta - \alpha\) erhellt daraus, dass der Abschnitt \(B\) von \(G\) ein völlig bestimmter (Satz D, \Go{de-M49-s13}{§ 13}), daher auch \(S\) eindeutig gegeben ist. --- Wir heben folgende, aus (4), (8) und (10) fliessende Formeln hervor:
\[(\gamma + \beta) - (\gamma + \alpha) = \beta - \alpha, \tag{12}\]
\[\gamma(\beta - \alpha) = \gamma\beta - \gamma\alpha. \tag{13}\]

Von Bedeutung ist es, dass die Ordnungszahlen stets auch in unendlicher Anzahl sich summiren lassen, so dass ihre Summe eine bestimmte, von der Reihenfolge ihrer Summanden abhängige Ordnungszahl ist.

Ist etwa
\[\beta_1, \beta_2, \ldots \beta_\nu, \ldots\]
eine beliebige einfach unendliche Reihe von Ordnungszahlen und hat man
\[\beta_\nu = \bar{G}_\nu, \tag{14}\] \NFolio{M49}{219}so ist (Satz E, \Go{de-M49-s12}{§ 12}) auch
\[G = (G_1, G_2, \ldots G_\nu, \ldots) \tag{15}\]
eine wohlgeordnete Menge, deren Ordnungszahl \(\beta\) die Summe der \(\beta_\nu\) darstellt. Wir haben also
\[\beta_1 + \beta_2 + \cdots + \beta_\nu + \cdots = \bar{G} = \beta \tag{16}\]
und man hat, wie aus der Definition des Productes leicht hervorgeht, stets
\[\gamma \cdot (\beta_1 + \beta_2 + \cdots + \beta_\nu + \cdots) = \gamma \cdot \beta_1 + \gamma \cdot \beta_2 + \cdots + \gamma \cdot \beta_\nu + \cdots. \tag{17}\]
Setzen wir
\[\alpha_\nu = \beta_1 + \beta_2 + \cdots + \beta_\nu, \tag{18}\]
so ist
\[\alpha_\nu = \overline{(G_1, G_2, \ldots G_\nu)}. \tag{19}\]
Es ist
\[\alpha_{\nu+1} > \alpha_\nu, \tag{20}\]
und wir können nach (10) die Zahlen \(\beta_\nu\) durch die Zahlen \(\alpha_\nu\) wie folgt ausdrücken:
\[\beta_1 = \alpha_1; \quad \beta_{\nu+1} = \alpha_{\nu+1} - \alpha_\nu. \tag{21}\]
Die Reihe
\[\alpha_1, \alpha_2, \ldots \alpha_\nu, \ldots\]
stellt daher eine \emph{beliebige} unendliche Reihe von Ordnungszahlen dar, welche \emph{die Bedingung} (20) erfüllen; wir nennen sie eine ‚\emph{Fundamentalreihe}‘ von Ordnungszahlen (\Go{de-M46-s10}{§ 10}); zwischen ihr und \(\beta\) besteht eine Beziehung, die sich folgendermassen aussprechen lässt:

1) \(\beta\) ist \(> \alpha_\nu\) für jedes \(\nu\), weil die Menge \((G_1, G_2, \ldots G_\nu)\), deren Ordnungszahl \(\alpha_\nu\) ist, ein \emph{Abschnitt} der Menge \(G\) ist, welche die Ordnungszahl \(\beta\) hat.

2) Ist \(\beta'\) \emph{irgend eine} Ordnungszahl \(< \beta\), so ist von einem gewissen \(\nu\) an stets
\[\alpha_\nu > \beta'.\]
Denn da \(\beta' < \beta\), so giebt es einen Abschnitt \(B'\) der Menge \(G\) vom Typus \(\beta'\). Das diesen Abschnitt bestimmende Element von \(G\) muss einer von den Theilmengen \(G_\nu\), wir wollen sie \(G_{\nu_0}\) nennen, angehören. Dann ist aber \(B'\) auch Abschnitt von \((G_1, G_2, \ldots G_{\nu_0})\) und folglich \(\beta' < \alpha_{\nu_0}\), daher
\[\alpha_\nu > \beta'\]
für \(\nu \geqq \nu_0\).

\emph{Somit ist \(\beta\) die auf alle \(\alpha_\nu\) der Grösse nach nächstfolgende Ordnungszahl}; wir wollen sie daher die ‚\emph{Grenze}‘ der \(\alpha_\nu\) für wachsende \(\nu\) nennen und mit \(\Lim_{\nu} \alpha_\nu\) bezeichnen, so dass nach (16) und (21):
\[\Lim_{\nu} \alpha_\nu = \alpha_1 + (\alpha_2 - \alpha_1) + \cdots + (\alpha_{\nu+1} - \alpha_\nu) + \cdots. \tag{22}\]

\NFolio{M49}{220}Wir können das Vorangehende in folgendem Satze aussprechen:

I. „\emph{Zu jeder Fundamentalreihe \(\{\alpha_\nu\}\) von Ordnungszahlen gehört eine Ordnungszahl \(\Lim_{\nu} \alpha_\nu\), welche auf alle \(\alpha_\nu\) der Grösse nach zunächst folgt; sie wird dargestellt in der Formel} (22).“

Wird unter \(\gamma\) irgend eine constante Ordnungszahl verstanden, so beweist man leicht mit Hülfe der Formeln (12), (13), (17) die in folgenden Formeln enthaltenen Sätze:
\[\Lim_{\nu} (\gamma + \alpha_\nu) = \gamma + \Lim_{\nu} \alpha_\nu, \tag{23}\]
\[\Lim_{\nu} \gamma \cdot \alpha_\nu = \gamma \cdot \Lim_{\nu} \alpha_\nu. \tag{24}\]

\ShortRule
Wir haben in \Go{de-M46-s7}{§ 7} bereits erwähnt, dass alle einfach geordneten Mengen von gegebener \emph{endlicher} Cardinalzahl \(\nu\) einen und denselben Ordnungstypus haben. Dies lässt sich hier wie folgt beweisen. Jede einfach geordnete Menge von \emph{endlicher} Cardinalzahl ist eine \emph{wohlgeordnete} Menge; denn sie muss, ebenso wie jede ihrer Theilmengen ein niederstes Element haben, was sie nach Satz B, \Go{de-M49-s12}{§ 12} als eine wohlgeordnete Menge kennzeichnet.

Die Typen endlicher einfach geordneter Mengen sind daher nichts Anderes als \emph{endliche Ordnungszahlen.} Zwei verschiedenen Ordnungszahlen \(\alpha\) und \(\beta\) kann aber nicht eine und dieselbe \emph{endliche} Cardinalzahl \(\nu\) zukommen. Ist nämlich etwa \(\alpha < \beta\) und \(\bar{G} = \beta\), so existirt, wie wir wissen, ein Abschnitt \(B\) von \(G\), so dass \(\bar{B} = \alpha\).

Es würde also der Menge \(G\) und ihrer Theilmenge \(B\) dieselbe endliche Cardinalzahl \(\nu\) eignen. Dies ist nach Satz C, \Go{de-M46-s6}{§ 6} unmöglich.

Die \emph{endlichen Ordnungszahlen} stimmen daher in ihren Eigenschaften mit den \emph{endlichen Cardinalzahlen} überein.

Ganz anders verhält es sich mit den \emph{transfiniten Ordnungszahlen}; zu einer und derselben transfiniten Cardinalzahl \(\mathfrak{a}\) giebt es eine \emph{unendliche} Anzahl von Ordnungszahlen, die ein einheitliches zusammenhängendes System bilden, welches wir die ‚Zahlenclasse \(Z(\mathfrak{a})\)‘ nennen. Sie ist ein Theil der \emph{Typenclasse} \([\mathfrak{a}]\) (\Go{de-M46-s7}{§ 7}).

Den nächsten Gegenstand unserer Betrachtung bildet die Zahlenclasse \(Z(\aleph_0)\), welche wir die \emph{zweite Zahlenclasse} nennen wollen.

In diesem Zusammenhange verstehen wir nämlich unter der \emph{ersten Zahlenclasse} die Gesammtheit \(\{\nu\}\) aller \emph{endlichen} Ordnungszahlen.~---

\NFolio{M49}{221}\Head{\SecMark{M49-s15}{§ 15. Die Zahlen der zweiten Zahlenclasse Z(ℵ₀)}§ 15.}
\Head{Die Zahlen der zweiten Zahlenclasse \(Z(\aleph_0)\).}
\emph{Die zweite Zahlenclasse \(Z(\aleph_0)\) ist die Gesammtheit \(\{\alpha\}\) aller Ordnungstypen \(\alpha\) wohlgeordneter Mengen von der Cardinalzahl \(\aleph_0\)} (\Go{de-M46-s6}{§ 6}).

A. „\emph{Die zweite Zahlenclasse hat eine kleinste Zahl \(\omega = \Lim_{\nu} \nu\).}“

\Sp{Beweis}. Unter \(\omega\) verstehen wir den Typus der wohlgeordneten Menge
\[F_0 = (f_1, f_2, \ldots f_\nu, \ldots) \tag{1}\]
wo \(\nu\) alle endlichen Ordnungszahlen durchläuft und
\[f_\nu \prec f_{\nu+1}. \tag{2}\]

Es ist also (\Go{de-M46-s7}{§ 7})
\[\omega = \bar{F}_0 \tag{3}\]
und (\Go{de-M46-s6}{§ 6})
\[\bar{\omega} = \aleph_0. \tag{4}\]
\(\omega\) ist daher eine Zahl der zweiten Zahlenclasse und zwar die \emph{kleinste.} Denn ist \(\gamma\) irgend eine Ordnungszahl \(< \omega\), so muss sie (\Go{de-M49-s14}{§ 14}) Typus eines \emph{Abschnitts} von \(F_0\) sein. \(F_0\) hat aber nur Abschnitte
\[A = (f_1, f_2, \ldots f_\nu)\]
mit \emph{endlicher} Ordnungszahl \(\nu\). Es ist daher \(\gamma = \nu\).

Es giebt also keine \emph{transfiniten} Ordnungszahlen, welche kleiner wären als \(\omega\), die daher die kleinste von ihnen ist. Nach der in \Go{de-M49-s14}{§ 14} gegebenen Erklärung von \(\Lim_{\nu} \alpha_\nu\) ist offenbar \(\omega = \Lim_{\nu} \nu\).

B. „\emph{Ist \(\alpha\) irgend eine Zahl der zweiten Zahlenclasse, so folgt auf sie als nächstgrössere Zahl derselben Zahlenclasse die Zahl \(\alpha + 1\).}“

\Sp{Beweis}. Sei \(F\) eine wohlgeordnete Menge vom Typus \(\alpha\) und von der Cardinalzahl \(\aleph_0\):
\[\bar{F} = \alpha, \tag{5}\]
\[\bar{\alpha} = \aleph_0. \tag{6}\]
Wir haben, wenn unter \(g\) ein neu hinzutretendes Element verstanden wird,
\[\alpha + 1 = \overline{(F, g)}. \tag{7}\]
Da \(F\) ein Abschnitt von \((F, g)\) ist, so haben wir
\[\alpha + 1 > \alpha. \tag{8}\]
Es ist
\[\overline{\alpha + 1} = \bar{\alpha} + 1 = \aleph_0 + 1 = \aleph_0 \quad (\text{§ 6}).\]

Die Zahl \(\alpha + 1\) gehört also zur zweiten Zahlenclasse. Zwischen \(\alpha\) und \(\alpha + 1\) giebt es aber keine Ordnungszahlen; denn jede Zahl \(\gamma\), \NFolio{M49}{222}die \(< \alpha + 1\), entspricht als Typus einem Abschnitte von \((F, g)\); ein solcher kann nur entweder \(F\) oder ein Abschnitt von \(F\) sein. \(\gamma\) ist also entweder \(=\) oder \(< \alpha\).~---

C. „\emph{Ist \(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots \alpha_\nu,\penalty300  \ldots\) irgend eine Fundamentalreihe von Zahlen der ersten oder zweiten Zahlenclasse, so gehört auch die auf sie der Grösse nach zunächst folgende Zahl \(\Lim_{\nu} \alpha_\nu\)} (\Go{de-M49-s14}{§ 14}) \emph{der zweiten Zahlenclasse an.}“

\Sp{Beweis}. Nach \Go{de-M49-s14}{§ 14} ergiebt sich aus der Fundamentalreihe \(\{\alpha_\nu\}\) die Zahl \(\Lim_{\nu} \alpha_\nu\), indem man eine andere Reihe \(\beta_1,\penalty300  \beta_2,\penalty300  \ldots \beta_\nu,\penalty300  \ldots\) herstellt, so dass
\[\beta_1 = \alpha_1, \beta_2 = \alpha_2 - \alpha_1, \ldots \beta_{\nu+1} = \alpha_{\nu+1} - \alpha_\nu, \ldots\]
Sind dann \(G_1,\penalty300  G_2,\penalty300  \ldots G_\nu,\penalty300  \ldots\) wohlgeordnete Mengen derart, dass
\[\bar{G}_\nu = \beta_\nu,\]
so ist auch
\[G = (G_1, G_2, \ldots G_\nu, \ldots)\]
eine wohlgeordnete Menge und
\[\Lim_{\nu} \alpha_\nu = \bar{G}.\]
Es handelt sich daher nur um den Nachweis, dass
\[\bar{\bar{G}} = \aleph_0.\]

Da aber die Zahlen \(\beta_1,\penalty300  \beta_2,\penalty300  \ldots \beta_\nu,\penalty300  \ldots\) der ersten oder zweiten Zahlenclasse angehören, so ist
\[\bar{\bar{G}}_\nu \leqq \aleph_0,\]
daher
\[\bar{\bar{G}} \leqq \aleph_0 \cdot \aleph_0 = \aleph_0\]
\(G\) ist aber jedenfalls eine transfinite Menge, also ist der Fall \(\bar{\bar{G}} < \aleph_0\) ausgeschlossen.~---

\ShortRule
Zwei \emph{Fundamentalreihen} \(\{\alpha_\nu\}\) und \(\{\alpha_\nu'\}\) von Zahlen der ersten oder zweiten Zahlenclasse nennen wir (\Go{de-M46-s10}{§ 10}) ‚\emph{zusammengehörig}‘, in Zeichen
\[\{\alpha_\nu\} \parallel \{\alpha_\nu'\}, \tag{9}\]
wenn zu \emph{jedem} \(\nu\) endliche Zahlen \(\lambda_0\), \(\mu_0\) vorhanden sind, so dass
\[\alpha_\lambda' > \alpha_\nu, \quad \lambda \geqq \lambda_0, \tag{10}\]
und
\[\alpha_\mu > \alpha_\nu', \quad \mu \geqq \mu_0. \tag{11}\]

\ShortRule
\NFolio{M49}{223}D. „\emph{Die zu zwei Fundamentalreihen \(\{\alpha_\nu\}\), \(\{\alpha_\nu'\}\) gehörigen Grenzzahlen \(\Lim_{\nu} \alpha_\nu\) und \(\Lim_{\nu} \alpha_\nu'\) sind dann und nur dann gleich, wenn \(\{\alpha_\nu\} \parallel \{\alpha_\nu'\}\).}“

\Sp{Beweis}. Der Kürze halber setzen wir \(\Lim_{\nu} \alpha_\nu = \beta\), \(\Lim_{\nu} \alpha_\nu' = \gamma\).

Nehmen wir zuerst an, es sei \(\{\alpha_\nu\} \parallel \{\alpha_\nu'\}\) so behaupten wir, dass \(\beta = \gamma\). Wäre nämlich \(\beta\) nicht gleich \(\gamma\), so müsste eine von diesen beiden Zahlen die kleinere sein, etwa \(\beta < \gamma\). Von einem gewissen \(\nu\) an wäre \(\alpha_\nu' > \beta\) (\Go{de-M49-s14}{§ 14}), daher auch wegen (11) von einem gewissen \(\mu\) an \(\alpha_\mu > \beta\). Dies ist aber unmöglich, weil \(\beta = \Lim_{\nu} \alpha_\nu\), also für alle \(\mu\) \(\alpha_\mu < \beta\).

Wird umgekehrt vorausgesetzt, dass \(\beta = \gamma\), so muss, weil \(\alpha_\nu < \gamma\), von einem gewissen \(\lambda\) an \(\alpha_\lambda' > \alpha_\nu\), und weil \(\alpha_\nu' < \beta\), von einem gewissen \(\mu\) an \(\alpha_\mu > \alpha_\nu'\) sein; d. h. es ist \(\{\alpha_\nu\} \parallel \{\alpha_\nu'\}\).

E. „\emph{Ist \(\alpha\) irgend eine Zahl der zweiten Zahlenclasse, \(\nu_0\) eine beliebige endliche Ordnungszahl, so ist \(\nu_0 + \alpha = \alpha\) und daher auch \(\alpha - \nu_0 = \alpha\).}“

\Sp{Beweis}. Wir überzeugen uns zuerst von der Richtigkeit des Satzes wenn \(\alpha = \omega\). Es ist
\[\begin{gathered} \omega = \overline{(f_1, f_2 \ldots f_\nu, \ldots)}, \\ \nu_0 = \overline{(g_1, g_2, \ldots g_{\nu_0})}, \end{gathered}\text{\Sic{c179}}\]
daher
\[\nu_0 + \omega = \overline{(g_1, g_2, \ldots g_{\nu_0}, f_1, f_2, \ldots f_\nu \ldots)} = \omega.\text{\Sic{c178}}\]
Ist aber \(\alpha > \omega\), so haben wir
\[\begin{gathered} \alpha = \omega + (\alpha - \omega), \\ \nu_0 + \alpha = (\nu_0 + \omega) + (\alpha - \omega) = \omega + (\alpha - \omega) = \alpha. \end{gathered}\]

F. „\emph{Ist \(\nu_0\) irgend eine endliche Ordnungszahl, so ist \(\nu_0 \cdot \omega = \omega\).}“

\Sp{Beweis}. Um eine Menge vom Typus \(\nu_0 \cdot \omega\) zu erhalten, hat man für die einzelnen Elemente \(f_\nu\) der Menge \((f_1, f_2, \ldots f_\nu. \ldots)\)\Sic{c180} Mengen \((g_{\nu,1},\penalty300  g_{\nu,2},\penalty300  \ldots g_{\nu,\nu_0})\) vom Typus \(\nu_0\) zu substituiren. Man erhält die Menge
\[(g_{1,1}, g_{1,2}, \ldots g_{1,\nu_0}, g_{2,1}, \ldots g_{2,\nu_0}, \ldots g_{\nu,1}, g_{\nu,2}, \ldots g_{\nu,\nu_0}, \ldots),\]
welche der Menge \(\{f_\nu\}\) offenbar ähnlich ist; daher ist
\[\nu_0\omega = \omega.\]
Kürzer ergiebt sich dasselbe wie folgt: nach (24) \Go{de-M49-s14}{§ 14} ist, da \(\omega = \Lim_{\nu} \nu\),
\[\nu_0\omega = \Lim_{\nu} \nu_0\nu.\]
Andrerseits ist
\[\{\nu_0\nu\} \parallel \{\nu\},\]
mithin
\[\Lim_{\nu} \nu_0\nu = \Lim_{\nu} \nu = \omega,\]
also
\[\nu_0\omega = \omega.\]

\NFolio{M49}{224}G. „\emph{Man hat immer}
\[(\alpha + \nu_0)\omega = \alpha\omega,\]
\emph{unter \(\alpha\) eine Zahl der zweiten, unter \(\nu_0\) eine solche der ersten Zahlenclasse verstanden.}“

\Sp{Beweis}. Wir haben
\[\Lim_{\nu} \nu = \omega.\]

Nach (24) \Go{de-M49-s14}{§ 14} ist daher
\[(\alpha + \nu_0)\omega = \Lim_{\nu} (\alpha + \nu_0)\nu.\]
Es ist aber
\[\begin{aligned} (\alpha + \nu_0)\nu &= \overset{1}{\overset{\smile}{(\alpha + \nu_0)}} + \overset{2}{\overset{\smile}{(\alpha + \nu_0)}} + \cdots + \overset{\nu}{\overset{\smile}{(\alpha + \nu_0)}} \\ &= \alpha + \overset{1}{\overset{\smile}{(\nu_0 + \alpha)}} + \overset{2}{\overset{\smile}{(\nu_0 + \alpha)}} \cdots \overset{\nu - 1}{\overset{\smile}{(\nu_0 + \alpha)}} + \nu_0 \\ &= \overset{1}{\overset{\smile}{\alpha}} + \overset{2}{\overset{\smile}{\alpha}} + \cdots + \overset{\nu}{\overset{\smile}{\alpha}} + \nu_0 \\ &= \alpha\nu + \nu_0. \end{aligned}\text{\Sic{c181}\Sic{c182}}\]
Man hat nun, wie leicht zu sehen,
\[\{\alpha\nu + \nu_0\} \parallel \{\alpha\nu\},\]
und folglich
\[\Lim_{\nu} (\alpha + \nu_0)\nu = \Lim_{\nu} (\alpha\nu + \nu_0) = \Lim_{\nu} \alpha\nu = \alpha\omega.\]

H. „\emph{Ist \(\alpha\) irgend eine Zahl der zweiten Zahlenclasse, so bildet die Gesammtheit \(\{\alpha'\}\) aller Zahlen \(\alpha'\) der ersten und zweiten Zahlenclasse, welche kleiner sind als \(\alpha\), in ihrer Grössenordnung eine wohlgeordnete Menge vom Typus \(\alpha\).}“

\Sp{Beweis}. Sei \(F\) eine wohlgeordnete Menge derart, dass \(\bar{F} = \alpha\); \(f_1\) sei das niederste Element von \(F\). Ist \(\alpha'\) eine beliebige Ordnungszahl \(< \alpha\), so giebt es (\Go{de-M49-s14}{§ 14}) einen bestimmten Abschnitt \(A'\) von \(F\), so dass
\[\bar{A}' = \alpha',\]
und umgekehrt bestimmt jeder Abschnitt \(A'\) durch seinen Typus \(\bar{A}' = \alpha'\) eine Zahl \(\alpha' < \alpha\) der ersten oder zweiten Zahlenclasse; denn, da \(\bar{\bar{F}} = \aleph_0\), so kann \(\bar{\bar{A}}'\) nur eine endliche Cardinalzahl oder \(\aleph_0\) sein.

Der Abschnitt \(A'\) wird durch ein Element \(f' \succ f_1\) von \(F\) bestimmt und umgekehrt bestimmt jedes Element \(f' \succ f_1\) von \(F\) einen Abschnitt \(A'\) von \(F\). Sind \(f'\) und \(f''\) zwei Elemente \(\succ f_1\) von \(F\), \(A'\) und \(A''\) die durch sie bestimmten Abschnitte von \(F\), \(\alpha'\) und \(\alpha''\) deren Ordnungstypen, und ist etwa \(f' \prec f''\), so ist (\Go{de-M49-s13}{§ 13}) \(A' < A''\) und daher \(\alpha' < \alpha''\).

\NFolio{M49}{225}Setzen wir daher \(F = (f_1, F')\), so wird, wenn man dem Element \(f'\) von \(F'\) das Element \(\alpha'\) von \(\{\alpha'\}\) zuordnet, eine Abbildung dieser beiden Mengen gewonnen. Es ist somit
\[\overline{\{\alpha'\}} = \overline{F'}.\]
Nun ist aber \(\bar{F}' = \alpha - 1\) und nach Satz E \(\alpha - 1 = \alpha\), daher
\[\overline{\{\alpha'\}} = \alpha.\]
Da \(\bar{\alpha} = \aleph_0\), so ist auch \(\overline{\overline{\{\alpha'\}}} = \aleph_0\); es gilt daher:

I. „\emph{Die Menge \(\{\alpha'\}\) aller Zahlen \(\alpha'\) der ersten und zweiten Zahlenclasse, welche kleiner sind als eine Zahl \(\alpha\) der zweiten Zahlenclasse, hat die Cardinalzahl \(\aleph_0\).}“

K. „\emph{Jede Zahl \(\alpha\) der zweiten Zahlenclasse ist entweder derart, dass sie aus einer nächst kleineren \(\alpha_{-1}\) durch Hinzufügung der \(1\) hervorgeht:}
\[\alpha = \alpha_{-1} + 1,\]
\emph{oder es lässt sich eine Fundamentalreihe \(\{\alpha_\nu\}\) von Zahlen der ersten oder zweiten Zahlenclasse angeben, so dass}
\[\alpha = \Lim_{\nu} \alpha_\nu.\text{“}\]

\Sp{Beweis}. Sei \(\alpha = \bar{F}\). Hat \(F\) ein dem Range nach höchstes Element \(g\), so ist \(F = (A, g)\), wo \(A\) der durch \(g\) bestimmte Abschnitt von \(F\) ist. Wir haben dann den ersten Fall, nämlich
\[\alpha = \bar{A} + 1 = \alpha_{-1} + 1.\]
Es existirt also eine \emph{nächst kleinere} Zahl, die eben \(\alpha_{-1}\) genannt wird.

Besitzt aber \(F\) kein höchstes Element, so fassen wir den Inbegriff \(\{\alpha'\}\) aller Zahlen der ersten und zweiten Zahlenclasse ins Auge, welche kleiner als \(\alpha\) sind. Nach Satz H ist die Menge \(\{\alpha'\}\) in ihrer Grössenordnung ähnlich der Menge \(F\); unter den \emph{Zahlen \(\alpha'\)} ist daher keine die grösste. Nach Satz I lässt sich die Menge \(\{\alpha'\}\) in die Form \(\{\alpha_\nu'\}\) einer einfach unendlichen Reihe bringen. Gehen wir von \(\alpha_1'\) aus, so werden im Allgemeinen in dieser von der Grössenordnung abweichenden Rangordnung die nächstfolgenden \(\alpha_2', \alpha_3' \ldots\) kleiner sein als \(\alpha_1'\); jedenfalls aber kommen im weiteren Verlaufe Glieder vor, die \(> \alpha_1'\); denn \(\alpha_1'\) kann nicht grösser sein als alle anderen Glieder, weil unter den Zahlen \(\{\alpha_\nu'\}\) keine grösste vorhanden ist. Die mit dem kleinsten Index versehene Zahl \(\alpha_\nu'\), welche grösser ist als \(\alpha_1'\), sei \(\alpha_{\varrho_2}'\). Ebenso sei \(\alpha_{\varrho_3}'\) die mit dem kleinsten Index versehene Zahl der Reihe \(\{\alpha_\nu'\}\), welche grösser ist als \(\alpha_{\varrho_2}'\). Indem wir so fortfahren, erhalten wir eine unendliche Reihe wachsender Zahlen, eine Fundamentalreihe:
\[\alpha_1', \alpha_{\varrho_2}', \alpha_{\varrho_3}', \ldots \alpha_{\varrho_\nu}', \ldots.\] \NFolio{M49}{226}Es ist
\[\begin{gathered} 1 < \varrho_2 < \varrho_3 < \cdots < \varrho_\nu < \varrho_{\nu+1}, \cdots, \\ \alpha_1' < \alpha_{\varrho_2}' < \alpha_{\varrho_3}' < \cdots < \alpha_{\varrho_\nu}' < \alpha_{\varrho_{\nu+1}}', \cdots, \\ \alpha_\mu' < \alpha_{\varrho_\nu}' \text{ stets wenn } \mu < \varrho_\nu, \end{gathered}\]
und da offenbar \(\nu \eqqless \varrho_\nu\), so haben wir immer
\[\alpha_\nu' \leqq \alpha_{\varrho_\nu}'.\]
Man sieht hieraus, dass jede Zahl \(\alpha_\nu'\), daher auch jede Zahl \(\alpha' < \alpha\) von Zahlen \(\alpha_{\varrho_\nu}'\) für hinreichend grosse Werthe von \(\nu\) übertroffen wird.

\(\alpha\) ist aber die auf alle Zahlen \(\alpha'\) der Grösse nach zunächst folgende Zahl, mithin auch die nächst grössere Zahl in Bezug auf alle \(\alpha_{\varrho_\nu}'\). Setzen wir daher \(\alpha_1' = \alpha_1\), \(\alpha_{\varrho_{\nu+1}} = \alpha_{\nu+1}\)\Sic{c183}, so ist
\[\alpha = \Lim_{\nu} \alpha_\nu.\]

\ShortRule
Aus den Sätzen B, C, \(\ldots\) K erhellt, dass die Zahlen der zweiten Zahlenclasse sich auf zwei Weisen aus kleineren Zahlen ergeben. Die einen, wir nennen sie \emph{Zahlen erster Art}, erhält man aus einer nächstkleineren \(\alpha_{-1}\) durch Hinzufügung der \(1\), nach der Formel
\[\alpha = \alpha_{-1} + 1;\]
die anderen, wir nennen sie \emph{Zahlen zweiter Art}, sind so beschaffen, dass es für sie \emph{eine nächstkleinere \(\alpha_{-1}\) gar nicht giebt}; diese gehen aber aus \emph{Fundamentalreihen} \(\{\alpha_\nu\}\) als deren \emph{Grenzzahlen} hervor, nach der Formel
\[\alpha = \Lim_{\nu} \alpha_\nu.\]
\(\alpha\) ist hier die auf sämmtliche Zahlen \(\alpha_\nu\) der Grösse nach \emph{nächstfolgende} Zahl.

Diese beiden Weisen des Hervorgehens grösserer Zahlen aus kleineren nennen wir das \emph{erste und das zweite Erzeugungsprincip} der Zahlen der zweiten Zahlenclasse.

\Head{\SecMark{M49-s16}{§ 16. Die Mächtigkeit der zweiten Zahlenclasse ist gleich der zweitgrössten transfiniten Cardinalzahl Alef-eins}§ 16.}
\Head{Die Mächtigkeit der zweiten Zahlenclasse ist gleich der zweitgrössten transfiniten Cardinalzahl Alef-eins.}
Bevor wir uns in den folgenden Paragraphen einer eingehenderen Betrachtung der Zahlen der zweiten Zahlenclasse und der sie beherrschenden Gesetzmässigkeit zuwenden, wollen wir die Frage nach der Cardinalzahl beantworten, welche der Menge \(Z(\aleph_0) = \{\alpha\}\) aller dieser Zahlen zukommt.

\NFolio{M49}{227}A. „\emph{Die Gesammtheit \(\{\alpha\}\) aller Zahlen \(\alpha\) der zweiten Zahlenclasse bildet in ihrer Grössenordnung eine wohlgeordnete Menge.}“

\Sp{Beweis}. Verstehen wir unter \(A_\alpha\) die Gesammtheit aller Zahlen der \emph{zweiten} Zahlenclasse, die kleiner sind als eine gegebene Zahl \(\alpha\), in ihrer Grössenordnung, so ist \(A_\alpha\) eine wohlgeordnete Menge vom Typus \(\alpha - \omega\). Dies geht aus Satz H, § 14\Sic{c184} hervor. Die dort mit \(\{\alpha'\}\) bezeichnete Menge aller Zahlen \(\alpha'\) der \emph{ersten} und \emph{zweiten} Zahlenclasse ist aus \(\{\nu\}\) und \(A_\alpha\) zusammengesetzt, so dass
\[\{\alpha'\} = (\{\nu\}, A_\alpha).\]
Daher ist
\[\overline{\{\alpha'\}} = \overline{\{\nu\}} + \overline{A_\alpha}\]
und da
\[\overline{\{\alpha'\}} = \alpha, \quad \overline{\{\nu\}} = \omega,\]
so ist
\[\overline{A_\alpha} = \alpha - \omega.\]

Sei \(J\) irgend eine Theilmenge von \(\{\alpha\}\) derart, dass es Zahlen in \(\{\alpha\}\) giebt, die grösser sind als alle Zahlen von \(J\). Sei etwa \(\alpha_0\) eine dieser Zahlen. Dann ist auch \(J\) eine Theilmenge von \(A_{\alpha_0+1}\) und zwar eine solche, dass mindestens die Zahl \(\alpha_0\) von \(A_{\alpha_0+1}\) grösser ist, als alle Zahlen von \(J\). Da \(A_{\alpha_0+1}\) eine wohlgeordnete Menge ist, so muss (\Go{de-M49-s12}{§ 12}) eine Zahl \(\alpha'\) von \(A_{\alpha_0+1}\), die daher auch eine Zahl von \(\{\alpha\}\) ist, auf alle Zahlen von \(J\) zunächst folgen. Es ist somit die Bedingung II, \Go{de-M49-s12}{§ 12} an \(\{\alpha\}\) erfüllt; die Bedingung I, \Go{de-M49-s12}{§ 12} ist auch erfüllt, weil \(\{\alpha\}\) die kleinste Zahl \(\omega\) hat.~---

Wendet man nun auf die wohlgeordnete Menge \(\{\alpha\}\) die Sätze A und \emph{C}, \Go{de-M49-s12}{§ 12} an, so erhält man die folgenden Sätze:

B. „\emph{Jeder Inbegriff von verschiedenen Zahlen der ersten und zweiten Zahlenclasse hat eine kleinste Zahl, ein Minimum.}“

C. „\emph{Jeder Inbegriff von verschiedenen, in ihrer Grössenordnung aufgefassten Zahlen der ersten und zweiten Zahlenclasse bildet eine wohlgeordnete Menge.}“

\ShortRule
Es soll nun zunächst gezeigt werden, dass die Mächtigkeit der zweiten Zahlenclasse von derjenigen der ersten, welche \(\aleph_0\) ist, verschieden ist.

D. „\emph{Die Mächtigkeit der Gesammtheit \(\{\alpha\}\) aller Zahlen \(\alpha\) der zweiten Zahlenclasse ist nicht gleich \(\aleph_0\).}“

\Sp{Beweis}. Wäre \(\overline{\overline{\{\alpha\}}} = \aleph_0\), so könnte man die Gesammtheit \(\{\alpha\}\) in die Form einer einfach unendlichen Reihe
\[\gamma_1, \gamma_2, \ldots, \gamma_\nu, \ldots\]
bringen, so dass \(\{\gamma_\nu\}\) die Gesammtheit \emph{aller} Zahlen der zweiten \NFolio{M49}{228}Zahlenclasse in einer von der Grössenordnung abweichenden Rangordnung darstellen würde, und es enthielte \(\{\gamma_\nu\}\) ebensowenig wie \(\{\alpha\}\) eine grösste Zahl.

Von \(\gamma_1\) ausgehend sei \(\gamma_{\varrho_2}\) das mit dem kleinsten Index versehene Glied jener Reihe \(> \gamma_1\), \(\gamma_{\varrho_3}\) das mit dem kleinsten Index versehene Glied \(> \gamma_{\varrho_2}\) u. s. w. Wir erhalten eine unendliche Reihe wachsender Zahlen
\[\gamma_1, \gamma_{\varrho_2}, \ldots \gamma_{\varrho_\nu}, \ldots,\]
so dass
\[\begin{gathered} 1 < \varrho_2 < \varrho_3 \cdots \varrho_\nu < \varrho_{\nu+1}, \cdots, \\ \gamma_1 < \gamma_{\varrho_2} < \gamma_{\varrho_3} \cdots \gamma_{\varrho_\nu} < \gamma_{\varrho_{\nu+1}}, \\ \gamma_\nu \leqq \gamma_{\varrho_\nu}. \end{gathered}\]
Nach Satz C, § 14\Sic{c185} würde es eine bestimmte Zahl \(\delta\) der zweiten Zahlenclasse geben, nämlich
\[\delta = \Lim_{\nu} \gamma_{\varrho_\nu},\]
welche grösser wäre, als alle \(\gamma_{\varrho_\nu}\); folglich wäre auch
\[\delta > \gamma_\nu\]
für jedes \(\nu\).

Nun enthält aber \(\{\gamma_\nu\}\) \emph{alle} Zahlen der zweiten Zahlenclasse, folglich auch die Zahl \(\delta\); es wäre also für ein bestimmtes \(\nu_0\)
\[\delta = \gamma_{\nu_0},\]
welche Gleichung mit der Relation \(\delta > \gamma_{\nu_0}\) unverträglich ist. Die Annahme \(\overline{\overline{\{\alpha\}}} = \aleph_0\) führt also zu einem Widerspruch.

E. „\emph{Ein beliebiger Inbegriff \(\{\beta\}\) von verschiedenen Zahlen \(\beta\) der zweiten Zahlenclasse hat, wenn er unendlich ist, entweder die Cardinalzahl \(\aleph_0\) oder die Cardinalzahl \(\overline{\overline{\{\alpha\}}}\) der zweiten Zahlenclasse.\Sic{c186}}

\Sp{Beweis}. Die Menge \(\{\beta\}\) in ihrer Grössenordnung ist als Theilmenge der wohlgeordneten Menge \(\{\alpha\}\) nach Satz O, \Go{de-M49-s13}{§ 13} entweder einem Abschnitte \(A_{\alpha_0}\) der letzteren (d. h. dem Inbegriffe aller Zahlen der zweiten Zahlenclasse, welche \(< \alpha_0\), in ihrer Grössenordnung) oder der Gesammtheit \(\{\alpha\}\) selbst ähnlich. Wie im Beweise von Satz A gezeigt wurde, ist \(\overline{A_{\alpha_0}} = \alpha_0 - \omega\).

Wir haben also entweder \(\overline{\{\beta\}} = \alpha_0 - \omega\) oder \(\overline{\{\beta\}} = \overline{\{\alpha\}}\), daher auch \(\overline{\overline{\{\beta\}}}\) entweder \(= \overline{\overline{\alpha_0 - \omega}}\)\Sic{c187} oder \(= \overline{\overline{\{\alpha\}}}\). Es ist aber \(\overline{\overline{\alpha_0 - \omega}}\)\Sic{c188} entweder eine endliche Cardinalzahl oder \(= \aleph_0\) (Satz I, \Go{de-M49-s15}{§ 15}). Der erste Fall ist hier ausgeschlossen, weil \(\{\beta\}\) als unendliche Menge vorausgesetzt ist. Somit ist die Cardinalzahl \(\overline{\overline{\{\beta\}}}\) entweder \(= \aleph_0\) oder \(= \overline{\overline{\{\alpha\}}}\).

F. „\emph{Die Mächtigkeit der zweiten Zahlenclasse \(\{\alpha\}\) ist die zweitgrösste transfinite Cardinalzahl Alef-eins.}“

\NFolio{M49}{229}\Sp{Beweis}. Es giebt keine Cardinalzahl \(\mathfrak{a}\), welche \(> \aleph_0\) und \(< \overline{\overline{\{\alpha\}}}\) wäre. Denn sonst müsste nach \Go{de-M46-s2}{§ 2} eine unendliche Theilmenge \(\{\beta\}\) von \(\{\alpha\}\) existiren, so dass \(\overline{\overline{\{\beta\}}} = \mathfrak{a}\).

Dem soeben bewiesenen Satze E zufolge hat aber die Theilmenge \(\{\beta\}\) entweder die Cardinalzahl \(\aleph_0\) oder die Cardinalzahl \(\overline{\overline{\{\alpha\}}}\). Es ist daher die Cardinalzahl \(\overline{\overline{\{\alpha\}}}\) nothwendig die auf \(\aleph_0\) der Grösse nach nächstfolgende Cardinalzahl, welche wir \(\aleph_1\) nennen.

In der zweiten Zahlenclasse \(Z(\aleph_0)\) besitzen wir daher den natürlichen \emph{Repräsentanten} für die zweitgrösste transfinite Cardinalzahl \emph{Alef-eins.}

\Head{\SecMark{M49-s17}{§ 17. Die Zahlen von der Form ωμν₀ + ωμ-1ν1 + …+ νμ}§ 17.}
\Head{Die Zahlen von der Form \(\omega^\mu\nu_0 + \omega^{\mu-1}\nu_1 + \cdots + \nu_\mu\).}
Es ist zweckmässig, sich zunächst mit denjenigen Zahlen von \(Z(\aleph_0)\) vertraut zu machen, welche ganze algebraische Functionen endlichen Grades von \(\omega\) sind. Jede derartige Zahl lässt sich, und dies nur auf eine Weise, in die Form bringen
\[\varphi = \omega^\mu\nu_0 + \omega^{\mu-1}\nu_1 + \cdots + \nu_\mu, \tag{1}\]
wo \(\mu\), \(\nu_0\) endlich und von Null verschieden sind, \(\nu_1, \nu_2, \ldots \nu_\mu\) aber auch Null sein können. Dies beruht darauf, dass
\[\omega^{\mu'}\nu' + \omega^\mu\nu = \omega^\mu\nu, \tag{2}\]
falls \(\mu' < \mu\) und \(\nu > 0\), \(\nu' > 0\).

Denn nach (8), \Go{de-M49-s14}{§ 14} ist
\[\omega^{\mu'}\nu' + \omega^\mu\nu = \omega^{\mu'}(\nu' + \omega^{\mu-\mu'}\nu),\]
und nach Satz E, \Go{de-M49-s15}{§ 15}
\[\nu' + \omega^{\mu-\mu'}\nu = \omega^{\mu-\mu'}\nu.\]
Es können daher in einem Aggregate von der Form
\[\cdots + \omega^{\mu'}\nu' + \omega^\mu\nu + \cdots\]
alle Glieder fortgelassen werden, denen nach rechts hin Glieder höheren Grades in \(\omega\) folgen. Dies Verfahren kann so lange fortgesetzt werden, bis die in (1) gegebene Form erreicht ist. Wir heben noch hervor, dass
\[\omega^\mu\nu + \omega^\mu\nu' = \omega^\mu(\nu + \nu'). \tag{3}\]
Vergleichen wir nun die Zahl \(\varphi\) mit einer Zahl \(\psi\) derselben Art
\[\psi = \omega^\lambda\varrho_0 + \omega^{\lambda-1}\varrho_1 + \cdots + \varrho_\lambda. \tag{4}\]
Sind \(\mu\) und \(\lambda\) verschieden und etwa \(\mu < \lambda\), so haben wir nach (2)
\[\varphi + \psi = \psi,\]
daher
\[\varphi < \psi.\]

\NFolio{M49}{230}Sind \(\mu = \lambda\), \(\nu_0\) und \(\varrho_0\) verschieden, und etwa \(\nu_0 < \varrho_0\), so ist nach (2)
\[\varphi + \left( \omega^\lambda(\varrho_0 - \nu_0) + \omega^{\lambda-1}\varrho_1 + \cdots + \varrho_\mu \right) = \psi,\]
daher auch
\[\varphi < \psi.\]
Ist endlich
\[\mu = \lambda, \quad \nu_0 = \varrho_0, \nu_1 = \varrho_1, \ldots \nu_{\sigma-1} = \varrho_{\sigma-1}, \quad \sigma \eqqless \mu,\]
dagegen \(\nu_\sigma\) von \(\varrho_\sigma\) verschieden und etwa \(\nu_\sigma < \varrho_\sigma\), so ist nach (2)
\[\varphi + \left( \omega^{\lambda-\sigma}(\varrho_\sigma - \nu_\sigma) + \omega^{\lambda-\sigma-1}\varrho_{\sigma+1} + \cdots + \varrho_\mu \right) = \psi,\]
daher wieder
\[\varphi < \psi.\]

Wir sehen also, dass nur bei völliger Identität der Ausdrücke \(\varphi\) und \(\psi\) die durch sie dargestellten Zahlen gleich sein können.

Die \emph{Addition} von \(\varphi\) und \(\psi\) führt zu folgendem Resultat:

1) ist \(\mu < \lambda\), so ist, wie schon oben bemerkt wurde,
\[\varphi + \psi = \psi.\]

2) Ist \(\mu = \lambda\), so hat man
\[\varphi + \psi = \omega^\lambda(\nu_0 + \varrho_0) + \omega^{\lambda-1}\varrho_1 + \cdots + \varrho_\lambda.\]

3) Ist \(\mu > \lambda\), so hat man
\[\begin{aligned} \varphi + \psi = {} & \omega^\mu\nu_0 + \omega^{\mu-1}\nu_1 + \cdots + \omega^{\lambda+1}\nu_{\mu-\lambda-1} + \omega^\lambda(\nu_{\mu-\lambda} + \varrho_0) \\ & + \omega^{\lambda-1}\varrho_1 + \cdots + \varrho_\lambda. \end{aligned}\]
Um die Multiplication von \(\varphi\) und \(\psi\) auszuführen, bemerken wir, dass, wenn \(\varrho\) eine endliche von Null verschiedene Zahl ist, die Formel besteht:
\[\varphi\varrho = \omega^\mu\nu_0\varrho + \omega^{\mu-1}\nu_1 + \cdots + \nu_\mu. \tag{5}\]
Sie ergiebt sich leicht durch Ausführung der aus \(\varrho\) Gliedern bestehenden Summe \(\varphi + \varphi + \cdots + \varphi\).

Durch wiederholte Anwendung des Satzes G, \Go{de-M49-s15}{§ 15} erhält man ferner, unter Berücksichtigung von F, \Go{de-M49-s15}{§ 15}
\[\varphi\omega = \omega^{\mu+1}, \tag{6}\]
daher auch
\[\varphi\omega^\lambda = \omega^{\mu+\lambda}. \tag{7}\]

Nach dem distributiven Gesetze [(8), \Go{de-M49-s14}{§ 14}] ist
\[\varphi\psi = \varphi\omega^\lambda\varrho_0 + \varphi\omega^{\lambda-1}\varrho_1 + \cdots + \varphi\omega\varrho_{\lambda-1} + \varphi\varrho_\lambda.\]
Die Formeln (4), (5) und (7) liefern daher folgendes Resultat:

1) Ist \(\varrho_\lambda = 0\), so hat man
\[\varphi\psi = \omega^{\mu+\lambda}\varrho_0 + \omega^{\mu+\lambda-1}\varrho_1 + \cdots + \omega^{\mu+1}\varrho_{\lambda-1} = \omega^\mu\psi.\]

2) Ist \(\varrho_\lambda\) nicht \(= 0\), so ist
\[\begin{aligned} \varphi\psi = {} & \omega^{\mu+\lambda}\varrho_0 + \omega^{\mu+\lambda-1}\varrho_1 + \cdots + \omega^{\mu+1}\varrho_{\lambda-1} + \omega^\mu\nu_0\varrho_\lambda \\ & + \omega^{\mu-1}\nu_1 + \cdots + \nu_\mu. \end{aligned}\]

\NFolio{M49}{231}Zu einer bemerkenswerthen Zerlegung der Zahlen \(\varphi\) kommen wir auf folgende Weise: Es sei
\[\varphi = \omega^\mu\varkappa_0 + \omega^{\mu_1}\varkappa_1 + \cdots + \omega^{\mu_\tau}\varkappa_\tau, \tag{8}\]
wo
\[\mu > \mu_1 > \mu_2 > \cdots > \mu_\tau \geqq 0\]
und \(\varkappa_0, \varkappa_1, \ldots \varkappa_\tau\) von Null verschiedene endliche Zahlen sind. Wir haben dann
\[\varphi = (\omega^{\mu_1}\varkappa_1 + \omega^{\mu_2}\varkappa_2 + \cdots + \omega^{\mu_\tau}\varkappa_\tau)(\omega^{\mu-\mu_1}\varkappa_0 + 1).\]
Durch wiederholte Anwendung dieser Formel erhalten wir
\[\varphi = \omega^{\mu_\tau}\varkappa_\tau(\omega^{\mu_{\tau-1}-\mu_\tau}\varkappa_{\tau-1} + 1)(\omega^{\mu_{\tau-2}-\mu_{\tau-1}}\varkappa_{\tau-2} + 1) \cdots (\omega^{\mu-\mu_1}\varkappa_0 + 1).\]
Nun ist aber
\[\omega^\lambda\varkappa + 1 = (\omega^\lambda + 1)\varkappa,\]
falls \(\varkappa\) eine von Null verschiedene endliche Zahl ist, daher:
\[\begin{gathered} \varphi = \omega^{\mu_\tau}\varkappa_\tau(\omega^{\mu_{\tau-1}-\mu_\tau} + 1)\varkappa_{\tau-1}(\omega^{\mu_{\tau-2}-\mu_{\tau-1}} + 1)\varkappa_{\tau-2} \ldots \\ \ldots (\omega^{\mu-\mu_1} + 1)\varkappa_0. \end{gathered} \tag{9}\]
Die hier vorkommenden Factoren \(\omega^\lambda + 1\) sind sämmtlich \emph{unzerlegbar}, und es lässt sich eine Zahl \(\varphi\) in dieser Productform nur \emph{auf eine einzige Weise} darstellen. Ist \(\mu_\tau = 0\), so ist \(\varphi\) von der \emph{ersten} Art, in allen anderen Fällen von der \emph{zweiten} Art.

Die scheinbare Abweichung der Formeln dieses Paragraphen von denjenigen, welche bereits in \Go{de-f-M21b-585}{Bd. XXI, pag. 585} (Grundl. pag. 41) gegeben wurden, hängt nur mit der veränderten Schreibweise des Productes zweier Zahlen zusammen, da wir nun den Multiplicandus links, den Multiplicator rechts setzen, damals jedoch die entgegengesetzte Regel befolgten.

\Head{\SecMark{M49-s18}{§ 18. Die Potenz γα im Gebiete der zweiten Zahlenclasse}§ 18.}
\Head{Die Potenz \(\gamma^\alpha\) im Gebiete der zweiten Zahlenclasse.}
Es sei \(\xi\) eine \emph{Veränderliche}, deren Gebiet aus den Zahlen der ersten und zweiten Zahlenclasse mit Einschluss der \(0\) besteht. \(\gamma\) und \(\delta\) seien zwei demselben Gebiete angehörige \emph{Constanten} und zwar
\[\delta > 0, \quad \gamma > 1.\]

Wir können dann folgenden Satz begründen:

A. „\emph{Es giebt eine einzige, völlig bestimmte eindeutige Function \(f(\xi)\) der Veränderlichen \(\xi\), welche folgende Bedingungen erfüllt:}

1) \(f(0) = \delta\).

2) \emph{Sind \(\xi'\) und \(\xi''\) zwei beliebige Werthe von \(\xi\), und ist}
\[\xi' < \xi'',\]
\emph{so ist}
\[f(\xi') < f(\xi'').\]

\NFolio{M49}{232}3) \emph{Für jeden Werth von \(\xi\) ist}
\[f(\xi + 1) = f(\xi)\gamma.\]

4) \emph{Ist \(\{\xi_\nu\}\) eine beliebige Fundamentalreihe, so ist auch \(\{f(\xi_\nu)\}\) eine solche und hat man}
\[\xi = \Lim_{\nu} \xi_\nu,\]
\emph{so ist}
\[f(\xi) = \Lim_{\nu} f(\xi_\nu).\text{“}\]

\Sp{Beweis}. Nach 1) und 3) haben wir
\[f(1) = \delta\gamma, f(2) = \delta\gamma\gamma, f(3) = \delta\gamma\gamma\gamma, \ldots\]
und man hat, wegen \(\delta > 0\), \(\gamma > 1\)
\[f(1) < f(2) < f(3) < \cdots < f(\nu) < f(\nu + 1), \cdots.\]
Somit ist die Function \(f(\xi)\) für das Gebiet \(\xi < \omega\) völlig bestimmt.

Nehmen wir nun an, es stehe der Satz fest für alle Werthe von \(\xi\), die \(< \alpha\) sind, wo \(\alpha\) irgend eine Zahl der zweiten Zahlenclasse ist, so ist er auch gültig für \(\xi \leqq \alpha\). Denn ist \(\alpha\) von der \emph{ersten} Art, so folgt aus 3):
\[f(\alpha) = f(\alpha_{-1})\gamma > f(\alpha_{-1});\]
es sind also auch die Bedingungen 2), 3), 4) für \(\xi \leqq \alpha\) erfüllt. Ist aber \(\alpha\) von der \emph{zweiten} Art und \(\{\alpha_\nu\}\) eine Fundamentalreihe derart, dass \(\Lim_{\nu} \alpha_\nu = \alpha\), so folgt aus 2), dass auch \(\{f(\alpha_\nu)\}\) eine Fundamentalreihe ist, und aus 4), dass \(f(\alpha) = \Lim_{\nu} f(\alpha_\nu)\). Nimmt man eine andere Fundamentalreihe \(\{\alpha_\nu'\}\) derart, dass \(\Lim_{\nu} \alpha_\nu' = \alpha\), so sind wegen 2) die beiden Fundamentalreihen \(\{f(\alpha_\nu)\}\) und \(\{f(\alpha_\nu')\}\) zusammengehörig; es ist daher auch \(f(\alpha) = \Lim_{\nu} f(\alpha_\nu')\). Der Werth \(f(\alpha)\) ist also auch in diesem Falle \emph{eindeutig} bestimmt.

Ist \(\alpha'\) irgend eine Zahl \(< \alpha\), so überzeugt man sich leicht, dass \(f(\alpha') < f(\alpha)\). Es sind also die Bedingungen 2), 3), 4) auch für \(\xi \eqqless \alpha\) erfüllt. Daraus folgt die Gültigkeit des Satzes \emph{für alle Werthe} von \(\xi\).

Denn gäbe es Ausnahmewerthe von \(\xi\), für welche er nicht bestände, so müsste nach Satz B, \Go{de-M49-s16}{§ 16} einer derselben, wir nennen ihn \(\alpha\), der \emph{kleinste} sein. Es wäre dann der Satz gültig für \(\xi < \alpha\), nicht aber für \(\xi \leqq \alpha\), was mit dem soeben Bewiesenen in Widerspruch stehen würde.

Es giebt daher für das ganze Gebiet von \(\xi\) \emph{eine} und nur eine Function \(f(\xi)\), welche die Bedingungen 1) bis 4) erfüllt.

\ShortRule
\NFolio{M49}{233}Legt man der Constanten \(\delta\) den Werth \(1\) bei, und wird alsdann die Function \(f(\xi)\) mit
\[\gamma^\xi\]
bezeichnet, so können wir folgenden Satz formuliren:

B. „\emph{Ist \(\gamma\) eine beliebige der ersten oder zweiten Zahlenclasse angehörige Constante \(> 1\), so giebt es eine ganz bestimmte Function \(\gamma^\xi\) von \(\xi\), so dass}

1) \(\gamma^0 = 1\).

2) \emph{Wenn \(\xi' < \xi''\), so ist \(\gamma^{\xi'} < \gamma^{\xi''}\).}

3) \emph{Für jeden Werth von \(\xi\) ist \(\gamma^{\xi+1} = \gamma^\xi\gamma\).}

4) \emph{Ist \(\{\xi_\nu\}\) eine Fundamentalreihe, so ist auch \(\{\gamma^{\xi_\nu}\}\) eine solche, und man hat, falls \(\xi = \Lim_{\nu} \xi_\nu\), auch}
\[\gamma^\xi = \Lim_{\nu} \gamma^{\xi_\nu}.\text{“}\]

Wir können aber auch den Satz aussprechen:

C. „\emph{Ist \(f(\xi)\) die in Satz} A \emph{charakterisirte Function von \(\xi\), so ist}
\[f(\xi) = \delta\gamma^\xi.\text{“}\]

\Sp{Beweis}. Im Hinblick auf (24), \Go{de-M49-s14}{§ 14} überzeugt man sich leicht, dass die Function \(\delta\gamma^\xi\) nicht nur den Bedingungen 1), 2), 3) des Satzes A, sondern auch der Bedingung 4) desselben genügt. Wegen der Einzigkeit der Function \(f(\xi)\) muss sie daher mit \(\delta\gamma^\xi\) identisch sein.

D. „\emph{Sind \(\alpha\) und \(\beta\) zwei beliebige Zahlen der ersten oder zweiten Zahlenclasse mit Einschluss der \(0\), so ist}
\[\gamma^{\alpha+\beta} = \gamma^\alpha\gamma^\beta.\text{“}\]

\Sp{Beweis}. Wir betrachten die Function \(\varphi(\xi) = \gamma^{\alpha+\xi}\).

Im Hinblick darauf, dass nach Formel (23), \Go{de-M49-s14}{§ 14}
\[\Lim_{\nu} (\alpha + \xi_\nu) = \alpha + \Lim_{\nu} \xi_\nu,\]
erkennen wir, dass \(\varphi(\xi)\) folgende vier Bedingungen erfüllt:

1) \(\varphi(0) = \gamma^\alpha\).

2) Wenn \(\xi' < \xi''\), so ist \(\varphi(\xi') < \varphi(\xi'')\).

3) Für jeden Werth von \(\xi\) ist \(\varphi(\xi + 1) = \varphi(\xi)\gamma\).

4) Ist \(\{\xi_\nu\}\) eine Fundamentalreihe derart, dass \(\Lim_{\nu} \xi_\nu = \xi\), so ist
\[\varphi(\xi) = \Lim_{\nu} \varphi(\xi_\nu).\]

Nach Satz C ist daher, \(\delta = \gamma^\alpha\) gesetzt,
\[\varphi(\xi) = \gamma^\alpha\gamma^\xi.\]
Setzen wir hierin \(\xi = \beta\), so folgt
\[\gamma^{\alpha+\beta} = \gamma^\alpha\gamma^\beta.\]

E. „\emph{Sind \(\alpha\) und \(\beta\) zwei beliebige Zahlen der ersten oder zweiten Zahlenclasse mit Einschluss der \(0\), so ist}
\[\gamma^{\alpha\beta} = (\gamma^\alpha)^\beta.\text{“}\]

\NFolio{M49}{234}\Sp{Beweis}. Betrachten wir die Function \(\psi(\xi) = \gamma^{\alpha\xi}\) und bemerken, dass nach (24), \Go{de-M49-s14}{§ 14} stets \(\Lim_{\nu} \alpha\xi_\nu = \alpha \Lim_{\nu} \xi_\nu\), so können wir auf Grund des Satzes D Folgendes behaupten:

1) \(\psi(0) = 1\).

2) Wenn \(\xi' < \xi''\), so ist \(\psi(\xi') < \psi(\xi'')\).

3) Für jeden Werth von \(\xi\) ist \(\psi(\xi + 1) = \psi(\xi)\gamma^\alpha\).

4) Ist \(\{\xi_\nu\}\) eine Fundamentalreihe, so ist auch \(\{\psi(\xi_\nu)\}\) eine solche und man hat, falls \(\xi = \Lim_{\nu} \xi_\nu\), auch \(\psi(\xi) = \Lim_{\nu} \psi(\xi_\nu)\).

Man hat daher nach Satz C, wenn darin \(\delta = 1\) und \(\gamma^\alpha\) für \(\gamma\) gesetzt wird:
\[\psi(\xi) = (\gamma^\alpha)^\xi. \text{ --- }\]

Ueber die \emph{Grösse} von \(\gamma^\xi\) im Vergleich mit \(\xi\) lässt sich der folgende Satz aussprechen:

F. „\emph{Ist \(\gamma > 1\), so hat man für jeden Werth von \(\xi\)}
\[\gamma^\xi \geqq \xi.\text{“}\]

\Sp{Beweis}. In den Fällen \(\xi = 0\) und \(\xi = 1\) leuchtet der Satz unmittelbar ein. Wir zeigen nun, dass, wenn er für alle Werthe von \(\xi\) gilt, die kleiner sind als eine gegebene Zahl \(\alpha > 1\), er auch für \(\xi = \alpha\) richtig ist.

Ist \(\alpha\) von der \emph{ersten} Art, so ist vorausgesetztermassen
\[\alpha_{-1} \leqq \gamma^{\alpha_{-1}},\]
daher auch
\[\alpha_{-1}\gamma \eqqless \gamma^{\alpha_{-1}}\gamma = \gamma^\alpha,\]
mithin
\[\gamma^\alpha \geqq \alpha_{-1} + \alpha_{-1}(\gamma - 1).\]
Da sowohl \(\alpha_{-1}\) wie \(\gamma - 1\) mindestens \(= 1\) sind und \(\alpha_{-1} + 1 = \alpha\) ist, so folgt
\[\gamma^\alpha \geqq \alpha.\]

Ist dagegen \(\alpha\) von der \emph{zweiten} Art und zwar
\[\alpha = \Lim_{\nu} \alpha_\nu,\]
so ist, wegen \(\alpha_\nu < \alpha\), der Voraussetzung gemäss
\[\alpha_\nu \leqq \gamma^{\alpha_\nu},\]
daher auch
\[\Lim_{\nu} \alpha_\nu \leqq \Lim_{\nu} \gamma^{\alpha_\nu},\]
d. h.
\[\alpha \leqq \gamma^\alpha.\]
Würde es nun Werthe von \(\xi\) geben, für welche
\[\xi > \gamma^\xi,\]
so müsste unter ihnen nach Satz B, \Go{de-M49-s16}{§ 16} einer der \emph{kleinste} sein; wird dieser mit \(\alpha\) bezeichnet, so hätte man für \(\xi < \alpha\)
\NFolio{M49}{235}\[\xi \leqq \gamma^\xi,\]
dagegen
\[\alpha > \gamma^\alpha,\]
was dem vorhin Bewiesenen widerspricht. Somit haben wir für alle Werthe von \(\xi\)
\[\gamma^\xi \geqq \xi.\]

\Head{\SecMark{M49-s19}{§ 19. Die Normalform der Zahlen der zweiten Zahlenclasse}§ 19.}
\Head{Die Normalform der Zahlen der zweiten Zahlenclasse.}
Es sei \(\alpha\) irgend eine Zahl der zweiten Zahlenclasse. Die Potenz \(\omega^\xi\) wird für hinreichend grosse Werthe von \(\xi\) grösser als \(\alpha\). Dies ist nach Satz F, \Go{de-M49-s18}{§ 18} stets der Fall für \(\xi > \alpha\), im Allgemeinen wird es aber auch schon für kleinere Werthe von \(\xi\) eintreten.

Nach Satz B, \Go{de-M49-s16}{§ 16} muss unter den Werthen von \(\xi\), für welche
\[\omega^\xi > \alpha\]
einer \emph{der kleinste} sein; wir nennen ihn \(\beta\) und überzeugen uns leicht, dass er \emph{nicht} eine Zahl der \emph{zweiten} Art sein kann. Wäre nämlich
\[\beta = \Lim_{\nu} \beta_\nu\]
so hätte man, da \(\beta_\nu < \beta\),
\[\omega^{\beta_\nu} \eqqless \alpha,\]
daher auch
\[\Lim_{\nu} \omega^{\beta_\nu} \eqqless \alpha.\]
Es wäre also
\[\omega^\beta \eqqless \alpha,\]
während doch
\[\omega^\beta > \alpha.\]

Also ist \(\beta\) von der \emph{ersten} Art. Wir bezeichnen \(\beta_{-1}\) mit \(\alpha_0\), so dass \(\beta = \alpha_0 + 1\), und können daher behaupten, \emph{dass es eine völlig bestimmte Zahl \(\alpha_0\) der ersten oder zweiten Zahlenclasse giebt, welche die beiden Bedingungen erfüllt:}
\[\omega^{\alpha_0} \leqq \alpha, \quad \omega^{\alpha_0}\omega > \alpha. \tag{1}\]

Aus der zweiten Bedingung schliessen wir, dass \emph{nicht für alle endlichen Zahlwerthe von \(\nu\)}
\[\omega^{\alpha_0}\nu \leqq \alpha,\]
da sonst auch \(\Lim_{\nu} \omega^{\alpha_0}\nu = \omega^{\alpha_0}\omega \leqq \alpha\) wäre.

Die \emph{kleinste endliche Zahl \(\nu\)} für welche
\[\omega^{\alpha_0}\nu > \alpha,\]
bezeichnen wir mit \(\varkappa_0 + 1\). Wegen (1) ist \(\varkappa_0 > 0\).

\NFolio{M49}{236}\emph{Es giebt also auch eine völlig bestimmte Zahl \(\varkappa_0\) der ersten Zahlenclasse}, so dass
\[\omega^{\alpha_0}\varkappa_0 \leqq \alpha, \quad \omega^{\alpha_0}(\varkappa_0 + 1) > \alpha \tag{2}\]
ist. Setzen wir \(\alpha - \omega^{\alpha_0}\varkappa_0 = \alpha'\), so haben wir
\[\alpha = \omega^{\alpha_0}\varkappa_0 + \alpha' \tag{3}\]
und
\[0 \leqq \alpha' < \omega^{\alpha_0}, \quad 0 < \varkappa_0 < \omega. \tag{4}\]
Es lässt sich aber \(\alpha\) nur auf \emph{eine einzige} Weise unter den Bedingungen (4) in der Form (3) darstellen. Denn aus (3) und (4) folgen rückwärts zunächst die Bedingungen (2) und daraus die Bedingungen (1).

Den Bedingungen (1) genügt aber nur die Zahl \(\alpha_0 = \beta_{-1}\), und durch die Bedingungen (2) ist die endliche Zahl \(\varkappa_0\) eindeutig bestimmt. Aus (1) und (4) folgt noch mit Rücksicht auf Satz F, \Go{de-M49-s18}{§ 18}, dass
\[\alpha' < \alpha, \quad \alpha_0 \leqq \alpha. \tag{5}\]
Wir können daher die Richtigkeit des folgenden Satzes behaupten:

A. „\emph{Jede Zahl \(\alpha\) der zweiten Zahlenclasse lässt sich, und zwar nur auf eine einzige Weise auf die Form bringen:}
\[\alpha = \omega^{\alpha_0}\varkappa_0 + \alpha',\]
\emph{so dass}
\[0 \leqq \alpha' < \omega^{\alpha_0}, \quad 0 < \varkappa_0 < \omega;\]
\emph{\(\alpha'\) ist immer kleiner als \(\alpha\), dagegen \(\alpha_0\) kleiner oder gleich \(\alpha\).}“

Ist \(\alpha'\) eine Zahl der \emph{zweiten} Zahlenclasse, so lässt sich auch auf sie der Satz A anwenden und wir haben
\[\alpha' = \omega^{\alpha_1}\varkappa_1 + \alpha'', \tag{5}\]
\[0 \leqq \alpha'' < \omega^{\alpha_1}, \quad 0 < \varkappa_1 < \omega,\]
und es ist
\[\alpha_1 < \alpha_0, \quad \alpha'' < \alpha'.\]

Im Allgemeinen erhalten wir eine weitere Folge analoger Gleichungen:
\[\alpha'' = \omega^{\alpha_2}\varkappa_2 + \alpha''', \tag{6}\]
\[\alpha''' = \omega^{\alpha_3}\varkappa_3 + \alpha^{\mathrm{IV}}. \tag{7}\]
\[\ldots\]

\emph{Diese Folge kann aber nicht unendlich sein, sie muss nothwendig abbrechen.}

Denn die Zahlen \(\alpha,\penalty300  \alpha',\penalty300  \alpha'',\penalty300  \ldots\) nehmen ihrer Grösse nach ab, es ist
\[\alpha > \alpha' > \alpha'' > \alpha''' \ldots.\]

Wäre eine Reihe von abnehmenden transfiniten Zahlen unendlich, so würde kein Glied derselben das kleinste sein; dies ist nach Satz B, \Go{de-M49-s16}{§ 16} unmöglich. Es muss daher für einen gewissen \emph{endlichen} Zahlwert \(\tau\)
\[\alpha^{(\tau+1)} = 0\] \NFolio{M49}{237}sein. Verbinden wir nun die Gleichungen (3), (5), (6), (7) mit einander, so erhalten wir den Satz:

B. „\emph{Jede Zahl \(\alpha\) der zweiten Zahlenclasse lässt sich, und zwar nur auf eine einzige Weise in der Form darstellen}
\[\alpha = \omega^{\alpha_0}\varkappa_0 + \omega^{\alpha_1}\varkappa_1 + \cdots + \omega^{\alpha_\tau}\varkappa_\tau,\]
\emph{wo \(\alpha_0, \alpha_1, \ldots \alpha_\tau\) Zahlen der ersten oder zweiten Zahlenclasse sind, welche den Bedingungen genügen:}
\[\alpha_0 > \alpha_1 > \alpha_2 > \cdots > \alpha_\tau \geqq 0\]
\emph{während \(\varkappa_0,\penalty300  \varkappa_1,\penalty300  \ldots \varkappa_\tau,\penalty300  \tau + 1\) von Null verschiedene Zahlen der ersten Zahlenclasse sind.}“

Die hier nachgewiesene Form der Zahlen der zweiten Zahlenclasse wollen wir ihre \emph{Normalform} nennen; \(\alpha_0\) heisse der ‚\emph{Grad}‘, \(\alpha_\tau\) der ‚\emph{Exponent}‘ von \(\alpha\); für \(\tau = 0\) sind Grad und Exponent einander gleich.

\emph{Je nachdem der Exponent \(\alpha_\tau\) gleich oder grösser als \(0\), ist \(\alpha\) eine Zahl der ersten oder der zweiten Art.}

Nehmen wir eine andere Zahl \(\beta\) in der Normalform:
\[\beta = \omega^{\beta_0}\lambda_0 + \omega^{\beta_1}\lambda_1 + \cdots + \omega^{\beta_\sigma}\lambda_\sigma. \tag{8}\]
Sowohl zum Vergleich von \(\alpha\) mit \(\beta\), wie auch zur Ausführung ihrer Summe und Differenz, dienen die Formeln:
\[\omega^{\alpha'}\varkappa' + \omega^{\alpha'}\varkappa = \omega^{\alpha'}(\varkappa' + \varkappa), \tag{9}\]
\[\omega^{\alpha'}\varkappa' + \omega^{\alpha''}\varkappa'' = \omega^{\alpha''}\varkappa'', \quad \alpha' < \alpha'' \tag{10}\]
\(\varkappa, \varkappa', \varkappa''\) haben hier die Bedeutung endlicher Zahlen.

Es sind dies Verallgemeinerungen der Formeln (2) und (3), \Go{de-M49-s17}{§ 17}.

Für die Bildung des Products \(\alpha\beta\) kommen die folgenden Formeln in Betracht:
\[\alpha\lambda = \omega^{\alpha_0}\varkappa_0\lambda + \omega^{\alpha_1}\varkappa_1 + \cdots + \omega^{\alpha_\tau}\varkappa_\tau, \quad 0 < \lambda < \omega, \tag{11}\]
\[\alpha\omega = \omega^{\alpha_0+1}, \tag{12}\]
\[\alpha\omega^{\beta'} = \omega^{\alpha_0+\beta'}, \quad \beta' > 0. \tag{13}\]

Die Potenzirung \(\alpha^\beta\) ist leicht ausführbar auf Grund der folgenden Formeln:
\[\alpha^\lambda = \omega^{\alpha_0\lambda}\varkappa_0 + \cdots, \quad 0 < \lambda < \omega. \tag{14}\]
Die auf der Rechten hinzukommenden Glieder haben niederen Grad als das erste. Hieraus folgt leicht, dass die Fundamentalreihen \(\{\alpha^\lambda\}\) und \(\{\omega^{\alpha_0\lambda}\}\) zusammengehörig sind, so dass
\[\alpha^\omega = \omega^{\alpha_0\omega}, \quad \alpha_0 > 0. \tag{15}\]
Daher ist auch in Folge des Satzes E, \Go{de-M49-s18}{§ 18}:
\[\alpha^{\omega^{\beta'}} = \omega^{\alpha_0\omega^{\beta'}}, \quad \alpha_0 > 0, \beta' > 0. \tag{16}\]

Mit Hülfe dieser Formeln lassen sich folgende Sätze beweisen:

\NFolio{M49}{238}C. „\emph{Sind die ersten Glieder \(\omega^{\alpha_0}\varkappa_0\), \(\omega^{\beta_0}\lambda_0\) der Normalformen der beiden Zahlen \(\alpha\) und \(\beta\) nicht gleich, so ist \(\alpha\) kleiner oder grösser als \(\beta\), je nachdem \(\omega^{\alpha_0}\varkappa_0\) kleiner oder grösser als \(\omega^{\beta_0}\lambda_0\) ist. Hat man aber}
\[\omega^{\alpha_0}\varkappa_0 = \omega^{\beta_0}\lambda_0, \omega^{\alpha_1}\varkappa_1 = \omega^{\beta_1}\lambda_1, \ldots \omega^{\alpha_\varrho}\varkappa_\varrho = \omega^{\beta_\varrho}\lambda_\varrho,\]
\emph{und ist \(\omega^{\alpha_{\varrho+1}}\varkappa_{\varrho+1}\) kleiner oder grösser als \(\omega^{\beta_{\varrho+1}}\lambda_{\varrho+1}\), so ist auch \(\alpha\) entsprechend kleiner oder grösser als \(\beta\).}“

D. „\emph{Ist der Grad \(\alpha_0\) von \(\alpha\) kleiner als der Grad \(\beta_0\) von \(\beta\), so ist}
\[\alpha + \beta = \beta.\]
\emph{Ist \(\alpha_0 = \beta_0\), so ist}
\[\alpha + \beta = \omega^{\beta_0}(\varkappa_0 + \lambda_0) + \omega^{\beta_1}\lambda_1 + \cdots + \omega^{\beta_\sigma}\lambda_\sigma.\]
\emph{Ist aber}
\[\alpha_0 > \beta_0, \alpha_1 > \beta_0, \ldots \alpha_\varrho \geqq \beta_0, \alpha_{\varrho+1} < \beta_0,\]
\emph{so ist}
\[\alpha + \beta = \omega^{\alpha_0}\varkappa_0 + \cdots + \omega^{\alpha_\varrho}\varkappa_\varrho + \omega^{\beta_0}\lambda_0 + \omega^{\beta_1}\lambda_1 + \cdots + \omega^{\beta_\sigma}\lambda_\sigma.\text{“}\]

E. „\emph{Ist \(\beta\) von der zweiten Art \((\beta_\sigma > 0)\), so ist}
\[\alpha\beta = \omega^{\alpha_0+\beta_0}\lambda_0 + \omega^{\alpha_0+\beta_1}\lambda_1 + \cdots + \omega^{\alpha_0+\beta_\sigma}\lambda_\sigma = \omega^{\alpha_0}\beta;\]
\emph{ist aber \(\beta\) von der ersten Art \((\beta_\sigma = 0)\), so ist}
\[\begin{aligned} \alpha\beta = {} & \omega^{\alpha_0+\beta_0}\lambda_0 + \omega^{\alpha_0+\beta_1}\lambda_1 + \cdots + \omega^{\alpha_0+\beta_{\sigma-1}}\lambda_{\sigma-1} + \omega^{\alpha_0}\varkappa_0\lambda_\sigma \\ & + \omega^{\alpha_1}\varkappa_1 + \cdots + \omega^{\alpha_\tau}\varkappa_\tau.\text{“} \end{aligned}\]

F. „\emph{Ist \(\beta\) von der zweiten Art \((\beta_\sigma > 0)\), so ist}
\[\alpha^\beta = \omega^{\alpha_0\beta};\]
\emph{ist aber \(\beta\) von der ersten Art \((\beta_\sigma = 0)\) und zwar \(\beta = \beta' + \lambda_\sigma\), wo \(\beta'\) von der zweiten Art ist, so hat man:}
\[\alpha^\beta = \omega^{\alpha_0\beta'}\alpha^{\lambda_\sigma}.\text{“}\]

G. „\emph{Jede Zahl \(\alpha\) der zweiten Zahlenclasse lässt sich und zwar nur auf eine einzige Weise in der Productform darstellen:}
\[\alpha = \omega^{\gamma_0}\varkappa_\tau(\omega^{\gamma_1} + 1)\varkappa_{\tau-1}(\omega^{\gamma_2} + 1)\varkappa_{\tau-2} \cdots (\omega^{\gamma_\tau} + 1)\varkappa_0,\]
\emph{und es ist}
\[\gamma_0 = \alpha_\tau, \gamma_1 = \alpha_{\tau-1} - \alpha_\tau, \gamma_2 = \alpha_{\tau-2} - \alpha_{\tau-1}, \ldots \gamma_\tau = \alpha_0 - \alpha_1,\]
\emph{während \(\varkappa_0, \varkappa_1, \ldots \varkappa_\tau\) dieselbe Bedeutung wie in der Normalform haben. Die Factoren \(\omega^\gamma + 1\) sind alle unzerlegbar.}“

H. „\emph{Jede der zweiten Zahlenclasse angehörige Zahl \(\alpha\) zweiter Art lässt sich und zwar nur auf eine Weise in der Form}
\[\alpha = \omega^{\gamma_0}\alpha'\]
\emph{darstellen, wo \(\gamma_0 > 0\) und \(\alpha'\) eine der ersten oder zweiten Zahlenclasse angehörige Zahl erster Art ist.}“

\NFolio{M49}{239}I. „\emph{Damit zwei Zahlen \(\alpha\) und \(\beta\) der zweiten Zahlenclasse die Relation}
\[\alpha + \beta = \beta + \alpha\]
\emph{erfüllen, ist es nothwendig und hinreichend, dass sie die Form haben}
\[\alpha = \gamma\mu, \quad \beta = \gamma\nu,\]
\emph{wo \(\mu\) und \(\nu\) Zahlen der ersten Zahlenclasse sind.}“

K. „\emph{Damit zwei Zahlen \(\alpha\) und \(\beta\) der zweiten Zahlenclasse, welche beide von der ersten Art sind, die Relation}
\[\alpha\beta = \beta\alpha\]
\emph{erfüllen, ist es nothwendig und hinreichend, dass sie die Form haben}
\[\alpha = \gamma^\mu, \quad \beta = \gamma^\nu,\]
\emph{wo \(\mu\) und \(\nu\) Zahlen der ersten Zahlenclasse sind.}“

Um die Tragweite der nachgewiesenen \emph{Normalform} und der mit ihr unmittelbar zusammenhängenden \emph{Productform} der Zahlen der zweiten Zahlenclasse zu exemplificiren, mögen die sich darauf gründenden Beweise der beiden letzten Sätze I und K hier folgen.

Aus der Annahme
\[\alpha + \beta = \beta + \alpha\]
schliessen wir zunächst, dass der Grad \(\alpha_0\) von \(\alpha\) dem Grade \(\beta_0\) von \(\beta\) gleich sein muss. Denn wäre etwa \(\alpha_0 < \beta_0\), so hätte man, nach Satz D,
\[\alpha + \beta = \beta,\]
daher auch
\[\beta + \alpha = \beta,\]
was nicht möglich ist, da [(2) \Go{de-M49-s14}{§ 14}]
\[\beta + \alpha > \beta.\]
Wir können daher setzen
\[\alpha = \omega^{\alpha_0}\mu + \alpha', \quad \beta = \omega^{\alpha_0}\nu + \beta',\]
wo die Grade der Zahlen \(\alpha'\) und \(\beta'\) kleiner sind als \(\alpha_0\), \(\mu\) und \(\nu\) endliche von \(0\) verschiedene Zahlen sind.

Nach Satz D ist nun
\[\alpha + \beta = \omega^{\alpha_0}(\mu + \nu) + \beta', \quad \beta + \alpha = \omega^{\alpha_0}(\mu + \nu) + \alpha',\]
also
\[\omega^{\alpha_0}(\mu + \nu) + \beta' = \omega^{\alpha_0}(\mu + \nu) + \alpha'.\]
Wegen Satz D, \Go{de-M49-s14}{§ 14} ist daher
\[\beta' = \alpha'.\]
Somit haben wir
\[\alpha = \omega^{\alpha_0}\mu + \alpha', \quad \beta = \omega^{\alpha_0}\nu + \alpha'\] \NFolio{M49}{240}und wenn
\[\omega^{\alpha_0} + \alpha' = \gamma\]
gesetzt wird, nach (11):
\[\alpha = \gamma\mu, \quad \beta = \gamma\nu.\]
Setzen wir andrerseits zwei der zweiten Zahlenclasse zugehörige Zahlen der \emph{ersten Art} \(\alpha\) und \(\beta\) voraus, welche die Bedingung
\[\alpha\beta = \beta\alpha\]
erfüllen und nehmen an, dass
\[\alpha > \beta.\]

Wir denken uns nach Satz G beide Zahlen in ihrer Productform und es sei
\[\alpha = \delta\alpha', \quad \beta = \delta\beta',\]
wo \(\alpha'\) und \(\beta'\) ohne gemeinsamen linksseitigen Endfactor (ausser \(1\)) seien.

Man hat alsdann
\[\alpha' > \beta'\]
und
\[\alpha'\delta\beta' = \beta'\delta\alpha'.\]
Alle hier und im Weiteren vorkommenden Zahlen sind von der \emph{ersten Art}, weil dies von \(\alpha\) und \(\beta\) vorausgesetzt wurde.

Die letzte Gleichung lässt zunächst (im Hinblick auf Satz G) erkennen, dass \(\alpha'\) und \(\beta'\) \emph{nicht beide} transfinit sein können, weil ihnen in diesem Falle ein gemeinsamer linksseitiger Endfactor anhaften würde. Auch können sie \emph{nicht} beide endlich sein; denn es wäre alsdann \(\delta\) transfinit und, wenn \(\varkappa\) der endliche linksseitige Endfactor von \(\delta\) ist, so müsste
\[\alpha'\varkappa = \beta'\varkappa,\]
daher auch
\[\alpha' = \beta'\]
sein. Es bleibt also nur die Möglichkeit, dass
\[\alpha' > \omega, \quad \beta' < \omega.\]
Die endliche Zahl \(\beta'\) muss aber \(1\) sein:
\[\beta' = 1,\]
weil sie sonst in dem endlichen linksseitigen Endfactor von \(\alpha'\) als Theil enthalten wäre.

Wir kommen zu dem Resultat, dass \(\beta = \delta\), folglich
\[\alpha = \beta\alpha',\]
wo \(\alpha'\) eine der zweiten Zahlenclasse angehörige Zahl der ersten Art ist, die kleiner als \(\alpha\) sein muss:
\[\alpha' < \alpha.\]
Zwischen \(\alpha'\) und \(\beta\) besteht die Relation
\[\alpha'\beta = \beta\alpha'.\]

\NFolio{M49}{241}Ist daher auch \(\alpha' > \beta\), so schliesst man in derselben Weise auf die Existenz einer transfiniten Zahl \emph{erster Art} \(\alpha'' < \alpha'\), so dass
\[\alpha' = \beta\alpha'', \quad \alpha''\beta = \beta\alpha''.\]
Falls auch \(\alpha''\) noch \(> \beta\), existirt eine ebensolche Zahl \(\alpha''' < \alpha''\), so dass
\[\alpha'' = \beta\alpha''', \quad \alpha'''\beta = \beta\alpha''',\]
u. s. w.

Die Reihe abnehmender Zahlen \(\alpha,\penalty300  \alpha',\penalty300  \alpha'',\penalty300  \alpha''',\penalty300  \ldots\) muss nach Satz B, \Go{de-M49-s16}{§ 16} \emph{abbrechen.} Es wird daher für einen bestimmten endlichen Index \(\varrho_0\)
\[\alpha^{(\varrho_0)} \leqq \beta\]
sein. Ist
\[\alpha^{(\varrho_0)} = \beta,\]
so hat man
\[\alpha = \beta^{\varrho_0+1}, \quad \beta = \beta;\]
der Satz K wäre dann bewiesen, und man hätte
\[\gamma = \beta, \quad \mu = \varrho_0 + 1, \quad \nu = 1.\]

Ist aber
\[\alpha^{(\varrho_0)} < \beta,\]
so setzen wir
\[\alpha^{(\varrho_0)} = \beta_1\]
und haben
\[\alpha = \beta^{\varrho_0}\beta_1, \quad \beta\beta_1 = \beta_1\beta, \quad \beta_1 < \beta.\]
Daher giebt es auch eine endliche Zahl \(\varrho_1\), so dass
\[\beta = \beta_1^{\varrho_1}\beta_2, \quad \beta_1\beta_2 = \beta_2\beta_1, \quad \beta_2 < \beta_1.\]
Im Allgemeinen hat man analog:
\[\beta_1 = \beta_2^{\varrho_2}\beta_3, \quad \beta_2\beta_3 = \beta_3\beta_2, \quad \beta_3 < \beta_2\]
u. s. w.

Auch die Reihe abnehmender Zahlen \(\beta_1,\penalty300  \beta_2,\penalty300  \beta_3,\penalty300  \ldots\) muss nach Satz B, \Go{de-M49-s16}{§ 16} \emph{abbrechen.}

Es existirt daher eine endliche Zahl \(\varkappa\), so dass
\[\beta_{\varkappa-1} = \beta_\varkappa^{\varrho_\varkappa}.\]
Setzen wir
\[\beta_\varkappa = \gamma\]
so ist
\[\alpha = \gamma^\mu, \quad \beta = \gamma^\nu,\]
wo \(\mu\) und \(\nu\) Zähler und Nenner des Kettenbruchs
\[\frac{\mu}{\nu} = \varrho_0 + \frac{1}{\varrho_1 +} \ddots + \frac{1}{\varrho_\varkappa}\]
sind.

\NFolio{M49}{242}\Head{\SecMark{M49-s20}{§ 20. Die ε-Zahlen der zweiten Zahlenclasse}§ 20.}
\Head{Die \(\varepsilon\)-Zahlen der zweiten Zahlenclasse.}
Der Grad \(\alpha_0\) einer Zahl \(\alpha\) ist, wie aus der Normalform
\[\alpha = \omega^{\alpha_0}\varkappa_0 + \omega^{\alpha_1}\varkappa_1 + \cdots, \quad \alpha_0 > \alpha_1 > \cdots, \quad 0 < \varkappa_\nu < \omega \tag{1}\]
im Hinblick auf Satz F, \Go{de-M49-s18}{§ 18} sofort einleuchtet, niemals grösser als \(\alpha\); es fragt sich aber, ob es nicht Zahlen \(\alpha\) giebt, für welche \(\alpha_0 = \alpha\) ist.

Jedenfalls müsste sich in einem solchen Falle die Normalform von \(\alpha\) auf das erste Glied reduciren und dieses \(= \omega^\alpha\) sein, d. h. es müsste \(\alpha\) Wurzel der Gleichung
\[\omega^\xi = \xi \tag{2}\]
sein. Andrerseits würde jede Wurzel \(\alpha\) dieser Gleichung zur Normalform \(\omega^\alpha\) haben; ihr Grad wäre ihr selbst gleich.

Die Zahlen der zweiten Zahlenclasse, die ihrem Grade gleich sind, stimmen also durchaus überein mit den Wurzeln der Gleichung (2). Es ist unsere Aufgabe, diese Wurzeln in ihrer Gesammtheit zu bestimmen. Um sie von allen übrigen Zahlen zu unterscheiden, nennen wir sie die ‚\emph{\(\varepsilon\)-Zahlen der zweiten Zahlenclasse}‘.

Dass es aber solche \(\varepsilon\)-Zahlen giebt, geht aus folgendem Satze hervor:

A. „\emph{Ist \(\gamma\) irgend eine, der Gleichung} (2) \emph{nicht genügende Zahl der ersten oder zweiten Zahlenclasse, so bestimmt sie eine Fundamentalreihe \(\{\gamma\}\)\Sic{c189} durch die Gleichungen}
\[\gamma_1 = \omega^\gamma, \gamma_2 = \omega^{\gamma_1}, \cdots \gamma_\nu = \omega^{\gamma_{\nu-1}}, \cdots.\]
\emph{Die Grenze \(\Lim_{\nu} \gamma_\nu = E(\gamma)\) dieser Fundamentalreihe ist stets eine \(\varepsilon\)-Zahl.}“

\Sp{Beweis}. Da \(\gamma\) keine \(\varepsilon\)-Zahl ist, so ist \(\omega^\gamma > \gamma\), d. h. \(\gamma_1 > \gamma\). Nach Satz B, \Go{de-M49-s18}{§ 18} ist daher auch \(\omega^{\gamma_1} > \omega^\gamma\), d. h. \(\gamma_2 > \gamma_1\) und in derselben Weise folgt, dass \(\gamma_3 > \gamma_2\) u. s. w. Die Reihe \(\{\gamma_\nu\}\) ist somit eine Fundamentalreihe. Ihre Grenze, die eine Function von \(\gamma\) ist, nennen wir \(E(\gamma)\) und haben:
\[\omega^{E(\gamma)} = \Lim_{\nu} \omega^{\gamma_\nu} = \Lim_{\nu} \gamma_{\nu+1} = E(\gamma).\]
\(E(\gamma)\) ist daher eine \(\varepsilon\)-Zahl.~---

B. „\emph{Die Zahl \(\varepsilon_0 = E(1) = \Lim_{\nu} \omega_\nu\), wo}
\[\omega_1 = \omega, \omega_2 = \omega^{\omega_1}, \omega_3 = \omega^{\omega_2}, \cdots \omega_\nu = \omega^{\omega_{\nu-1}}, \ldots\]
\emph{ist die kleinste von allen \(\varepsilon\)-Zahlen.}“

\NFolio{M49}{243}\Sp{Beweis}. Sei \(\varepsilon'\) irgend eine \(\varepsilon\)-Zahl, so dass
\[\omega^{\varepsilon'} = \varepsilon'.\]
Da \(\varepsilon' > \omega\), so ist \(\omega^{\varepsilon'} > \omega^\omega\), d. h. \(\varepsilon' > \omega_1\). Hieraus folgt ebenso \(\omega^{\varepsilon'} > \omega^{\omega_1}\), d. h. \(\varepsilon' > \omega_2\), u. s. w.

Wir haben allgemein
\[\varepsilon' > \omega_\nu\]
daher
\[\varepsilon' \geqq \Lim_{\nu} \omega_\nu,\]
d. h.
\[\varepsilon' \geqq \varepsilon_0.\]
Es ist also \(\varepsilon_0 = E(1)\) die kleinste von allen \(\varepsilon\)-Zahlen.

C. „\emph{Ist \(\varepsilon'\) irgend eine \(\varepsilon\)-Zahl, \(\varepsilon''\) die nächstgrössere \(\varepsilon\)-Zahl und \(\gamma\) irgend eine zwischen beiden liegende Zahl}
\[\varepsilon' < \gamma < \varepsilon''\]
\emph{so ist \(E(\gamma) = \varepsilon''\).}“

\Sp{Beweis}. Aus
\[\varepsilon' < \gamma < \varepsilon''\]
folgt
\[\omega^{\varepsilon'} < \omega^\gamma < \omega^{\varepsilon''},\]
d. h.
\[\varepsilon' < \gamma_1 < \varepsilon''.\]

Hieraus schliessen wir ebenso
\[\varepsilon' < \gamma_2 < \varepsilon''\]
u. s. w. Wir haben allgemein
\[\varepsilon' < \gamma_\nu < \varepsilon'',\]
daher
\[\varepsilon' < E(\gamma) \leqq \varepsilon''.\]
\(E(\gamma)\) ist nach Satz A eine \(\varepsilon\)-Zahl. Da \(\varepsilon''\) die auf \(\varepsilon'\) der Grösse nach nächstfolgende \(\varepsilon\)-Zahl ist, so kann nicht \(E(\gamma) < \varepsilon''\) sein, und es muss daher
\[E(\gamma) = \varepsilon''\]
sein.~---

Da \(\varepsilon' + 1\) schon aus dem Grunde keine \(\varepsilon\)-Zahl ist, weil alle \(\varepsilon\)-Zahlen, wie aus der Definitionsgleichung \(\xi = \omega^\xi\) folgt, von der \emph{zweiten} Art sind, so ist \(\varepsilon' + 1\) sicherlich kleiner als \(\varepsilon''\) und wir haben daher folgenden Satz:

D. „\emph{Ist \(\varepsilon'\) irgend eine \(\varepsilon\)-Zahl, so ist \(E(\varepsilon' + 1)\) die nächstgrössere \(\varepsilon\)-Zahl.}“

Auf die kleinste \(\varepsilon\)-Zahl \(\varepsilon_0\) folgt also die nächstgrössere, die wir \(\varepsilon_1\) nennen,
\[\varepsilon_1 = E(\varepsilon_0 + 1)\] \NFolio{M49}{244}auf diese die nächstgrössere
\[\varepsilon_2 = E(\varepsilon_1 + 1)\]
u. s. w.

Allgemein haben wir für die der Grösse nach \((\nu + 1)^{\text{te}}\) \(\varepsilon\)-Zahl die Recursionsformel
\[\varepsilon_\nu = E(\varepsilon_{\nu-1} + 1). \tag{3}\]
Dass aber die unendliche Reihe
\[\varepsilon_0, \varepsilon_1, \ldots \varepsilon_\nu, \ldots\]
keineswegs die Gesammtheit aller \(\varepsilon\)-Zahlen umfasst, geht aus folgendem Satze hervor:

E. „\emph{Ist \(\varepsilon,\penalty300  \varepsilon',\penalty300  \varepsilon'',\penalty300  \ldots\) irgend eine unendliche Reihe von \(\varepsilon\)-Zahlen derart, dass}
\[\varepsilon < \varepsilon' < \varepsilon'' \cdots \varepsilon^{(\nu)} < \varepsilon^{(\nu+1)}, \cdots\]
\emph{so ist auch \(\Lim_{\nu} \varepsilon^{(\nu)}\) eine \(\varepsilon\)-Zahl und zwar die auf alle \(\varepsilon^{(\nu)}\) der Grösse nach nächstfolgende \(\varepsilon\)-Zahl.}“

\Sp{Beweis}.
\[\omega^{\Lim_{\nu} \varepsilon^{(\nu)}} = \Lim_{\nu} \omega^{\varepsilon^{(\nu)}} = \Lim_{\nu} \varepsilon^{(\nu)}.\]
Dass aber \(\Lim_{\nu} \varepsilon^{(\nu)}\) die auf alle \(\varepsilon^{(\nu)}\) der Grösse nach \emph{nächstfolgende \(\varepsilon\)-Zahl} ist, geht daraus hervor, dass \(\Lim_{\nu} \varepsilon^{(\nu)}\) die auf alle \(\varepsilon^{(\nu)}\) der Grösse nach \emph{nächstfolgende Zahl der zweiten Zahlenclasse} ist.

F. „\emph{Die Gesammtheit aller \(\varepsilon\)-Zahlen der zweiten Zahlenclasse bildet in ihrer Grössenordnung eine wohlgeordnete Menge vom Typus \(\Omega\) der in ihrer Grössenordnung aufgefassten zweiten Zahlenclasse und hat daher die Mächtigkeit Alef-eins.}“

\Sp{Beweis}. Die Gesammtheit aller \(\varepsilon\)-Zahlen der zweiten Zahlenclasse bildet nach Satz C, \Go{de-M49-s16}{§ 16} in ihrer Grössenordnung eine wohlgeordnete Menge:
\[\varepsilon_0, \varepsilon_1, \ldots \varepsilon_\nu, \ldots \varepsilon_\omega, \varepsilon_{\omega+1}, \ldots \varepsilon_{\alpha'}, \ldots \tag{4}\]
deren Bildungsgesetz in den Sätzen D und E ausgesprochen liegt.

Würde nun der Index \(\alpha'\) nicht alle Zahlen der zweiten Zahlenclasse durchlaufen, so müsste es eine kleinste Zahl \(\alpha\) geben, die er nicht erreicht. Dies widerspräche aber dem Satze D, wenn \(\alpha\) von der ersten Art und dem Satze E, wenn \(\alpha\) von der zweiten Art wäre. Es nimmt daher \(\alpha'\) alle Zahlwerthe der zweiten Zahlenclasse an.

Bezeichnen wir den Typus der zweiten Zahlenclasse mit \(\Omega\), so ist der Typus von (4)
\[\omega + \Omega = \omega + \omega^2 + (\Omega - \omega^2);\] \NFolio{M49}{245}da aber \(\omega + \omega^2 = \omega^2\), so folgt hieraus
\[\omega + \Omega = \Omega.\]
Daher ist auch
\[\overline{\omega + \Omega} = \bar{\Omega} = \aleph_1.\]

G. „\emph{Ist \(\varepsilon\) irgend eine \(\varepsilon\)-Zahl und \(\alpha\) eine beliebige Zahl der ersten oder zweiten Zahlenclasse, die kleiner ist als \(\varepsilon\):}
\[\alpha < \varepsilon,\]
\emph{so genügt \(\varepsilon\) den drei Gleichungen:}
\[\alpha + \varepsilon = \varepsilon, \quad \alpha\varepsilon = \varepsilon, \quad \alpha^\varepsilon = \varepsilon.\text{“}\]

\Sp{Beweis}. Ist \(\alpha_0\) der Grad von \(\alpha\), so ist \(\alpha_0 \leqq \alpha\), daher ist wegen \(\alpha < \varepsilon\) auch \(\alpha_0 < \varepsilon\). Der Grad von \(\varepsilon = \omega^\varepsilon\) ist aber \(\varepsilon\); es hat also \(\alpha\) einen kleineren Grad als \(\varepsilon\), mithin ist nach Satz D, \Go{de-M49-s19}{§ 19}
\[\alpha + \varepsilon = \varepsilon,\]
daher auch
\[\alpha_0 + \varepsilon = \varepsilon.\]
Andrerseits haben wir nach Formel (13), \Go{de-M49-s19}{§ 19}
\[\alpha\varepsilon = \alpha\omega^\varepsilon = \omega^{\alpha_0+\varepsilon} = \omega^\varepsilon = \varepsilon,\]
und daher auch
\[\alpha_0\varepsilon = \varepsilon.\]
Endlich ist im Hinblick auf Formel (16), \Go{de-M49-s19}{§ 19}
\[\alpha^\varepsilon = \alpha^{\omega^\varepsilon} = \omega^{\alpha_0\omega^\varepsilon} = \omega^{\alpha_0\varepsilon} = \omega^\varepsilon = \varepsilon.\]

H. „\emph{Ist \(\alpha\) irgend eine Zahl der zweiten Zahlenclasse, so hat die Gleichung}
\[\alpha^\xi = \xi\]
\emph{keine anderen Wurzeln als die \(\varepsilon\)-Zahlen, welche grösser sind als \(\alpha\).}“

\Sp{Beweis}. Sei \(\beta\) eine Wurzel der Gleichung
\[\alpha^\xi = \xi,\]
also
\[\alpha^\beta = \beta,\]
so folgt zunächst aus dieser Formel, dass
\[\beta > \alpha.\]

Andrerseits muss \(\beta\) von der zweiten Art sein, da sonst
\[\alpha^\beta > \beta\]
wäre. Wir haben daher nach Satz F, \Go{de-M49-s19}{§ 19}
\[\alpha^\beta = \omega^{\alpha_0\beta},\]
mithin
\[\omega^{\alpha_0\beta} = \beta.\]

\NFolio{M49}{246}Es ist nach Satz F, § 19\Sic{c190}
\[\omega^{\alpha_0\beta} \geqq \alpha_0\beta,\]
daher
\[\beta \geqq \alpha_0\beta.\]
Es kann aber nicht \(\beta > \alpha_0\beta\) sein; daher ist
\[\alpha_0\beta = \beta,\]
und mithin
\[\omega^\beta = \beta.\]
\(\beta\) ist also eine \(\varepsilon\)-Zahl, die grösser ist als \(\alpha\).

\Sp{Halle}, März 1897.

\selectlanguage{german}\frenchspacing
\UnitStart{L99}{1}{1899. Briefe an und von Dedekind}{1}
\Source{Letters of July and August 1899, after the collected edition of 1932, pp. 443–450}
\NFolio{Z32}{443}\ChapTitle{Aus dem Briefwechsel zwischen Cantor und Dedekind.}
\Head{\SecMark{L99-h2832}{1. Cantor an Dedekind}1. Cantor an Dedekind.}
\Right{Halle, 28. Juli 1899.}
\ldots{} Sie wissen, daß ich schon vor vielen Jahren zu einer wohlgeordneten Folge von Mächtigkeiten oder transfiniten Kardinalzahlen gelangt bin, die ich die „Alefs“ nenne:
\[\aleph_0, \aleph_1, \aleph_2 \ldots \aleph_{\omega_0}, \ldots\]

\(\aleph_0\) bedeutet die Mächtigkeit der im gebräuchlichen Sinne „abzählbaren“ Mengen, \(\aleph_1\) ist die nächstgrößere Kardinalzahl,

\(\aleph_2\) die dann nächstgrößere usf.; \(\aleph_{\omega_0}\) ist die auf alle \(\aleph_\nu\) nächstfolgende (d. h. nächstgrößere) und gleich
\[\lim_{\nu \to \omega_0} \aleph_\nu,\]
usw.

Die große Frage war, ob es außer den Alefs noch andere Mächtigkeiten von Mengen gibt; schon seit zwei Jahren bin ich im Besitz eines Beweises dafür, daß es keine anderen gibt, so daß z. B. dem arithmetischen Linearkontinuum (der Gesamtheit aller reeller Zahlen) ein bestimmtes Alef als Kardinalzahl zukommt.

Gehen wir von dem Begriff einer bestimmten Vielheit (eines Systems, eines Inbegriffs) von Dingen aus, so hat sich mir die Notwendigkeit herausgestellt, zweierlei Vielheiten (ich meine immer \emph{bestimmte} Vielheiten) zu unterscheiden.

Eine Vielheit kann nämlich so beschaffen sein, daß die Annahme eines „Zusammenseins“ \emph{aller} ihrer Elemente auf einen Widerspruch führt, so daß es unmöglich ist, die Vielheit als eine Einheit, als „ein fertiges Ding“ aufzufassen. Solche Vielheiten nenne ich \emph{absolut unendliche} oder \emph{inkonsistente Vielheiten}.

Wie man sich leicht überzeugt, ist z. B. der „Inbegriff alles Denkbaren“ eine solche Vielheit; später werden sich noch andere Beispiele darbieten.

Wenn hingegen die Gesamtheit der Elemente einer Vielheit ohne Widerspruch als „zusammenseiend“ gedacht werden kann, so daß ihr Zusammengefaßtwerden zu „\emph{einem} Ding“ möglich ist, nenne ich sie eine \emph{konsistente Vielheit} oder eine „Menge“. (Im Französischen u. Italienischen wird dieser \NFolio{Z32}{444}Begriff durch die Worte „ensemble“ und „insieme“ treffend zum Ausdruck gebracht).

Zwei äquivalente Vielheiten sind entweder beide „Mengen‘\Sic{c301}, oder beide inkonsistent.

Jede Teilvielheit einer Menge ist eine Menge.

Jede Menge von Mengen ist, wenn man die letzteren in ihre Elemente auflöst, auch eine Menge.

Liegt eine Menge \(M\) vor, so nenne ich den Allgemeinbegriff, welcher ihr und nur noch allen ihr äquivalenten Mengen zukommt, ihre \emph{Kardinalzahl} oder auch ihre \emph{Mächtigkeit} und bezeichne sie mit \(m\). Zu dem System aller Mächtigkeiten, von dem sich später herausstellen wird, daß es eine \emph{inkonsistente} Vielheit ist, komme ich nun auf folgendem Wege.

Eine Vielheit heißt „einfach geordnet“, wenn zwischen ihren Elementen eine Rangordnung derart besteht, daß von je zweien ihrer Elemente eins das frühere, das andre das spätere ist, und daß von je dreien ihrer Elemente eines das frühste, ein anderes das mittlere und das übrig bleibende das dem Range nach letzte unter ihnen ist.

Ist die einfach geordnete Vielheit eine \emph{Menge}, so verstehe ich unter ihrem \emph{Typus \(\mu\)} den Allgemeinbegriff, unter welchem sie sowohl, wie auch nur noch alle ihr \emph{ähnlichen} geordneten Mengen stehen. (Der Begriff \emph{Ähnlichkeit} ist in einem eingeschränkteren Sinne von mir gebraucht, als es bei Ihnen geschieht; ich nenne zwei einfach geordnete Vielheiten \emph{ähnlich}, wenn sie eineindeutig so aufeinander bezogen werden können, daß das Rangverhältnis entsprechender Elemente bei beiden dasselbe ist.)

Eine Vielheit heißt \emph{wohlgeordnet}, wenn sie die Bedingung erfüllt, daß jede \emph{Teilvielheit} ein \emph{erstes} Element hat; eine solche Vielheit nenne ich kurz eine „Folge“.

Jeder Teil einer „Folge“ ist eine „Folge“.

Hat nun eine Folge \(F\) den Mengencharakter, so nenne ich den Typus von \(F\) ihre „\emph{Ordnungszahl}“ oder kürzer ihre „\emph{Zahl}“; so daß, wenn ich im folgenden von Zahlen schlechthin spreche, ich nur Ordnungszahlen, d. h. Typen wohlgeordneter Mengen im Sinne haben werde.

Ich fasse nun das System \emph{aller Zahlen} ins Auge und bezeichne es mit \(\Omega\).

In den Math. Annalen \Go{de-f-M49-216}{Bd. 49 S. 216} ist bewiesen, daß von zwei verschiedenen Zahlen \(\alpha\) und \(\beta\) immer die eine die kleinere, die andere die größere ist und daß, wenn von drei Zahlen \(\alpha < \beta\), \(\beta < \gamma\), dann auch \(\alpha < \gamma\).

\(\Omega\) ist also ein einfach geordnetes System.

Aber aus den im § 13 über wohlgeordnete Mengen bewiesenen Sätzen folgt auch leicht, daß jede Vielheit von Zahlen, d. h. jeder Teil von \(\Omega\) eine \emph{kleinste} Zahl enthält.

\NFolio{Z32}{445}\emph{Das System \(\Omega\) bildet daher in seiner natürlichen Größenordnung eine „Folge“.}

Fügen wir zu dieser Folge noch als Element die \(0\), und zwar setzen wir sie an die erste Stelle, so erhalten wir eine Folge \(\Omega'\):
\[0, 1, 2, 3, \ldots \omega_0, \quad \omega_0 + 1, \ldots, \quad \gamma, \ldots,\]
von welcher man sich leicht überzeugt, daß \emph{jede} in ihr vorkommende Zahl \(\gamma\) \emph{Typus} der \emph{Folge aller ihr vorangehenden Elemente} (mit Einschluß der \(0\)) ist. (Die Folge \(\Omega\) hat diese Eigenschaft erst für \(\omega_0 + 1\)).

Es kann \(\Omega'\) (und daher auch \(\Omega\)) \emph{keine konsistente} Vielheit sein; wäre \(\Omega'\) konsistent, so würde ihr als einer wohlgeordneten Menge eine Zahl \(\delta\) zukommen, die größer wäre als alle Zahlen des Systems \(\Omega\); im System \(\Omega\) kommt aber, weil es \emph{alle} Zahlen umfaßt, auch die Zahl \(\delta\) vor; es wäre also \(\delta\) größer als \(\delta\), was ein Widerspruch ist. Also:

A. \emph{Das System \(\Omega\) aller Zahlen ist eine inkonsistente, eine absolut unendliche Vielheit.}

Da die \emph{Ähnlichkeit} wohlgeordneter Mengen zugleich ihre \emph{Äquivalenz} begründet, so gehört zu jeder Zahl \(\gamma\) eine bestimmte Kardinalzahl \(\aleph(\gamma) = \bar{\gamma}\), nämlich die Kardinalzahl der wohlgeordneten Mengen, deren Typus \(\gamma\) ist.

Die Kardinalzahlen, welche den \emph{transfiniten} Zahlen des Systems \(\Omega\) in diesem Sinne zukommen, nenne ich „Alefs“, und das \emph{System aller Alefs} heiße \(\taw\) (\emph{Taw}, letzter Buchstabe des hebräischen Alphabets).

Das System aller Zahlen \(\gamma\), welche zu einer und derselben Kardinalzahl \(\mathfrak{c}\) gehören, nenne ich eine „\emph{Zahlenklasse}“, und zwar die Zahlenklasse \(\mathsf{Z}(\mathfrak{c})\). Man sieht leicht, daß in jeder Zahlenklasse eine kleinste Zahl \(\gamma_0\) vorhanden ist, und daß es eine außerhalb von \(\mathsf{Z}(\mathfrak{c})\) fallende Zahl \(\gamma_1\) gibt, so daß die Bedingung
\[\gamma_0 \leqq \gamma < \gamma_1\]
gleichbedeutend ist mit der Zugehörigkeit der Zahl \(\gamma\) zur Zahlenklasse \(\mathsf{Z}(\mathfrak{c})\). Jede Zahlenklasse ist also ein bestimmter „Ausschnitt“ der Folge \(\Omega\)\Fn{Hier wird immerzu der schon erwähnte Satz gebraucht, daß \emph{jeder} Inbegriff von Zahlen, also \emph{jede} Teilvielheit von \(\Omega\) ein \emph{Minimum}, eine \emph{kleinste Zahl} hat.}.

Gewisse Zahlen des Systems \(\Omega\) bilden jede \emph{einzeln für sich} eine Zahlenklasse, es sind die „\emph{endlichen}“ Zahlen \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  \nu,\penalty300  \ldots\), denen die verschiedenen „endlichen“ Kardinalzahlen \(\bar{1},\penalty300  \bar{2},\penalty300  \bar{3},\penalty300  \ldots,\penalty300  \bar{\nu},\penalty300  \ldots\) zukommen.

\(\omega_0\) sei die kleinste transfinite Zahl, das ihr zukommende Alef nenne ich \(\aleph_0\), so daß
\[\aleph_0 = \bar{\omega}_0;\]
\(\aleph_0\) ist das \emph{kleinste} Alef und bestimmt die Zahlenklasse
\[\mathsf{Z}(\aleph_0) = \Omega_0.\] \NFolio{Z32}{446}Die Zahlen \(\alpha\) von \(\mathsf{Z}(\aleph_0)\) erfüllen die Bedingung
\[\omega_0 \leq \alpha < \omega_1\]
und sind dadurch charakterisiert; hier ist \(\omega_1\) die kleinste transfinite Zahl, deren Kardinalzahl nicht gleich \(\aleph_0\) ist. Wird
\[\bar{\omega}_1 = \aleph_1\]
gesetzt, so ist nicht nur \(\aleph_1\) von \(\aleph_0\) verschieden, sondern es ist das nächstgrößere Alef, denn man kann beweisen, daß es überhaupt keine Kardinalzahl gibt, die zwischen \(\aleph_0\) und \(\aleph_1\) wäre. So erhält man die sich unmittelbar an \(\Omega_0\) anschließende Zahlenklasse \(\Omega_1 = \mathsf{Z}(\aleph_1)\). Sie umfaßt alle Zahlen \(\beta\), welche die Bedingung erfüllen
\[\omega_1 \leq \beta < \omega_2;\]
hier ist \(\omega_2\) die kleinste transfinite Zahl, deren Kardinalzahl verschieden ist von \(\aleph_0\) und \(\aleph_1\).

\(\aleph_2\) ist das dem \(\aleph_1\) nächstgrößere Alef und bestimmt die auf \(\Omega_1\) unmittelbar folgende Zahlenklasse \(\Omega_2 = \mathsf{Z}(\aleph_2)\), bestehend aus allen Zahlen \(\gamma\), die \(\geq \omega_2\) und \(< \omega_3\), wo \(\omega_3\) die kleinste transfinite Zahl ist, deren Kardinalzahl verschieden ist von \(\aleph_0\), \(\aleph_1\) und \(\aleph_2\) usw. Ich hebe noch hervor:
\[\begin{gathered} \bar{\Omega}_0 = \aleph_1, \quad \bar{\bar{\Omega}}_1 = \aleph_2 \ldots \bar{\bar{\Omega}}_\nu = \aleph_{\nu+1}, \\ \sum_{\nu' = 0, 1, 2 \ldots \nu} \aleph_{\nu'} = \aleph_\nu, \end{gathered}\text{\Sic{c302}}\]
was alles leicht zu beweisen ist.

Von den transfiniten Zahlen des Systems \(\Omega\), denen keines der \(\aleph_\nu\) als Kardinalzahl zukommt, ist wieder eine kleinste vorhanden, die wir \(\omega_{\omega_0}\) nennen, und wir erhalten mit ihr ein neues Alef
\[\aleph_{\omega_0} = \bar{\omega}_{\omega_0},\]
welches auch durch die Gleichung
\[\aleph_{\omega_0} = \sum_{\nu = 0, 1, 2 \ldots} \aleph_\nu\]
definierbar ist und das man als die den sämtlichen \(\aleph_\nu\) \emph{nächstgrößere} Kardinalzahl erkennt.

Man überzeugt sich, daß dieser Bildungsprozeß der Alefs und der ihnen entsprechenden Zahlenklassen des Systems \(\Omega\) \emph{absolut} grenzenlos ist.

B. \emph{Das System \(\taw\) aller Alefs}
\[\aleph_0, \aleph_1, \ldots \aleph_{\omega_0}, \aleph_{\omega_0 + 1}, \ldots \aleph_{\omega_1}, \ldots\]
\emph{bildet in ihrer Größenordnung eine dem System \(\Omega\) ähnliche und daher ebenfalls inkonsistente absolut unendliche Folge.}

\NFolio{Z32}{447}Es erhebt sich nun die Frage, ob in diesem System \(\taw\) \emph{alle transfiniten Kardinalzahlen} enthalten sind. Gibt es, mit anderen Worten, eine \emph{Menge}, deren Mächtigkeit \emph{kein Alef} ist?

Diese Frage ist zu \emph{verneinen} und der Grund dafür liegt in der von uns erkannten \emph{Inkonsistenz} der Systeme \(\Omega\) und \(\taw\).

\emph{Beweis.} Nehmen wir eine bestimmte Vielheit \(V\) und setzen voraus, daß ihr \emph{kein Alef als Kardinalzahl} zukommt, so schließen wir, daß \(V\) \emph{inkonsistent} sein muß.

Denn man erkennt leicht, daß unter der gemachten Voraussetzung das ganze System \(\Omega\) in die Vielheit \(V\) hineinprojizierbar ist, d. h. daß eine Teilvielheit \(V'\) von \(V\) existieren muß, die dem System \(\Omega\) äquivalent ist.

\(V'\) ist \emph{inkonsistent}, weil \(\Omega\) es ist, es muß also auch dasselbe von \(V\) behauptet werden.

Mithin muß jede transfinite \emph{konsistente Vielheit}, jede transfinite Menge ein \emph{bestimmtes Alef} als Kardinalzahl haben. Also

C. \emph{Das System \(\taw\) aller Alefs ist nichts anderes als das System aller transfiniten Kardinalzahlen.}

Alle Mengen sind daher in einem \emph{erweiterten Sinne „abzählbar“}, im besonderen alle „\emph{Kontinua}“.

Wir erkennen ferner aus C die Richtigkeit des Math. Annalen Bd. 46 ausgesprochenen Satzes:

„Sind \(\mathfrak{a}\) und \(\mathfrak{b}\) beliebige Kardinalzahlen, so ist entweder \(\mathfrak{a} = \mathfrak{b}\) oder \(\mathfrak{a} < \mathfrak{b}\) oder \(\mathfrak{a} > \mathfrak{b}\).“

Denn die \emph{Alefs} haben, wie wir gesehen, diesen Größencharakter.

\Head{\SecMark{L99-h2879}{2. Cantor an Dedekind}2. Cantor an Dedekind.}
\Right{Hahnenklee, 28. Aug. 1899.}
\ldots{} Man muß die Frage aufwerfen, woher ich denn wisse, daß die wohlgeordneten Vielheiten oder Folgen, denen ich die Kardinalzahlen
\[\aleph_0, \aleph_1, \ldots, \aleph_{\omega_0}, \ldots \aleph_{\omega_1}, \ldots\]
zuschreibe, auch wirklich „Mengen“ in dem erklärten Sinne des Wortes, d. h. „konsistente Vielheiten“ seien. Wäre es nicht denkbar, daß schon \emph{diese} Vielheiten „inkonsistent“ seien, und daß der Widerspruch der Annahme eines „Zusammenseins aller ihrer Elemente“ sich \emph{nur noch nicht bemerkbar} gemacht hätte? Meine Antwort hierauf ist, daß diese Frage auf \emph{endliche Vielheiten ebenfalls auszudehnen} ist und daß eine genaue Erwägung zu dem Resultate führt: sogar für endliche Vielheiten ist ein „Beweis“ für ihre „Konsistenz“ \emph{nicht} zu führen. Mit anderen Worten: Die Tatsache der „Konsistenz“ endlicher Vielheiten ist eine einfache, unbeweisbare Wahrheit, \NFolio{Z32}{448}es ist „\emph{Das Axiom} der Arithmetik“ (im alten Sinne des Wortes). Und ebenso ist die „Konsistenz“ der Vielheiten, denen ich die Alefs als Kardinalzahlen zuspreche „das Axiom der erweiterten transfiniten Arithmetik“.

\Head{\SecMark{L99-h2882}{3. Cantor an Dedekind}3. Cantor an Dedekind.}
\Right{Hahnenklee, 31. Aug. 1899.}
\ldots{} Äquivalente „Mengen“ wollen wir einer und derselben Mächtigkeits\emph{klasse} zuweisen, nichtäquivalente Mengen verschiedenen Klassen, und wir betrachten das System
\[S \text{ \emph{aller denkbaren Klassen.}}\]

Unter \(\mathfrak{a}\) verstehe ich gleichzeitig die Kardinalzahl oder Mächtigkeit der Mengen der betreffenden Klasse, welche ja für alle diese Mengen eine und dieselbe ist.

\(M_{\mathfrak{a}}\) sei irgendeine bestimmte Menge der Klasse \(\mathfrak{a}\).

Ich behaupte, daß das völlig bestimmte wohldefinierte System \(S\) \emph{keine „Menge“} ist.

\emph{Beweis.} Wäre \(S\) eine Menge, so würde auch
\[T = \sum M_{\mathfrak{a}},\]
diese Summe ausgeführt über alle Klassen \(\mathfrak{a}\), eine \emph{Menge} sein; es würde also \(T\) zu einer bestimmten Klasse, wir wollen sagen zu der Klasse \(\mathfrak{a}_0\) gehören.

Nun aber besteht folgender Satz:

„Ist \(M\) irgendeine Menge von der Kardinalzahl \(\mathfrak{a}\), so läßt sich aus ihr stets eine andere Menge \(M'\) ableiten, deren Kardinalzahl \(\mathfrak{a}'\) größer ist als \(\mathfrak{a}\).“

Ich habe diesen Satz für die uns am nächsten liegenden Fälle, daß \(\mathfrak{a}\) gleich \(\aleph_0\) (Abzählbarkeit im gewöhnlichen Sinne des Wortes) und gleich \(\mathfrak{c}\) ist, wo \(\mathfrak{c}\) die Mächtigkeit des arithmetischen Kontinuums bedeutet, durch ein \emph{gleichmäßiges Verfahren} in dem \emph{ersten} Bande der Berichte der „Deutschen Mathematikervereinigung“ bewiesen. Dieses Verfahren läßt sich \emph{ohne jegliche Schwierigkeit} auf ein beliebiges \(\mathfrak{a}\) übertragen. Die Bedeutung dieser Methode läßt sich einfach durch die Formel
\[2^{\mathfrak{a}} > \mathfrak{a}\]
aussprechen.

Sei daher \(\mathfrak{a}_0'\) irgendeine Kardinalzahl, die größer ist als \(\mathfrak{a}_0\). Es enthält alsdann \(T\) mit der Mächtigkeit \(\mathfrak{a}_0\) als Teil die Menge \(M_{\mathfrak{a}_0'}\) von der größeren Mächtigkeit \(\mathfrak{a}_0'\), was ein Widerspruch ist.

Das System \(T\), mithin auch das System \(S\) sind daher \emph{\Sp{keine} Mengen. Es gibt also} bestimmte Vielheiten, die \emph{nicht zugleich Einheiten} sind, d. h. solche Vielheiten, bei denen ein reales „Zusammensein aller ihrer Elemente“ \emph{unmöglich} ist. Diese sind es, welche ich „inkonsistente Systeme“, die anderen aber „Mengen“ nenne.

\NFolio{Z32}{449}\Head{\SecMark{L99-h2894}{4. Dedekind an Cantor}4. Dedekind an Cantor.}
\Right{29. August 1899.}
\Head{\SecMark{L99-h2896}{Satz der Systemlehre}\Sp{Satz der Systemlehre.}}
Ist das System \(U\) ein Teil des Systems \(T\), dieses ein Teil des Systems \(S\), und ist \(S\) ähnlich dem \(U\), so ist \(S\) auch ähnlich dem \(T\).

Beweis: Der Satz ist evident trivial, wenn \(T\) mit \(S\) oder mit \(U\) identisch ist. Im entgegengesetzten Falle, wo \(T\) echter Teil von \(S\) ist, sei \(A\) das System aller derjenigen Elemente von \(S\), welche nicht in \(T\) enthalten sind, also (nach der Bezeichnung von \Name{Dedekind}, \Name{Cantor}, \Name{Schröder})
\[S = \mathfrak{M}(A, T) = (A, T) = A + T.\]
Nach Annahme ist \(S\) ähnlich dem (echten) Teile \(U\) von \(T\), es gibt also eine ähnliche Abbildung \(\varphi\) von \(S\) in sich selbst, durch welche \(S\) in \(S' = \varphi(S) = U\) übergeht; es sei \(A_0\) die „Kette von \(A\)“ (§ 4 meiner Schrift: „Was sind und was sollen die Zahlen?“), also
\[A_0 = A + A_0';\]
da \(A_0\) Teil von \(S\), also \(A_0' = \varphi(A_0)\) Teil von \(S' = \varphi(S) = U\), mithin \(A_0'\) auch echter Teil von \(T\) ist, so haben \(A\) und \(A_0'\) kein gemeinsames Element, und \(A_0\) ist auch echter Teil von \(S\). Es sei \(B\) das System aller derjenigen Elemente von \(S\), welche nicht in \(A_0\) enthalten sind, also
\[S = A + T = A_0 + B, \quad T = A_0' + B,\]
wo \(A_0'\) als Teil von \(A_0\) kein Element mit \(B\) gemeinsam hat. Jetzt definieren wir eine Abbildung \(\psi\) von \(S\), indem wir
\[\psi(s) = \varphi(s) \text{ oder } \psi(s) = s\]
setzen, je nachdem das Element \(s\) von \(S\) in \(A_0\) oder in \(B\) enthalten ist. Diese Abbildung \(\psi\) von \(S\) ist ähnlich; denn wenn \(s_1\), \(s_2\) verschiedene Elemente von \(S\) bedeuten, so sind sie \emph{entweder} in \(A_0\) enthalten; dann ist \(\psi(s_1) = \varphi(s_1)\) verschieden von \(\psi(s_2) = \varphi(s_2)\), weil \(\varphi\) eine ähnliche Abbildung von \(S\) ist (was hier zuerst und nur hier zur Geltung kommt); \emph{oder} sie sind in \(B\) enthalten; dann ist \(\psi(s_1) = s_1\) verschieden von \(\psi(s_2) = s_2\);

\emph{oder} das eine Element \(s_1\) ist in \(A_0\), das andere \(s_2\) in \(B\) enthalten, dann ist \(\psi(s_1) = \varphi(s_1)\) verschieden von \(\psi(s_2) = s_2\), weil \(\psi(s_1)\) in \(A_0'\), aber \(s_2\) in \(B\) enthalten ist.

Durch diese ähnliche Abbildung \(\psi\) geht \(S = A_0 + B\) in
\[\psi(S) = \psi(B) + \psi(A_0) = \varphi(A_0) + B = T\]
über, weil \(\psi(A_0) = \varphi(A_0) = A_0'\) und \(\psi(B) = B\) ist. W. z. b. w.

\Head{\SecMark{L99-h2901}{5. Cantor an Dedekind}5. Cantor an Dedekind.}
\Right{Hahnenklee, 30. Aug. 1899.}
Vielen Dank für Ihr freundl. Schreiben, das ich noch gestern abend erhielt, im besonderen auch für die Aufzeichnung des einfachen Beweises, \NFolio{Z32}{450}welchen Sie für den Satz C (und damit zugleich für den Satz B) meiner Abhandlung mit den Hilfsmitteln Ihrer Schrift: „Was sind und was sollen die Zahlen“ geführt haben. Abgesehen von der Form stimmt derselbe (wenn ich nicht irre) überein mit dem zuerst von \Name{Schröder} im Herbst 1896 auf der Naturforscherversammlung in Frankfurt a. M. mitgeteilten und \(1\frac{1}{2}\) Jahre später in einer Abhandlung der Leopoldina veröffentlichten Beweise, den um Ostern 1897 herum der junge Herr \Name{Felix Bernstein} im Hallischen Seminar selbständig wiedergegeben hat. Es wäre doch \emph{sehr wertvoll}, wenn Sie mit denselben Hilfsmitteln auch den Hauptsatz A (aus dem die übrigen B, C, D, E als Korrolare\Sic{c303} leicht folgen) beweisen würden.

Machen wir uns klar, was zu diesem Ziele außer dem bereits geleisteten Beweise von B gehören würde!

Zwei beliebige Mengen \(M\) und \(N\) bieten vom rein logischen Standpunkte aus \emph{vier} sich gegenseitig ausschließende Fälle dar:

I. Es gibt einen Teil von \(N\), der äquivalent (nach Ihrer Ausdrucksweise „ähnlich“) ist \(M\), dagegen ist kein Teil von \(M\) vorhanden, der äquivalent wäre \(N\).

II. Es gibt keinen Teil von \(N\), der äquivalent \(M\) wäre, dafür existiert aber ein Teil \(M_1\) von \(M\), der äquivalent ist \(N\).

III. Es gibt einen Teil \(N_1\) von \(N\), der äquivalent ist \(M\), und es gibt auch einen Teil \(M_1\) von \(M\), der äquivalent ist \(N\).\Fn{N. B. Wenn ich von „Teil“ spreche, meine ich immer „echten Teil“.}

IV. Es gibt weder einen Teil von \(N\), der äquivalent \(M\), noch einen Teil von \(M\), der äquivalent \(N\) wäre.

Bezeichnet man mit \(\mathfrak{a}\) und \(\mathfrak{b}\) die Kardinalzahlen \Sic{c304}\(M\) und \(N\), so ist nach der von mir aufgestellten Definition des „Kleiner“ und „Größer“
\[\begin{aligned} &\text{In Fall I: } & &\mathfrak{a} < \mathfrak{b} \\ &\text{In Fall II: } & &\mathfrak{a} > \mathfrak{b}. \end{aligned}\]

Zu beweisen ist daher, daß \emph{sowohl} im Fall III, \emph{wie auch} im Fall IV die Mengen \(M\) und \(N\) äquivalent sind, also \(\mathfrak{a} = \mathfrak{b}\) ist. Für den Fall III ist dies von Ihnen, den Herren \Name{Schröder} und F. \Name{Bernstein} durch den direkten Beweis des Satzes C geschehen. \emph{Es bleibt also der Beweis des folgenden Satzes zu tun übrig}: „Sind zwei Mengen \(M\) und \(N\) so beschaffen, daß weder \(M\) einem Teil (nach Ihrer Sprache „echten Teil“) von \(N\), noch \(N\) einem Teil von \(M\) äquivalent ist, so sind \(M\) und \(N\) äquivalent (und daher beide endliche Mengen).“

\Name{Schröder} erklärt ausdrücklich, diesen Satz nicht beweisen zu können, mir ist der Beweis \emph{ebensowenig mit den einfachen Mitteln} geglückt, die Sie zum Beweise von C resp. B geführt haben; ich kann ihn \emph{nur indirekt} beweisen aus A, wofür ich den Beweis in meinem Briefe vom 3ten Aug. skizziert habe.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{de}{English}{Original}
\bookmark[dest=Cantor-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{D67}{1}{1867. Equations of the Second Degree}{1}
\Source{Doctoral thesis, Berlin, defended on 14 December 1867, printed by Carl Schultze}
\NFolio{D67}{0}\ChapTitle{On Indeterminate Equations of the Second Degree.}
\Center{Inaugural Dissertation}
\Center{which,}
\Center{with the consent and authority of}
\Center{the most honorable faculty of philosophy}
\Center{at}
\Center{the venerable Friedrich Wilhelm University}
\Center{\Sp{of Berlin},}
\Center{for}
\Center{the highest honors in philosophy,}
\Center{to be duly received,}
\Center{on 14 December 1867,}
\Center{at the usual hour and place,}
\Center{will be publicly defended by}
\Center{the \Sp{author},}
\Center{\textbf{Georg Cantor}}
\Center{of St. Petersburg.}
\ShortRule
\Center{The opponents will be:}
\Center{M. Simon, \textsc{ph.d.}}
\Center{M. Henoch, \textsc{ph.d.}}
\Center{E. Lampe, \textsc{ph.d.}}
\ShortRule
\Center{Berlin}
\Center{Printed by Carl Schultze}
\Center{Kommandanten-Strasse.}
\NFolio{D67}{a}\Center{\Sp{To the best and dearest of men},}
\Center{Eduard Flersheim,}
\Center{Bernhard Horkheimer,}
\NFolio{D67}{b}\Center{these first fruits of his studies,}
\Center{with all due respect,}
\Right{are offered by}
\Right{\Sp{the author.}}
\NFolio{D67}{1}\InnerTitle{On Indeterminate Equations of the Second Degree.}
The problem we deal with in what follows is this: to find all solutions in integers of the homogeneous equation of the second degree \(F(X,Y,Z)=0\). --- It is equivalent to the problem of finding all solutions in rational numbers of the equation \(F(\xi,\eta,1)=0\); --- a problem that had called forth the ingenuity of many mathematicians since the days of Diophantus, until at last\Fn{Histoire de l'Ac. de Berlin, 1767, p. 167.} the illustrious Lagrange was the first to investigate it in such a way as to leave no room for doubt.

If I have nevertheless taken up this question again, I owe a reason to justify the attempt. Let us therefore briefly set out Lagrange's solution and then say a few words about the contributions by which the illustrious Legendre and the illustrious Gauss made the matter clearer and more complete.~---

After reducing the general equation by a rational substitution to the form \(X^2=AY^2+BZ^2\), Lagrange showed that if this equation admits a solution, we can always exhibit another equation of the same form, \(X_1^2=A_1Y_1^2+B_1Z_1^2\), with \(A_1B_1<AB\), that can itself be solved in integers; conversely, a solution of this second equation gives a solution of the first. If we apply this transformation to the second equation in turn and repeat it again and again as long as we can, it is clear that either we reach an equation to which the procedure cannot be applied at all, so that it is insoluble and makes all the preceding equations insoluble too, or we reach an equation in which the product \(AB=\pm 1\); thus the final equation has the form \(X^2=Y^2\pm Z^2\), which plainly makes every equation back to the first given one solvable.~---

Clearly, this way of investigating the problem both decides in every case whether a solution is possible and, where it is, discloses the solutions.

This approach is drawn so directly from the essence of the problem that\Fn{Hist. de l'Ac. de Paris, 1784, p. 507; and also Legendre, th. d. nombres, 1830, vol. I, p. 32.} Legendre could build on it his proof of that beautiful theorem giving necessary and sufficient conditions for solvability. --- If the general equation has been reduced by rational substitutions to this form:

\(aXX+a'YY+a''ZZ=0\), where \(a\), \(a'\), \(a''\) are integers, pairwise relatively prime and having no square divisors, then by Legendre's theorem the necessary and sufficient conditions for solvability are these:

1) \(a\), \(a'\), \(a''\) are not all of the same sign \(\pm\);

2) \(-a'a''Ra\), \(-a''aRa'\), \(-aa'Ra''\), where the letter \(R\) between two quantities indicates that the former is a quadratic residue of the latter.~---

In the Disquisitiones arithmeticae\Fn{C. F. Gauss, Werke, Göttingen, 1863, vol. I, p. 349.} Gauss gives two new proofs of the theorem. They rest chiefly on the fact that, when those conditions hold, the form \NFolio{D67}{2}\(aXX+a'YY+a''ZZ\) is transformed by a certain rational linear substitution into an indefinite form of determinant 1, which by § 277 of the same work is equivalent to the form \(YY-2XZ\); since the equation \(YY-2XZ=0\) is solvable in integers, a solution of the given equation follows.~---

From a single solution of the equation \(F(X,Y,Z)=0\) we derive formulas that cover all the solutions and for that reason have seemed to everyone to settle the problem. The formulas are these:
\[X:Y:Z=\varphi\left(\frac{p}{q},1\right):\psi\left(\frac{p}{q},1\right):\chi\left(\frac{p}{q},1\right),\]
where \(\varphi\), \(\psi\), \(\chi\) are polynomials of the second degree in \(\frac{p}{q}\) with integer coefficients.

To every rational value of \(\frac{p}{q}\) there correspond only two solutions \(X_0\), \(Y_0\), \(Z_0\) and \(-X_0\), \(-Y_0\), \(-Z_0\) such that no common divisor divides the numbers. These solutions, which we shall call \emph{irreducible}, and on which all the others depend because the equation is homogeneous, are represented by the formulas
\[X_0=\pm\frac{\varphi(p,q)}{t};\quad Y_0=\pm\frac{\psi(p,q)}{t};\quad Z_0=\pm\frac{\chi(p,q)}{t},\]
where \(p\), \(q\) are to take all relatively prime integer values and \(t\) denotes the greatest common divisor of \(\varphi\), \(\psi\), \(\chi\).~---

\emph{But since this definition of the number \(t\) does not show how \(t\) depends in general on the numbers \(p\), \(q\), and since a separate operation is therefore needed to compute \(t\) for each pair of numbers \(p\), \(q\)}, it seems to me, at least, that these formulas do not contain a solution that settles the problem.

An application of the problem made it clearer than daylight to me what is incomplete in this solution. On looking into the matter closely, I found that all the irreducible solutions of a solvable equation \(F(X,Y,Z)=0\) fall into a finite number of systems, each of which can be represented in the form
\[X_0=\varphi_\lambda(p,q);\quad Y_0=\psi_\lambda(p,q);\quad Z_0=\chi_\lambda(p,q),\]
where \(\varphi_\lambda\), \(\psi_\lambda\), \(\chi_\lambda\) are binary forms with integer coefficients, and \(p\), \(q\) stand for the same numbers as above, except that their range in each system is delimited by linear congruences. --- Thus, when you survey all the systems
\[\begin{array}{ccc}\varphi_1&\psi_1&\chi_1\\ \varphi_2&\psi_2&\chi_2\\ \cdot&\cdot&\cdot\\ \varphi_\varrho&\psi_\varrho&\chi_\varrho\end{array}\]
and attend to the particular way in which \(p\), \(q\) vary within the bounds of each system, you have a complete and unique way of setting out the infinitely many irreducible solutions, with every operation considered in full generality.~---

In working out this problem in detail, I confined the investigation to the forms \(F(X,Y,Z)\) in which the coefficients of \(XZ\), \(YZ\), \(XY\) vanish. It follows that in this paper the complete solution of the following equation alone
\[aXX+a'YY+a''ZZ=0\text{ is given. ---}\]

\Head{\SecMark{D67-s1}{§ 1}§ 1.}
Let \(F(X,Y,Z)=aXX+a'YY+a''ZZ+2bYZ+2b'ZX+2b''XY\) be an indefinite ternary form, where \(a\), \(a'\), \(a''\), \(b\), \(b'\), \(b''\) denote integers with no common divisor. \NFolio{D67}{3}As everyone knows, an indefinite form is one that takes both positive and negative values, so that we can ask whether it represents zero.~---

Further, I assume that the determinant
\[D=abb+a'b'b'+a''b''b''-aa'a''-2bb'b''\]
is not zero, and by the adjoint form I mean the following:
\[G(U,V,W)=dUU+d'VV+d''WW+2eVW+2e'WU+2e''UV,\]
where
\[\begin{array}{lll}d=bb-a'a'';&d'=b'b'-aa'';&d''=b''b''-aa';\\ e=ab-b'b'';&e'=a'b'-bb'';&e''=a''b''-bb'.\text{ ---}\end{array}\]

Let me link the variables \(X\), \(Y\), \(Z\), \(U\), \(V\), \(W\) by these equations:
\[U=\frac{1}{2}\frac{\partial F}{\partial X};\quad V=\frac{1}{2}\frac{\partial F}{\partial Y};\quad W=\frac{1}{2}\frac{\partial F}{\partial Z}.\]
With these definitions the following equation holds:
\[G(U,V,W)=D\cdot F(X,Y,Z).\text{ ---}\tag{1}\]

If the three binary quadratic forms with integer coefficients
\[\varphi=\alpha xx+2\alpha'xy+\alpha''yy;\quad \psi=\beta xx+2\beta'xy+\beta''yy;\quad \chi=\gamma xx+2\gamma'xy+\gamma''yy\]
(in which the middle coefficient, as you can see, is assumed to be even), when substituted for \(X\), \(Y\), \(Z\) respectively in the form \(F\), satisfy the equation
\[F(\varphi,\psi,\chi)=0\tag{2}\]
identically in \(x\), \(y\), I call \((\varphi,\psi,\chi)\) a \emph{formal solution} of the equation \(F=0\). --- I shall now briefly set out the algebraic facts that follow from identity (2) and from which our arithmetical considerations must begin. --- This is very easily done.

For on setting
\[\left.\begin{aligned}X&=\alpha\xi+2\alpha'\eta+\alpha''\zeta\\ Y&=\beta\xi+2\beta'\eta+\beta''\zeta\\ Z&=\gamma\xi+2\gamma'\eta+\gamma''\zeta\end{aligned}\right\}\tag{3}\]
we have the equation
\[F(X,Y,Z)=2K(\eta\eta-\xi\zeta),\tag{4}\]
where
\[K=-\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha}\alpha''=2F(\alpha',\beta',\gamma').\]

Denote the determinant \(\Sigma\pm\alpha\beta'\gamma''\) by \(\delta\). The theorem that the determinant of a given form, multiplied by the square of the determinant of the substitution, equals the determinant of the transformed form, when applied to transformation (4), gives
\[K^3=2D\delta^2;\text{ hence, on setting: }-\frac{K}{\delta}=H\]
we have
\[K=\frac{2D}{H^2};\quad \delta=-\frac{2D}{H^3},\tag{5}\]
where \(H\) is a rational number by definition.~---

From the equations \(\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha}\alpha=0\) and \(\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha}\alpha'=0\) it follows that
\[\frac{1}{2}\frac{\partial F}{\partial\alpha}=c(\beta\gamma'-\gamma\beta');\quad \frac{1}{2}\frac{\partial F}{\partial\beta}=c(\gamma\alpha'-\alpha\gamma');\quad \frac{1}{2}\frac{\partial F}{\partial\gamma}=c(\alpha\beta'-\beta\alpha').\]
\NFolio{D67}{4}In the same way we find
\[\begin{array}{lll}\frac{\partial F}{\partial\alpha'}=c'(\beta\gamma''-\gamma\beta'');&\frac{\partial F}{\partial\beta'}=c'(\gamma\alpha''-\alpha\gamma'');&\frac{\partial F}{\partial\gamma'}=c'(\alpha\beta''-\beta\alpha''),\\ \frac{1}{2}\frac{\partial F}{\partial\alpha''}=c''(\beta'\gamma''-\gamma'\beta'');&\frac{1}{2}\frac{\partial F}{\partial\beta''}=c''(\gamma'\alpha''-\alpha'\gamma'');&\frac{1}{2}\frac{\partial F}{\partial\gamma''}=c''(\alpha'\beta''-\beta'\alpha'').\text{ ---}\end{array}\]

You can find the number \(c\) by multiplying the first three equations by \(\alpha''\), \(\beta''\), \(\gamma''\) respectively and adding them; this gives \(c=H\). The values of \(c'\), \(c''\) come out in the same way, namely:
\[c'=c''=c=H;\text{ so that you finally get:}\]
\[\left.\begin{array}{lll}\frac{1}{2}\frac{\partial F}{\partial\alpha}=H(\beta\gamma'-\gamma\beta');&\frac{1}{2}\frac{\partial F}{\partial\beta}=H(\gamma\alpha'-\alpha\gamma');&\frac{1}{2}\frac{\partial F}{\partial\gamma}=H(\alpha\beta'-\beta\alpha')\\ \frac{\partial F}{\partial\alpha'}=H(\beta\gamma''-\gamma\beta'');&\frac{\partial F}{\partial\beta'}=H(\gamma\alpha''-\alpha\gamma'');&\frac{\partial F}{\partial\gamma'}=H(\alpha\beta''-\beta\alpha'')\\ \frac{1}{2}\frac{\partial F}{\partial\alpha''}=H(\beta'\gamma''-\gamma'\beta'');&\frac{1}{2}\frac{\partial F}{\partial\beta''}=H(\gamma'\alpha''-\alpha'\gamma'');&\frac{1}{2}\frac{\partial F}{\partial\gamma''}=H(\alpha'\beta''-\beta'\alpha'').\end{array}\right\}\tag{6}\]

Here note that just as equations (6) follow from equation (4), so the latter follows from the former; you will easily convince yourself of this.~---

Solving equations (3) for \(\xi\), \(\eta\), \(\zeta\) and using equations (5), (6) gives
\[\begin{aligned}\frac{2D}{H^2}\xi&=-\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha''}X=-\Sigma U\alpha''\\ \frac{2D}{H^2}\eta&=+\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha'}X=+\Sigma U\alpha'\\ \frac{2D}{H^2}\zeta&=-\Sigma\frac{1}{2}\frac{\partial F}{\partial\alpha}X=-\Sigma U\alpha.\end{aligned}\]

Substituting these values in the equation \(G(U,\penalty300 V,\penalty300 W)=DF(X,\penalty300 Y,\penalty300 Z)=\frac{4D^2}{H^2}(\eta\eta-\xi\zeta)\) gives
\[G(U,V,W)=H^2\{(\alpha'U+\beta'V+\gamma'W)^2-(\alpha U+\beta V+\gamma W)(\alpha''U+\beta''V+\gamma''W)\}.\]

We at once deduce the relations
\[\begin{array}{lll}d=H^2(\alpha'\alpha'-\alpha\alpha'');&d'=H^2(\beta'\beta'-\beta\beta'');&d''=H^2(\gamma'\gamma'-\gamma\gamma'');\\ 2e=H^2(2\beta'\gamma'-\beta\gamma''-\gamma\beta'');&2e'=H^2(2\gamma'\alpha'-\alpha\gamma''-\gamma\alpha'');&2e''=H^2(2\alpha'\beta'-\alpha\beta''-\beta\alpha''),\end{array}\tag{7}\]
which show that the determinants of the binary forms \(\varphi\), \(\psi\), \(\chi\) stand in a square ratio to the numbers \(d\), \(d'\), \(d''\). The number \(H\) is characteristic of the solution \((\varphi,\psi,\chi)\) in that it determines the determinants of the forms \(\varphi\), \(\psi\), \(\chi\); \emph{I will therefore designate the solution \((\varphi,\psi,\chi)\) by \((H=H_0)\)}, so that, for example, a solution \((H=\pm 1)\) is one in which \(H=\pm 1\), and hence
\[\alpha'\alpha'-\alpha\alpha''=d,\ldots.\]

What we have proved shows that for a rational number \(H_0\) to belong to some formal solution \((\varphi,\psi,\chi)\), it must be such that the numbers
\[\frac{d}{H_0^2},\quad \frac{d'}{H_0^2},\quad \frac{d''}{H_0^2},\quad \frac{2e}{H_0^2},\quad \frac{2e'}{H_0^2},\quad \frac{2e''}{H_0^2},\quad \frac{2D}{H_0^2},\quad \frac{2D}{H_0^3}\]
are integers. If \(H_0\) has such a rational value, every solution \NFolio{D67}{5}\((H=\pm H_0)\) gives a substitution (3) that transforms \(F\) into \(\frac{4D}{H_0^2}(\eta\eta-\xi\zeta)\); conversely, any substitution
\[\begin{aligned}x&=\alpha\xi+\bar{\alpha}'\eta+\alpha''\zeta\\ y&=\beta\xi+\bar{\beta}'\eta+\beta''\zeta\\ z&=\gamma\xi+\bar{\gamma}'\eta+\gamma''\zeta\end{aligned}\]
that takes \(F\) into \(\frac{4D}{H_0^2}(\eta\eta-\xi\zeta)\) gives a solution \((H=\pm H_0)\):
\[\varphi=\alpha xx+2\frac{\bar{\alpha}'}{2}xy+\alpha''yy;\ldots.\]

For by the equations \(\frac{d}{H_0^2}=\left(\frac{\bar{\alpha}'}{2}\right)^2-\alpha\alpha'',\ldots,\) which plainly hold here too, the numbers \(\frac{\bar{\alpha}'}{2}\), \(\frac{\bar{\beta}'}{2}\), \(\frac{\bar{\gamma}'}{2}\) will be integers \(\alpha'\), \(\beta'\), \(\gamma'\); this observation will be useful to us in many places.~---

\Head{\SecMark{D67-s2}{§ 2}§ 2.}
If \((\varphi,\psi,\chi)\) is a formal solution of the equation \(F=0\), you can derive infinitely many other \emph{formal} solutions from it by changing the variables \(x\), \(y\) by the integer substitution \(x=\lambda x'+\mu y'\); \(y=\nu x'+\varrho y'\), where \(\lambda\varrho-\mu\nu=\pm 1\). Since it is clear from this that two such solutions \((\varphi,\psi,\chi)\), \((\varphi',\psi',\chi')\) cover the same system of solutions in integers, we shall say that the solutions \((\varphi,\psi,\chi)\), \((\varphi',\psi',\chi')\) \emph{belong to the same system}, or \emph{are equivalent.}~---

For formal solutions of the same system, \(H\) has the same or the opposite value according as the substitution that changes one solution into the other has determinant \(+1\) or \(-1\).

If two formal solutions are transformed one into the other by the substitution \(\left[\begin{array}{c}\lambda,\mu\\ \nu,\varrho\end{array}\right]\), where \(\lambda\), \(\mu\), \(\nu\), \(\varrho\) need not be integers, there is only one other substitution, \(\left[\begin{array}{c}-\lambda,-\mu\\ -\nu,-\varrho\end{array}\right]\), that transforms one into the other.~---

Thus if we are given two solutions \((\varphi,\psi,\chi)\), \((\varphi',\psi',\chi')\), the first of which is transformed into the other by a substitution not in integers, say \(\left[\begin{array}{cc}\sqrt{2},&1\\ 0&\frac{1}{\sqrt{2}}\end{array}\right]\), we know for certain that they do not belong to the same system.~---

Suppose we are given a form \(F_1(X_1,Y_1,Z_1)\) equivalent to the form \(F\), which is taken into \(F\) by the integer substitution \(X_1=\sigma X+\tau Y+\vartheta Z\); \(Y_1=\sigma'X+\tau'Y+\vartheta'Z\); \(Z_1=\sigma''X+\tau''Y+\vartheta''Z\), where \(\Sigma\pm\sigma\tau'\vartheta''=\pm 1\). From every formal solution \((\varphi,\psi,\chi)\) of the equation \(F=0\) we get a \emph{formal} solution \((\varphi_1,\psi_1,\chi_1)\) of the equation \(F_1=0\) by these formulas: \(\varphi_1=\Sigma\sigma\varphi\); \(\psi_1=\Sigma\sigma'\varphi\); \(\chi_1=\Sigma\sigma''\varphi\). And from these formulas we get all the formal solutions \((H=\pm H_0)\) of the equation \(F_1=0\) by putting for \((\varphi,\psi,\chi)\) all the solutions \((H=\pm H_0)\) of \(F=0\).~---

If \((\varphi,\psi,\chi)\), \((\varphi',\psi',\chi')\) are two solutions of the same system of \(F=0\), then by those formulas there correspond to them solutions \((\varphi_1,\psi_1,\chi_1)\), \((\varphi_1',\psi_1',\chi_1')\) of the equation \(F_1=0\) that belong to the same system.~---

Thus if in the next section we are to prove the theorem that there are only finitely many \NFolio{D67}{6}formal solutions \((H=\pm H_0)\) of the equation \(F=0\), we may transform the form \(F\) into an equivalent form \(F_1\) and prove the theorem for the transformed form.~---

\Head{\SecMark{D67-s3}{§ 3}§ 3.}
\Sp{Theorem}. \emph{The number of systems of formal solutions of the equation \(F=0\) that belong to one and the same characteristic number \(\pm H_0\) is either zero or finite.}~---

\Sp{Proof}. --- Any form \(F\) can be transformed into an equivalent form \(F_1\) in which one of the first three coefficients of the adjoint form \(G_1\), for example the third, \(d_1''\), has a negative value different from zero. By the equation \(\frac{d_1''}{H_0^2}=b_1''b_1''-a_1a_1'\), this makes \(a_1\) and \(a_1'\) nonzero and of the same sign. --- For if \(X,Y,Z\) and \(X_1,Y_1,Z_1\) are related by the equations of the preceding section, the variables \(U,V,W\) and \(U_1,V_1,W_1\) of the forms \(G\), \(G_1\) will satisfy the equations
\[U=\sigma U_1+\sigma'V_1+\sigma''W_1;\quad V=\tau U_1+\tau'V_1+\tau''W_1;\quad W=\vartheta U_1+\vartheta'V_1+\vartheta''W_1,\]
whence
\[d_1''=G(\sigma'',\tau'',\vartheta'').\]

But since \(F\) and \(G\) are indefinite forms, we can take \(\sigma''\), \(\tau''\), \(\vartheta''\) so that \(G(\sigma'',\tau'',\vartheta'')<0\) and these three numbers have no common divisor. This done, let the other coefficients of the substitution be chosen so that \(\Sigma\pm\sigma\tau'\vartheta''=\pm 1\); with these choices the substitution meets the requirement.~---

By the remark in the preceding section, we may assume in our proof that the form \(F\) is such that \(d''<0\), hence \(a\gtrless 0\), \(a'\gtrless 0\), with \(a\), \(a'\) of the same sign \(\pm\).~---

With this assumption we have the following identities (Disquisitiones arithmeticae, 271):
\[\left.\begin{aligned}F&=\frac{D}{d''}ZZ-\frac{d''}{a}\left(Y-\frac{e}{d''}Z\right)^2+a\left(X+\frac{b''}{a}Y+\frac{b'}{a}Z\right)^2\\ F&=\frac{D}{d''}ZZ-\frac{d''}{a'}\left(X-\frac{e'}{d''}Z\right)^2+a'\left(Y+\frac{b''}{a'}X+\frac{b}{a'}Z\right)^2.\end{aligned}\right\}\tag{1}\]

Let \((\varphi_1,\psi_1,\chi_1)\) be any formal solution \((H=\pm H_0)\) of \(F=0\), if one exists. Then \(\chi_1\) is a form of negative determinant \(\frac{d''}{H_0^2}\); according to Lagrange there is always a form equivalent to \(\chi_1\),
\[\chi=\gamma xx+2\gamma'xy+\gamma''yy,\]
for which the inequalities
\[\gamma\leqq\sqrt{-\frac{4}{3}\frac{d''}{H_0^2}};\quad \gamma'\leqq\sqrt{-\frac{1}{3}\frac{d''}{H_0^2}}\tag{2}\]
hold.

Let us apply the transformation that takes \(\chi_1\) into \(\chi\) to the solution \((\varphi_1,\psi_1,\chi_1)\). This takes the solution into an equivalent one \((\varphi,\psi,\chi)\); we put
\[\varphi=\alpha xx+2\alpha'xy+\alpha''yy;\quad \psi=\beta xx+2\beta'xy+\beta''yy.\]

With this done, by equation (4) of \Go{en-D67-s1}{§ 1} we have
\[F(\alpha,\beta,\gamma)=0,\quad F(\alpha',\beta',\gamma')=\frac{D}{H_0^2};\text{ ---}\]
and then, by formulas (1) of this section, \NFolio{D67}{7}\[\begin{aligned}-\frac{D}{d''}a\gamma\gamma&=-d''\left(\beta-\frac{e}{d''}\gamma\right)^2+a^2\left(\alpha+\frac{b''}{a}\beta+\frac{b'}{a}\gamma\right)^2\\ -\frac{D}{d''}a'\gamma\gamma&=-d''\left(\alpha-\frac{e'}{d''}\gamma\right)^2+a'^2\left(\beta+\frac{b''}{a'}\alpha+\frac{b}{a'}\gamma\right)^2\\ \frac{Da}{H_0^2}-\frac{D}{d''}a\gamma'\gamma'&=-d''\left(\beta'-\frac{e}{d''}\gamma'\right)^2+a^2\left(\alpha'+\frac{b''}{a}\beta'+\frac{b'}{a}\gamma'\right)^2\\ \frac{Da'}{H_0^2}-\frac{D}{d''}a'\gamma'\gamma'&=-d''\left(\alpha'-\frac{e'}{d''}\gamma'\right)^2+a'^2\left(\beta'+\frac{b''}{a'}\alpha'+\frac{b}{a'}\gamma'\right)^2.\end{aligned}\]

Since \(d''\) is \(<0\) and \(F\) is an indefinite form, the numbers \(Da\), \(Da'\) are positive. From the last equations, with the help of inequalities (2), we therefore derive the inequalities
\[\frac{4}{3}\frac{Da}{H_0^2}\geqq-d''\left(\beta-\frac{e}{d''}\gamma\right)^2;\quad \frac{4}{3}\frac{Da'}{H_0^2}\geqq-d''\left(\alpha-\frac{e'}{d''}\gamma\right)^2\tag{3}\]
\[\frac{4}{3}\frac{Da}{H_0^2}\geqq-d''\left(\beta'-\frac{e}{d''}\gamma'\right)^2;\quad \frac{4}{3}\frac{Da'}{H_0^2}\geqq-d''\left(\alpha'-\frac{e'}{d''}\gamma'\right)^2.\tag{4}\]
---

Now if you compare these inequalities with the equations
\[\alpha'\alpha'-\alpha\alpha''=\frac{d}{H_0^2};\quad \beta'\beta'-\beta\beta''=\frac{d'}{H_0^2};\quad \gamma'\gamma'-\gamma\gamma''=\frac{d''}{H_0^2},\]
you can see without any trouble that all the numbers \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\), \(\alpha''\), \(\beta''\), \(\gamma''\) lie within certain bounds.~---

But since a formal solution \((\varphi,\psi,\chi)\) of this kind is found in every system of solutions \((H=\pm H_0)\), the theorem is proved.~---

\ShortRule
If we apply this last transformation to the equation \(aXX+a'YY+a''ZZ=0\), in which the numbers \(a\), \(a'\), \(a''\) are pairwise relatively prime, are not all of the same sign, and have no square divisors, we get the following proposition:

In every system of formal solutions \((H=\pm 1)\) there is a solution \((\varphi,\psi,\chi)\) in which
\[\alpha\leqq\sqrt{\left(\frac{4}{3}a'a''\right)};\quad \beta\leqq\sqrt{\left(\frac{4}{3}a''a\right)};\quad \gamma\leqq\sqrt{\left(\frac{4}{3}aa'\right)},\]
where the parentheses indicate that absolute values are always to be taken.~---

Now in \Go{en-D67-s10}{§ 10} we shall show that if there is an irreducible solution \(\alpha_1\), \(\beta_1\), \(\gamma_1\) of that equation, there is also a formal solution \((\varphi_1,\psi_1,\chi_1)\) \((H=\pm 1)\) in which the forms \(\varphi_1\), \(\psi_1\), \(\chi_1\) have the numbers \(\alpha_1\), \(\beta_1\), \(\gamma_1\) as their first coefficients.

Since it follows from what we have proved that the same system to which the solution \((\varphi_1,\psi_1,\chi_1)\) belongs also contains a solution \((\varphi,\psi,\chi)\) in which \(\alpha\), \(\beta\), \(\gamma\) lie within those bounds, and since, further,
\[a\alpha\alpha+a'\beta\beta+a''\gamma\gamma=0,\]
we get the theorem:

If the equation \(aXX+a'YY+a''ZZ=0\), where the numbers \(a\), \(a'\), \(a''\) are pairwise relatively prime, have no square divisors, and are not all of the same sign \(\pm\), is solvable in integers, then it is already solved by numbers \(\alpha\), \(\beta\), \(\gamma\) within the bounds \NFolio{D67}{8}\[\alpha\leqq\sqrt{\left(\frac{4}{3}a'a''\right)};\quad \beta\leqq\sqrt{\left(\frac{4}{3}aa''\right)};\quad \gamma\leqq\sqrt{\left(\frac{4}{3}aa'\right)}.\]
This criterion plainly decides the question of solvability in every case at hand.~---

\Head{\SecMark{D67-s4}{§ 4}§ 4.}
Suppose we are given the equation \(aXX+a'YY+a''ZZ=0\) (which for brevity we shall henceforth denote by \([a,a',a'']=0\)), where we assume that \(a\), \(a'\), \(a''\) have no common divisor and are not all of the same sign. Its possible solutions in integers can be reduced entirely to the solutions of another equation \([p,p',p'']=0\), \emph{in which no two of the numbers \(p\), \(p'\), \(p''\) have a common divisor; for brevity we shall call such equations primary equations.}

For if we denote the common divisor of \(a'\) and \(a''\) by \(hgg\), that of \(a''\) and \(a\) by \(h'g'g'\), and that of \(a'\) and \(a\) by \(h''g''g''\), where \(h\), \(h'\), \(h''\) have no square divisors, it is clear that the possible solutions in integers have the forms
\[X=hgX_1;\quad Y=h'g'Y_1;\quad Z=h''g''Z_1,\]
where \(X_1\), \(Y_1\), \(Z_1\) are solutions of the equation
\[[b,b',b'']=0\]
if
\[b=\frac{ah}{h'h''g'^2g''^2};\quad b'=\frac{a'h'}{h''hg''^2g^2};\quad b''=\frac{a''h''}{hh'g^2g'^2}.\]
The determinant of this equation is
\[-bb'b''=-\frac{aa'a''}{hh'h''(gg'g'')^4},\]
and is therefore smaller than the determinant \(-aa'a''\) of the preceding one.~---

If the equation \([b,b',b'']=0\) is not primary, you can pass in the same way to the equation \([c,c',c'']=0\), where \(cc'c''<bb'b''\); and so on. --- As the determinants thus grow smaller and smaller, it is clear that by successive reduction we can link the first equation \([a,a',a'']=0\) to some primary equation \([p,p',p'']=0\) in such a way that, by the equations \(X=mX_0\); \(Y=m'Y_0\); \(Z=m''Z_0\), the solutions in integers of the first equation correspond in one and only one way to the solutions in integers \(X_0\), \(Y_0\), \(Z_0\) of the last. And you will easily convince yourself that \emph{to every irreducible solution \(X_0\), \(Y_0\), \(Z_0\) there corresponds an irreducible solution \(X\), \(Y\), \(Z\).}

From now on, therefore, we shall consider only primary equations, and we take up at once the question of formal solutions for them in which \(H=\pm 1\). For this reason we shall henceforth call these simply formal solutions, omitting the qualification \((H=\pm 1)\).

Since we proved in the theorem of \Go{en-D67-s3}{§ 3} that these formal solutions fall into a finite number of systems, the problem that can be posed for them is now fully defined: if any formal solutions exist at all, find all the systems, giving a solution \((\varphi_\lambda,\psi_\lambda,\chi_\lambda)\) to represent each one. Once this problem is solved, we shall show in §\Go{en-D67-s10}{§ 10}, 11 how it is connected with the original problem, which was to find all the irreducible solutions of a primary equation.

\Head{\SecMark{D67-s5}{§ 5}§ 5.}
Let \(\varphi=\alpha xx+2\alpha'xy+\alpha''yy\); \(\psi=\beta xx+2\beta'xy+\beta''yy\); \(\chi=\gamma xx+2\gamma'xy+\gamma''yy\) be a formal solution of the primary equation \NFolio{D67}{9}\[[a,a',a'']=0.\]
From \Go{en-D67-s1}{§ 1} we get the equation
\[aXX+a'YY+a''ZZ=4D(\eta\eta-\xi\zeta),\tag{1}\]
if \(X,Y,Z\) and \(\xi\), \(\eta\), \(\zeta\) are related by the equations
\[X=\alpha\xi+2\alpha'\eta+\alpha''\zeta;\quad Y=\beta\xi+2\beta'\eta+\beta''\zeta;\quad Z=\gamma\xi+2\gamma'\eta+\gamma''\zeta,\tag{2}\]
and further:
\[\left.\begin{array}{lll}a\alpha=\beta\gamma'-\gamma\beta';&a'\beta=\gamma\alpha'-\alpha\gamma';&a''\gamma=\alpha\beta'-\beta\alpha';\\ 2a\alpha'=\beta\gamma''-\gamma\beta'';&2a'\beta'=\gamma\alpha''-\alpha\gamma'';&2a''\gamma'=\alpha\beta''-\beta\alpha'';\\ a\alpha''=\beta'\gamma''-\gamma'\beta'';&a'\beta''=\gamma'\alpha''-\alpha'\gamma'';&a''\gamma''=\alpha'\beta''-\beta'\alpha'';\end{array}\right\}\tag{3}\]
\[\alpha'\alpha'-\alpha\alpha''=-a'a'';\quad \beta'\beta'-\beta\beta''=-a''a;\quad \gamma'\gamma'-\gamma\gamma''=-aa'.\tag{4}\]
We shall keep coming back to these formulas.~---

Note that \(H=+1\) has been assumed here, as we plainly may; for if \(H=-1\), we can take another solution of the same system in which \(H=+1\).~---

In particular, let us remember that the determinants of the forms \(\varphi\), \(\psi\), \(\chi\) are \(-a'a''\), \(-a''a\), \(-aa'\) respectively (4).

Let us denote the greatest common divisor of \(\alpha\), \(\alpha'\), \(\alpha''\) by \(l\), that of \(\beta\), \(\beta'\), \(\beta''\) by \(m\), and that of \(\gamma\), \(\gamma'\), \(\gamma''\) by \(n\), and put
\[\varphi=l\varphi_0;\quad \psi=m\psi_0;\quad \chi=n\chi_0,\]
so that \(\varphi_0\), \(\psi_0\), \(\chi_0\) are primitive forms (in the same sense as in the Disquisitiones arithmeticae, p. 226, 1863). Then we have:

\Sp{Theorem}. \emph{The numbers \(l\), \(m\), \(n\) have the forms:}
\[l=\mu\nu;\quad m=\nu\lambda;\quad n=\lambda\mu,\]
\emph{where \(\lambda\), \(\mu\), \(\nu\) are pairwise relatively prime and \((\varphi_0,\psi_0,\chi_0)\) is a formal solution of the primary equation:}
\[\left[\frac{a}{\lambda\lambda},\frac{a'}{\mu\mu},\frac{a''}{\nu\nu}\right]=0\]

\Sp{Proof}. It is clear that the three numbers \(l\), \(m\), \(n\) can always be represented in one and only one way in the form
\[l=\varrho\mu\nu\mathfrak{a};\quad m=\varrho\nu\lambda\mathfrak{b};\quad n=\varrho\lambda\mu\mathfrak{c},\]
where the numbers \(\lambda\), \(\mu\), \(\nu\) are pairwise relatively prime. The same holds for \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), and furthermore \(\mathfrak{a}\) is relatively prime to \(\lambda\), \(\mathfrak{b}\) to \(\mu\), and \(\mathfrak{c}\) to \(\nu\). What we must prove, then, is that \(\varrho=\mathfrak{a}=\mathfrak{b}=\mathfrak{c}=1\).~---

The numbers \(l^2\), \(m^2\), \(n^2\) divide the numbers \(a'a''\), \(a''a\), \(aa'\) respectively. No common divisor divides these three numbers, because \([a,a',a'']\) is a primary form; hence:
\[\varrho=1.\text{ ---}\]

Since \(aa'\), \(aa''\) are divisible by \(\lambda^2\) and \(a'\), \(a''\) are relatively prime, it follows that \(a\) is divisible by \(\lambda^2\); for the same reason \(a'\) is divisible by \(\mu^2\), and \(a''\) by \(\nu^2\).~---

Let \(\sigma l\) be the greatest common divisor of \(\alpha\), \(2\alpha'\), \(\alpha''\), \(\tau m\) that of \(\beta\), \(2\beta'\), \(\beta''\), and \(\vartheta n\) that of \(\gamma\), \(2\gamma'\), \(\gamma''\). Clearly the numbers \(\sigma\), \(\tau\), \(\vartheta\) can take no values other than 1 and 2. --- From equations (3) of this section we then deduce without any trouble the congruences
\[\sigma\frac{a}{\lambda^2}\mathfrak{a}\equiv 0\text{ mod }\mathfrak{b}\mathfrak{c};\quad \tau\frac{a'}{\mu^2}\mathfrak{b}\equiv 0\text{ mod }\mathfrak{c}\mathfrak{a};\quad \vartheta\frac{a''}{\nu^2}\mathfrak{c}\equiv 0\text{ mod }\mathfrak{a}\mathfrak{b}.\]

\NFolio{D67}{10}From these congruences it follows that the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), too, can take no values other than 1 and 2, since the numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are pairwise relatively prime, and the same holds for \(\frac{a}{\lambda^2}\), \(\frac{a'}{\mu^2}\), \(\frac{a''}{\nu^2}\).~---

Thus if 4 divides none of the numbers \(\frac{a}{\lambda^2}\), \(\frac{a'}{\mu^2}\), \(\frac{a''}{\nu^2}\), then since \(\frac{aa'}{\lambda^2\mu^2\mathfrak{c}^2}\), \(\frac{a'a''}{\mu^2\nu^2\mathfrak{a}^2}\), \(\frac{a''a}{\nu^2\lambda^2\mathfrak{b}^2}\) are integers, it follows that
\[\mathfrak{a}=\mathfrak{b}=\mathfrak{c}=1.\]

But if one of those numbers is divisible by 4, say \(\frac{a}{\lambda^2}\), then \(\frac{a'}{\mu^2}\), \(\frac{a''}{\nu^2}\) will be odd, and hence
\[\mathfrak{a}=1.\]

Now if \(\mathfrak{b}=1\), \(\mathfrak{c}=2\), then \(\tau\) would be \(=1\), because by hypothesis the determinant of the primitive form \(\psi_0\) is even, and one side of the equation
\[\frac{a'}{\mu^2}\psi_0^2=-\frac{a}{\lambda^2}\varphi_0^2-4\frac{a''}{\nu^2}\chi_0^2\]
would be identically divisible by 4 and the other would not.~---

In just the same way we show that the hypothesis \(\mathfrak{c}=1\), \(\mathfrak{b}=2\) must be rejected. Thus in this case too we are necessarily left with \(\mathfrak{a}=\mathfrak{b}=\mathfrak{c}=1\).

\ShortRule
Thus, since every formal solution of a primary equation is brought by the equations
\[\varphi=\mu\nu\varphi_0,\quad \psi=\nu\lambda\psi_0,\quad \chi=\lambda\mu\chi_0\]
to a solution \((\varphi_0,\psi_0,\chi_0)\) of another primary equation, in which the forms \(\varphi_0\), \(\psi_0\), \(\chi_0\) are primitive, we may restrict our considerations to formal solutions of this kind. We shall call such solutions \((\varphi_0,\psi_0,\chi_0)\) \emph{primitive}, and a system to which a primitive solution belongs a \emph{primitive system.} Now, to make a distinction, we call a solution
\[\varphi=\mu\nu\varphi_0,\quad \psi=\nu\lambda\psi_0,\quad \chi=\lambda\mu\chi_0\]
in which the numbers \(\lambda\), \(\mu\), \(\nu\) are not all \(=1\) a solution derived from the primitive solution \(\varphi_0\), \(\psi_0\), \(\chi_0\), and \emph{we say that it belongs to the order \(O(\lambda,\mu,\nu)\)}. We extend the same designation to the system to which \((\varphi,\psi,\chi)\) belongs.~---

If \((\varphi,\psi,\chi)\) is a primitive solution of the primary equation \((a,a',a'')=0\), at most one of the forms \(\varphi\), \(\psi\), \(\chi\) can be improperly primitive. For let us take the cases:

1) \(a\), \(a'\), \(a''\) are odd. If two of the forms \(\varphi\), \(\psi\), \(\chi\), say \(\varphi\), \(\psi\), were improperly primitive, then by the equation \(a\varphi^2+a'\psi^2+a''\chi^2=0\) the third would have the same character. It would follow that
\[-a'a''\equiv 1,\quad -a''a\equiv 1,\quad -aa'\equiv 1\text{ mod }4,\]
and these congruences plainly cannot all hold at once.~---

2) Let one of the numbers \(a\), \(a'\), \(a''\) be even, say \(a\). The forms \(\psi\), \(\chi\) will then be properly primitive, since their determinants \(-aa''\), \(-aa'\) are even.~---

\Head{\SecMark{D67-s6}{§ 6}§ 6.}
\Sp{Theorem}. \emph{If \((\varphi,\psi,\chi)\) is a primitive solution of the primary equation \([a,a',a'']=0\), you can find three numbers \(w\), \(w'\), \(w''\), uniquely determined when taken with respect to the moduli \(a\), \(a'\), \(a''\) respectively, such that the following congruences hold identically for all values of \(x\), \(y\):} \NFolio{D67}{11}\[\begin{array}{lll}w\psi\equiv a''\chi;&w\chi\equiv-a'\psi;&\text{mod }a.\\ w'\chi\equiv a\varphi;&w'\varphi\equiv-a''\chi;&\text{mod }a'\\ w''\varphi\equiv a'\psi;&w''\psi\equiv-a\varphi;&\text{mod }a''.\text{ ---}\end{array}\]

\Sp{Proof}. Here let us prove only that there is a number \(w\) satisfying the first two congruences; the argument for the others is clearly the same.~---

Since at any rate one of the forms \(\psi\), \(\chi\) is properly primitive, we may assume that \(\psi\) is.~---

We can then find three numbers \(\mathfrak{P}\), \(\mathfrak{Q}\), \(\mathfrak{R}\) such that \(\mathfrak{P}\beta+2\mathfrak{Q}\beta'+\mathfrak{R}\beta''=1\). This done, we claim that if we put
\[w=(\mathfrak{P}\gamma+2\mathfrak{Q}\gamma'+\mathfrak{R}\gamma'')a'',\]
the first two congruences are satisfied.~---

For you have
\[w\psi=(\mathfrak{P}\gamma+2\mathfrak{Q}\gamma'+\mathfrak{R}\gamma'')(\beta xx+2\beta'xy+\beta''yy)a''.\text{ ---}\]

But from the fundamental relations (3) of \Go{en-D67-s5}{§ 5} it follows that
\[\gamma\beta'\equiv\beta\gamma';\quad \gamma\beta''\equiv\beta\gamma'';\quad \gamma'\beta''\equiv\beta'\gamma''\text{ mod }a.\text{ ---}\]
Thus
\[\begin{aligned}w\psi&\equiv(\mathfrak{P}\beta+2\mathfrak{Q}\beta'+\mathfrak{R}\beta'')(\gamma xx+2\gamma'xy+\gamma''yy)a''\\ &\equiv a''\chi\text{ mod }a.\end{aligned}\]

This proves the first congruence.~---

Further, we have
\[w\chi\equiv a''(\mathfrak{P}\gamma+2\mathfrak{Q}\gamma'+\mathfrak{R}\gamma'')(\gamma xx+2\gamma'xy+\gamma''yy).\text{ ---}\]

If we read the individual relations given in identity (1) of \Go{en-D67-s5}{§ 5} as congruences mod \(a\), we get
\[\begin{gathered}a''\gamma\gamma\equiv-a'\beta\beta;\quad a''\gamma\gamma'\equiv-a'\beta\beta';\quad a''\gamma\gamma''\equiv-a'\beta\beta'';\\ a''\gamma'\gamma'\equiv -a'\beta'\beta';\quad a''\gamma''\gamma''\equiv-a'\beta''\beta''.\end{gathered}\]
If you take this into account in the equation given above, you will find
\[\begin{aligned}w\chi&\equiv-a'(\mathfrak{P}\beta+2\mathfrak{Q}\beta'+\mathfrak{R}\beta'')(\beta xx+2\beta'xy+\beta''yy)\\ &\equiv-a'\psi\text{ mod }a,\end{aligned}\]
which is the other congruence. Now that the existence of the number \(w\) has been proved, we can easily infer from the congruence
\[w\psi\equiv a''\chi\text{ mod }a\]
that this number is completely determined mod \(a\).~---

For if \(w_1\) is another number of the same kind, we will have
\[(w-w_1)\psi\equiv 0\text{ mod }a,\]
that is,
\[(w-w_1)\beta\equiv 0;\quad (w-w_1)2\beta'\equiv 0;\quad (w-w_1)\beta''\equiv 0\text{ mod }a,\]
and so
\[(w-w_1)(\mathfrak{P}\beta+2\mathfrak{Q}\beta'+\mathfrak{R}\beta'')\equiv w-w_1\equiv 0\text{ mod }a.\text{ ---}\]

\ShortRule
I. Multiplying the first two equations
\[w\psi\equiv a''\chi;\quad w\chi\equiv-a'\psi\text{ mod }a\]
by one another gives
\[(w^2+a'a'')\psi\chi\equiv 0\text{ mod }a.\]

\NFolio{D67}{12}From this, if \(a\) is odd, we get
\[w^2+a'a''\equiv 0\text{ mod }a,\]
because \(\psi\), \(\chi\) are primitive forms.

If \(a\) is even, both forms \(\psi\) and \(\chi\) are properly primitive, so in this case too we have
\[w^2+a'a''\equiv 0\text{ mod }a.\]

Just as in the case we have considered, we derive the congruences
\[w'^2+aa''\equiv 0\text{ mod }a';\quad w''^2+aa'\equiv 0\text{ mod }a''.\text{ ---}\]
It follows that if the primary equation \([a,a',a'']\) admits a primitive solution, then \(-a'a''\) is always a quadratic residue of \(a\), \(-aa''\) of \(a'\), and \(-aa'\) of \(a''\). --- Thus these relations among the numbers \(a\), \(a'\), \(a''\) give necessary conditions for the existence of primitive solutions of the primary equation \([a,a',a'']=0\).~---

II. Since by the theorem of this section every primitive solution \((\varphi,\psi,\chi)\) gives rise to a definite combination \(w\), \(w'\), \(w''\) of roots of the congruences
\[w^2+a'a''\equiv 0\text{ mod }a;\quad w'^2+aa''\equiv 0\text{ mod }a';\quad w''^2+aa'\equiv 0\text{ mod }a'',\]
we can associate the primitive solution \((\varphi,\psi,\chi)\) with the roots \(w\), \(w'\), \(w''\) by saying that \emph{the solution \((\varphi,\psi,\chi)\) belongs to the combination \((w,w',w'')\)}. --- And since all solutions \((\varphi',\psi',\chi')\) belonging to the same system as \((\varphi,\psi,\chi)\) plainly lead us to the same roots \(w\), \(w'\), \(w''\), we will also use the expression: \emph{the system \((\varphi,\psi,\chi)\) belongs to the combination \((w,w',w'')\).}

III. If a primitive system \((\varphi,\psi,\chi)\) belongs to the combination \((w,w',w'')\), the primitive system \((-\varphi,-\psi,-\chi)\) belongs to the same combination. --- Such systems of solutions are always different\Fn{(see \Go{en-D67-s2}{§ 2}).}, for the solutions \((\varphi,\psi,\chi)\), \((-\varphi,-\psi,-\chi)\) are transformed into each other by the substitution \(\left\{\begin{array}{cc}\sqrt{-1}&0\\ 0&\sqrt{-1}\end{array}\right\}\). The question is whether, besides the systems we have considered, \((\varphi,\psi,\chi)\), \((-\varphi,-\psi,-\chi)\), there can be other systems that belong to the same combination.~---

If 4 divides none of the numbers \(a\), \(a'\), \(a''\), you can always derive from these two more systems \((\varphi',\psi',\chi')\), \((-\varphi',-\psi',-\chi')\) that belong to the same combination.~---

For if you consider the modulus 2, there are three cases to distinguish:

1) \(\alpha\), \(\beta\), \(\gamma\) are even

2) \(\alpha''\), \(\beta''\), \(\gamma''\) are even.

3) \(\alpha+\alpha''\), \(\beta+\beta''\), \(\gamma+\gamma''\) are even. Each of these cases excludes the others; --- this is very easily seen from the formulas
\[2a\alpha'=\beta\gamma''-\gamma\beta'';\quad 2a'\beta'=\gamma\alpha''-\alpha\gamma'';\quad 2a''\gamma'=\alpha\beta''-\beta\alpha''\]
if you also take into account that \((\varphi,\psi,\chi)\) is a primitive solution.~---

If 4 divides none of the numbers \(a\), \(a'\), \(a''\), the system \((\varphi',\psi',\chi')\) is defined separately for each of cases 1), 2), 3). For \((\varphi',\psi',\chi')\) comes from \((\varphi,\psi,\chi)\) by the substitutions
\[\begin{vmatrix}\frac{1}{\sqrt{2}}&0\\ 0&\sqrt{2}\end{vmatrix},\quad \begin{vmatrix}\sqrt{2}&0\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix},\quad \begin{vmatrix}\sqrt{2}&\frac{1}{\sqrt{2}}\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix}\text{ respectively. ---}\]

\NFolio{D67}{13}Thus in each case you will have:
\[\arraycolsep=2.5pt\begin{array}{llll}\text{first:}&\varphi'=\left(\frac{\alpha}{2},\alpha',2\alpha''\right);&\psi'=\left(\frac{\beta}{2},\beta',2\beta''\right);&\chi'=\left(\frac{\gamma}{2},\gamma',2\gamma''\right).\\ \text{second:}&\varphi'=\left(2\alpha,\alpha',\frac{\alpha''}{2}\right);&\psi'=\left(2\beta,\beta',\frac{\beta''}{2}\right);&\chi'=\left(2\gamma,\gamma',\frac{\gamma''}{2}\right).\\ \text{third:}&\varphi'=\left(2\alpha,\alpha+\alpha',\alpha'+\frac{\alpha+\alpha''}{2}\right);&\psi'=\left(2\beta,\beta+\beta',\beta'+\frac{\beta+\beta''}{2}\right);&\chi'=\left(2\gamma,\gamma+\gamma',\gamma'+\frac{\gamma+\gamma''}{2}\right)\end{array}\]

It is easy to verify that the solution \((\varphi',\psi',\chi')\) defined in this way is primitive, and hence that the system \((\varphi',\psi',\chi')\) is primitive and belongs to the same combination \((w,w',w'')\).~---

But since each of the cases 1, 2, 3 excludes the others, you can see at once that only the substitutions corresponding to the individual cases lead us to formal solutions in integers.~---

If you start in the same way from the system \((\varphi',\psi',\chi')\) and look for a new one, you come back to the system \((\varphi,\psi,\chi)\), as you can see without any trouble.~---

Finally, if 4 divides one of the numbers \(a\), \(a'\), \(a''\), say \(a\), let us note only that the solution \((\varphi',\psi',\chi')\) defined above is not primitive, still assuming throughout that \((\varphi,\psi,\chi)\) is primitive.~---

We prove this for case 1), in which \(\alpha\), \(\beta\), \(\gamma\) are even.~---

Because of
\[-aa''=\beta'\beta'-\beta\beta'';\quad -aa'=\gamma'\gamma'-\gamma\gamma'',\]
\(\beta'\), \(\gamma'\) come out even too, and so \(\beta''\) and \(\gamma''\) are odd, for otherwise \((\varphi,\psi,\chi)\) would not be a primitive solution.~---

With this established, those equations plainly give
\[\beta\equiv 0,\quad \gamma\equiv 0\text{ mod }4,\]
from which it is clear that the forms \(\psi'\), \(\chi'\) defined under 1) are not primitive. In cases 2) and 3) we show in the same way that the solution \((\varphi',\psi',\chi')\) is not primitive.~---

Thus, except in the case \(D\equiv 0\text{ mod }4\), once we know a primitive system belonging to the combination \((w,w',w'')\), we know in all 4 such systems, opposite in pairs, that belong to the same combination. We call these four systems \emph{associated}.

In the case \(D\equiv 0\text{ mod }4\) we call the opposite systems \((\varphi,\psi,\chi)\), \((-\varphi,-\psi,-\chi)\) \emph{associated} as well.~---

You will find the justification for these designations in the next theorem.~---

\Head{\SecMark{D67-s7}{§ 7}§ 7.}
\Sp{Theorem}. \emph{If we are given \(\sigma\) associated primitive systems of solutions of the primary equation \([a,a',a'']=0\) (where by \Go{en-D67-s6}{§ 6} we generally have \(\sigma=4\), and in the case \(D\equiv 0\text{ mod }4\): \(\sigma=2\)) that belong to the combination \((w,w',w'')\), no systems besides these belong to the same combination \((w,w',w'')\).}~---

\Sp{Proof}. Let \((\varphi,\psi,\chi)\) be a formal solution taken from one of the given \(\sigma\) systems. We suppose that some primitive solution \((\varphi_1,\psi_1,\chi_1)\) belongs to the same combination \((w,w',w'')\), and we show that in the case \(D\equiv 0\text{ mod }4\) it is equivalent to one of the solutions \((\varphi,\psi,\chi)\), \((-\varphi,-\psi,-\chi)\), and in the remaining cases to one of the solutions \((\varphi,\psi,\chi)\), \((-\varphi,-\psi,-\chi)\), \((\varphi',\psi',\chi')\), \((-\varphi',-\psi',-\chi')\), where \((\varphi',\psi',\chi')\) is to be found from the definitions in \Go{en-D67-s6}{§ 6}.~---

\NFolio{D67}{14}By hypothesis the congruences
\[\begin{array}{lll}w\psi\equiv a''\chi\text{ mod }a;&w'\chi\equiv a\varphi\text{ mod }a';&w''\varphi\equiv a'\psi\text{ mod }a'';\\ w\psi_1\equiv a''\chi_1\text{ mod }a;&w'\chi_1\equiv a\varphi_1\text{ mod }a';&w''\varphi_1\equiv a'\psi_1\text{ mod }a''\end{array}\]
hold.

Let us bring into the calculation the linear expressions
\[\begin{array}{lll}X=\alpha\xi+2\alpha'\eta+\alpha''\zeta;&Y=\beta\xi+2\beta'\eta+\beta''\zeta;&Z=\gamma\xi+2\gamma'\eta+\gamma''\zeta;\\ X_1=\alpha_1\xi_1+2\alpha_1'\eta_1+\alpha_1''\zeta_1;&Y_1=\beta_1\xi_1+2\beta_1'\eta_1+\beta_1''\zeta_1;&Z_1=\gamma_1\xi_1+2\gamma_1'\eta_1+\gamma_1''\zeta_1.\end{array}\]

From these, just as before, we have
\[\begin{array}{lll}wY\equiv a''Z\text{ mod }a;&w'Z\equiv aX\text{ mod }a';&w''X\equiv a'Y\text{ mod }a'';\\ wY_1\equiv a''Z_1\text{ mod }a;&w'Z_1\equiv aX_1\text{ mod }a';&w''X_1\equiv a'Y_1\text{ mod }a'',\end{array}\]
whence, since \(a\), \(a'\), \(a''\) are pairwise relatively prime,
\[YZ_1-ZY_1\equiv 0\text{ mod }a;\quad ZX_1-XZ_1\equiv 0\text{ mod }a';\quad XY_1-YX_1\equiv 0\text{ mod }a''.\tag{1}\]
These congruences are to be taken as identities in \(\xi\eta\zeta\) and \(\xi_1\eta_1\zeta_1\).

Let us take from \Go{en-D67-s1}{§ 1}:
\[\begin{gathered}F(X,Y,Z)=4D(\eta\eta-\xi\zeta),\\ F(X_1,Y_1,Z_1)=4D(\eta_1\eta_1-\xi_1\zeta_1)\end{gathered}\]

Thus if the quantities \(\xi\), \(\eta\), \(\zeta\), \(\xi_1\), \(\eta_1\), \(\zeta_1\) are linked by the equations
\[X=X_1;\quad Y=Y_1;\quad Z=Z_1,\tag{2}\]
we will have
\[\eta\eta-\xi\zeta=\eta_1\eta_1-\xi_1\zeta_1.\tag{3}\]

Solving equations (2) gives, as in \Go{en-D67-s1}{§ 1}:
\[\left.\begin{aligned}2aa'a''\xi&=a\alpha''X_1+a'\beta''Y_1+a''\gamma''Z_1\\ 2aa'a''\eta&=-a\alpha'X_1-a'\beta'Y_1-a''\gamma'Z_1\\ 2aa'a''\zeta&=a\alpha X_1+a'\beta Y_1+a''\gamma Z_1\end{aligned}\right\}\tag{4}\]

Substituting for \(X_1\), \(Y_1\), \(Z_1\) their values expressed in \(\xi_1\), \(\eta_1\), \(\zeta_1\) gives
\[\left.\begin{aligned}\xi&=\lambda\xi_1+\mu\eta_1+\nu\zeta_1\\ \eta&=\lambda'\xi_1+\mu'\eta_1+\nu'\zeta_1\\ \zeta&=\lambda''\xi_1+\mu''\eta_1+\nu''\zeta_1\end{aligned}\right\},\tag{5}\]
where \(\lambda\), \(\mu\), \(\nu\ldots\) are rational numbers. We claim that these numbers \(\lambda\), \(\mu\), \(\nu\ldots\) have denominators at most 2. First we prove this for the numbers \(\lambda\), \(\mu\), \(\nu\), \(\lambda''\), \(\mu''\), \(\nu''\); then by (3) the same will hold for \(\lambda'\), \(\mu'\), \(\nu'\).~---

We say that the right-hand side of the first of equations (4), which we shall denote by the letter \(P\), is divisible by \(aa'a''\). For it is clear that
\[P\equiv a'\beta''Y_1+a''\gamma''Z_1\text{ mod }a,\]
so that
\[Pw\equiv a'a''(\gamma''Y_1-\beta''Z_1)\text{ mod }a.\]
Thus by (1), \(Pw\equiv 0\text{ mod }a\), and \(P\equiv 0\text{ mod }a\).~---

Similarly you can show that \(P\equiv 0\text{ mod }a'\), \(P\equiv 0\text{ mod }a''\), so that
\[P\equiv 0\text{ mod }aa'a''.\text{ ---}\]

This being so, the numbers \(\lambda\), \(\mu\), \(\nu\) have denominators at most 2; in the same way you can show that the numbers \(\lambda''\), \(\mu''\), \(\nu''\) have the same property.~---

\NFolio{D67}{15}Now it is not hard to prove that the substitution \(\begin{vmatrix}\lambda&\mu&\nu\\ \lambda'&\mu'&\nu'\\ \lambda''&\mu''&\nu''\end{vmatrix}\), which transforms the form \(\eta\eta-\xi\zeta\) into itself and whose numbers \(\lambda\), \(\mu\ldots\) have denominators at most 2, is covered by the following scheme:
\[\left.\begin{array}{lll}\lambda=\pm\frac{pp}{\tau};&\mu=\pm\frac{2pq}{\tau};&\nu=\pm\frac{qq}{\tau};\\ \lambda'=\pm\frac{pr}{\tau};&\mu'=\pm\frac{ps+qr}{\tau};&\nu'=\pm\frac{qs}{\tau};\\ \lambda''=\pm\frac{rr}{\tau};&\mu''=\pm\frac{2rs}{\tau};&\nu''=\pm\frac{ss}{\tau},\end{array}\right\}\tag{6}\]
where \(p\), \(q\), \(r\), \(s\) denote integers satisfying the equation
\[ps-qr=\pm\tau,\]
where \(\tau=1\), or \(=2\), and the last sign \(\pm\) does not depend on the sign \(\pm\) in formulas (6).~---

But equations (6) tell us nothing more than that the solution \((\varphi,\psi,\chi)\) is transformed into \((\varphi_1,\psi_1,\chi_1)\) by one of these four substitutions:
\[\begin{gathered}\begin{vmatrix}p&q\\ r&s\end{vmatrix}=\pm 1;\quad \begin{vmatrix}\sqrt{-1}p&\sqrt{-1}q\\ \sqrt{-1}r&\sqrt{-1}s\end{vmatrix}=\pm 1;\\ \begin{vmatrix}\frac{p}{\sqrt{2}}&\frac{q}{\sqrt{2}}\\ \frac{r}{\sqrt{2}}&\frac{s}{\sqrt{2}}\end{vmatrix}=\pm 1;\quad \begin{vmatrix}\frac{p}{\sqrt{-2}}&\frac{q}{\sqrt{-2}}\\ \frac{r}{\sqrt{-2}}&\frac{s}{\sqrt{-2}}\end{vmatrix}=\pm 1.\end{gathered}\]

If either of the first two substitutions applies, it is clear that \((\varphi_1,\psi_1,\chi_1)\) is contained either in the system \((\varphi,\psi,\chi)\) or in the system \((-\varphi,-\psi,-\chi)\).~---

The third substitution must have one of these three forms:
\[\begin{vmatrix}\frac{1}{\sqrt{2}}&0\\ 0&\sqrt{2}\end{vmatrix}E,\quad \begin{vmatrix}\sqrt{2}&0\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix}\cdot E,\quad \begin{vmatrix}\sqrt{2}&\frac{1}{\sqrt{2}}\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix}\cdot E,\]
where the letter \(E\) denotes a substitution of determinant \(\pm 1\).

It follows that this third substitution certainly does \emph{not} apply if \(D\equiv 0\text{ mod }4\); for in \Go{en-D67-s6}{§ 6} we showed that any of the substitutions
\[\begin{vmatrix}\frac{1}{\sqrt{2}}&0\\ 0&\sqrt{2}\end{vmatrix},\quad \begin{vmatrix}\sqrt{2}&0\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix},\quad \begin{vmatrix}\sqrt{2}&\frac{1}{\sqrt{2}}\\ 0&\frac{1}{\sqrt{2}}\end{vmatrix},\]
as soon as it is applied to a primitive solution, leads to a derived solution.~---

If \(D\) is not \(\equiv 0\text{ mod }4\), it necessarily follows from the definitions in \Go{en-D67-s6}{§ 6} that the solution \((\varphi_1,\psi_1,\chi_1)\) is contained in the system \((\varphi',\psi',\chi')\).

Similarly you can infer that the fourth substitution is impossible if \(D\equiv 0\text{ mod }4\), and that in the remaining cases it leads to the system \((-\varphi',-\psi',-\chi')\).~---

\NFolio{D67}{16}Let us denote by \(\omega\) the number of distinct odd primes that divide the determinant \(D=-aa'a''\) of the primary form \([a,a',a'']\).~---

If the conditions found in \Go{en-D67-s6}{§ 6} to be necessary for the existence of primitive formal solutions,
\[-a'a''Ra,\quad -a''aRa',\quad -aa'Ra'',\]
hold, the familiar theorems of the theory of quadratic congruences give \(2^{\omega+\eta}\) possible combinations \((w,w',w'')\) of roots of the congruences
\[-a''a'\equiv w^2\text{ mod }a,\quad -aa''\equiv w'^2\text{ mod }a',\quad -aa'\equiv w''^2\text{ mod }a'',\]
where
\[\begin{aligned}&\eta=0,\text{ if }D\text{ is odd, and if }D\equiv 2\text{ mod }4;\\ &\eta=1,\text{ if }D\equiv 4\text{ mod }8;\\ &\eta=2,\text{ if }D\equiv 0\text{ mod }8.\text{ ---}\end{aligned}\]

This raises the following questions:

1) Are the necessary conditions given in \Go{en-D67-s6}{§ 6}, I sufficient for the existence of primitive formal solutions, or not?

2) If they are sufficient, are there systems of primitive solutions for every one of the \(2^{\omega+\eta}\) possible combinations?

Theorem I of the next section will answer both questions.~---

\Head{\SecMark{D67-s8}{§ 8}§ 8.}
\Sp{Theorem} I. \emph{If an indefinite primary form \([a,a',a'']\) satisfies the conditions
\[-a'a''Ra,\quad -a''aRa',\quad -aa'Ra'',\]
and if \((w,w',w'')\) is any of the \(2^{\omega+\eta}\) possible combinations, there is always a primitive solution \((\varphi,\psi,\chi)\) of the equation \([a,a',a'']=0\) belonging to that combination.}~---

\Sp{Proof}. The proof of the theorem proceeds in the same way that Gauss proved Legendre's theorem, which we mentioned at the beginning of this paper.~---

But we need more care and caution than were needed there.~---

We distinguish the following cases\Fn{By the law of reciprocity in the theory of quadratic residues it is easy to show that cases 1, 2, 3 follow from the conditions \(-a'a''Ra\), \(-a''aRa'\), \(-aa'Ra''\). ---}:

1) \(a\), \(a'\), \(a''\) are odd; since \(a\equiv a'\equiv a''\text{ mod }4\) is impossible, we assume \(a\equiv-a'\equiv-a''\text{ mod }4\).~---

2) \(a\equiv 2\text{ mod }4\), \(a'\equiv-a''\text{ mod }8\).

3) \(a\equiv 2\text{ mod }4\), \(a+a'+a''\equiv 0\text{ mod }8\).~---

4) \(a\equiv 0\text{ mod }4\); let \(2^\varkappa\) be the highest power of 2 that divides \(a\). Now \(w^2+a'a''\) may or may not be divisible by \(2^{\varkappa+1}\), so we distinguish:

\(4\alpha)\) \(w^2+a'a''\equiv 0\text{ mod }2^{\varkappa+1}\); we can then choose \(w_0\equiv w\text{ mod }a\) so that
\[w_0^2+a'a''\equiv 0\text{ mod }2^{\varkappa+2}\]

\(4\beta)\) \(w^2+a'a''\) is not divisible \emph{by} \(2^{\varkappa+1}\); we can then choose \(w_0\equiv w\text{ mod }a\) so that in the equation
\[w_0^2+a'a''=n\cdot 2^\varkappa\]
the number \(n\) comes out \(\equiv 1\) or \(\equiv 3\text{ mod }4\), as we please.~---

We must first show that three numbers \(A\), \(B\), \(C\) can be found with no common \NFolio{D67}{17}divisor, such that the first, \(A\), is relatively prime to \(a'a''\), the second, \(B\), to \(a''a\), and the third, \(C\), to \(aa'\), and such that they satisfy the congruences
\[\left.\begin{array}{ll}Bw\equiv Ca'';&Cw\equiv-Ba'\text{ mod }a\\ Cw'\equiv Aa;&Aw'\equiv-Ca''\text{ mod }a'\\ Aw''\equiv Ba';&Bw''\equiv-Aa\text{ mod }a''\end{array}\right\}\tag{1}\]
\[aAA+a'BB+a''CC\equiv 0\text{ mod }4aa'a''.\text{ ---}\tag{2}\]

To do this, let us define the numbers \(A\), \(B\), \(C\) in cases 1), 2), 3) by the congruences
\[\begin{array}{ll}B\equiv\mathfrak{A}a'';&C\equiv w\mathfrak{A}\text{ mod }a.\\ C\equiv\mathfrak{B}a;&A\equiv w'\mathfrak{B}\text{ mod }a'\\ A\equiv\mathfrak{C}a';&B\equiv w''\mathfrak{C}\text{ mod }a'',\end{array}\tag{3}\]
where \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) denote numbers relatively prime to \(a\), \(a'\), \(a''\) respectively. This takes care of congruences (1), and \(A\) is relatively prime to \(a'a''\), and so on. But to satisfy congruence (2) as well, we must impose these additional conditions, which we can combine with congruences (3):

In case:

1) Either \(A\) is odd, \(B\) is odd, and \(C\) is even

or \(A\) is odd, \(B\) is even, and \(C\) is odd

In case:

2) \(A\) is even; here \(B\) and \(C\) are already odd by (3).

In case:

3) \(A\) is odd; here too \(B\) and \(C\) are odd by (3).

With these conditions in place, it is easy to see that the numbers defined in this way satisfy congruence (2).~---

If a common divisor divides the numbers \(A\), \(B\), \(C\), it is relatively prime to \(2aa'a''\). You can therefore discard this common factor, and the numbers \(A\), \(B\), \(C\) found in this way will then satisfy all the conditions.~---

In case \(4\alpha)\) let \(A\), \(B\), \(C\) be determined by the congruences
\[\begin{array}{ll}B\equiv\mathfrak{A}a'';&C\equiv w_0\mathfrak{A}\text{ mod }4a.\\ C\equiv\mathfrak{B}a;&A\equiv w'\mathfrak{B}\text{ mod }a'\\ A\equiv\mathfrak{C}a';&B\equiv w''\mathfrak{C}\text{ mod }a'',\end{array}\tag{4}\]
in which \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) have the same definition as above, and let \(A\) be even besides. --- It is clear at once that congruences (1), (2) have been taken care of. Any factor that \(A\), \(B\), \(C\) may happen to have in common can be removed just as before, and so the numbers still satisfy all the conditions.~---

In case \(4\beta)\) let \(A\), \(B\), \(C\) likewise be defined by congruences (4), where \(w_0\equiv w\text{ mod }a\) is to be chosen so that in the equation \(w_0^2+a'a''=n\cdot 2^\varkappa\) the number \(n\) satisfies the congruence
\[\frac{a}{2^\varkappa}+a''n\equiv 0\text{ mod }4.\text{ ---}\]

Any common divisor of \(A\), \(B\), \(C\) can be removed as before; the numbers so found then satisfy all the conditions.~---

We now start from the numbers \(A\), \(B\), \(C\) computed in this way.~---

The numbers \(Aa\), \(Ba'\), \(Ca''\) have no common divisor; moreover, in every case at most one of them is even.~---

Three numbers \(\lambda'\), \(\mu'\), \(\nu'\) can be found such that
\[Aa\lambda'+Ba'\mu'+Ca''\nu'=1.\tag{5}\]

\NFolio{D67}{18}Next let the six numbers \(\lambda\), \(\mu\), \(\nu\), \(\lambda''\), \(\mu''\), \(\nu''\) be chosen so that
\[2Aa=\mu''\nu-\nu''\mu;\quad 2Ba'=\nu''\lambda-\lambda''\nu;\quad 2Ca''=\lambda''\mu-\mu''\lambda,\tag{6}\]
with these additional conditions. They must be, in case:

1) \(\lambda\), \(\lambda''\) odd; and at the same time either \(\mu\), \(\mu''\) even and \(\nu\), \(\nu''\) odd, or \(\mu\), \(\mu''\) odd and \(\nu\), \(\nu''\) even, according as \(B\) is even and \(C\) odd, or \(B\) odd and \(C\) even.~---

In case:

2) \(\lambda\), \(\lambda''\) even; \(\mu\), \(\mu''\), \(\nu\), \(\nu''\) odd.

In case:

3) \(\lambda\), \(\lambda''\), \(\mu\), \(\mu''\), \(\nu\), \(\nu''\) odd.

In case:

\(4\alpha)\) \(\lambda\), \(\lambda''\) even, \(\mu\), \(\mu''\), \(\nu\), \(\nu''\) odd.

In case:

\(4\beta)\) \(\lambda\), \(\lambda''\), \(\mu\), \(\mu''\), \(\nu\), \(\nu''\) odd.~---

That equations (6) can be satisfied together with the additional conditions is clear from the lemma in the Disquisitiones arithmeticae, 279, if you give a little further thought to a few simple matters.~---

Now put
\[\left.\begin{array}{lll}A'=\mu'\nu''-\nu'\mu'';&B'=\nu'\lambda''-\lambda'\nu'';&C'=\lambda'\mu''-\mu'\lambda''\\ A''=\mu\nu'-\nu\mu';&B''=\nu\lambda'-\lambda\nu';&C''=\lambda\mu'-\mu\lambda'.\end{array}\right\}\tag{7}\]
Then, since \(\Sigma\pm\lambda\mu'\nu''=2\), it follows that
\[\begin{array}{lll}\lambda=Ba'C''-Ca''B'';&\mu=Ca''A''-AaC'';&\nu=AaB''-Ba'A''.\text{ ---}\\ \lambda''=Ca''B'-Ba'C';&\mu''=AaC'-Ca''A';&\nu''=Ba'A'-AaB'.\end{array}\tag{8}\]

If you substitute and pay close attention to the characters mod 2 and mod 4 of all the numbers involved, you will see that the following congruences hold:
\[\left.\begin{aligned}a\lambda\lambda+a'\mu\mu+a''\nu\nu&\equiv 0\text{ mod }4D\\ a\lambda\lambda''+a'\mu\mu''+a''\nu\nu''&\equiv 0\text{ mod }2D\\ a\lambda''\lambda''+a'\mu''\mu''+a''\nu''\nu''&\equiv 0\text{ mod }4D.\end{aligned}\right\}\tag{9}\]

Further, from (1) of this section the congruences
\[\left.\begin{array}{llll}\mu w\equiv\nu a'';&\nu w\equiv-\mu a';&\mu''w\equiv\nu''a'';&\nu''w\equiv-\mu''a'\text{ mod }a\\ \nu w'\equiv\lambda a;&\lambda w'\equiv-\nu a'';&\nu''w'\equiv\lambda''a;&\lambda''w'\equiv-\nu''a''\text{ mod }a'\\ \lambda w''\equiv\mu a';&\mu w''\equiv-\lambda a;&\lambda''w''\equiv\mu''a';&\mu''w''\equiv-\lambda''a\text{ mod }a''\end{array}\right\}\tag{10}\]
follow, as you can show by substituting the expressions (8).~---

Finally, it is clear that the numbers \(\lambda\), \(2\lambda'D\), \(\lambda''\) have no common divisor other than a power of 2. For by (7) the numbers \(\lambda\), \(\lambda'\), \(\lambda''\) have at most the common divisor 2; if the numbers \(\lambda\), \(\lambda''\) had an odd divisor in common with \(D=-aa'a''\), it would follow from (6) that \(B\) was not relatively prime to \(aa''\) or that \(C\) was not relatively prime to \(aa'\), contrary to the hypothesis.~---

Thus whenever \(\lambda\), \(\lambda''\) are odd, the numbers \(\lambda\), \(2\lambda'D\), \(\lambda''\) have no common divisor. You can establish the same for the numbers \(\mu\), \(2\mu'D\), \(\mu''\) whenever \(\mu\), \(\mu''\) are odd, and for the numbers \(\nu\), \(2\nu'D\), \(\nu''\) if \(\nu\), \(\nu''\) are odd.~---

Now let the form \(aXX+a'YY+a''ZZ\) be transformed by the substitution
\[\left\{\begin{array}{ccc}\lambda,&2\lambda'D,&\lambda''\\ \mu,&2\mu'D,&\mu''\\ \nu,&2\nu'D,&\nu''\end{array}\right\},\]
whose determinant is \(4D\).~---

\NFolio{D67}{19}By congruences (9) the transformed form takes the following form (retaining the notation of the Disquisitiones arithmeticae):
\[\left(\begin{array}{ccc}4Dm,&4Dm',&4Dm''\\ 2Dn,&2Dn',&2Dn''\end{array}\right)=2D\left(\begin{array}{ccc}2m,&2m',&2m''\\ n,&n',&n''\end{array}\right).\]

The form \(\left(\begin{array}{ccc}2m,\penalty300 &2m',\penalty300 &2m''\\ n,\penalty300 &n',\penalty300 &n''\end{array}\right)\) plainly has determinant 2 and is also identically divisible by 2, so by the Disquisitiones arithmeticae, 277. III, it is equivalent to the form \(\left(\begin{array}{ccc}0,\penalty300 &2,\penalty300 &0\\ 0,\penalty300 &1,\penalty300 &0\end{array}\right)\).~---

Thus there is a substitution \(\left\{\begin{array}{ccc}\sigma''&\tau''&\vartheta''\\ \sigma&\tau&\vartheta\\ \sigma'&\tau'&\vartheta'\end{array}\right\}\) which, when composed with the substitution \(\left\{\begin{array}{ccc}\lambda,\penalty300 &2\lambda'D,\penalty300 &\lambda''\\ \mu,\penalty300 &2\mu'D,\penalty300 &\mu''\\ \nu,\penalty300 &2\nu'D,\penalty300 &\nu''\end{array}\right\}\), transforms the form \(aXX+a'YY+a''ZZ\) into \(4D(\eta\eta-\xi\zeta)\).~---

By the final remark in \Go{en-D67-s1}{§ 1}, the composite substitution has the form
\[\left\{\begin{array}{ccc}\alpha,&2\alpha',&\alpha''\\ \beta,&2\beta',&\beta''\\ \gamma,&2\gamma',&\gamma''\end{array}\right\}\]
and gives the formal solution
\[\varphi=\alpha xx+2\alpha'xy+\alpha''yy;\quad \psi=\beta xx+2\beta'xy+\beta''yy;\quad \chi=\gamma xx+2\gamma'xy+\gamma''yy\]
of the equation
\[[a,a',a'']=0.\text{ ---}\]

\emph{This solution is primitive}. For since \(\Sigma\pm\sigma\tau'\vartheta''=\pm 1\), the greatest common divisor of \(\alpha\), \(2\alpha'\), \(\alpha''\) is the same as that of \(\lambda\), \(2\lambda'D\), \(\lambda''\); since this can only be a power of 2, and the determinant \(-a'a''\) of the form \(\varphi\) is always odd, the form \(\varphi\) is primitive. Likewise the common divisor of \(\beta\), \(2\beta'\), \(\beta''\) is the same as that of \(\mu\), \(2\mu'D\), \(\mu''\). So the form \(\psi\) might fail to be primitive only in the case \(a\equiv 0\text{ mod }4\); but then \(\mu\), \(\mu''\) are always odd, as we assumed above, so \(\psi\) is primitive even in this case. It is likewise clear that \(\chi\) is primitive.~---

It remains to show that the primitive formal solution \((\varphi,\psi,\chi)\) we have found belongs to the given combination \((w,w',w'')\), that is, that the congruences
\[\begin{array}{ll}w\psi\equiv a''\chi&w\chi\equiv-a'\psi\text{ mod }a.\\ w'\chi\equiv a\varphi&w'\varphi\equiv-a''\chi\text{ mod }a'\\ w''\varphi\equiv a'\psi&w''\psi\equiv-a\varphi\text{ mod }a''\end{array}\]
are satisfied.

We see this without any trouble by looking at congruences (10) and substituting for \(\alpha\), \(2\alpha'\ldots\) their expressions in \(\lambda\), \(\lambda',\ldots\).~---

We have thus found a primitive formal solution \((\varphi,\psi,\chi)\) that belongs to the given combination \((w,w',w'')\), as we claimed in the theorem.~---

\ShortRule
Now since, if the necessary conditions for the existence of primitive solutions hold, the number of combinations \((w,w',w'')\) is \(2^{\omega+\eta}\), since a primitive system is found for every combination, and since, finally, by the theorem of \Go{en-D67-s7}{§ 7}, \(\sigma\) primitive systems belong to every combination \((w,w',w'')\), we deduce:

\Sp{Theorem} II. \emph{If a primary form \([a,a',a'']\) is such that \(-a'a''Ra\), \(-a''aRa'\), \(-aa'Ra''\), then there are no more and no fewer than \(\sigma\cdot 2^{\omega+\eta}\) systems of primitive solutions of the equation \([a,a',a'']=0\), where \(\omega\) denotes the number of odd primes in \(D=-aa'a''\), and where:} \NFolio{D67}{20}\[\begin{aligned}&\sigma=2,\text{ if }D\equiv 0\text{ mod }4.\\ &\sigma=4,\text{ in the remaining cases. ---}\\ &\eta=0,\text{ if }D\text{ is odd, and if }D\equiv 2\text{ mod }4\\ &\eta=1,\text{ if }D\equiv 4\text{ mod }8.\\ &\eta=2,\text{ if }D\equiv 0\text{ mod }8.\text{ ---}\end{aligned}\]

\ShortRule
Among other examples, we have computed the primitive systems for the primary equation \([23,-15,7]=0\) chosen by Gauss in the Disquisitiones arithmeticae, 298, following the method set out in the proof.

The congruence \(15\cdot 7\equiv w^2\text{ mod }23\) has roots \(w=\pm 6\), the congruence \(-7\cdot 23\equiv w'^2\text{ mod }15\) has roots \(w'=\pm 7,\pm 2\), and the congruence \(15\cdot 23\equiv w''^2\text{ mod }7\) has roots \(w''=\pm 3\).~---

For the combination \(w=6\), \(w'=7\), \(w''=3\) four systems are represented by the formal solutions
\[\begin{array}{lll}\varphi=(8,9,-3);&\psi=(18,1,9);&\chi=(22,-9,-12);\\ \varphi'=(4,9,-6);&\psi'=(9,1,18);&\chi'=(11,-9,-24),\end{array}\]
together with their opposites.~---

For \(w=-6\), \(w'=7\), \(w''=3\) we find
\[\begin{array}{lll}\varphi=(2,-9,-12);&\psi=(22,13,15);&\chi=(-32,-21,-3);\\ \varphi'=(1,-9,-24);&\psi'=(11,13,30);&\chi'=(-16,-21,-6),\end{array}\]
together with their opposites.

For \(w=6\), \(w'=2\), \(w''=3\) we find
\[\begin{array}{lll}\varphi=(-2,9,12);&\psi=(6,1,27);&\chi=(-8,-9,33);\\ \varphi'=(-1,9,24);&\psi'=(3,1,54);&\chi'=(-4,-9,66),\end{array}\]
together with their opposites.~---

For \(w=-6\), \(w'=2\), \(w''=3\) we find
\[\begin{array}{lll}\varphi=(-8,1,13);&\psi=(10,-3,17);&\chi=(-2,19,-8);\\ \varphi'=(-4,1,26);&\psi'=(5,-3,34);&\chi'=(-1,19,-16),\end{array}\]
together with their opposites.~---

There is no need to write out the solutions for the remaining combinations, for they can be derived from these by a simple rule. If the system \((\varphi,\psi,\chi)\) belongs to \((w,w',w'')\), the system \((\varphi,-\psi,-\chi)\) will belong to \((w,-w',-w'')\). Thus all the others follow from the eight systems given by taking all combinations of signs; and this does indeed give the stated number of 64 different systems.~---

\Head{\SecMark{D67-s9}{§ 9}§ 9.}
What remains presents no difficulty: to decide whether a given primary equation admits formal solutions at all, in which orders they are to be sought, and how many different systems of solutions there are.~---

So we put
\[a=bc^2;\quad a'=b'c'^2;\quad a''=b''c''^2,\]
where \(b\), \(b'\), \(b''\) have no square factors.~---

\NFolio{D67}{21}Every formal solution can be represented in this form (\Go{en-D67-s5}{§ 5}):
\[\varphi=\mu\nu\varphi_0;\quad \psi=\nu\lambda\psi_0;\quad \chi=\lambda\mu\chi_0,\]
where \((\varphi_0,\psi_0,\chi_0)\) is a primitive solution of the equation \(\left[\frac{a}{\lambda^2},\frac{a'}{\mu^2},\frac{a''}{\nu^2}\right]=0\). From this we get the following necessary conditions for the existence of formal solutions:
\[-b'b''Rb,\quad -b''bRb',\quad -bb'Rb''.\text{ ---}\]

The conditions are sufficient because, when they hold, there is an order \(O(c,c',c'')\) of systems of solutions.~---

So we assume that those conditions are satisfied.~---

Let us split the number \(a\) as follows: \(a=bc_1^2c_2^2\), so that \(c_1\) contains those odd prime factors of which \(-b'b''\) is a residue, and \(c_2\) those odd factors of which \(-b'b''\) is a nonresidue. In addition, let the highest power of 2 that divides \(a\) and of which \(-b'b''\) is a residue be included in the factor \(bc_1^2\).~---

By the same rule we represent the numbers \(a'\), \(a''\) by the formulas \(a'=b'c_1'^2c_2'^2\); \(a''=b''c_1''^2c_2''^2\), and finally put \(bc_1^2=a_0\); \(b'c_1'^2=a_0'\); \(b''c_1''^2=a_0''\).

It is then plain that every formal solution \((\varphi,\psi,\chi)\) of \([a,a',a'']=0\) must take the form
\[\varphi=c_2'c_2''\varphi';\quad \psi=c_2''c_2\psi';\quad \chi=c_2c_2'\chi',\]
where \((\varphi',\psi',\chi')\) is a formal solution of the equation \([a_0,a_0',a_0'']=0\), which plainly satisfies the necessary and sufficient conditions for primitive solutions.~---

Further, the equation \([a_0,a_0',a_0'']=0\) generally has systems of solutions of derived orders. If \(f^2\) is any square divisor of the determinant \(-a_0a_0'a_0''\), then \(f^2\) has the form \(\lambda^2\mu^2\nu^2\), where \(\frac{a_0}{\lambda^2}\), \(\frac{a_0'}{\mu^2}\), \(\frac{a_0''}{\nu^2}\) are integers. The order \(O(\lambda,\mu,\nu)\) corresponds to the divisor \(f^2\); thus the number of orders of systems of the equation \([a_0,a_0',a_0'']=0\), and hence of the equation \([a,a',a'']=0\), equals the number of distinct divisors of \(c_1c_1'c_1''\).~---

In each order the number of systems can be computed by Theorem II of \Go{en-D67-s8}{§ 8}. Adding these numbers, you can see without difficulty that the total number \(\varrho\) of systems of formal solutions of the equations \([a_0,a_0',a_0'']=0\), \([a,a',a'']=0\) can be expressed as follows:
\[\varrho=4(\pi+1)(\pi'+1)\ldots,\text{ if: }-a_0a_0'a_0''=\pm p^\pi p'^{\pi'}\ldots\]
where \(p\), \(p',\ldots\) are distinct odd primes;
\[\varrho=4\varkappa(\pi+1)(\pi'+1)\ldots,\text{ if: }-a_0a_0'a_0''=\pm 2^\varkappa p^\pi p'^{\pi'}\ldots,\varkappa>0.\text{ ---}\]

\Head{\SecMark{D67-s10}{§ 10}§ 10.}
We have now attained the object we set out in \Go{en-D67-s4}{§ 4}, namely to find the formal solutions \((H=\pm 1)\) of a primary equation, if any exist. It remains to show how the problem we have solved is connected with the one we were given, so that we can set out the infinitely many irreducible solutions in integers in the sense described in the introduction.~---

It was shown in \Go{en-D67-s4}{§ 4} that the \emph{irreducible} solutions of any equation \([a,a',a'']\) are linked to the \emph{irreducible} solutions of the primary equation \([p,p',p'']=0\) by the equations
\[X=mX_0;\quad Y=m'Y_0;\quad Z=m''Z_0.\]

\NFolio{D67}{22}Let the given equation \([a,a',a'']=0\) therefore be primary.~---

If \((\alpha,\beta,\gamma)\) is an irreducible solution in integers, we say that \((\alpha,\beta,\gamma)\) belongs to the order \(O(\lambda,\mu,\nu)\) if the greatest common divisor of \(\beta\), \(\gamma=\lambda\), that of \(\gamma\), \(\alpha=\mu\), and that of \(\alpha\), \(\beta=\nu\).~---

Thus the numbers \(\alpha\), \(\beta\), \(\gamma\) take the forms
\[\alpha=\mu\nu\alpha_0,\quad \beta=\nu\lambda\beta_0,\quad \gamma=\lambda\mu\gamma_0,\]
and \((\alpha_0,\beta_0,\gamma_0)\) is a solution in integers of order \(O(1,1,1)\) of the primary equation \(\left[\frac{a}{\lambda^2},\frac{a'}{\mu^2},\frac{a''}{\nu^2}\right]=0\). Further, we have the following theorem:

\Sp{Theorem}. \emph{If \((\alpha,\beta,\gamma)\) is a solution in integers of the primary equation \([a,a',a'']=0\) of order \(O(\lambda,\mu,\nu)\), there is always one and no more than one system of formal solutions of the same order \(O(\lambda,\mu,\nu)\) that contains that solution.}~---

(If we say that the system \((\varphi,\psi,\chi)\) contains the solution \((\alpha,\beta,\gamma)\), we mean nothing more than that some integer values substituted for \(x\), \(y\) satisfy the equations
\[\varphi=\alpha,\quad \psi=\beta,\quad \chi=\gamma.\]
We also note that if
\[\varphi(p,q)=\alpha,\quad \psi(p,q)=\beta,\quad \chi(p,q)=\gamma,\]
the only other values that satisfy those equations are \(x=-p\), \(y=-q\); this follows because the determinant \(\Sigma\pm\alpha\beta'\gamma''=\pm 2aa'a''\) does not vanish. ---).

\Sp{Proof}. Let
\[\begin{array}{lll}\alpha=\mu\nu\alpha_0;&\beta=\nu\lambda\beta_0;&\gamma=\lambda\mu\gamma_0.\\ \frac{a}{\lambda^2}=a_0;&\frac{a'}{\mu^2}=a_0';&\frac{a''}{\nu^2}=a_0''.\text{ ---}\end{array}\]

We must show that the solution \((\alpha_0,\beta_0,\gamma_0)\) of the equation \([a_0,a_0',a_0'']=0\) is always contained in one and only one system of primitive solutions of the latter equation. If we take this claim to be true, it is clear that every such system contains formal solutions in which the forms \(\varphi_0\), \(\psi_0\), \(\chi_0\) have first coefficients \(\alpha_0\), \(\beta_0\), \(\gamma_0\) respectively. So it remains to show that such solutions \((\varphi_0,\psi_0,\chi_0)\) exist and are all equivalent.

Let us put \(\varphi_0=(\alpha_0,\alpha',\alpha'')\); \(\psi_0=(\beta_0,\beta',\beta'')\); \(\chi_0=(\gamma_0,\gamma',\gamma'')\).

We must show that the numbers \(\alpha'\), \(\beta'\), \(\gamma'\), \(\alpha''\), \(\beta''\), \(\gamma''\) can be chosen to satisfy the fundamental equations of \Go{en-D67-s5}{§ 5}, which define \((\varphi_0,\psi_0,\chi_0)\) as a formal solution of \([a_0,a_0',a_0'']=0\).~---

We have the equation
\[a_0\alpha_0\alpha_0+a_0'\beta_0\beta_0+a_0''\gamma_0\gamma_0=0.\tag{1}\]

First I say that the three equations
\[a_0\alpha_0=\beta_0\gamma'-\gamma_0\beta';\quad a_0'\beta_0=\gamma_0\alpha'-\alpha_0\gamma';\quad a_0''\gamma_0=\alpha_0\beta'-\beta_0\alpha'\tag{2}\]
can be satisfied by integers \(\alpha'\), \(\beta'\), \(\gamma'\).~---

For the congruence \(\gamma_0\alpha'\equiv a_0'\beta_0\text{ mod }\alpha_0\) can be solved for \(\alpha'\), since \(\gamma_0\) is relatively prime to \(\alpha_0\); so we find numbers \(\alpha'\), \(\gamma'\) such that
\[a_0'\beta_0=\gamma_0\alpha'-\alpha_0\gamma'.\]

From (1) we get
\[a_0'\beta_0\beta_0+a_0''\gamma_0\gamma_0\equiv 0\text{ mod }\alpha_0,\]
or, since \(\beta_0\), \(\gamma_0\) are relatively prime to \(\alpha_0\): \NFolio{D67}{23}\[\begin{aligned}a_0'\beta_0&\equiv-a_0''\frac{\gamma_0\gamma_0}{\beta_0}\text{ mod }\alpha_0;\text{ therefore:}\\ \gamma_0\alpha'&\equiv-a_0''\frac{\gamma_0\gamma_0}{\beta_0}\text{ mod }\alpha_0,\text{ or again:}\\ \beta_0\alpha'+a_0''\gamma_0&\equiv 0\text{ mod }\alpha_0.\text{ ---}\end{aligned}\]

Thus there is a number \(\beta'\) that satisfies the equation
\[a_0''\gamma_0=\alpha_0\beta'-\beta_0\alpha'.\]
---

The three numbers \(\alpha'\), \(\beta'\), \(\gamma'\) thus found satisfy the first two equations (2); but it follows at once from (1) that the same numbers satisfy the third equation (2).~---

Finally, multiplying the last two equations (2) by one another gives
\[\begin{gathered}\beta_0\gamma_0(a_0'a_0''+\alpha'\alpha')\equiv 0\text{ mod }\alpha_0.\text{ Similarly we get:}\\ \gamma_0\alpha_0(a_0''a_0+\beta'\beta')\equiv 0\text{ mod }\beta_0.\\ \alpha_0\beta_0(a_0a_0'+\gamma'\gamma')\equiv 0\text{ mod }\gamma_0\end{gathered}\]

So we also find three numbers \(\alpha''\), \(\beta''\), \(\gamma''\) that give
\[-a_0'a_0''=\alpha'\alpha'-\alpha_0\alpha'';\quad -a_0''a_0=\beta'\beta'-\beta_0\beta'';\quad -a_0a_0'=\gamma'\gamma'-\gamma_0\gamma''.\tag{3}\]

It is now very easy to verify that the six equations (2) and (3) define \((\varphi_0,\psi_0,\chi_0)\) as a formal solution.~---

Besides the numbers \(\alpha'\), \(\beta'\), \(\gamma'\) already found, plainly the only numbers that satisfy equations (2) are
\[\alpha'+t\alpha_0,\quad \beta'+t\beta_0,\quad \gamma'+t\gamma_0,\]
from which it is clear that all the solutions \((\varphi_0,\psi_0,\chi_0)\) are equivalent.

Finally, we see that the one system we have found is primitive, because the solution \(\alpha_0\), \(\beta_0\), \(\gamma_0\) it contains is of order \(O(1,1,1)\).~---

\Head{\SecMark{D67-s11}{§ 11}§ 11.}
Now that we have gathered all the systems of solutions
\[\begin{array}{ccc}(\varphi_1&\psi_1&\chi_1)\\ (\varphi_2&\psi_2&\chi_2)\\ \cdot&\cdot&\cdot\\ (\varphi_\varrho&\psi_\varrho&\chi_\varrho),\end{array}\tag{1}\]
it is clear from the theorem of \Go{en-D67-s10}{§ 10} that we have all the irreducible solutions of the primary equation \([a,a',a'']=0\), and likewise that any solution \((\alpha,\beta,\gamma)\) of that kind is contained in only one system \emph{of the corresponding order}. Finally, that solution has only one representation in the corresponding system, unless we count the opposite representations \(x\), \(y\); \(-x\), \(-y\) as different.~---

From this we conclude:

\emph{If we restrict the range of the numbers \(x\), \(y\) within each solution \((\varphi,\psi,\chi)\) of scheme (1)} so that, \emph{when this formal solution belongs to the order \(O(\lambda,\mu,\nu)\), the solutions in integers that it represents are irreducible and of that same order \(O(\lambda,\mu,\nu)\), then scheme (1) gives a unique and complete survey of the irreducible solutions.}~---

The following shows how to restrict the range of the numbers \(x\), \(y\).

\Sp{Theorem}. \emph{If \((\varphi,\psi,\chi)\) is a primitive solution of the primary equation \([a,a',a'']=0\), and we seek representations \(x\), \(y\) of solutions in integers of order \(O(1,1,1)\), the necessary and sufficient conditions are that the numbers \(x\), \(y\) be relatively prime and lie in the range of the following \(2D\varphi(2D)\) pairs of congruences:} \NFolio{D67}{24}\[x\equiv I_\lambda,\quad y\equiv J_\lambda\text{ mod }2D;\text{ ---}\]
\emph{where \(\varphi\) denotes the function that gives the number of numbers smaller than and relatively prime to a given number.}~---

\Sp{Proof}. To get through the proof, so to speak, in a single stroke, we assume that if one of the forms \(\varphi\), \(\psi\), \(\chi\) is improperly primitive, it is \(\varphi\) that has this character, and that if all are properly primitive (which is possible only if one of the numbers \(a\), \(a'\), \(a''\) is even), then \(a\) is even.~---

The first part of the theorem, which says that the numbers \(x\), \(y\) must be relatively prime, is clear in itself.~---

Now we suppose that the numbers \(x\), \(y\) are restricted by the condition that the numbers represented, \(\varphi\), \(\psi\), \(\chi\), are pairwise relatively prime.

Solving the equations
\[\begin{aligned}\varphi&=\alpha xx+2\alpha'xy+\alpha''yy.\\ \psi&=\beta xx+2\beta'xy+\beta''yy.\\ \chi&=\gamma xx+2\gamma'xy+\gamma''yy\text{ for }xx,xy,yy\end{aligned}\]
gives
\[\left.\begin{aligned}2aa'a''xx&=a\alpha''\varphi+a'\beta''\psi+a''\gamma''\chi\\ -2aa'a''xy&=a\alpha'\varphi+a'\beta'\psi+a''\gamma'\chi\\ 2aa'a''yy&=a\alpha\varphi+a'\beta\psi+a''\gamma\chi.\end{aligned}\right\}\tag{1}\]

Further, by hypothesis
\[a\varphi\varphi+a'\psi\psi+a''\chi\chi=0.\tag{2}\]

Now we say that:

I) \(\psi\) is relatively prime to \(2aa''\); for otherwise, by (2), \(\psi\), \(\varphi\) or \(\psi\), \(\chi\) would have common factors.~---

II) \(\chi\) is relatively prime to \(a'\), for similar reasons.~---

Further, we say that if, conversely, the range of the relatively prime numbers \(x\), \(y\) is restricted so that conditions I and II hold, then the solution represented, \(\varphi\), \(\psi\), \(\chi\), is the one we were looking for.~---

For first of all the numbers \(\varphi\), \(\psi\), \(\chi\) have no common divisor; if there were one, by (1) it would also divide \(2aa'a''\). This cannot happen, because we assumed that \(\psi\) is relatively prime to \(2aa''\) and \(\chi\) to \(a'\).~---

Thus by (2) a common divisor of \(\psi\), \(\chi\) would divide \(a\), contrary to I; a common divisor of \(\chi\), \(\varphi\) would divide \(a'\), contrary to II; and finally, a common factor of \(\varphi\), \(\psi\) would divide \(a''\), contrary to I.~---

By a familiar lemma that occurs very often in the investigations of the illustrious Dirichlet, condition I is met by the following \(2aa''\varphi(2aa'')\) pairs of congruences:
\[x\equiv i_\mu\quad y\equiv j_\mu\text{ mod }2aa'',\]
for their modulus \(2aa''\) is twice the determinant of the form \(\psi\). Similarly, condition II is met by the following \(a'\varphi(a')\) pairs of congruences:
\[x\equiv i_\nu'\quad y\equiv j_\nu'\text{ mod }a'.\]

Since \(a'\) and \(2aa''\) are relatively prime, the two systems of pairs of congruences can plainly be combined into \(2D\varphi(2D)\) congruences:
\[x\equiv I_\lambda\quad y\equiv J_\lambda\text{ mod }2D.\text{ ---}\]
These give the restrictions on the range of \(x\), \(y\) that we spoke of in the theorem.

To find the necessary restrictions on the variables \(x\), \(y\) in a solution of order \(O(\lambda,\mu,\nu)\), notice that if you want the formal solution \NFolio{D67}{25}\[\varphi=\mu\nu\varphi_0,\quad \psi=\nu\lambda\psi_0,\quad \chi=\lambda\mu\chi_0\]
to give a solution in integers of order \(O(\lambda,\mu,\nu)\):

1) the solution in integers \(\varphi_0\), \(\psi_0\), \(\chi_0\) must be of order \(O(1,1,1)\), which is ensured by the congruences we gave in the theorem.~---

2) \(\varphi_0\) and \(\lambda\), \(\psi_0\) and \(\mu\), and \(\chi_0\) and \(\nu\) must be relatively prime in pairs. This too is ensured by linear congruences, which must be compared with the first ones, but which we may leave aside here.~---

Although we have carried out everything we promised at the beginning of this paper, we freely concede that we have left out much that one might want in an account of the method. --- Let us note here, at least, that we have proved the theorems of \Go{en-D67-s8}{§ 8} by a second proof based on complete induction, and that we have found methods that lead by a much simpler route to all primitive solutions of primary equations.~---

\ShortRule
\NFolio{D67}{26}\InnerTitle{Life.}
\noindent I, \Sp{Georg Cantor}, was born in March 1845 in St. Petersburg, to \Sp{Georg} and Maria, née \Sp{Böhm}. My father, a Copenhagen merchant, had moved there. --- I am a Protestant. After receiving my first schooling at St. Peter's School, I went to Germany with my parents as a boy of eleven.~---

In Darmstadt I attended the Realschule and then the polytechnic school for four years. These schools flourished under their director, the late Prof. Dr. \Sp{Külp}, and in 1862 I received my school-leaving certificate there.

Toward the winter of that year I went to Zurich, but was called back as early as the beginning of spring 1863 by the death of my father, whose memory I shall cherish all my life. In the fall of the same year I was admitted to the Friedrich Wilhelm University by its rector, His Magnificence \Sp{Beseler}, and enrolled in the faculty of philosophy by the distinguished dean \Sp{Müllenhoff}.~---

For eight semesters I devoted myself to mathematics, almost the whole time in Berlin, except that I spent the summer semester of 1866 at the Georgia Augusta in Göttingen. In Berlin I heard lectures by the illustrious men \Sp{Arndt}, \Sp{Dove}, Kronecker, Kummer, Magnus, \Sp{Trendelenburg}, and Weierstrass; in Göttingen by the illustrious men Lotze, \Sp{Minnigerode}, \Sp{Schering}, and Weber.~---

For four semesters I took part in the exercises of the mathematical seminar run by Kummer and Weierstrass.~---

To all these men, to whom I owe so much, and above all to Kronecker, Kummer, and Weierstrass, who helped a beginner with the greatest kindness, I give the fullest thanks I can.~---

This past year I applied myself to the Disquisitiones arithmeticae of the celebrated Gauss and the number theory of the celebrated Legendre, from which I drew the subject of my dissertation.~---

\ShortRule
\InnerTitle{Theses.}
I. In arithmetic, purely arithmetical methods are far superior to analytic ones.~---

II. Whether space and time have absolute reality cannot be decided, because of the very nature of the dispute.

III. In mathematics the art of asking a question must be valued more highly than that of answering it.~---

\UnitStart{Z13}{1}{1868. Two Theorems on Quadratic Forms}{1}
\Source{Zeitschrift für Mathematik und Physik 13 (1868), pp. 259–261}
\NFolio{Z13}{259}\ChapTitle{XII. Two Theorems from the Theory of Binary Quadratic Forms.}
In his inaugural dissertation “\emph{de aequationibus secundi gradus indeterminatis},”\Qm{1}\Qt{1}{“On Indeterminate Equations of the Second Degree”} Göpel derives from the continued fraction expansion of the square roots of integers some interesting theorems on certain representations of the form \(x^2 - Dy^2\), when \(D\) is a prime of the form \(8n + 3\) or \(8n + 7\), or twice such a prime.

Jacobi gives an account of this work in a note on Göpel in vol. 35 of Crelle’s Journal. I must refer to it here, since the booklet just mentioned is unlikely to be found through booksellers.

The aim here is to show how these theorems can be proved simply and without the aid of continued fractions, and freed in the process from certain restrictions that go with that method. To this end we prove the following theorems I and II, which, as anyone can verify, include Göpel’s corresponding theorems.

I. If \(D = p\) or \(D = 2p\) and \(p\) is a prime of the form \(8n + 3\), and if \(\varphi\), \(\psi\) denote one of the representations of the number \(D\) in the form \(D = \varphi^2 + 2\psi^2\) in which \(\psi \equiv 1 \text{ \emph{mod.} } 4\) when \(D = p\), and \(\psi \equiv 1\) or \(\equiv 3 \text{ \emph{mod.} } 8\) when \(D = 2p\), then the form \((-2\psi, \varphi, \psi)\) is equivalent to the form \((1, 0, -D)\).

\NFolio{Z13}{260}\Sp{Proof}. We rely on a theorem of Legendre, which can be found, among other places, in his “\emph{Théorie des nombres, tome I} § VII,” and according to which the number \(-2\) can always be represented in the form (1) \(-2 = s^2 - Dt^2\) when \(D\) has one of the values specified in our theorem.

The form \((Dt, s, t)\) obtained from these numbers \(s\), \(t\) has determinant \(-2\) by (1), and so, by a well-known theorem in the theory of quadratic forms, it is equivalent to the form \((1, 0, 2)\).

So if \(\begin{vmatrix} \alpha, & \gamma \\ \beta, & \delta \end{vmatrix}\) is a substitution that takes the latter form to the former, we have:
\[Dt = \alpha^2 + 2\beta^2, \quad s = \alpha\gamma + 2\beta\delta, \quad t = \gamma^2 + 2\delta^2. \tag{2}\]

We now claim that the substitution \(\begin{vmatrix} \alpha, & \beta \\ \gamma, & \delta \end{vmatrix}\), obtained from the first by interchanging \(\beta\) and \(\gamma\), takes the form \((1, 0, -D)\) to one of the two forms \((-2\psi, \varphi, \psi)\), \((-2\psi, -\varphi, \psi)\).

For if we denote the transformed form by \((a, b, c)\), we have
\[a = \alpha^2 - D\gamma^2, \quad b = \alpha\beta - D\gamma\delta, \quad c = \beta^2 - D\delta^2,\tag{3}\]
and from (2) we find that
\[a = -2c. \tag{4}\]
When \(D = p\), \(b\) is odd, \(c\) is odd, and
\[c = \beta^2 - D\delta^2 \equiv \beta^2 + \delta^2 \equiv 1 \text{ \emph{mod.} } 4.\]
When \(D = 2p\), \(b\) is even, \(c\) is odd, and
\[c \equiv \beta^2 + 2\delta^2 \equiv 1 \text{ or } \equiv 3 \text{ \emph{mod.} } 8.\]

Now since \(D = b^2 - ac\), it follows from (4) that
\[D = b^2 + 2c^2.\]
From this we see that \(b\), \(c\) give one of the representations \(\varphi\), \(\psi\) meant in the theorem, and that, since the only representation besides \(\varphi\), \(\psi\) is \(-\varphi\), \(\psi\), we have \(b = \pm\varphi\), \(c = \psi\).

Thus, in every case, the form \((1, 0, -D)\) and one of the forms
\[(-2\psi, \varphi, \psi), \quad (-2\psi, -\varphi, \psi) \text{ are equivalent},\]
from which, since the two forms are equivalent to each other, the theorem follows.

II. If \(D = p\) or \(= 2p\) and \(p\) is a prime of the form \(8n + 7\), and if \(\varphi\), \(\psi\) denote any one of the infinitely many representations of the number \(D\) in the form
\[D = \varphi^2 - 2\psi^2, \text{ in which } \psi \equiv 1 \text{ \emph{mod.} } 4 \text{ when } D = p,\]
and \(\psi \equiv 1\) or \(\equiv 3 \text{ \emph{mod.} } 8\) when \(D = 2p\), then the form \((2\psi, \varphi, \psi)\) is always equivalent to the form \((1, 0, -D)\).

\Sp{Proof}. Here, according to the same source we cited in the proof of I, the number \(+2\) can always be represented in the form
\[+2 = s^2 - Dt^2.\]

\NFolio{Z13}{261}The form \((Dt, s, t)\) has determinant 2 and, according to the theory of quadratic forms, is equivalent to the form \((1, 0, -2)\).

If we now write a substitution that takes the latter form to the former as \(\begin{vmatrix} \alpha & \gamma \\ \beta & \delta \end{vmatrix}\), we find, much as in the proof of I, that the substitution \(\begin{vmatrix} \alpha & \beta \\ \gamma & \delta \end{vmatrix}\) takes the form \((1, 0, -D)\) to a form \((a, b, c)\) in which \(a = 2c\) and in which, moreover, \(c\) satisfies the congruence conditions on \(\psi\).

Now since \(D = bb - 2cc\), it follows first that there is a representation \(b = \varphi_0\), \(c = \psi_0\) of the number \(D\) in the form \(D = \varphi\varphi - 2\psi\psi\) such that the forms \((1, 0, -D)\) and \((2\psi_0, \varphi_0, \psi_0)\) are equivalent.

But the other representations \(\varphi\), \(\psi\) are derived, as we can see from the theory of quadratic forms of determinant 2, from a single representation \(\varphi_0\), \(\psi_0\) by the formulas \(\varphi = \pm\varphi_0 u + 2v\psi_0\), \(\psi = \psi_0 u \pm \varphi_0 v\) (1), in which \(u\), \(v\) give a solution of the equation
\[u^2 - 2v^2 = 1\]
with \(u\) positive.

The numbers \(u\), \(v\) are in turn of the forms
\[u = \omega^2 + 2\eta^2, \quad v = 2\omega\eta,\]
where \(\omega\), \(\eta\) are to be taken as a solution of one of the two equations
\[\omega^2 - 2\eta^2 = 1, \quad \omega^2 - 2\eta^2 = -1.\]

It is now easy to verify that the substitution \(\begin{vmatrix} \pm\alpha\omega + 2\beta\eta, & \pm\alpha\eta + \beta\omega \\ \pm\gamma\omega + 2\delta\eta, & \pm\gamma\eta + \delta\omega \end{vmatrix}\) takes the form \((1, 0, -D)\) to \((2\psi, \varphi, \psi)\) if the sign \(\pm\) in the substitution is taken to agree with the sign \(\pm\) in formulas (1).

Berlin, April 1868.

\Right{\textsc{Georg Cantor}.}
\UnitStart{Z14a}{1}{1869a. Simple Number Systems}{1}
\Source{Zeitschrift für Mathematik und Physik 14 (1869), pp. 121–128}
\NFolio{Z14a}{121}\Center{V.}
\ChapTitle{On Simple Number Systems.}
\Center{By}
\Center{Dr. \textsc{Georg Cantor}}
\Center{in Berlin.}
§ 1. The problem of determining, for an arbitrarily given system
\[a, a', a'', \ldots\]
of positive integers, in how many ways a number \(n\) can be formed by adding terms of that system was, so to speak, stripped of its number-theoretic character by Euler (\emph{Introductio}, section \emph{De partitione numerorum\Qm{2}\Qt{2}{“On the Partition of Numbers”}}) and treated as a problem of analysis, in which the task is to turn an infinite product into a power series.

The number system may be such that all its terms are distinct, but it may also contain several equal terms, even infinitely many. We can therefore think of the system as given by its distinct terms, arranged in order of size,
\[a, b, c, d, \ldots,\tag{1)}\]
and the corresponding numbers of times they occur,
\[\bar{a}, \bar{b}, \bar{c}, \bar{d}, \ldots,\tag{2)}\]
where
\[\bar{a}, \bar{b}, \bar{c}, \bar{d}, \ldots\]
need not be definite integers but can also indicate that the corresponding numbers in 1) occur infinitely often.

We say that \Sp{a number} \(n\) \Sp{is represented in the given system} if \(n\) can be obtained in the form
\[n = \alpha a + \beta b + \gamma c + \ldots,\]
where \(\alpha\) may take the values
\[0, 1, 2, \ldots \bar{a},\]
\NFolio{Z14a}{122}and, in general, the number \(\lambda\) that multiplies any term \(l\) of sequence 1) may take the values
\[0, 1, 2, \ldots \bar{l}.\]

To find the number of distinct representations of a number \(n\) in the given system, then, we must, according to Euler, turn the product
\[(1 + x^{a} + x^{2a} + \ldots + x^{\bar{a}a})(1 + x^{b} + x^{2b} + \ldots + x^{\bar{b}b}) \ldots\]
into a power series
\[1 + C_1 x^1 + C_2 x^2 + C_3 x^3 + \ldots.\]
The number \(C_n\) then gives the number we are looking for: the number of ways in which the number \(n\) can be represented in the given system.

We want to reverse Euler’s partition problem by asking how the system must be constituted if the numbers \(C_1\), \(C_2\), \(C_3\), \(\ldots\) are given, and we will begin here with the simplest case, in which \(C_1\), \(C_2\), \(C_3\), \(\ldots\) are all equal to 1. The question we are dealing with here, then, is this: What is the nature of a number system in which every number can be represented, and each in just one way?

The number systems with this last property deserve to be singled out above all the others; we will call them \Sp{simple number systems}. Our task, then, is nothing other than to determine all the simple number systems. It seems to me not without interest, because the most widely used of all number systems, the decimal system, in which sequences 1) and 2) are
\[1, 10, 100, 1000, 10000, \ldots\tag{1')}\]
and
\[9, 9, 9, 9, 9, \ldots, \tag{2')}\]
and all analogous systems, namely those in which the base is not 10 but some other number, are only very special cases of simple number systems in general.

§ 2. To repeat, sequence 1), § 1, consists of the distinct numbers of the system arranged in order of size, and sequence 2), § 1, of the numbers of times the corresponding numbers occur in the system. If the system is to be simple, we must have
\[(1 + x^{a} + x^{2a} + \ldots + x^{\bar{a}a})(1 + x^{b} + x^{2b} + \ldots + x^{\bar{b}b}) \ldots = 1 + x + x^2 + \ldots,\]
or, equivalently,
\[\frac{1 - x^{a(\bar{a}+1)}}{1 - x^{a}} \cdot \frac{1 - x^{b(\bar{b}+1)}}{1 - x^{b}} \ldots = \frac{1}{1 - x}. \tag{1)}\]
Since all numbers, the number one included, can be represented in the system, the smallest number in sequence 1), § 1, which we have called \(a\), must be one itself.

\NFolio{Z14a}{123}We then have
\[(1 - x^{\bar{a}+1})(1 + x^{b} + \ldots)(1 + x^{c} + \ldots) \ldots = 1.\]
If we bear in mind that \(b\), \(c\), \(\ldots\) are greater than one, and that \(b < c < d \ldots\), we see that this equation is compatible neither with the assumption \(\bar{a} + 1 > b\) nor with the assumption \(\bar{a} + 1 < b\); so we must have \(\bar{a} + 1 = b\). We see from this \Sp{that in a simple system the number one occurs as many times as you get by taking 1 from the next greater number.}

Substituting this result into 1) gives
\[(1 - x^{b(\bar{b}+1)})(1 + x^{c} + \ldots)(1 + x^{d} + \ldots) \ldots = 1.\]
This equation in turn is compatible only with the assumption
\[b(\bar{b} + 1) = c,\]
that is: \Sp{in a simple number system the third number in order of size is divisible by the second, and the quotient of the third by the second, diminished by one, gives the number of times the second number occurs in the system.}

If we set \(\frac{c}{b} = b'\), then
\[c = bb', \quad \bar{b} = b' - 1,\]
and we now have the new equation
\[(1 - x^{c(\bar{c}+1)})(1 + x^{d} + \ldots)(1 + x^{e} + \ldots) \ldots = 1,\]
from which, much as above, we infer the equation
\[c(\bar{c} + 1) = d.\]

By repeating these inferences, we see in full generality that in a simple system every number \(k\) in sequence 1), § 1, divides the next greater one without remainder, and that the corresponding quotient, diminished by 1, gives the number \(\bar{k}\) of times the number \(k\) occurs in the system.

So in a simple system the sequences 1) and 2) of § 1 have the forms
\[1, b, bb', bb'b'', bb'b''b''', \ldots\tag{2)}\]
and
\[b - 1, b' - 1, b'' - 1, b''' - 1, b'''' - 1, \ldots,\tag{3)}\]
where
\[b, b', b'', b''', \ldots\tag{4)}\]
is an infinite sequence of integers different from one. Conversely, every number system such as the one defined by sequences 2), 3) is simple, for we have \NFolio{Z14a}{124}\[\begin{aligned} &(1 + x + \ldots + x^{b-1})(1 + x^{b} + \ldots + x^{(b'-1)b}) \ldots \\ &= \frac{1 - x^{b}}{1 - x} \cdot \frac{1 - x^{bb'}}{1 - x^{b}} \cdot \frac{1 - x^{bb'b''}}{1 - x^{bb'}} \ldots = \frac{1}{1 - x}, \end{aligned}\]
hence
\[C_n = 1.\]
We thus arrive at the result: \Sp{the simple number systems are those in which every number} \(k\) \Sp{divides the next greater number} \(l\) \Sp{without remainder and} \(k\) \Sp{occurs} \(\frac{l}{k} - 1\) \Sp{times.}

§ 3. The simple number systems have a wider significance. If, in addition to the integers of the system, we introduce the fractions
\[\frac{1}{b}, \frac{1}{bb'}, \frac{1}{bb'b''}, \ldots\tag{1)}\]
in the corresponding numbers
\[b - 1, \quad b' - 1, \quad b'' - 1, \ldots,\tag{2)}\]
then in the system thus extended all numerical magnitudes, and each in only one way, can be obtained by adding infinitely many terms of the system. That is, if \(A\) is any given numerical magnitude, there is always just one way to write the equation
\[A = \alpha + \beta b + \gamma bb' + \delta bb'b'' + \ldots + \frac{\lambda}{b} + \frac{\mu}{bb'} + \frac{\nu}{bb'b''} + \ldots,\]
in which the series on the right is infinite and the numbers \(\alpha\), \(\lambda\) may take the values \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots b - 1\), the numbers \(\beta\), \(\mu\) the values \(0, 1, 2 \ldots b' - 1\), and the numbers \(\gamma\), \(\nu\) the values \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots b'' - 1\). The integer part
\[A_0 = \alpha + \beta b + \gamma bb' + \ldots\]
is determined by the conditions
\[A > A_0; \quad A \leqq A_0 + 1,\]
the number \(\lambda\) by the conditions
\[(A - A_0) b > \lambda, \quad (A - A_0) b \leqq \lambda + 1,\]
the number \(\mu\) by the conditions
\[(A - A_0) bb' - \lambda b' > \mu, \quad (A - A_0) bb' - \lambda b' \leqq \mu + 1,\]
and so on.

§ 4. If a simple number system is such that, for any given number \(q\), all the terms of the sequence
\[1, b, bb', bb'b'', \ldots\]
from some term onward are divisible by \(q\), then the following theorem can be stated about the representability of a rational fraction \(\frac{p}{q}\):

\Sp{Theorem}: If
\[A = \frac{p}{q}\]
\NFolio{Z14a}{125}and
\[A = A_0 + \frac{\lambda}{b} + \frac{\mu}{bb'} + \ldots,\]
then the sequence of numbers
\[\lambda, \mu \ldots\]
is such that, from some term onward, all its terms have their greatest allowed values.

\Sp{Proof}: Denote \(\mu\) by \(\lambda'\), \(\nu\) by \(\lambda''\), and so on, and set
\[A_0 + \frac{\lambda}{b} + \frac{\lambda'}{bb'} + \ldots + \frac{\lambda^{(\varrho)}}{bb' \ldots b^{(\varrho)}} = \frac{m^{(\varrho)}}{n^{(\varrho)}},\]
where
\[n^{(\varrho)} = bb' \ldots b^{(\varrho)}.\]
Then, on the one hand,
\[\frac{p}{q} - \frac{m^{(\varrho)}}{n^{(\varrho)}} > 0,\]
and on the other,
\[\frac{p}{q} - \frac{m^{(\varrho)}}{n^{(\varrho)}} \leqq \frac{b^{(\varrho+1)} - 1}{bb' \ldots b^{(\varrho+1)}} + \frac{b^{(\varrho+2)} - 1}{bb' \ldots b^{(\varrho+2)}} + \ldots.\]
That is,
\[\frac{p}{q} - \frac{m^{(\varrho)}}{n^{(\varrho)}} \leqq \frac{1}{n^{(\varrho)}}.\]
So we have
\[pn^{(\varrho)} - qm^{(\varrho)} > 0; \quad pn^{(\varrho)} - qm^{(\varrho)} \leqq q.\]
Now let \(n^{(s)}\) be the first term of the sequence
\[1, b, bb', \ldots\]
that is divisible by the number \(q\). Then
\[z = pn^{(s)} - qm^{(s)}\]
is an integer divisible by \(q\) that, as we have just shown, lies within the bounds
\[z > 0; \quad z \leqq q;\]
consequently,
\[z = q,\]
so
\[\frac{p}{q} = \frac{m^{(s)}}{n^{(s)}} + \frac{1}{n^{(s)}},\]
or, equivalently,
\[A = A_0 + \frac{\lambda}{b} + \ldots + \frac{\lambda^{(s)}}{bb' \ldots b^{(s)}} + \frac{b^{(s+1)} - 1}{bb' \ldots b^{(s+1)}} + \frac{b^{(s+2)} - 1}{bb' \ldots b^{(s+2)}} + \ldots,\]
which was to be proved.

\Sp{Corollary: If, for a number}
\[A = A_0 + \frac{\lambda}{b} + \frac{\mu}{bb'} + \ldots,\]
\Sp{the sequence} \(\lambda\), \(\mu\), \(\ldots\) \Sp{does not have the property that the \NFolio{Z14a}{126}theorem just proved requires for a rational number} \(\frac{p}{q}\), \Sp{then the number} \(A\) \Sp{is irrational.}

This applies to the base of the system of natural logarithms:
\[e = 2 + \frac{1}{2} + \frac{1}{2.3} + \frac{1}{2.3.4} + \ldots.\]

§ 5. Among the simple number systems we will also consider those in which the sequence
\[b, b', b'' \ldots\]
is periodic from some term \(b^{(\varrho)}\) onward.

Let \(\tau\) be the length of the period, whose terms we will denote by
\[c, c', \ldots c^{(\tau-1)},\]
so that
\[b^{(\varrho+\tau'+h\tau)} = c^{(\tau')}, \tag{1)}\]
where \(\tau'\) can take the values \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots \tau - 1\) and \(h\) is any positive integer or zero.

If we also set
\[bb' \ldots b^{(k)} = n^{(k)}\]
and take each of the three
\[b^{(-1)}, c^{(-1)}, n^{(-1)}\]
to mean positive one, then on setting
\[n^{(\varrho-1)} = M, \quad cc' \ldots c^{(\tau-1)} = N \tag{2)}\]
we have the equation
\[n^{(\varrho-1+\tau'+h\tau)} = MN^{h} cc' \ldots c^{(\tau'-1)}. \tag{3)}\]
Here we have the following

\Sp{Theorem: If a number}
\[\frac{\beta}{b} + \frac{\beta'}{bb'} + \ldots\]
\Sp{is represented in the simple number system of this section, with the sequence of numbers} \(\beta\), \(\beta'\), \(\ldots\) \Sp{periodic from some term onward, then the number is rational; and conversely, if a proper rational fraction} \(\frac{p}{q}\) \Sp{is represented in the system by the equation}
\[\frac{p}{q} = \frac{\beta}{b} + \frac{\beta'}{bb'} + \ldots,\]
\Sp{then the sequence} \(\beta\), \(\beta'\), \(\ldots\) \Sp{is periodic from some definite term onward.}

\Sp{Proof}: There is no difficulty in proving the first part of the theorem, because the given series can be reduced to a finite number of geometric series and so always has a rational number as its \NFolio{Z14a}{127}sum. It is a different matter with the second part, which is the complete converse of the first.

Suppose the fraction \(\frac{p}{q}\) is given in lowest terms, with \(p\) and \(q\) having no common divisor, and denote the integer
\[\beta^{(k)} + \beta^{(k-1)} b^{(k)} + \ldots + \beta b'b'' \ldots b^{(k)}\]
by \(m^{(k)}\), so that
\[\frac{p}{q} = \frac{m^{(k)}}{n^{(k)}} + \frac{\beta^{(k+1)}}{n^{(k+1)}} + \ldots.\]
Then
\[\frac{p}{q} - \frac{m^{(k)}}{n^{(k)}} > 0, \quad \frac{p}{q} - \frac{m^{(k)}}{n^{(k)}} \leqq \frac{1}{n^{(k)}}.\]
If we therefore introduce a sequence of numbers
\[\delta, \delta', \delta'' \ldots\]
by the equation
\[\delta^{(k+1)} = pn^{(k)} - qm^{(k)},\tag{4)}\]
it consists entirely of positive integers, all less than \(q + 1\). The sequence of the \(\delta\)’s and the sequence of the \(\beta\)’s are related in such a way that when one is periodic, so is the other, because the sequence of the \(b\)’s is periodic.

For we have
\[\frac{b^{(k+1)} \delta^{(k+1)}}{q} = \beta^{(k+1)} + \frac{\beta^{(k+2)}}{b^{(k+2)}} + \ldots,\tag{5)}\]
and hence
\[\frac{b^{(k+1)} \delta^{(k+1)}}{q} > \beta^{(k+1)}, \quad \frac{b^{(k+1)} \delta^{(k+1)}}{q} \leqq \beta^{(k+1)} + 1. \tag{6)}\]
Equation 5) determines \(\delta^{(k+1)}\) uniquely from \(\beta^{(k+1)}\), \(\beta^{(k+2)}\), \(\ldots\), while inequalities 6) determine the integer \(\beta^{(k+1)}\) uniquely from \(\delta^{(k+1)}\).

So all we have to prove is that the sequence
\[\delta, \delta', \delta'', \ldots\]
is periodic (from some term onward). When \(k = \varrho - 1 + \tau' + h\tau\), we have
\[\delta^{(k+1)} = pMN^{h} cc' \ldots c^{(\tau'-1)} - qm^{(k)}.\]

Let \(s\) be the greatest common divisor of \(q\) and \(M\), and let \(q = sr\); let \(r = r'r''\), where \(r''\) contains all the prime factors of \(r\) that also occur in \(N\), so that \(r'\) is relatively prime to \(N\) and to \(r''\).

Further, let \(\vartheta\) be the smallest number for which
\[N^{\vartheta} \equiv 1, \text{ \emph{mod} } r',\]
and \(\pi\) the smallest number for which
\[N^{\pi} \equiv 0, \text{ \emph{mod} } r''.\]
\NFolio{Z14a}{128}Then, for both moduli \(r'\) and \(r''\), we have
\[N^{\pi+\vartheta'+g\vartheta} \equiv N^{\pi+\vartheta'},\]
where \(\vartheta'\) stands for one of the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  \ldots \vartheta - 1\) and \(g\) is an arbitrary positive integer. Since \(r'\) and \(r''\) are relatively prime to each other, the last congruence also holds for the modulus \(r\); we have
\[N^{\pi+\vartheta'+g\vartheta} \equiv N^{\pi+\vartheta'}, \text{ \emph{mod} } r.\]
This gives, first, the congruence
\[\delta^{(\varrho+\pi\tau+\tau'+\vartheta'\tau+g\vartheta\tau)} \equiv \delta^{(\varrho+\pi\tau+\tau'+\vartheta'\tau)}, \text{ \emph{mod} } q. \tag{7)}\]
As we have seen, the numbers \(\delta\) are all \(> 0\) and \(< q + 1\); they can therefore be congruent to one another modulo \(q\) only if they are equal. So if we set
\[\varrho + \pi\tau = \Omega, \quad \tau' + \vartheta'\tau = \Theta', \quad \tau\vartheta = \Theta,\]
we have
\[\delta^{(\Omega+\Theta'+g\Theta)} = \delta^{(\Omega+\Theta')}. \tag{8)}\]
If we take into account the ranges of values of \(\tau'\) and \(\vartheta'\), we find that the range of values of \(\Theta'\) is
\[0, 1, 2, \ldots \Theta - 1.\]
Thus equation 8) shows us that from the term \(\delta^{(\Omega)}\) onward the sequence of the \(\delta\)’s is periodic with period \(\Theta = \tau\vartheta\). By an earlier observation, the sequence of the \(\beta\)’s is now also periodic from the term \(\beta^{(\Omega)}\) onward, and with the same period \(\Theta\), since \(\Theta\) is divisible by \(\tau\).

The decimal number system is the case of the systems considered in this section in which
\[\varrho = 0, \quad \tau = 1, \quad c = 10.\]

\UnitStart{Z14b}{1}{1869b. Numbers as Infinite Products}{1}
\Source{Zeitschrift für Mathematik und Physik 14 (1869), pp. 152–158}
\NFolio{Z14b}{152}\ChapTitle{VI. Two Theorems on a Certain Decomposition of Numbers into Infinite Products.}
In Euler’s “\emph{Introductio in analysin infinitorum},”\Qm{3}\Qt{3}{“Introduction to the Analysis of the Infinite”} in § 328 of the section “\emph{De partitione numerorum},” we find the product
\[(1 + x)(1 + x^2) \ldots (1 + x^{2^{\lambda}}) \ldots,\]
whose value, for \(x < 1\), is found there to be \(\frac{1}{1 - x}\).

Euler uses this equation only to establish the decomposition of the integers into the summands \(1,\penalty300  2,\penalty300  4,\penalty300  8,\penalty300  16,\penalty300  \ldots 2^{\lambda},\penalty300  \ldots\).

But this equation underlies a remarkable way of representing numerical magnitudes in the form of infinite products. It is of interest in number theory, can in many respects be set alongside the representation of numbers as simple continued fractions
\[1 + \frac{1}{a + \frac{1}{b + \ldots}},\]
\NFolio{Z14b}{153}even has some points of contact with it, and above all, \Sp{as with continued fractions, applies to all numerical magnitudes and gives a single, definite representation for each particular numerical magnitude.}

It is the representation of numerical magnitudes \(A > 1\) in the form
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right)\left(1 + \frac{1}{c}\right) \ldots,\]
where \(a\), \(b\), \(c\), \(\ldots\) are integers subject to the following conditions on their sizes:
\[b \geqq aa, \quad c \geqq bb, \quad d \geqq cc. \ldots.\]

It may suffice here to give the principal laws of these representations in the following two theorems.

\Sp{Theorem} I. \Sp{Every numerical magnitude} \(A > 1\) \Sp{can be represented in one and only one way as a product:}
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right)\left(1 + \frac{1}{c}\right) \ldots,\]
\Sp{where} \(a\), \(b\), \(c\), \(\ldots\) \Sp{are integers such that}
\[b \geqq aa, \quad c \geqq bb, \quad d \geqq cc. \ldots.\]

\Sp{Proof}. First we will show that if the given numerical magnitude \(A\) can be represented in that form, it can be represented in only one way.

From
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots\]
it follows first that
\[A > 1 + \frac{1}{a};\]
but then, since
\[b \geqq aa, \quad c \geqq a^4, \quad d \geqq a^8 \ldots,\]
we also have
\[A \leqq \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{aa}\right) \ldots \left(1 + \frac{1}{a^{2^{\lambda}}}\right) \ldots,\]
that is (by Euler),
\[A \leqq 1 + \frac{1}{a - 1}.\]

So we have
\[a + 1 > \frac{A}{A - 1}, \quad a \leqq \frac{A}{A - 1}.\]

But only one integer \(a\) satisfies these two conditions. If \(E(x)\) is the greatest integer contained in \(x\), we have
\[a = E\left(\frac{A}{A - 1}\right).\]
Now if we set \NFolio{Z14b}{154}\[\frac{Aa}{a + 1} = B,\]
we can find from \(B\), a magnitude obviously also \(> 1\), the value of \(b\) in the same way, namely
\[b = E\left(\frac{B}{B - 1}\right).\]
And if we introduce the general relation
\[N = \frac{Mm}{m + 1},\tag{1)}\]
we have the equations
\[a = E\left(\frac{A}{A - 1}\right); \quad b = E\left(\frac{B}{B - 1}\right); \quad c = E\left(\frac{C}{C - 1}\right) \ldots.\tag{2)}\]

It follows from 1) and 2) that \(a\), \(b\), \(c\), \(\ldots\) are fully determined integers, given unambiguously by \(A\).

Now we must show that if, for a given number \(A > 1\), the integers \(a\), \(b\), \(c\), \(\ldots\) are determined according to equations 1) and 2), then we have both
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right)\left(1 + \frac{1}{c}\right) \ldots\]
and
\[b \geqq aa, \quad c \geqq bb, \quad d \geqq cc. \ldots.\]

We will deal with the latter point first, because the first is connected with it.

We have
\[b = E\left(\frac{B}{B - 1}\right) \text{ and } B = \frac{Aa}{a + 1};\]
hence
\[b = E\left(\frac{Aa}{a[A - 1] - 1}\right).\]
Further,
\[a = E\left(\frac{A}{A - 1}\right) = \frac{A}{A - 1} - \alpha,\]
where \(\alpha\) is a positive numerical magnitude less than 1.

From this we find
\[A = \frac{a + \alpha}{a + \alpha - 1}.\]

Substituting this value into the last expression for \(b\) gives
\[b = E\left(\frac{a[a + \alpha]}{1 - \alpha}\right).\]

From this, given the meaning of \(\alpha\), it is immediately clear that
\[b \geqq aa.\]
In just the same way we show that
\[c \geqq bb, \quad d \geqq cc. \ldots.\]

\NFolio{Z14b}{155}If we also note that the initial numbers of the sequence \(a\), \(b\), \(c\), \(\ldots\) are \(= 1\) only as many times as the exponent of the highest power of 2 contained in \(A\) says, then what we have just proved shows that from a certain point onward these numbers increase very rapidly to infinity. — Now, if \(n\) is any number of that sequence different from 1 and \(m\) is the one preceding it, set
\[\left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots \left(1 + \frac{1}{m}\right) = X.\]
Then
\[A = XN.\]

But from
\[n = E\left(\frac{N}{N - 1}\right)\]
it follows that
\[N > 1 + \frac{1}{n}, \quad N \leqq 1 + \frac{1}{n - 1};\]
hence
\[A > X, \quad A < X + \frac{A}{n - 1}.\]

Now since \(n\) can be taken arbitrarily large,
\[A = \lim X = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots.\]

This proves the theorem in all its parts.

As examples I will give the representations of some square roots in the form of our products, which, with suitable induction, reveal a simple law by which the numbers \(a\), \(b\), \(c\), \(\ldots\) grow to infinity. We find
\[\sqrt{2} = \left(1 + \frac{1}{3}\right)\left(1 + \frac{1}{17}\right)\left(1 + \frac{1}{577}\right)\left(1 + \frac{1}{665857}\right) \ldots.\tag{I.}\]

Notice that
\[17 = 2.3^2 - 1, \quad 577 = 2.17^2 - 1, \quad 665857 = 2.577^2 - 1.\]
\[\sqrt{3} = \left(1 + \frac{1}{2}\right)\left(1 + \frac{1}{7}\right)\left(1 + \frac{1}{97}\right)\left(1 + \frac{1}{18817}\right) \ldots\tag{II.}\]
\[7 = 2.2^2 - 1, \quad 97 = 2.7^2 - 1, \quad 18817 = 2.97^2 - 1;\]
\[\sqrt{5} = 2\left(1 + \frac{1}{9}\right)\left(1 + \frac{1}{161}\right)\left(1 + \frac{1}{51841}\right)\left(1 + \frac{1}{5374978561}\right) \ldots\tag{III.}\]
\[161 = 2.9^2 - 1, \quad 51841 = 2.161^2 - 1, \quad 5374978561 = 2.51841^2 - 1;\]
\[\sqrt{15} = 2\left(1 + \frac{1}{2}\right)\left(1 + \frac{1}{4}\right)\left(1 + \frac{1}{31}\right)\left(1 + \frac{1}{1921}\right)\left(1 + \frac{1}{7380481}\right) \ldots\tag{IV.}\]
\[31 = 2.4^2 - 1, \quad 1921 = 2.31^2 - 1, \quad 7380481 = 2.1921^2 - 1.\]

So in these four examples the sequence of numbers
\[a, b, c, d, \ldots\]
exhibits, from some definite term \(k\) onward, the law
\[l = 2kk - 1, \quad m = 2ll - 1, \quad n = 2mm - 1 \ldots.\]

\NFolio{Z14b}{156}\Sp{Theorem} II. \Sp{If} \(A\) \Sp{is a rational number} \(\frac{p}{q}\), \Sp{then the expansion of} \(A\) \Sp{established under} I \Sp{has the special form}
\[\begin{gathered} A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right)\left(1 + \frac{1}{c}\right) \ldots \\ \left(1 + \frac{1}{i}\right)\left(1 + \frac{1}{k}\right)\left(1 + \frac{1}{kk}\right) \ldots \left(1 + \frac{1}{k^{2^{\lambda}}}\right) \ldots;\end{gathered}\]
\Sp{or, put another way, from some definite term} \(k\) \Sp{onward in the sequence} \(a\), \(b\), \(c\), \(d\), \(\ldots\), \Sp{we simply have}
\[l = kk, \quad m = ll, \quad n = mm.\]

\Sp{Proof}. Let \(p\), \(q\) be relatively prime to each other.

Set
\[\left\{\begin{aligned} pa &= \delta p', & q(a + 1) &= \delta q'; \\ p'b &= \delta' p'', & q'(b + 1) &= \delta' q''; \\ p''c &= \delta'' p''', & q''(c + 1) &= \delta'' q'''; \\ &\ldots,\end{aligned}\right. \tag{1)}\]
where \(\delta\) is the greatest common divisor of \(pa\) and \(q(a + 1)\), \(\delta'\) is the greatest common divisor of \(p'b\) and \(q'(b + 1)\), and so on.

We then have
\[A = \frac{p}{q}, \quad B = \frac{p'}{q'}, \quad C = \frac{p''}{q''} \ldots.\tag{2)}\]

From 1) it follows that
\[\left\{\begin{aligned} \delta(p' - q') &= a(p - q) - q \\ \delta'(p'' - q'') &= b(p' - q') - q' \\ &\ldots.\end{aligned}\right. \tag{3)}\]

Now consider the sequence of numbers
\[p - q, \quad p' - q', \quad p'' - q'' \ldots.\tag{4)}\]

It follows from 2), since \(A > 1\), \(B > 1\), \(C > 1\), \(\ldots\), that all its terms are positive integers. From 3) we see that any two neighboring terms are relatively prime: if, for example, \(p - q\), \(p' - q'\) had a common divisor, it would also divide \(q\) and \(p\). — Further, the terms of our sequence 4) decrease to a certain limit, for from
\[a = E\left(\frac{p}{p - q}\right)\]
it follows that
\[a \leqq \frac{p}{p - q},\]
hence, taking the first equation of 3) into account,
\[\delta(p' - q') \leqq p - q,\]
and all the more,
\[p' - q' \leqq p - q.\]
\NFolio{Z14b}{157}In much the same way we see that
\[p'' - q'' \leqq p' - q', \quad p''' - q''' \leqq p'' - q'' \text{ etc.}\]

But the limit to which the terms of sequence 4) have been shown to decrease can only be one: if it were greater than 1, we would have two equal neighboring terms of sequence 4), different from 1, which we have just shown to be relatively prime to each other.

So for some \(\lambda\) we have
\[p^{(\lambda)} - q^{(\lambda)} = p^{(\lambda+1)} - q^{(\lambda+1)} = \ldots = 1.\]

If we set
\[p^{(\lambda)} = k,\]
then
\[q^{(\lambda)} = k - 1,\]
and we have
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots \left(1 + \frac{1}{i}\right) K,\]
where
\[K = \frac{p^{(\lambda)}}{q^{(\lambda)}} = \frac{k}{k - 1};\]
but according to our source,
\[K = \left(1 + \frac{1}{k}\right)\left(1 + \frac{1}{k^2}\right) \ldots,\]
and therefore
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots \left(1 + \frac{1}{i}\right)\left(1 + \frac{1}{k}\right)\left(1 + \frac{1}{k^2}\right) \ldots \left(1 + \frac{1}{k^{2^{\lambda}}}\right) \ldots,\]
which was to be proved.

Let us take as an example the number
\[A = \frac{164511}{87880}.\]
We have
\[\begin{gathered} a = E\left(\frac{164511}{76631}\right) = 2, \\ B = \frac{164511.2}{87880.3} = \frac{54837}{43940}, \quad b = E\left(\frac{54837}{10897}\right) = 5; \\ C = \frac{54837.5}{43940.6} = \frac{18279}{17576}, \quad c = E\left(\frac{18279}{703}\right) = 26; \\ D = \frac{18279.26}{17576.27} = \frac{677}{676}, \end{gathered}\]
and so
\[\frac{164511}{87880} = \left(1 + \frac{1}{2}\right)\left(1 + \frac{1}{5}\right)\left(1 + \frac{1}{26}\right)\left(1 + \frac{1}{677}\right)\left(1 + \frac{1}{677^2}\right) \ldots.\]

\Sp{Corollary. If we have a product}
\[A = \left(1 + \frac{1}{a}\right)\left(1 + \frac{1}{b}\right) \ldots\]
\NFolio{Z14b}{158}\Sp{in which} \(a\), \(b\), \(c\), \(\ldots\) \Sp{are integers, and} \(b > aa\), \(c > bb\), \(d > cc \ldots\), \Sp{then} \(A\) \Sp{is always an irrational number.}

As an example I give the number
\[\left(1 - \frac{1}{a}\right)\left(1 - \frac{1}{aa}\right)\left(1 - \frac{1}{a^4}\right) \ldots \left(1 - \frac{1}{a^{2^{\lambda}}}\right) \ldots,\]
where \(a\) is any integer other than 1. The reciprocal of this number is
\[\left(1 + \frac{1}{a - 1}\right)\left(1 + \frac{1}{a^2 - 1}\right)\left(1 + \frac{1}{a^4 - 1}\right) \ldots \left(1 + \frac{1}{a^{2^{\lambda}} - 1}\right) \ldots.\]
But we find that
\[a^{2^{\lambda}} - 1 > (a^{2^{\lambda-1}} - 1)^2;\]
so the last number is irrational, and with it the number originally given.

\Sp{Berlin}.

\Right{Dr. \textsc{Georg Cantor}.}
\UnitStart{H69}{1}{1869c. Transformation of Ternary Forms}{1}
\Source{Habilitation thesis, Halle, defended on 23 April 1869, printed by Gustav Schade in Berlin}
\ChapTitle{ON THE TRANSFORMATION OF TERNARY QUADRATIC FORMS.}
\Center{MATHEMATICAL DISSERTATION}
\Center{which he wrote and, by authority of the most honorable faculty of philosophy in the Friedrichs-Universität of Halle, united with that of Wittenberg, will defend in public on 23 April 1869, together with theses for dispute, to obtain in due form the permission to teach}
\Center{\textbf{GEORG CANTOR,} doctor of philosophy}
\Center{Halle an der Saale, printed by Hendel.}
\ShortRule
\NFolio{H69}{1}It is a property of quadratic forms in any given number of variables, and above all of ternary quadratic forms, that two forms whose determinants do not vanish can be transformed linearly into one another. Thus, given two such forms
\[F(x, y, z) \text{ and } F_1(x_1, y_1, z_1),\]
we can apply a substitution
\[x_1 = \pi x + \sigma y + \tau z, \quad y_1 = \pi' x + \sigma' y + \tau' z, \quad z_1 = \pi'' x + \sigma'' y + \tau'' z\]
for which the identity
\[F(x, y, z) = F_1(x_1, y_1, z_1)\]
holds. But the chief task in the theory of these forms is to enumerate every one of the substitutions that transform \(F_1\) into \(F\), and of which \Sp{we encounter a triply infinite number}.

But to make the matter simpler, we reduce the investigation to the case in which the two forms are equal. For if \(A\) is a particular substitution that changes \(F_1\) into \(F\), then to any substitution \(S'\) that transforms \(F_1\) into \(F\) there must correspond a definite substitution \(S\) that transforms \(F\) back into itself, so that
\[S' = A.S \text{ holds}\Fn{By \(A.S\) we mean the substitution composed of \(A\) and \(S\), with \(A\) as the first substitution and \(S\) as the second.}\]

With this set up, we are to show how the substitutions \(S\) by which the form \(F\) can be transformed back into itself depend on three numbers \(\lambda\), \(\mu\), \(\nu\) taken at will. We can state this aim more precisely as follows:

\Sp{Let the form be given}:
\[F = axx + a'yy + a''zz + 2byz + 2b'zx + 2b''xy,\]
\Sp{whose determinant}
\[D = abb + a'b'b' + a''b''b'' - aa'a'' - 2bb'b''\]
\Sp{does not vanish. The substitutions} \(S\) \Sp{with determinant} \(+1\) \Sp{that transform} \(F\) \Sp{back into itself are to be made to depend rationally on three numbers chosen} \NFolio{H69}{2}\Sp{at will}, \(\lambda\), \(\mu\), \(\nu\), \Sp{in such a way that, first, to each substitution} \(S\) \Sp{there corresponds only one system of numbers} \(\lambda\), \(\mu\), \(\nu\), \Sp{and that, second, in the expressions for the entries of the substitution that depend on} \(\lambda\), \(\mu\), \(\nu\), \Sp{the numbers} \(a\), \(a'\), \(a''\), \(b\), \(b'\), \(b''\) \Sp{also enter rationally}.

I came upon this question recently while writing a paper on Diophantine equations. An algebraic investigation of this kind was needed to see more exactly into ternary forms, so I looked into it closely and think I have brought it to a conclusion. Although Hermite has already done this admirably in another way in his paper entitled “Sur la théorie des formes quadratiques” in volume 47 of Crelle's Journal, the matter seems to me to be of the first and highest importance in the theory of ternary forms, whether you look at algebra itself or at higher arithmetic. And the more clearly and exactly a thing is usually seen and understood when different people approach it in different ways, the more worthwhile it will be for me to set out my own view as well. And if at the close of this paper I state a theorem about substitutions \(S\) in integers for a certain kind of ternary form, that will not be beside the point.

\Head{\SecMark{H69-s1}{§ 1}§ 1.}
We begin by deriving a series of formulas for substitutions that take the form \(F\) into the special form
\[4D(\eta\eta - \xi\zeta).\]
We use such a substitution in the form
\[x = \alpha\xi + 2\alpha'\eta + \alpha''\zeta, \quad y = \beta\xi + 2\beta'\eta + \beta''\zeta, \quad z = \gamma\xi + 2\gamma'\eta + \gamma''\zeta,\]
and stipulate in addition that the determinant of this substitution is \(= 4D\), so that
\[\sum \pm \alpha\beta'\gamma'' = 2D \text{ holds.}\tag{1}\]

Let us use the following notation:
\[\left.\begin{aligned} &\gamma'\beta'' - \beta'\gamma'' = A, \quad \gamma\beta'' - \beta\gamma'' = 2A', \quad \gamma\beta' - \beta\gamma' = A'' \\ &\alpha'\gamma'' - \gamma'\alpha'' = B, \quad \alpha\gamma'' - \gamma\alpha'' = 2B', \quad \alpha\gamma' - \gamma\alpha' = B'' \\ &\beta'\alpha'' - \alpha'\beta'' = C, \quad \beta\alpha'' - \alpha\beta'' = 2C', \quad \beta\alpha' - \alpha\beta' = C'',\end{aligned}\right\} \tag{2}\]
so that
\[\sum \pm AB'C'' = 2D^2\tag{3}\]
and
\[\left.\begin{aligned} &C'B'' - B'C'' = D\alpha, \quad CB'' - BC'' = 2D\alpha', \quad CB' - BC' = D\alpha'' \\ &A'C'' - C'A'' = D\beta, \quad AC'' - CA'' = 2D\beta', \quad AC' - CA' = D\beta'' \\ &B'A'' - A'B'' = D\gamma, \quad BA'' - AB'' = 2D\gamma', \quad BA' - AB' = D\gamma''.\end{aligned}\right\} \tag{4}\]
From the identity
\[F(x, y, z) = 4D(\eta\eta - \xi\zeta)\]
we get the equations \NFolio{H69}{3}\[\begin{aligned} &\sum \frac{1}{2} \frac{\partial F}{\partial \alpha} \alpha = 0, \quad \sum \frac{1}{2} \frac{\partial F}{\partial \alpha'} \alpha' = D, \quad \sum \frac{1}{2} \frac{\partial F}{\partial \alpha''} \alpha'' = 0. \\ &\sum \frac{1}{2} \frac{\partial F}{\partial \alpha} \alpha' = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha'} \alpha = 0. \\ &\sum \frac{1}{2} \frac{\partial F}{\partial \alpha''} \alpha' = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha'} \alpha'' = 0. \\ &\sum \frac{1}{2} \frac{\partial F}{\partial \alpha} \alpha'' = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha''} \alpha = -2D. \end{aligned}\]
From the first and fourth equations it follows that
\[\frac{1}{2} \frac{\partial F}{\partial \alpha} : \frac{1}{2} \frac{\partial F}{\partial \beta} : \frac{1}{2} \frac{\partial F}{\partial \gamma} = A'' : B'' : C''.\]
Thus we can write
\[\frac{1}{2} \frac{\partial F}{\partial \alpha} = KA'', \quad \frac{1}{2} \frac{\partial F}{\partial \beta} = KB'', \quad \frac{1}{2} \frac{\partial F}{\partial \gamma} = KC''.\]
But to express the value of \(K\), we must multiply those three equations by \(\alpha''\), \(\beta''\), \(\gamma''\) respectively and then add them. Since, however,
\[\sum \frac{1}{2} \frac{\partial F}{\partial \alpha} \alpha'' = -2D \text{ and } \sum A''\alpha'' = -2D,\]
\(K\) must equal positive unity.

This gives the first three equations of the following system of formulas:
\[\left.\begin{aligned} &\frac{1}{2} \frac{\partial F}{\partial \alpha} = A'', \quad \frac{1}{2} \frac{\partial F}{\partial \beta} = B'', \quad \frac{1}{2} \frac{\partial F}{\partial \gamma} = C'' \\ &\frac{1}{2} \frac{\partial F}{\partial \alpha'} = A', \quad \frac{1}{2} \frac{\partial F}{\partial \beta'} = B', \quad \frac{1}{2} \frac{\partial F}{\partial \gamma'} = C' \\ &\frac{1}{2} \frac{\partial F}{\partial \alpha''} = A, \quad \frac{1}{2} \frac{\partial F}{\partial \beta''} = B, \quad \frac{1}{2} \frac{\partial F}{\partial \gamma''} = C. \end{aligned}\right\} \tag{5}\]
The rest are to be derived in the same way.

The adjoint form of \(F\) is ordinarily understood to be
\[G(u, v, w) = duu + d'vv + d''ww + 2evw + 2e'wu + 2e''uv,\]
where
\[\begin{aligned} &d = bb - a'a'', \quad d' = b'b' - aa'', \quad d'' = b''b'' - aa' \\ &e = ab - b'b'', \quad e' = a'b' - bb'', \quad e'' = a''b'' - bb'. \end{aligned}\]
It is linked to the form \(F\) itself by the linear relations
\[\frac{1}{2} \frac{\partial F}{\partial x} = u, \quad \frac{1}{2} \frac{\partial F}{\partial y} = v, \quad \frac{1}{2} \frac{\partial F}{\partial z} = w,\]
so that
\[G(u, v, w) = DF(x, y, z).\]
But if the equations
\[x = \alpha\xi + 2\alpha'\eta + \alpha''\zeta, \quad y = \beta\xi + 2\beta'\eta + \beta''\zeta, \quad z = \gamma\xi + 2\gamma'\eta + \gamma''\zeta\]
\NFolio{H69}{4}are solved for \(\xi\), \(\eta\), \(\zeta\) using formulas (2) and (5), the following equations follow:
\[\begin{aligned} &2D\xi = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha''} x = \sum u\alpha'' \\ &2D\eta = -\sum \frac{1}{2} \frac{\partial F}{\partial \alpha'} x = -\sum u\alpha' \\ &2D\zeta = \sum \frac{1}{2} \frac{\partial F}{\partial \alpha} x = \sum u\alpha. \end{aligned}\]
Using these in the equation
\[G(u, v, w) = DF(x, y, z) = 4D^2(\eta\eta - \xi\zeta),\]
\Sp{we get an identity that will be of the greatest use to us}:
\[G(u, v, w) = (\alpha'u + \beta'v + \gamma'w)^2 - (\alpha u + \beta v + \gamma w)(\alpha''u + \beta''v + \gamma''w). \tag{6}\]

Under the substitution
\[\begin{vmatrix} A & 2A' & A'' \\ B & 2B' & B'' \\ C & 2C' & C'' \end{vmatrix},\]
the form \(G\) is changed into the form \(4D^2(\eta\eta - \xi\zeta)\). Thus, by analogy with the systems of formulas (5) and (6), we can write down the following without further work:
\[\left.\begin{aligned} &\frac{1}{2} \frac{\partial G}{\partial A} = D\alpha'', \quad \frac{1}{2} \frac{\partial G}{\partial B} = D\beta'', \quad \frac{1}{2} \frac{\partial G}{\partial C} = D\gamma'' \\ &\frac{1}{2} \frac{\partial G}{\partial A'} = D\alpha', \quad \frac{1}{2} \frac{\partial G}{\partial B'} = D\beta', \quad \frac{1}{2} \frac{\partial G}{\partial C'} = D\gamma' \\ &\frac{1}{2} \frac{\partial G}{\partial A''} = D\alpha, \quad \frac{1}{2} \frac{\partial G}{\partial B''} = D\beta, \quad \frac{1}{2} \frac{\partial G}{\partial C''} = D\gamma\end{aligned}\right\} \tag{7}\]
\[DF(x, y, z) = (A'x + B'y + C'z)^2 - (Ax + By + Cz)(A''x + B''y + C''z).\tag{8}\]

\Head{\SecMark{H69-s2}{§ 2}§ 2.}
We base the proofs of the theorems that follow on this \Sp{lemma}: if
\[\begin{vmatrix} \lambda & \mu & \nu \\ \lambda' & \mu' & \nu' \\ \lambda'' & \mu'' & \nu'' \end{vmatrix}\]
\Sp{is a substitution with determinant} \(+1\) \Sp{that takes the form} \(\eta\eta - \xi\zeta\) \Sp{back into itself, there belongs to this substitution a system of numbers} \(p\), \(q\), \(r\), \(s\) \Sp{satisfying the equation} \(ps - qr = 1\), \Sp{with no other besides its opposite} \(-p\), \(-q\), \(-r\), \(-s\), \Sp{such that}:
\[\begin{aligned} &\lambda = pp, \quad \mu = 2pq, \quad \nu = qq \\ &\lambda' = pr, \quad \mu' = ps + qr, \quad \nu' = qs \\ &\lambda'' = rr, \quad \mu'' = 2rs, \quad \nu'' = ss. \end{aligned}\]

\NFolio{H69}{5}\emph{Proof.} From the identity
\[\eta\eta - \xi\zeta = (\lambda'\xi + \mu'\eta + \nu'\zeta)^2 - (\lambda\xi + \mu\eta + \nu\zeta)(\lambda''\xi + \mu''\eta + \nu''\zeta)\]
follow the relations
\[\lambda'\lambda' - \lambda\lambda'' = 0\tag{1}\]
\[\nu'\nu' - \nu\nu'' = 0\tag{2}\]
\[\lambda\nu'' + \nu\lambda'' - 2\lambda'\nu' = 1\tag{3}\]
\[\lambda\mu'' + \mu\lambda'' - 2\lambda'\mu' = 0\tag{4}\]
\[\mu\nu'' + \nu\mu'' - 2\mu'\nu' = 0\tag{5}\]
\[\mu'\mu' - \mu\mu'' = 1.\tag{6}\]
From (1) and (2) it follows that there are four numbers \(p\), \(q\), \(r\), \(s\) such that
\[\lambda = pp, \quad \nu = qq, \quad \lambda'' = rr, \quad \nu'' = ss, \quad \lambda' = pr, \quad \nu' = qs.\]
Now since by (3) these four numbers satisfy the equation
\[(ps - qr)^2 = 1,\]
we can choose their signs so that
\[ps - qr = 1 \text{ holds.}\]
From (4) and (5) we get
\[\mu = 2\varepsilon pq, \quad \mu' = \varepsilon(ps + qr), \quad \mu'' = 2\varepsilon rs.\]
But taking account of the equation \(\sum \pm \lambda\mu'\nu'' = 1\), it is clear that \(\varepsilon = 1\) holds.

Besides the values of the numbers \(p\), \(q\), \(r\), \(s\) that we have found, only the values \(-p\), \(-q\), \(-r\), \(-s\) will do, because
\[p = \sqrt{\lambda}, \quad q = \sqrt{\nu}, \quad r = \sqrt{\lambda''}, \quad s = \sqrt{\nu''}\]
and because, in addition,
\[p : r = \lambda : \lambda', \quad r : s = 2\lambda'' : \mu'', \quad s : q = \nu' : \nu \text{ holds.}\]

\Head{\SecMark{H69-s3}{§ 3}§ 3.}
\emph{Theorem.} \Sp{If}
\[\begin{vmatrix} \pi & \sigma & \tau \\ \pi' & \sigma' & \tau' \\ \pi'' & \sigma'' & \tau'' \end{vmatrix}\]
\Sp{is a substitution} \(S\) \Sp{with determinant} \(+1\) \Sp{that transforms the form} \(F\) \Sp{back into itself, then there is a system of numbers} \(t\), \(u\), \(v\), \(w\) \Sp{satisfying the equation}
\[tt - G(u, v, w) = 1,\]
\Sp{and only one besides it, namely its opposite} \(-t\), \(-u\), \(-v\), \(-w\), \Sp{such that}: \NFolio{H69}{6}\[\begin{aligned} \pi &= -u \frac{\partial G}{\partial u} + 2t(vb' - wb'') + 2tt - 1 \\ \sigma &= -v \frac{\partial G}{\partial u} + 2t(vb - wa') \\ \tau &= -w \frac{\partial G}{\partial u} + 2t(va'' - wb) \\ \pi' &= -u \frac{\partial G}{\partial v} + 2t(wa - ub') \\ \sigma' &= -v \frac{\partial G}{\partial v} + 2t(wb'' - ub) + 2tt - 1 \\ \tau' &= -w \frac{\partial G}{\partial v} + 2t(wb' - ua'') \\ \pi'' &= -u \frac{\partial G}{\partial w} + 2t(ub'' - va) \\ \sigma'' &= -v \frac{\partial G}{\partial w} + 2t(ua' - vb'') \\ \tau'' &= -w \frac{\partial G}{\partial w} + 2t(ub - vb') + 2tt - 1. \end{aligned}\]

\emph{Proof.} Let
\[\begin{vmatrix} \pi & \sigma & \tau \\ \pi' & \sigma' & \tau' \\ \pi'' & \sigma'' & \tau'' \end{vmatrix}\]
be the given substitution \(S\). As an \Sp{aid}, we use \Sp{any} substitution
\[\begin{vmatrix} \alpha & 2\alpha' & \alpha'' \\ \beta & 2\beta' & \beta'' \\ \gamma & 2\gamma' & \gamma'' \end{vmatrix}\]
by which the form \(F\) is transformed into \(4D(\eta\eta - \xi\zeta)\), and denote it by \(\varphi\). For the inverse substitution, which by \Go{en-H69-s1}{§ 1} has the form
\[\begin{vmatrix} -\frac{A}{2D} & -\frac{B}{2D} & -\frac{C}{2D} \\ +\frac{A'}{2D} & +\frac{B'}{2D} & +\frac{C'}{2D} \\ -\frac{A''}{2D} & -\frac{B''}{2D} & -\frac{C''}{2D} \end{vmatrix},\]
we use the symbol \(\psi\).

Now if we form the composite substitution
\[P = \psi.S.\varphi,\]
it is perfectly clear that \(P\) transforms the form \(\eta\eta - \xi\zeta\) into itself.

\NFolio{H69}{7}Thus there is a definite substitution \(P\) that transforms \(\eta\eta - \xi\zeta\) into itself and for which
\[S = \varphi.P.\psi.\tag{1}\]
If, conversely, \(P\) is such a substitution, the substitution \(S\) given by equation (1) transforms the form \(F\) into itself.

By the lemma of \Go{en-H69-s2}{§ 2}, the substitutions \(P\), and thus by (1) of this section the substitutions \(S\), are linked to four numbers satisfying the equation \(ps - qr = 1\), namely \(p\), \(q\), \(r\), \(s\), in such a way that two systems of numbers, \(p\), \(q\), \(r\), \(s\) and \(-p\), \(-q\), \(-r\), \(-s\), are to be assigned to each substitution \(S\), and one substitution \(S\) to each system of numbers \(p\), \(q\), \(r\), \(s\).

Now in place of the numbers \(p\), \(q\), \(r\), \(s\) we are to introduce four new numbers \(t\), \(u\), \(v\), \(w\), linked to the former by the linear equations
\[\left.\begin{aligned} p &= t - u\alpha' - v\beta' - w\gamma' \\ q &= -u\alpha'' - v\beta'' - w\gamma'' \\ r &= +u\alpha + v\beta + w\gamma \\ s &= t + u\alpha' + v\beta' + w\gamma',\end{aligned}\right\} \tag{2}\]
so that conversely
\[t = \frac{p + s}{2}.\]
\[\left.\begin{aligned} 2Du &= A''q - 2A'\frac{p - s}{2} - Ar \\ 2Dv &= B''q - 2B'\frac{p - s}{2} - Br \\ 2Dw &= C''q - 2C'\frac{p - s}{2} - Cr.\end{aligned}\right\} \tag{3}\]
By (6) of the first section, to each system of numbers \(p\), \(q\), \(r\), \(s\) that satisfies the equation \(ps - qr = 1\) there corresponds a definite system satisfying the equation
\[tt - G(u, v, w) = 1,\tag{4}\]
namely
\[t, u, v, w.\]
If, then, we substitute the values of the numbers \(p\), \(q\), \(r\), \(s\) according to (2) of this section into the expression \(\varphi.P.\psi\) for the substitution \(S\), we have the entries of the substitution \(S\) expressed as homogeneous polynomials of the second degree in the four numbers \(t\), \(u\), \(v\), \(w\), which, as in our theorem, satisfy equation (4). And the substitution \(S\) depends on the numbers \(t\), \(u\), \(v\), \(w\) in such a way that to each substitution \(S\) we are to assign only two systems of numbers \(t\), \(u\), \(v\), \(w\) and \(-t\), \(-u\), \(-v\), \(-w\). It remains to show that the expressions that finally result have the form indicated by our theorem, \Sp{so that the numbers} \(\alpha\), \(\beta\), \(\ldots\) \Sp{on which our investigation rests are, remarkably, eliminated altogether}.

\NFolio{H69}{8}If we give to the substitution
\[\begin{vmatrix} \frac{d}{D} & \frac{e''}{D} & \frac{e'}{D} \\ \frac{e''}{D} & \frac{d'}{D} & \frac{e}{D} \\ \frac{e'}{D} & \frac{e}{D} & \frac{d''}{D} \end{vmatrix} \text{ the symbol } M\]
and to the substitution
\[\begin{vmatrix} A'' & 2A' & A \\ B'' & 2B' & B \\ C'' & 2C' & C \end{vmatrix} \text{ the symbol } \chi,\]
then by formulas (7) of \Go{en-H69-s1}{§ 1} we have
\[\varphi = M.\chi, \text{ and so:}\]
\[S = M.\chi.P.\psi \text{ holds.}\tag{5}\]

Now if we compose the substitution \(\chi.P.\psi\), which we may write as
\[\begin{vmatrix} \delta & \varepsilon & \theta \\ \delta' & \varepsilon' & \theta' \\ \delta'' & \varepsilon'' & \theta'' \end{vmatrix},\]
and for brevity put
\[\begin{aligned} &A''pp + 2A'pr + Arr = X \\ &A''pq + A'(ps + qr) + Ars = Y \\ &A''qq + 2A'qs + Ass = Z \\ &B''pp + 2B'pr + Brr = X' \\ &B''pq + B'(ps + qr) + Brs = Y' \\ &B''qq + 2B'qs + Bss = Z' \\ &C''pp + 2C'pr + Crr = X'' \\ &C''pq + C'(ps + qr) + Crs = Y'' \\ &C''qq + 2C'qs + Css = Z'', \end{aligned}\]
we get
\[\begin{aligned} 2D\delta &= -AX + 2A'Y - A''Z \\ 2D\varepsilon &= -BX + 2B'Y - B''Z \\ 2D\theta &= -CX + 2C'Y - C''Z \\ 2D\delta' &= -AX' + 2A'Y' - A''Z' \\ 2D\varepsilon' &= -BX' + 2B'Y' - B''Z' \\ 2D\theta' &= -CX' + 2C'Y' - C''Z' \\ 2D\delta'' &= -AX'' + 2A'Y'' - A''Z'' \\ 2D\varepsilon'' &= -BX'' + 2B'Y'' - B''Z'' \\ 2D\theta'' &= -CX'' + 2C'Y'' - C''Z''. \end{aligned}\]
\NFolio{H69}{9}But if we substitute for the numbers \(p\), \(q\), \(r\), \(s\) their values in terms of \(t\), \(u\), \(v\), \(w\), using the formulas found in \Go{en-H69-s1}{§ 1}, we get
\[\begin{aligned} \delta &= -2Duu + a(2tt - 1) \\ \varepsilon &= -2Duv + b''(2tt - 1) - t \frac{\partial G}{\partial w} \\ \theta &= -2Duw + b'(2tt - 1) + t \frac{\partial G}{\partial v} \\ \delta' &= -2Dvu + b''(2tt - 1) + t \frac{\partial G}{\partial w} \\ \varepsilon' &= -2Dvv + a'(2tt - 1) \\ \theta' &= -2Dvw + b(2tt - 1) - t \frac{\partial G}{\partial u} \\ \delta'' &= -2Dwu + b'(2tt - 1) - t \frac{\partial G}{\partial v} \\ \varepsilon'' &= -2Dwv + b(2tt - 1) + t \frac{\partial G}{\partial u} \\ \theta'' &= -2Dww + a''(2tt - 1). \end{aligned}\]
From the identity
\[\begin{vmatrix} \pi & \sigma & \tau \\ \pi' & \sigma' & \tau' \\ \pi'' & \sigma'' & \tau'' \end{vmatrix} = \begin{vmatrix} \frac{d}{D} & \frac{e''}{D} & \frac{e'}{D} \\ \frac{e''}{D} & \frac{d'}{D} & \frac{e}{D} \\ \frac{e'}{D} & \frac{e}{D} & \frac{d''}{D} \end{vmatrix} . \begin{vmatrix} \delta & \varepsilon & \theta \\ \delta' & \varepsilon' & \theta' \\ \delta'' & \varepsilon'' & \theta'' \end{vmatrix}\]
we now get without any trouble the expressions for the entries \(\pi\), \(\sigma\), \(\ldots\) given in our theorem.

\Head{\emph{Corollary.}}
If we introduce the quantities \(\frac{u}{t} = \lambda\), \(\frac{v}{t} = \mu\), \(\frac{w}{t} = \nu\), the entries \(\pi\), \(\sigma\), \(\ldots\) become rational in \(\lambda\), \(\mu\), \(\nu\), and to each substitution \(S\) with determinant \(+1\) there belongs only one system \(\lambda\), \(\mu\), \(\nu\). This is the form for the entries of the substitutions \(S\) that we promised at the beginning of this paper to derive.

\Head{\SecMark{H69-s4}{§ 4}§ 4.}
We will now add a few points about the expressions for the substitutions \(S\) as we found them in the theorem of \Go{en-H69-s3}{§ 3}, points that follow from our approach without any trouble.

\NFolio{H69}{10}If the system \(t\), \(u\), \(v\), \(w\) belongs to the substitution \(S\), the system \(-t\), \(u\), \(v\), \(w\) must be assigned to the inverse substitution \(S'\). Indeed, if you put \(S\) in the form \(\varphi P\psi\) and \(S'\) in the form \(\varphi P'\psi\), it is clear that necessarily
\[P.P' = \begin{vmatrix} 1 & 0 & 0 \\ 0 & 1 & 0 \\ 0 & 0 & 1 \end{vmatrix}.\]
We can now easily show that if the numbers \(p\), \(q\), \(r\), \(s\) belong to the substitution \(P\), the numbers \(-s\), \(q\), \(r\), \(-p\) are to be assigned to the substitution \(P'\). If we look at formulas (3) of \Go{en-H69-s3}{§ 3}, this leads to what we claimed above.

With our approach it is no harder to find the values of the numbers \(t''\), \(u''\), \(v''\), \(w''\) that correspond to the substitution \(S.S'\), if \(t\), \(u\), \(v\), \(w\) belong to \(S\) and \(t'\), \(u'\), \(v'\), \(w'\) are to be assigned to \(S'\). We formulate this as follows:

\emph{Theorem.} \Sp{If} \(S\) \Sp{and} \(S'\) \Sp{are two substitutions that transform} \(F\) \Sp{into} \(F\) \Sp{and to which the systems}
\[\begin{aligned} &t, \quad u, \quad v, \quad w \\ &t', \quad u', \quad v', \quad w'\end{aligned}\]
\Sp{correspond, the composite substitution} \(S.S'\) \Sp{belongs to the system} \(t''\), \(u''\), \(v''\), \(w''\), \Sp{in which}:
\[\begin{aligned} t'' &= tt' + duu' + d'vv' + d''ww' + e(vw' + wv') + e'(wu' + uw') + e''(uv' + vu') \\ u'' &= tu' + ut' + a(vw' - wv') + b''(wu' - uw') + b'(uv' - vu') \\ v'' &= tv' + vt' + b''(vw' - wv') + a'(wu' - uw') + b(uv' - vu') \\ w'' &= tw' + wt' + b'(vw' - wv') + b(wu' - uw') + a''(uv' - vu'). \end{aligned}\]

\emph{Proof.} If we do what we did in \Go{en-H69-s3}{§ 3} and put \(S = \varphi.P.\psi\), \(S' = \varphi.P'.\psi\), then it also follows that \(SS' = \varphi.PP'.\psi\).

It is easy to see, though, that if the system \(p\), \(q\), \(r\), \(s\) belongs to the substitution \(P\), and the system \(p'\), \(q'\), \(r'\), \(s'\) to the substitution \(P'\), then the system belonging to the substitution \(P'' = P.P'\) is
\[p'' = pp' + qr', \quad q'' = pq' + qs', \quad r'' = rp' + sr', \quad s'' = rq' + ss'.\tag{1}\]

Now we have
\[\left.\begin{aligned} p &= t - u\alpha' - v\beta' - w\gamma', & p' &= t' - u'\alpha' - v'\beta' - w'\gamma' \\ q &= -u\alpha'' - v\beta'' - w\gamma'', & q' &= -u'\alpha'' - v'\beta'' - w'\gamma'' \\ r &= u\alpha + v\beta + w\gamma, & r' &= u'\alpha + v'\beta + w'\gamma \\ s &= t + u\alpha' + v\beta' + w\gamma', & s' &= t' + u'\alpha' + v'\beta' + w'\gamma'\end{aligned}\right\} \tag{2}\]
and, using the formulas given under (5) in \Go{en-H69-s1}{§ 1}, \NFolio{H69}{11}\[t'' = \frac{p'' + s''}{2}.\]
\[\begin{aligned} 2Du'' &= \frac{1}{2} \frac{\partial F}{\partial \alpha} q'' - (p'' - s'') \frac{1}{2} \frac{\partial F}{\partial \alpha'} - \frac{1}{2} \frac{\partial F}{\partial \alpha''} r'' \\ 2Dv'' &= \frac{1}{2} \frac{\partial F}{\partial \beta} q'' - (p'' - s'') \frac{1}{2} \frac{\partial F}{\partial \beta'} - \frac{1}{2} \frac{\partial F}{\partial \beta''} r'' \\ 2Dw'' &= \frac{1}{2} \frac{\partial F}{\partial \gamma} q'' - (p'' - s'') \frac{1}{2} \frac{\partial F}{\partial \gamma'} - \frac{1}{2} \frac{\partial F}{\partial \gamma''} r''.\end{aligned}\]
But if we put
\[\left.\begin{aligned} q''\alpha - (p'' - s'')\alpha' - r''\alpha'' &= L \\ q''\beta - (p'' - s'')\beta' - r''\beta'' &= M \\ q''\gamma - (p'' - s'')\gamma' - r''\gamma'' &= N,\end{aligned}\right\} \tag{3}\]
then
\[\left.\begin{aligned} 2Du'' &= aL + b''M + b'N \\ 2Dv'' &= b''L + a'M + bN \\ 2Dw'' &= b'L + bM + a''N.\end{aligned}\right\} \tag{4}\]
If, in turn, we insert in (3) the expressions for the quantities \(p''\), \(q''\), \(r''\), \(s''\) in terms of \(t\), \(u\), \(v\), \(w\), \(t'\), \(u'\), \(v'\), \(w'\) that follow by combining formulas (1) and (2) of this section, we have, still with the help of \Go{en-H69-s1}{§ 1}:
\[\left.\begin{aligned} L &= t \frac{\partial G}{\partial u'} + t' \frac{\partial G}{\partial u} + 2(vw' - wv')D \\ M &= t \frac{\partial G}{\partial v'} + t' \frac{\partial G}{\partial v} + 2(wu' - uw')D \\ N &= t \frac{\partial G}{\partial w'} + t' \frac{\partial G}{\partial w} + 2(uv' - vu')D\end{aligned}\right\} \tag{5}\]
\[t'' = tt' + duu' + d'vv' + d''ww' + e(vw' + wv') + e'(uw' + wu') + e''(uv' + vu').\]
These are sufficient to prove our theorem.

\Head{\SecMark{H69-s5}{§ 5}§ 5.}
In the arithmetic theory of ternary forms whose coefficients are integers, the main task is to find the substitutions \(S\) whose entries are integers.

If we choose integers for \(t\), \(u\), \(v\), \(w\) that satisfy the equation
\[tt - G(u, v, w) = 1,\]
the corresponding substitutions \(S\) have integer entries. --- But the converse generally does \Sp{not} hold, namely that such substitutions \(S\) correspond \Sp{only} to integer values of \(t\), \(u\), \(v\), \(w\).

\NFolio{H69}{12}The substitutions \(S\), however, that correspond to integer values of \(t\), \(u\), \(v\), \(w\) form a single important genus, and it is very easy to see how much importance to attach to it. For if they are composed with a finite number of other substitutions \(S\) with integer entries, they generate the whole genus of substitutions (with integer entries), in such a way that in this enumeration of substitutions each one appears just once.

We have proved this theorem rigorously for the kind of ternary forms that admit a representation of zero. It rests chiefly on the theorem of \Go{en-H69-s2}{§ 2} of my paper “de aequationibus secundi gradus indeterminatis.”

\ShortRule
\Center{Berlin, printed by Gustav Schade.}
\NFolio{H69T}{1}\InnerTitle{\Sp{Theses}.}
I. Letters can delight the mind in the same way as art.

II. Spinoza rightly attributes to mathematics (Eth. part I, prop. XXXVI, app.) the power to serve as a standard and a rule for human beings in seeking the truth in all things.

III. In much the same way as the heavenly bodies, the integers make up a whole held together by laws and relations.

\UnitStart{C72a}{1}{1870a. A Theorem on Trigonometric Series}{1}
\Source{Journal für die reine und angewandte Mathematik 72 (1870), pp. 130–138}
\NFolio{C72a}{130}\ChapTitle{On a Theorem Concerning Trigonometric Series.}
\Center{(By Mr. \emph{G. Cantor} in Halle\Fn{Mr. \emph{Heine} prompted me to undertake the following papers. He was kind enough to acquaint me early on with his investigations of trigonometric series. Both papers grew out of the attempt to extend his results so as to avoid any assumption about the \emph{kind} of convergence of the series involved.}.)}
\emph{Riemann}’s investigations in the field of trigonometric series became known through his paper “Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe, Göttingen 1867.”

In §§ 7--10 these investigations concern, to begin with, series in which the coefficients become infinitely small; the remaining series are then reduced to those, provided they converge for even one value of the variable.

In what follows I will prove the theorem:

“If two infinite sequences of magnitudes, \(a_1,\penalty300  a_2,\penalty300  \ldots,\penalty300  a_n,\penalty300  \ldots\) and \(b_1,\penalty300  b_2,\penalty300  \ldots,\penalty300  b_n,\penalty300  \ldots\), are such that the limit of
\[a_n \sin nx + b_n \cos nx\]
as \(n\) increases is zero for every value of \(x\) lying in a given interval \((a < x < b)\) of the real domain of magnitudes, then both \(a_n\) and \(b_n\) converge to the limit zero as \(n\) increases.”

Applied to trigonometric series, this theorem shows that a series of this kind
\[\frac{1}{2} b_0 + a_1 \sin x + b_1 \cos x + \cdots + a_n \sin nx + b_n \cos nx + \cdots\]
can converge for all values of \(x\) in a given interval \((a < x < b)\) of the real domain of magnitudes only if the coefficients \(a_n\), \(b_n\) become infinitely small as \(n\) increases.

As several passages of the paper cited above show, this fact was known to \emph{Riemann}; it seems, however, that he proved it only for those cases in which the coefficients \NFolio{C72a}{131}\(a_n\), \(b_n\) can be assumed to have the form of the integral expressions
\[\frac{1}{\pi} \int_{-\pi}^{+\pi} f(t) \sin nt\, dt, \quad \frac{1}{\pi} \int_{-\pi}^{+\pi} f(t) \cos nt\, dt.\]

\Head{\SecMark{C72a-s1}{§. 1}§. 1.}
I begin with the lemma:

“Given an infinite sequence of positive integers
\[u, v, w, x, \ldots\tag{\(R\).}\]
such that
\[v > 4u, \quad w > 8v, \quad x > 16w, \quad \ldots,\]
there is a numerical magnitude \(\Omega\) with the property that the product \(n\Omega\), when we take for \(n\) one of the numbers (\(R\).), has the form
\[n\Omega = 2z_n + 1 \pm \Theta_n,\]
where \(z_n\) is a positive integer depending on the index \(n\) and \(\Theta_n\) is a positive quantity corresponding to \(n\) that becomes infinitely small as \(n\) goes to infinity along the sequence (\(R\).).”

\Sp{Proof}. Starting from the sequence (\(R\).), I determine a new sequence (\(S\).) of odd integers
\[2g+1, \quad 2h+1, \quad 2i+1, \quad \ldots\tag{\(S\).}\]
by the following rule:

Let \(2g+1\) be determined by the condition that
\[2g+1-\frac{v}{u}\]

be less than or equal to 1 in absolute value. If there is any ambiguity in this determination, choose the smaller of the two odd numbers that satisfy it. Once \(2g+1\) has been determined, \(2h+1\) is determined by the condition that \(2h+1-(2g+1)\frac{w}{v}\) be less than or equal to 1 in absolute value, with any ambiguity resolved as in the first case.

In the same way, determine the third number \(2i+1\) by the condition that \(2i+1-(2h+1)\frac{x}{w}\) be less than or equal to 1 in absolute value, and do the same for all subsequent numbers of the sequence (\(S\).).

\NFolio{C72a}{132}From (\(R\).) and (\(S\).) form the infinite sequence of rational fractions
\[\frac{1}{u}, \quad \frac{2g+1}{v}, \quad \frac{2h+1}{w}, \quad \frac{2i+1}{x}, \quad \ldots.\tag{\(N\).}\]
These fractions approach a fixed limit different from zero, a numerical magnitude that I will denote by \(\Omega\).

To see this, note that, by the way the sequence (\(S\).) was formed, the following inequalities hold:
\[\left(\frac{1}{u} - \frac{2g+1}{v}\right) \leqq \frac{1}{v}, \quad \left(\frac{2g+1}{v} - \frac{2h+1}{w}\right) \leqq \frac{1}{w}, \quad \ldots.\]
Thus the difference between the first fraction of the sequence (\(N\).) and any later one is no greater than the sum
\[\frac{1}{v} + \frac{1}{w} + \frac{1}{x} + \cdots \text{ in infinitum};\]
likewise, the difference between the second fraction and any later one is no greater than the sum
\[\frac{1}{w} + \frac{1}{x} + \cdots \text{ in infinitum};\]
and the same applies to the differences between the remaining fractions in the sequence (\(N\).).

Since the series \(\frac{1}{v} + \frac{1}{w} + \cdots\) converges, by the conditions to which the numbers (\(R\).) are subject, it follows that the difference between any two fractions (\(N\).) becomes infinitely small as they move farther and farther out in the sequence (\(N\).). This is the necessary and sufficient condition for the fractions (\(N\).) to approach a fixed limit \(\Omega\).

This numerical magnitude \(\Omega\) is different from zero: as we have seen, it differs from the first approximating fraction \(\frac{1}{u}\) by at most the sum
\[\frac{1}{v} + \frac{1}{w} + \cdots;\]
but that sum is less than \(\frac{1}{v}(1 + \frac{1}{8} + \cdots)\), that is, less than \(\frac{5}{4v}\), and so also less than \(\frac{5}{16u}\); thus \(\Omega\) lies between
\[\frac{11}{16u} \text{ and } \frac{21}{16u}.\]
It is now not hard to see that \(\Omega\) has the properties stated in the lemma if we take
\[z_u = 0, \quad z_v = g, \quad z_w = h, \quad z_x = i, \quad \ldots.\]
\NFolio{C72a}{133}For we have
\[\left(\Omega - \frac{1}{u}\right) \leqq \frac{1}{v} + \frac{1}{w} + \cdots, \quad \text{ so } \quad (\Omega u - 1) < \frac{1}{2};\]
further,
\[\left(\Omega - \frac{2g+1}{v}\right) \leqq \frac{1}{w} + \frac{1}{x} + \cdots, \quad \text{ so } \quad (\Omega v - 2g - 1) < \frac{1}{4};\]
and likewise
\[(\Omega w - (2h+1)) < \frac{1}{8} \text{ u. s. f.}\]
So the differences
\[u\Omega - 2z_u - 1, \quad v\Omega - 2z_v - 1, \quad w\Omega - 2z_w - 1, \quad \ldots,\]
which I have denoted by
\[\pm \Theta_u, \quad \pm \Theta_v, \quad \pm \Theta_w, \quad \ldots,\]
decrease faster than the fractions
\[\frac{1}{2}, \quad \frac{1}{4}, \quad \frac{1}{8}, \quad \ldots.\]
This was to be proved.

\Head{\SecMark{C72a-s2}{§. 2}§. 2.}
“The numerical magnitude \(\Omega\) can be determined by modifying the rule for forming it so that it falls within a given interval of the real domain of magnitudes.”

If the interval from 0 to 2 is divided into \(2\nu\) equal intervals, and \(\Omega\) is to fall in the \(\mu\)th of them, follow this rule:

Begin using the sequence (\(R\).) only at the term that exceeds \(6\nu\). For brevity, suppose that already \(u > 6\nu\). Determine the odd number \(2f+1\) so that the fraction \(\frac{2f+1}{u}\) lies between the bounds \(\frac{3\mu-2}{3\nu}\) and \(\frac{3\mu-1}{3\nu}\); the odd numbers \(2g+1\), \(2h+1\), \(\ldots\) are to satisfy, in much the same sense as above, the conditions
\[\begin{gathered} \left(2g+1-(2f+1)\frac{v}{u}\right) \leqq 1, \\ \left(2h+1-(2g+1)\frac{w}{v}\right) \leqq 1 \\ \ldots,\end{gathered}\]
so that we have
\[\begin{gathered} \left(\frac{2f+1}{u} - \frac{2g+1}{v}\right) \leqq \frac{1}{v}, \\ \left(\frac{2g+1}{v} - \frac{2h+1}{w}\right) \leqq \frac{1}{w}, \\ \ldots.\end{gathered}\]
\NFolio{C72a}{134}The limit \(\Omega\) that the approximating fractions
\[\frac{2f+1}{u}, \quad \frac{2g+1}{v}, \quad \frac{2h+1}{w}, \quad \ldots\]
approach then falls between \(\frac{2f+1}{u} - \frac{5}{16u}\) and \(\frac{2f+1}{u} + \frac{5}{16u}\), and hence, by the choices we made for \(2f+1\) and \(u\), between
\[\frac{3\mu-2}{3\nu} - \frac{5}{6.16.\nu} \text{ and } \frac{3\mu-1}{3\nu} + \frac{5}{6.16.\nu},\]
and all the more so between
\[\frac{\mu-1}{\nu} \text{ and } \frac{\mu}{\nu}.\]
Here, too, the numerical magnitude \(\Omega\) has the properties stated in the lemma if we take
\[z_u = f, \quad z_v = g, \quad z_w = h, \quad \ldots.\]

\Head{\SecMark{C72a-s3}{§. 3}§. 3.}
When I say of an infinite sequence of magnitudes
\[\varrho_1, \varrho_2, \varrho_3, \ldots, \varrho_n, \ldots\tag{\(G\).}\]
that \(\lim \varrho_n = 0\), I mean that, if \(\delta\) is an arbitrarily given quantity, a finite number of terms can be removed from the sequence (\(G\).) so that all those remaining are less than \(\delta\).

It is implicit in this definition that if \(\lim \varrho_n = 0\) and
\[\alpha, \beta, \gamma, \ldots\]
is any infinite sequence of numbers selected from the sequence of positive integers, then in the sequence of magnitudes
\[\varrho_\alpha, \varrho_\beta, \varrho_\gamma, \ldots\tag{\(G'\).}\]
we can find terms less than an arbitrarily given quantity \(\delta\).

It has important consequences that this statement can be reversed by the following theorem:

“Given an infinite sequence of magnitudes (\(G\).), if we know that in every infinite sequence of magnitudes (\(G'\).) selected from (\(G\).) there are terms less than an arbitrarily given quantity \(\delta\), then
\[\lim \varrho_n = 0.\text{”}\]

\NFolio{C72a}{135}\Sp{Proof}. Let \(\Delta'\), \(\Delta''\), \(\ldots\) be any steadily decreasing sequence of quantities that become infinitely small, for example the sequence \(1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots,\penalty300  \frac{1}{n},\penalty300  \ldots\). First remove from the sequence (\(G\).) the terms greater than \(\Delta'\), then from those that remain remove the terms greater than \(\Delta''\), and so on. None of these operations removes infinitely many terms, for otherwise there would be an infinite sequence (\(G'\).) whose terms were all greater than a nonzero quantity \(\Delta^{(\nu)}\), contrary to the hypothesis. Thus the sequence of magnitudes (\(G\).) is such that, for an arbitrarily small given quantity \(\Delta^{(\nu)}\), we can remove a finite number of its terms and all the remaining ones will be less than \(\Delta^{(\nu)}\). So \(\lim \varrho_n = 0\).

This gives the following corollary:

“Given an infinite sequence of magnitudes (\(G\).), if from every sequence of magnitudes (\(G'\).) selected from (\(G\).) we can select a new sequence of magnitudes
\[\varrho_u, \varrho_v, \varrho_w, \ldots\tag{\(G''\).}\]
in which the terms become infinitely small as the index increases, then
\[\lim \varrho_n = 0.\text{”}\]

\Head{\SecMark{C72a-s4}{§. 4}§. 4.}
\Sp{Theorem}. “If for every real value of \(x\) between given bounds \((a < x < b)\) we have
\[\lim (a_n \sin nx + b_n \cos nx) = 0,\]
then both
\[\lim a_n = 0, \quad \text{ and } \quad \lim b_n = 0.\text{”}\]

\Sp{Proof}. We will put \(a_n \sin nx + b_n \cos nx\) in the form \(\varrho_n \cos(\varphi_n - nx)\), where \(\varrho_n = \sqrt{a_n^2 + b_n^2}\) and \(\varphi_n\) is the arc between 0 and \(2\pi\) whose sine is \(\frac{a_n}{\varrho_n}\) and whose cosine is \(\frac{b_n}{\varrho_n}\). In this way we need only show that \(\lim \varrho_n = 0\) in order to conclude at once that \(\lim a_n = 0\), \(\lim b_n = 0\).

Denote the sequence \(\varrho_1,\penalty300  \varrho_2,\penalty300  \ldots,\penalty300  \varrho_n,\penalty300  \ldots\) by (\(G\).). Let
\[\varrho_\alpha, \varrho_\beta, \ldots\tag{\(G'\).}\]
be any infinite sequence selected from (\(G\).); I will then show that we can select from (\(G'\).) an infinite sequence
\[\varrho_u, \varrho_v, \varrho_w, \ldots\tag{\(G''\).}\]
whose terms become infinitely small as the index increases.

\NFolio{C72a}{136}For this purpose, consider the infinite sequence
\[\varphi_\alpha, \varphi_\beta, \varphi_\gamma, \ldots. \tag{1.}\]
Since its terms all lie between 0 and \(2\pi\), there must be an interval of length \(\frac{\pi}{4}\) that contains infinitely many terms of sequence (1.).

To fix ideas, let \(\left(\Phi \leqq \varphi \leqq \Phi + \frac{\pi}{4}\right)\) be such an interval (so that \(\Phi\) is a definite quantity between 0 and \(\frac{7\pi}{4}\)), and let
\[\varphi_{\alpha'}, \quad \varphi_{\beta'}, \quad \varphi_{\gamma'}, \quad \ldots\tag{2.}\]
be an infinite sequence of magnitudes selected from (1.) whose terms all lie in this interval.

From the sequence of numbers
\[\alpha', \quad \beta', \quad \gamma', \quad \ldots\]
I select an infinite sequence of numbers
\[u, \quad v, \quad w, \quad \ldots\tag{\(R\).}\]
that satisfies the conditions of the lemma in \Go{en-C72a-s1}{§ 1} and in which, moreover, \(u\) is taken so large that we can place the numerical magnitude \(\Omega\) defined in \Go{en-C72a-s2}{§ 2} in the interval \(\left(\frac{a}{\pi} \cdots \frac{b}{\pi}\right)\), and hence also in the longer interval \(\left(\frac{2a}{\pi} \cdots \frac{2b}{\pi}\right)\). The infinite sequence of magnitudes
\[\varrho_u, \quad \varrho_v, \quad \varrho_w, \quad \ldots, \tag{\(G''\).}\]
evidently selected from (\(G'\).), is the one whose terms I will now show to become infinitely small as the index increases.

First I point out that the terms of the sequence
\[\varphi_u, \quad \varphi_v, \quad \varphi_w, \quad \ldots,\tag{\(F\).}\]
which runs alongside (\(G''\).), lie in the interval \(\left(\Phi \ldots \Phi + \frac{\pi}{4}\right)\). I distinguish two cases, according as this interval contains one of the two quantities \(\frac{\pi}{2}\) and \(\frac{3\pi}{2}\) or neither of them.

\Head{\SecMark{C72a-h493}{First Case:}\Sp{First Case}:}
I. The interval \(\left(\Phi \ldots \Phi + \frac{\pi}{4}\right)\) contains neither \(\frac{\pi}{2}\) nor \(\frac{3\pi}{2}\). I can specify a nonzero quantity \(\varepsilon\) such that the absolute value of \(\cos \varphi\) is greater than \(\varepsilon\) for every value of \(\varphi\) in the interval \(\left(\Phi \ldots \Phi + \frac{\pi}{4}\right)\).

\NFolio{C72a}{137}Following the directions in \Go{en-C72a-s2}{§ 2}, determine a numerical magnitude \(\Omega\) such that:

1) \(\Omega\) lies between \(\frac{a}{\pi}\) and \(\frac{b}{\pi}\),

2) \(\Omega n - (2z_n + 1) = \pm \Theta_n\) becomes infinitely small as we take for \(n\) the increasing numbers of the sequence (\(R\).).

If we set \(x = \pi\Omega\) in the sequence
\[\varrho_u \cos(\varphi_u - ux), \quad \varrho_v \cos(\varphi_v - vx), \quad \varrho_w \cos(\varphi_w - wx), \quad \ldots,\tag{\(P\).}\]
which runs alongside the sequences (\(G''\).) and (\(F\).), it is clear that from some index onward the cosines in the sequence (\(P\).) are all greater in absolute value than \(\frac{\varepsilon}{2}\).

By the hypothesis of the theorem, the terms of the sequence (\(P\).) themselves become infinitely small as the index increases for every value of \(x\) between the bounds \(a\) and \(b\), hence also for \(x = \pi\Omega\); it follows that the terms of the sequence (\(G''\).) become infinitely small as the index increases.

\Head{\SecMark{C72a-h500}{Second Case}\Sp{Second Case}.}
II. The interval \(\left(\Phi \ldots \Phi + \frac{\pi}{4}\right)\) contains either \(\frac{\pi}{2}\) or \(\frac{3\pi}{2}\); then the interval \(\left(\Phi + \frac{\pi}{2} \ldots \Phi + \frac{3\pi}{4}\right)\) contains no odd multiple of \(\frac{\pi}{2}\), and I can specify a nonzero quantity \(\varepsilon'\) such that the absolute value of \(\cos \varphi\) is greater than \(\varepsilon'\) for every value of \(\varphi\) in the interval \(\left(\Phi + \frac{\pi}{2} \ldots \Phi + \frac{3\pi}{4}\right)\).

Following the directions in \Go{en-C72a-s2}{§ 2}, determine a numerical magnitude \(\Omega\) such that:

1) \(\Omega\) lies between \(\frac{2a}{\pi}\) and \(\frac{2b}{\pi}\),

2) \(\Omega n - (2z_n + 1) = \pm \Theta_n\) becomes infinitely small as we take for \(n\) the increasing numbers of the sequence (\(R\).).

If we set \(x = \frac{\pi}{2}\Omega\) in the sequence
\[\varrho_u \cos(\varphi_u - ux), \quad \varrho_v \cos(\varphi_v - vx), \quad \ldots,\tag{\(P\).}\]
it is clear that the cosines in it, from some index onward, are all greater in absolute value than \(\frac{\varepsilon'}{2}\).

The same holds for the terms of the sequence (\(P\).) themselves as in I: as the index increases they become infinitely small for every value of \(x\) between the \NFolio{C72a}{138}bounds \(a\) and \(b\), hence also for \(x = \frac{\pi}{2}\Omega\). So in this case, too, the terms of the sequence (\(G''\).) become infinitely small as the index increases. —

We have thus shown that if (\(G'\).) is any infinite sequence selected from (\(G\).), we can select from it a sequence (\(G''\).) whose terms become infinitely small as the index increases.

By the corollary of \Go{en-C72a-s3}{§ 3}, this is enough to conclude that
\[\lim \varrho_n = 0.\]

Berlin, March 20, 1870.

\UnitStart{C72b}{1}{1870b. Trigonometric Series: Uniqueness}{1}
\Source{Journal für die reine und angewandte Mathematik 72 (1870), pp. 139–142}
\NFolio{C72b}{139}\ChapTitle{Proof That a Function \(f(x)\) Given by a Trigonometric Series for Every Real Value of \(x\) Can Be Represented in This Form in Only One Way.}
\Center{(By Mr. \emph{G. Cantor} in Halle.)}
If a function \(f(x)\) of a real variable \(x\) is given by a trigonometric series that converges for every value of \(x\),
\[f(x) = \frac{1}{2} b_0 + (a_1 \sin x + b_1 \cos x) + \cdots + (a_n \sin nx + b_n \cos nx) + \cdots,\]
it is important to know whether there are any other series of the same form that likewise converge for every value of \(x\) and represent the function \(f(x)\). This question, which has been raised only recently, cannot be settled, as is commonly supposed, by multiplying the equation by \(\cos n(x-t)dx\) and integrating term by term from \(-\pi\) to \(+\pi\) (in which case the integral arising from the \(n\)th term would indeed be the only one on the right-hand side not to vanish). For, quite apart from the assumption that \(f(x)\) can be integrated, the integration of a series
\[A_0 + A_1 + \cdots + A_n + \cdots,\]
in which the \(A_n\) are functions of a variable \(x\), can be carried out term by term without reservation only if the remainder left after removing the first \(n\) terms becomes infinitely small \emph{simultaneously} for all values of \(x\) in the interval of integration. So if we set
\[f(x) = A_0 + A_1 + \cdots + A_n + R_n,\]
then for a given quantity \(\varepsilon\) there must be an integer \(m\) such that, for \(n \eqqgtr m\), the absolute value of \(R_n\) is less than \(\varepsilon\) for all values of \(x\) under consideration.

For the smallest integer \(m\) that, for a given \(x\), satisfies the condition that the absolute value of \(R_n\) is less than \(\varepsilon\) whenever \(n \eqqgtr m\) is a discontinuous function of \(x\) and \(\varepsilon\). If, under these circumstances, \NFolio{C72b}{140}we denote it more precisely by \(m(x, \varepsilon)\), we do not know whether, for a given \(\varepsilon\), the function \(m(x, \varepsilon)\) stays below a finite bound for all values of \(x\). In fact, it is easy to see that if \(f(x)\) has a discontinuity at \(x = x_1\), the function \(m(x, \varepsilon)\) must take values exceeding any bound we can specify as \(x\) comes infinitely close to \(x_1\) with \(\varepsilon\) held fixed.

It follows that this route cannot establish the uniqueness of the representation of a function by a trigonometric series that converges for every value of \(x\).

The paper by \emph{Riemann}, “Ueber die Darstellung einer Function durch eine trigonometrische Reihe, Göttingen 1867,” led me to another route that reaches the goal, which I will briefly describe here.

First I point out that, as I proved in my paper “Ueber einen die trigonometrischen Reihen betreffenden Lehrsatz,” in a trigonometric series
\[A_0 + A_1 + \cdots + A_n + \cdots\]
that converges for every value of \(x\) in a given interval of the real domain of magnitudes, however small the interval, the coefficients \(a_n\), \(b_n\) become infinitely small as \(n\) increases.

Now suppose we have two trigonometric series that converge for every real value of \(x\) and take the same value, hence represent the same function \(f(x)\). Subtracting one from the other gives a representation of zero that converges for every value of \(x\):
\[0 = C_0 + C_1 + \cdots + C_n + \cdots,\tag{1.}\]
where \(C_0 = \frac{1}{2} d_0\), \(C_n = c_n \sin nx + d_n \cos nx\), and, by what we have just said, the coefficients \(c_n\), \(d_n\) become infinitely small as \(n\) increases. With \emph{Riemann}, I form from series (1.) the function
\[F(x) = C_0 \frac{xx}{2} - C_1 - \cdots - \frac{C_n}{nn} - \cdots. \tag{2.}\]
It is a function of \(x\) continuous in a neighborhood of every value of \(x\)\Fn{To see this, it would be enough to know that the \(c_n\), \(d_n\) lie below a bound that can be specified, but proving this would likely require the same means as showing that \(\lim c_n = 0\) and \(\lim d_n = 0\).}, and according to Theorem 1 in § 8 of the paper just mentioned it has the property that, for every value of \(x\), the second difference quotient \NFolio{C72b}{141}\[\frac{F(x+\alpha) - 2F(x) + F(x-\alpha)}{\alpha\alpha}\]
approaches the limit zero as \(\alpha\) decreases to zero.

Let us keep these two facts about the function \(F(x)\) in mind:

I. that it is continuous in a neighborhood of every value of \(x\),

II. that the limit of its second difference quotient as \(\alpha\) decreases to zero is zero for every value of \(x\). From this we can show that \(F(x)\) is a polynomial of degree one, \(cx + c'\). Mr. \emph{Schwarz} in Zurich communicated the following proof to me\Fn{This proof rests essentially on the theorem often stated and proved in Mr. \emph{Weierstrass}’s lectures: \NPar “A continuous function \(\varphi(x)\) given on an interval \((a \ldots b)\) (including its endpoints) of the real variable \(x\) \emph{attains} the maximum \(g\) of the values it can take for at least one value \(x_0\) of the variable, so that \(\varphi(x_0) = g\).” \NPar \emph{Ossian Bonnet} gave a similar proof, also based on this, of the fundamental theorem of differential calculus; it can be found in “\emph{Cours de calcul différentiel et intégral}, par \emph{J. A. Serret}, Paris 1868,” in the first volume, pp. 17--19.}.

Suppose a function \(F_1(x)\) given on an interval \((a \ldots b)\) of the real variable \(x\) satisfies conditions I and II, the first in a neighborhood of every value of \(x\) in the interval and the second for every interior value \(x\). Take \(i\) to be positive or negative one and \(\varkappa\) to be any real quantity, and consider the function
\[\varphi(x) = i\left\{F_1(x) - F_1(a) - \frac{x-a}{b-a}(F_1(b) - F_1(a))\right\} - \frac{\varkappa^2}{2}(x-a)(b-x).\]
The hypotheses about \(F_1(x)\) imply that \(\varphi(x)\) is continuous on the interval \((a \ldots b)\) and that for every interior value \(x\) the limit of its second difference quotient as \(\alpha\) decreases to zero is \(\varkappa^2\). Further, \(\varphi(a) = 0\), \(\varphi(b) = 0\). If, then, we denote
\[\varphi(x+\alpha) - 2\varphi(x) + \varphi(x-\alpha) \text{ by } \varphi(x, \alpha),\]
we have that for every interior value \(x\), as \(\alpha\) decreases to zero, \(\varphi(x, \alpha)\) is approximately equal to \(\varkappa^2 \alpha^2\), and so is positive and nonzero for sufficiently small values of \(\alpha\). It follows that \(\varphi(x)\) is positive for no value of \(x\) in the interval. Indeed, at the endpoints \(\varphi(x) = 0\); if \(\varphi(x)\) were positive at an interior value, the \emph{maximum} of the values that \(\varphi(x)\) can take would also be a positive quantity and would be \emph{attained} for at least one \emph{interior value} \(x_0\) of \(x\). Thus, for sufficiently small \NFolio{C72b}{142}values of \(\alpha\), we would have \(\varphi(x_0+\alpha) - \varphi(x_0) \eqqless 0\), \(\varphi(x_0-\alpha) - \varphi(x_0) \eqqless 0\), and hence also \(\varphi(x_0, \alpha) \eqqless 0\), whereas \(\varphi(x_0, \alpha)\) is positive for sufficiently small values of \(\alpha\). So for every value of \(x\) in the interval \((a \ldots b)\), for \(i = \pm 1\) and for any real value of \(\varkappa\), we have
\[\varphi(x) \eqqless 0.\]
Letting \(\varkappa\) decrease to zero gives
\[F_1(x) = F_1(a) + \frac{x-a}{b-a}(F_1(b) - F_1(a)).\]
Thus under the assumptions we have made, \(F_1(x)\) is a polynomial of degree one in \(x\).

This gives for our function \(F(x)\), since the interval here can be extended as far as we please, the form \(F(x) = cx + c'\), valid for every value of \(x\), and so for every value of \(x\) we have
\[C_0 \frac{xx}{2} - cx - c' = C_1 + \frac{C_2}{4} + \cdots + \frac{C_n}{nn} + \cdots.\]
From the periodicity on the right-hand side it follows first that both \(c = 0\) and \(C_0 = \frac{d_0}{2} = 0\), so that we are left with the equation
\[-c' = C_1 + \frac{C_2}{4} + \cdots + \frac{C_n}{nn} + \cdots. \tag{3.}\]
The series on the right is such that for a given \(\varepsilon\) we can specify an integer \(m\) such that, when \(n \eqqgtr m\), the absolute value of the remainder \(R_n\) is less than \(\varepsilon\) \emph{for all values of \(x\)}.

So we can multiply equation (3.) by \(\cos n(x-t)dx\) and integrate it \emph{term by term} from \(-\pi\) to \(+\pi\); the result is
\[c_n \sin nt + d_n \cos nt = 0,\]
where \(t\) is any real quantity. We therefore have \(c_n = 0\), \(d_n = 0\), and we have already concluded that \(d_0 = 0\).

So we reach the result that a representation of zero by a trigonometric series (1.) converging for every single real value of \(x\) is possible only if the coefficients \(d_0\), \(c_n\), \(d_n\) are all equal to zero, and we have the theorem:

“If a function \(f(x)\) of a real variable \(x\) is given by a trigonometric series converging for every value of \(x\), then there is no other series of the same form that likewise converges for every value of \(x\) and represents the same function \(f(x)\).”

Berlin, April 6, 1870.

\UnitStart{C73}{1}{1871a. Note to the Paper Before}{1}
\Source{Journal für die reine und angewandte Mathematik 73 (1871), pp. 294–296}
\NFolio{C73}{294}\ChapTitle{Note on the Paper: Beweis, dass eine für jeden reellen Werth von \(x\) durch eine trigonometrische Reihe gegebene Function \(f(x)\) sich nur auf eine einzige Weise in dieser Form darstellen lässt. Vol. 72, p. 139 of this journal.}
\Center{(By Mr. \emph{G. Cantor} in Halle.)}
In what follows I will add a few remarks to the paper above.

The first\Fn{I owe it to Professor \emph{Kronecker}, who was kind enough to communicate it to me in conversation.} simplifies in a certain respect the proof I attempt there that representations by trigonometric series are unique: it makes the proof independent of the theorem, remarkable in this field of inquiry, that I state and rigorously prove in an earlier paper.

Taking \(u\) to be any fixed quantity, substitute first \(u+x\) and then \(u-x\) for \(x\) in the equation
\[0 = C_0 + C_1 + C_2 + \cdots\tag{1.}\]
and add the two equations. This gives a new equation,
\[0 = e_0 + e_1 \cos x + e_2 \cos 2x + \cdots, \tag{1'.}\]
whose validity for every value of \(x\) follows at once from the unrestricted validity of (1.) that we assumed. — But the coefficients of (1'.), \(e_n = c_n \sin nu + d_n \cos nu\), become infinitely small as \(n\) increases for the simple reason that they coincide with the terms \(C_n\) of (1.) when \(x\) is set equal to \(u\) in them.

Now if the inferences that refer to equation (1.) in the paper are applied unchanged to (1'.), we get
\[e_n = c_n \sin nu + d_n \cos nu = 0,\]
and then, since the quantity \(u\) is arbitrary, we conclude that the coefficients \(c_n\), \(d_n\) vanish.

\NFolio{C73}{295}The second remark concerns a certain extension of the theorem on uniqueness. As proved in the paper, the theorem can be expressed as follows:

“If we have a representation of the value zero by a trigonometric series (1.) that is valid, that is, convergent, \emph{for every value} of \(x\), then the coefficients \(c_n\), \(d_n\) of this representation are equal to zero.”

Now the hypotheses can be modified by giving up, for certain values of \(x\), either the representation of zero by (1.) or the convergence of the series.

Let \(\ldots x_{-1},\penalty300  x_0,\penalty300  x_1,\penalty300  \ldots\) be the infinite sequence of values of \(x\) (increasing in size with the index) for which either the series (1.) ceases to converge or the right-hand side takes a nonzero value, and let the \(x_\nu\) be subject to the restriction that \emph{only finitely many} occur in any finite interval. It then follows from the paper that the function denoted there by \(F(x)\) agrees with a linear function \(k_\nu x + l_\nu\) on each interval \((x_\nu \ldots x_{\nu+1})\); so all that remains is to establish the identity of these linear functions, in order to apply to \(F(x)\) the further inferences in the paper, which lead to the vanishing of the coefficients \(c_n\), \(d_n\).

We give \emph{this proof} of identity for each pair of neighboring functions \(k_\nu x + l_\nu\), \(k_{\nu+1} x + l_{\nu+1}\), and hence for all of them, using the very same procedure that Professor \emph{Heine} introduces for an analogous question in the paper “Ueber trigonometrische Reihen,” vol. 71, p. 353 of this journal. We need only consider the continuity of the function \(F(x)\) and the second of \emph{Riemann}’s theorems in his paper (see \emph{Riemann}, über die Darstellbarkeit einer Function durch eine trigonometrische Reihe, Abh. d. Göttinger Gesellsch. vol. 13) for the value \(x_{\nu+1}\) of \(x\). We find
\[F(x_{\nu+1}) = k_\nu x_{\nu+1} + l_\nu \text{ and } \lim \frac{x_{\nu+1}(k_{\nu+1} - k_\nu) + l_{\nu+1} - l_\nu + \alpha(k_{\nu+1} - k_\nu)}{\alpha} = 0 \text{ when } \lim \alpha = 0,\]
which is possible only if \(k_\nu = k_{\nu+1}\) and \(l_\nu = l_{\nu+1}\). —

This extension of the theorem is by no means the last; I have succeeded in finding a much farther-reaching extension, also based on a rigorous procedure, which I will communicate on another occasion.

Finally, let me change an \emph{expression} in the paper discussed here.

\NFolio{C73}{296}In a footnote there I cite the theorem:

“A continuous function \(\varphi(x)\) given on an interval \((a \ldots b)\) (including its endpoints) of the real variable \(x\) attains the \emph{maximum} \(g\) of the values it can take for at least one value \(x_0\) of the variable, so that \(\varphi(x_0) = g\).”

Here, as the sense makes clear, by \emph{maximum} I did not mean the concept ordinarily associated with that word (which already includes attainment), but the \emph{least upper bound} of the values of \(\varphi(x)\); accordingly the latter expression would be preferable. —

From the concept of a \emph{set of values} \emph{given} (defined) in a finite domain, we infer that the set always has a least upper bound, \emph{that is, a quantity \(g\) related to the set of values in such a way that, for any chosen positive quantity \(\varepsilon\), there is at least one value in the set greater than \(g-\varepsilon\) and less than or equal to \(g\), but there is no value in the set greater than \(g\).} —

Take, for example, the set of values consisting of all the values of a finite, single-valued function \(\varphi(x)\) given on an interval \((a \ldots b)\) (including its endpoints). This set of values then has a least upper bound \(g\). If we add the condition that \(\varphi(x)\) is continuous throughout, we infer further that the function also attains its least upper bound \(g\), that is, that there is a value \(x_0\) of \(x\) for which \(\varphi(x_0) = g\). This is the meaning of the theorem cited, in agreement with the source given for it. —

Berlin, January 6, 1871.

\ShortRule
\Head{\Sp{Misprints}.}
In the paper Ueber einen die trigonometrischen Reihen betreffenden Lehrsatz, \Go{en-f-C72a-130}{vol. 72, p. 130} of this journal:

On p. 133, line 4 from the top, for \((\Omega w - 2g - 1) < \frac{1}{4}\) read \((\Omega v - 2g - 1) < \frac{1}{4}\)

- - Z. 5 - - - \((\Omega x - (2h+1)) < \frac{1}{8}\), - - \((\Omega w - 2h - 1) < \frac{1}{8}\).

\UnitStart{M04}{1}{1871b. On Trigonometric Series}{1}
\Source{Mathematische Annalen 4 (1871), pp. 139–143}
\NFolio{M04}{139}\ChapTitle{On Trigonometric Series.}
\Center{By \textsc{Cantor} in \textsc{Halle} on the Saale.}
In vol. 72 of the Journal für die reine und angewandte Mathematik I derive a theorem on the coefficients of trigonometric series becoming infinitely small under certain hypotheses. I would like to present the proof this requires in a way that perhaps leaves nothing to be desired in clarity and simplicity. In the sequence of theorems I will derive below, the one in question is the last, and the others serve as lemmas.

I. “\emph{If \(x_1,\penalty300  x_2,\penalty300  \ldots x_n,\penalty300  \ldots\) is a given infinite sequence of positive integers subject only to the conditions}
\[x_2 \geqq kx_1, \quad x_3 \geqq k^2 x_2, \quad x_n \geqq k^{n-1} x_{n-1}, \ldots,\]
\emph{where \(k > 1\), then there are numerical magnitudes \(\Omega\) related to the sequence of numbers \(x_1, x_2, \cdots\) in such a way that the product \(x_n \Omega\) differs from an odd integer \(2y_n + 1\) by a quantity \(\Theta_n\) that becomes infinitely small as we let \(n\) grow to infinity; in fact, the numerical magnitude \(\Omega\) can be found within an arbitrarily specified interval \((\alpha \ldots \beta)\).}”

\emph{Proof:} I will denote the length of the interval \((\alpha \ldots \beta)\) by \(i\) and assume that the interval lies on the positive side, as we may: if a numerical magnitude \(\Omega\) has the asserted property, then \(-\Omega\) retains it too, provided that instead of \(2y_n + 1\) we take the number \(-(2y_n + 1)\). Divide the interval into three equal parts. Let \(\gamma\) and \(\delta\) be the points of division, so that \(\alpha\gamma = \gamma\delta = \delta\beta = \frac{i}{3}\).

\Drawing{M04_139}
Let \(x_\nu\) be the first of the numbers \(x_n\) that exceeds the greater of the two quantities \(\frac{3}{(k-1)i}\) and \(\frac{6}{i}\).

We choose the odd number \(2y_\nu + 1\) so that the fraction \(\frac{2y_\nu + 1}{x_\nu}\) falls in the interval \(\gamma\delta\). This is possible because \(x_\nu > \frac{6}{i}\). Then \NFolio{M04}{140}we determine the odd numbers \(2y_{\nu+1} + 1, 2y_{\nu+2} + 1, \ldots\) so that
\[\begin{gathered} \left(2y_{\nu+1} + 1 - (2y_\nu + 1)\frac{x_{\nu+1}}{x_\nu}\right) \leqq 1 \\ \ldots \\ \left(2y_{n+1} + 1 - (2y_n + 1)\frac{x_{n+1}}{x_n}\right) \leqq 1\text{\Fn{By \((z)\) I always mean the absolute value of the quantity \(z\).}}. \end{gathered} \tag{\textsf{A}}\]
I add that if there is any ambiguity at any point about the number \(2y_n + 1\), we always take the smaller number. The system of conditions (\textsf{A}) then defines a unique sequence of odd numbers \(2y_n + 1\) from \(n = \nu\) onward. For smaller values of \(n\), assign to \(2y_n + 1\), for the sake of uniformity, any odd numbers.

The numbers \(x_n\) and \(y_n\) now determine an infinite sequence of fractions
\[\frac{2y_1 + 1}{x_1}, \quad \frac{2y_2 + 1}{x_2}, \cdots \frac{2y_n + 1}{x_n}, \ldots\tag{A}\]
that approach a definite limit \(\Omega\) as \(n\) increases. For by the system of conditions (\textsf{A}), and since the series \(\frac{1}{x_\nu} + \frac{1}{x_{\nu+1}} + \cdots\) converges, it is easy to see that the difference
\[\frac{2y_{n+m} + 1}{x_{n+m}} - \frac{2y_n + 1}{x_n}\]
becomes infinitely small when, whatever \(m\) may be, \(n\) becomes infinitely large.

Now from (\textsf{A}), when \(n \eqqgtr \nu\), we get the relation
\[\left(\Omega - \frac{2y_n + 1}{x_n}\right) \leqq \frac{1}{x_{n+1}} + \frac{1}{x_{n+2}} + \cdots\]
for \(\Omega\), or
\[(\Omega x_n - 2y_n - 1) \leqq \frac{x_n}{x_{n+1}} + \frac{x_n}{x_{n+1}} \cdot \frac{x_{n+1}}{x_{n+2}} + \cdots.\]
But we have
\[\frac{x_n}{x_{n+1}} \leqq \frac{1}{k^n}, \quad \frac{x_{n+1}}{x_{n+2}} \leqq \frac{1}{k^{n+1}}, \cdots.\]
Hence
\[(\Omega x_n - 2y_n - 1) \leqq \frac{1}{k^n} + \frac{1}{k^{2n+1}} + \frac{1}{k^{3n+3}} + \cdots,\]
and all the more
\[(\Omega x_n - 2y_n - 1) < \frac{1}{k^n - 1}. \tag{B}\]
From this we see that, since \(k > 1\), the difference \(\Theta_n = x_n \Omega - 2y_n - 1\) becomes infinitely small as \(n\) increases, and so the first part of the theorem is proved.

\NFolio{M04}{141}It remains only to show that the numerical magnitude \(\Omega\) found here lies in the interval \((\alpha \ldots \beta)\). This follows from (B) if we put \(n = \nu\) in it. We have
\[\left(\Omega - \frac{2y_\nu + 1}{x_\nu}\right) < \frac{1}{x_\nu(k^\nu - 1)},\]
and all the more
\[\left(\Omega - \frac{2y_\nu + 1}{x_\nu}\right) < \frac{1}{x_\nu(k - 1)}.\]
But \(x_\nu\) was chosen so that \(\frac{1}{x_\nu(k-1)} < \frac{i}{3}\); hence
\[\left(\Omega - \frac{2y_\nu + 1}{x_\nu}\right) < \frac{i}{3}. \tag{C}\]
The fraction \(\frac{2y_\nu + 1}{x_\nu}\) lies, as we stipulated at the outset, in the interval \((\gamma \ldots \delta)\); so by (C) the quantity \(\Omega\) certainly lies in the interval \((\alpha \ldots \beta)\).

II. “\emph{If an infinite sequence of magnitudes}
\[c_1, \quad c_2, \ldots, c_n, \ldots\]
\emph{is such that from each infinite sequence contained in it}
\[c_{\nu_1}, \quad c_{\nu_2}, \ldots, \quad c_{\nu_n}, \ldots\]
\emph{we can select a new sequence of magnitudes}
\[c_{\nu_{\mu_1}}, \quad c_{\nu_{\mu_2}}, \ldots, \quad c_{\nu_{\mu_n}}, \ldots\]
\emph{whose terms \(c_{\nu_{\mu_n}}\) become infinitely small as \(n\) increases, then the terms \(c_n\) of the original sequence also become infinitely small as \(n\) increases.}”

\emph{Proof.} For any chosen positive quantity \(\varepsilon\), the number of terms in the sequence \(c_n\) that are greater in absolute value than \(\varepsilon\) is finite. For if it were infinite, we would have an infinite sequence \(c_{\nu_n}\) contained in the first sequence, all of whose terms exceeded \(\varepsilon\) in magnitude, and thus no sequence of magnitudes \(c_{\nu_{\mu_n}}\) could be selected from it whose terms became infinitely small as \(n\) increases.

But if the number of terms in a sequence \(c_n\) that exceed an arbitrarily chosen quantity \(\varepsilon\) in magnitude is finite, that means nothing other than that \(\lim c_n = 0\) for \(n = \infty\).

III. “\emph{If for every value of \(x\) between \(0\) and \(\frac{i}{2}\) (where \(i\) is any positive quantity) we have}
\[\begin{gathered} \lim c_n \sin nx = 0, \quad \text{ \emph{then} } \\ \lim c_n = 0.\text{”}\end{gathered}\]

\NFolio{M04}{142}\emph{Proof.} Let \(c_{\nu_n}\) be any infinite sequence contained in the sequence \(c_n\); I will show that from the sequence \(c_{\nu_n}\) we can select a new sequence \(c_{\nu_{\mu_n}}\) such that \(\lim c_{\nu_{\mu_n}} = 0\) for \(n = \infty\).

Select the sequence \(c_{\nu_{\mu_n}}\) from \(c_{\nu_n}\) so that, with any fixed choice of \(k > 1\), we always have
\[\nu_{\mu_n} \geqq k^{n-1} \nu_{\mu_{n-1}}. \tag{1}\]
Such a selection is always possible.

Now, by I, determine a numerical magnitude \(\Omega\) in the interval \(\left(0 \ldots \frac{i}{\pi}\right)\) so that
\[\Omega \nu_{\mu_n} - (2y_n + 1) = \Theta_n\]
becomes infinitely small as \(n\) increases, where \(y_n\) is an integer.

The numerical magnitude \(\Omega' = \Omega \frac{\pi}{2}\) (where \(\pi\) is the ratio of a circle’s circumference to its diameter) then lies in the interval \(\left(0 \ldots \frac{i}{2}\right)\), and
\[\Omega' \nu_{\mu_n} - \frac{\pi}{2}(2y_n + 1) = \Theta_n'\tag{2}\]
becomes infinitely small as \(n\) increases.

Now apply the hypothesis of the theorem (namely that
\[\lim c_n \sin nx = 0\]
for every value of \(x\) in the interval \(\left(0 \ldots \frac{i}{2}\right)\)) to the case \(x = \Omega'\). Then we have
\[\lim c_n \sin n\Omega' = 0,\]
and hence also
\[\lim c_{\nu_{\mu_n}} \sin \nu_{\mu_n} \Omega' = 0 \text{ for } n = \infty.\]
By (2) we can replace \(\sin \nu_{\mu_n} \Omega'\) here by \(\pm \cos \Theta_n'\), so we have
\[\lim c_{\nu_{\mu_n}} \cos \Theta_n' = 0 \text{ for } n = \infty. \tag{3}\]
Since \(\Theta_n'\) becomes infinitely small as \(n\) increases, it follows at once from (3) that
\[\lim c_{\nu_{\mu_n}} = 0 \text{ for } n = \infty.\]
With the help of Theorem II we now conclude that
\[\lim c_n = 0 \text{ for } n = \infty.\]

IV. “\emph{If every real value of \(x\) between given bounds \(\alpha \ldots \beta\) satisfies the condition} \NFolio{M04}{143}\[\lim (a_n \sin nx + b_n \cos nx) = 0,\]
\emph{then both} \(\lim a_n = 0\) \emph{and} \(\lim b_n = 0\).”

\emph{Proof.} Let \(\gamma\) be the value midway between \(\alpha \ldots \beta\); here again I will call the length of the interval \(i\). If we set
\[\begin{aligned} & a_n \cos n\gamma - b_n \sin n\gamma = c_n \\ & a_n \sin n\gamma + b_n \cos n\gamma = d_n \text{ then } \\ & a_n = c_n \cos n\gamma + d_n \sin n\gamma \\ & b_n = -c_n \sin n\gamma + d_n \cos n\gamma. \end{aligned}\]
If we could now show that \(\lim c_n = 0\), \(\lim d_n = 0\), it would follow that \(\lim a_n = 0\), \(\lim b_n = 0\). But by the hypothesis of the theorem, when we apply it to \(x = \gamma\), we have
\[\lim d_n = 0,\]
and it therefore remains only to prove that \(\lim c_n = 0\).

\Drawing{M04_143}
This is done as follows.

For every positive value of \(x < \frac{i}{2}\) we have the two relations
\[\begin{gathered} \lim \left(a_n \sin n(\gamma + x) + b_n \cos n(\gamma + x)\right) = 0 \\ \lim \left(a_n \sin n(\gamma - x) + b_n \cos n(\gamma - x)\right) = 0, \end{gathered}\]
from which, by subtracting (and dividing by 2), we get
\[\lim c_n \sin nx = 0 \text{ for } n = \infty,\]
when \(x\) is any positive value less than \(\frac{i}{2}\). By Theorem III, then,
\[\lim c_n = 0. \quad \text{ q. e. d.}\]

\Sp{Berlin}, April 21, 1871.

\UnitStart{M05a}{1}{1872a. Extension of a Theorem}{1}
\Source{Mathematische Annalen 5 (1872), pp. 123–132}
\NFolio{M05a}{123}\ChapTitle{On the Extension of a Theorem from the Theory of Trigonometric Series.}
\Center{By \textsc{G. Cantor} in \textsc{Halle} on the Saale.}
In what follows I will present a certain extension of the theorem that representations by trigonometric series are unique.

I tried to show in the “Journal für die reine und angewandte Mathematik, \Go{en-f-C72b-139}{vol. 72, p. 139}” that two trigonometric series
\[\frac{1}{2} b_0 + \Sigma (a_n \sin nx + b_n \cos nx) \text{ and } \frac{1}{2} b_0' + \Sigma (a_n' \sin nx + b_n' \cos nx)\]
that converge and have the same sum for every value of \(x\) agree in their coefficients. In a note on that paper I went on to show, loc. cit., that this theorem still holds if, for a finite number of values of \(x\), we give up either convergence or agreement of the sums of the series.

The extension intended \emph{here} is that we can dispense with convergence or with agreement of the sums of the series for an \emph{infinite} number of values of \(x\) in the interval \(\left(0 \ldots (2\pi)\right)\) without the theorem ceasing to hold.

To do this, however, I must begin with some discussion, for the most part only in outline, which may help to shed light on relations that always arise whenever numerical magnitudes are given in finite or infinite number. This leads me to certain definitions, which I make here only to present as concisely as possible the theorem I have in mind, whose proof is given in \Go{en-M05a-s3}{§ 3}.

\Head{\SecMark{M05a-s1}{§ 1}§ 1.}
The rational numbers are the basis for establishing the broader concept of a numerical magnitude; I will call them the domain \(A\) (including zero).

When I speak of a numerical magnitude in the broader sense, I do so first in the case where we have an infinite sequence of rational numbers given by a law,
\[a_1, \quad a_2, \ldots a_n, \ldots,\tag{1}\]
such that the difference \(a_{n+m} - a_n\) \NFolio{M05a}{124}becomes infinitely small as \(n\) increases, whatever the positive integer \(m\) may be. In other words, for an arbitrarily chosen (positive, rational) \(\varepsilon\) there is an integer \(n_1\) such that \((a_{n+m} - a_n) < \varepsilon\) if \(n \eqqgtr n_1\) and \(m\) is an arbitrary positive integer.

I express this property of the sequence (1) in the words: “\emph{The sequence} (1) \emph{has a definite limit \(b\).}”

So to begin with these words have no meaning other than to express that property of the sequence, and since we attach a special sign \(b\) to the sequence (1), it follows that we must also form different signs \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots\) for different sequences of this sort.

If a second sequence
\[a_1', \quad a_2', \ldots a_n', \ldots\tag{1'}\]
with a definite limit \(b'\) is given, we find that the two sequences (1) and (1') always stand in one of the following 3 mutually exclusive relations: Either 1. \(a_n - a_n'\) becomes infinitely small as \(n\) increases, or 2. from a certain \(n\) onward \(a_n - a_n'\) is always greater than a positive (rational) quantity \(\varepsilon\), or 3. from a certain \(n\) onward \(a_n - a_n'\) is always less than a negative (rational) quantity \(-\varepsilon\).

When the first relation holds, I set
\[b = b';\]
in the second case \(b > b'\), in the third \(b < b'\).

Likewise we find that a sequence (1) that has a limit \(b\) stands in just one of the following 3 relations to a rational number \(a\). Either:

1. \(a_n - a\) becomes infinitely small as \(n\) increases, or 2. from a certain \(n\) onward \(a_n - a\) is always greater than a positive (rational) quantity \(\varepsilon\), or 3. from a certain \(n\) onward \(a_n - a\) is always less than a negative (rational) quantity \(-\varepsilon\).

To express that these relations hold, we write, in order,
\[b = a, \quad b > a, \quad b < a.\]

These definitions and those that follow have as a \emph{consequence} that if \(b\) is the limit of the sequence (1), then \(b - a_n\) becomes infinitely small as \(n\) increases, which \emph{incidentally} lends some justification to the designation “limit of the sequence (1)” for \(b\).

Let \(B\) denote the totality of the numerical magnitudes \(b\).

By the conventions above, the elementary operations performed on rational numbers can be extended to the two domains \(A\) and \(B\) taken together.

\NFolio{M05a}{125}For if \(b, b', b''\) are three numerical magnitudes in \(B\), the formulas
\[b \pm b' = b'', \quad bb' = b'', \quad \frac{b}{b'} = b''\]
express that the sequences corresponding to the numbers \(b, b', b''\),
\[\begin{gathered} a_1, \quad a_2, \quad \ldots \\ a_1', \quad a_2', \quad \ldots \\ a_1'', \quad a_2'', \quad \ldots,\end{gathered}\]
stand in the following relations, in that order:
\[\begin{gathered} \lim (a_n \pm a_n' - a_n'') = 0, \quad \lim (a_n a_n' - a_n'') = 0, \\ \lim \left(\frac{a_n}{a_n'} - a_n''\right) = 0. \end{gathered}\]
After what precedes, I need not go further into the meaning of the sign Lim. Similar definitions are made for the cases in which one or two of the three numbers belong to the domain \(A\).

In general, it follows that any equation
\[F(b, b', \ldots b^{(\varrho)}) = 0\]
formed by a finite number of elementary operations expresses a definite relation among the sequences that give the numerical magnitudes \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots b^{(\varrho)}\).\Fn{If, for example, an equation of the \(\mu\)th degree with integer coefficients, \(f(x) = 0\), has a real root \(\omega\), this in general means \emph{nothing other} than that there is a sequence
\[a_1, a_2, \ldots, a_n, \ldots\]
with the property of the sequence (1), for whose limit the sign \(\omega\) has been chosen, and which has the further property
\[\lim f(a_n) = 0.\]
}

The domain \(B\) arose from the domain \(A\); together with the domain \(A\) it now generates a new domain \(C\) in an analogous way.

For suppose we have an infinite sequence
\[b_1, \quad b_2, \ldots b_n, \ldots\tag{2}\]
of numerical magnitudes from the domains \(A\) and \(B\) that do not all belong to the domain \(A\), and suppose the sequence has the property that \(b_{n+m} - b_n\) becomes infinitely small as \(n\) increases, whatever \(m\) may be, a property whose meaning is quite definite under the preceding definitions. Then I say that this sequence has a definite limit \(c\).

\NFolio{M05a}{126}The numerical magnitudes \(c\) make up the domain \(C\).

Being equal, greater, or less, and the elementary operations, are defined as before, both among the magnitudes \(c\) themselves and between them and the magnitudes of the domains \(B\) and \(A\).

Now the domains \(B\) and \(A\) are related in such a way that every \(a\) can be set equal to a \(b\), but not conversely every \(b\) to an \(a\); here, by contrast, we find that every \(b\) can be set equal to a \(c\), and conversely every \(c\) to a \(b\).

Although this makes the domains \(B\) and \(C\) coincide in a way, in the theory set out here (in which a numerical magnitude, in general having at first no object in its own right, appears only as a constituent part of propositions that have objective character, such as the proposition that the corresponding sequence has that numerical magnitude as its limit) it is essential to hold on to the conceptual distinction between the two domains \(B\) and \(C\). For even setting two numerical magnitudes \(b, b'\) from \(B\) equal does not imply their identity, but expresses only a definite relation between the sequences they refer to.

From the domain \(C\) and the preceding ones we similarly get a domain \(D\), from these an \(E\), and so on; after \(\lambda\) such steps (if I count the passage from \(A\) to \(B\) as the first) we arrive at a domain \(L\) of numerical magnitudes. If we think of the chain of definitions of being equal, greater, and less, and of the elementary operations, as having been carried through from domain to domain, then this domain is related to the preceding ones, except for \(A\), in such a way that a numerical magnitude \(l\) can always be set equal to a numerical magnitude \(k,\penalty300  i,\penalty300  \ldots c,\penalty300  b\), and conversely.

The results of analysis (apart from a few known cases) can be put in the form of such equalities, although (and I touch on this here only on account of those exceptions) the concept of number, as far as it has been developed here, carries within it the germ of an extension that is intrinsically necessary and absolutely infinite.

When a numerical magnitude is given in the domain \(L\), it seems appropriate to use the expression: \emph{it is given as a numerical magnitude, value, or limit of the \(\lambda\)th kind}; from this it is clear that I use the words \emph{numerical magnitude}, \emph{value}, and \emph{limit} in general with the same meaning.

Strictly speaking, in the theory sketched here an equation \(F(l, l', \ldots l^{(\varrho)}) = 0\) formed from numbers \(l, l', \ldots l^{(\varrho)}\) by a finite number of elementary operations expresses a definite relation among \(\varrho + 1\) \emph{sequences of rational numbers that are in general \NFolio{M05a}{127}\(\lambda\)-fold infinite}. These sequences arise from the singly infinite sequences to which the magnitudes \(l, l', \ldots l^{(\varrho)}\) initially refer: we replace their elements with the corresponding sequences, treat the resulting sequences, which are in general doubly infinite, in the same way, and continue this process until we have only rational numbers before us.

Let me leave a fuller discussion of all these matters for another occasion. Nor is this the place to go into \emph{how} the conventions and operations introduced in this section can be put to use in infinitesimal analysis. What follows, where I set out the connection between numerical magnitudes and the geometry of the straight line, is likewise confined almost entirely to the necessary propositions, from which, if I am not mistaken, the rest can be deduced by purely logical reasoning. For comparison with \Go{en-M05a-s1}{§ 1} and \Go{en-M05a-s2}{§ 2}, let me mention Book 10 of Euclid’s “Elements,” which remains authoritative on the subject it treats.

\Head{\SecMark{M05a-s2}{§ 2}§ 2.}
The points of a straight line are determined conceptually by taking a unit of measure and giving their distances, or abscissas, from a fixed point \(o\) on the line, with the sign \(+\) or \(-\) according to whether the point in question lies on the (previously fixed) positive or negative side of \(o\).

If the ratio of this distance to the unit of measure is rational, it is expressed by a numerical magnitude in the domain \(A\); otherwise, if the point is \emph{known}, say by a construction, it is always possible to give a sequence
\[a_1, a_2, \ldots a_n, \ldots\tag{1}\]
that has the property specified in \Go{en-M05a-s1}{§ 1} and stands in such a relation to the distance in question that the points of the line whose distances are \(a_1,\penalty300  a_2,\penalty300  \ldots a_n,\penalty300  \ldots\) come infinitely close to the point to be determined as \(n\) increases.

We express this by saying: \emph{The distance of the point to be determined from the point \(o\) is equal to \(b\)}, where \(b\) is the numerical magnitude corresponding to the sequence (1).

We then show that the relations of being greater, less, and equal for known distances agree with those defined in \Go{en-M05a-s1}{§ 1} for the corresponding numerical magnitudes that give the distances.

\NFolio{M05a}{128}It follows without difficulty that the numerical magnitudes of the domains \(C, D, \ldots\) can likewise determine known distances. But to complete the connection set out in this section between the domains of the numerical magnitudes defined in \Go{en-M05a-s1}{§ 1} and the geometry of the straight line, we need only add an \emph{axiom}. It says simply that, conversely, to every numerical magnitude there also belongs a definite point of the line whose coordinate is equal to that numerical magnitude, and equal in the sense explained in this section.\Fn{Thus a definite point belongs to every numerical magnitude, but a point has countlessly many equal numerical magnitudes as coordinates in the sense above; for it follows, as already indicated, on purely logical grounds that different points \emph{cannot} correspond to equal numerical magnitudes, and that one and the same point \emph{cannot} have unequal numerical magnitudes as coordinates.}

I call this proposition an \emph{axiom} because by its nature it cannot be proved in general.

It does, then, give the numerical magnitudes a certain objective character after the fact, though they are entirely independent of that character.

\emph{In accordance with the above, I take a point on the line to be determined when its distance from \(o\), with the proper sign, is given as a numerical magnitude, value, or limit of the \(\lambda\)th kind.}

\ShortRule
Let us now come closer to our real subject and consider the relations that arise whenever numerical magnitudes are given in finite or infinite number.

From what precedes, we can think of numerical magnitudes as put into correspondence with the points of a straight line. To make things easier to visualize (not that it is essential to the matter), we will use this representation in what follows, and when we speak of points we will always have in mind the values by which they are given.

For brevity I call a given finite or infinite number of numerical magnitudes a \emph{set of values}, and correspondingly a given finite or infinite number of points of a straight line a \emph{point set}. In keeping with what I have said, what follows about point sets can be carried over directly to sets of values.

When a point set is given in a finite interval, a second point set is in general given with it, with the second in general a third, and so on; these are essential to understanding the nature of the first point set.

\NFolio{M05a}{129}To define these derived point sets, we must first introduce the concept of a \emph{limit point of a point set}.

By a limit point of a point set \(P\) I mean a point of the line situated so that every neighborhood of it contains infinitely many points from \(P\); the point itself may also belong to the set. Here, by a neighborhood of a point we mean any interval that has the point \emph{in its interior}. It is then easy to prove that a point set consisting of infinitely many points always has at least \emph{one} limit point.

Every point of the line stands in a definite relation to a given set \(P\): it either is or is not a limit point of it. Thus with the point set \(P\) we are also given, by the very concept, the set of its limit points, which I will denote by \(P'\) and call the \emph{first derived point set} of \(P\).

If the point set \(P'\) does not consist of merely a finite number of points, it too has a derived point set \(P''\), which I call \emph{the second derived set of \(P\)}. After \(\nu\) such steps we arrive at the concept of the \(\nu\)th derived point set \(P^{(\nu)}\) of \(P\).

For example, if the set \(P\) consists of all points of the line with rational abscissas between 0 and 1, with or without the endpoints, then the derived set \(P'\) consists of \emph{all} points of the interval \((0 \ldots 1)\), including the endpoints 0 and 1. The succeeding sets \(P'', P''', \ldots\) here agree with \(P'\). Or if the set \(P\) consists of the points with abscissas \(1,\penalty300  \frac{1}{2},\penalty300  \frac{1}{3},\penalty300  \ldots \frac{1}{n},\penalty300  \ldots\), then the set \(P'\) consists of the single point 0 and has no derived set of its own.

It can happen, and this is the only case that interests us here, that after \(\nu\) steps the set \(P^{(\nu)}\) consists of a finite number of points and thus has no derived set of its own; in this case we will call the original point set \(P\) \emph{of the \(\nu\)th kind}, from which it follows that \(P', P'', \ldots\) are then of the \(\overline{\nu-1}^{\text{th}}, \overline{\nu-2}^{\text{th}} \ldots\) kinds.

On this view, then, we consider the domain of all point sets of a definite kind to be a distinct genus within the domain of all conceivable point sets, and the so-called point sets of the \(\nu\)th kind make up a distinct species of that genus.

A single point already provides an example of a point set of the \(\nu\)th kind if its abscissa is given as a numerical magnitude of the \(\nu\)th kind that meets certain easily ascertained conditions. For if we then resolve this numerical magnitude into the terms (of the \(\nu - 1\)th \NFolio{M05a}{130}kind) of its corresponding sequence, then resolve these terms in turn into their constituent terms (of the \(\overline{\nu-2}\)th kind), and so on, we end up with an infinite number of rational numbers; if we think of the point set corresponding to these numbers, it is of the \(\nu\)th kind\Fn{It may be worth pointing out explicitly that this is not always the case. In general the point set that arises in this way from a numerical magnitude of the \(\nu\)th kind may be of a lower or higher kind than the \(\nu\)th, or even of no definite kind at all.}.

With these preparations we are now in a position to state and prove the proposed theorem briefly in the following section.

\Head{\SecMark{M05a-s3}{§ 3}§ 3.}
\textbf{Theorem.} \emph{If an equation of the form}
\[0 = C_0 + C_1 + \cdots + C_n + \cdots,\tag{I}\]
where \(C_0 = \frac{1}{2} d_0\) and \(C_n = c_n \sin nx + d_n \cos nx\), \emph{holds for all values of \(x\) except those corresponding to the points of a point set \(P\) of the \(\nu\)th kind given in the interval \(\left(0 \ldots (2\pi)\right)\), where \(\nu\) denotes an arbitrarily large integer, then}
\[d_0 = 0, \quad c_n = d_n = 0.\]

\emph{Proof:} In this proof, as will become clear as we go on, when we speak of \(P\) we have in mind not just the given set of exceptional points in the interval \(\left(0 \ldots (2\pi)\right)\), a set of the \(\nu\)th kind, but the set formed by repeating it periodically along the whole infinite line.

Let us now consider the function
\[F(x) = C_0 \frac{xx}{2} - C_1 - \frac{C_2}{4} - \cdots - \frac{C_n}{nn} - \cdots.\]
From the nature of a point set of the \(\nu\)th kind we see easily that there must be an interval \((\alpha \ldots \beta)\) in which no point of the set \(P\) lies; by the assumed convergence of our series (I), we thus have for all values of \(x\) in this interval
\[\lim (c_n \sin nx + d_n \cos nx) = 0.\]
So by a known theorem (see these Annalen, \Go{en-f-M04-139}{vol. IV, p. 139}),
\[\lim c_n = 0, \quad \lim d_n = 0.\]
The function \(F(x)\) therefore has the following properties (see Riemann, Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe, § 8):

1) It is continuous near every value of \(x\).

2) We have \(\lim \frac{F(x+\alpha) + F(x-\alpha) - 2F(x)}{\alpha\alpha} = 0\) when \(\lim \alpha = 0\), \NFolio{M05a}{131}for all values of \(x\) except those corresponding to the points of the set \(P\).

3) We have \(\lim \frac{F(x+\alpha) + F(x-\alpha) - 2F(x)}{\alpha} = 0\) when \(\lim \alpha = 0\), for every value of \(x\), without exception.

I will now show that \(F(x) = cx + c'\).

For this I first consider any interval \((p \ldots q)\) in which only a finite number of points of the set \(P\) lie; let these points be \(x_0, x_1, \ldots x_r\), written in order.

I claim that \(F(x)\) is linear in the interval \((p \ldots q)\); for by properties 1) and 2), \(F(x)\) is a linear function in each of the intervals into which \((p \ldots q)\) is divided by the points \(x_0, x_1, \ldots x_r\). Since none of these intervals contains exceptional points, the reasoning used in the paper (see Journal f. r. u. a. Mathematik, \Go{en-f-C72b-139}{vol. 72, p. 139}) applies here; all that remains is to show that these linear functions are identical.

I will do this for any two adjacent ones, and for that purpose I take the functions in the two intervals \((x_0 \ldots x_1)\) and \((x_1 \ldots x_2)\).

In \((x_0 \ldots x_1)\) let \(F(x) = kx + l\).

In \((x_1 \ldots x_2)\) let \(F(x) = k'x + l'\).

By 1), \(F(x_1) = kx_1 + l\); furthermore, for sufficiently small values of \(\alpha\),
\[F(x_1 + \alpha) = k'(x_1 + \alpha) + l'; \quad F(x_1 - \alpha) = k(x_1 - \alpha) + l.\]

So by 3) we have
\[\lim \frac{(k'-k)x_1 + l' - l + \alpha(k'-k)}{\alpha} = 0, \text{ when } \lim \alpha = 0,\]
which is possible only if
\[k = k', \quad l = l'.\]
To make the argument easier to follow, let us single out the result:

(\textsf{A}) “\emph{If \((p \ldots q)\) is any interval in which only a finite number of points of the set \(P\) lie, then \(F(x)\) is linear in this interval.}”

Next I consider any interval \((p' \ldots q')\) that contains only a finite number of points \(x_0', x_1', \ldots x_r'\) of the first derived set \(P'\)—and claim first that in each of the subintervals into which \((p' \ldots q')\) is divided by the points \(x_0', x_1', \ldots\) the function \(F(x)\) is linear, for example in \((x_0' \ldots x_1')\).

\Drawing{M05a_131}
For each of these subintervals does in general contain infinitely many points from \(P\), so result (\textsf{A}) does not apply directly \NFolio{M05a}{132}to it; on the other hand, every interval \((s \ldots t)\) lying entirely inside \((x_0' \ldots x_1')\) contains only a finite number of points from \(P\) (since otherwise there would be further points of the set \(P'\) between \(x_0'\) and \(x_1'\)), and so by (\textsf{A}) the function is linear in \((s \ldots t)\). But since we can bring the endpoints \(s\) and \(t\) arbitrarily close to the points \(x_0'\) and \(x_1'\), it follows at once that the continuous function \(F(x)\) is linear in \((x_0' \ldots x_1')\) as well.

Once this has been proved for each of the subintervals of \((p' \ldots q')\), the same reasoning that gave us result (\textsf{A}) gives us the following:

(\textsf{A}') “\emph{If \((p' \ldots q')\) is any interval in which only a finite number of points of the set \(P'\) lie, then \(F(x)\) is linear in this interval.}”

The proof continues in this vein. \emph{For once we know that \(F(x)\) is a linear function in any interval \((p^{(k)} \ldots q^{(k)})\) that contains only a finite number of points from the \(k\)th derived point set \(P^{(k)}\) of \(P\), we go on to infer, just as in passing from} (\textsf{A}) \emph{to} (\textsf{A}'), \emph{that \(F(x)\) is also a linear function in any interval \((p^{(k+1)} \ldots q^{(k+1)})\) that contains only a finite number of points of the \((k+1)\)th derived point set \(P^{(k+1)}\).}

Thus after a finite number of steps we conclude that \(F(x)\) is linear in every interval that contains only a finite number of points of the set \(P^{(\nu)}\). Now the set \(P\) is of the \(\nu\)th kind, as assumed, so any interval \((a \ldots b)\) chosen on the line contains only a finite number of points from \(P^{(\nu)}\). Thus \(F(x)\) is linear in every arbitrarily chosen interval \((a \ldots b)\), and from this, as is easy to see, we get for \(F(x)\) the form \(F(x) = cx + c'\) for all values of \(x\). Once this has been shown, the proof proceeds in the same way as in the paper already cited twice, from the point at which the linear form of \(F(x)\) is shown there as well.

The theorem proved here can also be put as follows:

“\emph{A discontinuous function \(f(x)\) that is nonzero or undefined for all values of \(x\) corresponding to the points of a point set \(P\) of the \(\nu\)th kind given in the interval \(\left(0 \ldots (2\pi)\right)\), but zero for all other values of \(x\), cannot be represented by a trigonometric series.}”

\Sp{Halle}, Nov. 8, 1871.

\UnitStart{M05b}{1}{1872b. A Note on Algebra}{1}
\Source{Mathematische Annalen 5 (1872), pp. 133–134}
\NFolio{M05b}{133}\ChapTitle{An Algebraic Note.}
\Center{By \textsc{G. Cantor} in \textsc{Halle} on the Saale.}
In algebra one often uses the following theorem: “\emph{If \(w_1, w_2, \ldots w_n\) are distinct given quantities, the indeterminate quantities \(x\) in the linear expression}
\[x_1 w_1 + x_2 w_2 + \cdots + x_n w_n\]
\emph{can always be chosen to be integers in such a way that the expression takes distinct values for all \(n! = N\) different permutations of \(w_1, w_2, \ldots w_n\).}”

Since no proof of this theorem is to be found in the textbooks, let the following one have a place here.

Take the differences between any two of the \(N\) linear expressions that arise from the given expression by applying the \(N\) permutations of the quantities \(w_1, w_2, \ldots w_n\), and denote them by
\[\begin{gathered} a = x_1 \alpha_1 + x_2 \alpha_2 + \cdots + x_n \alpha_n \\ b = x_1 \beta_1 + x_2 \beta_2 + \cdots + x_n \beta_n \\ \ldots \\ \ldots,\end{gathered} \tag{\textsf{A}}\]
where some of the \(\alpha,\penalty300  \beta,\penalty300  \gamma,\penalty300  \ldots\) are zero and the others have values \(w_\lambda - w_\mu\).

These are \(\frac{N(N-1)}{2} = \varrho\) new linear expressions, none of which, as the way they were formed makes clear, is identically zero. What we have to show is that all of them can be made nonzero by particular integer values of the \(x\); for once this has been proved, we will also have shown that the \(N\) linear expressions we started from can take distinct values when the \(x\) are integers.

Divide the \(\varrho\) expressions \(a,\penalty300  b,\penalty300  c,\penalty300  \ldots\) into groups as follows.

Let \(x'\) be any one of the indeterminates \(x\); put into the \emph{first group} all expressions (\textsf{A}) (and it is clear that \NFolio{M05b}{134}there are such expressions) in which \(x'\) has a nonzero coefficient.

Let \(x''\) be one of the remaining indeterminates that has a nonzero coefficient in at least one of the remaining expressions (\textsf{A}); the \emph{second group} is now to contain \emph{all} of the remaining expressions (\textsf{A}) in which \(x''\) occurs in this way.

Let \(x'''\) be a third \(x\) that actually occurs in one of the expressions still left; let the \emph{third group} contain \emph{all} of these expressions in which \(x'''\) has a nonzero coefficient.

Continue in this way; once the expressions (\textsf{A}) have all been exhausted, we have a definite division of them into a number of groups, and we will denote that number by \(\nu\). The general rule for grouping them is this:

\emph{The expressions of the \(\pi\)th group contain \(x^{(\pi)}\) with nonzero coefficients; they do not contain the earlier indeterminates \(x', x'', \ldots x^{(\pi-1)}\) at all, or, what comes to the same thing, they contain them with coefficients equal to zero.}

If the \(\nu\) indeterminates \(x', x'', \ldots x^{(\nu)}\) do \emph{not} exhaust all of \(x_1, x_2, \ldots x_n\), give the rest arbitrary integer values.

We can now choose \(x^{(\nu)}\) to be an integer so that the expressions in the \(\nu\)th group, which do not, after all, contain \(x', x'', \ldots x^{(\nu-1)}\), all come out nonzero. For this, choose \(x^{(\nu)}\) to be an integer so large that in every expression of this group the term containing \(x^{(\nu)}\) exceeds the known sum of the other terms in absolute value.

We can then likewise choose \(x^{(\nu-1)}\) to be an integer so that the expressions of the \(\nu - 1\)th group come out nonzero, and so on. Finally we choose \(x'\) to be an integer so that the expressions of the first group all become nonzero.

We now have integer values for \(x_1, x_2, \ldots x_n\) for which the expressions (\textsf{A}) are all nonzero, and the expressions arising from
\[x_1 w_1 + x_2 w_2 + \cdots + x_n w_n\]
by the \(N\) permutations of the quantities \(w\) are different \emph{from one another}.

\Sp{Halle}, Dec. 1, 1871.

\UnitStart{H73}{1}{1873. Notes on the Calculus of Probabilities}{1}
\Source{Bericht über die Sitzungen der naturforschenden Gesellschaft zu Halle im Jahre 1873, pp. 34–42}
\NFolio{H73}{34}\Center{Mr. \textsc{Cantor}}
\noindent gave a talk entitled:

\ChapTitle{Historical Notes on the Calculus of Probabilities.}
In the four years I have had the honor of being a member of the Society of Naturalists, I have often had occasion, in the talks given here, to learn about research that draws to a greater or lesser extent on mathematical concepts and methods in its development.

In certain fields of natural science, mathematics has long been recognized as helpful, fruitful, and often indispensable. One half of astronomy consists of analytical theories whose subject is the changing states of the universe; in physics, on the one hand, wherever we want to put a law found by observation \NFolio{H73}{35}into a simple, transparent expression, the need for an algebraic formula makes itself felt. On the other hand, when mathematics is applied more extensively to physical data, it is truly creative and lets us infer facts that in some cases have escaped observation and in others are so intricate that empirical inquiry, which seeks to confirm them after the fact, would hardly have discovered them on its own. Chemistry became a systematic science, developing with unusual speed, only when the discovery of the so-called atomic weights made it possible to grasp the composition of natural substances in terms of definite numerical ratios. But in the other branches of natural science, too, I hear that both the influence of the mathematical method and the need to apply it are making themselves felt more and more. I thought I might conclude from this that, alongside the talks at these meetings that range over every part of natural inquiry, it would not be without interest for once to have a talk that looks from a historical standpoint at a branch of mathematics fruitful for natural science, the calculus of probabilities.

The calculus of probabilities offers historical inquiry a field that in many respects is pleasant to work in. We need not argue about the century in which alone we can look for its beginnings, for all scholars agree on this: it is the seventeenth, which appears so rich in great thinkers and far-reaching discoveries that one might be inclined to regard it as the most glorious of all centuries. Nor do the nations, constantly disputing each other’s claim to intellectual achievements, make our inquiry any harder; for in this case they cannot help seeing the cradle of the calculus of probabilities in France, where, around the middle of the seventeenth century, the two scholars \emph{Fermat} and \emph{Pascal}, in their lively correspondence on mathematical questions, chanced upon problems whose solution called for the principles of the calculus of probabilities. It turned out, to the satisfaction of both, that they had arrived at those principles independently. While the contemporary inventors of the differential and integral calculus, \emph{Isaac Newton} and \emph{Gottfried Leibniz}, let themselves be drawn into a dispute over priority, one that their pupils and successors carried on bitterly, that can still be felt today, and that has tried to cloud the historian’s eye, we see the founders of the calculus of probabilities take peaceful pleasure in their common find, little concerned about the future or their claims upon it.

\emph{Pierre de Fermat} (born in Beaumont-de-Lomagne near Toulouse in 1608, died in Toulouse in 1665) was a councilor at the Parlement of that city and in that capacity is said to have made a considerable name as a jurist. We owe him discoveries of the first importance in the two main branches of mathematics, geometry and arithmetic. I will mention only his method of tangents, which, once developed in general, was bound to lead to the differential and integral calculus, and the theorems in number theory that bear his name, whose proofs later cost mathematicians such fruitful effort. —

\emph{Blaise Pascal} (born in Clermont-Ferrand in 1623, died in Paris in 1662) lived in turn in Clermont, Rouen, and Paris, holding no public office. His work lettres provinciales\Qm{4}\Qt{4}{“Provincial Letters”}, directed against the morally corrupting doctrine of the Jesuits and \NFolio{H73}{36}still widely read today for its excellent style, its subtle irony, and its witty, deft presentation, opened a new epoch in prose literature; but \emph{Pascal}’s real strength probably lay in his mathematical and mechanical work, of which a theory of conic sections has unfortunately been lost. As a reminder of that theory, we see what is known as \emph{Pascal}’s theorem take pride of place in almost every account of the subject. —

\emph{Pascal} and \emph{Fermat} are, then, the founders of the calculus of probabilities; their coming together in it stands out especially vividly in the following passage from a letter by \emph{Pascal} to \emph{Fermat} (dated July 29, 1654):

“Je ne doute plus maintenant que je ne sois dans la vérité, après la rencontre admirable où je me trouve avec vous. Je vois bien que la vérité est la même à Toulouse et à Paris.”\Qm{5}\Qt{5}{“Now, after the remarkable agreement I find myself in with you, I no longer doubt that I am right. I see clearly that the truth is the same in Toulouse and in Paris.”}

We now learn of a circumstance that can be seen as the particular occasion for these discussions. A certain \emph{Chevalier de Méré}, a man of standing and intelligence, will have none of the mathematician’s authority on a problem about dice; he has gotten a different solution into his head and, convinced it is the right one, publicly accuses mathematics of contradicting itself. The issue was this. If you may throw \Sp{one} die four times, you can bet \Sp{with an advantage} on throwing a 6 at least once. If you play with \Sp{two} dice, you find that you do \Sp{not have the advantage} if you count on a double 6 in twenty-four throws. Yet in the second game the number 24 is to the number of possible cases, 36, as 4 is to 6, that is, as the corresponding numbers in the first game; and this was what the \emph{Chevalier} could not make sense of. \emph{Pascal}, in his lively way, writes to \emph{Fermat} as follows:

“Je n'ai pas le temps de vous envoyer la démonstration d'une difficulté qui étonnait fort \emph{M. de Meré}; car il est très bon esprit, mais il n'est pas géomètre. C'est comme vous savez un grand défaut, et même il ne comprend pas qu'une ligne mathématique soit divisible à l'infini et croit fort bien entendre qu'elle est composée de points en nombre infini, et jamais je n'ai pu l'en tirer; si vous le pouviez faire on le rendrait parfait”\Qm{6}\Qt{6}{“I do not have time to send you the demonstration of a difficulty that greatly puzzled Mr. de Méré; for he has a very good mind, but he is no geometer. That is, as you know, a great defect, and what is more, he does not understand that a mathematical line is divisible to infinity and thinks he understands perfectly well that it is composed of infinitely many points, and I have never been able to get him away from that idea; if you could do so, he would be made perfect.”}; and after describing the point at issue, he goes on: “voilà quel était son grand scandale, qui lui faisait dire hautement que les propositions n'étaient pas constantes et que l'Arithmétique se démentait.”\Qm{7}\Qt{7}{“That was what scandalized him so much and made him say openly that the propositions were not consistent and that arithmetic contradicted itself.”}

The \emph{Chevalier de Méré}, I believe, can be held up as a warning to all opponents of exact inquiry, and there are such people in every age and everywhere; for it may easily happen to them too that, at the very spot where they seek to deal science its mortal wound, a new branch of it, more beautiful, if possible, and more promising than all the earlier ones, blossoms quickly before their eyes—as the calculus of probabilities did before the eyes of the \emph{Chevalier de Méré}. —

We thus see \emph{Pascal} and \emph{Fermat} lay the foundation of the later science in their correspondence, setting and solving various problems, some of them complicated; yet they say next to nothing about the principles they follow, which can be made out, so to speak, only between the lines. All the more credit, then, is due to the first systematic account and grounding of these principles. Just 3 years later \NFolio{H73}{37}\emph{Huygens} undertook to fill this gap. His tractatus de ratiociniis in ludo aleae\Qm{8}\Qt{8}{“Treatise on Reasoning in Games of Chance”} appeared as an appendix to \emph{van Schooten}’s exercitationum mathematicarum libri quinque\Qm{9}\Qt{9}{“Five Books of Mathematical Exercises”}. Here the principles of the calculus of probabilities are developed, admittedly not yet in the simplest way; the author applies them chiefly to games played with dice. He refers to the work of his predecessors, but had to start almost from scratch because they had not said what their methods were. In the introduction to \emph{Huygens}’s work we read: “Sciendum vero, quod jam pridem inter praestantissimos tota Gallia geometras calculus hic agitatus fuerit, ne quis indebitam mihi primae inventionis gloriam hac in re tribuat. Caeterum illi, difficillimis quibusque quaestionibus se invicem exercere soliti, methodum suam quisque occultam retinuere, adeo ut a primis elementis universam hanc materiam evolvere mihi necesse fuerit.”\Qm{10}\Qt{10}{“It should be known, however, that this calculus had long since been discussed among the most distinguished geometers in all France, lest anyone ascribe to me the undeserved glory of being the first to discover it. But they, in the habit of challenging one another with all the most difficult questions, each kept their own method secret, so that I had to develop this whole subject from its first elements”}

Among the earliest documents of the calculus of probabilities is also a letter by the Amsterdam philosopher \emph{Benedictus de Spinoza} (born in Amsterdam in 1632, died in The Hague in 1677). During his solitary life in the country at Voorburg, he solves an arithmetical problem put to him by a friend and sends the friend his solution. The letter (the 43rd in \emph{Bruder}’s edition of \emph{Spinoza}’s works) is dated October 1, 1666. If we look more closely at its contents, we find certain principles of the calculus of probabilities set out briefly with that almost unattainable rigor in constructing concepts that is peculiar to this philosopher. I must leave it to those who know the subject to decide whether \emph{Spinoza} was privy to the correspondence between \emph{Pascal} and \emph{Fermat}, whether he knew \emph{Huygens}’s tract, or whether he reached his results independently of all his predecessors. —

If we want to characterize the essence of the calculus of probabilities in a way that is both simple and general, we must see it in the principle that the mathematical probability that an expected event will occur is measured by a proper fraction whose denominator gives the number of all conceivable cases, favorable as well as unfavorable, that can occur, while its numerator gives only the number of cases favorable to the event, provided that every one of the cases to be considered is equally possible in light of what we know. — So to determine the probability of an event we have to calculate its numerator and denominator, which calls for different means depending on the nature of the problem in question.

\emph{Jacob Bernoulli} (born in Basel in 1654, died in Basel in 1705) sought in his work Ars conjectandi\Qm{11}\Qt{11}{“The Art of Conjecturing”}, published after his death by his son \emph{Nikolaus} in 1713, to give a general way of calculating the probabilities for the problems that can arise in games of chance. He observed that this comes down to the problem of forming all possible arrangements of given elements according to a prescribed rule. Of the various rules that can be conceived, the ones most often used—permutations, combinations, and variations—were singled out and treated in detail in the second part of his book. In the first part he included \emph{Huygens}’s tract, to which he added remarks of his own; the third part is devoted to applications to games of chance. The fourth part of the work, which remained unfinished, may be considered the most important of all; we see \emph{Bernoulli} strike out here along entirely new lines, which, setting the direction for all later work, gave the young \NFolio{H73}{38}science an unforeseen reach and the undisputed right to have a weighty say in every sphere of life.

The heading is: “Pars quarta, tradens usum et applicationem praecedentis doctrinae in civilibus, moralibus et oeconomicis.”\Qm{12}\Qt{12}{“part four, setting out the use and application of the preceding doctrine in civil, moral, and economic affairs”} The chapters of this part are titled as follows:

“Cap. I. Praeliminaria quaedam de certitudine, probabilitate, necessitate et contingentia rerum.”\Qm{13}\Qt{13}{“Chap. I. Some preliminaries on the certainty, probability, necessity, and contingency of things”}

“Cap. II. De scientia et conjectura. De arte conjectandi. De argumentis conjecturarum. Axiomata quaedam generalia huc pertinentia.”\Qm{14}\Qt{14}{“Chap. II. On knowledge and conjecture. On the art of conjecturing. On the arguments for conjectures. Some general axioms bearing on this”}

“Cap. III. De variis argumentorum generibus, et quomodo eorum pondera aestimentur ad supputandas rerum probabilitates.”\Qm{15}\Qt{15}{“Chap. III. On the different kinds of arguments, and how to assess their weights in order to calculate the probabilities of things”}

“Cap. IV. De duplici modo investigandi numeros casuum. Quid sentiendum de illo, qui instituitur per experimenta, Problema singulare eam in rem propositum.”\Qm{16}\Qt{16}{“Chap. IV. On the two ways of ascertaining the numbers of cases. What to think of the way that proceeds by experiment. A particular problem proposed on that subject”}

When we see all wise governments today using the calculus of probabilities as a sure, reliable instrument, when we notice how modern economic theories have been reshaped and advanced by it, we cannot look back without a certain satisfaction on the book by the Basel university teacher, in which the chapters just named laid the first scientific groundwork for the practical side of the calculus of probabilities.

Let me add just a few remarks here on the mathematical part of this work. It culminates in the theorem found by \emph{Bernoulli}, which determines the relation between what is called probability a priori and probability a posteriori. Many events are so intricate that it is impossible to give their probability directly, that is, a priori; \emph{Bernoulli} teaches us how it can be found a posteriori, that is, by observation. An example makes the theorem easy to understand. Imagine an urn containing black and white balls. If we know that the number of black balls is \(p\) and the total number of balls is \(n\), then the probability \(w\) of drawing a black ball is \(w = \frac{p}{n}\), the number of favorable cases divided by the number of all cases.

But suppose the ratio of black balls to all the balls in the urn is unknown. Then without looking we draw one ball at a time, a number of times that I will call \(n'\), returning the ball to the urn each time. Let \(p'\) give the number of times a black ball was drawn; then \emph{Bernoulli}’s theorem gives us a definite relation between the probability we seek, \(w = \frac{p}{n}\), and the fraction \(\frac{p'}{n'}\) that can be found in this way by experiment. The theorem reads:

The probability that the fraction \(\frac{p'}{n'}\) differs from the probability \(w\) by less than an arbitrarily prescribed quantity can be brought arbitrarily close to certainty, provided only that the number \(n'\) of trials is made sufficiently large. —

It follows that we can, with great confidence, take as an approximation to the probability \(w\) of an event the fraction \(\frac{p'}{n'}\) found by observation, provided only that \(n'\) is taken large enough. —

\NFolio{H73}{39}\emph{Bernoulli} rightly set all the greater store by this result because he had to overcome considerable difficulties to establish it. His proof does have some limitations, but as I have found, it can be made completely rigorous without changing the principle it follows. It has a great advantage over the one \emph{Laplace} later gave: it uses only the most elementary means. It is said that although \emph{Bernoulli} was fully aware of the importance of his work, he left it among his papers for 20 years. —

As early as 1708 there appeared the Essai d'analyse sur les jeux de hazard\Qm{17}\Qt{17}{“Essay in Analysis on Games of Chance”} by \emph{Pierre Rémond de Montmort} (born in Paris in 1678, died in Paris in 1719), a canon at Notre-Dame and member of the Academy in Paris. Although it came out before the ars conjectandi, which appeared only in 1713, this work is not independent of \emph{Bernoulli}’s. The author says that he owed the impetus for it to what he had learned from reports of \emph{Bernoulli}’s research, and we can say of the contents of \emph{Montmort}’s work that they run essentially parallel to the first three parts of the ars conjectandi.

In 1711 a paper by \emph{de Moivre} appeared (Phil. Trans.), de mensura sortis\Qm{18}\Qt{18}{“On the Measure of Chance”}, followed in 1718 by his work Doctrine of chances. \emph{Abraham de Moivre} (born in Vitry in Champagne in 1667, died in London in 1754), a Protestant, left his homeland after the revocation of the Edict of Nantes and lived as a private teacher of mathematics in London, where he was admitted to the Royal Society. —

In \emph{de Moivre}’s work we see the essential distinguished from the inessential more than in any earlier work on the calculus of probabilities. When set beside those of \emph{Huygens}’s tract, his methods seem the more genuine, and in comparison with the ars conjectandi one sees here a sometimes more skillful use of analysis.

In 1740 \emph{Thomas Simpson}’s treatise on the nature and laws of chance appeared in London. This is the same \emph{Simpson} to whom we owe valuable additions to geometry; what are known as \emph{Simpson}’s rules paved the way for the theory of approximate quadrature. —

As we follow the development of the calculus of probabilities further, we enter the era of the French Revolution. The current of thought that prepared this event, marked by a relentless criticism of the conditions of political and family life aimed at overturning the existing order, could not leave unused an instrument that, like no other, makes it possible to bring the most varied elements of culture under general points of view. One of the favorite ideas of this age of Enlightenment was accordingly that the calculus of probabilities was one of the most important subjects of public instruction: it was, they held, the calculus of common sense, and only its lessons could do away with the false influence of hope, fear, and all the emotions on our judgment, and so drive prejudice and superstition out of judgment in civic life.

Here we encounter above all the Marquis \emph{de Condorcet}, counted among the Girondins (born in Ribemont in 1743, died in the prison at Bourg-la-Reine in 1794), a member and later secretary of the Paris Academy. His Essai sur l'application de l'analyse\Qm{19}\Qt{19}{“Essay on the Application of Analysis to the Probability of Decisions Rendered by a Majority of Votes”} à la probabilité des décisions rendues à la \NFolio{H73}{40}pluralité des voix, Paris 1784, stands out both for its philosophical content and for the novelty of the problems it treats. —

With \emph{Pierre-Simon Comte de Laplace} (Beaumont-en-Auge 1749—Paris 1827), the calculus of probabilities attains an extraordinary degree of perfection in its analytical parts and in its applications to life.

\emph{Laplace} was first a teacher of mathematics at the military school in his native town, then an examiner in Paris for the royal artillery corps, and later a professor of mathematics at the école normale. He was also a member of the Academy and the bureau des longitudes, and for a short time was minister of the interior under the Consulate. He left two works on the calculus of probabilities; he dedicated the larger one, Théorie analytique des probabilités\Qm{20}\Qt{20}{“Analytical Theory of Probabilities”} (Paris 1812), to Napoleon I, as he had earlier dedicated his Traité de mécanique céleste\Qm{21}\Qt{21}{“Treatise on Celestial Mechanics”}. In the dedication he says:

“Ce calcul délicat s'étend aux questions les plus importantes de la vie, qui ne sont, en effet, pour la plupart, que des problèmes de probabilité. Il doit, sous ce rapport, intéresser votre Majesté dont le génie sait si bien apprécier et si dignement encourager tout ce qui peut contribuer au progrès des lumières, et de la prospérité publique.”\Qm{22}\Qt{22}{“This delicate calculus extends to the most important questions of life, which, in fact, are for the most part nothing but problems of probability. In this respect it should interest Your Majesty, whose genius knows how to appreciate so well and encourage so worthily all that can contribute to the advance of enlightenment and public prosperity.”}

His second work is the Essai philosophique sur les probabilités\Qm{23}\Qt{23}{“Philosophical Essay on Probabilities”}, Paris 1814. Here we see that \emph{Laplace} is not only a master at handling the most difficult analytical questions, but is also gifted, as no one else was, at treating the same subjects in the most accomplished form and making them intelligible to all. —

Germany first makes a substantial contribution to the development of the calculus of probabilities through \emph{Gauss}, who investigated one aspect of its applications in particular and provided a foundation for it.

Whenever quantities in nature are measured, the results are affected by errors, some due to chance, some to disturbing external circumstances, and some to the illusions to which we ourselves, by our nature, are subject when making observations.

Now, to reduce these errors, which can go in one direction or the other, the idea occurred early on of making the same measurement, or more generally the same system of measurements, more often than the number of quantities to be determined requires, and under the widest variety of circumstances. For the reasons given, the results we get in this way all differ from the correct one, to be sure, but we can suppose that by combining them judiciously we can derive a result that deserves more credence than any of the original measurements on its own. —

In astronomy, where the problem touched on here was especially pressing, \emph{de Laplace} had already devised a method that leads to the stated goal.

\emph{Gauss} was the first to apply the principles of the calculus of probabilities to this problem, and he found not only a simpler solution but also the one that deserves the greatest credence of all possible solutions. The method of approximation he established under the name method of least squares first appeared as part of his great work Theoria \NFolio{H73}{41}motus corporum coelestium\Qm{24}\Qt{24}{“Theory of the Motion of the Heavenly Bodies”} 1809, which is chiefly devoted to determining the orbits of the planets from three orbital elements.

In 1821, 1823, and 1826 he devoted three Academy papers to this theory: Theoria combinationis observationum erroribus minimis obnoxiae\Qm{25}\Qt{25}{“Theory of the Combination of Observations Least Subject to Errors. Parts I and II”}. Pars I. and II., and Supplementum theoriae combinationis observationum erroribus minimis obnoxiae\Qm{26}\Qt{26}{“Supplement to the Theory of the Combination of Observations Least Subject to Errors”}.

The task I set myself was only to touch briefly on what stands out as decisive in the development of the calculus of probabilities. For that reason I have left out of this account many deserving papers and compendia that have made outstanding contributions both to deepening the science and to making it more widely known. — But I must not leave unmentioned one aspect that is essential to our science: I mean its philosophical foundation—the French call it the metaphysics of the calculus of probabilities. —

Every science that, like ours, rests on concepts and principles that are not merely formed spontaneously and put to mathematical use, but claim a certain validity in the real world, so that the results of the calculation are to be applied to reality—every such science calls for a philosophical critique of its content and scope. Admittedly, in most cases mathematicians restrict themselves, in deriving the basic concepts such as \Sp{mathematical probability}, \Sp{possible case}, \Sp{certainty}, and the like, to synthetic definitions of concepts. They often take the conditions under which those concepts can be applied for granted and discuss them no further. To prove the fundamental theorems, such as the one for the probability of compound events, they treat a concrete case, say that of an urn with black and white balls; and such theorems are sometimes tacitly treated as correct in cases in which their validity is at least doubtful. —

Nowhere is there such scope as here for displaying the art of analysis brilliantly; but nowhere is it more often the case that a calculation carried out with ingenuity is of no value at all because it rests on false assumptions. —

So the calculus of probabilities always needs, especially when it is given a new field of application, an examination that establishes exactly where its calculations are valid. —

We do, then, find that all the representatives of this science have valued and cultivated this side of it, its philosophical side. \emph{Bernoulli}, as we saw, devoted the fourth book of his ars conjectandi mainly to critique; \emph{Condorcet} starts from philosophical points of view in his work; \emph{Laplace} wrote his Essai philosophique sur les probabilités; and in \emph{Lacroix’s} “Traité élémentaire du calcul des probabilités”\Qm{27}\Qt{27}{“Elementary Treatise on the Calculus of Probabilities”} we find the philosophical side represented throughout. A remark suggests itself here: English and French mathematicians in their philosophical reflections generally start from the principles of \emph{Hume}’s skepticism and \emph{Locke}’s sensationism, and accordingly we find them laying the foundations of the calculus of probabilities from these points of view. But ever since \emph{Kant} opened the way to new teachings on knowledge in Germany, the calculus of probabilities has also been examined critically in a Kantian spirit. In this \NFolio{H73}{42}connection, let me recall just the work of \emph{Jac. Fr. Fries}, entitled Versuch einer Kritik der Wahrscheinlichkeitsrechnung.

Although I have now really come to the end of \Sp{my} attempt to give a quick sketch of the science from the writings and accounts that have come to my attention, I cannot resist the temptation to bring out the usefulness and value of the calculus of probabilities by quoting here, in translation, the closing words of \emph{Laplace}’s essai philosophique:

“We see,” he says, “that the calculus of probabilities is at bottom nothing more than common sense put into calculation. It teaches us to determine precisely what a sound understanding senses by a kind of instinct, without always being able to account for it. It leaves no room for arbitrariness in the choice of opinions, since it shows which of them is most worthy of belief. It thus makes up for the natural ignorance and weakness of the human mind. If we consider the analytical methods that first arose from this theory, the truth of the principles on which it rests, the subtle and precise logic its use in solving problems requires, the usefulness of the public institutions founded on it, and the reach it has gained, and can gain still further, into the most important problems of natural science and the moral sciences; and if we consider at the same time that even in matters that cannot be subjected to calculation it gives us the soundest views to guide our judgments about them, and that it teaches us to guard against misleading delusions, we will see that no science is more deserving of reflection and none can be admitted with greater benefit into the system of public instruction.” —

\UnitStart{C77}{1}{1874. All Real Algebraic Numbers}{1}
\Source{Journal für die reine und angewandte Mathematik 77 (1874), pp. 258–262}
\NFolio{C77}{258}\ChapTitle{On a Property of the Totality of All Real Algebraic Numbers.}
\Center{(By Mr. \emph{Cantor} in Halle on the Saale.)}
A real algebraic number is generally understood to be a real numerical magnitude \(\omega\) that satisfies an equation, not an identity, of the form
\[a_0 \omega^{n} + a_1 \omega^{n-1} + \cdots + a_n = 0, \tag{1.}\]
where \(n\), \(a_0\), \(a_1\), \(\cdots\) \(a_n\) are integers. We may take the numbers \(n\) and \(a_0\) to be positive, the coefficients \(a_0\), \(a_1\), \(\cdots\) \(a_n\) to have no common divisor, and equation (1.) to be irreducible. By these conventions we ensure, under the known principles of arithmetic and algebra, that the equation (1.) which a real algebraic number satisfies is completely determined. Conversely, as is well known, an equation of the form (1.) has at most as many real algebraic numbers \(\omega\) that satisfy it as its degree \(n\) indicates. Taken together, the real algebraic numbers form a totality of numerical magnitudes that we will denote by \((\omega)\). As simple considerations show, it has the property that infinitely many numbers from \((\omega)\) lie in every neighborhood of any number \(\alpha\) one might think of. All the more striking at first sight, perhaps, is the observation that we can put the totality \((\omega)\) into correspondence, single-valued in both directions, with the totality of all positive integers \(\nu\), which we will denote by \((\nu)\), so that to each algebraic number \(\omega\) belongs a definite positive integer \(\nu\), and conversely to each positive integer \(\nu\) belongs a completely definite real algebraic number \(\omega\). In other words, the totality \((\omega)\) can be thought of in the form of an infinite sequence given by a law,
\[\omega_1, \omega_2, \cdots \omega_\nu, \cdots,\tag{2.}\]
\NFolio{C77}{259}in which all the individuals of \((\omega)\) occur and each has a definite place in (2.), given by its index. Once a law has been found for such a correspondence, it can be modified at will; it will therefore be enough for me to give in \Go{en-C77-s1}{§ 1} the way of ordering them that seems to me to take the least trouble.

To give an application of this property of the totality of all real algebraic numbers, I add \Go{en-C77-s2}{§ 2} to \Go{en-C77-s1}{§ 1}. There I show that if an arbitrary sequence of real numerical magnitudes of the form (2.) is given, we can determine, in every given interval \((\alpha\cdots\beta)\), numbers \(\eta\) that are not contained in (2.); combining the contents of these two sections then gives a new proof of the theorem, first proved by \emph{Liouville}, that in every given interval \((\alpha\cdots\beta)\) there are infinitely many transcendental, that is, nonalgebraic, real numbers. The theorem in \Go{en-C77-s2}{§ 2} further gives the reason why totalities of real numerical magnitudes that form a so-called continuum (say all real numbers that are \(\geqq 0\) and \(\leqq 1\)) cannot be related to the totality \((\nu)\) by a correspondence single-valued in both directions. Thus I found the clear distinction between a so-called continuum and a totality of the kind exemplified by the totality of all real algebraic numbers.

\Head{\SecMark{C77-s1}{§. 1}§. 1.}
Let us return to the equation (1.), which an algebraic number \(\omega\) satisfies and which is completely determined by the conventions just stated. Let the sum of the absolute values of its coefficients, increased by the number \(n-1\), where \(n\) gives the degree of \(\omega\), be called the \emph{height} of the number \(\omega\) and be denoted by \(N\); then, using a notation that has become customary, we have
\[N = n-1 + [a_0] + [a_1] + \cdots + [a_n]. \tag{3.}\]

Thus the height \(N\) is a definite positive integer for every real algebraic number \(\omega\); conversely, for each positive integer value of \(N\) there are only finitely many real algebraic numbers of height \(N\). Let their number be \(\varphi(N)\); for example, \NFolio{C77}{260}\(\varphi(1) = 1\); \(\varphi(2) = 2\); \(\varphi(3) = 4\). The numbers of the totality \((\omega)\), that is, all the real algebraic numbers, can then be ordered as follows. Take as the first number \(\omega_1\) the one number of height \(N = 1\); let it be followed, in increasing order, by the \(\varphi(2) = 2\) real algebraic numbers of height \(N = 2\), and denote these by \(\omega_2\), \(\omega_3\); let the \(\varphi(3) = 4\) numbers of height \(N = 3\) follow them in increasing order. In general, once all the numbers from \((\omega)\) up to a certain height \(N = N_1\) have been counted off in this way and assigned a definite place, let the real algebraic numbers of height \(N = N_1 + 1\) follow them in increasing order. So we get the totality \((\omega)\) of all real algebraic numbers in the form
\[\omega_1, \omega_2, \cdots \omega_\nu, \cdots,\]
and with this ordering we can speak of the \(\nu\)th real algebraic number without leaving out a single one from the totality \((\omega)\). —

\Head{\SecMark{C77-s2}{§. 2}§. 2.}
If we have an infinite sequence of distinct real numerical magnitudes given by some law,
\[\omega_1, \omega_2, \cdots \omega_\nu, \cdots,\tag{4.}\]
then in every given interval \((\alpha\cdots\beta)\) we can determine a number \(\eta\) (and consequently infinitely many such numbers) that does not occur in the sequence (4.); this is what we will now prove.

To that end we start with the interval \((\alpha\cdots\beta)\), which may be given arbitrarily, and let \(\alpha < \beta\). Let \(\alpha'\), \(\beta'\) denote the first two numbers of our sequence (4.) that lie in the interior of this interval (excluding the endpoints), and let \(\alpha' < \beta'\). Likewise let \(\alpha''\), \(\beta''\) denote the first two numbers in our sequence that lie in the interior of \((\alpha'\cdots\beta')\), and let \(\alpha'' < \beta''\); by the same law form the next interval \((\alpha'''\cdots\beta''')\), and so on. Thus by definition \(\alpha'\), \(\alpha''\) \(\cdots\) are definite numbers of our sequence (4.) whose indices keep increasing, and the same is true of the numbers \(\beta'\), \(\beta''\) \(\cdots\). Moreover, the numbers \(\alpha'\), \(\alpha''\), \(\cdots\) \NFolio{C77}{261}keep increasing in value, and the numbers \(\beta'\), \(\beta''\), \(\cdots\) keep decreasing in value; each of the intervals \((\alpha\cdots\beta)\), \((\alpha'\cdots\beta')\), \((\alpha''\cdots\beta'')\), \(\cdots\) contains all those that follow it. — Two cases are now conceivable.

\emph{Either} the number of intervals formed in this way is finite. Let the last of them be \((\alpha^{(\nu)}\cdots\beta^{(\nu)})\); since at most one number of the sequence (4.) can lie in its interior, we can choose a number \(\eta\) in this interval that is not contained in (4.), and the theorem is thus proved for this case. —

\emph{Or} the number of intervals formed is infinite. Then the quantities \(\alpha\), \(\alpha'\), \(\alpha''\), \(\cdots\), since they keep increasing in value without growing to infinity, have a definite limiting value \(\alpha^{\infty}\); the same holds for the quantities \(\beta\), \(\beta'\), \(\beta''\), \(\cdots\), since they keep decreasing in value; let their limiting value be \(\beta^{\infty}\). If \(\alpha^{\infty} = \beta^{\infty}\) (a case that always occurs for the totality \((\omega)\) of all real algebraic numbers), we can easily convince ourselves, by just looking back at the definition of the intervals, that the number \(\eta = \alpha^{\infty} = \beta^{\infty}\) cannot be in our sequence\Fn{If the number \(\eta\) were in our sequence, we would have \(\eta = \omega_p\), where \(p\) is a definite index. But this is impossible, for \(\omega_p\) does \Sp{not} lie in the interior of the interval \((\alpha^{(p)}\ldots\beta^{(p)})\), whereas the number \(\eta\) by its definition lies in the interior of this interval.}; but if \(\alpha^{\infty} < \beta^{\infty}\), any number \(\eta\) in the interior of the interval \((\alpha^{\infty}\cdots\beta^{\infty})\), or even at either endpoint, meets the stated requirement of not being contained in the sequence (4.). —

The theorems proved in this paper can be extended in various directions; let me mention only one here:

“If \(\omega_1\), \(\omega_2\), \(\cdots\) \(\omega_n\), \(\cdots\) is a finite or infinite sequence of linearly independent numbers (so that no equation of the form \(a_1 \omega_1 + a_2 \omega_2 + \cdots + a_n \omega_n = 0\) with integer coefficients that do not all vanish is possible), and if we consider the totality \((\Omega)\) of all numbers \(\Omega\) that can be expressed as rational functions with integer coefficients of the given numbers \(\omega\), then in every interval \((\alpha\cdots\beta)\) there are infinitely many numbers not contained in \((\Omega)\).”

Indeed, by reasoning similar to that \NFolio{C77}{262}in \Go{en-C77-s1}{§ 1} we see that the totality \((\Omega)\) can be put in the form of a sequence,
\[\Omega_1, \Omega_2, \cdots \Omega_\nu, \cdots,\]
from which, in light of what we have shown in this \Go{en-C77-s2}{§ 2}, the theorem follows.

A very special case of the theorem just stated (in which the sequence \(\omega_1\), \(\omega_2\), \(\cdots\) \(\omega_n\) \(\cdots\) is finite and the degree of the rational functions that give the totality \((\Omega)\) is prescribed) was proved by Mr. \emph{B. Minnigerode} by reducing it to \emph{Galois}’s principles. (See the Math. Annalen of \emph{Clebsch} and \emph{Neumann}, vol. IV, p. 497.)

Berlin, December 23, 1873.

\UnitStart{C84}{1}{1878. A Contribution to the Theory of Manifolds}{1}
\Source{Journal für die reine und angewandte Mathematik 84 (1878), pp. 242–258}
\NFolio{C84}{242}\ChapTitle{A Contribution to the Theory of Manifolds.}
\Center{(By Mr. \emph{G. Cantor} in Halle.)}
If two well-defined manifolds \(M\) and \(N\) can be put into one-to-one and complete correspondence, element by element (and if this can be done in one way, it can always be done in many other ways as well), let me say in what follows that these manifolds are \emph{of equal cardinality}, or that they are \emph{equivalent}. By a \emph{part} of a manifold \(M\) we understand any other manifold \(M'\) whose elements are also elements of \(M\). If the two manifolds \(M\) and \(N\) are not of equal cardinality, then either \(M\) will be of equal cardinality with a part of \(N\), or \(N\) will be of equal cardinality with a part of \(M\); in the former case we call the cardinality of \(M\) smaller, in the latter greater, than the cardinality of \(N\).

If the manifolds under consideration are \emph{finite}, that is, consist of a finite number of elements, then, as is easy to see, the concept of cardinality corresponds to that of \emph{number} and hence to that of a \emph{positive whole number}, since two such manifolds are of equal cardinality if and only if the number of their elements is the same. A part of a finite manifold always has a smaller cardinality than the manifold itself; this relation ceases to hold altogether for \emph{infinite} manifolds, that is, those consisting of an infinite number of elements. From the mere fact that an infinite manifold \(M\) is a part of another manifold \(N\), or can be put into one-to-one and complete correspondence with such a part, we must by no means conclude that its cardinality is smaller than that of \(N\); that conclusion is justified only if we know that the cardinality of \(M\) is not equal to that of \(N\). Nor may we take the fact that \(N\) is a part of \(M\), or can be put into one-to-one and complete correspondence with such a part, as sufficient to show that the cardinality of \(M\) is greater than that of \(N\).

To recall a simple example, let \(M\) be the sequence of positive \NFolio{C84}{243}whole numbers \(\nu\), and \(N\) the sequence of positive even whole numbers \(2\nu\); here \(N\) is a part of \(M\), and nevertheless \(M\) and \(N\) are of equal cardinality.

The sequence of positive whole numbers \(\nu\) has, as is easy to show, the smallest of all the cardinalities that occur among infinite manifolds. Nevertheless, the class of manifolds of this smallest cardinality is extraordinarily rich and extensive. It includes, for example, all the manifolds that Mr. \emph{R. Dedekind}, in his valuable and beautiful investigations on algebraic numbers, calls “\emph{finite fields}” (see \emph{Dirichlet}'s Vorlesungen über Zahlentheorie, second edition, Braunschweig 1871, p. 425 f.); here, too, we should mention the manifolds that I was the first to consider and that I called “\emph{point sets of the \(\nu\)th kind}” (see the Mathematische Annalen of \emph{Clebsch} and \emph{Neumann}, \Go{en-f-M05a-129}{vol. V, p. 129}). Every manifold that takes the form of a singly infinite sequence with general term \(a_\nu\) obviously belongs here; but so do double sequences and, in general, \(n\)-fold sequences with general term \(a_{\nu_1, \nu_2, \ldots \nu_n}\) (where \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_n\) independently run through all the positive whole numbers). On an earlier occasion it was even proved that the totality \((\omega)\) of all real algebraic numbers (and we could add: of all complex algebraic numbers) can be thought of in the form of a sequence with general term \(\omega_\nu\), which means nothing other than that both the manifold \((\omega)\) itself and every infinite part of it have the cardinality of the sequence of whole numbers.

The following theorems, which are easy to prove, hold for the manifolds of this class:

“If \(M\) is a manifold of the cardinality of the sequence of positive whole numbers, then every infinite part of \(M\) also has the same cardinality as \(M\).”

“If \(M'\), \(M''\), \(M'''\), \(\ldots\) is a finite or singly infinite sequence of manifolds, each of which has the cardinality of the sequence of positive whole numbers, then the manifold \(M\) formed by gathering together \(M'\), \(M''\), \(M'''\), \(\ldots\) has the same cardinality.”

We shall now investigate the cardinality of the so-called continuous \(n\)-fold manifolds.

\NFolio{C84}{244}As is well known, the investigations that \emph{Riemann}\Fn{See \emph{Riemann}'s gesammelte mathematische Werke. Leipzig 1876. p. 254 f.} and \emph{Helmholtz}\Fn{See \emph{Helmholtz}: “Ueber die thatsächlichen Grundlagen der Geometrie.” Heidelberger Jahrbücher 1868, nos. 46 and 47, and “Ueber die Thatsachen, welche der Geometrie zu Grunde liegen.” Göttinger Nachrichten 1868, no. 9; also his populäre Vorträge, part III, Braunschweig 1876, p. 21 f.} and others after them\Fn{See \emph{J. Rosanes}, über die neuesten Untersuchungen in Betreff unserer Anschauung vom Raume. Breslau, 1871, p. 13. --- \emph{O. Liebmann}, zur Analysis der Wirklichkeit. Strassburg, 1876, p. 58. --- \emph{B. Erdmann}, die Axiome der Geometrie. Leipzig, 1877, p. 45.} carried out into the hypotheses underlying geometry start from the concept of an \(n\)-fold extended continuous manifold. They take its essential characteristic mark to be that its elements depend on \(n\) independent real continuous variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\), so that to each element of the manifold there corresponds an admissible system of values \(x_1\), \(x_2\), \(\ldots\) \(x_n\) and, conversely, to each admissible system of values \(x_1\), \(x_2\), \(\ldots\) \(x_n\) there corresponds a certain element of the manifold. As the course of those investigations shows, they also make the \emph{assumption}, usually without saying so, that the underlying \emph{correspondence} between the elements of the manifold and the system of values \(x_1\), \(x_2\), \(\ldots\) \(x_n\) is continuous, so that every infinitely small change in the system of values \(x_1\), \(x_2\) \(\ldots\) \(x_n\) is matched by an infinitely small change in the corresponding element and, conversely, every infinitely small change in the element by a like change in the values of its coordinates. Whether this assumption is sufficient, or whether it must be supplemented by still more specific conditions if the intended concept of an \(n\)-fold continuous manifold is to be considered secure against any contradiction and sound in itself\Fn{Answering this question, which we shall return to on another occasion, seems to me to present no difficulties to speak of.}, we may leave open for now. All we mean to show here is that if it is dropped, that is, if no restriction is placed on the correspondence between the manifold and its coordinates, then the characteristic mark the authors have called essential (that an \(n\)-fold continuous manifold is one whose elements can be determined from \(n\) independent real continuous coordinates) loses its force altogether.

As our investigation will show, it is even possible to determine the \NFolio{C84}{245}elements of an \(n\)-fold extended continuous manifold uniquely and completely by a single real continuous coordinate \(t\). It follows that if no assumptions are made about the nature of the correspondence, the number of independent continuous real coordinates that can be used to determine the elements of an \(n\)-fold extended continuous manifold uniquely and completely can be made equal to any prescribed number, and so \emph{cannot} be taken as a fixed characteristic mark of a given manifold. When I asked myself whether a continuous manifold of \(n\) dimensions could be put into one-to-one and complete correspondence with a continuous manifold of only one dimension, so that to each element of either one there corresponds one and \emph{only} one element of the other, I found that the answer must be yes.

A continuous surface, then, can be related to a continuous line in a one-to-one and complete correspondence; the same is true of continuous solids and of continuous figures with arbitrarily many dimensions.

In the terminology introduced above, we may therefore say that the cardinality of any continuous \(n\)-fold extended figure is \emph{equal} to the cardinality of a simply extended continuous manifold, such as a bounded continuous straight line segment.

\Head{\SecMark{C84-s1}{§. 1}§. 1.}
Since two continuous figures of the \emph{same} number of dimensions can be related to each other in a one-to-one and complete correspondence by analytic functions, it is easy to see that for our purpose (namely, to show that continuous figures with different numbers of dimensions can be put into one-to-one and complete correspondence) \emph{everything} depends on proving the following theorem:

(A.) “If \(x_1\), \(x_2\), \(\ldots\) \(x_n\) are \(n\) independent variable real quantities, each of which can take all values that are \(\geqq 0\) and \(\leqq 1\), and \(t\) is another variable with the same range \((0 \leqq t \leqq 1)\), then it is possible to put the single quantity \(t\) into correspondence with the system of \(n\) quantities \(x_1\), \(x_2\), \(\ldots\) \(x_n\) in such a way that to each definite value of \(t\) there corresponds a definite system of values \(x_1\), \(x_2\), \(\ldots\) \(x_n\) and, conversely, to each definite system of values \(x_1\), \(x_2\), \(\ldots\) \(x_n\) there corresponds a certain value of \(t\).”

\NFolio{C84}{246}The other theorem we have in view then follows from this one:

(B.) “A continuous manifold extended in \(n\) dimensions can be put into one-to-one and complete correspondence with a continuous manifold of one dimension; two continuous manifolds, one of \(n\) and the other of \(m\) dimensions, where \(n \gtreqqless m\), are of equal cardinality; the elements of a continuous manifold extended in \(n\) dimensions can be determined uniquely by a single continuous real coordinate \(t\), but they can also be determined uniquely and completely by a system of \(m\) continuous coordinates \(t_1\), \(t_2\), \(\ldots\) \(t_m\).”

\Head{\SecMark{C84-s2}{§. 2}§. 2.}
To prove (A.), we start from the well-known theorem that every \emph{irrational} number \(e \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\) can be represented in one entirely definite way in the form of an infinite continued fraction:
\[e = \frac{1}{\alpha_1 + \frac{1}{\alpha_2 + \ddots + \frac{1}{\alpha_\nu + \ddots}}} = (\alpha_1, \alpha_2, \ldots, \alpha_\nu, \ldots),\]
where the \(\alpha_\nu\) are positive rational integers.

To each irrational number \(e \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\) there corresponds a definite infinite sequence of positive integers \(\alpha_\nu\), and conversely every such sequence determines a certain irrational number \(e \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\).

Now if \(e_1\), \(e_2\), \(\ldots\) \(e_n\) are \(n\) independent variables, each of which can take all the irrational numerical values of the interval \((0\ldots 1)\), and each of them only once, let us set:
\[\begin{aligned} e_1 &= (\alpha_{1,1}, \alpha_{1,2}, \ldots, \alpha_{1,\nu}, \ldots), \\ & \cdots \\ e_\mu &= (\alpha_{\mu,1}, \alpha_{\mu,2}, \ldots, \alpha_{\mu,\nu}, \ldots), \\ & \cdots \\ e_n &= (\alpha_{n,1}, \alpha_{n,2}, \ldots, \alpha_{n,\nu}, \ldots). \end{aligned}\]
These \(n\) irrational numbers uniquely determine an \(\overline{n+1}\)th irrational number \(d \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\):
\[d = (\beta_1, \beta_2, \ldots, \beta_\nu, \ldots),\]
\NFolio{C84}{247}if we stipulate the following relation between the numbers \(\alpha\) and \(\beta\):
\[\beta_{(\nu-1)n+\mu} = \alpha_{\mu,\nu} \quad \left\{\begin{aligned} \mu &= 1, 2, \ldots n, \\ \nu &= 1, 2, \ldots \infty. \end{aligned}\right. \tag{1.}\]
But conversely, if we start from an irrational number \(d \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\), it determines the sequence of the \(\beta_\nu\) and, by (1.), the sequences of the \(\alpha_{\mu,\nu}\) as well; that is, \(d\) uniquely determines the system of \(n\) irrational numbers \(e_1\), \(e_2\), \(\ldots\) \(e_n\). This argument first gives us the following theorem:

(C.) “If \(e_1\), \(e_2\), \(\ldots\) \(e_n\) are \(n\) independent variables, each of which can take all the irrational numerical values of the interval \((0\ldots 1)\), and \(d\) is another variable with the same range as those, then it is possible to put the single quantity \(d\) and the system of \(n\) quantities \(e_1\), \(e_2\), \(\ldots\) \(e_n\) into one-to-one and complete correspondence with each other.”

\Head{\SecMark{C84-s3}{§. 3}§. 3.}
Now that Theorem (C.) has been proved in the preceding section, our task is to prove the following theorem:

(D.) “A variable quantity \(e\) that can take all the irrational numerical values of the interval \((0\ldots 1)\) can be put into a single-valued correspondence with a variable \(x\) that takes all real values, that is, rational and irrational values, that are \(\geqq 0\) and \(\leqq 1\), so that to each irrational value of \(e \gtrless \begin{smallmatrix} 0 \\ 1 \end{smallmatrix}\) there corresponds one and only one real value of \(x \begin{smallmatrix} \geqq \, 0 \\ \leqq \, 1 \end{smallmatrix}\) and, conversely, to each real value of \(x\) there corresponds a certain irrational value of \(e\).”

For once this Theorem (D.) is proved, let us use \emph{that theorem} to put the \(n+1\) variables denoted in \Go{en-C84-s2}{§ 2} by \(e_1\), \(e_2\), \(\ldots\) \(e_n\) and \(d\) into one-to-one and complete correspondence with the other variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\) and \(t\), each of the latter being free to take any real value that is \(\geqq 0\) and \(\leqq 1\). Since a one-to-one and complete correspondence has been established in \Go{en-C84-s2}{§ 2} between the variable \(d\) and the system of \(n\) variables \(e_1\), \(e_2\), \(\ldots\) \(e_n\), we thus arrive at a one-to-one and complete \NFolio{C84}{248}correspondence between the single continuous variable \(t\) and the system of \(n\) continuous variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\), which will show that Theorem (A.) is correct.~---

In what follows, then, we shall have only the proof of Theorem (D.) to deal with; for brevity, let us use a simple notation, which we shall first describe.

By a \emph{linear} manifold of real numbers we mean any well-defined manifold of real numbers distinct from one another, that is, unequal, so that one and the same number does not occur more than once as an element in a linear manifold.

All the real variables that occur in the course of this investigation are such that the range of each of them, that is, the manifold of values it can take, is a given linear manifold. This assumption, too, is made tacitly throughout, and we shall not call particular attention to it again in what follows. We shall say of two such variables \(a\) and \(b\) that they are \emph{without connection} if no value that \(a\) can take is equal to a value of \(b\); that is, the two manifolds of values that the variables \(a\), \(b\) can take have no elements in common when \(a\) and \(b\) are said to be \emph{without connection}\Fn{Two manifolds \(M\) and \(N\) are either \emph{without connection}, if they have no element in common, or they are connected by a definite third manifold \(P\), namely the manifold of the elements they have in common.}.

Given a finite or infinite sequence \(a'\), \(a''\), \(a'''\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) of well-defined variables or constants that are pairwise without connection, we can define a variable \(a\) by gathering together the ranges of \(a'\), \(a''\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) to form its range. Conversely, a given variable \(a\) can be split in all sorts of ways into other variables \(a'\), \(a''\), \(\ldots\) that are pairwise without connection. In both cases we express the relation of the variable \(a\) to the variables \(a'\), \(a''\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) by the following formula:
\[a \equiv \{a', a'', \ldots, a^{(\nu)}, \ldots\}.\]
\NFolio{C84}{249}For this formula to hold, then, 1) every value that any one of the variables \(a^{(\nu)}\) can take must also be a value that the variable \(a\) can take; 2) every value that \(a\) can take must also be taken by one and only one of the quantities \(a^{(\nu)}\). To illustrate this formula, let \(\varphi\) be, for example, a variable that can take all the rational numerical values that are \(\geqq 0\) and \(\leqq 1\), \(e\) a variable that can take all the irrational numerical values of the interval \((0\ldots 1)\), and finally \(x\) a variable that can take all the real numerical values, rational and irrational, that are \(\geqq 0\) and \(\leqq 1\); then we have:
\[x \equiv \{\varphi, e\}.\]
If \(a\) and \(b\) are two variable quantities that can be put into one-to-one and complete correspondence with each other, if, in other words, their two ranges are of equal cardinality, we shall call \(a\) and \(b\) \emph{equivalent} and express this by either of the two formulas
\[a \sim b \text{ or } b \sim a.\]
It follows easily from this definition of equivalence between two variable quantities that \(a \sim a\), and further that if \(a \sim b\) and \(b \sim c\), then \(a \sim c\) always holds as well.

We shall use the following theorem at several points in what follows; we can omit its proof because of its simplicity:

(E.) “If \(a'\), \(a''\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) is a finite or infinite sequence of variables or constants that are pairwise without connection, and \(b'\), \(b''\), \(\ldots\), \(b^{(\nu)}\), \(\ldots\) is another sequence of the same kind, if to each variable \(a^{(\nu)}\) of the first sequence there corresponds a definite variable \(b^{(\nu)}\) of the second, and if these corresponding variables are always equivalent to each other, that is, if \(a^{(\nu)} \sim b^{(\nu)}\), then we always have
\[a \sim b\]
if
\[a \equiv \{a', a'', \ldots, a^{(\nu)}, \ldots\}\]
and
\[b \equiv \{b', b'', \ldots, b^{(\nu)}, \ldots\}.\text{”}\]

\Head{\SecMark{C84-s4}{§. 4}§. 4.}
Our investigation has now come so far that all that remains is to prove Theorem (D.) of \Go{en-C84-s3}{§ 3}. To reach this \NFolio{C84}{250}goal, we start from the fact that all rational numbers that are \(\geqq 0\) and \(\leqq 1\) can be written in the form of a singly infinite sequence:
\[\varphi_1, \varphi_2, \varphi_3, \ldots, \varphi_\nu, \ldots,\]
with general term \(\varphi_\nu\). The simplest way to show this is as follows: If \(\frac{p}{q}\) is the \emph{reduced} form of a rational number that is \(\geqq 0\) and \(\leqq 1\), so that \(p\) and \(q\) are nonnegative integers with greatest common divisor 1, set \(p + q = N\). Each number \(\frac{p}{q}\) then has a definite positive integer value of \(N\); conversely, only a finite number of fractions \(\frac{p}{q}\) ever correspond to any such value of \(N\). If we now arrange the numbers \(\frac{p}{q}\) so that those belonging to smaller values of \(N\) precede those for which \(N\) has a larger value, and, further, so that the numbers \(\frac{p}{q}\) for which \(N\) has one and the same value follow one another in order of size, the larger after the smaller, then each of the numbers \(\frac{p}{q}\) takes a quite definite place in a singly infinite sequence whose general term we denote by \(\varphi_\nu\). But this theorem can also be deduced from the one I gave some time ago\Fn{See \emph{G. Cantor}, “Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen,” this journal, \Go{en-f-C77-258}{vol. 77, p. 258} f.}, according to which the totality \((\omega)\) of all real \emph{algebraic} numbers can be thought of in the form of an infinite sequence:
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots,\]
with general term \(\omega_\nu\); for this property of the totality \((\omega)\) carries over to the totality of all rational numbers that are \(\geqq 0\) and \(\leqq 1\), since the latter manifold is a \emph{part} of the former. Now let \(e\) be the variable in Theorem (D.) that is to take all the real numerical values of the interval \((0\ldots 1)\) except the numbers \(\varphi_\nu\).

Next choose, in the interval \((0\ldots 1)\), any infinite sequence of irrational numbers \(\varepsilon_\nu\), subject only to the conditions that \(\varepsilon_\nu < \varepsilon_{\nu+1}\) always and that \(\lim \varepsilon_\nu = 1\) for \(\nu = \infty\); for example, let \(\varepsilon_\nu = 1 - \frac{\sqrt{2}}{2^{\nu}}\).

\NFolio{C84}{251}Let \(f\) denote a variable that can take all the real values of the interval \((0\ldots 1)\) except the values \(\varepsilon_\nu\), and let \(g\) denote another variable that is to take all the real values of the interval \((0\ldots 1)\) except the \(\varepsilon_\nu\) and the \(\varphi_\nu\).

We claim that
\[e \sim f.\]
Indeed, in the notation of \Go{en-C84-s3}{§ 3} we have:
\[\begin{aligned} e &\equiv \{g, \varepsilon_\nu\}, \\ f &\equiv \{g, \varphi_\nu\}; \end{aligned}\]
and since \(g \sim g\) and \(\varepsilon_\nu \sim \varphi_\nu\), we conclude by Theorem (E.) that
\[e \sim f.\]
Theorem (D.), which we are to prove, has thus been reduced to the following theorem:

(F.) “A variable \(f\) that can take all the values of the interval \((0\ldots 1)\) except the values of a given sequence \(\varepsilon_\nu\), subject to the conditions that \(\varepsilon_\nu < \varepsilon_{\nu+1}\) and that \(\lim \varepsilon_\nu = 1\) for \(\nu = \infty\), can be put into one-to-one and complete correspondence with a variable \(x\) that is to take all values \(\geqq 0\) and \(\leqq 1\); in other words, \(f \sim x\).”

\Head{\SecMark{C84-s5}{§. 5}§. 5.}
We base the proof of (F.) on the following theorems (G.), (H.), (J.):

(G.) “If \(y\) is a variable that is to take all the values of the interval \((0\ldots 1)\) with the one exception of 0, and \(x\) is a variable that takes all the values of the interval \((0\ldots 1)\) without exception, then
\[y \sim x.\text{”}\]

\Drawing{C84_251}
The simplest way to prove Theorem (G.) is to look at the curve shown here, whose abscissas, measured from \(O\), represent the quantity \(x\) \NFolio{C84}{252}and whose ordinates represent the quantity \(y\). This curve consists of the infinitely many mutually parallel segments
\[\overline{ab}, \overline{a'b'}, \ldots, \overline{a^{(\nu)}b^{(\nu)}}, \ldots,\]
which become infinitely small as \(\nu\) grows without bound, and of the isolated point \(c\) that those segments approach asymptotically. Here, however, the endpoints \(a\), \(a'\), \(\ldots\), \(a^{(\nu)}\), \(\ldots\) are to be counted as \emph{belonging to the curve}, while the endpoints \(b\), \(b'\), \(\ldots\), \(b^{(\nu)}\), \(\ldots\) are to be counted as \emph{excluded from it}.

The lengths shown in the figure are:
\[\begin{gathered} \overline{Op} = \overline{pc} = 1; \quad \overline{Ob} = \overline{bp} = \overline{Oa} = \frac{1}{2}; \\ \overline{a^{(\nu)}d^{(\nu)}} = \overline{d^{(\nu)}b^{(\nu)}} = \overline{b_{\nu-1}b_\nu} = \frac{1}{2^{\nu+1}}. \end{gathered}\]
We can see that while the abscissa \(x\) takes all values from 0 to 1, the ordinate \(y\) takes all these values \emph{except} the single value 0.

Once Theorem (G.) has been proved in this way, the transformation formulas
\[y = \frac{z-\alpha}{\beta-\alpha}; \quad x = \frac{u-\alpha}{\beta-\alpha}\]
first give us the following generalization of (G.):

(H.) “A variable \(z\) that can take all the values of an interval \((\alpha\ldots\beta)\), where \(\alpha \gtrless \beta\), with the sole exception of the endpoint \(\alpha\), is equivalent to a variable \(u\) that takes all the values of that same interval \((\alpha\ldots\beta)\) without exception.”

From here we come next to the following theorem:

(J.) “If \(w\) is a variable that is to take all the values of the interval \((\alpha\ldots\beta)\) except its two endpoints \(\alpha\) and \(\beta\), and \(u\) is the same variable as in (H.), then
\[w \sim u.\text{”}\]

Indeed, let \(\gamma\) be any value between \(\alpha\) and \(\beta\), and let us introduce four new variables, \(w'\), \(w''\), \(u''\), and \(z\), as auxiliaries.

Let \(z\) be the same variable as in (H.); let \(w'\) take all the values of the interval \((\alpha\ldots\gamma)\) except the two endpoints \(\alpha\) and \(\gamma\); let \(w''\) take all the values of the interval \((\gamma\ldots\beta)\) with the sole exception of the endpoint \NFolio{C84}{253}\(\beta\); and let \(u''\) be a variable that is to take all the values of the interval \((\gamma\ldots\beta)\), including the endpoints.

We then have:
\[\begin{aligned} w &\equiv \{w', w''\}, \\ z &\equiv \{w', u''\}. \end{aligned}\]
But by Theorem (H.),
\[w'' \sim u'',\]
and we therefore conclude that
\[w \sim z.\]
But Theorem (H.) also gives
\[z \sim u,\]
so we have \(w \sim u\) as well, which proves Theorem (J.).

We can now prove Theorem (F.) as follows:

With the variables \(f\) and \(x\) as in the statement of Theorem (F.), we introduce certain auxiliary variables:
\[f', f'', \ldots, f^{(\nu)}, \ldots\]
and
\[x'', x^{\mathrm{IV}}, \ldots, x^{(2\nu)}, \ldots,\]
as follows:

Let \(f'\) be a variable that takes all the values of the interval \((0\ldots\varepsilon_1)\) with the sole exception of the endpoint \(\varepsilon_1\); let \(f^{(\nu)}\), for \(\nu > 1\), be a variable that is to take all the values of the interval \((\varepsilon_{\nu-1}\ldots\varepsilon_\nu)\) except the two endpoints \(\varepsilon_{\nu-1}\) and \(\varepsilon_\nu\); and let \(x^{(2\nu)}\) be a variable that takes all the values of the interval \((\varepsilon_{2\nu-1}\ldots\varepsilon_{2\nu})\) without exception.

If we include the constant number 1 along with the variables \(f'\), \(f''\), \(\ldots\) \(f^{(\nu)}\), \(\ldots\), all these quantities taken together have the same range as \(f\); that is, we have:
\[f \equiv \{f', f'', \ldots, f^{(\nu)}, \ldots, 1\}.\]
We can see just as readily that
\[x \equiv \{f', x'', f''', x^{\mathrm{IV}}, \ldots, f^{(2\nu-1)}, x^{(2\nu)}, \ldots, 1\}.\]
But by Theorem (J.),
\[f^{(2\nu)} \sim x^{(2\nu)};\]
further,
\[f^{(2\nu-1)} \sim f^{(2\nu-1)}; \quad 1 \sim 1.\]
\NFolio{C84}{254}Thus, by Theorem (E.) of \Go{en-C84-s3}{§ 3},
\[f \sim x,\]
which was to be proved.

\Head{\SecMark{C84-s6}{§. 6}§. 6.}
I shall now give a shorter proof of Theorem (D.) as well. I did not confine myself to this proof alone because the lemmas (F.), (G.), (H.), (J.) used in the more complicated proof are of interest in their own right.

As before, by \(x\) we mean a variable that is to take all the real values of the interval \((0\ldots 1)\), including the endpoints. Let \(e\) be a variable that takes only the irrational values of the interval \((0\ldots 1)\); what we have to prove is that \(x \sim e\).

As in \Go{en-C84-s4}{§ 4}, we think of the rational numbers \(\geqq 0\) and \(\leqq 1\) in the form of a sequence with general term \(\varphi_\nu\), where \(\nu\) is to run through the sequence of numbers 1, 2, 3, \(\ldots\). Next we take an arbitrary infinite sequence of distinct irrational numbers, all in the interval \((0\ldots 1)\); let \(\eta_\nu\) be the general term of this sequence. \(\left(\text{e.g. } \eta_\nu = \frac{\sqrt{2}}{2^{\nu}}\right)\).

By \(h\) let us mean a variable that is to take all values of the interval \((0\ldots 1)\) with the exception of both the \(\varphi_\nu\) and the \(\eta_\nu\).

In the notation introduced in \Go{en-C84-s3}{§ 3} we then have:
\[x \equiv \{h, \eta_\nu, \varphi_\nu\}\tag{1.}\]
and
\[e \equiv \{h, \eta_\nu\}.\]
We can also write the last formula as follows:
\[e \equiv \{h, \eta_{2\nu-1}, \eta_{2\nu}\}. \tag{2.}\]
If we now note that
\[h \sim h; \quad \eta_\nu \sim \eta_{2\nu-1}; \quad \varphi_\nu \sim \eta_{2\nu}\]
and apply Theorem (E.) of \Go{en-C84-s3}{§ 3} to the two formulas (1.) and (2.), we get
\[x \sim e,\]
which was to be proved.

\NFolio{C84}{255}\Head{\SecMark{C84-s7}{§. 7}§. 7.}
It is natural to think of proving (A.) by using the representation as an infinite decimal fraction in place of the continued fraction we used. Although it might seem that this route would have brought us to our goal more quickly, it does bring with it a difficulty that I want to point out here. It was the reason I did not use decimal fractions in this investigation.

Suppose, for example, that we have two variables \(x_1\) and \(x_2\) and set:
\[\begin{aligned} x_1 &= \frac{\alpha_1}{10} + \frac{\alpha_2}{10^{2}} + \cdots + \frac{\alpha_\nu}{10^{\nu}} + \cdots, \\ x_2 &= \frac{\beta_1}{10} + \frac{\beta_2}{10^{2}} + \cdots + \frac{\beta_\nu}{10^{\nu}} + \cdots,\end{aligned}\]
with the stipulation that the numbers \(\alpha_\nu\), \(\beta_\nu\) are integers \(\geqq 0\) and \(\leqq 9\) and do not stay at the value 0 from some \(\nu\) onward (except when \(x_1\) or \(x_2\) is itself zero). Then these representations of \(x_1\), \(x_2\) are uniquely determined in all cases; that is, \(x_1\) and \(x_2\) determine the infinite sequences of numbers \(\alpha_\nu\) and \(\beta_\nu\), and conversely. If we now derive from \(x_1\) and \(x_2\) a number
\[t = \frac{\gamma_1}{10} + \frac{\gamma_2}{10^{2}} + \cdots + \frac{\gamma_\nu}{10^{\nu}} + \cdots\]
by setting
\[\gamma_{2\nu-1} = \alpha_\nu; \quad \gamma_{2\nu} = \beta_\nu \text{ for } \nu = 1, 2, \ldots \infty,\]
we have established a single-valued relation between the system \(x_1\), \(x_2\) and the single variable \(t\), for \emph{only one} system of values \(x_1\), \(x_2\) leads to a given value of \(t\). But the variable \(t\) does not take all the values of the interval \((0\ldots 1)\), and this is the point to notice here: its range is restricted, whereas \(x_1\) and \(x_2\) are subject to no restriction within that same interval.

All values of the sum of the series
\[\frac{\gamma_1}{10} + \frac{\gamma_2}{10^{2}} + \cdots + \frac{\gamma_\nu}{10^{\nu}} + \cdots\]
for which, from some \(\nu > 1\) onward, either all the \(\gamma_{2\nu-1}\) or all the \(\gamma_{2\nu}\) take the value zero must be counted as excluded from the range of \(t\), \NFolio{C84}{256}since they would lead back to excluded representations of \(x_1\) or \(x_2\), namely as terminating decimal fractions.

\Head{\SecMark{C84-s8}{§. 8}§. 8.}
Now that the investigation we set out to make has been brought to a close in the preceding sections, let me finish with a few remarks that extend it. Theorem (A.), and accordingly Theorem (B.), can be generalized so that continuous manifolds with an infinitely large number of dimensions have the same cardinality as continuous manifolds of one dimension. This generalization, however, depends essentially on an assumption: the infinitely many dimensions must themselves form a manifold having the cardinality of the sequence of positive whole numbers.

Here the following theorem takes the place of Theorem (A.):

(A'.) “If \(x_1\), \(x_2\), \(\ldots\), \(x_\mu\), \(\ldots\) is a singly infinite sequence of independent variable real quantities, each of which can take all values that are \(\geqq 0\) and \(\leqq 1\), and \(t\) is another variable with the same range \((0 \leqq t \leqq 1)\) as those, then it is possible to put the single quantity \(t\) into one-to-one and complete correspondence with the system of infinitely many \(x_1\), \(x_2\), \(\ldots\), \(x_\mu\), \(\ldots\).”

With the help of Theorem (D.) of \Go{en-C84-s3}{§ 3}, this Theorem (A'.) reduces to the following:

(C'.) “If \(e_1\), \(e_2\), \(\ldots\), \(e_\mu\), \(\ldots\) is an infinite sequence of independent variable quantities, each of which can take all the irrational numerical values of the interval \((0\ldots 1)\), and \(d\) is another irrational variable with the same range, then it is possible to put the single quantity \(d\) into one-to-one and complete correspondence with the system of infinitely many quantities \(e_1\), \(e_2\), \(\ldots\), \(e_\mu\), \(\ldots\).”

The simplest way to prove (C'.) is to use the continued fraction expansion, as in \Go{en-C84-s2}{§ 2}, and set
\[\begin{gathered} e_\mu = (\alpha_{\mu,1}, \alpha_{\mu,2}, \ldots, \alpha_{\mu,\nu}, \ldots) \text{ for } \mu = 1, 2, \ldots \infty, \\ d = (\beta_1, \beta_2, \ldots, \beta_\lambda, \ldots),\end{gathered}\]
and establish between the positive integers \(\alpha\) and \(\beta\) the relation \NFolio{C84}{257}\[\alpha_{\mu,\nu} = \beta_\lambda,\]
where
\[\lambda = \mu + \frac{(\mu+\nu-1)(\mu+\nu-2)}{2}.\]
Indeed, the function \(\mu + \frac{(\mu+\nu-1)(\mu+\nu-2)}{2}\) has, as is easy to show, the remarkable property of representing every positive whole number, and each only once, when \(\mu\) and \(\nu\) independently take every positive whole-number value as well.

With Theorem (A'.), however, we also seem to have reached the limit to which Theorem (A.) and its consequences can be generalized.

Since we have thus shown that an extraordinarily rich and extensive domain of manifolds can be put into one-to-one and complete correspondence with a bounded continuous straight line or with a part of one (by a part of a line we mean any manifold of points contained in it), the question arises of how the various parts of a continuous straight line, that is, the various infinite manifolds of points conceivable in it, compare in cardinality. If we strip this problem of its geometric dress and mean by a \emph{linear} manifold of real numbers, as already explained in \Go{en-C84-s3}{§ 3}, any conceivable totality of infinitely many distinct real numbers, the question is \emph{how many} classes the linear manifolds fall into and what those classes are, when manifolds of equal cardinality are put into one and the same class and manifolds of different cardinality into different classes. An inductive procedure, which we shall not go into here, suggests that the number of classes of linear manifolds yielded by this principle of classification is finite, and indeed that it is two.

The linear manifolds would accordingly fall into two\Fn{That these two classes are in fact different follows from the theorem proved in \Go{en-C84-s2}{§ 2} of the paper cited above (this journal, \Go{en-f-C77-258}{vol. 77, p. 258} f.), according to which, given an infinite sequence \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_\nu\), \(\ldots\) proceeding by a law, there are always numbers \(\eta\) in any prescribed interval \((\alpha\ldots\beta)\) that do not occur in the given sequence.} classes, \NFolio{C84}{258}the first of which includes all manifolds that can be put in the form: functio ips. \(\nu\)\Qm{28}\Qt{28}{“a function of \(\nu\)”} (where \(\nu\) runs through all positive whole numbers), while the second includes all manifolds that can be reduced to the form: functio ips. \(x\)\Qm{29}\Qt{29}{“a function of \(x\)”} (where \(x\) can take all real values \(\geqq 0\) and \(\leqq 1\)). Corresponding to these two classes, then, there would be only two kinds of cardinality among infinite linear manifolds; we defer a precise investigation of this question to a later occasion.

Halle on the Saale, July 11, 1877.

\UnitStart{N79}{1}{1879a. Continuous Manifolds}{1}
\Source{Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen 1879, pp. 127–135}
\NFolio{N79}{127}\ChapTitle{On a Theorem in the Theory of Continuous Manifolds.}
\Center{By}
\Center{Professor \textbf{Georg Cantor}.}
In a paper I published in Borchardt's Journal, \Go{en-f-C84-242}{vol. 84, p. 242}, on certain questions in the theory of manifolds, it was shown that two bounded or unbounded continuous manifolds of the \(\mu\)th and \(\nu\)th orders, \(M_\mu\) and \(M_\nu\), where \(\mu < \nu\), can indeed be put into such a relation with each other that to each element of \(M_\mu\) there corresponds an element of \(M_\nu\) and, conversely, to each element of \(M_\nu\) there corresponds an element of \(M_\mu\). This \Sp{fact} was expressed by saying that the regions \(M_\mu\) and \(M_\nu\) are \Sp{of equal cardinality}.

As was easy to see from the \NFolio{N79}{128}comparatively simple laws given there, the dependence thus established between two \Sp{continuous} regions of different orders was \Sp{discontinuous} throughout; and it could be foreseen with fairly high probability that the possibility of establishing a one-to-one relation between continuous regions of different orders depended \Sp{essentially} on just \Sp{this circumstance}.

So I was able to point out even then that what was needed was a \Sp{proof} of the theorem that an \(M_\mu\) and an \(M_\nu\), when \(\mu < \nu\), \Sp{cannot} be mapped onto each other continuously and one-to-one. I did not, however, go further into the question.

In the meantime the question has been taken up from several points of view, first by Lüroth in the Sitzungsberichte der physikalisch-medicinischen Societät in Erlangen (July 8, 1878), where the cases \(\nu = 2\) and \(\nu = 3\) were treated. Soon afterward Thomae gave an indication in the Göttinger Nachrichten (August 1878) of how the proof in question might be given for arbitrary \(\nu\). But at a meeting of the mathematical section of the Congress of Naturalists in Cassel, Lüroth \Sp{rightly} remarked \Sp{in reply} that the deduction rests on an \Sp{assumption} of analysis situs\Qm{30}\Qt{30}{“analysis of position”} of the same \Sp{scope} as the theorem in question, so that there is no reason why the lemma should \Sp{go without} justification when the need to prove a theorem \Sp{equivalent} to it is conceded. On that occasion (in Cassel), \NFolio{N79}{129}E. Jürgens gave a talk that followed up Lüroth's paper and concerned the case \(\nu = 3\) of our theorem. More recently, a paper by Netto, likewise dealing with arbitrary \(\nu\), has been added to these proofs. (See Borchardt's Journal, vol. 86, p. 263.)

In what follows I want to try a method that departs from the paths taken so far, in order to reduce the theorem at issue, or rather a certain generalization of it, to be denoted by (III), to a theorem often used in analysis. This is not the place to go into a discussion of it; it is the following well-known theorem:

(I) “A single-valued continuous real function \(f(t)\) of a real continuous variable \(t\), which takes for \(t = t_1\) a positive value \(f(t_1) > 0\) and for \(t = t_2\) a negative value \(f(t_2) < 0\), takes the value zero for at least one value \(t_0\) of \(t\) lying between \(t_1\) and \(t_2\), so that \(f(t_0) = 0\).”\Fn{See Cauchy, Cours d'analyse algébrique, note III, p. 460.}

Another theorem, (II), rests on this Theorem (I). Before we state it, let us give a few natural definitions that we shall also need in what follows.

If \(M_\mu\) is a continuous manifold of the \(\mu\)th order, whose elements therefore depend continuously and uniquely on \(\mu\) continuous, \NFolio{N79}{130}independent coordinates \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), then by a sphere of the \(\overline{\mu - 1}\)th order, \(K_{\mu-1}\), we mean a region of the \(\overline{\mu - 1}\)th order belonging to \(M_\mu\) and singled out from \(M_\mu\) by an equation of the form:
\[F \equiv (x_1 - a_1)^2 + (x_2 - a_2)^2 + \ldots + (x_\mu - a_\mu)^2 - r^2 = 0.\]

Such a sphere \(K_{\mu-1}\) divides the region \(M_\mu\) into \Sp{three} parts: a part \Sp{outside} \(K_{\mu-1}\), at whose points the expression satisfies \(F > 0\); a part \Sp{inside} \(K_{\mu-1}\), at whose points \(F < 0\); and finally the part for which \(F = 0\), which is therefore nothing but \(K_{\mu -1}\) itself.

The points of a continuous \(M_\mu\) fall into two classes, the so-called \Sp{interior points} and \Sp{points on the boundary}. A point \(p\) of \(M_\mu\) is called an \Sp{interior} point if a sphere \(K_{\mu-1}\) can be drawn with \(p\) as center and with \(r\) so small that \Sp{all} points inside and on \(K_{\mu-1}\) belong to the region \(M_\mu\); every point \(p\) of \(M_\mu\) for which such a construction is \Sp{not} possible is counted as part of the \Sp{boundary} of \(M_\mu\). The entire boundary of a continuous region \(M_\mu\) is a region of lower order, which either forms a single continuously connected piece \NFolio{N79}{131}or consists of several such separate parts. The following theorem follows easily from (I):

(II) “If \(K_{\mu-1}\) is a sphere of the \(\overline{\mu - 1}\)th order lying in \(M_\mu\), \(a\) a point of \(M_\mu\) inside \(K_{\mu-1}\), \(b\) a point of \(M_\mu\) outside \(K_{\mu-1}\), and \(N\) any continuously connected region (of arbitrary order) in the interior of \(M_\mu\) that contains the two points \(a\) and \(b\), then there is at least one point \(c\) that belongs to both regions \(K_{\mu-1}\) and \(N\).”

We now state the theorem to be proved as follows:

(III) “If we have a dependence between two continuous regions \(M_\mu\) and \(M_\nu\) such that to each point \(z\) of \(M_\mu\) there corresponds \Sp{at most} one point \(Z\) of \(M_\nu\), and to each point \(Z\) of \(M_\nu\) there corresponds \Sp{at least} one point \(z\) of \(M_\mu\), and if this relation is also continuous, so that infinitely small changes in \(z\) are matched by infinitely small changes in \(Z\) and, conversely, infinitely small changes in \(Z\) by infinitely small changes in \(z\), then \(\mu \eqqgtr \nu\).”

For \(\nu = 1\) the truth of this theorem is immediately evident. We shall prove that it holds for every \(\nu\) by taking it as granted for \(\nu = n - 1\) and \NFolio{N79}{132}showing \Sp{under this assumption} that it is also true for \(\nu = n\). The argument is as follows.

If Theorem (III) were not true for \(\nu = n\), we could map an \(M_n\) onto an \(M_\mu\), where \(\mu < n\), in such a way that to each point \(z\) of \(M_\mu\) there corresponds \Sp{at most} one point \(Z\) of \(M_n\), to each point \(Z\) of \(M_n\) there corresponds \Sp{at least} one point \(z\) of \(M_\mu\), and the relation between \(z\) and \(Z\) is continuous. We shall show that this assumption leads to a contradiction with Theorem (II) and consequently with Theorem (I) as well.

Let \(A\) be an \Sp{interior} point of \(M_n\) to which at least one \Sp{interior} point \(a\) of \(M_\mu\) corresponds. We may assume that there are such points \(A\), since otherwise \(M_n\) would be mapped onto the boundary of \(M_\mu\), and we could then replace \(M_\mu\) by a region of still lower order. To the point \(A\) of \(M_n\) there may correspond, in addition to \(a\), further points of \(M_\mu\); let their totality be denoted by \((a')\). Let \(B\) be any point of \(M_n\) distinct from \(A\), and call the totality of all the points assigned to it \((b)\).

With \(A\) as center, we draw in \(M_n\) a sphere \(K_{n-1}\) so that the point \(B\) lies outside it.

Likewise, with \(a\) as center, we draw in \(M_\mu\) a sphere \(K_{\mu-1}\) so small that: 1) \NFolio{N79}{133}all the points of the totality \((b)\) lie outside \(K_{\mu-1}\), and 2) the image \(G\) in \(M_n\) corresponding to the sphere \(K_{\mu -1}\) lies entirely inside the sphere \(K_{n-1}\).

Because the underlying relation is continuous, \Sp{both} conditions can be met by making the sphere \(K_{\mu-1}\) sufficiently small.

On the sphere \(K_{\mu-1}\) we distinguish those points \(z'\) to which points of \(M_n\) correspond from \Sp{the} points \(z''\) that have no images in \(M_n\) at all.

The former points \(z'\) form one or more separate continuous parts of \(K_{\mu-1}\); their image in \(M_n\) is the figure \(G\), which likewise may consist of one or more separate continuous parts.

To each point \(z'\) of \(K_{\mu-1}\) there corresponds a definite point \(\zeta\) of \(G\), whereas to a point \(\zeta\) of \(G\) there may correspond several points \(z'\) of \(K_{\mu-1}\).

In general the figure \(G\) will not contain the point \(A\), but it is also conceivable that \(A\) is a point of \(G\), namely if points of the totality \((a')\) lie on \(K_{\mu-1}\). Now if \(\zeta'\) is a point \(\zeta\) of the figure \(G\) distinct from \(A\), we draw in \(M_n\) the straight ray \(A\zeta'\); when extended in its own direction, it meets the sphere \(K_{n-1}\) at a quite definite point \(Z'\).

In this way we get, for each point \(z'\) on \(K_{\mu-1}\), with the exception of those \NFolio{N79}{134}belonging to \((a')\), a quite definite point \(Z'\) on \(K_{n-1}\); and this relation between \(z'\) and \(Z'\) is continuous, as is easy to see.

The points \(Z'\) \Sp{cannot} cover the whole sphere \(K_{n-1}\). Indeed, if \(Z'\) could take every position in \(K_{n-1}\), there would be a continuous mapping of \(K_{n-1}\) onto \(K_{\mu-1}\) in which to each point of \(K_{\mu-1}\) there corresponds \Sp{at most} one point of \(K_{n-1}\), and to each point of \(K_{n-1}\) there corresponds \Sp{at least} one point of \(K_{\mu-1}\). Since \((\mu - 1) < (n - 1)\), this would contradict our Theorem (III), which we have \Sp{assumed to be true} for the case \(\nu = n - 1\).

\Sp{There must therefore be points on} \(K_{n-1}\) \Sp{with which} \(Z'\) \emph{\Sp{never}} \Sp{coincides; if we join the point} \(A\) \Sp{to such a point} \(P\) \Sp{by the straight ray} \(AP\), \Sp{then the ray} \(AP\) \Sp{certainly has no point of the figure} \(G\) \Sp{distinct from} \(A\) \Sp{on it.}

If we now also connect the point \(P\) to the point \(B\) by a simple continuous line \(PB\) running in \(M_n\) entirely outside \(K_{n-1}\), we have a simple continuous line \(APB\) leading from \(A\) to \(B\) that, except perhaps at its starting point \(A\), has not a single point in common with \(G\).

To this line \(APB\) there corresponds in \(M_\mu\) a continuous region \(N\) that starts at the point \(a\) and leads to one or more of the points \((b)\), and has \Sp{no} point in common \NFolio{N79}{135}with \(K_{\mu-1}\). Indeed, \(N\) cannot have any of the points \((a')\) in common with \(K_{\mu-1}\), because the line \(APB\) does \Sp{not} return to the point \(A\) along its course; nor can \(N\) share any of the other points \(z'\) with \(K_{\mu-1}\), because \(G\) does not meet \(APB\) except at \(A\); and finally \(N\) cannot contain any of the points \(z''\) of \(K_{\mu-1}\) either, because the \(z''\) were those points of \(K_{\mu-1}\) to which no images in \(M_n\) correspond.

We thus have a continuous region \(N\) that starts at the point \(a\) and leads to one or more of the points \((b)\) lying outside \(K_{\mu-1}\), without having a point in common with \(K_{\mu-1}\). \Sp{But this contradicts Theorem} (II) \Sp{and hence also Theorem} (I). We conclude that our Theorem (III) is true also for the case \(\nu = n\) and therefore holds for every \(\nu\).

Halle, January 1879.

\UnitStart{M15}{1}{1879b. Linear Point Manifolds, 1}{1}
\Source{Mathematische Annalen 15 (1879), pp. 1–7}
\NFolio{M15}{1}\ChapTitle{On Infinite Linear Point Manifolds.}
\Center{By \textsc{Georg Cantor} in Halle on the Saale.}
\Head{1.}
In a paper published in Borchardt's Journal, \Go{en-f-C84-242}{vol. 84, p. 242}, I showed, for a very wide range of geometric and arithmetic manifolds, both continuous and discontinuous, that they can be put into one-to-one and complete correspondence with a straight line segment or with a discontinuous part of it.

The latter manifolds thus take on a particular interest. We call them \emph{linear point manifolds}, or more briefly \emph{linear point sets}: they either form a continuous straight line segment, finite or infinite, or are at least contained in one as parts, with all their points. It may therefore be worthwhile to devote a series of investigations to them and to begin here by examining their classification. Different points of view and the principles of classification associated with them lead us to gather the linear point sets into certain groups. To start with one of these points of view, let us recall the concept of the \emph{derived set} of a given point set \(P\), as set out in a paper on trigonometric series (Math. Annalen, \Go{en-f-M05a-129}{vol. V, p. 129}). In Dini's recent book (Fondamenti per la teorica d. funzioni d. variabili reali, Pisa, 1878), we see this concept developed further still, as it is taken as the starting point for a series of remarkable generalizations of familiar theorems in analysis.\Fn{See also: Ascoli. Nuove ricerche sulla serie di Fourier, Reale Accademia dei Lincei (1877--78)} The concept of the \emph{derived set} of a given manifold, incidentally, is not restricted to linear manifolds but applies just as well to \emph{plane}, \emph{spatial}, and \emph{\(n\)-fold} manifolds, whether continuous or discontinuous. On this concept, as we intend to show later, we shall base the simplest and at the same time the most complete explanation or determination of a \emph{continuum}.

\NFolio{M15}{2}Specifically, the derived set \(P'\) of a linear point set \(P\) is the manifold of all points that have the property of being a \emph{limit point} of \(P\), whether or not the limit point is also a point of \(P\).

Since the derived set of a point set \(P\) is thus itself a definite point set \(P'\), we can look for its derived set in turn. This is then called the \emph{second derived set} of \(P\) and denoted by \(P''\); by continuing this procedure we arrive at the \(\nu\)th derived set of \(P\), denoted by \(P^{(\nu)}\).

It can now happen that the progression of derived sets \(P'\), \(P''\), \(\cdots\) leads to a derived set \(P^{(n)}\) whose points occur only in finite number in every bounded region, so that \(P^{(n)}\) has \emph{no} limit points and consequently no derived set. In that case we say that the point set \(P\) is of the \emph{first species} and of the \(n\)th \emph{kind}. But if the sequence of derived sets of \(P\), the sequence \(P'\), \(P''\), \(P'''\), \(\cdots\) \(P^{(\nu)}\), \(\cdots\), \emph{does not come to an end}, we say that the point set \(P\) is of the \emph{second species}.

It is easy to see from this that if \(P\) is of the first species and the \(n\)th kind, then \(P'\), \(P''\), \(P'''\) \(\cdots\) also belong to the first species and are of the \(\overline{n-1}\)th, \(\overline{n-2}\)th, \(\overline{n-3}\)th \(\cdots\) kinds, in that order. Further, if \(P\) belongs to the second species, then the same is true of all its derived sets \(P'\), \(P''\) \(\cdots\). Notice also that all points of \(P''\), \(P'''\) \(\cdots\) are always points of \(P'\) as well, whereas a point belonging to \(P'\) need not also be a point of \(P\).

Other important characteristics of a point set \(P\) emerge when we look at how it behaves in relation to a given continuous interval \((\alpha\cdots\beta)\) (whose endpoints we take to belong to it). Some points of this interval, or even all of them, may also be points of \(P\), or it may be that no point of \((\alpha\cdots\beta)\) is a point of \(P\). In the latter case we say that \(P\) lies entirely outside the interval \((\alpha\cdots\beta)\). If \(P\) lies partly or wholly in the interval \((\alpha\cdots\beta)\), the remarkable case may arise that \emph{every} interval \((\gamma\cdots\delta)\) contained in \((\alpha\cdots\beta)\), \emph{however small}, contains points of \(P\). In such a case we shall say that \emph{\(P\) is everywhere dense in the interval \((\alpha\cdots\beta)\)}. \emph{Examples} of point sets that are \emph{everywhere dense} in the interval \((\alpha\cdots\beta)\) are: 1) any point set to which all the points of the interval \((\alpha\cdots\beta)\) belong as elements, 2) the point set consisting of all the points of the interval \((\alpha\cdots\beta)\) whose abscissas are rational numbers, 3) the point set consisting of all the points of the interval \((\alpha\cdots\beta)\) whose abscissas are \NFolio{M15}{3}rational numbers of the form \(\frac{2n+1}{2^{m}}\) (where \(n\) and \(m\) are rational integers).

It follows from this explanation of the expression “\emph{everywhere dense in a given interval}” that if a point set is \emph{not everywhere dense} in an interval \((\alpha\cdots\beta)\), there \emph{must} be an interval \((\gamma\cdots\delta)\) contained in it in which not a single point of \(P\) lies. Further, if \(P\) is everywhere dense in the interval \((\alpha\cdots\beta)\), we can show not only that the same is true of \(P'\) but that \(P'\) also has \emph{all the points} of the interval \((\alpha\cdots\beta)\) among its own. This property of \(P'\) could also serve as the starting point for explaining what it means to be \emph{everywhere dense} in an interval: we could say that a point set \(P\) is called \emph{everywhere dense} in an interval \((\alpha\cdots\beta)\) if its derived set \(P'\) contains all the points of \((\alpha\cdots\beta)\) as elements.

If \(P\) is \emph{everywhere dense} in an interval \((\alpha\cdots\beta)\), then \(P\) is also \emph{everywhere dense} in every other interval \((\alpha'\cdots\beta')\) contained in it.

A point set \(P\) that is \emph{everywhere dense} in an interval \((\alpha\cdots\beta)\) is necessarily of the \emph{second species}; for then \(P'\) and hence \(P''\), \(P'''\), \(\cdots\) are also \emph{everywhere dense} in the interval \((\alpha\cdots\beta)\). The progression of derived sets of \(P\) therefore has no end, that is, \(P\) belongs to the \emph{second species}.

We conclude that a point set \(P\) of the \emph{first species} is certainly \emph{not} everywhere dense in any given interval \((\alpha\cdots\beta)\), so that an interval \((\gamma\cdots\delta)\) can always be found within \((\alpha\cdots\beta)\) that does not contain a single point of \(P\).

Whether, conversely, \emph{every} point set of the \emph{second species} is such that there is an interval \((\alpha\cdots\beta)\) in which it is \emph{everywhere dense} is a question we shall take up later.

We now come to a quite different, no less important \emph{basis for classifying} linear point manifolds, namely their \emph{cardinality}.

In the paper cited above\Fn{Borchardt's Journal, \Go{en-f-C84-242}{vol. 84, p. 242}.} we said in general of two manifolds \(M\) and \(N\), geometric, arithmetic, or belonging to any other sharply defined domain of concepts, that they are \emph{of equal cardinality} if we can put them into correspondence by some definite law so that to each element of \(M\) there corresponds an element of \(N\) and, conversely, to each element of \(N\) there corresponds an element of \(M\).

\NFolio{M15}{4}Depending on whether two manifolds are of equal or different cardinality, they can be assigned to \emph{one} and \emph{the same class} or to \emph{different classes}. We can now apply these general rules in particular to \emph{linear point sets}, which accordingly fall into \emph{definite classes}. The point sets of a class are all of equal \emph{cardinality}, whereas point sets assigned to different classes have different cardinalities.

Each particular point set can be taken as a \emph{representative} of the class it belongs to.

\emph{First} comes the class of \emph{countably infinite} point sets, that is, those of equal cardinality with the sequence of natural numbers: 1, 2, 3, \(\ldots\), \(\nu\), \(\ldots\), which can therefore be thought of in the form of a singly infinite sequence with a general term depending on \(\nu\). This class includes, for example, all point sets \emph{of the first species}; but many point sets \emph{of the second species} also fall into this class, such as: 1) the point set consisting of all the points of an interval whose abscissas are \emph{rational} numbers\Fn{See Borchardt's Journal, \Go{en-f-C84-250}{vol. 84, p. 250}.}, 2) the point set consisting of all the points of an interval whose abscissas are \emph{algebraic} numbers\Fn{See Borchardt's Journal, \Go{en-f-C77-258}{vol. 77, p. 258}.}.

\emph{Next} comes the class of linear point sets whose representative we take to be any \emph{continuous interval}, for example, the set of all points whose abscissas are \(\geqq 0\) and \(\leqq 1\).

This class includes, for example:

1) Every continuous interval \((\alpha\ldots\beta)\).

2) Every point set consisting of several separate continuous intervals \((\alpha\ldots\beta)\), \((\alpha'\ldots\beta')\), \((\alpha''\ldots\beta'')\) \(\ldots\), finite or infinite in number.

3) Every point set formed from a continuous interval by removing from it a \emph{finite} or \emph{countably infinite} manifold of points \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_\nu\), \(\ldots\)\Fn{See Borchardt's Journal, \Go{en-f-C84-254}{vol. 84, p. 254}.}.

We shall not yet investigate here whether these two classes are the \emph{only} classes into which the linear point sets fall; instead, we want to show that they are \emph{in fact different} classes. For this we must show that \emph{no} two representatives, one from each of these two classes, can be put into one-to-one and complete correspondence with each other.

Here too we choose as representative of the second class \NFolio{M15}{5}the continuous interval \((0\ldots 1)\). If this manifold belonged to the first class as well, there would have to be a singly infinite sequence
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots\]
consisting of \emph{all real numbers} \(\geqq 0\) and \(\leqq 1\), so that each such number \(\zeta\) would occur at a definite place in that sequence. But this contradicts a very general theorem that we proved with full rigor in Borchardt's Journal, \Go{en-f-C77-260}{vol. 77, p. 260}, namely the following theorem:

“\emph{Given a singly infinite sequence}
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots\]
\emph{of distinct real numbers proceeding according to some law, we can specify in every given interval \((\alpha\ldots\beta)\) a number \(\eta\) (and consequently infinitely many such numbers) that does \Sp{not} occur in that sequence (as one of its terms).}”

In view of the great interest this theorem has, not only in the present discussion but also in many other respects, both arithmetic and analytic, it may not be superfluous to set out more clearly here the argument we followed there, with some simplifying changes.

Starting, then, with the sequence
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots\]
(which we denote by \((\omega)\)) and an arbitrary interval \((\alpha\ldots\beta)\), where \(\alpha < \beta\), we are to show that a real number \(\eta\) can be found in this interval that does \emph{not} occur in \((\omega)\).

I. We first observe that if our manifold \((\omega)\) is \emph{not everywhere dense} in the interval \((\alpha\ldots\beta)\), then there must be another interval \((\gamma\ldots\delta)\) within it, none of whose numbers belongs to \((\omega)\). We can then choose for \(\eta\) any number in the interval \((\gamma\ldots\delta)\); it lies in the interval \((\alpha\ldots\beta)\) and certainly does \emph{not} occur in our sequence \((\omega)\). This case offers no particular complications, then, and we can pass to the \emph{more difficult} one.

II. Let the manifold \((\omega)\) be \emph{everywhere dense} in the interval \((\alpha\ldots\beta)\). In this case every interval \((\gamma\ldots\delta)\) within \((\alpha\ldots\beta)\), however small, contains numbers of our sequence \((\omega)\). To show that there are \emph{nevertheless} numbers \(\eta\) in the interval \((\alpha\ldots\beta)\) that do not occur in \((\omega)\), we reason as follows.

Since our sequence
\[\omega_1, \omega_2, \ldots, \omega_\nu \ldots\]
\NFolio{M15}{6}certainly contains numbers \emph{in the interior} of the interval \((\alpha\ldots\beta)\), one of these numbers must have the \emph{smallest index}; let it be \(\omega_{\varkappa_1}\), and let another, \(\omega_{\varkappa_2}\), have the next greater index.

Let the smaller of the two numbers \(\omega_{\varkappa_1}\), \(\omega_{\varkappa_2}\) be denoted by \(\alpha'\), and the larger by \(\beta'\). (They cannot be equal, since we assumed that all the numbers in our sequence are distinct.)

By definition we then have
\[\alpha < \alpha' < \beta' < \beta\]
and, further,
\[\varkappa_1 < \varkappa_2.\]
Notice also that every number \(\omega_\mu\) of our sequence for which \(\mu \leqq \varkappa_2\) lies \emph{outside} the interior of the interval \((\alpha'\ldots\beta')\), as is immediately clear from the way the numbers \(\omega_{\varkappa_1}\), \(\omega_{\varkappa_2}\) were chosen. In just the same way, let \(\omega_{\varkappa_3}\), \(\omega_{\varkappa_4}\) be the two numbers of our sequence with the smallest indices among those falling in the \emph{interior} of the interval \((\alpha'\ldots\beta')\), and denote the smaller of the numbers \(\omega_{\varkappa_3}\), \(\omega_{\varkappa_4}\) by \(\alpha''\) and the larger by \(\beta''\).

We then have
\[\begin{gathered} \alpha' < \alpha'' < \beta'' < \beta', \\ \varkappa_2 < \varkappa_3 < \varkappa_4, \end{gathered}\]
and we see that \emph{none} of the numbers \(\omega_\mu\) of our sequence for which \(\mu \leqq \varkappa_4\) falls in the \emph{interior} of the interval \((\alpha''\ldots\beta'')\).

Once we have arrived, by following the same law, at an interval \((\alpha^{(\nu-1)} \ldots \beta^{(\nu-1)})\), we form the next interval from it by picking out the first two numbers (that is, those with the lowest indices) of our sequence \((\omega)\) (let them be \(\omega_{\varkappa_{2\nu-1}}\) and \(\omega_{\varkappa_{2\nu}}\)) that fall in the \emph{interior} of \((\alpha^{(\nu-1)}\ldots\beta^{(\nu-1)})\). We denote the smaller of the two by \(\alpha^{(\nu)}\) and the larger by \(\beta^{(\nu)}\).

The interval \((\alpha^{(\nu)}\ldots\beta^{(\nu)})\) then lies in the \emph{interior} of all the preceding intervals and has this \emph{particular} relation to our sequence \((\omega)\): all the numbers \(\omega_\mu\) for which \(\mu \eqqless \varkappa_{2\nu}\) are \emph{certainly not in its interior}. Since obviously
\[\varkappa_1 < \varkappa_2 < \varkappa_3 < \ldots, \varkappa_{2\nu-2} < \varkappa_{2\nu-1} < \varkappa_{2\nu}, \ldots\]
and these numbers, being indices, are \emph{integers}, we have
\[\varkappa_{2\nu} \eqqgtr 2\nu,\]
and therefore
\[\nu < \varkappa_{2\nu}.\]
So we can say with certainty, and this is enough for what follows:

\emph{If \(\nu\) is an arbitrary integer, the quantity \(\omega_\nu\) lies outside the interval \((\alpha^{(\nu)}\ldots\beta^{(\nu)})\).}

\NFolio{M15}{7}Since the numbers \(\alpha'\), \(\alpha''\), \(\alpha'''\), \(\ldots\), \(\alpha^{(\nu)}\), \(\ldots\) keep increasing and yet remain within the interval \((\alpha\ldots\beta)\), they have, by a familiar fundamental theorem of the theory of magnitudes, a limit, which we denote by \(A\), so that:
\[A = \Lim \alpha^{(\nu)} \text{ for } \nu = \infty.\]
The same holds for the numbers \(\beta'\), \(\beta''\), \(\beta'''\), \(\ldots\), \(\beta^{(\nu)}\), \(\cdots\), which keep decreasing and also lie within the interval \((\alpha\ldots\beta)\). We call their limit \(B\), so that:
\[B = \Lim \beta^{(\nu)} \text{ for } \nu = \infty.\]

Clearly we have:
\[\alpha^{(\nu)} < A \leqq B < \beta^{(\nu)}.\]

But it is easy to see that the case \(A < B\) \emph{cannot} occur here: otherwise every number \(\omega_\nu\) of our sequence would lie \emph{outside} the interval \((A\ldots B)\), since \(\omega_\nu\) lies outside the interval \((\alpha^{(\nu)}\ldots\beta^{(\nu)})\). Our sequence \((\omega)\) would then \emph{not be everywhere dense} in the interval \((\alpha\ldots\beta)\), contrary to our assumption.

Only the case \(A = B\) remains, then, and we now see that the number
\[\eta = A = B\]
does \emph{not} occur in our sequence \((\omega)\).

For if it were a term of our sequence, say the \(\nu\)th, we would have \(\eta = \omega_\nu\).

But the latter equality is impossible for any value of \(\nu\), because \(\eta\) lies in the \emph{interior} of the interval \((\alpha^{(\nu)}\ldots\beta^{(\nu)})\) whereas \(\omega_\nu\) lies \emph{outside} it.

\Sp{Halle} on the Saale, January 1879.

\Right{(To be continued.)}
\UnitStart{M16a}{1}{1880a. Remark on Trigonometric Series}{1}
\Source{Mathematische Annalen 16 (1880), pp. 113–114}
\NFolio{M16a}{113}\ChapTitle{A Remark on Trigonometric Series.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale.}
On p. 95 of the \(64\)th part of the Archiv der Math. u. Physik, Mr. Appell tries to give a simpler proof of a theorem I proved in Borchardt's Journal, vol. 72.

The point is to show that if the condition
\[\begin{gathered} \Lim (a_n \cos nx + b_n \sin nx) = 0 \\ \text{ for } n = \infty \end{gathered}\]
holds for every particular value of \(x\) in an interval \((\alpha\cdots\beta)\), then \(a_n\) and \(b_n\) become infinitely small as \(n\) increases.

By \(B_n\) Mr. Appell means the greatest absolute value that the function \(a_n \cos nx + b_n \sin nx\) takes as \(x\) ranges over all values in the interval \((\alpha\cdots\beta)\), and he says: “cette valeur \(B_n\) tend également sur \(0\) quand \(n\) augmente indéfiniment.”\Qm{31}\Qt{31}{“this value \(B_n\) likewise tends to \(0\) as \(n\) increases indefinitely”}

But this assertion, on which Mr. Appell's whole proof rests, is altogether \emph{inadmissible} unless it is specifically justified, and is \emph{equivalent} to the \emph{assumption} that the function
\[a_n \cos nx + b_n \sin nx\]
converges \emph{uniformly} to zero for all values of \(x\) in the interval in question,\Fn{We say that an \(f(n, x)\) becomes infinitely small or approaches zero \emph{uniformly} for all values of \(x\) in an interval \((\alpha\cdots\beta)\) as \(n\) increases without bound if, given any positive quantity \(\delta\), a number \(n_\delta\) can be specified such that for \(n \geqq n_\delta\) and \emph{for all values of \(x\)} in the interval under consideration, the absolute value of \(f(n, x)\) is less than \(\delta\).} as \(n\) increases to infinity.

Mr. Heine has already shown in Borchardt's Journal, vol. 71, p. 357, that by \emph{adding} this \emph{assumption} one can \NFolio{M16a}{114}\emph{easily} prove the theorem.

I have, incidentally, given a somewhat simpler account of my proof in Math. Annalen, \Go{en-f-M04-139}{vol. IV, p. 139}. My proof does \emph{not in any way} rely on the \emph{assumption} of uniform convergence. Given the nature of the matter, I do not think any greater simplification is possible.

\Sp{Halle} on the Saale, September 1879.

\UnitStart{M16b}{1}{1880b. Another Remark}{1}
\Source{Mathematische Annalen 16 (1880), pp. 267–269}
\NFolio{M16b}{267}\ChapTitle{A Further Remark on Trigonometric Series.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale.}
To explain more fully what I said on p. 113 of this volume, let me add the following.

That the proposition Mr. Appell applied \emph{implicitly} in the Archiv d. Math. u. Physik, part 64, p. 96—

“\emph{If for every particular value of \(x \geqq \alpha\) and \(\leqq \beta\) we have}
\[\Lim f(n, x) = 0 \quad \text{ \emph{for} } \quad n = \infty,\]
\emph{where for each particular \(n\) the function \(f(n, x)\) is a continuous function of \(x\) with maximum absolute value \(B_n\), then we have}
\[\Lim B_n = 0 \quad \text{ \emph{for} } \quad n = \infty.\text{”}\]
—is \emph{false} in general can be seen, among other things, from the following simple example:
\[f(n, x) = \frac{nx(1-x)}{n^2x^2 + (1-x)^2}\]
for
\[0 \leqq x \leqq 1.\]
Here for every particular \(x \geqq 0\) and \(\leqq 1\) we have
\[\Lim f(n, x) = 0 \quad \text{ for } \quad n = \infty;\]
moreover, \(f(n, x)\) is a continuous function of \(x\); \emph{nonetheless}, \(B_n = f\left(n, \frac{1}{n+1}\right) = \frac{1}{2}\), and so in this case \(B_n\) does \emph{not} become infinitely small.

That in the case
\[f(n, x) = a_n \cos nx + b_n \sin nx\]
(if the condition
\[\Lim f(n, x) = 0 \quad \text{ for } \quad n = \infty\]
holds for every particular value of \(x \geqq \alpha\) and \(\leqq \beta\)) we do \emph{in fact} also have
\[\Lim B_n = 0 \text{ for } n = \infty,\]
\emph{emerges only as an immediate consequence of my proof} (Math. Annalen, \Go{en-f-M04-139}{vol. IV, p. 139}); but this fact must not be \NFolio{M16b}{268}\emph{assumed} without proof, for otherwise, as with Mr. Appell, we commit, \emph{in a way}, a circulus vitiosus\Qm{32}\Qt{32}{“vicious circle”}.

Mr. P. du Bois-Reymond has attempted another proof of the theorem on trigonometric series in question in his paper “Beweis, dass die Coefficienten etc.,” § 15, note 12, Abh. d. königl. bayr. Ak. der W., class II, vol. XII, part I. It rests, however, on assumptions similar to Mr. Appell's and is therefore just as inadmissible.

Incidentally, the example given above touches on another question as well.

As is well known, Abel and later Seidel drew attention to the occurrence of nonuniform convergence of infinite series: Abel by pointing out an error in Cauchy's analyse algébrique, in which Cauchy inferred the continuity of the sum of a series from its convergence for all values of \(x \geqq \alpha\) and \(\leqq \beta\), and in doing so unwittingly let in the \emph{assumption} of \emph{uniform} convergence, which does in fact entail continuity of the sum when the individual terms of the series are continuous functions of \(x\). In “Note über eine Eigenschaft der Reihen, welche discontinuirliche Functionen darstellen” (Denkschriften der Münchener Akademie, 1848 volume), Seidel discussed the occurrence of nonuniform convergence at length and showed how series that converge for every value of \(x \geqq \alpha\) and \(\leqq \beta\) and represent discontinuous functions must converge \emph{nonuniformly}. What remained \emph{uncertain} after that was whether the discontinuity of the function represented was an essential condition for nonuniform convergence to occur. In his paper “Ueber trigonometrische Reihen,” § 1 (Borch. Journal, vol. 71, p. 353), Mr. Heine explicitly describes this question as \emph{not yet settled}.

Mr. O. Stolz has even attempted (Bericht des naturw. medicinischen Vereins in Innsbruck, December 1874) to prove the theorem that,\Fn{Mr. Stolz himself has already pointed out, in Jahrb. d. Fortschr. d. Math., vol. VII, p. 157, that his proof is invalid, after I pressed my objections to his proof in an exchange of letters with him (April 1875).} if in an equation valid for every value of \(x \geqq \alpha\) and \(\leqq \beta\),
\[f(x) = \sum_{1}^{\infty} \varphi_\nu(x),\]
both \(f(x)\) and the \(\varphi_\nu(x)\) are continuous functions of \(x\), then the series on the right converges \emph{uniformly}. That this theorem \NFolio{M16b}{269}cannot be accepted is \emph{now} shown by the following example. Set
\[\varphi_\nu(x) = \frac{\nu x(1-x)}{\nu^2x^2 + (1-x)^2} - \frac{(\nu+1)x(1-x)}{(\nu+1)^2x^2 + (1-x)^2}.\]
Then for \(0 \leqq x \leqq 1\) we have
\[\frac{x(1-x)}{x^2 + (1-x)^2} = \sum_{1}^{\infty} \varphi_\nu(x).\]
If we separate off the first \(n - 1\) terms of the series, the remainder is
\[R_n(x) = \frac{nx(1-x)}{n^2x^2 + (1-x)^2}.\]
For each individual \(x\) it does indeed become infinitely small as \(n\) increases without bound, but, as was shown above, \emph{not} uniformly, for there is no \(n\), however large, for which the inequality
\[R_n(x) < \frac{1}{2}\]
holds for \emph{all} values of \(x \geqq 0\) and \(\leqq 1\). In fact, for every \(n\) we have
\[R_n\left(\frac{1}{n+1}\right) = \frac{1}{2}.\]

As a friend has since pointed out to me, Mr. du Bois-Reymond gave a similar, though more complicated, example in note 1 of the paper cited above, and Mr. Darboux discussed the same question in his paper “Mémoire sur les fonctions discontinues,” which I had not known until now. I can therefore gladly concede priority on this point to these gentlemen. The following example, due to Mr. Darboux, has a further point of special interest: it not only gives a series that converges nonuniformly and yet represents a continuous function, but does \emph{not} permit \emph{definite term-by-term} integration over an interval one of whose endpoints is \(0\).

For every real \(x\) we have
\[2xe^{-x^2} = \sum_{1}^{\infty} (2\nu xe^{-\nu x^2} - 2(\nu+1)xe^{-(\nu+1)x^2});\]
here the remainder after the first \(n - 1\) terms have been separated off is
\[R_n(x) = 2nxe^{-nx^2} \text{ and we have: } \int_{0}^{\beta} R_n(x)dx = (1 - e^{-n\beta^2}),\]
an integral that does \emph{not} become infinitely small as \(n\) increases.

\Sp{Halle} on the Saale, December 1879.

\UnitStart{M16c}{1}{1880c. Functions in Number Theory}{1}
\Source{Mathematische Annalen 16 (1880), pp. 583–588}
\NFolio{M16c}{583}\ChapTitle{On the Theory of Arithmetic Functions.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale.\Fn{Reprinted from the Nachrichten der K. Ges. d. W. zu Göttingen.}}
A note recently published by Mr. R. Lipschitz in the C. R. of the Paris Academy (Dec. 8, 1879) on the theorems
\[\sum_{n} f(n)n^{-s} = (\zeta(s))^2,\tag{1}\]
\[\sum_{n} g(n)n^{-s} = \zeta(s)\zeta(s-1),\tag{2}\]
\[\sum_{n} \varphi(n)n^{-s} = \frac{\zeta(s-1)}{\zeta(s)} \tag{3}\]
(where \(\zeta(s) = \sum_{n} n^{-s}\), \(f(n)\) is the number of divisors of \(n\), \(g(n)\) is their sum, and \(\varphi(n)\) is the number of numbers relatively prime to \(n\) and less than \(n\); and where in the sums the letter \(n\), like the letters \(\nu\), \(\mu\), \(\nu_0\), \(\nu_1\), \(\ldots\), etc., in \emph{what follows}, is to run through all positive integers unless otherwise specified) reminded me of an investigation that I carried out many years ago under the impression made on me by Riemann's paper Ueber die Anzahl der Primzahlen unter einer gegebenen Grösse (Monatsb. d. Berl. Akad., Nov. 1859). In it I developed not only \emph{those} theorems but also \emph{more general} ones and drew \emph{consequences} from them, some of which I would like to present here.

The theorems stated above, and all others of the same kind, rest on Euler's identity, often used by Lejeune Dirichlet:
\[\prod_{p} \sum_{\alpha} \psi(p^\alpha)p^{-\alpha s} = \sum_{n} \psi(n) \cdot n^{-s}, \tag{4}\]
\NFolio{M16c}{584}where the letter \(\alpha\) is to run through the numbers \(0,\penalty300  1,\penalty300  2,\penalty300  3,\penalty300  \ldots\), while in the product the letter \(p\) takes all prime values \(2,\penalty300  3,\penalty300  5,\penalty300  7,\penalty300  11,\penalty300  \ldots\); \(\psi(n)\) denotes \emph{any} function of \(n\) that satisfies the functional equation
\[\psi(m)\psi(n) = \psi(mn)\tag{5}\]
when \(m\) and \(n\) are relatively prime to each other.

In what follows, by \(\eta(n)\) we mean the arithmetic function that, if \(n\) is divisible by \emph{no} square other than \(1\), takes the values \(+1\) or \(-1\) according as the number of primes dividing \(n\) is even or odd; in the other cases \(\eta(n)\) has the value \(0\). We then have
\[\sum_{n} \eta(n)n^{-s} = \frac{1}{\zeta(s)}. \tag{6}\]
Equation (3) can be written in the following form:
\[\sum_{\mu} \mu^{-s} \cdot \sum_{\nu} \varphi(\nu)\nu^{-s} = \sum_{n} n \cdot n^{-s},\]
and comparing the two sides gives the familiar theorem
\[\sum_{\nu} \varphi(\nu) = n, \tag{7}\]
where the sum is to extend over all numbers \(\nu\) satisfying the equation \(\nu\mu = n\), that is, over all divisors \(\nu\) of \(n\).

But if we multiply together the \(\varrho\) equations that follow from (3),
\[\begin{gathered} \sum_{\nu_0} \varphi(\nu_0)\nu_0^{-s} = \frac{\zeta(s-1)}{\zeta(s)}; \quad \sum_{\nu_1} \varphi(\nu_1)\nu_1^{-(s+1)} = \frac{\zeta(s)}{\zeta(s+1)}; \cdots \\ \sum_{\nu_{\varrho-1}} \varphi(\nu_{\varrho-1})\nu_{\varrho-1}^{-(s+\varrho-1)} = \frac{\zeta(s+\varrho-2)}{\zeta(s+\varrho-1)},\end{gathered}\]
and multiply by the equation
\[\sum_{\nu_\varrho} \nu_\varrho^{-(s+\varrho-1)} = \zeta(s+\varrho-1),\]
we get the more general theorem
\[\sum_{\nu_0, \nu_1, \ldots \nu_{\varrho-1}} \nu_0^{\varrho-1} \nu_1^{\varrho-2} \cdots \nu_{\varrho-3}^2 \nu_{\varrho-2}^1 \varphi(\nu_0)\varphi(\nu_1)\cdots\varphi(\nu_{\varrho-1}) = n^\varrho. \tag{8}\]
Here the sum is to extend over all the distinct solutions \(\nu_0, \nu_1, \cdots \nu_{\varrho-1}\) of the equation
\[\nu_0\nu_1\nu_2\cdots\nu_{\varrho-1}\nu_\varrho = n.\]
That this theorem (8) can also be derived by purely number-theoretic means as a \NFolio{M16c}{585}consequence of (7) (though not by exponentiation) follows already from the \emph{familiar} fact that theorem (7) \emph{determines} the function \(\varphi(n)\), since \emph{only} \(\varphi(n)\) satisfies that equation.

If \(f_{\varrho-1}(n)\) is the \emph{number} of those solutions, then \(f_{\varrho-1}(n)\) satisfies the functional equation (5), and if \(p\) is a prime number, we have
\[f_{\varrho-1}(p^\alpha) = \frac{(\alpha+1)(\alpha+2)\cdots(\alpha+\varrho)}{1 \cdot 2 \cdot 3 \cdots \varrho}. \tag{9}\]
Applying (4) gives
\[\sum_{n} f_{\varrho-1}(n)n^{-s} = (\zeta(s))^{\varrho+1}. \tag{10}\]
Closely related to \(f_{\varrho-1}(n)\) is a function \(\Theta_{\varrho-1}(n)\) that is also subject to the functional equation (5) and for which, if \(p\) is a prime number, we have
\[\Theta_{\varrho-1}(p^\alpha) = \frac{(\alpha+1)(\alpha+2)\cdots(\alpha+\varrho) - (\alpha-1)(\alpha-2)\cdots(\alpha-\varrho)}{1 \cdot 2 \cdot 3 \cdots \varrho}. \tag{11}\]
Applying (4) gives
\[\sum_{n} \Theta_{\varrho-1}(n)n^{-s} = \frac{(\zeta(s))^{\varrho+1}}{\zeta(\overline{\varrho+1} \cdot s)}, \tag{12}\]
and we now readily get from (6), (10), and (12) the theorems
\[\sum_{\nu} f_{\varrho-2}(\nu) = f_{\varrho-1}(n); \cdots \{\nu\mu = n\}, \tag{13}\]
\[\sum_{\nu} \Theta_{\varrho-1}(\nu) = f_{\varrho-1}(n); \cdots \{\nu\mu^{\varrho+1} = n\}, \tag{14}\]
\[\sum_{\nu,\mu} \eta(\mu)f_{\varrho-1}(\nu) = \Theta_{\varrho-1}(n); \cdots \{\nu\mu^{\varrho+1} = n\}. \tag{15}\]
Next to each of these formulas we have put in braces \(\{\cdots\}\) the equation to which the letters \(\nu\), \(\mu\) in the sum in question are subject.

In particular, these theorems give the following results:
\[\begin{gathered} \text{we have } \Theta_0(p^\alpha) = 2; \quad \Theta_1(p^\alpha) = 3\alpha; \quad \Theta_2(p^\alpha) = 2(\alpha^2+1); \\ \Theta_3(p^\alpha) = \frac{5}{6}\alpha(\alpha^2+5). \end{gathered}\]
Thus, if, when \(n = p^\alpha q^\beta r^\gamma \cdots\), we mean by \(\varpi(n)\) the number of distinct primes \(p,\penalty300  q,\penalty300  r,\penalty300  \cdots\); by \(\varkappa(n)\) the product \(\alpha\beta\gamma\cdots\); by \(\lambda(n)\) the product \((\alpha^2+1)(\beta^2+1)\cdots\); and by \(\lambda_1(n)\) the product \((\alpha^2+5)(\beta^2+5)\cdots\), with \(\varkappa(1) = 1\) and \(\lambda(1) = \lambda_1(1) = 1\), then we have: \NFolio{M16c}{586}\[f(n) = \sum_{\nu} 2^{\varpi(\nu)} \cdots \{\nu\mu^2 = n\}, \tag{16}\]
\[f_1(n) = \sum_{\nu} 3^{\varpi(\nu)} \varkappa(\nu) \cdots \{\nu\mu^3 = n\}, \tag{17}\]
\[f_2(n) = \sum_{\nu} 2^{\varpi(\nu)} \lambda(\nu) \cdots \{\nu\mu^4 = n\}, \tag{18}\]
\[f_3(n) = \sum_{\nu} \left(\frac{5}{6}\right)^{\varpi(\nu)} \varkappa(\nu)\lambda_1(\nu) \cdots \{\nu\mu^5 = n\}. \tag{19}\]
Comparing formulas (1), (2), (3), and (10) also gives the theorems
\[g(n) = \sum_{\nu,\mu} \varphi(\nu)f(\mu); \cdots \{\nu\mu = n\}, \tag{20}\]
\[nf(n) = \sum_{\nu,\mu} \varphi(\nu)g(\mu); \cdots \{\nu\mu = n\}, \tag{21}\]
\[\sum_{\nu,\mu} f(\nu)g(\mu) = \sum_{\mu,\nu} \mu f_1(\nu); \cdots \{\nu\mu = n\}. \tag{22}\]
Applying formula (4) gives the further theorems
\[\sum_{n} \varkappa(n)n^{-s} = \frac{\zeta(s)\zeta(2s)\zeta(3s)}{\zeta(6s)}, \tag{23}\]
\[\sum_{n} \varrho(n)n^{-s} = \frac{\zeta(2s)}{\zeta(s)}, \tag{24}\]
\[\sum_{n} \sigma(n)n^{-s} = \frac{\zeta(s)\zeta(2s)}{\zeta(3s)}, \tag{25}\]
where, when \(n = p^\alpha q^\beta r^\gamma \cdots\), \(\varrho(n) = (-1)^{\alpha+\beta+\gamma+\cdots}\), and
\[\sigma(n) = \frac{3+(-1)^\alpha}{2} \cdot \frac{3+(-1)^\beta}{2} \cdot \frac{3+(-1)^\gamma}{2} \cdots \varrho(1) = \sigma(1) = 1.\]
To these formulas we could add several more that follow from the same principle and allow us to draw various conclusions; but that would take us too far here.

To put the arithmetic functions that occur here, \(\varphi(n)\), \(f(n)\), \(g(n)\), \(\eta(n)\), etc. \(\cdots\), into \emph{analytic} form, we use a method related to the one Lejeune Dirichlet, Riemann, and Kronecker used in similar cases (cf. Monatsb. d. Berl. Akad., Feb. 1838, Nov. 1859, and Jan. 1878).\Fn{See also Dirichlet, Ueber die Best. d. mittleren Werthe etc., Abh. d. Berl. Ac. 1849; and Dirichlet, Sur l'usage etc., Crelle J., vol. 18, and Recherches etc., Crelle J., vols. 19 and 21.}

Let \(\psi(n)\) be any arithmetic function of the positive \NFolio{M16c}{587}integer \(n\), subject only to the condition that the infinite series
\[\sum_{n} \psi(n)n^{-s} = F(s)\tag{26}\]
converges \emph{absolutely} for those complex values of \(s = u + vi\) for which \(u\) is positive and exceeds a bound that can be specified. Let \(\sigma\) be a positive real value of \(s\), held \emph{constant} in what follows, for which that condition is satisfied, so that the series
\[F(\sigma+s) = \sum_{n} \psi(n)n^{-\sigma} \cdot n^{-s}\tag{27}\]
is sure to converge absolutely for all values of \(s = u + vi\) for which \(u\) is \emph{not} negative.

We take the function \(F(s)\) to be \emph{known} for the values of \(s\) for which series (26) converges, as it is, for example, by theorems (1), (2), (3), and (23) for the choices \(\psi(n) = f(n)\), \(g(n)\), \(\varphi(n)\), \(\varkappa(n)\), and we seek to derive an expression for \(\psi(n)\) from \(F(s)\).

To that end we introduce an auxiliary function \(G(x)\) by the series
\[G(x) = \sum_{n} \psi(n)n^{-\sigma}e^{-nx}, \tag{28}\]
which converges \emph{absolutely} and uniformly for all values of \(x\) whose real part is not negative. As is well known, with \(\Gamma(s)\) denoting the familiar Euler–Legendre function, we have
\[n^{-s}\Gamma(s) = \int_{0}^{\infty} e^{-nx}x^{s-1}dx,\]
and hence
\[F(\sigma+s) \cdot \Gamma(s) = \int_{0}^{\infty} G(x)x^{s-1}dx.\]
If we set \(x = e^y\), \(s = u + vi\) here, where \(u \eqqgtr 0\), we get
\[F(\sigma+s) \cdot \Gamma(s) = \int_{-\infty}^{+\infty} G(e^y)e^{y(u+vi)}dy.\]
Multiply this equation by \(\frac{1}{2\pi}e^{-iv\eta}dv\) and integrate with respect to \(v\) from \(-\infty\) to \(+\infty\). Applying the familiar Fourier formula
\[f(\eta) = \frac{1}{2\pi}\int_{-\infty}^{+\infty} dv\int_{-\infty}^{+\infty} f(y)e^{iv(y-\eta)}dy\]
\NFolio{M16c}{588}to the function \(f(\eta) = G(e^\eta) \cdot e^{\eta u}\), we get
\[\frac{1}{2\pi}\int_{-\infty}^{+\infty} F(\sigma+s)\Gamma(s)e^{-iv\eta}dv = G(e^\eta)e^{\eta u},\]
and if in this equation we replace \(\eta\) by \(y = \log x\), we get
\[G(x) = \frac{1}{2\pi} \cdot \int_{-\infty}^{+\infty} F(\sigma+s)\Gamma(s) \cdot x^{-s}dv. \tag{30}\]
This formula gives the function \(G(x)\) in terms of the function \(F(s)\), which is taken as known, though, \emph{to be sure}, as the derivation shows, at first only for positive \emph{real} values of \(x\); but by the familiar newer methods of analytic continuation we can use it to express the function \(G(x)\) for the other values of \(x\) as well.

Let us therefore take \(G(x)\) as known for purely imaginary values of \(x\) and set \(x = ti\); then (28) gives, in the usual way,
\[\psi(n) = \frac{n^\sigma}{2\pi} \cdot \int_{0}^{2\pi} G(ti)e^{nti}dt. \tag{31}\]
I would like to take up the transformation of these formulas (30) and (31) on a later occasion, when it will become clear how they can serve to determine the asymptotic laws of the arithmetic functions \(\psi(n)\) in question.

\Sp{Halle} on the Saale, January 1880.

\UnitStart{M17}{1}{1880d. Linear Point Manifolds, 2}{1}
\Source{Mathematische Annalen 17 (1880), pp. 355–358}
\NFolio{M17}{355}\ChapTitle{On Infinite Linear Point Manifolds.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale.}
\Head{2.}
\Center{(Continuation of the article in \Go{en-f-M15-1}{vol. XV, p. 1}.)}
To make the following account easier by keeping it brief, let me first lay down a few formal conventions.

Let the identity of two point sets \(P\) and \(Q\) be expressed by the formula \(P \equiv Q\). If two sets \(P\) and \(Q\) have no element in common, we say they are \emph{without connection}. If a set \(P\) is formed by bringing together several sets, \(P_1\), \(P_2\), \(P_3\), \(\cdots\), finite or infinite in number, which are pairwise without connection, we write
\[P \equiv \{P_1, P_2, P_3, \cdots\}.\]

If all the points of a set \(P\) belong to another set \(Q\), we say that \(P\) is \emph{contained} in \(Q\), or that \(P\) is a divisor of \(Q\) and \(Q\) a multiple of \(P\). Given any point sets \(P_1\), \(P_2\), \(P_3\), \(\cdots\), finite or infinite in number, they have both a least common multiple, which we denote by
\[\mathfrak{M}(P_1, P_2, P_3, \cdots)\]
and which is the set that consists of all the distinct points of \(P_1\), \(P_2\), \(P_3\), \(\cdots\) and has no other points as elements, and a greatest common divisor, which we set \(\equiv\)
\[\mathfrak{D}(P_1, P_2, P_3, \cdots)\]
and which is the set of points common to all of \(P_1\), \(P_2\), \(P_3\), \(\cdots\). For example, if \(P'\), \(P''\), \(P'''\), \(\cdots\) are the successive derived sets of a point set \(P\) (see Art. 1, p. 2), we can say that \(P''\) is a divisor of \(P'\), that \(P'''\) is a \NFolio{M17}{356}divisor of both \(P''\) and \(P'\), and in general that \(P^{(\nu)}\) is a divisor of \(P^{(\nu-1)}\), \(P^{(\nu-2)}\), \(\cdots\), \(P'\); on the other hand, \(P'\) is \emph{not in general} a divisor of \(P\); but if \(P\) is itself the first derived set of a set \(Q\), then \(P'\) is a divisor of \(P\).

It is also useful to have a sign for the absence of points; we choose the letter \(O\). So \(P \equiv O\) means that the set \(P\) contains \emph{not a single} point and thus, strictly speaking, does not exist as such. To give an example of this too, a point set of the \emph{first species} and the \(n\)th kind is characterized by
\[P^{(n+1)} \equiv O,\]
while \(P^{(n)}\) is different from \(O\).

Two sets \emph{are} \emph{connected} through their greatest common divisor, and if it is \(\equiv 0\), they are \emph{without connection}.

If two point sets, \(P\) and \(Q\), have equal \emph{cardinality} and so belong to \emph{one} class (Art. 1, pp. 3 and 4), we call them \emph{equivalent} and express this relation by the formula
\[P \sim Q.\]

If we have \(P \sim Q\) and \(Q \sim R\), then we always also have
\[P \sim R.\]

If, further, \(P_1\), \(P_2\), \(P_3\), \(\cdots\) is a sequence of sets that are pairwise without connection, and \(Q_1\), \(Q_2\), \(Q_3\), \(\cdots\) is another sequence for which the same holds, and if we have \(P_1 \sim Q_1\); \(P_2 \sim Q_2\); \(P_3 \sim Q_3\); \(\cdots\), then we also have
\[\{P_1, P_2, P_3, \cdots\} \sim \{Q_1, Q_2, Q_3, \cdots\}.\]

\ShortRule
The point sets of the first species, as we have just seen, can be completely characterized by the concept of the derived set as it has been developed so far. For those of the second species that concept is not enough: here we need an extension of it, which on closer consideration suggests itself almost of its own accord.

Notice that in the sequence of derived sets \(P'\), \(P''\), \(P'''\), \(\cdots\) of a set \(P\), each term is a divisor of the one before it; each new derived set \(P^{(\nu)}\) therefore arises from its predecessor \(P^{(\nu-1)}\) by the \emph{loss} of certain points, \emph{without} any new points being added.

If \(P\) belongs to the second species, then \(P'\) is made up of two essentially different point sets \(Q\) and \(R\), so that
\[P' \equiv \{Q, R\}.\]
\NFolio{M17}{357}The one, \(Q\), consists of those points of \(P'\) that are lost if we go far enough in the sequence \(P'\), \(P''\), \(P'''\), \(\cdots\); the other, \(R\), comprises those points that remain in \emph{all} the terms of the sequence \(P'\), \(P''\), \(P'''\), \(\cdots\), so \(R\) is defined by the formula
\[R \equiv \mathfrak{D}(P', P'', P''', \cdots).\]

But we clearly also have
\[R \equiv \mathfrak{D}(P'', P''', P^{IV}, \cdots),\]
and in general
\[R \equiv \mathfrak{D}(P^{(n_1)}, P^{(n_2)}, P^{(n_3)}, \cdots),\]
where \(n_1\), \(n_2\), \(n_3\), \(\cdots\) is any sequence of positive whole numbers growing to infinity.

Let this point set \(R\), which arises from the set \(P\), now be denoted by the symbol
\[P^{(\infty)}\]
and called the derived set of \(P\) of order \(\infty\).

Let the first derived set of \(P^{(\infty)}\) be denoted by \(P^{(\infty+1)}\), and the \(n\)th derived set of \(P^{(\infty)}\) by \(P^{(\infty+n)}\); but \(P^{(\infty)}\) will also have a derived set of order \(\infty\), in general different from \(O\), which we call \(P^{(2\infty)}\). By continuing to construct concepts in this way, we come to derived sets that, to be consistent, are to be denoted by
\[P^{(n_0\infty+n_1)},\]
where \(n_0\), \(n_1\) are positive whole numbers. But we can go further by forming
\[\mathfrak{D}(P^{(\infty)}, P^{(2\infty)}, P^{(3\infty)}, \cdots)\]
and fixing the symbol \(P^{(\infty^{2})}\) for it.

Repeating the same operation and combining it with those we arrived at before gives the more general concept
\[P^{(n_0\infty^{2}+n_1\infty+n_2)},\]
and by continuing this procedure we come to
\[P^{(n_0\infty^{\nu}+n_1\infty^{\nu-1}+\cdots+n_\nu)},\]
where \(n_0\), \(n_1\), \(\cdots\), \(n_\nu\) are positive whole numbers. We reach further concepts by letting \(\nu\) vary; set
\[P^{(\infty^{\infty})} \equiv \mathfrak{D}(P^{(\infty)}, P^{(\infty^{2})}, P^{(\infty^{3})}, \cdots).\]

By proceeding consistently we reach in succession the further concepts
\[P^{(n\infty^{\infty})}, P^{(\infty^{\infty+1})}, P^{(\infty^{\infty+n})}, P^{(\infty^{n\infty})}, P^{(\infty^{\infty^{n}})}, P^{(\infty^{\infty^{\infty}})} \text{ u. s. w.;};\]
\NFolio{M17}{358}here we see a dialectical generation of concepts\Fn{I arrived at it ten years ago now; I hinted at it indirectly in connection with a distinctive presentation of the concept of number (Math. Ann., vol. V).} that leads ever further and, free from any arbitrariness, remains necessary and consistent in itself.

For point sets of the first species, as follows from their very concept, we have
\[P^{(\infty)} \equiv O.\]
It is remarkable that the converse can also be proved: every point set for which that equation holds is of the first species. Thus that equation \emph{completely characterizes} sets of the first species.

It is easy to construct an example of a point set of the second species for which \(P^{(\infty)}\) consists of a point \(p\). Take point sets of the first species in consecutive intervals that adjoin one another and, as they become infinitely small, converge to \(p\); let their orders grow beyond all bounds as the corresponding intervals approach \(p\). Taken together they form such an example, which at the same time settles the question raised in Art. 1, p. 3, whether a point set of the second species must always have an interval in which it is \emph{everywhere dense}; we see from this example that this is \emph{by no means} required.

Just as easily we can construct point sets of the second species for which \(P^{(\infty+n)}\) or \(P^{(2\infty)}\) or, more generally,
\[P^{(n_0\infty^{\nu}+n_1\infty^{\nu-1}+\cdots+n_\nu)}\]
consists of a prescribed point \(p\).

There is \emph{no} interval in which any of these sets is everywhere dense, and they also belong to the \emph{first} class; in both respects they are like point sets of the first species.

\Right{(To be continued.)}
\Sp{Halle}, May 1880.

\UnitStart{M19}{1}{1882a. Condensation of Singularities}{1}
\Source{Mathematische Annalen 19 (1882), pp. 588–594}
\NFolio{M19}{588}\ChapTitle{On a New and General Principle for the Condensation of Singularities of Functions.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale.}
As is well known, H. Hankel, whose penetrating publications made abundantly clear the loss that science had to mourn in his untimely death, published a paper shortly before he died in the form of a Tübingen University program (for March 6, 1870): “Untersuchungen über die unendlich oft oscillirenden und unstetigen Functionen, ein Beitrag zur Feststellung des Begriffs der Function überhaupt.”

This work contains ingenious discussions of the scope of the general concept of a function, entirely in keeping with where the questions at issue stood at the time and based on close knowledge of the relevant literature, though not quite rigorous in some respects. It also contains the first noteworthy attempts to find differences on which a natural classification of the domains of concepts in question might be based. In any event, this work gave an impetus to that direction of mathematical research, as can be seen from many later investigations by other mathematicians, for example from the admirable work by Mr. Ulisse Dini, “Fondamenti per la teorica delle funzioni di variabili reali.”

It contains individual chapters expressly devoted to examining and delimiting more closely questions that H. Hankel, prompted chiefly by Riemann's investigations in the field of trigonometric series, was the first to take up in a detailed discussion of their own in the paper just named.

The most interesting section of Hankel's work, which Mr. Dini successfully set out to clarify completely, concerns a method that \NFolio{M19}{589}Hankel calls the \emph{“principle of condensation of singularities”}. With it he succeeds in constructing, from functions \(\varphi(x)\) that exhibit some singularity at a given point (\(x = 0\)), such as a discontinuity or the lack of a definite derivative, other functions that exhibit the same kind of singularity not only at infinitely many points, but even on a manifold of points which, as I put it, is \emph{everywhere dense} in every interval (see Mathem. Ann., \Go{en-f-M15-2}{vol. XV, p. 2}). This is the set of all points for which \(x\) is a rational number.

The principle in question consists simply in forming the following function:
\[f(x) = \sum_{\nu=1}^{\infty} c_\nu\varphi\left(\sin(\nu\pi x)\right). \tag{I}\]
The coefficients \(c_\nu\) of the series must be chosen so as to ensure convergence both of this series and of those that arise from it, insofar as the latter are used. —

This method, which Hankel devised, of condensing given singularities at all rational points of the variable \(x\), simple as it seems and valuable as it undoubtedly was, has a number of shortcomings. They already come out in a short review I wrote of Hankel's paper very soon after it appeared. (See Literarisches Centralblatt for 1871, p. 150, February 18.)

\emph{First}, the study of the function \(f(x)\) is made harder by the fact that the singularity transferred to a point \(x = \frac{p}{q}\) appears in infinitely many terms of the series at once, namely in all those in which, when \(p\) and \(q\) are relatively prime, \(\nu\) is a multiple of \(q\); this opens up the possibility that the irregularities cancel one another out, and at best one is left with the work of showing that this does not happen.

\emph{Second}, by putting the sine under the function sign \(\varphi\) we bring in oscillations that needlessly complicate the behavior of the function \(f(x)\) in a way that has nothing to do with the aim in view.

\emph{Third} and finally, Hankel's method lacks \emph{generality} in that the manifold of points to which the singularity of \(\varphi(x)\) is transferred is the set of \emph{rational numbers}, and it is not clear how far the principle could be generalized to other sets of singular points. \NFolio{M19}{590}Now the set of all rational numbers, like other manifolds that are much more extensive and richer in content, such as the set of \emph{all algebraic numbers}, forms what is called a \emph{countable set}, as I found eight years ago (see Borchardt's J., \Go{en-f-C77-258}{vol. 77, p. 258}, \Go{en-f-C84-250}{vol. 84, p. 250}, and also Math. Ann., \Go{en-f-M15-4}{vol. XV, p. 4}). That is, \emph{notwithstanding} and in spite of its being \emph{everywhere dense} in every interval, one can put such a set (in many ways) by a definite, easily defined law into the form of a singly infinite sequence with general term \(\omega_\nu\), where \(\nu\) is a positive whole-number index that can increase without bound, so that each term or element of the set stands at a definite place \(\nu\) in this sequence and, conversely, each term \(\omega_\nu\) of the sequence is an element of the manifold in question. — This observation, as Mr. Weierstrass pointed out to me, leads to a much simpler method of \emph{condensing singularities} than Hankel's, and what seems to be the main thing is that this method is also free of all the circumstances that both restrict and complicate the application of the older one. If, again, \(\varphi(x)\) is a given function with \(x = 0\) as its only singular point, and we have an arbitrary \emph{countable} set of values, which we call \(\omega_1,\penalty300  \omega_2,\penalty300  \cdots,\penalty300  \omega_\nu,\penalty300  \cdots\), for example the set of all \emph{algebraic} numbers, set
\[f(x) = \sum_{\nu=1}^{\infty} c_\nu\varphi(x - \omega_\nu), \tag{II}\]
choosing the coefficients so as to ensure absolute and uniform convergence of the series for \(f(x)\) and, if necessary, of the series derived from it or connected with it as well.

In this way we get functions that have at \emph{all} points \(x = \omega_\mu\) the same kind of singularity as \(\varphi(x)\) has at \(x = 0\); at the remaining points, which differ from the points \(\omega_\mu\), \(f(x)\) will in general behave regularly. Apart from its simpler construction, the advantage of our method over the older one may be traced to the fact that the singularity transferred to the point \(x = \omega_\mu\) is due \emph{exclusively} to the \emph{one} term of the series (II) in which \(\nu = \mu\), while all the other terms, in which \(\nu\) is different from \(\mu\), behave regularly at the point \(x = \omega_\mu\), and even their totality, with a proper choice of the coefficients \(c_\nu\), introduces no extraneous complication.

Since both the function \(\varphi(x)\) and likewise the \emph{countable} \NFolio{M19}{591}set of singular points \(\omega_\mu\) can be chosen \emph{freely} to suit the needs of the case, this seems to open a fairly wide field for constructing and studying singular functions. It may not be unwelcome to those colleagues who are interested in developing the theory of functions along the path that Hankel too took with success.

Leaving a fuller treatment of this subject for another occasion, I would like here only to draw attention to two special cases that I owe to the kindness of my highly esteemed former teacher, Mr. Weierstrass.

The first concerns the choice \(\varphi(x) = \sqrt[3]{x}\), which, with a suitable choice of positive coefficients \(c_\nu\), gives a function \(f(x)\) that is finite and continuous for all finite real values of \(x\), increases and decreases as \(x\) does, and yet has the peculiarity of having an infinitely large derivative at every point \(x = \omega_\mu\). Let me give the second example, minor simplifications aside, in the great mathematician's own words.

Let \(x\) be a real variable and let
\[\varphi(x) = x - \frac{1}{2}x\sin\left(\frac{1}{2}\log(x^2)\right), \tag{1}\]
where the logarithm of \(x^2\) is to be given its real value. Then \(\varphi(x)\) is differentiable for every nonzero value of the quantity \(x\), and the derivative
\[\begin{aligned} \varphi'(x) &= 1 - \frac{1}{2}\sin\left(\frac{1}{2}\log(x^2)\right) - \frac{1}{2}\cos\left(\frac{1}{2}\log(x^2)\right) \\ &= 1 - \frac{1}{\sqrt{2}}\sin\left(\frac{\pi}{4} + \frac{1}{2}\log(x^2)\right)\end{aligned} \tag{2}\]
always lies in the interval marked out by the two bounds \(1 - \frac{1}{\sqrt{2}}\), \(1 + \frac{1}{\sqrt{2}}\). If, then, \(x_1\), \(x_2\) are any two definite values, and we set
\[\varphi(x_2) - \varphi(x_1) = (x_2 - x_1)\varphi(x_1, x_2), \tag{3}\]
it follows first, in the case where \(x_1\), \(x_2\) have the same sign, that the value of \(\varphi(x_1, x_2)\) also lies in the given interval. But since \(\varphi(x)\) is continuous throughout, the same holds if one of the quantities \(x_1\), \(x_2\) is zero. Finally, if these quantities have different signs, we have
\[\begin{gathered} \varphi(x_2) = x_2\varphi(0, x_2), \quad \varphi(x_1) = x_1\varphi(x_1, 0), \\ \varphi(x_2) - \varphi(x_1) = (x_2 - x_1)\left\{\frac{x_2}{x_2 - x_1}\varphi(0, x_2) + \frac{-x_1}{x_2 - x_1}\varphi(x_1, 0);\right\} \end{gathered}\]
\NFolio{M19}{592}and since \(\frac{x_2}{x_2 - x_1}\), \(\frac{-x_1}{x_2 - x_1}\) are positive quantities and their sum is \(1\), \(\varphi(x_1, x_2)\) is a mean of \(\varphi(0, x_2)\) and \(\varphi(x_1, 0)\), and so, by what we have just seen, it lies in the stated interval in this case too. We therefore have in all cases
\[1 - \frac{1}{\sqrt{2}} \leqq \frac{\varphi(x_2) - \varphi(x_1)}{x_2 - x_1} \leqq 1 + \frac{1}{\sqrt{2}}. \tag{4}\]

With this established, let
\[\omega_1, \omega_2, \omega_3, \cdots, \omega_\nu, \cdots\tag{5}\]
be \emph{any countable} manifold of distinct real numerical values, and let
\[c_1, c_2, c_3, \cdots, c_\nu, \cdots\tag{6}\]
be an infinite sequence of \emph{positive} quantities required only to satisfy the conditions that \emph{both} series
\[\sum_{\nu=1}^{\infty} c_\nu \text{ and } \sum_{\nu=1}^{\infty} [\omega_\nu]c_\nu\]
converge. (Note that whatever the sequence (5), the sequence (6) can always be chosen so as to meet both conditions at once. This can be done particularly simply if (5) consists of \emph{all the algebraic} numbers in \emph{the very ordering} that I set out in Borchardt's Journal, \Go{en-f-C77-259}{vol. 77, p. 259}. It is easy to see that under this ordering of all the real algebraic numbers we always have \([\omega_\nu] < \nu\); in this case it is enough, then, to set \(c_\nu = k^\nu\) to meet those two conditions, provided only that \(k > 0\) and \(< 1\).)

Now define a function \(f(x)\) by the equation
\[f(x) = \sum_{\nu=1}^{\infty} c_\nu\varphi(x - \omega_\nu). \tag{7}\]
Then \(f(x)\) is a continuous function that, like \(\varphi(x)\), increases and decreases with the variable \(x\), and whose differentiability can be described as follows:

1. If we give the variable \(x\) a value \(x_0\) that is \emph{not} in the sequence (5), the quotient
\[\frac{f(x_0 + h) - f(x_0)}{h}\]
approaches a definite finite limit as the variable \(h\) becomes infinitely small in any way. This limit is found by taking the derivative of each term in the given series (7) and then setting \(x = x_0\).

\NFolio{M19}{593}To begin with, (2) and the assumption made about the quantities \(c_\nu\) show that the series
\[g(x_0) = \sum_{\nu=1}^{\infty} c_\nu\varphi'(x_0 - \omega_\nu)\tag{8}\]
has a definite finite value. With \(\mu\) denoting an arbitrary positive integer, let
\[\left\{\begin{aligned} S_\mu &= \sum_{\nu=1}^{\mu} c_\nu\varphi'(x_0 - \omega_\nu), \\ S_\mu' &= \sum_{\mu+1}^{\infty} c_\nu\varphi'(x_0 - \omega_\nu), \end{aligned}\right. \tag{9}\]
and further let
\[\left\{\begin{aligned} f_\mu(x) &= \sum_{\nu=1}^{\mu} c_\nu\varphi(x - \omega_\nu), \\ F_\mu(x) = f(x) - f_\mu(x) &= \sum_{\nu=\mu+1}^{\infty} c_\nu\varphi(x - \omega_\nu), \\ C_\mu &= \sum_{\nu=\mu+1}^{\infty} c_\nu. \end{aligned}\right. \tag{10}\]
Then
\[\frac{f(x_0 + h) - f(x_0)}{h} = \frac{f_\mu(x_0 + h) - f_\mu(x_0)}{h} + \frac{F_\mu(x_0 + h) - F_\mu(x_0)}{h},\]
and by the above, for any nonzero value of the quantity \(h\) we have
\[C_\mu\left(1 - \frac{1}{\sqrt{2}}\right) \leqq \frac{F_\mu(x_0 + h) - F_\mu(x_0)}{h} \leqq C_\mu\left(1 + \frac{1}{\sqrt{2}}\right). \tag{11}\]

So we have
\[\frac{f(x_0 + h) - f(x_0)}{h} = g(x_0) + \frac{f_\mu(x_0 + h) - f_\mu(x_0)}{h} - S_\mu - S_\mu' + C_\mu\Theta_\mu, \tag{12}\]
where
\[1 - \frac{1}{\sqrt{2}} \leqq \Theta_\mu \leqq 1 + \frac{1}{\sqrt{2}}.\]

Now let \(\delta\) be a positive quantity taken as small as we please. We can give the number \(\mu\) so large a value that for every value of \(h\) the absolute value of
\[-S_\mu' + C_\mu\Theta_\mu\]
is less than \(\delta\). And since
\[\Lim_{h=0} \frac{f_\mu(x_0 + h) - f_\mu(x_0)}{h} = S_\mu,\]
it follows from (12) that the value of \(\frac{f(x_0 + h) - f(x_0)}{h}\) always lies between \(g(x_0) - 2\delta\) and \(g(x_0) + 2\delta\) as soon as the absolute value of \(h\) \NFolio{M19}{594}is taken below a certain bound; that is, \(\frac{f(x_0 + h) - f(x_0)}{h}\) approaches the definite finite limit \(g(x_0)\) as \(h\) becomes infinitely small; which was to be proved.

2. If, on the other hand, we give the variable \(x\) a value \(\omega_\lambda\) in the sequence (5), the quotient
\[\frac{f(\omega_\lambda + h) - f(\omega_\lambda)}{h}\]
approaches no definite limit but oscillates between two distinct finite limits in such a way that, among the values of \(h\) smaller than any quantity we may choose, there are always some for which the quotient in question takes any value we choose between those limits.

For among the terms of the series (7) there is one that corresponds to the value \(\nu = \lambda\); if we separate it off and set
\[f(x) = c_\lambda\varphi(x - \omega_\lambda) + F(x), \tag{13}\]
we have
\[\begin{aligned} \frac{f(\omega_\lambda + h) - f(\omega_\lambda)}{h} &= c_\lambda\frac{\varphi(h)}{h} + \frac{F(\omega_\lambda + h) - F(\omega_\lambda)}{h} \\ &= c_\lambda\left(1 - \frac{1}{2}\sin\left(\frac{1}{2}\log(h^2)\right)\right) + \frac{F(\omega_\lambda + h) - F(\omega_\lambda)}{h}. \end{aligned} \tag{14}\]

By what was proved under 1, the quotient \(\frac{F(\omega_\lambda + h) - F(\omega_\lambda)}{h}\) approaches a definite finite limit as \(h\) becomes infinitely small; denote this limit by \(G(\omega_\lambda)\). But the function \(1 - \frac{1}{2}\sin\left(\frac{1}{2}\log(h^2)\right)\) can take any value in the interval
\[\frac{1}{2} \cdots \frac{3}{2},\]
however small an upper bound we may set for the absolute value of \(h\).

Thus the value of the quotient \(\frac{f(\omega_\lambda + h) - f(\omega_\lambda)}{h}\) oscillates in the stated way between the limits
\[\frac{1}{2}c_\lambda + G(\omega_\lambda) \text{ and } \frac{3}{2}c_\lambda + G(\omega_\lambda),\]
which can also be expressed as follows:

For infinitely small values of \(h\) the quotient in question can take any value lying between the indicated limits. Thus the function \(f(x)\) has no definite derivative at the values of \(x\) belonging to the sequence \(\omega_1,\penalty300  \omega_2,\penalty300  \cdots,\penalty300  \omega_\lambda,\penalty300  \cdots\), although at a given value of \(x\) the quotient \(\frac{f(x + h) - f(x)}{h}\) remains between two bounds that can be specified, for every value of \(h\).

\Sp{Halle} on the Saale, February 11, 1882.

\UnitStart{M20}{1}{1882b. Linear Point Manifolds, 3}{1}
\Source{Mathematische Annalen 20 (1882), pp. 113–121}
\NFolio{M20}{113}\ChapTitle{On Infinite Linear Point Manifolds.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale.}
\Head{3.}
\Center{(Continuation of the article in \Go{en-f-M17-355}{vol. XVII, p. 355}.)}
In the two preceding articles, 1 and 2, we kept strictly to the subject named in the title and dealt exclusively with \emph{linear} point sets, that is, with manifolds of points given by a law and belonging to an infinite continuous straight line. I deliberately set this limit to the exposition at first because, especially in view of the results I had found in the paper “Ein Beitrag zur Mannichfaltigkeitslehre” (Borchardt's Journal, \Go{en-f-C84-242}{vol. 84, p. 242}), by which plane, spatial, and, in general, \(n\)-fold extended figures were put into a single-valued relation with linear point sets, we could assume from the outset that most of the properties and relations that appear in linear point sets could, with readily apparent modifications, be shown to hold for point sets contained in continuous surfaces, spaces, or \(n\)-dimensional regions. I would now like to bring out this generalization more clearly, since it is of interest not only in itself and for its applications in the theory of functions, but also gives us new points of view from which to understand the domain of linear point sets.

To take one thing first, the concepts we have met so far of \emph{derived sets} of various orders, where the order is not merely determined by a finite whole number but in some circumstances must also be characterized by certain precisely determined symbols of infinity, carry over directly to point sets found in continuous \(n\)-dimensional regions. Here too the concept of a derived set rests on the concept of a \emph{limit point} \NFolio{M20}{114}of a given point set \(P\), defined by the fact that in every \emph{neighborhood} of it, however small, there are points of the set \(P\) other than itself, whether or not such a limit point belongs to the set \(P\). The theorem that every point set consisting of infinitely many points spread through a bounded, continuous, \(n\)-fold extended region has \emph{at least one} limit point appears to have been first stated and proved in this generality by C. Weierstrass, who also put it to the most extensive use in the theory of functions.

The totality of \emph{all} limit points of a set \(P\) forms a new point set \(P'\), in general different from \(P\), which I call the \emph{first derived set} of \(P\). By iterating this formation of a concept in a finite or even an \emph{infinite} sequence, we arrive, by a dialectic that in a certain sense is necessary, at the concepts of derived sets of higher order. One fact that is easy to establish always holds here: every derived set except the first is contained as a part in the preceding ones, including the first derived set \(P'\), while the set \(P\) originally given in general contains quite different points from its derived sets. Likewise, the concept of being \emph{everywhere dense}, which we have so far considered only for linear point sets, carries over directly to sets in higher dimensions. For if \(a\) is a continuous subregion of a continuous \(n\)-dimensional region \(A\), a point set \(P\) in that region is called \emph{everywhere dense in the region \(a\)} if every continuous subregion \(a'\) of \(a\) with the same number of dimensions as \(a\) has points of the set \(P\) in its interior.

The first derived set \(P'\) (and likewise all the following ones) of a point set \(P\) that is everywhere dense in a continuous region \(a\) contains the continuous region \(a\) itself, with all the points of its boundary. Conversely, this property of the point set \(P\) can be taken as the starting point for defining what it is for the set to be everywhere dense in the region \(a\).

The \emph{concept of cardinality}, too, which includes as a special case the concept of the whole number, that foundation of the theory of magnitudes, and which may be seen as the most general intrinsic feature of manifolds, is so far from being confined to linear point sets that it can instead be taken as an attribute of any \emph{well-defined} manifold, whatever the conceptual character of its elements.

I call a manifold (a totality, a set) of elements belonging to any sphere of concepts \emph{well-defined} if, by its definition and by the logical principle of the excluded middle, it must count as \emph{internally determined}, \NFolio{M20}{115}\emph{both} whether any object belonging to that same sphere of concepts belongs to the manifold in question as an element or not, \emph{and} whether two objects belonging to the set are equal or not, despite formal differences in the way they are given.

In general it will not in fact be possible to make these decisions with certainty and precision by the methods or abilities at our disposal. But that is not at all what matters here: it is \emph{only} the \emph{internal determination} that matters. In concrete cases where our purposes require it, this is to be developed into an \emph{actual (external) determination} by improving the means at our disposal.

To illustrate, let me recall the definition of the set of all algebraic numbers. It can undoubtedly be framed in such a way as to give an internal determination of whether an arbitrary given number \(\eta\) belongs to the algebraic numbers or not. Nevertheless, actually making this decision for a given number \(\eta\) often ranks, as is well known, among the \emph{most difficult} problems. For example, it is still an open question of the greatest interest whether the number \(\pi\), which expresses the ratio of a circle's circumference to its diameter, is an algebraic number or, as is highly probable, a transcendental number. For the base \(e\) of the natural logarithms this problem was solved only eight years ago by Ch. Hermite in the admirable paper “Sur la fonction exponentielle, Paris 1874”; there it is shown that the number \(e\) is not a root of any algebraic equation with rational integer coefficients.

If we are dealing with a geometrical manifold whose \emph{elements} can be not only points but also lines, surfaces, or solids, then, if it is \emph{well-defined}, the question of its cardinality immediately arises here too. Its cardinality will either be \emph{equal} to a cardinality found among point sets or be \emph{greater} than all such cardinalities.

As for \emph{point sets} contained in \(n\)-dimensional continuous regions in particular, I have shown rigorously (Borchardt's Journal, \Go{en-f-C84-242}{vol. 84, p. 242}) that their cardinalities agree with those of \emph{linear} point sets. This fact can indeed be taken as a simple consequence of the theorem proved there: an \(n\)-fold extended continuous figure can be put into a one-to-one relation, governed throughout by a law and relatively simple, with a one-dimensional continuous region, and hence with the straight \emph{linear continuum}. Thus the question of the different cardinalities of \emph{point sets} can be investigated, without restricting its generality, in \emph{linear} \NFolio{M20}{116}point sets, as I already emphasized at the end of the paper just cited.

I borrowed the term “\emph{Mächtigkeit}” from J. Steiner,\Fn{See his Vorlesungen über synthetische Geometrie der Kegelschnitte, edited by Schröter; § 2.} who uses it in a very special, though still related, sense, to say that two figures are so related to each other by a \emph{projective} correspondence that to each element of the one there corresponds one and only one element of the other. In the absolute concept of cardinality meant here, we do keep the possibility of a one-to-one relation, but we put no restriction whatever on the law of correspondence, in particular none as to continuity or discontinuity, so that two sets are credited with \emph{equal} cardinality if and only if they can be put into one-to-one correspondence by some law. If the two sets are \emph{well-defined}, we must take it as \emph{internally determined} whether or not they have equal cardinality, but \emph{actually} deciding the question is often among the most laborious tasks in concrete cases. Thus only after many fruitless attempts did I succeed, eight years ago, in showing, with the help of a theorem I proved both in Borchardt's J., \Go{en-f-C77-260}{vol. 77, p. 260}, and in Art. 1 of this paper, that the linear continuum does \emph{not} have the same cardinality as the sequence of natural numbers.

The \emph{theory of manifolds}, as understood here, embraces the domains of arithmetic, the theory of functions, and geometry, if we look only at mathematics and leave the other spheres of concepts aside for the time being; by the concept of cardinality it gathers them into a higher unity. \emph{The discontinuous} and \emph{the continuous} are thus considered from the same point of view and measured by a common measure.

The \emph{least} cardinality that can occur at all among \emph{infinite} sets, that is, sets consisting of infinitely many elements, is the cardinality of the sequence of positive rational whole numbers. I have called manifolds of this class \emph{countably infinite sets}, or more briefly and simply \emph{countable sets}; they are characterized by the fact that they can be presented (in many ways) in the form of a singly infinite sequence given by a law:
\[E_1, E_2, \cdots, E_\nu, \cdots,\]
so that each element of the set stands at a definite \NFolio{M20}{117}place in this sequence and the sequence contains no terms other than elements of the given set.

Every infinite part of a countable set is itself a countably infinite set.

If we have a finite or countably infinite set of sets \((E),\penalty300  (E'),\penalty300  (E''),\penalty300  \cdots\), each of which is itself countable, then the set formed by gathering together all the elements of \((E),\penalty300  (E'),\penalty300  (E''),\penalty300  \cdots\) is also countable.

These two simple, easily proved theorems form the basis for proving countability. From them we soon see, as I have already noted several times, that all sets given in the form of an \(n\)-fold infinite sequence with general term \(E_{\nu_1, \nu_2, \ldots, \nu_n}\) (where \(\nu_1,\penalty300  \nu_2,\penalty300  \cdots,\penalty300  \nu_n\) are to take all positive whole-number values independently of one another) are countable sets, that is, can be presented in the form of \emph{singly} infinite sequences. But sets whose general term has the form
\[E_{\nu_1, \nu_2, \ldots, \nu_\mu},\]
where now \(\mu\) too is to take all positive whole-number values, belong to this class as well. A particularly remarkable case of the latter kind is the totality of all algebraic numbers (see Borchardt's J., \Go{en-f-C77-258}{vol. 77, p. 258}). Arithmetic and algebra thus offer an inexhaustible wealth of examples of countability, but geometry is no less rich in this respect. The following theorem, which admits of some beautiful applications in number theory and the theory of functions, may give an idea of this.

In an \(n\)-dimensional continuous space \(A\) extending to infinity in every direction, let there be defined an infinite number of \(n\)-dimensional continuous\Fn{In every continuous figure, the points of its boundary are considered to belong to it.} subregions \((a)\), separated from one another and meeting at most at their boundaries; \emph{the manifold \((a)\) of such subregions is always countable.}

It deserves to be stressed that here no assumption whatever is made about the distribution of the regions \(a\) or the size of their volumes: they can be arbitrarily small in extent and come infinitely close to any point of \(A\) that does not belong to them. The theorem has no exceptions, provided only that each subregion \(a\) (by hypothesis all the \(a\) are \(n\)-dimensional) has a definite (arbitrarily small) volume and the different \(a\) coincide at most at their boundaries.

The theorem can be proved as follows. Let the infinite \(n\)-dimensional space \(A\) \NFolio{M20}{118}be related, by means of reciprocal radii vectores, to an \(n\)-fold extended figure \(B\) lying within an infinite \(\overline{n+1}\)-dimensional space \(A'\) and defined by the fact that its points are at the constant distance \(1\) from a fixed point of the space \(A'\). (For \(n = 1\) this is a unit circle; for \(n = 2\) a unit sphere.) To each \(n\)-dimensional subregion \(a\) of \(A\) there corresponds an \(n\)-dimensional subregion \(b\) of \(B\) with a definite volume. If we can show that the set \((b)\) is countable, then by the one-to-one correspondence the set \((a)\) is countable too.

Now the set \((b)\) is countable because the number of regions \(b\) whose volumes exceed an arbitrary given number \(\gamma\) is necessarily finite: their sum is less than the number \(2^n\pi\), that is, less than the volume of the figure \(B\) in which all the \(b\) are contained. It follows that the regions \(b\) can be arranged by volume in a singly infinite sequence, so that the smaller follow the larger and eventually become infinitely small in this sequence.

The case \(n = 1\) yields the following theorem, which is essential to the further development of the theory of linear point sets: \emph{every totality of separate intervals \((\alpha\cdots\beta)\) defined on an infinite straight line, which coincide at most at their endpoints, is necessarily a countable totality;} consequently the same is true of the set of endpoints \(\alpha\) and \(\beta\), but not always of the derived set of this last point set.

The case \(n = 2\), which assigns the property of countability to every totality of separate portions of a surface in an infinite plane that meet at most at their boundaries, seems to be of importance in the theory of functions of complex quantities. I note here that this theorem is not hard to extend also to totalities of separate portions of a surface defined in a region that covers the plane \(m\) times, or even countably infinitely many times.

Countable \emph{point sets}, for their part, present a remarkable phenomenon that I would like to describe in what follows. Consider any point set \((M)\) that is \emph{everywhere dense} within an \(n\)-dimensional continuously connected region \(A\) and has the property of countability, so that the points belonging to \((M)\) can be presented in the form of a sequence:
\[M_1, M_2, \cdots, M_\nu, \cdots.\]
As an example take the set of all points of our three-dimensional space whose coordinates in an orthogonal coordinate system \(x, y, z\) all three have \emph{algebraic} numerical values. Imagine removing the countable \NFolio{M20}{119}point set \((M)\) from the region \(A\) and calling the region then left over \(\mathfrak{A}\). We have the remarkable theorem that for \(n \eqqgtr 2\) the region \(\mathfrak{A}\) \emph{does not cease to be continuously connected}; in other words, any two points \(N\) and \(N'\) of the region \(\mathfrak{A}\) can always be joined by a \emph{continuous line} all of whose points belong to the region \(\mathfrak{A}\), so that not a single point of the set \((M)\) lies on it.

It is enough to verify this theorem in the case \(n = 2\). Its proof rests essentially on the theorem proved in Art. 1 that, given any sequence of real quantities specified by a law,
\[\omega_1, \omega_2, \cdots, \omega_\nu, \cdots\]
(among which some may be equal, a possibility that plainly does not alter the substance of the theorem), real quantities \(\eta\) that do \emph{not} occur in that sequence can be found in any arbitrarily given interval \((\alpha\cdots\beta)\), however small.

Let \(A\), then, be any connected continuous piece of the infinite plane. In \(A\) take the everywhere dense countable point set \((M)\), and let \(N\) and \(N'\) be any two points of the region \(A\) not belonging to the set \((M)\). To begin with, without troubling about the points \((M)\), we join them to one another by a continuous line \(l\) running within \(A\). We must now show that the line \(l\) can be replaced by another continuous line \(l'\) that likewise joins the points \(N\) and \(N'\) and likewise runs in the interior of \(A\), but contains not a single point of the set \((M)\). —

In general infinitely many points of the set \((M)\) will lie on \(l\); in any case, the ones on it form a part of \((M)\) and hence likewise a \emph{countable} set.

Consequently, by the arithmetic theorem just mentioned, in every interval of the line \(l\), however small, there are points that do not belong to \((M)\). From among these points of the line \(l\) we select a finite number \(N_1,\penalty300  N_2,\penalty300  \cdots,\penalty300  N_k\) in such a way that the straight segments \(NN_1,\penalty300  N_1N_2,\penalty300  \cdots,\penalty300  N_kN'\) also lie wholly in the interior of \(A\). These segments can now always be replaced by arcs of circles with the same endpoints, which likewise run within \(A\), contain not a single point of the set \((M)\), and together form a continuous line \(l'\) of the kind described above. —

It will be enough to show this for one of the segments; we take the first, \(NN_1\).

The circles passing through the points \(N\) and \(N_1\) form a singly infinite family; their centers lie on a definite straight line \(g\). Let the position of such a center be determined by \NFolio{M20}{120}the signed distance \(u\) from a fixed point \(O\) of the line \(g\). We can certainly then give the quantity \(u\) an interval \((\alpha\cdots\beta)\) in which to vary, so that for each circle corresponding to such a \(u\), one of the two arcs joining \(N\) and \(N_1\) lies wholly in the region \(A\).

The centers of those circles in our family that pass through one or another of the points
\[M_1, M_2, \cdots, M_\nu, \cdots\]
of the set \((M)\) form a countable point set on the straight line \(g\):
\[P_1, P_2, \cdots, P_\nu, \cdots;\]
let the corresponding values of \(u\) be
\[\omega_1, \omega_2, \cdots, \omega_\nu, \cdots.\]
If we now take a number \(\eta\) in the interval \((\alpha\cdots\beta)\) that is not equal to any \(\omega_\nu\) (as is always possible by the theorem cited), then by taking
\[u = \eta\]
we get a circle of the family on whose circumference not a single point of the set \((M)\) lies and which, because \(\alpha < \eta < \beta\), gives us an arc of the required kind joining the points \(N\) and \(N_1\). —

We have thus shown that any two points \(N\) and \(N'\) in the region \(\mathfrak{A}\), which remains after an everywhere dense countable point set \((M)\) is taken away from the region \(A\), can be joined by a continuous line \(l'\) made up of a finite number of arcs of circles, with all its points belonging to the region \(\mathfrak{A}\), that is, with not a single point of the set \((M)\) on it. Incidentally, the same device would also allow us to join the points \(N\) and \(N'\) by a continuous line that follows a \emph{single analytic law} and lies entirely in the region \(\mathfrak{A}\).

These theorems lead to some reflections on the character of the three-dimensional space that is to be taken as the basis of the real world for the purpose of describing and explaining its phenomena in terms of concepts. As is well known, it is assumed to be \emph{continuous throughout}, both because of the forms that occur in it and, in particular, because of the motions that take place in it. According to the simultaneous, independent investigations of Dedekind (see the little book Stetigkeit und irrationale Zahlen by R. Dedekind, Braunschweig 1872) and of the author (Mathem. Annalen, \Go{en-f-M05a-127}{vol. V, pp. 127} and 128), this latter assumption is nothing other than taking every \NFolio{M20}{121}point whose coordinates \(x, y, z\), in a rectangular coordinate system, are given by \emph{any} definite real rational or irrational numbers \emph{actually to belong to space}. In general there is no inner compulsion to do so, and hence we must see in this a free act of our constructive activity in thought. The \emph{hypothesis of the continuity of space} is therefore nothing other than the assumption, arbitrary in itself, of a complete one-to-one correspondence between the three-dimensional \emph{purely arithmetical continuum} \((x, y, z)\) and the space taken as the basis of the world of phenomena.\Fn{I believe I may take it as known here that a general, purely arithmetical theory of magnitudes, that is, one altogether independent of all principles of geometrical intuition, is possible and has already been worked out in its main outlines. Besides the papers by Dedekind and me just cited, which are admittedly very short, I also refer here to Mr. Lipschitz's excellent work Grundlagen der Analysis, Bonn 1877. It seems to me that most of the difficulties of principle found in mathematics arise because the possibility of a purely arithmetical theory of magnitudes and manifolds goes unrecognized. To this, in particular, can be traced the errors of those authors who take the \emph{infinitely small} to be a \emph{magnitude} and not a \emph{mode} in which magnitudes vary. From the standpoint of pure \emph{arithmetical analysis}, \emph{there are no} infinitely small magnitudes, but there are variable magnitudes that \emph{become} infinitely small.} —

But we can just as easily abstract in thought from individual points of space, even when they are everywhere dense, and form the concept of a \emph{discontinuous} three-dimensional space \(\mathfrak{A}\) of the kind characterized above. The question that then arises, whether \emph{continuous motion} can be thought of even in such \emph{discontinuous} spaces \(\mathfrak{A}\), must, after what we have just seen, be answered unconditionally in the \emph{affirmative}, for we have shown that any two points of a figure \(\mathfrak{A}\) can be joined by countlessly many continuous, perfectly regular lines. It thus turns out, remarkably, that from the mere fact of continuous motion we cannot immediately conclude that the concept of three-dimensional space used to explain the phenomena of motion is continuous throughout. It is therefore natural to try to develop a modified mechanics valid for spaces of the kind \(\mathfrak{A}\), so that we may perhaps find, in the consequences of such an investigation and in comparing them with the facts, real grounds for the hypothesis that the concept of space we take as the basis of experience is continuous throughout. —

\Sp{Berlin}, March 31, 1882.

\UnitStart{M21a}{1}{1883a. Linear Point Manifolds, 4}{1}
\Source{Mathematische Annalen 21 (1883), pp. 51–58}
\NFolio{M21a}{51}\ChapTitle{On Infinite Linear Point Manifolds.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale.}
\Center{(Continuation of the article in \Go{en-f-M20-113}{vol. XX, p. 113}.)}
\Head{4.}
Building on the preceding developments, we will now state and prove several new theorems that are both of interest in their own right and useful in the theory of functions. We will use the following notation.

If several point sets \(P_1, P_2, P_3\) are pairwise without connection, and if \(P\) is the set formed by bringing them together, we will replace the formulation used earlier (\Go{en-f-M17-355}{vol. XVII, p. 355}) with the more convenient one:
\[P \equiv P_1 + P_2 + P_3 + \cdots.\]
In keeping with this, if \(Q\) is a set contained in \(P\) and \(R\) is the set left when we remove \(Q\) from \(P\), let us write
\[R \equiv P - Q.\]

A point set \(Q\), which we imagine as lying in an \(n\)-dimensional continuous space, may be such that \emph{no} point belonging to it is also a limit point of it. We call such a set, for which then
\[\mathfrak{D}(Q, Q') \equiv 0,\]
an \emph{isolated} point set. Given \emph{any} point set \(P\) that is \emph{not} isolated, we get an \emph{isolated} set \(Q\) by removing the set \(\mathfrak{D}(P, P')\) from it.

Here, then,
\[Q \equiv P - \mathfrak{D}(P, P'),\]
and consequently
\[P \equiv Q + \mathfrak{D}(P, P').\]

Every point set, then, can be made up of an isolated set \(Q\) and another set \(R\) that is a divisor of the derived set \NFolio{M21a}{52}\(P'\). If we also recall what has been pointed out repeatedly, that each higher derived set of a set \(P\) is contained in the preceding derived set, it follows that
\[P' - P'', P'' - P''', \cdots, P^{(\nu)} - P^{(\nu+1)}, \cdots\]
are all \emph{isolated} sets.

We have, however, the following decompositions, which will be important for what follows:
\[P' \equiv (P' - P'') + (P'' - P''') + \cdots + (P^{(n-1)} - P^{(n)}) + P^{(n)}\]
and
\[P' \equiv (P' - P'') + (P'' - P''') + \cdots + (P^{(\nu-1)} - P^{(\nu)}) + \text{ in infinitum } + P^{(\infty)}.\]

The following theorem now holds for isolated point sets:

\Sp{Theorem} I. \emph{Every isolated point set is countable, and thus belongs to the first class.}

\Sp{Proof}. Let \(Q\) be any \emph{isolated} point set in an \(n\)-dimensional space, let \(q\) be a point of it, and let \(q',\penalty300  q'',\penalty300  q''',\penalty300  \cdots\) be the remaining points of \(Q\).

The distances \(\overline{qq'},\penalty300  \overline{qq''},\penalty300  \overline{qq'''},\penalty300  \cdots\) have a \emph{greatest lower bound}, which we will denote by \(\varrho\).

Similarly, let \(\varrho'\) be the greatest lower bound of the distances \(\overline{q'q},\penalty300  \overline{q'q''},\penalty300  \overline{q'q'''},\penalty300  \cdots\), let \(\varrho''\) be the greatest lower bound of the distances \(\overline{q''q},\penalty300  \overline{q''q'},\penalty300  \overline{q''q'''},\penalty300  \cdots\), and so on.

All these quantities \(\varrho,\penalty300  \varrho',\penalty300  \varrho'',\penalty300  \cdots\) \emph{are different from zero}, because \(Q\) is an \emph{isolated} set.

With \(q\) as center, draw the \((n - 1)\)-dimensional figure whose points are at distance \(\frac{\varrho}{2}\) from \(q\); this figure bounds an \(n\)-dimensional ball, which we will denote by \(K\). In exactly the same way, form a ball \(K'\) with center \(q'\) and radius \(\frac{\varrho'}{2}\), a ball \(K''\) with center \(q''\) and radius \(\frac{\varrho''}{2}\), and so on.

What matters now is that any two of these balls, for example \(K\) and \(K'\), can at most touch and otherwise lie entirely apart.

This is because, as the definition of the quantities \(\varrho\) and \(\varrho'\) shows, both are less than or equal to \(\overline{qq'}\), so the radii \(\frac{\varrho}{2}\), \(\frac{\varrho'}{2}\) of the two spheres \(K\) and \(K'\) are no greater than half the length of the segment \(\overline{qq'}\) joining their centers.

Thus the balls \(K, K', \cdots\) form a totality of \(n\)-dimensional subregions of the given \NFolio{M21a}{53}\(n\)-dimensional space that lie apart from one another. But such a totality, as was proved in \Go{en-f-M20-117}{vol. XX, p. 117}, is always \emph{countable.} Consequently the centers \(q,\penalty300  q',\penalty300  q'',\penalty300  \cdots\) also form a countable set, that is, \(Q\) is countable.

We can now state the following theorems.

\Sp{Theorem} II. \emph{If the derived set \(P'\) of a point set \(P\) is countable, then \(P\) is countable too.}

\Sp{Proof}. Denote the greatest common divisor of \(P\) and \(P'\) by \(R\), so that
\[R \equiv \mathfrak{D}(P, P'),\]
and set
\[P - R \equiv Q.\]

Then \(Q\), as we have already seen, is an \emph{isolated} set, and so is countable by Theorem I.

\(R\) is countable because it is a part of the set \(P'\), which we have assumed to be countable.

But bringing together two countable sets always gives another countable set; hence \(P \equiv Q + R\) is countable.

\Sp{Theorem} III. \emph{Every point set of the first species and the \(n\)th kind is countable.}

\(1\)st \Sp{Proof}. For point sets of the \(0\)th kind the theorem is evident, since such sets are obviously \emph{isolated} point sets. Let us now carry out a complete induction: we assume the theorem holds for point sets of the \(0\)th, \(1\)st, \(2\)nd, \(\cdots\), \((n - 1)\)th kinds and will show, on this assumption, that it also holds for point sets of the \(n\)th kind.

If \(P\) is a point set of the \(n\)th kind, then \(P'\) is of the \((n - 1)\)th kind. So \(P'\) is countable by hypothesis, and consequently \(P\) is countable by Theorem II.

\(2\)nd \Sp{Proof}. If \(P\) is a point set of the \(n\)th kind, then \(P^{(n)}\) is of the \(0\)th kind, and hence is an isolated point set.

Now we have
\[P' \equiv (P' - P'') + (P'' - P''') + \cdots + (P^{(n-1)} - P^{(n)}) + P^{(n)}.\]

Here all the parts on the right-hand side, \((P' - P'')\), \((P'' - P''')\), \(\cdots\), \((P^{(n-1)} - P^{(n)})\), and \(P^{(n)}\), are \emph{isolated} sets, so by Theorem I they are all countable. Consequently the set \(P'\) formed by bringing them together is countable, and hence, by Theorem II, \(P\) is countable too.

\Sp{Theorem} IV. \emph{Every point set \(P\) of the second species for which \(P^{(\infty)}\) is countable is itself countable.}

The proof of this theorem follows from the decomposition
\[P' \equiv (P' - P'') + \cdots + (P^{(\nu-1)} - P^{(\nu)}) + \cdots \text{ in infinitum } + P^{(\infty)}.\]

\NFolio{M21a}{54}Since all the parts on the right-hand side are countable and the \emph{number} of these parts is \emph{countably infinite}, it follows that \(P'\) is countable, and by Theorem II so is \(P\).

If by \(\alpha\) we mean any one of the \emph{symbols of infinity} introduced in \Go{en-f-M17-357}{vol. XVII, p. 357}, we have the more general theorem:

\Sp{Theorem} V. \emph{Every point set \(P\) of the second species for which \(P^{(\alpha)}\) is countable is itself countable.}

We prove this theorem by complete induction, just as in the proofs of Theorems III and IV.

The last theorems can also be stated as follows:

\emph{If \(P\) is a point set that is \Sp{not countable}, then \(P^{(\alpha)}\) is also \Sp{not countable}, whether \(\alpha\) is a finite whole number or one of the symbols of infinity.}~---

In their investigations into certain generalizations of theorems of integral calculus, Messrs. du Bois-Reymond and Harnack use linear point sets that can be enclosed in a finite number of intervals, \emph{so that the sum of the lengths of all the intervals is less than an arbitrarily prescribed quantity.}

For a linear point set to have the property just described, it is obviously necessary that it be everywhere dense in no interval, however small. Yet this last condition does not seem sufficient to give a point set the property in question. We can, however, prove the following theorem.

\Sp{Theorem} VI. \emph{If a linear point set \(P\) contained in an interval \((a, b)\) is such that its derived set \(P'\) is countable, then \(P\) can always be enclosed in a finite number of intervals with an arbitrarily small sum of lengths.}

In the proof that follows we will use the lemmas below. The first states a familiar property of continuous functions; the other two are familiar from our earlier considerations.

\Sp{Lemma} I. A continuous function \(\varphi(x)\) given on an interval \((c, d)\) of the continuous variable \(x\), with \emph{unequal} values \(\varphi(c)\) and \(\varphi(d)\) at the endpoints, takes any value \(y\) between \(\varphi(c)\) and \(\varphi(d)\) at least once.

\Sp{Lemma} II. An infinite collection of intervals on an infinite straight line that lie apart from one another and at most meet at their endpoints is always countable.

\Sp{Lemma} III. Given a countably infinite set of quantities \NFolio{M21a}{55}\[\omega_1, \omega_2, \cdots, \omega_\nu, \cdots,\]
we can find in any prescribed interval a quantity \(\eta\) that does not occur among them.

\Sp{Proof of Theorem} VI. For simplicity, let us assume that the interval \((a, b)\) in which \(P\) lies has \(a = 0\), \(b = 1\), a case to which the general one is easily reduced by a transformation. Thus \(P\) lies in the interval \((0, 1)\), and so obviously do \(P'\) and the set formed by bringing together the points of \(P\) and \(P'\), which we will denote by \(Q\).

We have
\[Q \equiv \mathfrak{M}(P, P').\]

Further, let us denote by \(R\) the point set that remains in the interval \((0, 1)\) when the set \(Q\) is removed from it, so that
\[(0, 1) \equiv Q + R. \tag{1}\]

The assumed countability of the set \(P'\) gives us the following to begin with:

1. By Theorem II, \(P\) is countable too, \emph{so \(Q\) is countable as well.}

2. Neither \(P\) nor, therefore, \(P'\) is everywhere dense in any interval; for if \(P\) were everywhere dense in the interval \((i, k)\), all the points of that interval would belong to \(P'\) and \(P'\) could not be countable, by Lemma III. \emph{Thus \(Q\) is not everywhere dense in any interval either.} Let the coordinate values corresponding to the points of the countable set \(Q\) be
\[u_1, u_2, \cdots, u_\nu, \cdots. \tag{2}\]

If we now consider the set \(R\), we can show that the coordinate values corresponding to its points coincide with all the \emph{interior} values of an infinite sequence of intervals,
\[(c_1, d_1), (c_2, d_2), \cdots, (c_\nu, d_\nu), \cdots, \tag{3}\]
which lie apart from one another and are of course contained in the interval \((0, 1)\). Since only the \emph{interior} values of these intervals belong to points of the set \(R\), it follows at once from relation (1) that the endpoints \(c_\nu\) and \(d_\nu\) of these intervals correspond to points of the set \(Q\), and hence occur in the sequence (2).

Indeed, let \(r\) be a point of \(R\). Points of \(Q\) cannot come infinitely close to \(r\), for otherwise \(r\) would be a limit point of \(P\) and would therefore belong to \(Q\). There must now be a point \(c\) to the left of \(r\) and a point \(d\) to the right of \(r\), such that no point of \(Q\) lies in the interior \NFolio{M21a}{56}of the interval \((c, d)\), while, unless \(c\) and \(d\) are isolated points of \(Q\), points of \(Q\) occur outside this interval arbitrarily close to \(c\) and \(d\). But since every limit point of \(Q\) belongs to \(Q\), in the latter case too \(c\) and \(d\) themselves belong to \(Q\). The infinitely many intervals \((c, d)\) formed in this way obviously all lie apart from one another, so by Lemma II they form a countable set (3), as was to be proved.~---

Since we assume \(c_\nu < d_\nu\), the length of the interval \((c_\nu, d_\nu)\)
\[= d_\nu - c_\nu.\]

Let us call the sum of all these interval lengths \(\sigma\), so that
\[\sum_{\nu=1}^{\infty} (d_\nu - c_\nu) = \sigma. \tag{4}\]

We can see at once that \(\sigma \eqqless 1\), since the intervals all lie apart from one another and are contained in the interval \((0, 1)\). If we could show that \(\sigma = 1\), thus ruling out the possibility that \(\sigma < 1\), then, as a very simple consideration of what the intervals \((c_\nu, d_\nu)\) represent will show, our Theorem VI would be proved.

Our proof therefore aims to show that the assumption \(\sigma < 1\) leads to a contradiction.~---

To that end, for \(0 < x \leqq 1\) let us define a function \(f(x)\) as follows: Add up the lengths of all the intervals \((c_\nu, d_\nu)\) insofar as they fall within the interior of the interval \((0, x)\), and set this sum \(= f(x)\). (If an interval \((c_\nu, d_\nu)\) lies partly outside \((0, x)\), only the part that falls in the interior of \((0, x)\) is to be included in this sum.)

Obviously we have
\[f(1) = \sigma.\]

If we stipulate in addition that \(f(0) = 0\), it follows easily that \(f(x)\) is a \emph{continuous} function of \(x\) for \(0 \leqq x \leqq 1\).

In fact, it follows immediately from the definition of \(f(x)\) that if \(x\) and \(x + h\) are two distinct values in the interval \((0, 1)\), then for positive values of \(h\) we have
\[f(x + h) - f(x) \begin{array}{l} > 0 \\ \leqq h \end{array}.\]

From this we infer the continuity of \(f(x)\).

It is also immediately evident from the definition of \(f(x)\) that \emph{if \(x\) and \(x + h\) are two distinct values in one and the same subinterval \((c_\nu, d_\nu)\), we have}
\[f(x + h) - f(x) = h,\]
\NFolio{M21a}{57}and hence also
\[(x + h) - f(x + h) = x - f(x).\]

If we therefore introduce the function
\[\varphi(x) = x - f(x),\]
then \(\varphi(x)\) is also a \emph{continuous} function of \(x\), which, as \(x\) increases from \(0\) to \(1\), changes from \(0\) to \(1 - \sigma\) without decreasing. \emph{It changes in such a way that within any one of the subintervals \((c_\nu, d_\nu)\) the continuous function \(\varphi(x)\) keeps a constant value.}

It follows that the function \(\varphi(x)\) has the peculiar property that \emph{the sequence of values}
\[\varphi(u_1), \varphi(u_2), \cdots, \varphi(u_\nu), \cdots\tag{5}\]
\emph{exhausts all the values it takes.}

Indeed, \(x\) can be equal to one of the values \(u_\nu\), in which case we have
\[\varphi(x) = \varphi(u_\nu).\]

Or \(x\) is a value in the interior of one of the intervals \((c_\nu, d_\nu)\); in this case, since \(\varphi(x)\) is constant within such an interval, we have
\[\varphi(x) = \varphi(c_\nu) = \varphi(d_\nu).\]

Now, as we saw above, the values \(c_\nu\) and \(d_\nu\) also occur in the sequence (2); we have, say,
\[c_\nu = u_\lambda.\]

Consequently, in this case too, we have
\[\varphi(x) = \varphi(u_\lambda).\]

Thus sequence (5) contains every value that \(\varphi(x)\) can take at all.

The set of values that the continuous function \(\varphi(x)\) can take is thus \emph{countable.}

Now if \(\sigma < 1\), so that \(1 - \sigma\) were different from zero, then by Lemma I the continuous function \(\varphi(x)\) would take every value \(y\) between \(0\) and \(1 - \sigma\) at least once. Consequently the sequence (5), which, as we have just shown, exhausts all the values taken by the function \(\varphi(x)\), would contain all possible numbers in the interval \((0, 1 - \sigma)\), contrary to Lemma III. The only possibility left, then, is \(\sigma = 1\), which was to be proved.

\ShortRule
In closing, I would like to correct the value of a constant given in the preceding number of this paper (\Go{en-f-M20-118}{vol. XX, p. 118}), \NFolio{M21a}{58}although for the purposes there its exact value does not matter. On closer examination we find that the \(n\)-dimensional content of the figure denoted by \(B\)
\[= \frac{2\pi^{\frac{n+1}{2}}}{\Gamma\left(\frac{n+1}{2}\right)},\]
a number that coincides with \(2^n\pi\) only in the cases \(n = 1\) and \(n = 2\), and is otherwise less than \(2^n\pi\).

\Sp{Harzburg}, September 1, 1882.

\UnitStart{M21b}{1}{1883b. Linear Point Manifolds, 5: Foundations}{1}
\Source{Mathematische Annalen 21 (1883), pp. 545–591; at the same time a book of its own, Leipzig 1883, with the title and foreword given here in front}
\NFolio{G83}{0}\ChapTitle{Foundations of a General Theory of Manifolds.}
\Center{A Mathematical and Philosophical Essay in the Theory of the Infinite.}
\Center{By Dr. Georg Cantor, Full Professor at the University of Halle-Wittenberg.}
\Center{Leipzig, published on commission by B. G. Teubner. 1883.}
\NFolio{G83}{1}\Head{\SecMark{M21b-h1118}{Foreword}\Sp{Foreword}.}
The present paper will shortly appear in the Mathematische Annalen as the fifth number of an article entitled “Ueber unendliche, lineare Punktmannichfaltigkeiten,” whose first four numbers are in volumes XV, XVII, XX, and XXI of the same journal. All these papers are connected with two articles I published in volumes LXXVII and LXXXIV of Borchardt’s Journal, in which the main points of view that guide me in the theory of manifolds can already be found in their beginnings. Since the present article takes the subject much further in several respects and is for the most part independent of the earlier articles, I have decided to publish it separately and give it a title better suited to its contents.

As I offer these pages to the public, I do not want to leave it unsaid that I wrote them chiefly for two groups of readers: philosophers who have followed the development of mathematics up to the present, and mathematicians who are familiar with the most important developments in philosophy, old and new.

I know very well that the subject I am treating has at all times met with the most varied opinions and interpretations, and that neither mathematicians nor philosophers have reached full agreement on it. I am therefore very far from believing that I am in a position to have the last word on a matter as difficult, intricate, and far-reaching as that which the infinite presents. But many years of research on this subject have brought me to definite convictions, and as my studies went on these did not waver but only grew firmer, so I felt I had a certain obligation to set them in order and make them known.

May I have succeeded here in finding and expressing the objective truth for which I have striven.

\Sp{Halle}, Christmas 1882.

\Right{\textbf{The Author.}}
\NFolio{M21b}{545}\InnerTitle{On Infinite Linear Point Manifolds.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle.}
\Center{(Continuation of the article in \Go{en-f-M21a-51}{vol. XXI, p. 51}.)}
\Head{\SecMark{M21b-h1129}{5. § 1}5.}
\Head{\SecMark{M21b-s1}{§ 1}§ 1.}
My account of my investigations in the theory of manifolds\EndN{1} has now reached a point where it can be continued only if the concept of the real whole number is extended beyond its former limits, and this extension goes in a direction in which, to my knowledge, no one has yet looked for it.

I find myself so dependent on this extension of the concept of number that but for it I could hardly take even the smallest step forward in set theory without forcing things; let this serve as a justification or, if need be, an excuse for introducing what may seem like strange ideas into my inquiry. For what is at issue is an extension, or continuation, of the sequence of real whole numbers beyond the infinite; however daring this may seem, I can express not only the hope but the firm conviction that in time this extension will have to be regarded as an altogether simple, appropriate and natural one. Nor do I conceal from myself that in undertaking this I am setting myself somewhat at odds with widespread views of the mathematical infinite and with often-held opinions on the nature of numerical magnitude.

As for the mathematical infinite, insofar as it has so far found legitimate use in science and contributed to its progress, it seems to me to appear primarily in the sense of a variable quantity that either grows beyond \NFolio{M21b}{546}all bounds or decreases to arbitrary smallness, but always remains finite. I call this infinite the improper infinite.

Alongside it, however, another, equally legitimate kind of concept of infinity has taken shape in recent and very recent times, both in geometry and, in particular, in the theory of functions. For example, in studying an analytic function of a complex variable it has become necessary and generally customary to imagine, in the plane representing the complex variable, a single point at infinity, that is, an infinitely distant but definite point, and to examine the behavior of the function near this point just as near any other. It turns out that the behavior of the function near the infinitely distant point presents exactly the same phenomena as at any other point at a finite distance, which fully justifies thinking of the infinite in this case as located at a quite definite point.

When the infinite appears in such a definite form, I call it the proper infinite.

To understand what follows, we must keep clearly apart these two forms in which the mathematical infinite has appeared, in both of which it has brought about the greatest advances in geometry, analysis, and mathematical physics.

In the first form, as the improper infinite, it appears as something finite that varies; in the other form, where I call it the proper infinite, it appears as something altogether definite and infinite. The infinite real whole numbers that I intend to define below, and that I was led to a good many years ago without clearly realizing that I had in them concrete numbers of real significance\Fn{Until now I have called them “definitely defined symbols of infinity”; see Math. Ann., \Go{en-f-M17-357}{vol. XVII, p. 357}, \Go{en-f-M20-113}{vol. XX, p. 113}, \Go{en-f-M21a-54}{vol. XXI, p. 54}.}, have nothing at all in common with the first of those two forms, with the improper infinite. On the other hand, they have the same character of determinacy that we find in the infinitely distant point in the theory of analytic functions; they therefore belong to the forms and affections of the proper infinite. --- But while the point at infinity of the complex number plane stands alone in contrast to all the points at a finite distance, we get not just a single infinite \NFolio{M21b}{547}whole number but an infinite sequence of such numbers, clearly distinct from one another and standing in number-theoretic relations governed by laws, both with one another and with the finite whole numbers. These relations are not of the sort that can ultimately be reduced to relations among finite numbers. That does indeed happen often, but only with the different strengths and forms of the improper infinite, for example with functions of a variable \(x\) that become infinitely small or infinitely large, provided they have definite finite numbers giving their order of becoming infinite. Such relations can in fact be understood only as disguised relations of the finite, or at least as directly reducible to them. The laws among the properly infinite whole numbers to be defined, by contrast, are fundamentally different from the relations that hold in the finite, though this does not rule out the possibility of using the determinately infinite numbers to determine the finite real numbers themselves in certain new ways.

The \emph{two principles of generation} with which, as we shall see, the new determinately infinite numbers are defined are such that their combined action can break through every barrier to forming the concept of real whole numbers. Fortunately, however, they are opposed, as we shall see, by a \emph{third} principle, which I call the \emph{principle of inhibition} or \emph{limitation}. It imposes certain bounds in succession on a process of formation that is otherwise quite endless, so that we get natural segments in the absolutely infinite sequence of real whole numbers. I call these segments \emph{number classes}.

The \emph{first} number class (I) is the set of finite whole numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  \nu,\penalty300  \cdots\). It is followed by the \emph{second} number class (II), consisting of certain infinite whole numbers that follow one another in a definite succession. Only once the second number class has been defined do we come to the third, then to the fourth, and so on.

The introduction of the new whole numbers seems to me, first of all, to be of the greatest importance for developing and sharpening the concept of cardinality that I introduced in my papers (Borchardt’s Journal, \Go{en-f-C77-258}{vol. 77, p. 258}; \Go{en-f-C84-242}{vol. 84, p. 242}) and have used many times in the earlier numbers of this article. Under this concept, every well-defined set has a definite cardinality, and two sets are assigned the same cardinality if they can be put into one-to-one correspondence, element for element.

For finite sets the cardinality coincides with the \emph{number} of elements, since such sets, as we know, have the same number of elements in every arrangement.

\NFolio{M21b}{548}Up to now, by contrast, neither in my work nor anywhere else has there been any talk of a precisely defined \emph{enumeral} for the elements of infinite sets, though they too could be assigned a definite \emph{cardinality} entirely independent of their arrangement.

As was easy to justify, the least cardinality of infinite sets had to be assigned to those sets that can be put into one-to-one correspondence with the first number class and therefore have cardinality equal to it. Until now, however, we have lacked an equally simple, natural definition of the higher cardinalities.

The number classes of determinately infinite real whole numbers mentioned above now show themselves to be the natural representatives, all given in one uniform way, of the cardinalities of well-defined sets as these ascend in a succession governed by a law. I show quite definitely that the cardinality of the second number class (II) is not only distinct from that of the first number class but is in fact the next higher cardinality. We can therefore call it the second cardinality or the cardinality of the second class. In the same way the third number class gives us the definition of the third cardinality or the cardinality of the third class, and so on and so on.

\Head{\SecMark{M21b-s2}{§ 2}§ 2.}
Another great gain that I owe to the new numbers is a \emph{new} concept, one that has not appeared before: the concept of the \emph{enumeral} of the elements of a \emph{well-ordered} infinite manifold. This concept is always expressed by one quite definite number in our extended domain of numbers, provided only that the ordering of the elements of the set, which I am about to define more precisely, is fixed. At the same time, the concept of the enumeral finds an immediate representation as an object in our inner intuition. This connection between enumeral and number therefore proves the reality that I insist numbers have, even in cases where they are determinately infinite.

By a \emph{well-ordered} set we mean any well-defined set whose elements are linked by a definitely prescribed succession, according to which there is a \emph{first} element of the set, and not only does a definite other element follow each individual element (if it is not the last in the succession), but to every arbitrary finite or infinite set of elements there belongs a definite element that is the \emph{next} in the succession after them all (unless there is no element at all that follows them \NFolio{M21b}{549}all in the succession). Two “well-ordered” sets are then said to have the same \emph{enumeral} (with respect to the successions prescribed for them) if they can be put into one-to-one correspondence in such a way that, if \(E\) and \(F\) are any two elements of the one set and \(E_1\) and \(F_1\) the corresponding elements of the other, the positions of \(E\) and \(F\) in the succession of the first set always agree with the positions of \(E_1\) and \(F_1\) in the succession of the second set, so that if \(E\) precedes \(F\) in the succession of the first set, then \(E_1\) also precedes \(F_1\) in the succession of the second. If such a correspondence is possible at all, it is always completely determined, as is easy to see. And since there is always one and only one number \(\alpha\) in the extended sequence of numbers such that the numbers \emph{preceding} it (from \(1\) on), in their natural succession, have the same enumeral, we are forced to set the enumeral of the two “well-ordered” sets simply equal to \(\alpha\) if \(\alpha\) is an infinitely large number, and equal to the number immediately preceding \(\alpha\), namely \(\alpha - 1\), if \(\alpha\) is a finite whole number.

The essential difference between finite and infinite sets now shows itself in this: a finite set presents the same enumeral of elements in every succession we can give them, whereas a set consisting of infinitely many elements will in general have different enumerals depending on the succession we give its elements. The \emph{cardinality} of a set is, as we have seen, an attribute independent of its arrangement; but as soon as we are dealing with infinite sets, the \emph{enumeral} of the set turns out to be a factor that in general depends on the given succession of its elements. Still, even for infinite sets there is a certain connection between the \emph{cardinality} of the set and the \emph{enumeral} of its elements as determined for a given succession.

Let us first take a set that has the cardinality of the first class and give its elements \emph{any} definite succession that makes it a “well-ordered” set. Its enumeral is then always a definite number of the \emph{second} number class and can never be determined by a number of any class other than the second. Conversely, every set of the first cardinality can be arranged in a succession such that its enumeral, with respect to that succession, is equal to any prescribed number of the second number class. We can also state these theorems as follows: every set with cardinality of the \emph{first} class is \emph{countable by} numbers of the \emph{second} number class and only \emph{by} such numbers, and indeed \NFolio{M21b}{550}its elements can always be given a succession in which the set is counted off \emph{by} any prescribed number of the second number class, which gives the enumeral of the elements of the set with respect to that succession.

The analogous laws hold for sets of higher cardinalities. Thus every well-defined set with cardinality of the \emph{second} class is countable \emph{by} numbers of the \emph{third} number class and only \emph{by} such numbers, and indeed its elements can always be given a succession in which the set is counted off \emph{by} \emph{any prescribed} number of the \emph{third} number class\Fn{Under the definition now introduced, at once sharper and more general, what I have until now called “countable” in the earlier numbers of this article is nothing other than countability \emph{by} numbers of the first class (finite sets) or \emph{by} numbers of the second class (sets of the first cardinality).}, which determines the enumeral of the elements of the set with respect to that succession.

\Head{\SecMark{M21b-s3}{§ 3}§ 3.}
The concept of a \emph{well-ordered set} proves to be fundamental to the whole theory of manifolds. That it is always possible to bring every \emph{well-defined} set into the \emph{form} of a \emph{well-ordered} set: this is a law of thought that seems to me fundamental, rich in consequences, and especially remarkable for its universal validity, and I will return to it in a later paper. Here I will confine myself to showing how the fundamental operations on whole numbers, whether finite or determinately infinite, follow in the simplest way from the concept of a \emph{well-ordered} set, and how their laws can be inferred from immediate inner intuition with apodictic certainty. To begin with, given two \emph{well-ordered} sets \(M\) and \(M_1\), with enumerals \(\alpha\) and \(\beta\), \(M + M_1\) is again a \emph{well-ordered} set, formed by putting the set \(M\) first, following it with the set \(M_1\), and joining them together. The set \(M + M_1\) therefore also has a definite number as its enumeral with respect to the resulting succession of its elements. This number is called the sum of \(\alpha\) and \(\beta\) and is denoted by \(\alpha + \beta\). We see at once that unless \(\alpha\) and \(\beta\) are both finite, \(\alpha + \beta\) is in general different from \(\beta + \alpha\). Thus the \emph{commutative} law ceases to hold in general as early as addition. It is now so easy to form the concept of the sum of several summands given in a definite succession, which may itself be determinately infinite, \NFolio{M21b}{551}that I need not go into it here. I will therefore say only that the \emph{associative} law proves to hold universally. In particular, we have \(\alpha + (\beta + \gamma) = (\alpha + \beta) + \gamma\).

If we take a succession, determined by a number \(\beta\), of sets all alike and ordered alike, each with \(\alpha\) as the enumeral of its elements, we get a new \emph{well-ordered} set whose enumeral defines the product \(\beta\alpha\), where \(\beta\) is the multiplier and \(\alpha\) the multiplicand. Here too we find that \(\beta\alpha\) is in general different from \(\alpha\beta\), so the commutative law also fails to hold in general for the multiplication of numbers. The associative law, on the other hand, proves to hold universally for multiplication as well, so that \(\alpha(\beta\gamma) = (\alpha\beta)\gamma\).

Certain of the new numbers stand out from the rest in being prime, but we must characterize this property somewhat more precisely here. By a prime we mean a number \(\alpha\) for which the decomposition \(\alpha = \beta\gamma\), where \(\beta\) is the multiplier, is possible only if \(\beta = 1\) or \(\beta = \alpha\). The multiplicand, on the other hand, will in general have some latitude even when \(\alpha\) is prime, and that cannot be changed, given the nature of things. Nevertheless, I will show in a later paper that a number can always be factored into primes in an essentially unique way, and that even the order of the factors is determined (except where finite primes occur next to one another in the product). In the process, two kinds of determinately infinite primes emerge, the first closer to the finite primes, while the primes of the second kind have quite a different character.

With the aid of these new findings, I will now also be able to give, before long, a rigorous proof of the theorem on the so-called infinite linear manifolds stated at the end of the paper “Ein Beitrag zur Mannichfaltigkeitslehre” (Borchardt’s Journal, \Go{en-f-C84-257}{vol. 84, p. 257}).

In the last number (4) of this article (\Go{en-f-M21a-54}{vol. XXI, p. 54}), I derived a theorem for point sets \(P\) contained in an \(n\)-dimensional continuous region, which, using the new terminology defined above, can be stated as follows: “If \(P\) is a point set whose derived set \(P^{(\alpha)}\) vanishes identically, where \(\alpha\) is an arbitrary whole number of the \emph{first} or \emph{second} number class, then the first derived set \(P^{(1)}\), and hence \(P\) itself as well, is a point set of cardinality of the \emph{first} class.” It seems to me most remarkable that this theorem admits the following converse: “If \(P\) \NFolio{M21b}{552}is a point set whose first derived set \(P^{(1)}\) has cardinality of the \emph{first} class, then there are whole numbers \(\alpha\) of the \emph{first} or \emph{second} number class for which \(P^{(\alpha)}\) vanishes identically, and among the numbers \(\alpha\) for which this happens there is a least one.”

At the kind request of my much esteemed friend Professor Mittag-Leffler in Stockholm, I will soon publish the proof of this theorem in the first volume of the new mathematical journal he edits. Following this, Mr. Mittag-Leffler will publish a paper in which he will show how this theorem makes it possible to generalize considerably his own and Professor Weierstrass’s investigations into the existence of single-valued analytic functions with given singular points.

\Head{\SecMark{M21b-s4}{§ 4}§ 4.}
The extended sequence of whole numbers can readily be completed to form a continuous set of numbers, if the need arises, by adding to each whole number \(\alpha\) all real numbers \(x\) that are greater than zero and less than one.

This may now raise the question: since we have in this way achieved a definite extension of the domain of real numbers into the infinitely large, might we not be just as successful in defining definite infinitely small numbers or, what might come to the same thing, finite numbers that do not coincide with the rational and irrational numbers (which occur as limits of sequences of rational numbers), but instead fit into supposed intermediate places among the real numbers, just as the irrational numbers fit into the chain of rational numbers or the transcendental numbers into the fabric of the algebraic numbers?

The question of making such interpolations, on which some authors have spent a great deal of effort, can, in my opinion and as I will show, be answered clearly and distinctly only with the aid of our new numbers and in particular on the basis of the general concept of the enumeral of well-ordered sets. The earlier attempts, it seems to me, have in part rested on a mistaken confusion of the improper infinite with the proper infinite, and in part been carried out on thoroughly uncertain, shifting ground.

The improper infinite has often been called the “bad” infinite by more recent philosophers, wrongly in my opinion, since it has proved to be a very good, highly useful instrument in mathematics and the natural sciences. To my knowledge, \NFolio{M21b}{553}infinitely small quantities have so far been developed to useful effect only in the form of the improper infinite, and as such they admit all the differences, modifications, and relations that are used and find expression in infinitesimal analysis as well as in the theory of functions, to give a foundation to the wealth of analytic truths in those fields. By contrast, all attempts to force this infinitely small into something properly infinitely small ought at last to be given up as pointless. If there are any properly infinitely small quantities at all, that is, if they can be defined, then they certainly have no direct connection with ordinary quantities that \emph{become} infinitely small.

In contrast to the attempts just mentioned concerning the infinitely small, and to this confusion of the two forms in which the infinite appears, there is a widely held view of the nature and significance of numerical magnitudes, according to which no numbers are taken to exist in reality except the finite real whole numbers of our number class (I).

At most, a certain reality is conceded to the rational numbers that come directly from them. As for the irrationals, however, they are supposed to have a merely formal significance in pure mathematics: they serve, so to speak, only as tokens for calculation, to fix the properties of groups of whole numbers and to describe them in a simple, uniform way. According to this view, the actual material of analysis consists exclusively of finite real whole numbers, and all truths already found or still awaiting discovery in arithmetic and analysis are to be understood as relations of the finite whole numbers to one another. Infinitesimal analysis, and with it the theory of functions, is held to be legitimate only insofar as its theorems can demonstrably be interpreted as laws holding among finite whole numbers. Although I cannot agree with this conception of pure mathematics, it unquestionably has certain merits that I would like to point out here; after all, its importance is borne out by the fact that some of the most distinguished mathematicians of our time are among its advocates.

If, as is assumed here, only the finite whole numbers are real, and all the rest are nothing but forms of relation, we can require that proofs of the theorems of analysis be examined for their “number-theoretic content” and that every gap that appears in them be filled according to the principles of arithmetic. Whether such gaps can be filled is held to be the true touchstone of the genuineness and complete rigor of the proofs. \NFolio{M21b}{554}There is no denying that this approach can improve the proofs of many theorems and bring about other improvements in method in various parts of analysis; following the principles that flow from that view is also seen as a safeguard against every kind of absurdity or error.

This sets down a definite, if rather sober and obvious, principle, which is recommended to everyone as a guide. It is meant to confine the flight of mathematical delight in speculation and invention to its true bounds, where it runs no risk of falling into the abyss of the “transcendent,” down where, as we are told to inspire fear and salutary terror, “everything is possible.” Be that as it may, who knows whether it was not expediency alone that led the originators of the view to recommend it to rising talents, so easily put in danger by presumption and excess, as an effective safeguard against all errors, even though no fruitful principle is to be found in it? For I cannot suppose that they themselves started from these principles in discovering new truths, because, however much I find to recommend these maxims, strictly speaking I must hold them to be mistaken. We owe no real advances to them, and if things had really gone strictly by them, science would have been held back, or at any rate confined within the narrowest bounds. Fortunately, things are not really so bad, and neither the advocacy nor the observance of those rules, useful under certain circumstances and assumptions, has ever been taken quite so literally. It is also striking that, as far as I have been able to find out, no one has yet undertaken to formulate them more fully and better than I have tried to do here.

If we look back in history, we find that similar views have often been held and already appear in Aristotle. As is well known, the medieval \Sp{Scholastics} all upheld the “infinitum actu non datur,”\Qm{33}\Qt{33}{“the actual infinite does not exist”} taken from Aristotle, as an unshakable proposition. But if we look at the reasons Aristotle\EndN{2} puts forward against the real existence of the infinite (see, for example, his “Metaphysics,” book XI, chap. 10), they can for the most part be traced to an assumption involving a \emph{petitio principii\Qm{34}\Qt{34}{“begging the question”}}, namely the assumption that there are only finite numbers, which he inferred from the fact that he knew only of counting finite sets. But I believe I have proved above, and later in this paper \NFolio{M21b}{555}it will become still clearer, that just as definite a count can be made of infinite sets as of finite ones, provided the sets are given a definite law that makes them \emph{well-ordered} sets. That a set cannot be counted without such a law governing the succession of its elements --- that lies in the nature of the concept of \emph{counting}. Even with finite sets we can count only in a definite succession of the elements counted, but here it turns out to be a special property of finite sets that the result of the count --- the \emph{enumeral} --- is independent of the particular arrangement. With infinite sets, by contrast, as we have seen, there is in general no such independence: the enumeral of an infinite set is instead an infinite whole number \emph{determined in part} by the law of counting. Here, and here alone, lies the essential difference between the finite and the infinite, rooted in nature itself and therefore never to be done away with. But because of this difference one can never deny the existence of the infinite while upholding that of the finite. Give up the one and you must do away with the other too; where, then, would that road take us?

Another argument Aristotle uses against the reality of the infinite is the claim that the finite would be canceled and destroyed by the infinite if the latter existed, because the finite number is supposedly annihilated by an infinite number. The truth, as will become clear in what follows, is that a finite number can \emph{perfectly well} be added to an infinite one, when the latter is thought of as definite and completed, and united with it without canceling the finite number (it is, rather, the infinite number that is modified by the addition of a finite number to it). Only the reverse process, the addition of an infinite number to a finite one when the latter is put first, cancels the finite number without modifying the infinite one. --- This is how things really stand with the finite and the infinite, and Aristotle missed it altogether. It should give rise to new ideas not only in analysis but in other sciences, in particular in the natural sciences.

The idea of considering the infinitely large not merely in the form of something that grows without bound and in the closely related form of the convergent infinite series first introduced in the seventeenth century, but also of fixing it mathematically by numbers in the \NFolio{M21b}{556}definite form of the completed infinite, is one to which I have been logically compelled in the course of many years of scientific effort and many attempts, almost against my will, since it runs counter to traditions that have become dear to me. And so I do not believe that any reasons can be brought against it that I would not know how to meet.

\Head{\SecMark{M21b-s5}{§ 5}§ 5.}
When I spoke just now of traditions, I meant them not merely in the narrower sense of what I had experienced myself; I trace them back to the founders of modern philosophy and natural science. To help judge the question at issue here, I give just a few of the most important sources. Compare:

Locke, Essay o. h. u., book II, chaps. XVI and XVII.

Descartes, letters and explanations relating to his Meditations; also Principia I, 26.

Spinoza, letter XXIX; cogitata metaph., parts I and II.

Leibniz, Erdmann edition, pp. 138, 244, 436, 744; Pertz edition, II, 1, p. 209; III, 4, p. 218; III, 5, pp. 307, 322, 389; III, 7, p. 273\Fn{Note also: Hobbes, de corpore, chap. VII, 11. Berkeley, Treatise on the princ. of hum. Knowledge, CXXVIII--CXXXI.}.

Stronger reasons against introducing infinite whole numbers than those found together here could hardly be devised even today; so let the reader examine them and compare them with mine in favor. I will leave to another occasion a full and detailed discussion of these passages, and especially of Spinoza’s extraordinarily important and substantial letter to L. Meyer, and will confine myself here to the following.

However different the teachings of these writers, in the passages cited their judgments about the finite and the infinite agree in substance on two points: finiteness belongs to the concept of a number, and on the other hand the true infinite or Absolute, which is in God, admits no determination whatsoever. On the latter point I agree entirely, as indeed I must, for the proposition “omnis determinatio est negatio”\Qm{35}\Qt{35}{“every determination is a negation”} is quite beyond question for me. In the former, by contrast, as I said above when discussing Aristotle’s reasons against the “infinitum actu,”\Qm{36}\Qt{36}{“the actual infinite”} I see a petitio principii that explains some contradictions found in all these authors, and especially in Spinoza and Leibniz. The assumption that besides the Absolute, which no determination \NFolio{M21b}{557}can reach, and the finite, there can be no modifications that, though not finite, can still be determined by numbers and so are what I call the proper infinite --- this assumption I find justified by nothing, and in my opinion it even contradicts certain propositions put forward by the latter two philosophers. What I maintain, and what I believe I have proved in this work as well as in my earlier attempts, is that after the finite there is a \emph{Transfinitum} (which could also be called a \emph{Suprafinitum}), that is, an unbounded scale of definite modes that are by nature not finite but infinite, yet can, just like the finite, be determined by definite, well-defined numbers distinguishable from one another. It is my conviction, then, that the finite magnitudes do not exhaust the domain of definable magnitudes, and that the limits of our knowledge can be extended accordingly without any need to do violence to our nature. In place of the Aristotelian and Scholastic proposition discussed in \Go{en-M21b-s4}{§ 4}, I therefore put the following:

Omnia seu finita seu infinita\Qm{37}\Qt{37}{“All things, whether finite or infinite, are \emph{definite} and, with the exception of God, can be determined by the intellect.”} \emph{definita} sunt et excepto Deo ab intellectu determinari possunt.\EndN{3}

One hears the finiteness of the human understanding so often cited as a reason why only finite numbers are thinkable; but in that claim I see the same circular argument again. For what is tacitly meant by the “finiteness of the understanding” is that its capacity to form numbers is limited to finite numbers. But if it turns out that the understanding can also define and distinguish from one another numbers that are infinite in a definite sense, that is, \emph{suprafinite} numbers, then either the words “finite understanding” must be given a wider meaning, in which case that conclusion can no longer be drawn from them, or the predicate “infinite” must in certain respects be conceded to the human understanding too, which in my opinion is the only right course. The words “finite understanding,” which one hears so often, do not, I believe, apply in any way. Limited as human nature really is, there is still very much of the infinite about it, and indeed I think that if it were not itself infinite in many respects, there would be no accounting for that firm confidence and certainty of the being of the Absolute in which we all know ourselves to be at one. In particular, I hold that the human understanding has an unlimited capacity to form, stage by stage, classes of whole numbers that stand in a definite relation to the infinite modes and whose \emph{cardinalities} are of increasing strength.

\NFolio{M21b}{558}The systems of the two thinkers last named differ outwardly but are inwardly closely akin. I believe that the path I have taken can bring us closer to a solution of their main difficulties, and can already resolve and clear up some of them satisfactorily. These are difficulties that helped give rise to the later critical philosophy, which for all its merits does not seem to me an adequate substitute for the arrested development of the doctrines of Spinoza and Leibniz. For alongside or in place of the mechanical explanation of nature, which within its own sphere has all the resources and advantages of mathematical analysis at its disposal, but whose one-sidedness and inadequacy Kant exposed so tellingly, there has so far not appeared even the beginning of an \emph{organic} explanation of nature that is equipped with the same mathematical rigor and reaches beyond the mechanical one. The way to it, I believe, can be opened only by taking up again and carrying further the work and endeavors of those two thinkers.

A particularly difficult point in Spinoza’s system is the relation of the finite modes to the infinite modes; what remains unexplained is how and under what circumstances the finite can maintain its independence in the face of the infinite, or the infinite in the face of the still more strongly infinite. In its simple symbolism, the example already touched on in \Go{en-M21b-s4}{§ 4} seems to me to point to the path by which we might come closer to solving this question. If \(\omega\) is the first number of the second number class, then \(1 + \omega = \omega\), whereas \(\omega + 1 = (\omega + 1)\), where \((\omega + 1)\) is a number quite distinct from \(\omega\). So everything depends, as we see clearly here, on the \emph{position} of the finite in relation to the infinite: if it steps in front, it is absorbed into the infinite and vanishes there; but if it \emph{is modest} and takes its place \emph{behind} the infinite, it is preserved, and joins with it into an infinite that is new, because modified.

\Head{\SecMark{M21b-s6}{§ 6}§ 6.}
If there should be difficulties in conceiving of \emph{infinitely large, completed} whole numbers, comparable with one another and with the finite numbers, and linked with one another and with the finite numbers by fixed laws, those difficulties will have to do with the observation that the new numbers, though they share the character of the earlier ones in many respects, in many more respects have a nature entirely their own. This often even means that different characteristic marks are found together in one and the same \NFolio{M21b}{559}number, which in the finite numbers never occur together but are disparate. Indeed, one of the passages quoted in the preceding section already offers the argument that an infinite whole number, if it existed, would have to be both an even and an odd number, and that since these two characteristic marks cannot occur together, no such number exists.

The tacit assumption here is plainly that characteristic marks that are disjoint in the familiar numbers must stand in the same relation to one another in the new ones as well, and from this the impossibility of infinite numbers is inferred. Who can fail to see the paralogism here? Does not every generalization or extension of concepts involve giving up particular features, and is it not indeed unthinkable without doing so? Was it not only recently that we conceived the idea, so important for the development of analysis and leading to the greatest advances, of introducing complex magnitudes without seeing any obstacle in the fact that they can be called neither positive nor negative? And it is only a similar step that I venture to take here. It may even be much easier for people generally to follow me than it was to go from the real numbers to the complex ones; for although the new whole numbers are distinguished from the familiar ones by a more intense, substantial definiteness, as enumerals they nevertheless share entirely in the same kind of reality. The introduction of complex magnitudes, by contrast, met with difficulties until, after much effort, their geometric representation by points or line segments in a plane had been found.

To return briefly to that argument about being even and odd, let us look again at the number \(\omega\) and use it to show how characteristic marks that are incompatible in the finite numbers come together here without the least contradiction. The general definitions for addition and multiplication are given in \Go{en-M21b-s3}{§ 3}, and I stressed that the commutative law does not hold in general for these operations; I see in this an essential difference between infinite and finite numbers. Note also that in a product \(\beta\alpha\) I take \(\beta\) to be the multiplier and \(\alpha\) the multiplicand. The following two forms for \(\omega\) then follow at once: \(\omega = \omega \cdot 2\) and \(\omega = 1 + \omega \cdot 2\). Accordingly, \(\omega\) can be taken as both an even and an odd number. From another standpoint, however, namely if \(2\) is taken as the multiplier, one could also say that \(\omega\) is neither even nor odd, because, as one can easily prove, \(\omega\) can be represented neither \NFolio{M21b}{560}in the form \(2 \cdot \alpha\) nor in the form \(2 \cdot \alpha + 1\). So the number \(\omega\) does indeed have a nature quite its own compared with the familiar numbers, since all these characteristic marks and properties are united in it. Much more peculiar still are the other numbers of the second number class, as I will show later.

\Head{\SecMark{M21b-s7}{§ 7}§ 7.}
Although in \Go{en-M21b-s5}{§ 5} I quoted many passages from Leibniz’s works in which he speaks against infinite numbers, saying there, among other things, “Il n'y a point de nombre infini ni de ligne ou autre quantité infinie, si on les prend pour des Touts véritables.”\Qm{38}\Qt{38}{“There is no infinite number, nor any infinite line or other infinite quantity, if we take them for true wholes.”} “L'infini véritable n'est pas une modification, c'est l'absolu; au contraire, dès qu'on modifie on se borne ou forme un fini”\Qm{39}\Qt{39}{“The true infinite is not a modification, it is the Absolute; on the contrary, as soon as one modifies, one limits oneself or forms something finite.”} (in this last passage I agree with his first assertion, but not with his second), I am nevertheless in the happy position of being able to point to statements by the same thinker in which, in a way contradicting himself, he speaks out in the most unequivocal terms for the proper infinite (as distinct from the Absolute). Thus he says in Erdm. p. 118:

“Je suis tellement pour l'infini actuel, qu'au lieu d'admettre que la nature l'abhorre, comme l'on dit vulgairement, je tiens qu'elle l'affecte partout, pour mieux marquer les perfections de son Auteur. Ainsi je crois qu'il n'y a aucune partie de la matière qui ne soit, je ne dis pas divisible, mais actuellement divisée; et par conséquent la moindre particelle doit être considérée comme un monde plein d'une infinité de créatures différentes.”\Qm{40}\Qt{40}{“I am so much in favor of the actual infinite that, instead of admitting that nature abhors it, as people commonly say, I maintain that nature favors it everywhere, the better to show the perfections of its Author. Thus I believe that there is no part of matter that is not, I do not say divisible, but actually divided; and consequently the smallest particle must be considered a world full of an infinity of different creatures.”}

Yet the proper infinite, as we encounter it, for example, in well-defined point sets or in bodies made up of point atoms (I do not mean here the chemical and physical, Democritean atoms, for I cannot take them to exist either in concept or in reality, however much of use can be accomplished with this fiction up to a certain point), has found its most resolute defender in a philosopher and mathematician of our century of the greatest acuity, Bernhard Bolzano. He developed his views on the subject especially in the beautiful and substantial work “Paradoxien des Unendlichen, Leipzig 1851,” whose purpose is to show that the contradictions sought in the infinite by skeptics and Peripatetics \emph{of all ages} simply do not exist, provided one takes the trouble, admittedly not always an easy one, to take in the concepts of infinity in all seriousness and in their true content. In this \NFolio{M21b}{561}work, then, one also finds an account, sound in many respects, of the improper infinite in mathematics as it appears in the form of differentials of the first and higher orders, or in the sums of infinite series, or in other limit processes. This infinite (called the syncategorematic infinite by some Scholastics) is a mere auxiliary and relational concept of our thought, which by definition includes variability and of which, therefore, “datur”\Qm{41}\Qt{41}{“is given”} can never be said in the proper sense.

It is very striking that there is no essential difference of opinion about this kind of infinite even among the philosophers of our own day, if I may leave aside the fact that certain modern schools of so-called positivists or realists\EndN{4} or materialists think they see the \emph{highest concept} in this \emph{syncategorematic} infinite, of which they themselves must admit that it has no being in the proper sense.

Yet already in Leibniz we find the essentially correct account in many places; for it is to this improper infinite, for example, that the following passage in Erdmann p. 436 refers:

“Ego philosophice loquendo non magis statuo magnitudines infinite parvas quam infinite magnas, seu non magis infinitesimas quam infinituplas. Utrasque enim per modum loquendi compendiosum pro mentis fictionibus habeo, ad calculum aptis, quales etiam sunt radices imaginariae in Algebra. Interim demonstravi, magnum has expressiones usum habere ad compendium cogitandi adeoque ad inventionem; et in errorem ducere non posse, cum pro infinite parvo substituere sufficiat tam parvum quam quis volet, ut error sit minor dato, unde consequitur errorem dari non posse.”\Qm{42}\Qt{42}{“Speaking philosophically, I posit infinitely small magnitudes no more than infinitely large ones, or infinitesimals no more than infinite multiples. For I regard both, by way of a shorthand in speech, as fictions of the mind suited to calculation, just as imaginary roots in algebra are. I have shown, however, that these expressions are of great use in shortening thought and thus in making discoveries, and that they cannot lead to error, since for the infinitely small it is enough to substitute something as small as one wishes, so that the error is less than any given amount, from which it follows that there can be no error.”}

Bolzano is perhaps the only one who does properly infinite numbers some measure of justice; at least he speaks of them often. Yet it is precisely in the way he deals with them, without being able to give a proper definition of them, that I disagree with him entirely, and I consider, for example, §§ 29--33 of that book untenable and wrong. What the author lacks for a genuine grasp of determinately infinite numbers is both the general \emph{concept of cardinality} and the precise \emph{concept of the enumeral}. Both do appear in germ here and there in his work, in the form of special cases, but it seems to me that he does not work his way through to full clarity and definiteness, and this explains many inconsistencies and even some errors in this valuable work.

I am convinced \NFolio{M21b}{562}that without the two concepts I have mentioned we can go no further in the theory of manifolds, and the same is true, I believe, of fields that fall under the theory of manifolds or are most closely connected with it, such as the modern theory of functions on the one hand and logic and the theory of knowledge on the other. If I understand the infinite as I have here and in my earlier attempts, then it is a real pleasure, to which I give myself over with gratitude, to see how the whole concept of number, which in the finite has only the \emph{enumeral} behind it, in a way \emph{splits}, when we ascend to the infinite, into two concepts: that of \emph{cardinality}, which is independent of the ordering given to a set, and that of the \emph{enumeral}, which is necessarily tied to an ordering of the set by a law, an ordering that makes it a \emph{well-ordered set}. And when I come back down from the infinite to the finite, I see just as clearly and beautifully how the two concepts become one again and \emph{flow together} into the concept of the finite whole number.

\Head{\SecMark{M21b-s8}{§. 8}§. 8.}
We can speak of the reality or existence of whole numbers, finite as well as infinite, in two senses; strictly speaking, however, these are the same two respects in which the reality of any concepts and ideas can be considered in general. First, we may take whole numbers to be real insofar as, on the basis of definitions, they occupy a quite definite place in our understanding, are distinguished as clearly as possible from all the other parts of our thought, stand in definite relations to them, and thus modify the substance of our mind in a definite way. Let me call this kind of reality of our numbers their \emph{intrasubjective} or \emph{immanent reality}.\EndN{5} But reality can also be ascribed to numbers insofar as they must be taken as an expression or an image of processes and relations in the external world that stands over against the intellect, and further insofar as the various number classes (I), (II), (III), and so on represent cardinalities that actually occur in physical and mental nature. This second kind of reality I call the \emph{transsubjective} or, again, the \emph{transient reality} of whole numbers.

Given the thoroughly realistic but at the same time no less idealistic basis of my reflections, I have no doubt that these two kinds of reality are always found together, in the sense that a concept that can be called \NFolio{M21b}{563}existent in the first respect always has a transient reality as well, in certain respects, indeed in infinitely many\EndN{6}. To establish that reality, admittedly, is usually among the most laborious and difficult tasks of metaphysics and must often be left to a time when the natural development of one of the other sciences reveals the transient significance of the concept in question.

The connection between the two realities has its real ground in the \emph{unity} of the \emph{universe to which we ourselves belong}. --- The purpose of pointing to this connection here is to draw from it a consequence for mathematics that seems very important to me: in developing its stock of ideas, mathematics has to take account \emph{solely} and \emph{exclusively} of the \emph{immanent} reality of its concepts and is therefore under \emph{no} obligation at all to test them for their \emph{transient} reality as well. Because of this special position, which sets it apart from all other sciences and explains why it is a comparatively easy and unencumbered pursuit, it especially deserves the name \emph{free mathematics}, a designation I would prefer, if the choice were mine, to the now customary “pure” mathematics.

Mathematics is completely free in its development, subject only to the self-evident requirement that its concepts be both free of contradiction in themselves and in fixed relations, ordered by definitions, to the concepts formed before them, already in place and well tested.\EndN{7} In particular, when it introduces new numbers, its only obligation is to give definitions that lend them such definiteness and, as the case may be, such a relation to the older numbers that in given cases they can be definitely distinguished from one another. As soon as a number meets all these conditions, it can and must be considered existent and real in mathematics. Here I see the reason suggested in \Go{en-M21b-s4}{§ 4} why rational, irrational, and complex numbers must be taken to exist just as fully as finite positive whole numbers.

I do not believe there is any need to fear a danger to science in these principles, as many do. On the one hand, the stated conditions under which alone the freedom to form numbers can be exercised leave extremely little room for arbitrariness; on the other hand, every mathematical concept carries its own necessary corrective. If it is unfruitful or ill-suited to its purpose, it shows this very soon by proving unusable and is then, \NFolio{M21b}{564}for lack of success, dropped. Any needless restriction on the drive for mathematical inquiry, by contrast, seems to me to bring a much greater danger, all the greater because it can find no justification whatever in the nature of the science; for the \emph{essence} of \emph{mathematics} lies precisely in its \emph{freedom}.

Even if the reasons I have given had not shown me that this is the nature of mathematics, the whole development of the science itself, as we see it in our century, would have to lead me to exactly the same views.

Had Gauss, Cauchy, Abel, Jacobi, Dirichlet, Weierstrass, Hermite, and Riemann been obliged to submit their new ideas at every turn to metaphysical scrutiny, we would surely not have the magnificent edifice of the modern theory of functions to enjoy. Though designed and built in complete freedom and without transient aims, it already reveals, as was only to be expected, its transient significance in applications to mechanics, astronomy, and mathematical physics. We would not see the great advance in the theory of differential equations brought about by Fuchs, Poincaré, and many others if these outstanding talents had been held back and hemmed in by extraneous influences; and if Kummer had not taken the liberty, with such far-reaching consequences, of introducing so-called “ideal” numbers into number theory, we would not be in a position today to admire the work of Kronecker and Dedekind in algebra and arithmetic, so important and so excellent.

So however justified mathematics is in moving entirely free of all metaphysical fetters, I cannot, on the other hand, grant the same right to “applied” mathematics, for example to analytical mechanics and mathematical physics. In my opinion, these disciplines are \emph{metaphysical} in their foundations as well as in their aims; if they try to free themselves from this, as a famous physicist has recently proposed, they degenerate into a “description of nature” that must lack both the fresh breath of free mathematical thought and the power to \emph{explain} and \emph{fathom} natural phenomena.

\Head{\SecMark{M21b-s9}{§ 9}§ 9.}
Given the great importance of the so-called real numbers, rational and irrational, in the theory of manifolds, I would not want to leave the most important things about their definitions unsaid here. I will not go further into the introduction of the rational numbers, \NFolio{M21b}{565}since there are already many strictly arithmetical accounts of it; among those more familiar to me I single out the ones by H. Grassmann (Lehrbuch der Arithmetik, Berlin 1861) and J. H. T. Müller (Lehrbuch der allgemeinen Arithmetik, Halle 1855). I would, however, like to discuss briefly and more closely the three main forms known to me, and probably the only ones in essentials, for introducing the real numbers in general on a strictly arithmetical basis. The \emph{first} is the method that Professor Weierstrass has used for many years in his lectures on analytic functions, and some indications of it can be found in Mr. E. Kossak’s program paper (Die Elemente der Arithmetik, Berlin 1872). \emph{Second}, Mr. R. Dedekind has published a distinctive form of definition in his work Stetigkeit und irrationale Zahlen, Braunschweig 1872. And \emph{third}, in 1871 (Math. Annalen \Go{en-f-M05a-123}{vol. V, p. 123}), I gave a form of definition that outwardly bears a certain resemblance to Weierstrass’s, so that Mr. H. Weber (Zeitschrift für Mathematik und Physik, 27th year, historical and literary section, p. 163) could mistake it for his. But in my opinion this \emph{third} form of definition, later developed also by Mr. Lipschitz (Grundlagen der Analysis, Bonn 1877), is the simplest and most natural of all, and it has the advantage of fitting most directly into the analytic calculus.

The definition of an irrational real number always calls for a well-defined infinite set of rational numbers that has the first cardinality. This is what all the forms of definition have in common. They differ in the generating factor that links the set to the number it defines, and in the conditions the set must satisfy if it is to serve as the basis for defining the number in question.

In the \emph{first} form of definition, we start with a set of positive rational numbers \(a_\nu\), to be denoted by \((a_\nu)\), which satisfies the condition that however many and whichever of the \(a_\nu\) are added in finite number, their sum always stays below a bound that can be specified. Now if we have two such aggregates \((a_\nu)\) and \((a_\nu')\), it is shown rigorously that they can present three cases. Either each fraction \(\frac{1}{n}\) of the unit is always contained equally often in the two aggregates, provided we add their elements in a sufficiently large finite number that can still be increased; or \(\frac{1}{n}\), from a certain \(n\) on, is always contained more often in the first aggregate than in the second; or, third, \(\frac{1}{n}\), from a certain \(n\) on, is always \NFolio{M21b}{566}contained more often in the second than in the first. Accordingly, if \(b\) and \(b'\) are the numbers to be defined by the two aggregates \((a_\nu)\) and \((a_\nu')\), we set \(b = b'\) in the first case, \(b > b'\) in the second, and \(b < b'\) in the third. If we unite the two aggregates into a new one \((a_\nu + a_\nu')\), this gives the basis for defining \(b + b'\); if instead we form from the two aggregates \((a_\nu)\) and \((a_\nu')\) the new aggregate \((a_\nu \cdot a_\mu')\), whose elements are the products of every \(a_\nu\) with every \(a_\mu'\), we take this new aggregate as the basis for defining the product \(bb'\).

We see that here the generating factor linking the set to the number it is to define lies in forming sums. What must be stressed as \emph{essential}, however, is that we only ever add a finite number of rational elements, and do \emph{not} simply start by setting the number \(b\) to be defined equal to the sum \(\Sigma a_\nu\) of the infinite series \((a_\nu)\). That would be a \emph{logical error}, for on the contrary the sum \(\Sigma a_\nu\) is defined only by setting it equal to the finished number \(b\), which must already have been defined. I believe that this logical error, first avoided by Mr. Weierstrass, was made almost universally in earlier times and went unnoticed because it is one of those rare cases in which a real error cannot do much damage in calculation. --- Nevertheless, I am convinced that all the difficulties that have been found in the concept of the irrational are bound up with this error; once it is avoided, the irrational number takes hold in our minds with the same definiteness, distinctness, and clarity as the rational number.

Mr. Dedekind’s form of definition starts with the totality of all rational numbers, divided, however, into two groups in such a way that, when the numbers of the first group are denoted by \(\mathfrak{A}_\nu\) and those of the second by \(\mathfrak{B}_\mu\), we always have \(\mathfrak{A}_\nu < \mathfrak{B}_\mu\). Mr. Dedekind calls such a division of the set of rational numbers a cut of that set, denotes it by \((\mathfrak{A}_\nu \mid \mathfrak{B}_\mu)\), and assigns a number \(b\) to it. If we compare two such cuts \((\mathfrak{A}_\nu \mid \mathfrak{B}_\mu)\) and \((\mathfrak{A}_\nu' \mid \mathfrak{B}_\mu')\), there are, just as in the \emph{first} form of definition, \emph{three} possibilities in all. Accordingly, we set the numbers \(b\) and \(b'\) represented by the two cuts equal to one another, or we set \(b > b'\) or \(b < b'\). Apart from certain easily handled exceptions that arise when the numbers to be defined are rational, the first case occurs only when the two cuts are completely identical. Here we see the undeniable and decided advantage of this form of definition over the other two: \NFolio{M21b}{567}a single cut corresponds to each number \(b\). But this is offset by the great drawback that in analysis numbers \emph{never} present themselves in the form of “cuts,” and it takes great ingenuity and a great deal of trouble to put them into that form in the first place.

Here too the definitions of the sum \(b + b'\) and the product \(bb'\) now follow from new cuts formed from the two given ones.

The drawback of the \emph{first} and \emph{third} forms of definition is that the same numbers, that is, equal numbers, present themselves infinitely often, so that we do not at once get a survey with a unique entry for each of the real numbers. This drawback can be removed with the greatest ease by specializing the sets \((a_\nu)\) on which the definitions are based, using any of the familiar systems that give a unique representation, such as the decimal system or the simple continued fraction expansion.

I come now to the \emph{third} form of definition of the real numbers. Here too we start with an infinite set \((a_\nu)\) of rational numbers of the first cardinality, but we require a different property of it than in Weierstrass’s form of definition. I require that, once an arbitrarily small rational number \(\varepsilon\) is chosen, a finite number of terms can be removed from the set so that the difference between any two of the remaining terms is smaller in absolute magnitude than \(\varepsilon\). I call every such set \((a_\nu)\), which can also be characterized by the requirement
\[\Lim_{\nu=\infty} (a_{\nu+\mu} - a_\nu) = 0 \quad (\text{for arbitrary } \mu),\]
a \emph{fundamental sequence}, and I assign it a number \(b\) to be defined by it. It is even convenient to use the symbol \((a_\nu)\) itself for this number, as Mr. Heine proposed after coming to agree with me on these questions following many discussions in person. (See Borchardt’s Journal, vol. 74, p. 172.) Such a \emph{fundamental sequence} presents three cases, as can be rigorously deduced from the concept. Either its terms \(a_\nu\) for sufficiently large values of \(\nu\) are smaller in absolute value than any number given in advance; or from a certain \(\nu\) on they are greater than a definite positive rational number \(\varrho\) that can be specified; or from a certain \(\nu\) on they are smaller than a definite negative rational quantity \(-\varrho\) that can be specified. In the first case I say that \(b\) is equal to zero; in the second, that \(b\) is greater than zero, or positive; in the third, that \(b\) is less than zero, or negative.

Now come the elementary operations. If \((a_\nu)\) and \((a_\nu')\) are two \NFolio{M21b}{568}\emph{fundamental sequences} that determine the numbers \(b\) and \(b'\), then \((a_\nu \pm a'_\nu)\) and \((a_\nu \cdot a_\nu')\) turn out to be \emph{fundamental sequences} too. They therefore determine three new numbers, which I use as definitions of the sum and difference \(b \pm b'\) and the product \(b \cdot b'\).

If, in addition, \(b\) is different from zero, as defined above, one proves that \(\left(\frac{a'_\nu}{a_\nu}\right)\) is also a \emph{fundamental sequence}, whose corresponding number gives the definition of the quotient \(\frac{b'}{b}\).

The elementary operations between a number \(b\) given by a fundamental sequence \((a_\nu)\) and a directly given rational number \(a\) are covered by the operations just defined if we take \(a_\nu' = a\), \(b' = a\).

Only now do we come to the definitions of what it means for two numbers \(b\) and \(b'\) to be equal or for one to be greater or less than the other (with \(b'\) possibly \(= a\)). We say that \(b = b'\) or \(b > b'\) or \(b < b'\), according as \(b - b'\) is equal to zero, greater than zero, or less than zero.

After all these preparations the first \emph{rigorously provable} proposition that emerges is this: if \(b\) is the number determined by a fundamental sequence \((a_\nu)\), then \(b - a_\nu\), as \(\nu\) increases, becomes smaller in absolute value than any conceivable rational number, or, what amounts to the same thing,
\[\Lim_{\nu=\infty} a_\nu = b.\]
Pay close attention to this cardinal point, whose significance is easy to miss. In the \emph{third} form of definition, the number \(b\) is not defined as the limit of the terms \(a_\nu\) of a fundamental sequence \((a_\nu)\); that would be a logical error like the one pointed out in discussing the \emph{first} form of definition, because it would presume the existence of the limit \(\Lim_{\nu=\infty} a_\nu\). It is the other way around: our preceding definitions have endowed the concept \(b\) with such properties and relations to the rational numbers that the conclusion follows with logical certainty: \(\Lim_{\nu=\infty} a_\nu\) exists and is equal to \(b\). Forgive me for going into such detail. My reason is that I have noticed how most people pass over this inconspicuous little point and then easily get caught up in doubts and contradictions about the irrational, which they would be spared altogether if they paid attention to the circumstances I have stressed here. For then they would see clearly that the irrational number, by virtue of the \emph{nature given to it by the definitions}, has as definite a reality in \NFolio{M21b}{569}our minds as the rational number, even as the rational integer, and that we need not first \emph{get} it through a limit process. On the contrary, it is by \emph{having it} that we become convinced in general of the feasibility and evident validity of limit processes\EndN{8}; for it is now easy to extend the proposition just stated to the following one: if \((b_\nu)\) is any set of rational or irrational numbers such that \(\Lim_{\nu=\infty} (b_{\nu+\mu} - b_\nu) = 0\) (whatever \(\mu\) may be), then there is a number \(b\) determined by a fundamental sequence \((a_\nu)\) such that
\[\Lim_{\nu=\infty} b_\nu = b.\]

So the \emph{same} numbers \(b\) that are defined on the basis of fundamental sequences \((a_\nu)\) (I call these fundamental sequences of the \emph{first} order) in such a way that they prove to be limits of the \(a_\nu\) can also be represented in many different ways as limits of sequences \((b_\nu)\), where each of the \(b_\nu\) is defined by a fundamental sequence of the first order \((a_\mu^{(\nu)})\) (with \(\nu\) fixed).

I therefore call such a set \((b_\nu)\), when it has the property that \(\Lim_{\nu=\infty} (b_{\nu+\mu} - b_\nu) = 0\) (for arbitrary \(\mu\)), a fundamental sequence of the \emph{second} order.

In the same way we can form fundamental sequences of the \emph{third}, \emph{fourth}, \(\cdots\) \(n\)th order, but also fundamental sequences of the \(\alpha\)th order, where \(\alpha\) is any number of the second number class.

All these fundamental sequences do exactly the same thing in determining a real number \(b\) as fundamental sequences of the \emph{first} order; the only difference lies in the more complicated, more extensive form in which the number is given. Nevertheless, if one is going to adopt the standpoint of the third form of definition at all, it seems to me highly appropriate to pin down this difference in the way I have indicated, as I have already done in a similar way in the place cited (Math. Ann. \Go{en-f-M05a-123}{vol. V, p. 123}). I therefore now use the expression: the numerical magnitude \(b\) is given by a fundamental sequence of the \(n\)th or \(\alpha\)th order. If we decide to speak this way, we gain an extraordinarily fluent and at the same time intelligible language for describing, in the simplest and most telling way, the wealth of the many-shaped and often so intricate fabrics of analysis. This brings a gain in clarity and transparency that in my opinion should not be underestimated. I am answering here the misgiving Mr. Dedekind expressed about these distinctions in the preface to his work “Stetigkeit und irrationale Zahlen.” I had not the remotest intention of introducing, by means of fundamental sequences \NFolio{M21b}{570}of the second order, the third order, and so on, \emph{new} numbers that could not already be determined by fundamental sequences of the first order. I had in view only the conceptually different form in which they are given; this is clear from particular passages in my paper itself.

I would like to draw attention here to a remarkable circumstance: these orders of fundamental sequences, which I distinguish by numbers of the first and second number classes, completely exhaust all conceivable forms with the usual character of a sequence, whether already found in analysis or not yet found, in the sense that there are no fundamental sequences at all whose order might be denoted by, say, a number of the third number class, as I will prove rigorously on another occasion.

I will now try briefly to explain the usefulness of the \emph{third} form of definition.

To indicate that a number \(b\) is given by a fundamental sequence \((e_\nu)\) of any order \(n\) or \(\alpha\), I use the formulas
\[b \sim (e_\nu) \text{ or } (e_\nu) \sim b.\]

If, for example, we have a convergent series with general term \(c_\nu\), the necessary and sufficient condition for convergence is, as we know, that \(\lim_{\nu=\infty} (c_{\nu+1} + \cdots + c_{\nu+\mu}) = 0\) (where \(\mu\) is arbitrary).

We therefore define the sum of the series by the formula
\[\sum_{n=0}^{\infty} c_n \sim \left( \sum_{n=0}^{\nu} c_n \right).\]
If, for example, all the \(c_n\) are defined by fundamental sequences of the \(k\)th order, the same is true of \(\sum_{n=0}^{\nu} c_n\), and here we are presented with the sum \(\sum_{n=0}^{\infty} c_n\) as defined by a fundamental sequence of the \((k+1)\)th order.

If, for example, we want to describe the conceptual content of the proposition \(\sin \left( \frac{\pi}{2} \right) = 1\), we might take \(\frac{\pi}{2}\) and its powers to be given by the formulas
\[\frac{\pi}{2} \sim (a_\nu), \quad \left( \frac{\pi}{2} \right)^{2m+1} \sim (a_\nu^{2m+1}),\]
\NFolio{M21b}{571}where for brevity we have set
\[2 \sum_{n=0}^{\nu} \frac{(-1)^n}{2n+1} = a_\nu.\]
We then also have
\[\sin \left( \frac{\pi}{2} \right) \sim \left( \sum_{m=0}^{\mu} (-1)^m \frac{\left( \frac{\pi}{2} \right)^{2m+1}}{(2m+1)!} \right),\]
that is, \(\sin \left( \frac{\pi}{2} \right)\) is defined on the basis of a fundamental sequence of the second order. The proposition thus expresses the equality of the rational number \(1\) and the number \(\sin \left( \frac{\pi}{2} \right)\) given by a fundamental sequence of the second order.

In much the same way the conceptual content of more complicated formulas, such as those from the theory of theta functions, can be described precisely and relatively simply. --- By contrast, it usually involves the greatest complications to reduce infinite series to ones that consist entirely of rational terms, especially terms always of the same sign, and that converge unconditionally. These complications are entirely avoided here with the \emph{third} form of definition, as opposed to the \emph{first}, and plainly can be avoided so long as we are concerned not with finding numerical approximations to the sums of series by means of rational numbers, but solely with giving absolutely sharp definitions of those sums. The \emph{first} form of definition does not, indeed, seem to me so easy to use when it comes to defining precisely the sums of series that do not converge unconditionally, in which the arrangement of their positive as well as their negative terms is definitely prescribed. But even with unconditionally convergent series, though the sum is independent of the arrangement, we can actually form it only once we fix an arrangement. So even in such cases we are tempted to prefer the \emph{third} form of definition to the first. Finally, it seems to me to count in favor of the \emph{third} form of definition that it can be generalized to \emph{suprafinite} numbers, while extending the \emph{first} form in this way is quite \emph{impossible}. The difference is simply that for suprafinite numbers the commutative law fails in general even for addition, while the first form of definition is \emph{inseparably bound up} with this law: it stands or falls with it. Yet for all kinds of numbers for which the commutative law of addition holds, the \emph{first} form of definition, apart from the points noted, proves altogether excellent.

\NFolio{M21b}{572}\Head{\SecMark{M21b-s10}{§ 10}§ 10.}
The concept of the “continuum” has not only played a significant role throughout the development of the sciences, but has also always provoked the greatest differences of opinion and even fierce disputes. This may be because no precise and complete definition of the concept had been handed down to the parties in disagreement, so that the idea underlying it took on, as it presented itself to them, a different content for each. Or it may be, and this seems to me most likely, that even the Greeks who may have first conceived the idea of the continuum did not think it through with the clarity and completeness that would have been needed to rule out the possibility of different interpretations by their successors. So we see Leucippus, Democritus, and Aristotle treat the continuum as a Compositum\Qm{43}\Qt{43}{“composite”} that consists ex partibus sine fine divisibilibus\Qm{44}\Qt{44}{“of parts divisible without end”}, while Epicurus and Lucretius put it together out of their atoms, as finite things. This later gave rise to a great dispute among the philosophers, some of whom followed Aristotle, others Epicurus. Still others, to stay out of the dispute, held with Thomas Aquinas,\EndN{9} that the continuum consists neither of infinitely many parts nor of a finite number of parts, but of \emph{no parts at all}; this last opinion seems to me to contain less an explanation of the matter than the tacit confession that people have not got to the bottom of it and prefer to keep genteelly out of its way. Here we see the \emph{medieval Scholastic origin} of a view we still find held today, according to which the continuum is a concept that cannot be broken down, or else, as others put it, a pure a priori intuition hardly open to determination through concepts. Every arithmetical \emph{attempt to determine} this \emph{mystery} is seen as an illicit intrusion and rejected with due force. Timid souls come away with the impression that the “continuum” is not so much a \emph{mathematical-logical concept} as a \emph{religious dogma}.

I have no wish whatever to conjure up these disputes again, and in any case, within these narrow limits, I would not have room to discuss them more closely. I feel obliged only to develop the concept of the continuum here, in the sober logical sense in which I must understand it and in which I need it in the theory of manifolds, as briefly as possible and with an eye only to \emph{mathematical} set theory. This treatment has not been easy \NFolio{M21b}{573}for me, because not one of the mathematicians whose authority I like to invoke has studied the continuum closely in the sense in which I need it here.

True, starting from one or more continuous real or complex magnitudes (or, as I think I should say more accurately, continuous sets of magnitudes), mathematicians have thoroughly developed, in the widest variety of directions, the concept of a continuum depending on them in a single-valued or many-valued way, that is, the concept of a continuous function. And so there arose the theory of so-called \emph{analytic} functions and also of the more general functions, with their most remarkable phenomena (such as nondifferentiability and the like). But mathematical authors have merely taken the \emph{independent} continuum itself for granted in that simplest form in which it appears, without examining it more closely.

First, I must explain that in my opinion it is out of place to bring in the \emph{concept of time} or the \emph{intuition of time} in discussing the much more fundamental and general concept of the continuum. As I see it, \emph{time} is an idea that, if it is to be explained clearly, presupposes the concept of continuity, which is independent of it. Even with the help of that concept, time cannot be taken objectively as a substance or subjectively as a necessary a priori form of intuition. It is nothing but an \emph{auxiliary and relational concept} by which we establish the relation between different motions that occur in nature and that we perceive. There is no such thing anywhere in nature as \emph{objective} or \emph{absolute time}, and so \emph{time} cannot be taken as a measure of \emph{motion} either. One could much sooner take motion as a measure of \emph{time}, were it not that \emph{time} itself, even in the modest role of a \emph{subjectively necessary a priori} form of intuition, has been unable to make fruitful and uncontested headway, though since Kant it would not have lacked the time.

I am equally convinced that the so-called \emph{form of intuition} of \emph{space} is of no use at all in shedding light on the \emph{continuum}. For it is only with the help of a continuum already complete as a concept that \emph{space}, too, and the figures conceived in it acquire the content that makes them fit subjects not just for aesthetic contemplation, philosophical acumen, or inexact comparisons, but for sober, exact mathematical investigations.

So there is nothing left for me but to use the concepts of real numbers \NFolio{M21b}{574}defined in \Go{en-M21b-s9}{§ 9} to try to give a purely arithmetical concept of a point continuum as general as possible. I take as my basis here, as of course I must, the \(n\)-dimensional flat \emph{arithmetical} space \(G_n\), that is, the totality of all systems of values
\[(x_1 | x_2 | \cdots | x_n),\]
in which each \(x\) can take, independently of the others, \emph{all real} numerical values from \(-\infty\) to \(+\infty\). I call each particular system of values of this kind an \emph{arithmetical} point of \(G_n\). The distance between two such points is defined by the expression
\[+\sqrt{(x_1' - x_1)^2 + (x_2' - x_2)^2 + \cdots + (x_n' - x_n)^2},\]
and by an \emph{arithmetical} point set \(P\) contained in \(G_n\) we understand any totality of points of the space \(G_n\) given by a law. The investigation thus comes down to giving a sharp definition, as general as possible, of \emph{when \(P\) is to be called a continuum.}

I proved in Borchardt’s Journal, \Go{en-f-C84-242}{vol. 84, p. 242}, that all the spaces \(G_n\), however large the so-called number of dimensions \(n\) may be, have \emph{equal} cardinality and consequently have \emph{the same cardinality} as the linear continuum, for example as the totality of all real numbers in the interval \((0\cdots 1)\). Investigating and establishing the cardinality of \(G_n\) thus comes down to the same question restricted to the interval \((0\cdots 1)\), and I hope soon to be able to give a rigorous proof that the cardinality in question is none other than that of our second number class (II). It will follow that all infinite point sets \(P\) have either the cardinality of the first number class (I) or that of the second number class (II). A further consequence will be that the totality of all functions of one or more variables that can be represented by a given form of infinite series, no matter which, \emph{likewise has only} the cardinality of the second number class (II) and is therefore \emph{countable} \emph{by} numbers of the third number class (III).\EndN{10} This proposition will thus apply, for example, to the totality of all “analytic” functions of one or more variables, that is, functions that arise by continuation of convergent power series, or to the set of all functions of one or more real variables that can be represented by trigonometric series.

To approach the general concept of a continuum lying within \(G_n\), I recall the concept of the derived set \(P^{(1)}\) of any given point set \(P\), as it was developed first in the paper in Math. Ann. vol. V, then in vols. XV, XVII, XX, and XXI \NFolio{M21b}{575}and extended to the concept of a derived set \(P^{(\gamma)}\), where \(\gamma\) can be any whole number of one of the number classes (I), (II), (III), etc.

Now the point sets \(P\) can also be divided into two classes according to the cardinality of their first derived set \(P^{(1)}\). If \(P^{(1)}\) has the cardinality of (I), then, as I have already said in \Go{en-M21b-s3}{§ 3} of this paper, there is a first whole number \(\alpha\) of the \emph{first} or \emph{second} number class (II) for which \(P^{(\alpha)}\) vanishes. If, however, \(P^{(1)}\) has the cardinality of the second number class (II), then \(P^{(1)}\) can always be decomposed, and in only one way, into two sets \(R\) and \(S\), so that
\[P^{(1)} \equiv R + S,\]
where \(R\) and \(S\) are of extremely different kinds:

\(R\) is such that the repeated process of taking derived sets can reduce it continually, to the point of annihilation, so that there is always a first whole number \(\gamma\) of the number classes (I) or (II) for which
\[R^{(\gamma)} \equiv 0;\]
I call such point sets \(R\) \emph{reducible.}

\(S\), on the other hand, is such that the process of taking derived sets produces no change at all in this point set, since
\[S \equiv S^{(1)},\]
and consequently also
\[S \equiv S^{(\gamma)}.\]
I call such sets \(S\) \emph{perfect} point sets. We can therefore say that if \(P^{(1)}\) has the cardinality of the second number class (II), then \(P^{(1)}\) breaks up into a definite \emph{reducible} point set and a definite \emph{perfect} point set.

Although these two predicates, “reducible” and “perfect,” are not compatible in one and the same point set, on the other hand irreducible is not the same as perfect, any more than imperfect is exactly the same as reducible, as is easy to see with a little attention.

The \emph{perfect} point sets \(S\) are by no means always, in their interior, what I called “everywhere dense” in my papers mentioned above\EndN{11}; so they are not enough on their own to define a point continuum fully, although one must grant at once that a point continuum must always be a \emph{perfect} set.

One further concept is needed, then, to define the continuum in conjunction with the preceding one, namely the concept of a \emph{connected} point set \(T\).

We call \(T\) a \emph{connected} point set if, for any two of its points \(t\) and \(t'\), given an arbitrarily small \NFolio{M21b}{576}number \(\varepsilon\), there is always more than one way to choose a \emph{finite} number of points \(t_1, t_2, \cdots t_\nu\) of \(T\) so that the distances \(\overline{tt_1},\penalty300  \overline{t_1t_2},\penalty300  \overline{t_2t_3},\penalty300  \cdots \overline{t_\nu t'}\) are all smaller than \(\varepsilon\).

Now, as is easy to see, all the geometric point continua known to us also come under this concept of a \emph{connected} point set. But I believe I can now also recognize in these \emph{two} predicates, “perfect” and “connected,” the necessary and \emph{sufficient} characteristic marks of a point continuum, and I therefore define a point continuum within \(G_n\) as a \emph{perfect-connected set.}\EndN{12} Here “perfect” and “connected” are not mere words, but fully general predicates of the \emph{continuum}, given the sharpest conceptual characterization by the preceding definitions.

Bolzano’s definition of the continuum (Paradoxien § 38) is certainly not correct. It singles out just \emph{one} property of the continuum, but this property is also satisfied by sets that result from \(G_n\) when we imagine removing from \(G_n\) any “isolated” point set (see Math. Ann. \Go{en-f-M21a-51}{vol. XXI, p. 51}). It is likewise satisfied by sets made up of several separate continua. Plainly there is no continuum in such cases, though by Bolzano’s account there would be. We see here, then, a violation of the proposition: “ad essentiam alicujus rei pertinet id, quo dato res necessario ponitur et quo sublato res necessario tollitur; vel id, sine quo res, et vice versa quod sine re nec esse nec concipi potest.”\Qm{45}\Qt{45}{“To the essence of a thing belongs that which, when given, necessarily posits the thing and, when taken away, necessarily takes the thing away; or that without which the thing can neither be nor be conceived and which, conversely, can neither be nor be conceived without the thing.”}

But it seems to me that Mr. Dedekind’s work (Stetigkeit und irrationale Zahlen) likewise gives one-sided emphasis to just one \emph{other} property of the continuum, namely the one it has in common with \emph{all “perfect”} sets.

\Head{\SecMark{M21b-s11}{§ 11}§ 11.}
I will now show how we are led to the definitions of the new numbers and how, in the absolutely infinite sequence of real whole numbers, those natural segments arise that I call \emph{number classes}. To this discussion I will then add only the foremost propositions about the \emph{second} number class and its relation to the first. The sequence (I) of positive real whole numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \cdots,\penalty300  \nu,\penalty300  \cdots\) arises from repeatedly positing and uniting units taken as a basis and treated as equal. The number \(\nu\) expresses both a definite finite number of such successive positings and the union of the posited units into a whole. The finite real whole numbers are thus formed on the principle of adding a unit to an existing number that has already been formed. I call this factor, which, \NFolio{M21b}{577}as we will see in a moment, also plays an essential role in generating the higher whole numbers, the \emph{first principle of generation.} The number of numbers \(\nu\) of class (I) that can be formed this way is infinite, and there is no greatest among them. So however contradictory it would be to speak of a greatest number of class (I), there is nothing objectionable, on the other hand, in thinking of a \emph{new} number, let us call it \(\omega\)\Fn{From now on I am replacing the sign \(\infty\) that I used in no. 2 of this paper (\Go{en-f-M17-357}{vol. XVII, p. 357}) with \(\omega\), because the sign \(\infty\) is already widely used to denote indefinite infinities.}, that is to express that the entire totality (I) is given by a law in its natural succession. (Much as \(\nu\) expresses that a certain finite number of units is united into a whole.) We may even think of the newly created number \(\omega\) as a \emph{limit} that the numbers \(\nu\) approach, if by this we mean nothing other than that \(\omega\) is to be the \emph{first} whole number to follow all the numbers \(\nu\), that is, to be called greater than each of the numbers \(\nu\). By following the positing of the number \(\omega\) with further positings of the unit, we get, with the help of the \emph{first} principle of generation, the further numbers
\[\omega+1, \omega+2, \cdots, \omega+\nu, \cdots.\]
Since we again arrive at no greatest number, we conceive a new one, which we can call \(2\omega\) and which is to be the first to follow all the numbers \(\nu\) and \(\omega+\nu\) so far. Applying the \emph{first} principle of generation repeatedly to the number \(2\omega\), we get the continuation
\[2\omega+1, 2\omega+2, \cdots 2\omega+\nu, \cdots\]
of the numbers we had before.

The logical function that gave us the two numbers \(\omega\) and \(2\omega\) is plainly different from the \emph{first} principle of generation. I call it the \emph{second principle of generation} of real whole numbers and define it more precisely as follows: whenever a definite succession of defined real whole numbers is given, with no greatest among them, we create by this second principle of generation a new number conceived as the \emph{limit} of those numbers, that is, defined as the next number greater than them all.

Applying the two principles of generation in combination, we thus get successively the following continuations of the numbers we have reached so far:
\[\begin{gathered} 3\omega, 3\omega+1, \cdots, 3\omega+\nu, \cdots \\ \cdots \\ \mu\omega, \mu\omega+1, \cdots, \mu\omega+\nu, \cdots \\ \cdots.\end{gathered}\]

\NFolio{M21b}{578}But this does not bring us to an end either, since among the numbers \(\mu\omega+\nu\) there is again no greatest.

The second principle of generation therefore prompts us to introduce a number next following all the numbers \(\mu\omega+\nu\), which can be called \(\omega^2\). It is followed in a definite succession by numbers
\[\lambda\omega^2+\mu\omega+\nu,\]
and then, by following the two principles of generation, we plainly come to numbers of the following form:
\[\nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_{\mu-1}\omega+\nu_\mu;\]
but the second principle of generation now drives us to posit a new number, which is to be the next greater than all these numbers and is aptly denoted by
\[\omega^{\omega}.\]

As we see, there is no end to the formation of new numbers. By following \emph{both} principles of generation, we get, again and again, new numbers and sequences of numbers that have a perfectly definite succession.

At first, then, we are given the \emph{impression} that in forming new determinately infinite whole numbers this way we must lose ourselves in the \emph{boundless}, and that we cannot give this endless process \emph{some provisional} end, so as to secure a restriction like the one that in a certain sense actually held for the older number class (I). There only the \emph{first} principle of generation was used, making it impossible to step outside the sequence (I). But the \emph{second} principle of generation not only had to take us beyond the old domain of numbers; it does indeed prove to be a means which, together with the \emph{first} principle of generation, enables us, in forming the concepts of real whole numbers, to \emph{break through} \emph{every barrier.}

But if we now notice that all the numbers we have reached so far, and those next following them, satisfy a certain condition, then this condition, \emph{when imposed as a requirement on all the numbers to be formed next}, turns out to be a new, \emph{third} principle to add to those two. I call it the \emph{principle of inhibition or limitation}, and, as I will show, it ensures that the second number class (II) defined with its help has not merely a higher cardinality than (I), but exactly the \emph{next higher} one, hence the \emph{second cardinality.}

The condition I have mentioned, which, as we see at once, every infinite number \(\alpha\) defined so far satisfies, is that \NFolio{M21b}{579}the set of numbers preceding this number in the sequence of numbers has the cardinality of the first number class (I). Take, for example, the number \(\omega^{\omega}\). The numbers preceding it are included in the formula
\[\nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_{\mu-1}\omega+\nu_\mu,\]
in which \(\mu,\penalty300  \nu_0,\penalty300  \nu_1,\penalty300  \cdots \nu_\mu\) are to take all finite positive whole-number values, with zero included and the combination \(\nu_0=\nu_1=\cdots=\nu_\mu=0\) excluded.

As is well known, this set can be put in the form of a singly infinite sequence and thus has the cardinality of (I).

Further, any sequence of sets, each of which has the \emph{first} cardinality, always gives us another set of the cardinality of (I) if the sequence itself has the \emph{first} cardinality. So it is clear that as we continue our sequence of numbers, \emph{we really do keep getting, for the time being, only numbers} that \emph{actually} satisfy this condition.

We therefore define the second number class (II) as \emph{the totality of all the numbers \(\alpha\) that can be formed with the help of the two principles of generation and that advance in a definite succession:}
\[\omega, \omega+1, \cdots, \nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_{\mu-1}\omega+\nu_\mu, \cdots, \omega^{\omega}, \cdots, \alpha\cdots,\]
\emph{subject to the condition that all the numbers preceding the number \(\alpha\),} \emph{from \(1\) on, form a set of the cardinality of the number class} (I).

\Head{\SecMark{M21b-s12}{§ 12}§ 12.}
The first thing we now have to show is the theorem \emph{that the new number class} (II) \emph{has a cardinality different from that of the first number class} (I).

This theorem follows from the next one:

“If \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_\nu,\penalty300  \cdots\) is \emph{any} set of distinct numbers of the \emph{second} number class having the first cardinality (so that we are entitled to take it in that simple sequence form \((\alpha_\nu)\)), then either one of them is the greatest, say \(\gamma\), or, if this is not the case, there is a definite number \(\beta\) of the second number class (II) that does not occur among the numbers \(\alpha_\nu\), such that \(\beta\) is greater than all the \(\alpha_\nu\), whereas every whole number \(\beta' < \beta\) is exceeded by certain numbers of the sequence \((\alpha_\nu)\); the number \(\gamma\) or \(\beta\), as the case may be, may properly be called the least upper bound of the set \((\alpha_\nu)\).”

The proof of this theorem is simple: let \(\alpha_{\varkappa_2}\) be the first number in the sequence \((\alpha_\nu)\) that is greater than \(\alpha_1\), and \(\alpha_{\varkappa_3}\) the first that is greater than \(\alpha_{\varkappa_2}\), and so on.

\NFolio{M21b}{580}We then have
\[\begin{gathered} 1 < \varkappa_2 < \varkappa_3 < \varkappa_4 < \cdots \\ \alpha_1 < \alpha_{\varkappa_2} < \alpha_{\varkappa_3} < \alpha_{\varkappa_4} < \cdots\end{gathered}\]
and
\[\alpha_\nu < \alpha_{\varkappa_\lambda}\]
whenever
\[\nu < \varkappa_\lambda.\]

Now it may happen that, beginning with a certain number \(\alpha_{\varkappa_\varrho}\), all the numbers that follow it in the sequence \((\alpha_\nu)\) are smaller than it; then it is obviously the greatest of all, and we have \(\gamma = \alpha_{\varkappa_\varrho}\). Otherwise, think of the set of all whole numbers from \(1\) on that are smaller than \(\alpha_1\), add to it first the set of all whole numbers that are \(\geqq \alpha_1\) and \(< \alpha_{\varkappa_2}\), then the set of all numbers that are \(\geqq \alpha_{\varkappa_2}\) and \(< \alpha_{\varkappa_3}\), and so on. We get a definite part of our first two number classes consisting of consecutive numbers, and this set of numbers is obviously of the \emph{first} cardinality. Thus (by the definition of (II)) there is a definite number \(\beta\) in the totality (II) that is the next greater number after all those numbers. Hence \(\beta > \alpha_{\varkappa_\lambda}\) and therefore also \(\beta > \alpha_\nu\), because \(\varkappa_\lambda\) can always be taken large enough to exceed a given \(\nu\), and because then \(\alpha_\nu < \alpha_{\varkappa_\lambda}\).

On the other hand, it is easy to see that every number \(\beta' < \beta\) is exceeded by certain numbers \(\alpha_{\varkappa_\nu}\); this proves all parts of the theorem.

It now follows that the totality of all numbers of the second number class (II) does not have the cardinality of (I). For otherwise we could think of the entire totality (II) in the form of a simple sequence:
\[\alpha_1, \alpha_2, \cdots, \alpha_\nu, \cdots.\]
By the theorem just proved, this sequence would either have a greatest term \(\gamma\), or there would be a certain number \(\beta\) in (II) greater than all its terms \(\alpha_\nu\). In the first case the number \(\gamma+1\), which belongs to class (II), and in the second case the number \(\beta\), would on the one hand belong to class (II) and on the other hand not occur in the sequence \((\alpha_\nu)\). This contradicts the assumed identity of the sets (II) and \((\alpha_\nu)\); consequently the number class (II) has a different cardinality from the number class (I).

That of the two cardinalities of the number classes (I) and (II) the second really is the one \emph{next following} the first, that is, that there are no other cardinalities between them, follows with certainty from a theorem I will state and prove in a moment.

\NFolio{M21b}{581}But first let us look back and recall the means that led both to an extension of the concept of the real whole number and to a new cardinality of well-defined sets, distinct from the first. We find that three salient logical elements, which must be distinguished from one another, came into play. These are the \emph{two} \emph{principles of generation} defined above, and, in addition, a \emph{principle of inhibition} or \emph{limitation}. This last requires us to create a new whole number with the help of one of the two other principles only if the totality of all the preceding numbers has the cardinality of a defined number class that already exists in its full extent. By observing these three principles, we can go on with the greatest certainty and clarity to ever new number classes, and with them to all the different, successively ascending cardinalities that occur in physical and mental nature. The new numbers we get are then always of precisely the same concrete definiteness and objective reality as the earlier ones. I truly do not know, then, what should hold us back from forming new numbers once it turns out that for the advance of the sciences it has become desirable or even indispensable to bring a new one of these countless number classes into consideration.

\Head{\SecMark{M21b-s13}{§ 13}§ 13.}
I come now to the promised proof that the cardinalities of (I) and (II) follow one another immediately, so that no other cardinalities lie between them.

If we choose from the totality (II), by any law, a set \((\alpha')\) of distinct numbers \(\alpha'\), that is, if we think of any set \((\alpha')\) contained in (II), such a set always has distinctive features that can be expressed in the following theorems.

“Among the numbers of the set \((\alpha')\) there is always a \emph{least.}”

“If, in particular, we have a sequence of numbers of the totality (II), \(\alpha_1,\penalty300  \alpha_2,\penalty300  \cdots,\penalty300  \alpha_\beta,\penalty300  \cdots\), which continually decrease in magnitude (so that \(\alpha_\beta > \alpha_{\beta'}\) if \(\beta' > \beta\)), then this sequence must break off after a finite number of terms and ends with the least of the numbers; the sequence cannot be infinite.”

It is remarkable that this theorem, which is immediately clear when the numbers \(\alpha_\beta\) are finite whole numbers, can be proved even when the numbers \(\alpha_\beta\) are infinite. Indeed, by the preceding theorem, which follows easily \NFolio{M21b}{582}from the definition of the sequence of numbers (II), there is a least among the numbers \(\alpha_\nu\) if we consider only those whose index \(\nu\) is finite. If it is, say, \(= \alpha_\varrho\), then it is clear that, since \(\alpha_\nu > \alpha_{\nu+1}\), the sequence \(\alpha_\nu\) and hence the entire sequence \(\alpha_\beta\) must consist of exactly \(\varrho\) terms and so is a finite sequence.

We now get the following fundamental theorem:

“If \((\alpha')\) is any set of numbers contained in the totality (II), only the following three cases can occur: either \((\alpha')\) is a finite totality, that is, it consists of a finite number of numbers, or \((\alpha')\) has the first cardinality, or, third, \((\alpha')\) has the cardinality of (II); Quartum non datur\Qm{46}\Qt{46}{“There is no fourth possibility.”}.”

The proof is simple: let \(\Omega\) be the first number of the \emph{third} number class (III). Then, since the set \((\alpha')\) is contained in (II), all its numbers \(\alpha'\) are less than \(\Omega\).

Now think of the numbers \(\alpha'\) as ordered by magnitude: let \(\alpha_\omega\) be the least among them, \(\alpha_{\omega+1}\) the next greater, and so on. In this way the set \((\alpha')\) takes the form of a “well-ordered” set \(\alpha_\beta\), where \(\beta\) runs through numbers of our natural extended sequence of numbers from \(\omega\) on. Obviously \(\beta\) always remains less than or equal to \(\alpha_\beta\), and since \(\alpha_\beta < \Omega\), we also have \(\beta < \Omega\). Thus the number \(\beta\) cannot go beyond the number class (II) but stays within its range. Only three cases can therefore occur: either \(\beta\) stays below some specifiable number of the sequence \(\omega+\nu\), in which case \((\alpha')\) is a finite set; or \(\beta\) takes all the values of the sequence \(\omega+\nu\) but stays below some specifiable number of the sequence (II), in which case \((\alpha')\) is obviously a set of the \emph{first} cardinality; or, third, \(\beta\) also takes arbitrarily large values in (II), in which case \(\beta\) runs through \emph{all} the numbers of (II). In this last case the totality \((\alpha_\beta)\), that is, the set \((\alpha')\), obviously has the cardinality of (II); which was to be proved.

The following are immediate consequences of the theorem just proved:

“Given any well-defined set \(M\) of the cardinality of the number class (II), if we take any infinite subset \(M'\) of \(M\), either the totality \(M'\) can be thought of in the form of a singly infinite sequence, or the two sets \(M'\) and \(M\) can be mapped one-to-one onto each other.”

“Given any well-defined set \(M\) of the second cardinality, a subset \(M'\) of \(M\), and a subset \(M''\) of \(M'\), if we know that the last set \(M''\) can be mapped one-to-one onto the first, \(M\), then the second set \(M'\) can always be mapped one-to-one onto the first, and hence onto the third as well.”

I state this last theorem here, because of its connection \NFolio{M21b}{583}with those before it, under the assumption that \(M\) has the cardinality of (II); obviously it is also true if \(M\) has the cardinality of (I). But it seems to me most remarkable, and so I point it out expressly, that this theorem holds \emph{in general}, whatever the cardinality of the set \(M\) may be. I will go into this more closely in a later paper and show then what makes this general theorem of particular interest.

\Head{\SecMark{M21b-s14}{§ 14}§ 14.}
In closing, I want to consider the numbers of the second number class (II) and the operations that can be performed on them. On this occasion, though, I will restrict myself to what lies nearest at hand, leaving the publication of more detailed investigations for later.

I defined the operations of addition and multiplication in general in \Go{en-M21b-s1}{§ 1} and showed that for the infinite whole numbers they are in general \emph{not} subject to the commutative law, but are subject to the associative law. This therefore holds in particular for the numbers of the second number class. As for the distributive law, it holds in general only in the following form:
\[\begin{gathered} (\alpha+\beta)\gamma = \alpha\gamma+\beta\gamma \\ \text{(where } \alpha+\beta, \alpha, \beta \text{ occur as multipliers)},\end{gathered}\]
as one sees at once from inner intuition.

Subtraction can be considered in two ways. If \(\alpha\) and \(\beta\) are any two whole numbers, with \(\alpha < \beta\), it is easy to see that the equation
\[\alpha+\xi = \beta\]
always has one and only one solution for \(\xi\), and if \(\alpha\) and \(\beta\) are numbers in (II), \(\xi\) will be a number in (I) or (II). Let this number \(\xi\) be set equal to \(\beta-\alpha\).

If, on the other hand, we consider the equation
\[\xi+\alpha = \beta,\]
it turns out that there is often no solution for \(\xi\) at all, as happens, for example, in the following equation:
\[\xi+\omega = \omega+1.\]

But even in those cases in which the equation \(\xi+\alpha = \beta\) can be solved for \(\xi\), it is often satisfied by infinitely many values of \(\xi\); among these different solutions, however, there will always be a least.

For this least root of the equation
\[\xi+\alpha = \beta,\]
\NFolio{M21b}{584}if it has a solution at all, we choose the notation \(\beta_{-\alpha}\). This is thus in general different from \(\beta-\alpha\), which always exists provided only that \(\alpha < \beta\).

If, further, three whole numbers \(\beta\), \(\alpha\), \(\gamma\) satisfy the equation
\[\beta = \gamma\alpha\]
(with \(\gamma\) as multiplier), it is easy to see that the equation
\[\beta = \xi\alpha\]
has no solution for \(\xi\) other than \(\xi = \gamma\), and in this case we denote \(\gamma\) by \(\frac{\beta}{\alpha}\).

On the other hand, we find that the equation
\[\beta = \alpha\xi\]
(with \(\xi\) as multiplicand), if it can be solved for \(\xi\) at all, often has several or even infinitely many roots, of which one is always the least. Let this least root satisfying the equation \(\beta = \alpha\xi\), if the equation has a solution at all, be denoted by:
\[\frac{\underline{\beta}}{\alpha}.\]

The numbers \(\alpha\) of the second number class are of two kinds: 1) those \(\alpha\) that have a term immediately preceding them in the sequence, which is then \(\alpha_{-1}\); I call these numbers of the first kind. 2) Those \(\alpha\) that have no term immediately preceding them in the sequence, and for which \(\alpha_{-1}\) therefore does not exist; I call these numbers of the \emph{second} kind. The numbers \(\omega\), \(2\omega\), \(\omega^{\nu}+\omega\), \(\omega^{\omega}\), for example, are of the second kind, whereas \(\omega+1\), \(\omega^2+\omega+2\), \(\omega^{\omega}+3\) are of the first kind.

Accordingly, the prime numbers of the second number class, which I defined in general in \Go{en-M21b-s1}{§ 1}, also fall into prime numbers of the second kind and prime numbers of the first kind.

In the order in which they occur in the number class (II), the prime numbers of the second kind are the following:
\[\omega, \omega^{\omega}, \omega^{\omega^2}, \omega^{\omega^3}, \cdots.\]
Thus among all the numbers of the form
\[\varphi = \nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_{\mu-1}\omega+\nu_\mu\]
there is only \emph{one} prime number \(\omega\) of the \emph{second} kind. But one should not conclude from this comparatively sparse distribution of prime numbers of the second kind that their totality has a lower cardinality than the number class (II) itself; it turns out that this totality has the same cardinality as (II).

\NFolio{M21b}{585}The first prime numbers of the first kind are:
\[\omega+1, \omega^2+1, \cdots, \omega^{\mu}+1, \cdots.\]
These are the only prime numbers of the first kind that occur among the numbers just denoted by \(\varphi\); the totality of all prime numbers of the first kind in (II) likewise has the cardinality of (II).

The prime numbers of the second kind have a property that gives them a character all their own: if \(\eta\) is such a prime number (of the second kind), then \(\eta\alpha = \eta\) whenever \(\alpha\) is any number less than \(\eta\). It follows that if \(\alpha\) and \(\beta\) are any two numbers both less than \(\eta\), their product \(\alpha\beta\) is always less than \(\eta\) as well.

If we restrict ourselves for now to the numbers of the second number class that have the form \(\varphi\), we find the following rules for adding and multiplying them. Let
\[\begin{aligned} \varphi &= \nu_0\omega^{\mu}+\nu_1\omega^{\mu-1}+\cdots+\nu_\mu \\ \psi &= \varrho_0\omega^{\lambda}+\varrho_1\omega^{\lambda-1}+\cdots+\varrho_\lambda, \end{aligned}\]
where we assume that \(\nu_0\) and \(\varrho_0\) are nonzero.

\Head{\SecMark{M21b-h1301}{Addition}\emph{Addition.}}
1) If \(\mu < \lambda\), we have:
\[\varphi+\psi = \psi.\]

2) If \(\mu > \lambda\), we have:
\[\begin{aligned} \varphi+\psi = {} & \nu_0\omega^{\mu}+\cdots+\nu_{\mu-\lambda-1}\omega^{\lambda+1}+(\nu_{\mu-\lambda}+\varrho_0)\omega^{\lambda}+\varrho_1\omega^{\lambda-1} \\ & +\varrho_2\omega^{\lambda-2}+\cdots+\varrho_\lambda. \end{aligned}\]

3) For \(\mu = \lambda\), we have:
\[\varphi+\psi = (\nu_0+\varrho_0)\omega^{\lambda}+\varrho_1\omega^{\lambda-1}+\cdots+\varrho_\lambda.\]

\Head{\SecMark{M21b-h1305}{Multiplication}\emph{Multiplication.}}
1) If \(\nu_\mu\) is nonzero, we have:
\[\varphi\psi = \nu_0\omega^{\mu+\lambda}+\nu_1\omega^{\mu+\lambda-1}+\cdots+\nu_{\mu-1}\omega^{\lambda+1}+\nu_\mu\varrho_0\omega^{\lambda}+\varrho_1\omega^{\lambda-1}+\cdots+\varrho_\lambda.\]
If \(\lambda = 0\), the last term on the right is \(\nu_\mu\varrho_0\).

2) If \(\nu_\mu = 0\), we have:
\[\varphi\psi = \nu_0\omega^{\mu+\lambda}+\nu_1\omega^{\mu+\lambda-1}+\cdots+\nu_{\mu-1}\omega^{\lambda+1} = \varphi\omega^{\lambda}.\]

The decomposition of a number \(\varphi\) into its prime factors is as follows. If we have
\[\varphi = c_0\omega^{\mu}+c_1\omega^{\mu_1}+c_2\omega^{\mu_2}+\cdots+c_\sigma\omega^{\mu_\sigma},\]
where
\[\mu > \mu_1 > \mu_2 > \cdots > \mu_\sigma\]
and
\[c_0, c_1, \cdots c_\sigma\]
\NFolio{M21b}{586}are nonzero positive finite numbers, then:
\[\varphi = c_0(\omega^{\mu-\mu_1}+1)c_1(\omega^{\mu_1-\mu_2}+1)c_2\cdots c_{\sigma-1}(\omega^{\mu_{\sigma-1}-\mu_\sigma}+1)c_\sigma\omega^{\mu_\sigma}.\]
Now think of \(c_0,\penalty300  c_1,\penalty300  \cdots c_{\sigma-1},\penalty300  c_\sigma\) as decomposed into prime factors by the rules of the first number class, and we have the decomposition of \(\varphi\) into prime factors, for the factors \(\omega^{\varkappa}+1\) and \(\omega\) are themselves prime numbers, as noted above. This decomposition of numbers of the form \(\varphi\) is uniquely determined, even as to the order of the factors, if we disregard the fact that the prime factors within each \(c\) commute and stipulate that the last factor is to be a power of \(\omega\) or equal to one, and that \(\omega\) can occur as a factor only in the last place. I will write on another occasion about extending this decomposition into prime factors to arbitrary numbers \(\alpha\) of the second number class (II).

\ShortRule
\NFolio{M21b}{587}\Head{\SecMark{M21b-h1310}{Notes. To § 1}\Sp{Notes}.}
\Head{\SecMark{M21b-h1311}{To § 1}To § 1.}
\EndT{1}1) \emph{Theory of Manifolds.} By this word I mean a very comprehensive doctrine, which so far I have tried to develop only in the particular form of an arithmetical or geometrical set theory. By a manifold or set I mean, quite generally, every many that can be thought of as one, that is, every totality of definite elements that can be joined into a whole by a law. I believe I am defining something akin to Plato’s εἶδος\Qm{47}\Qt{47}{“form”} or ἰδέα\Qm{48}\Qt{48}{“idea”}, as well as to what Plato calls μικτόν\Qm{49}\Qt{49}{“the mixed”} in his dialogue “Philebos oder das höchste Gut.” He sets this against the ἄπειρον\Qm{50}\Qt{50}{“the unlimited”}, that is, the unlimited, the indeterminate, which I call the improper infinite, and against the πέρας\Qm{51}\Qt{51}{“limit”}, that is, the limit, and explains it as an ordered “mixture” of the latter two. Plato himself indicates that these concepts are of Pythagorean origin; see A. Boeckh, Philolaos des Pythagoreers Lehren. Berlin 1819.

\Head{\SecMark{M21b-h1313}{To § 4}To § 4.}
\EndT{2}2) \emph{Aristotle.} See Zeller’s account in his great work “Die Philosophie der Griechen,” 3rd ed., part II, div. 2, pp. 393 to 403. Plato’s conception of the infinite is entirely different from Aristotle’s; see Zeller, part II, div. 1, pp. 628–646. I also find points of contact with my views in the philosophy of Nicholas of Cusa. See R. Zimmermann, der Cardinal Nicolaus von Cusa als Vorgänger Leibnizens (Sitzungsberichte d. Wiener Akademie d. Wiss., 1852). I would say the same of Giordano Bruno, the successor of Nicholas of Cusa. See Brunnhofer, Giordano Bruno's Weltanschauung und Verhängniss. Leipzig 1882.

There is, however, an essential difference: I fix the various gradations of the proper infinite conceptually once and for all by means of the number classes (I), (II), (III), and so on, and only then do I take it as my task not merely to investigate the relations of the suprafinite numbers mathematically, but also to demonstrate and trace them wherever they occur in nature. I have no doubt that on this path we will go ever farther, never coming to an impassable limit, but never coming even to an approximate grasp of the Absolute either. The Absolute can only be acknowledged, never known, not even approximately known. For just as within the first number class (I), however large a finite number may be, we always have before us the same cardinality of finite numbers greater than it, so too every suprafinite number, however large, of any of the higher number classes (II) or (III) and so on is followed by a totality of numbers and number classes that has lost not the least bit of cardinality compared with the entire absolutely infinite totality of numbers beginning with \(1\). It is rather as Albrecht von Haller says of eternity: “I \NFolio{M21b}{588}subtract it [the immense number] and You [eternity] lie whole before me.” The absolutely infinite sequence of numbers therefore seems to me in a certain sense a fitting symbol of the Absolute. The infinity of the first number class (I), on the other hand, which until now has served alone in this capacity, seems to me, precisely because I take it to be a graspable idea (not a representation), a mere vanishing nothing in comparison. This too seems remarkable to me: each of the number classes, and so each of the cardinalities, is put into correspondence with a quite definite number of the absolutely infinite totality of numbers, in such a way that for every suprafinite number \(\gamma\) there is in turn a cardinality to be called the \(\gamma\)th; thus the different cardinalities also form an absolutely infinite sequence. This is all the more remarkable because the number \(\gamma\) that gives the order of a cardinality (if the number \(\gamma\) has an immediate predecessor) stands to the numbers of the number class having that cardinality in a ratio whose smallness defies all description, and all the more so the greater \(\gamma\) is taken to be.

\Head{\SecMark{M21b-h1316}{To § 5}To § 5.}
\EndT{3}3) \emph{determinari possunt\Qm{52}\Qt{52}{“can be determined”}.} To the indeterminate, the variable, and the improper infinite, whatever form they may take, I can ascribe no being, for they are nothing but concepts of relation or purely subjective representations or intuitions (imaginationes\Qm{53}\Qt{53}{“imaginings”}), never adequate ideas. So if only the improper infinite were meant in the proposition “infinitum actu non datur,”\Qm{54}\Qt{54}{“There is no actual infinite.”} I could put my name to it; but then it would be purely tautological. In the sources I have indicated, however, the sense of this proposition seems to me rather to be that a determinate infinity cannot be posited as a concept, and in this sense I hold it to be false.

\Head{\SecMark{M21b-h1318}{To § 7}To § 7.}
\EndT{4}4) \emph{Realists.} The positivist and realist standpoint on the infinite is set out, for example, in Dühring, natürliche Dialectik, Berlin 1865, pp. 109–135, and in von Kirchmann, Katechismus der Philosophie, pp. 124 to 130. See also Ueberweg’s notes to Berkeley’s Abhandl. über d. Princ. der menschlichen Erkenntniss in von Kirchmann’s philosophische Bibliothek. I can only repeat that in my assessment of the improper infinite I agree in essentials with all these authors. The sole point of difference is that they regard this syncategorematic infinite as the only infinite that can be grasped by “turns of phrase” or concepts, in this case even by mere concepts of relation. Dühring’s proofs against the proper infinite could be given in far fewer words and seem to me to amount to one of two things: either that a determinate finite number, however large we imagine it to be, can never be an infinite one, which follows at once from its concept; or that a variable finite number of unbounded magnitude cannot be thought with the predicate of definiteness, and therefore cannot be thought with the predicate of being either, which in turn follows at once from the nature of variability. I have no doubt that this establishes not the slightest thing against the conceivability of determinate suprafinite numbers; and yet those proofs are taken to be proofs against the reality of suprafinite numbers. To me this way of arguing looks just like concluding, from the fact that there are countless intensities of green, \NFolio{M21b}{589}that there can be no red. It is indeed remarkable, though, that on p. 126 of his work Dühring himself grants that there must be a ground for explaining the “possibility of unlimited synthesis,” and calls that ground “understandably quite unknown.” Here, it seems to me, there is a contradiction.

But we find likewise that thinkers close to idealism, or even wholly devoted to it, deny any legitimacy to determinately infinite numbers.

Chr. Sigwart, in his excellent work Logik, vol. II, Die Methodenlehre (Tübingen 1878), argues just as Dühring does and says on p. 47: “An infinite number is a Contradictio in adjecto\Qm{55}\Qt{55}{“a contradiction between a noun and its adjective”}.”

Something similar is found in Kant and J. F. Fries; see the latter’s System der Metaphysik (Heidelberg 1824), § 51 and § 52. The philosophers of the Hegelian school do not admit properly infinite numbers either; I will mention only K. Fischer’s valuable work, his System der Logik und Metaphysik oder Wissenschaftslehre, 2nd ed. (Heidelberg 1865), p. 275.

\Head{\SecMark{M21b-h1323}{To § 8}To § 8.}
\EndT{5}5) What I call the intrasubjective or immanent reality of concepts or ideas probably agrees with the qualification “adequate” in the sense in which Spinoza uses the word when he says, Eth. pars II def. IV, “Per ideam adaequatam intelligo ideam, quae, quatenus in se sine relatione ad objectum consideratur, omnes verae ideae proprietates sive denominationes intrinsecas habet.”\Qm{56}\Qt{56}{“By an adequate idea I understand an idea that, insofar as it is considered in itself without relation to an object, has all the intrinsic properties or designations of a true idea.”}

\EndT{6}6) This conviction agrees in essentials both with the principles of Plato’s system and with an essential feature of Spinoza’s system. On the first point I refer to Zeller, Philos. d. Griechen, 3rd ed., part 2, div. 1, pp. 541–602. Right at the beginning of the section we read: “Only knowledge through concepts is supposed (according to Plato) to yield true knowledge. But to the extent that our representations have truth --- Plato shares this assumption with others (Parmenides) --- their object must have reality, and conversely. What can be known is; what cannot be known is not; and to the same extent that something is, it can be known.”

As for Spinoza, I need only recall his proposition in Ethik, pars II, prop. VII: “ordo et connexio idearum idem est ac ordo et connexio rerum.”\Qm{57}\Qt{57}{“The order and connection of ideas is the same as the order and connection of things.”}

The same principle of the theory of knowledge can also be shown in Leibniz’s philosophy. Only since the more recent empiricism, sensationalism, and skepticism, and the Kantian criticism that grew out of them, have people believed that they must locate the source of knowledge and certainty in the senses, or at any rate in the so-called pure forms of intuition of the world of representations, and confine it to them. I am convinced that these elements yield no certain knowledge at all, for such knowledge can be gained only through concepts and ideas. These are at most prompted by external experience, and are formed chiefly through inner induction and deduction as something that in a way already lay within us and only has to be awakened and brought to consciousness.

\Head{\SecMark{M21b-h1328}{To § 8, 7 and § 9, 8}To § 8, 7 and § 9, 8.}
\EndT{7}\EndT{8}In my opinion, the process is everywhere the same when concepts are formed correctly: one posits a thing without properties, which at first is nothing but a \NFolio{M21b}{590}name or a sign \(A\), and gives it in due order various intelligible predicates, even infinitely many, whose meaning is known from ideas already at hand and which must not contradict one another. This determines the relations of \(A\) to the concepts already at hand, and in particular to the related ones. Once this has been carried all the way through, all the conditions are in place to awaken the concept \(A\), which lay dormant in us, and it comes into being fully formed, with the intrasubjective reality that is all one can ever ask of concepts. To establish its transient significance is then a matter for metaphysics.

\Head{\SecMark{M21b-h1330}{To § 10}To § 10.}
\EndT{9}9) Thomas Aquinas, Opuscula, XLII de natura generis, cap. 19 et 20; LII de natura loci; XXXII de natura materiae et de dimensionibus interminatis. See C. Jourdain, la Philosophie de Saint Thomas d'Aquin, pp. 303–329; K. Werner, der heilige Thomas von Aquino (Regensburg 1859), vol. 2, pp. 177–201.

\EndT{10}10) Even the totality of all continuous functions, and likewise that of all integrable functions, of one or more variables is likely to have only the cardinality of the second number class (II). But if we drop all restrictions and consider the totality of all continuous and discontinuous functions of one or more variables, this set has the cardinality of the third number class (III).

\EndT{11}11) It can be proved that perfect sets never have the cardinality of (I).

As an example of a perfect point set that is not everywhere dense in any interval, however small, I give the totality of all real numbers contained in the formula
\[z = \frac{c_1}{3}+\frac{c_2}{3^2}+\cdots+\frac{c_\nu}{3^{\nu}}+\cdots,\]
where the coefficients \(c_\nu\) may take either of the two values \(0\) and \(2\) at will, and the series may consist of a finite or an infinite number of terms.

\EndT{12}12) Notice that this definition of a continuum makes no reference to what is called the dimension of a continuous figure. The definition covers continua that consist of connected pieces of different dimensions, such as lines, surfaces, solids, and so on. On another occasion I will show how to proceed in due order from this general continuum to the more particular continua of definite dimension. I know very well that the word “\emph{continuum}” has \emph{not} yet acquired a \emph{fixed} meaning in mathematics, so some will judge my definition of it too \emph{narrow}, others too \emph{broad}. I hope I have managed to find the \emph{right middle ground}.

In my view, \emph{only} a \emph{perfect} and \emph{connected} figure can be understood to be a \emph{continuum}. Thus, for example, a straight line segment missing one or both endpoints, and likewise a disk from which the boundary is excluded, are not \emph{complete} continua; I call such point sets \emph{semicontinua.}

In general, by a \emph{semicontinuum} I mean an \emph{imperfect}, \emph{connected} point set belonging to the \emph{second class}, such that any two of its points can be joined by a \emph{complete} continuum that is part of the point set. For example, the space I denoted by \(\mathfrak{A}\) in \NFolio{M21b}{591}Math. Annalen, \Go{en-f-M20-119}{vol. XX, p. 119}, which comes from removing from \(G_n\) any point set of the \emph{first} cardinality, is a \emph{semicontinuum.}

The \emph{derived set} of a connected point set is \emph{always} a \emph{continuum}, whether the connected point set has the \emph{first} or the \emph{second} cardinality.

If a connected point set is of the \emph{first} cardinality, I can call it \emph{neither} a continuum \emph{nor} a semicontinuum.

With the concepts I have put at the head of the theory of manifolds, I undertake to investigate all the figures of algebraic as well as of transcendental geometry in all their possibilities; the generality and precision of the results are not likely to be surpassed by any other method.

\ShortRule
I would like to take this occasion to correct a few misprints and omissions in the earlier nos. 1, 3, and 4 of this paper.

In no. 1, \Go{en-f-M15-6}{vol. XV, p. 6}, line 15 from the top, read “sequence” for “sequences.” In no. 3, \Go{en-f-M20-114}{vol. XX, p. 114}, line 26 from the top, insert the relative clause “which has the same number of dimensions as \(a\)” between “\(a\)” and “points.” In no. 4, \Go{en-f-M21a-56}{vol. XXI, p. 56}, line 1 from the top, insert the relative clause “unless \(c\) and \(d\) are isolated points of \(Q\)” between “on the other hand” and “outside”; on line 4 of the same page, insert “in the latter case too” between “\(d\)” and “itself.”

Halle, October 1882.

\UnitStart{A02}{1}{1883c. On Several Theorems}{1}
\Source{Acta Mathematica 2 (1883), pp. 409–414}
\NFolio{A02}{409}\ChapTitle{On Several Theorems in the Theory of Sets of Points Lying in a Continuous Space of \(N\) Dimensions.}
\Center{First Communication.}
\Center{Extract from a Letter to the Editor}
\Center{By}
\Center{G. Cantor.}
\noindent \ldots Having set out to send you the proofs of several theorems I have found in the theory of sets, I ask you to let me begin with the following three, \(A\), \(B\) and \(C\), which I mentioned in the paper “\emph{Grundlagen einer allgemeinen Mannichfaltigkeitslehre}, Leipzig 1883.”

As I will have to cite this work in several places, I will take the liberty of referring to it by the letters “\emph{Gr}.”

\emph{Theorem} \(A\). “A set of points \(P\) (lying in a continuous space \(G_n\) of \(n\) dimensions) that has the \emph{first cardinality} can never be a \emph{perfect} set.”

\emph{Theorem} \(B\). “Let \(\alpha\) be a number belonging to the \emph{first} or the \emph{second} number class, and let \(P\) be a set of points such that its \emph{derived set} \(P^{(\alpha)}\) of order \(\alpha\) vanishes. Then the \emph{first derived set} \(P^{(1)}\) of \(P\) and the \emph{set} \(P\) itself are of the \emph{first} cardinality, except in cases where the sets \(P\) or \(P^{(1)}\) are finite.”

\emph{Theorem} \(C\). “If \(P\) is a set of points whose first \emph{derived} set \(P^{(1)}\) is of the first cardinality, then there are numbers \(\alpha\) in the \emph{first} or the \emph{second} number class such that we have identically:
\[P^{(\alpha)} \equiv 0,\]
and among all these numbers \(\alpha\) there is a least one.”

\NFolio{A02}{410}\emph{Proof of Theorem} \(A\).

As in “\emph{Gr}. § 10,” I call a set \(S\) a \emph{perfect set of points} if its first derived set \(S^{(1)}\) coincides with \(S\) itself, so that every point \(s\) belonging to \(S\) is a limit point of \(S\) and every limit point \(s'\) of \(S\) in turn is a point belonging to \(S\).

Now let
\[p_1, p_2, p_3, \ldots, p_\nu, \ldots\]
be the points that make up the set \(P\); we can think of them as given in the form of a sequence \((p_\nu)\), since \(P\), by the hypothesis of our theorem, is of the \emph{first cardinality}.

We assume that every point \(p_\nu\) of \(P\) is a \emph{limit point} of \(P\), and we want to conclude that there are \emph{limit points} of \(P\) that do not belong to \(P\) as \emph{points}. It will follow that \(P\) cannot be a perfect set, for if it were, not only would every \emph{point} of \(P\) have to be a \emph{limit point} of \(P\), but every \emph{limit point} of \(P\) would also necessarily be a \emph{point belonging} to \(P\).

Take \(p_1\) as the center of a continuous set of \((n - 1)\) dimensions, the locus of points of \(G_n\) at a distance \(\varrho_1 = 1\) from \(p_1\); we will call such a set a sphere of radius \(\varrho_1\) and denote it here by \(K_1\).

Of all the points in the sequence \((p_\nu)\) that follow \(p_1\), let \(p_{i_2}\) be the first that falls in the \emph{interior} of the sphere \(K_1\) (and there are infinitely many in the interior of \(K_1\), since the center \(p_1\) is, as we have assumed, a \emph{limit point} of \(P\)); denote by \(\sigma_1\) the distance between the points \(p_1\) and \(p_{i_2}\), and take \(p_{i_2}\) as the center of a \emph{second} sphere \(K_2\), whose radius \(\varrho_2\) is determined by the condition that it be the smaller of the two quantities:
\[\frac{1}{2}\sigma_1, \quad \frac{1}{2}(\varrho_1 - \sigma_1).\]
The sphere \(K_2\) then lies entirely in the interior of \(K_1\), and the points
\[p_1, p_2, \ldots, p_{i_2-1}\]
of the sequence \((p_\nu)\) all lie outside the sphere \(K_2\); the radius \(\varrho_2\) of the latter is, as we see, less than \(\frac{1}{2}\).

\NFolio{A02}{411}Likewise, let \(p_{i_3}\) be the first point of the sequence \((p_\nu)\) among all those that follow \(p_{i_2}\) and fall in the interior of the sphere \(K_2\); there are infinitely many of them, since \(p_{i_2}\) is assumed to be a limit point of \(P\). We denote the distance between the points \(p_{i_2}\) and \(p_{i_3}\) by \(\sigma_2\) and take \(p_{i_3}\) as the center of a third sphere \(K_3\), whose radius \(\varrho_3\) is determined by the condition that it be the smaller of the two quantities:
\[\frac{1}{2}\sigma_2, \quad \frac{1}{2}(\varrho_2 - \sigma_2).\]
The sphere \(K_3\) then lies entirely in the interior of \(K_2\), and the points
\[p_1, p_2, \ldots p_{i_3-1}\]
of the sequence \((p_\nu)\) all lie outside the sphere \(K_3\); the radius \(\varrho_3\) is obviously less than \(\frac{1}{4}\).

So we can see here a \emph{rule} for forming an infinite sequence of spheres
\[K_1, K_2, K_3, \ldots, K_\nu, \ldots,\]
linked to a definite sequence of whole numbers \(i_\nu\) that increase with their indices, so that we have:
\[1 < i_2 < i_3 < \ldots.\]
Each sphere \(K_\nu\) lies entirely in the interior of the preceding sphere \(K_{\nu-1}\).

The center \(p_{i_\nu}\) of the sphere \(K_\nu\) is defined by the condition that it be the first point of the sequence \((p_\nu)\) among all those that follow \(p_{i_{\nu-1}}\) and lie in the interior of the sphere \(K_{\nu-1}\); the radius \(\varrho_\nu\) of \(K_\nu\) is defined by the condition that it be the smaller of the two numbers:
\[\frac{1}{2}\sigma_{\nu-1} \text{ and } \frac{1}{2}(\varrho_{\nu-1} - \sigma_{\nu-1}),\]
where \(\sigma_{\nu-1}\) denotes the distance between the points \(p_{i_{\nu-1}}\) and \(p_{i_\nu}\).

The points \(p_1, p_2, \ldots p_{i_\nu-1}\) all lie outside the sphere \(K_\nu\); but there are infinitely many points of the sequence \((p_\nu)\) that \NFolio{A02}{412}lie in the interior of \(K_\nu\), since the center \(p_{i_\nu}\) is, as we have assumed, a limit point of \(P\). Since we obviously have
\[\varrho_\nu < \frac{1}{2^{\nu-1}},\]
the radii of the spheres \(K_\nu\) become infinitely small for \(\nu = \infty\), and since the spheres \(K_\nu\) are nested so that \(K_\nu\) lies in the interior of \(K_{\nu-1}\), which lies in the interior of \(K_{\nu-2}\), and so on, we conclude by a familiar principle that there is a point \(t\) that the centers \(p_{i_\nu}\) approach indefinitely, so that we have
\[\lim_{\nu=\infty} p_{i_\nu} = t.\]
The point \(t\) is therefore a \emph{limit point} of \(P\). But we can also be sure that \(t\) is not a \emph{point} belonging to \(P\): for if it were, we would have \(t = p_n\) for some value of the index \(n\), an \emph{impossible} equation, since \(t\) lies in the interior of the sphere \(K_\nu\), however large \(\nu\) may be, whereas we can take \(\nu\) large enough, namely \(\nu > n\), for \(p_n\) to lie outside the sphere \(K_\nu\).

So we have proved that \(P\) cannot be a \emph{perfect set}.

\emph{Proof of Theorem} \(B\).

Let \(\alpha\) be any given number of the \emph{first} or the \emph{second} number class. Whatever the set \(P\) may be, we have the following identity:
\[P^{(1)} \equiv \sum_{\alpha'} (P^{(\alpha')} - P^{(\alpha'+1)}) + P^{(\alpha)},\tag{1}\]
in which \(\alpha'\) runs through all positive whole numbers \emph{less} than \(\alpha\). The truth of this identity (1) follows easily from the general notion of the \emph{derived set} \(P^{(\alpha)}\) \emph{of order} \(\alpha\).

When \(\alpha\) is a number for which there is another number \(\underset{-1}{\alpha}\) that immediately precedes \(\alpha\), then \(P^{(\alpha)}\) is defined as the \emph{first derived set} of \(P^{(\underset{-1}{\alpha})}\); but when \(\alpha\) is a number (such as \(\omega\) or \(\omega^{\omega}\) or \(\omega^{\omega^{\omega}} + \omega^2\)) with no neighbor immediately preceding it, then \(P^{(\alpha)}\) is defined as the greatest common divisor of all the derived sets \(P^{(\alpha')}\) whose orders \(\alpha'\) are \emph{less} than \(\alpha\).

\NFolio{A02}{413}By the hypothesis of our theorem, \(P^{(\alpha)}\) vanishes, so here we have:
\[P^{(1)} \equiv \sum_{\alpha'} (P^{(\alpha')} - P^{(\alpha'+1)}).\]

The number of values of \(\alpha'\) is either finite or infinite according as \(\alpha\) belongs to the \emph{first} or the \emph{second} number class; but in the latter case the set of values of \(\alpha'\) is of the \emph{first} cardinality (cf. the definition of the second number class in \emph{Gr}. § 11).

Each term
\[(P^{(\alpha')} - P^{(\alpha'+1)})\]
is a set of points of the kind I call \emph{isolated sets} (see Annales math., \Go{en-f-M21a-51}{vol. 21, p. 51}). As I proved there, an \emph{infinite} and \emph{isolated} set is always of the \emph{first cardinality}. So the term
\[(P^{(\alpha')} - P^{(\alpha'+1)})\]
of our sum is a set that is either finite or of the \emph{first cardinality}. From this we easily conclude that \(P^{(1)}\) is also of the \emph{first cardinality}, and so \(P\) too is of the first cardinality, as is proved in the passage I just cited.

\emph{Proof of Theorem} \(C\).

Writing \(\Omega\) for the first number of the \emph{third} number class, we have the following identity, whatever the set \(P\) may be:
\[P^{(1)} \equiv \sum_{\alpha} (P^{(\alpha)} - P^{(\alpha+1)}) + P^{(\Omega)}, \tag{2}\]
where \(\alpha\) runs through all positive whole numbers of the \emph{first} and \emph{second} number classes.

The set \(P\), by the hypothesis of our theorem, is such that its first derived set \(P^{(1)}\) has the \emph{first cardinality}; so the derived sets \(P^{(\alpha)}\), which are all divisors of \(P^{(1)}\), have the same cardinality whenever they consist of infinitely many points.

Relying now on Theorem \(A\), proved above, we conclude that the difference
\[(P^{(\alpha)} - P^{(\alpha+1)})\]
\emph{cannot vanish as long as \(P^{(\alpha)}\) is not zero.}

\NFolio{A02}{414}So if all the derived sets \(P^{(\alpha)}\) were \emph{different} from zero, all the terms \((P^{(\alpha)} - P^{(\alpha+1)})\) in our sum on the right of equation (2) would be so too, and since the set of these \emph{terms} is of the \emph{second} cardinality (cf. \emph{Gr}. § 12), it would follow all the more that the set of points on the right of our equation (2) would have a cardinality \emph{not less} than the \emph{second}; this would contradict the hypothesis, by which the set \(P^{(1)}\) on the left of equation (2) is assumed to have the \emph{first} cardinality. The derived sets \(P^{(\alpha)}\) therefore cannot all be different from zero, so there are numbers \(\alpha\) of the \emph{first} or the \emph{second} number class such that we have:
\[P^{(\alpha)} \equiv 0.\]

Among these numbers \(\alpha\) there is a least one, as is easy to see.

On p. 31 of the paper “\emph{Gr}.” I also put forward a proposition about the case in which \(P^{(1)}\) is not of the first cardinality, and which, as I expressed it, is not quite right in its full generality. As I found at the time, there is, to be sure, only one decomposition:
\[P^{(1)} = R + S,\]
where \(S\) is a perfect set, but \(R\) is a set of the \emph{first} cardinality. If I go on from there to say that \(R\) is a reducible set, that is not correct as a general statement.

Mr. Bendixson of Stockholm, who has examined my proposition with notable success, has found that \(R\) is always such that, for a certain \(\gamma\) of the first or the second number class, we have the equation:
\[\mathfrak{D}(R, R^{(\gamma)}) = 0.\]

It follows from the communications Mr. Bendixson has been kind enough to send me that he has quite independently rediscovered what I worked out at the time on this subject, and that he has completed and corrected it along the lines indicated. At my request Mr. Bendixson has kindly written up his research for publication following this communication.

Halle, April 22, 1883.

\UnitStart{M23}{1}{1884a. Linear Point Manifolds, 6}{1}
\Source{Mathematische Annalen 23 (1884), pp. 453–488}
\NFolio{M23}{453}\ChapTitle{On Infinite Linear Point Manifolds.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle.}
\Center{(Continuation of the Article in \Go{en-f-M21b-545}{vol. XXI, p. 545}.)}
\Head{No. 6.}
\Head{\SecMark{M23-s15}{§ 15}§ 15.}
In no. 5 of this paper I stated certain theorems of set theory at various points for the sake of continuity, without going into their proofs at the time, because the plan of that communication called for treating other subjects in more detail. I will now try to fill the gaps thus left and give the missing proofs both in this number and in the next, which is to follow shortly. But I do not intend to stop there: I will also develop theorems that belong here but that in the earlier numbers either went unmentioned altogether or were not stated with the necessary precision.

I begin with the following simple and very general consideration.

Suppose an \(n\)-dimensional part \(H\) of a continuous flat space \(G_n\) extended in \(n\) dimensions contains a point set \(P\), where \(H\) can also be the entire space \(G_n\) itself. If we divide the part of space \(H\) by a definite but otherwise arbitrary law into a finite or infinite number of separate, internally connected, \(n\)-dimensional parts:
\[H_1, H_2, \ldots, H_\nu, \ldots\]
(whose \emph{totality}, if infinite, is always of the \emph{first cardinality}, by \Go{en-f-M20-117}{vol. XX, p. 117}, and can therefore be thought of in the form of that singly infinite sequence \((H_\nu)\)), and if the common boundaries of adjoining parts are duly \emph{assigned} (so that one and the same point of \(H\) belongs to \emph{one} and \emph{only one} of its parts \(H_\nu\)), then the point set \(P\) splits into a corresponding number of \emph{subsets:}
\[P_1, P_2, \ldots, P_\nu, \ldots,\]
\NFolio{M23}{454}where \(P_\nu\) is the \emph{part} of \(P\) all of whose points belong to the region \(H_\nu\); thus \(P_\nu\) can in some circumstances be \emph{zero}, if no point of \(P\) falls in the part of space \(H_\nu\).

Let us now use the letter \(\Upsilon\) to denote \emph{any property} or \emph{characteristic} that \emph{can} be ascribed to point sets within \(G_n\) \emph{and is subject only to the following assumptions:}

1) if \(P\) is any point set \emph{with the characteristic} \(\Upsilon\) lying in an \(n\)-dimensional part \(H\) of \(G_n\) that lies \emph{entirely within finite bounds}, and we divide the region \(H\) as discussed above, by any law, into a \emph{finite} number \(m\) of subregions:
\[H_1, H_2, \ldots, H_{m-1}, H_m,\]
so that \(P\) splits into the subsets
\[P_1, P_2, \ldots, P_{m-1}, P_m,\]
then \emph{the same characteristic} \(\Upsilon\) must also belong to \emph{at least one} of the subsets \(P_1,\penalty300  P_2,\penalty300  \ldots,\penalty300  P_{m-1},\penalty300  P_m\);

2) if \(P\) is any point set within \(G_n\) \emph{that has the characteristic} \(\Upsilon\) and \(Q\) is \emph{any} other point set within \(G_n\) that has \emph{no} point \emph{in common} with \(P\), then the set \(P + Q\) must \emph{always} have the characteristic \(\Upsilon\) \emph{as well}.

As the simplest example of a \emph{characteristic} of point sets with the character \(\Upsilon\), I give the characteristic of an infinite point set that it consists of \emph{infinitely many} points. This characteristic obviously satisfies the two assumptions \emph{just stated}. We now have the following theorem:

\Sp{Theorem} I. \emph{If \(H\) is any \(n\)-dimensional part of \(G_n\) lying entirely within finite bounds and \(P\) is a point set contained in \(H\) with the characteristic \(\Upsilon\), then there is at least one point \(g\) of \(H\) in such a position that, if \(K_n\) is any \(n\)-dimensional ball with center \(g\), the part of \(P\) that falls in the region \(K_n\) always has the characteristic \(\Upsilon\), however small the radius of the ball \(K_n\) is taken to be.}

To prove this theorem, divide the region \(H\), which lies \emph{entirely within finite bounds}, by any law into a \emph{finite} number of \(n\)-dimensional subregions, in each of which every distance between any two points is less than 1. It is easy to see that this can always be done. Of the corresponding subsets into which \(P\) thus splits, at least one must have the characteristic \(\Upsilon\) (by assumption 1)). Choose one of these subsets by a law and denote it by \(P_{(1)}\); we call the corresponding part of \(H\) in which \(P_{(1)}\) lies \(H_{(1)}\).

\NFolio{M23}{455}Now likewise divide the region \(H_{(1)}\) by any \emph{law} into a \emph{finite} number of \(n\)-dimensional subregions, in each of which all distances are less than \(\frac{1}{2}\). Of the corresponding subsets into which \(P_{(1)}\) thus splits, choose by a law \emph{one} with the characteristic \(\Upsilon\); we call it \(P_{(2)}\), and the corresponding part of \(H_{(1)}\) in which \(P_{(2)}\) lies we call \(H_{(2)}\). We continue in this way and get, by a law, an \emph{infinite} sequence of \(n\)-dimensional subregions
\[H_{(1)}, H_{(2)}, \ldots, H_{(\nu-1)}, H_{(\nu)}, \ldots,\]
each of which is contained in those before it, and in which all distances occurring in \(H_{(\nu)}\) are less than \(\frac{1}{\nu}\). At the same time we have, by a law, an infinite sequence of point sets:
\[P_{(1)}, P_{(2)}, \ldots, P_{(\nu-1)}, P_{(\nu)}, \ldots,\]
each of which is a part of the preceding one and always has the characteristic \(\Upsilon\); \(P_{(\nu)}\) is the part of \(P\) all of whose points belong to the region \(H_{(\nu)}\).~---

By a familiar theorem of arithmetical analysis there is now a \emph{quite definite} point \(g\) of \(H\) that belongs \emph{to all} the subregions \(H_{(\nu)}\) \emph{at once}, and \emph{from this} it is easy to see that this point \(g\) is \emph{situated} as described in our theorem.

Let me point out that the method of proof used here, which could hardly be replaced by a substantially different one, is very old at its core. More recently it is found, among other places, in certain number-theoretic investigations by Lagrange, Legendre, and Dirichlet, in Cauchy’s \emph{Cours d'analyse} (Note troisième), and in some papers by Weierstrass and Bolzano. It does not seem right to me, then, to attribute it chiefly or exclusively to Bolzano, as has lately become the fashion.

It should also be noted that some geometers attack our method of proof. The arguments they use are exceedingly subtle; they have disconcerted, intimidated, and confused many to whom upholding the proof would have been of the greatest importance. The objections that have been raised, however, are not new in substance; they bear the closest resemblance to the paralogisms that Zeno of Elea used to call into question the possibility of motion or the multiplicity of things (cf. Aristotle, Physik VI, 9). Such things can be found in almost every age. In the seventeenth century, for example, there lived in \Sp{Paris} a certain Chevalier \NFolio{M23}{456}de Méré whose \Sp{sophisms}, along with other causes, helped put one of the greatest minds of France, Pascal, off mathematics altogether. Very interesting details can be found in Bayle’s Dictionnaire historique et critique, in the article on Zeno of Sidon (a pupil of Apollodorus, not to be confused with Zeno of Elea). This Epicurean philosopher became famous for a work in which he attacked the validity of mathematical proofs. He thus appears as a forerunner of a school that nowadays calls itself “\Sp{metamathematics}.” The Stoic Posidonius wrote a work against him to refute his attacks on mathematics. Both books have been lost.

\ShortRule
The point sets of the \emph{first} cardinality form a very broad \emph{class}; in nos. 1–4 I also called them \emph{countable} sets. This last expression \emph{can}, to be sure, still be kept in the narrower sense to distinguish these sets from those of \emph{higher} cardinality. But I \emph{showed} and \emph{emphasized} in no. 5 (\Go{en-f-M21b-550}{vol. XXI, p. 550}) that strictly speaking one can \emph{always} say of sets of the \emph{second}, \emph{third}, or \emph{higher} cardinality that they too are \emph{countable}. The only \emph{difference} is that while sets of the \emph{first} cardinality can be counted off only \emph{by} (\emph{with the help of}) numbers of the \emph{second} number class, the \emph{counting off} of sets of the \emph{second} cardinality can be done \emph{only by} numbers of the \emph{third} number class, that of sets of the \emph{third} cardinality \emph{only by} numbers of the \emph{fourth} number class, and so on.

If, \emph{for example}, we think of the totality \((\varphi)\) of all rational numbers that are \(\geqq 0\) and \(\leqq 1\) as put into the form of a singly infinite sequence by the law given in Borchardt’s J., \Go{en-f-C84-250}{vol. 84, p. 250}:
\[(\varphi_1, \varphi_2, \ldots, \varphi_\nu, \ldots),\]
then in this form it is a “\emph{well-ordered set}” whose \emph{enumeral} (by the definitions in Annalen, \Go{en-f-M21b-548}{vol. XXI, p. 548} and p. 576) is \emph{equal} to \(\omega\).

But if we write the same totality, say, in the two other \emph{forms of well-ordered} sets:
\[\begin{gathered} (\varphi_2, \varphi_3, \ldots, \varphi_{\nu+1}, \ldots, \varphi_1), \\ (\varphi_1, \varphi_3, \ldots, \varphi_{2\nu-1}, \ldots, \varphi_2, \varphi_4, \ldots, \varphi_{2\nu}, \ldots),\end{gathered}\]
then in \emph{relation} to these forms its \emph{enumerals} are \(\omega + 1\) and \(2\omega\), in that order. And if \(\alpha\) is \emph{any} number of the \emph{second} number class, we can think of countlessly many \emph{well-ordered} sets which in their \emph{membership} agree completely and coincide with the totality \((\varphi)\), but in their \emph{form} have the \emph{prescribed} number \(\alpha\) as their \emph{enumeral}.

\NFolio{M23}{457}Rearranging a \emph{well-ordered} set, as I repeatedly pointed out in no. 5 because of its importance, does \emph{not} change its \emph{cardinality}, but it can change its \emph{enumeral}.

In exactly the same way, any set \((\psi)\) of the \emph{second cardinality can first} be put into the form of a well-ordered set:
\[(\psi_\omega, \psi_{\omega+1}, \ldots, \psi_\alpha, \ldots),\]
where \(\alpha\) is to take all the numerical values of the \emph{second} number class. In \emph{this} form its \emph{enumeral} is equal to \(\Omega\), where \(\Omega\) is the \emph{first}, that is, the \emph{least} number of the \emph{third} number class. But if \(\mathrm{A}\) is \emph{any} \emph{prescribed} number of the \emph{third} number class, the \emph{same} set \((\psi)\) can also be put in countlessly many ways into the form of a \emph{well-ordered set} that is counted off \emph{by} the number \(\mathrm{A}\), and so on.~---

The \emph{question} of \emph{which} rearrangements of a well-ordered set \emph{change} its enumeral and which \emph{do not} has a simple answer: the rearrangements that leave the enumeral \emph{unchanged} are those and only those that can be reduced to a finite or infinite set of transpositions, that is, \emph{interchanges of two elements at a time.}~---

I will now state two theorems about point sets of the \emph{first} cardinality that are often used in set theory:

\Sp{Theorem} II. \emph{If a point set \(P\) spread through the infinite space \(G_n\) is such that, for any part \(H\) of \(G_n\) lying entirely within finite bounds, the part of \(P\) belonging to \(H\) is finite or has the \Sp{first} cardinality, then \(P\) itself also has the first cardinality (unless \(P\) is finite).}

There are various ways to prove this by dividing \(G_n\) into an infinite number of separate \(n\)-dimensional parts:
\[H_1, H_2, \ldots, H_\nu, \ldots,\]
each of which lies entirely within finite bounds. This splits \(P\) into an infinite number of subsets:
\[P_1, P_2, \ldots, P_\nu, \ldots;\]
since each of these is either finite or of the first cardinality, the same is true when they are gathered together, and this is nothing other than \(P\). (See \Go{en-f-M20-117}{vol. XX, p. 117}, top.)

\Sp{Theorem} III. \emph{Let \(Q\) be any point set within \(G_n\), \(Q^{(1)}\) its first derived set, and \(R\) a point set that has no point in common with \(Q\) or with \(Q^{(1)}\) and is furthermore such that if \(H\) is any part of \(G_n\) containing no points of \(Q\) or \(Q^{(1)}\), then the part of \(R\) belonging to the region \(H\)} \NFolio{M23}{458}\emph{is finite or has the first cardinality. Then \(R\) itself is finite or of the first cardinality.}

\Sp{Proof}. Let \(\varrho\) be any positive quantity. With each point \(q\) of \(\mathfrak{M}(Q, Q^{(1)})\) as center, think of an \(n\)-dimensional ball \(K(q, \varrho)\), counting its \((n - 1)\)-dimensional boundary as part of it. All these balls \(K(q, \varrho)\) may partly overlap, but \emph{taken together} they determine a \emph{certain} connected or disconnected \(n\)-dimensional part of the space \(G_n\). In the language of no. 2 of this paper, Annalen, \Go{en-f-M17-355}{vol. XVII, p. 355}, this part is the \emph{least common multiple} of all \(K(q, \varrho)\) for fixed \(\varrho\), in symbols \(\mathfrak{M}(K(q, \varrho))\). We will call it \(\Pi(\varrho)\), and the difference \(G_n - \Pi(\varrho)\) we will call \(H(\varrho)\). Then \(H(\varrho)\) contains no points of \(Q\) or of \(Q^{(1)}\); if \(\varrho' < \varrho\), then \(H(\varrho)\) is always a part of \(H(\varrho')\).

Under some circumstances \(H(\varrho)\) can be zero. But in our case, where \(R\) is not zero and has no points in common with either \(Q\) or \(Q^{(1)}\), we see that when \(\varrho\) is reduced below a certain bound, \(H(\varrho)\) is a nonzero, \(n\)-dimensional part of \(G_n\) whose \emph{boundary}, by its definition, is not to be counted as belonging to it.

We see further that if \(r\) is \emph{any} point of \(R\), then by making \(\varrho\) sufficiently small we can always make this point \(r\) belong to the region \(H(\varrho)\). For since \(R\) has no point in common with \(Q\) and \(Q^{(1)}\), points of \(Q\) cannot come arbitrarily close to \(r\). So if we denote by \(\varepsilon(r)\) the greatest \emph{lower} bound of the distances between \(r\) and the points of \(Q\), \emph{then \(\varepsilon(r)\) is not zero.}

If we now take \(\varrho < \varepsilon(r)\), the point \(r\) must lie outside the region \(\Pi(\varrho)\) and thus belong to the region \(H(\varrho)\). Consider now the following infinite sequence of regions of space:
\[\begin{gathered} H(1), \quad \left(H\left(\frac{1}{2}\right) - H(1)\right), \quad \left(H\left(\frac{1}{3}\right) - H\left(\frac{1}{2}\right)\right), \ldots, \\ \left(H\left(\frac{1}{\nu}\right) - H\left(\frac{1}{\nu - 1}\right)\right), \ldots. \end{gathered}\]
By what we have just proved, every point \(r\) of \(R\) will belong to one \emph{quite definite} region in this sequence. The part \(R_\nu\) of \(R\) that belongs to any term of this sequence,
\[\left(H\left(\frac{1}{\nu}\right) - H\left(\frac{1}{\nu - 1}\right)\right),\]
is, since the region
\[H\left(\frac{1}{\nu}\right) - H\left(\frac{1}{\nu - 1}\right)\]
\NFolio{M23}{459}contains no point of \(Q\) or \(Q^{(1)}\), \emph{finite} or of the \emph{first cardinality}, by the \emph{hypothesis} of our theorem. Consequently \(R\) too, that is, the totality of the points of \(R_1,\penalty300  R_2,\penalty300  \ldots,\penalty300  R_\nu,\penalty300  \ldots\), is \emph{finite} or \emph{of the first cardinality.} Which was to be proved.

\Head{\SecMark{M23-s16}{§ 16}§ 16.}
\Sp{Theorem} A\Fn{See Acta math., vol. II, p. 409.}. \emph{A point set \(P\) contained in a continuous, \(n\)-dimensional region \(G_n\) can never, if it is of the \Sp{first} cardinality, be a \Sp{perfect} point set.}

\Sp{Proof}. By a \emph{perfect} point set in a continuous region \(G_n\) I mean a set \(S\) such that its \emph{first derived set} \(S^{(1)}\) is entirely identical with it, so that:
\[S^{(1)} \equiv S.\]
Consequently \emph{every} higher derived set \(S^{(\alpha)}\) of \(S\) is also identical with \(S\).

If, then, \(s\) is \emph{any} \emph{point} of a \emph{perfect} set \(S\), then \(s\) is at the same time a \emph{limit point} of \(S\); and if \(s'\) is \emph{any} \emph{limit point} of \(S\), that is, any \emph{point} of \(S^{(1)}\), then \(s'\) is at the same time a \emph{point belonging to \(S\).}~---

With this in mind, let \(P\) be any point set of the \emph{first cardinality} within the region \(G_n\). We can then think of all the points \(p\) of \(P\) as put in the form
\[p_1, p_2, \ldots, p_\nu, \ldots\]
of a singly infinite sequence \((p_\nu)\). To show now that \(P\) \emph{cannot} be a \emph{perfect} set, we will assume that \emph{every} point \(p_\nu\) of \(P\) is a \emph{limit point} of \(P\) and \emph{then prove} that there must always be certain other \emph{limit points} \(p'\) of \(P\) that are not also \emph{points} of \(P\), or, what comes to the same thing, that coincide with none of the points \(p_\nu\). This will prove our theorem in full; for if \(P\) were a \emph{perfect} set, then \emph{not only} would every point \(p_\nu\) of \(P\) have to be a \emph{limit point} of \(P\), but conversely \emph{every limit point} \(p'\) of \(P\) would also have to be a point \(p_\nu\) belonging to \(P\).

Take \(p_1\) as the center of a \emph{spherical figure} of \((n - 1)\) dimensions within \(G_n\) and give it the radius \(\varrho_1 = 1\); we will denote this spherical figure by \(K_1\). Of all the points of the sequence \((p_\nu)\) that follow \(p_1\), let \(p_{i_2}\) be the first (that is, the one with the least index) that falls in the \emph{interior} of the sphere \(K_1\). There must be countlessly many such points in the sequence \((p_\nu)\), because by our assumption above \(p_1\) is a limit point of the set \((p_\nu)\).

\NFolio{M23}{460}We denote the \emph{distance} between the two points \(p_1\) and \(p_{i_2}\) by \(\sigma_1\), and take \(p_{i_2}\) as the center of a \emph{second} sphere \(K_2\), whose radius \(\varrho_2\) is determined by the condition that it be \emph{equal} to the \emph{smaller} of the two quantities:
\[\frac{1}{2} \sigma_1 \text{ and } \frac{1}{2} (\varrho_1 - \sigma_1).\]

The sphere \(K_2\) then lies \emph{entirely} in the \emph{interior} of \(K_1\), and the points \(p_1,\penalty300  p_2,\penalty300  \ldots,\penalty300  p_{i_2-1}\) of the sequence \((p_\nu)\) obviously all lie \emph{outside} the sphere \(K_2\). We point out further that the radius \(\varrho_2\) of \(K_2\) is less than \(\frac{1}{2}\).

Likewise, let \(p_{i_3}\) be the first of the points in the sequence \((p_\nu)\) following \(p_{i_2}\) that falls in the \emph{interior} of the sphere \(K_2\). There are, in fact, infinitely many points of \((p_\nu)\) that fall in the interior of the sphere \(K_2\), because the center \(p_{i_2}\) of \(K_2\) is assumed to be a \emph{limit point} of the set \((p_\nu)\). We denote the \emph{distance} between the two points \(p_{i_2}\) and \(p_{i_3}\) by \(\sigma_2\) and take \(p_{i_3}\) as the \emph{center} of a \emph{third sphere} \(K_3\), whose radius \(\varrho_3\) is the \emph{smaller} of the two quantities:
\[\frac{1}{2} \sigma_2 \text{ and } \frac{1}{2} (\varrho_2 - \sigma_2).\]
The sphere \(K_3\) then falls \emph{entirely} in the \emph{interior} of the sphere \(K_2\), and the points
\[p_1, p_2, \ldots, p_{i_3-1}\]
of the sequence \((p_\nu)\) all lie \emph{outside} the sphere \(K_3\); the radius \(\varrho_3\) of \(K_3\) is obviously less than \(\frac{1}{4}\).

The \emph{law already apparent from this} gives an \emph{infinite} sequence of spheres:
\[K_1, K_2, \ldots, K_\nu, \ldots,\]
which is related to a definite infinite sequence of \emph{increasing whole} numbers:
\[1 < i_2 < i_3 < \cdots < i_\nu < i_{\nu+1} < \cdots.\]

Each sphere \(K_\nu\) falls \emph{entirely} in the \emph{interior} of the preceding sphere \(K_{\nu-1}\).

The \emph{center} \(p_{i_\nu}\) of the sphere \(K_\nu\) is defined as the first point in the sequence \((p_\nu)\) \emph{that follows \(p_{i_{\nu-1}}\)} and lies in the interior of the sphere \(K_{\nu-1}\) (noting again that \(p_{i_{\nu-1}}\), the center of \(K_{\nu-1}\), is a \emph{limit point} of \(P\)); the radius \(\varrho_\nu\) of the sphere \(K_\nu\) is defined as the \emph{smaller} of the two quantities:
\[\frac{1}{2} \sigma_{\nu-1} \text{ and } \frac{1}{2} (\varrho_{\nu-1} - \sigma_{\nu-1}),\]
where \(\sigma_{\nu-1}\) is the \emph{distance} between the two points \(p_{i_{\nu-1}}\) and \(p_{i_\nu}\).

\NFolio{M23}{461}The points \(p_1,\penalty300  p_2,\penalty300  \ldots,\penalty300  p_{i_\nu-1}\) fall \emph{outside} the sphere \(K_\nu\), as is easy to see, and we have:
\[\varrho_\nu \leqq \frac{1}{2^{\nu-1}}.\]
Thus the radii of the spheres \(K_\nu\) \emph{become infinitely small as \(\nu\) increases}. From this, and because \(K_\nu\) always falls \emph{entirely} in the interior of \(K_{\nu-1}\), it follows by a familiar fundamental theorem of the theory of magnitudes that the centers \(p_{i_\nu}\) of the spheres \(K_\nu\) converge as \(\nu\) increases to a definite limit point, which we will call \(p'\), so that:
\[\lim_{\nu=\omega} (p_{i_\nu}) = p'.\]
Obviously \(p'\) is a \emph{limit point} of \(P\), because the points \(p_{i_\nu}\) all belong to \(P\). On the other hand, we can see that \(p'\) \emph{cannot belong to \(P\) as one of its points}; for otherwise, for some value of the index \(n\), the equation
\[p' = p_n\]
would hold. It is \emph{impossible}, because \(p'\) lies in the \emph{interior} of the spheres \(K_\nu\) no matter how large \(\nu\) is, whereas \(p_n\) lies \emph{outside} the spheres \(K_\nu\) as soon as we take \(\nu > n\).

In this way we have shown that a point set \(P\) of the \emph{first cardinality can never} be a \emph{perfect} set.

\Sp{Theorem} B. \emph{If \(\alpha\) is any number of the \Sp{first} or \Sp{second} number class and \(P\) is a point set within \(G_n\) such that}
\[P^{(\alpha)} \equiv 0,\]
\emph{then both \(P^{(1)}\) and \(P\) are of the first cardinality, unless \(P\) or \(P^{(1)}\), as the case may be, is a finite set.}

\Sp{Proof}. The \emph{first} derived set of a point set \(P\) is a definite new set \(P^{(1)}\), namely the set of \emph{all} limit points of \(P\). By the \emph{second} derived set \(P^{(2)}\) of \(P\) we meant the \emph{first} derived set of \(P^{(1)}\), and in general by the \(\nu\)th derived set \(P^{(\nu)}\) the \emph{first} derived set of \(P^{(\nu-1)}\).

The derived set \(P^{(2)}\), as is easy to see, is always contained with all its points in \(P^{(1)}\), and in general \(P^{(\nu)}\) is a \emph{part} of all the derived sets \(P^{(1)},\penalty300  P^{(2)},\penalty300  \ldots,\penalty300  P^{(\nu-1)}\) that precede it.

But we also saw that the \emph{formation of the concept of derived sets of different orders, so important for investigating the nature of a point set \(P\),} \emph{by no means} ends with the derived sets just mentioned, which have a \emph{finite} ordinal number \(\nu\). Rather, it is in general \emph{necessary} to consider sets \emph{derived} from \(P\) that can \emph{naturally} be understood as derived sets of the set \(P\) whose \emph{orders} are characterized by definite \NFolio{M23}{462}\emph{transfinite} numbers of the \emph{second} or \emph{third} number class, and so on.

In fact, though, as the theorems that follow will make unmistakably clear, for point sets within any region \(G_n\), strictly speaking only those \emph{derived sets} whose ordinal number belongs to the \emph{first} or \emph{second} number class play a part. For we have the \emph{most remarkable fact} that for \emph{every} point set \(P\), \emph{starting at a certain ordinal number \(\alpha\)} belonging to the \emph{first} or \emph{second} number class, but to \emph{no} higher number class, the derived set \(P^{(\alpha)}\) becomes either 0 or a \emph{perfect} set. It follows that the derived sets of order higher than \(\alpha\) are all identical with the derived set \(P^{(\alpha)}\), so that it is \emph{unnecessary} to consider them.

Nevertheless, we can define formally (that is, conceptually) derived sets of a point set \(P\) whose ordinal numbers belong to \emph{arbitrarily high} number classes, provided these number classes have already been duly defined. --- The concepts of the derived sets with \emph{transfinite} ordinal numbers arise \emph{successively in the same sequence as the transfinite numbers themselves.}

First we get:
\[P^{(\omega)} \equiv \mathfrak{D}(P^{(1)}, P^{(2)}, \ldots, P^{(\nu)}, \ldots),\]
where the symbol \(\mathfrak{D}\) has the meaning I gave it in \Go{en-f-M17-355}{vol. XVII, p. 355}.

We then get \(P^{(\omega+1)}\) as the first derived set of \(P^{(\omega)}\), \(P^{(\omega+2)}\) as the first derived set of \(P^{(\omega+1)}\), and so on. If \(\gamma\) is \emph{any transfinite} number of the \emph{second} or a \emph{higher} number class, the concept of \(P^{(\gamma)}\) is based on the concepts of the derived sets of \emph{lower} order than \(\gamma\) as follows: if \(\gamma\) is a transfinite number of the \emph{first} kind, that is, a number with a \emph{next smaller} neighbor, which we call \(\gamma_{-1}\), then \(P^{(\gamma)}\) is defined as the \emph{first derived set} of \(P^{(\gamma_{-1})}\). If, on the other hand, \(\gamma\) is a transfinite number of the \emph{second} kind, that is, a number that has \emph{no immediately preceding} neighbor in the sequence of whole numbers (like the numbers \(\omega\), \(\omega^\omega\), or \(\omega^{\omega^\omega} + \omega^2\), for example), then \(P^{(\gamma)}\) is defined by the formula:
\[P^{(\gamma)} \equiv \mathfrak{D}(P^{(1)}, P^{(2)}, \ldots, P^{(\gamma')}, \ldots),\]
in which \(\gamma'\) is to take all whole-number values \emph{less} than \(\gamma\).

Thus every \(P^{(\gamma)}\) is a definite \emph{part} of \(P^{(\gamma')}\) if \(\gamma' < \gamma\), so that under this last assumption the difference
\[P^{(\gamma')} - P^{(\gamma)}\]
likewise means a definite point set contained in \(P^{(1)}\), namely the set that remains when \NFolio{M23}{463}we remove from \(P^{(\gamma')}\) all the points belonging to the set \(P^{(\gamma)}\).

It follows at once from these explanations that the following equation holds for every number \(\gamma\), whether finite or suprafinite:
\[P^{(1)} \equiv \sum_{\gamma'} (P^{(\gamma')} - P^{(\gamma'+1)}) + P^{(\gamma)}, \tag{1}\]
where \(\gamma'\) denotes a variable index that is to take all whole-number values from 1 on that are less than the \emph{given} number \(\gamma\).~---

With all this in place, let \(\alpha\) be any whole number of the \emph{first} or \emph{second} number class, and \(P\) a point set such that:
\[P^{(\alpha)} \equiv 0.\]

We are to show that \(P^{(1)}\) and hence also \(P\) (cf. \Go{en-f-M21a-53}{vol. XXI, p. 53}) are of the \emph{first} cardinality.

To this end we apply formula (1) above with \(\gamma = \alpha\) and get:
\[P^{(1)} \equiv \sum_{\alpha'} (P^{(\alpha')} - P^{(\alpha'+1)}),\]
where \(\alpha'\) is a variable index that is to run through all whole numbers from 1 on that are \emph{less} than \(\alpha\).

The term \(P^{(\alpha)}\) that would otherwise be added on the \emph{right}-hand side drops out here, since it is \emph{assumed} to equal 0.

\emph{Each} term of our sum on the right,
\[P^{(\alpha')} - P^{(\alpha'+1)},\]
forms an \emph{isolated} set (cf. \Go{en-f-M21a-51}{vol. XXI, p. 51}) and is \emph{therefore}, as was shown in the place just cited, of the \emph{first cardinality} if it consists of infinitely many points.

The \emph{totality of all} the terms of our sum is likewise (if it is not \emph{finite}) of the \emph{first} cardinality, because by the definition of the \emph{second} number class the totality of all numbers \(\alpha'\) less than a \emph{definite} transfinite number \(\alpha\) of the second number class has the \emph{first} cardinality. (See \Go{en-f-M21b-579}{vol. XXI, p. 579}.)

If we bear in mind the theorem cited at the top of p. 117, vol. XX, it follows at once from what we have just said that \(P^{(1)}\) and hence also \(P\) are of the \emph{first cardinality}, unless these sets consist of a \emph{finite} number of points.~---

\Sp{Theorem} C. \emph{If \(P\) is a point set within \(G_n\) such that its \Sp{first} derived set \(P^{(1)}\) is of the \Sp{first} cardinality, then there are always numbers \(\gamma\) of the \Sp{first} or \Sp{second}} \NFolio{M23}{464}\emph{number class such that \(P^{(\gamma)}\) becomes zero, and among all such numbers \(\gamma\) there is a least \(\alpha\).}

In formula (1) of \Go{en-M23-s16}{§ 16}, set \(\gamma = \Omega\), where \(\Omega\) is understood to be the \emph{least} number of the \emph{third} number class. (See \Go{en-f-M21b-582}{vol. XXI, p. 582}.)

We then have:
\[P^{(1)} \equiv \sum_{\gamma} (P^{(\gamma)} - P^{(\gamma+1)}) + P^{(\Omega)}, \tag{2}\]
where the letter \(\gamma\) runs through \emph{all} numbers of the \emph{first} and \emph{second} number classes.

Our theorem assumes that \(P^{(1)}\) is of the \emph{first} cardinality. Consequently, all the higher derived sets \(P^{(\gamma)}\), \emph{since} they are \emph{contained} in \(P^{(1)}\), are likewise of the first cardinality unless they consist of a \emph{finite} number of points. Thus the difference
\[(P^{(\gamma)} - P^{(\gamma+1)})\]
can become zero only if \(P^{(\gamma)}\) and hence also \(P^{(\gamma+1)}\) become zero; for otherwise \(P^{(\gamma)}\) would, by
\[P^{(\gamma)} \equiv P^{(\gamma+1)},\]
be a \emph{perfect} set, which would contradict \emph{Theorem A}.

If, then, all the derived sets \(P^{(\gamma)}\) were nonzero, however high we took \(\gamma\) within the \emph{first} or \emph{second} class, then all the terms
\[(P^{(\gamma)} - P^{(\gamma+1)})\]
in the sum on the right of our equation (2) would be nonzero as well.

The totality of \emph{all} these terms, or, what comes to the same thing, the totality of all the \emph{whole} numbers of the \emph{first} and \emph{second} number classes taken together, has the \emph{second} cardinality. (See \Go{en-f-M21b-579}{vol. XXI, p. 579} ff.) On the right-hand side of our equation (2) we would thus have a point set whose cardinality would certainly be \emph{higher} than that of the left-hand side of the equation, which by assumption has the \emph{first} cardinality.

So the assumption that all the derived sets \(P^{(\gamma)}\) (with \(\gamma\) understood as a number of the \emph{first} or \emph{second} class) are nonzero leads to an \emph{obvious} contradiction of the assumption that \(P^{(1)}\) has the first cardinality.

There \emph{must} therefore be numbers \(\gamma\) of the \emph{first} or \emph{second} number class such that:
\[P^{(\gamma)} \equiv 0,\]
and among all such numbers \(\gamma\) there must be a least \(\alpha\), by the \emph{general} theorem that in every \emph{totality defined in any way} \NFolio{M23}{465}of whole numbers belonging to the first or second (or even a higher) number class there must be a \emph{minimum}, that is, a number \emph{less} than all the other numbers of that totality. (See \Go{en-f-M21b-581}{vol. XXI, p. 581}.)

\Sp{Theorem} D. \emph{If \(P\) is a point set within \(G_n\) such that its first derived set \(P^{(1)}\) has a cardinality higher than the first, then there are always points that belong at once to all the derived sets \(P^{(\alpha)}\), where \(\alpha\) is any number of the first or second number class. The totality of all these points, which is nothing other than \(P^{(\Omega)}\), is always a perfect point set.}

\Sp{Proof}. That under the assumption about \(P^{(1)}\) there are always such points, belonging to all the derived sets \(P^{(\alpha)}\) at once, follows from Theorem I in \Go{en-M23-s15}{§ 15} if we also take Theorem B of this section into account. By the latter, \(P\) has the characteristic that all its derived sets \(P^{(\alpha)}\) are \emph{nonzero}, however high we take \(\alpha\) in the second number class. This characteristic of \(P\) satisfies \emph{both} assumptions for a characteristic denoted in Theorem I by the letter \(\Upsilon\). By that theorem, then, there is \emph{at least} one point, which we will call \(s\), in such a position that if we take it as the center of a ball \(K(\varrho)\) with radius \(\varrho\), the \emph{part} \(P(\varrho)\) of \(P\) that falls in this ball likewise has the characteristic that all its derived sets \(P^{(\alpha)}(\varrho)\) are nonzero, however small \(\varrho\) is chosen. So if \(\alpha\) is any whole number belonging to the first or second number class, then (since \(P^{(\alpha)}(\varrho)\) is a part of \(P^{(\alpha)}\), and so there are points of \(P^{(\alpha)}\) arbitrarily close to \(s\)) \(s\) is a \emph{limit point} of \(P^{(\alpha)}\), hence a \emph{point} of \(P^{(\alpha+1)}\); but \(P^{(\alpha+1)}\) is a part of \(P^{(\alpha)}\), and so \(s\) is also a point of \(P^{(\alpha)}\). The point \(s\) thus belongs to all the derived sets \(P^{(\alpha)}\) at once.

If we now consider the totality \(S = P^{(\Omega)}\) of all the points \(s\) that belong to all the derived sets \(P^{(\alpha)}\) at once, we readily see that this totality \(S\) forms a perfect set. Indeed, every point \(s\) of \(S\) must be a limit point of \(S\). If it were not, we could place a ball \(K(\varrho, s)\) about \(s\) as center with radius \(\varrho \leqq \varepsilon\) small enough that the part \(P^{(1)}(\varrho, s)\) of \(P^{(1)}\) belonging to this ball has a derived set \(P^{(\Omega)}(\varrho, s)\) consisting of the single point \(s\). Let \(\varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots,\penalty300  \varepsilon_\nu,\penalty300  \cdots\) be a sequence of decreasing quantities that become arbitrarily small, all less than \(\varepsilon\), so that we can give the \(\varrho\) just mentioned the successive values \(\varepsilon,\penalty300  \varepsilon_1,\penalty300  \varepsilon_2,\penalty300  \cdots,\penalty300  \varepsilon_\nu,\penalty300  \cdots\). Then we have: \NFolio{M23}{466}\[\begin{aligned} P^{(1)}(\varepsilon, s) \equiv s &+ (P^{(1)}(\varepsilon, s) - P^{(1)}(\varepsilon_1, s)) + (P^{(1)}(\varepsilon_1, s) - P^{(1)}(\varepsilon_2, s)) + \cdots \\ &+ (P^{(1)}(\varepsilon_{\nu-1}, s) - P^{(1)}(\varepsilon_\nu, s)) + \cdots. \end{aligned} \tag{3}\]

Each of the individual terms on the right side is now finite or of the first cardinality; for the set
\[P^{(1)}(\varepsilon_{\nu-1}, s) - P^{(1)}(\varepsilon_\nu, s) = Q_\nu\]
is such that \(Q_\nu^{(\Omega)}\) is zero, since otherwise points of \(S\) other than \(s\) would also fall in the interior of the balls \(K(\varrho, s)\) \((\varrho \leqq \varepsilon)\). Thus, by what has been proved, \(Q_\nu\) cannot have a cardinality higher than the \emph{first.}

By (3), then, \(P^{(1)}(\varepsilon, s)\) would also have a cardinality no higher than the first. But by Theorem C this is incompatible with \(P^{(\Omega)}(\varepsilon, s)\) being nonzero, namely equal to \(s\).

We see, therefore, that every point \(s\) of \(S\) is a \emph{limit point} of \(S\).

But every limit point \(s'\) of \(S\) is also a point of \(S\), because \(P^{(\Omega+1)}\) is a part of \(P^{(\Omega)}\).

This shows that \(S = P^{(\Omega)}\) is a \emph{perfect} set.

\Sp{Theorem} E. \emph{If \(P\) is a point set within \(G_n\) such that its first derived set \(P^{(1)}\) has a cardinality higher than the first, and \(S = P^{(\Omega)}\) is the perfect set whose existence is asserted in Theorem D, then the difference}
\[R \equiv P^{(1)} - S\]
\emph{is always a point set of at most the first cardinality. Thus we can always, and in only one way, split \(P^{(1)}\) into two parts \(R\) and \(S\), so that:}
\[P^{(1)} \equiv R + S,\]
\emph{where \(S\) is a perfect point set and \(R\) is a point set that is either finite or of the first cardinality.}

\Sp{Proof}. To see that this theorem is true, we need only apply Theorem III in \Go{en-M23-s15}{§ 15} and the theorem just proved, Theorem D. For by its meaning \(R\) has \emph{no} point in common with \(S\) and hence, since \(S^{(1)} \equiv S\), no point in common with \(S^{(1)}\) either.

If, further, we consider any continuous part \(H\) of \(G_n\) that contains no point of \(S\) and hence none of \(S^{(1)} \equiv S\) either, then the subset of \(R\) belonging to the region \(H\), which we will call \(\bar{R}\), must be finite or of the first cardinality. For if \(\bar{R}\) were of a cardinality higher than the first, then by Theorem \emph{D} the set \(\bar{R}^{(\Omega)}\) would be nonzero. And so, since \(\bar{R}\) is a part of \(P^{(1)}\) and consequently \NFolio{M23}{467}\(\bar{R}^{(\Omega)}\) is a part of \(P^{(\Omega)} \equiv S\), points of the set \(S\) would lie in the region \(H\), which by our assumption is not the case.

Thus all the assumptions made in Theorem III in \Go{en-M23-s15}{§ 15} about the set denoted there by the same letter \(R\) hold for our set \(R\): we need only put our set \(S\) in place of the set denoted there by \(Q\).

With the help of Theorem III, \Go{en-M23-s15}{§ 15}, we therefore conclude that our set \(R\) is at most of the \emph{first} cardinality, which was to be proved.

\Sp{Theorem} F. \emph{If \(P\) is any point set within \(G_n\) such that its first derived set \(P^{(1)}\) has a cardinality higher than the first, then there is always a least number \(\alpha\) belonging to the first or second number class such that:}
\[P^{(\alpha)} \equiv P^{(\alpha+1)},\]
\emph{and consequently already the \(\alpha\)th derived set of \(P\), that is, \(P^{(\alpha)}\), is equal to the perfect set \(P^{(\Omega)} \equiv S\).}

\Sp{Proof}. By what precedes, we have:
\[P^{(1)} \equiv R + S,\]
where \(R\) is of the \emph{first} cardinality and \(S\) is equal to the perfect set \(P^{(\Omega)}\).

But by formula (2) of this section we also have:
\[P^{(1)} \equiv \sum_{\gamma} (P^{(\gamma)} - P^{(\gamma+1)}) + P^{(\Omega)}.\]

If we compare these two expressions for \(P^{(1)}\) and bear in mind that \(P^{(\Omega)} \equiv S\), we get the expression for \(R\):
\[R \equiv \sum_{\gamma} (P^{(\gamma)} - P^{(\gamma+1)}), \tag{4}\]
where the letter \(\gamma\) is to run through \emph{all} numbers of the \emph{first} and \emph{second} number classes.

Since \(R\) is of the \emph{first} cardinality, whereas the set of terms on the right-hand side of (4) has the \emph{second cardinality} (cf. Ann., \Go{en-f-M21b-579}{vol. XXI, p. 579}), we conclude that there must be a \emph{least} number \(\alpha\) belonging to the \emph{first} or \emph{second} number class such that:
\[P^{(\alpha)} \equiv P^{(\alpha+1)}.\]

It follows that \(P^{(\alpha)}\) is a perfect set and therefore coincides with \(P^{(\Omega)} \equiv S\).

\ShortRule
These theorems A, B, C, D, E, F, as well as the proofs of them developed here, were known to me when I wrote no. 5 of this paper; but there I went a little too far in formulating \NFolio{M23}{468}Theorem E, on p. 575, vol. XXI. As Theorem E stands there, it is not true in general. From the fact that \(R\) is at most of the first cardinality and is at the same time a part of \(P^{(1)}\), I thought I was entitled to infer that \(R\) was the derived set of a certain part of \(P\); from this I concluded, quite correctly, with the help of Theorem C, that there must be an \(\alpha\) such that \(R^{(\alpha)} \equiv 0\). It turns out, however, that in general \(R\) need not be the derived set of another set.

This \emph{important} observation was first made by Mr. Ivar Bendixson in Stockholm in a letter to me (from May 1883). At my request he worked out the results he had found on that occasion, some of which agree with the above theorems D, E, F, and published them in Acta mathem., vol. II, p. 415.

Since this shows that in general \(R^{(\gamma)}\) need not be zero for any value of \(\gamma\), the question arose of \emph{what property} distinguishes the countable set \(R\) from other sets of the first cardinality; Mr. Bendixson found the answer to this question in the following theorem:

\Sp{Theorem} G. \emph{If \(R\) is the set of the first cardinality occurring in Theorem E, there is a smallest number \(\alpha\) belonging to the first or second number class such that:}
\[\mathfrak{D}(R, R^{(\alpha)}) \equiv 0.\]

\Sp{Proof}. By Theorem F there is a \emph{smallest} \(\alpha\) of the first or second number class such that:
\[P^{(\alpha)} \equiv P^{(\Omega)} \equiv S.\]

Now \(R\) has no point in common with \(S\), and so we also have:
\[\mathfrak{D}(R, P^{(\alpha)}) \equiv 0.\]

Since \(R\) is a part of \(P^{(1)}\), and hence \(R^{(\alpha)}\) is a part of \(P^{(\alpha)}\), it follows all the more that:
\[\mathfrak{D}(R, R^{(\alpha)}) \equiv 0 \quad \text{q. e. d.}\]

A few explanatory and supplementary remarks follow these theorems.

Already in no. 2 of this paper (\Go{en-f-M17-358}{vol. XVII, p. 358}) I drew attention to the remarkable fact that if a point set \(P\) is such that \(P^{(\omega)} \equiv 0\), there is always a \emph{finite} number \(\nu\) for which we already have \(P^{(\nu)} \equiv 0\). But the theorem contained in this is only a special case of a more general one, which can be stated as follows:

\emph{If \(\beta\) is any number of the second kind belonging to the second number class (that is, a number that can be split into two factors,} \NFolio{M23}{469}\emph{of which the multiplicand is \(= \omega\)) and \(P\) is a point set such that \(P^{(\beta)} \equiv 0\), there are always smaller numbers \(\beta' < \beta\) belonging to the first or second number class for which we likewise have \(P^{(\beta')} \equiv 0\).}

To convince ourselves that this theorem is true, let us suppose that \(P^{(\beta)} \equiv 0\) but that \(P^{(\beta')}\) is different from zero for every number \(\beta' < \beta\). By Theorem I of \Go{en-M23-s15}{§ 15} there would be a point \(g\) so placed that in every ball \(K_n\) with center \(g\) and radius \(\varrho\) there would lie a subset \(P(\varrho)\) of \(P\) for which all the derived sets \(P^{(\beta')}(\varrho)\) would likewise be different from zero when \(\beta' < \beta\). Since we can take \(\varrho\) arbitrarily small, it follows easily that the point \(g\) would belong as a point to every one of the derived sets \(P^{(\beta')}\) for \(\beta' < \beta\), and hence, by the formula:
\[P^{(\beta)} \equiv \mathfrak{D}(P^{(1)}, P^{(2)}, \ldots, P^{(\beta')}, \ldots),\]
would also be a point of \(P^{(\beta)}\), contrary to the assumption that \(P^{(\beta)} \equiv 0\). Consequently the assumption we made at the same time, that all the \(P^{(\beta')}\) are different from zero, is inadmissible, and so there must be numbers \(\beta'\) smaller than \(\beta\) for which \(P^{(\beta')}\) is likewise equal to zero.

From this theorem we conclude \emph{that the number denoted by \(\alpha\) in Theorem C is always of the \Sp{first} kind}, so that there is always an immediately preceding number \(\alpha_{-1}\); for if \(\alpha\) were of the \emph{second} kind, then by what we have just proved, \(\alpha\) could not be the \emph{smallest} number for which \(P^{(\alpha)} \equiv 0\). Thus, if \(P^{(1)}\) is of the first cardinality, there is always a number \(\alpha_{-1}\) such that \(P^{(\alpha_{-1})}\) is different from zero, whereas \(P^{(\alpha)}\), or what is the same thing, \(P^{(\alpha_{-1}+1)}\), is equal to zero.

\Head{\SecMark{M23-s17}{§ 17}§ 17.}
To round out the theorems of the two preceding sections still further, and to be able to carry out new investigations conveniently in what follows, I cannot avoid laying down new definitions as well as new names.

First I want to point out that it is convenient to write the least common multiple of several sets \(P_1, P_2, \ldots\), for which we have so far used the sign \(\mathfrak{M}(P_1, P_2, \ldots)\) (Ann., \Go{en-f-M17-355}{vol. XVII, p. 355}), as the sum of the individual sets \(P_1, P_2, \ldots\) even in cases where the sets \(P_1, P_2, \ldots\) have points in common, counting each common point only \emph{once} in the set \(\mathfrak{M}(P_1, P_2, \ldots)\).

From now on, then, we have in all cases:
\[P_1 + P_2 + \cdots \equiv \mathfrak{M}(P_1, P_2, \ldots). \tag{1}\]
\NFolio{M23}{470}It is easy to see that the usual commutative and associative rules for the summands hold here too. We must only keep in mind that from an equation:
\[P \equiv P_1 + P_2 + \cdots,\]
the following one:
\[P - P_1 \equiv P_2 + P_3 + \cdots,\]
\emph{can be inferred only if \(P_1\) has no points in common with any of the other sets \(P_2, P_3, \ldots\).}

If, further, the sum (1) consists of only a \emph{finite} number of summands, we see without difficulty that the following rule for forming derived sets always holds:
\[(P_1 + P_2 + \cdots + P_\nu)^{(\alpha)} = P_1^{(\alpha)} + P_2^{(\alpha)} + \cdots + P_\nu^{(\alpha)}, \tag{2}\]
where \(\alpha\) is any finite or transfinite whole number.

This rule, however, ceases to hold in general if the number of subsets \(P_1, P_2, \ldots\) is infinite.~---

If a point set \(P\) is such that its derived set \(P^{(1)}\) is contained in it as a divisor or, what is the same thing, that:
\[\mathfrak{D}(P, P^{(1)}) \equiv P^{(1)},\]
we shall call \(P\) a \emph{closed} set. To this kind of set belong, for example, the sets of singular points of analytic functions of one complex variable. Moreover, from any set \(P\) we can form a \emph{closed one:}
\[\mathfrak{M}(P, P^{(1)}) \equiv P + P^{(1)}.\]

\emph{Every set that is itself the first derived set of another set is also, as we know, a closed set.}

The converse of this last theorem also holds: \emph{every closed set can be represented in countlessly many ways as the first derived set of another set.}

Indeed, let \(P\) be a closed set, so that \(P^{(1)}\) is a part of \(P\); we set:
\[P \equiv Q + P^{(1)}.\]
Then \(Q\) is an \emph{isolated} set and hence of the \emph{first} cardinality; let the points belonging to it be denoted by:
\[q_1, q_2, \ldots, q_\nu, \ldots.\]

Let \(\varrho_\nu\) be the greatest lower bound, which here is different from zero, of the distances from the point \(q_\nu\) to all the other points of the set \(P\); draw an \(n\)-dimensional ball \(K_\nu\) with center \(q_\nu\) and radius \(\frac{\varrho_\nu}{2}\).

\NFolio{M23}{471}The balls \(K_\nu\) all lie outside one another and can at most touch; no point of \(P\) other than its center \(q_\nu\) lies in the interior of \(K_\nu\).

Now place in each of these balls \(K_\nu\) a point set \(P_\nu\) whose derived set \(P_\nu^{(1)}\) consists of the single point \(q_\nu\), and form the following set:
\[M \equiv P^{(1)} + \Sigma P_\nu.\]
Then, as is easy to see, \(M\) has the set \(P\) as its derived set, that is:
\[M^{(1)} \equiv P.\]
For we have:
\[P \equiv Q + P^{(1)},\]
and hence:
\[P^{(1)} \equiv Q^{(1)} + P^{(2)},\]
so that:
\[P \equiv Q + Q^{(1)} + P^{(2)}.\]
On the other hand:
\[M^{(1)} \equiv P^{(2)} + (\Sigma P_\nu)^{(1)}.\]
But, as is easy to see:
\[(\Sigma P_\nu)^{(1)} \equiv Q + Q^{(1)},\]
from which the theorem to be proved follows.

Thus from our theorems C, D, E, F in \Go{en-M23-s16}{§ 16} we have the following theorems for \emph{closed} point sets:

\Sp{Theorem} C'. \emph{If \(P\) is any closed point set of the first cardinality, there is always a smallest number \(\alpha\) belonging to the first or second number class such that \(P^{(\alpha)}\) is equal to zero, or, as we shall say to mean the same thing, such sets are always reducible.}

\Sp{Theorem} E'. \emph{If \(P\) is a closed point set of cardinality higher than the first, then \(P\) splits, and in only one way, into a perfect set \(S\) and a set \(R\) of the first cardinality, so that}
\[P \equiv R + S,\]
\emph{and there is a smallest number \(\alpha\) belonging to the first or second number class for which \(P^{(\alpha)}\) becomes equal to \(S\).}

It is also important to consider the case in which a set \(P\) \emph{is a divisor of its derived set \(P^{(1)}\)} or, what is the same thing, in which:
\[\mathfrak{D}(P, P^{(1)}) \equiv P;\]
in these circumstances we shall call \(P\) a \emph{set dense in itself}.

\emph{If \(P\) is any set dense in itself, its derived set \(P^{(1)}\) is always a perfect set.}

\NFolio{M23}{472}For on the one hand, of course, \(P^{(2)}\) is \emph{always} a divisor of \(P^{(1)}\); but in our case \(P^{(1)}\) is also a divisor of \(P^{(2)}\). For if we write:
\[P^{(1)} \equiv N + P,\]
it follows that:
\[P^{(2)} \equiv N^{(1)} + P^{(1)};\]
that is, \(P^{(1)}\) is contained in \(P^{(2)}\) with all its points. Consequently the two sets \(P^{(1)}\) and \(P^{(2)}\) are identical, and \(P^{(1)}\) is therefore a \emph{perfect} set.

Next we should also single out the case in which a set \(P\) is such that \emph{no} part, that is, \emph{no} subset of \(P\), is \emph{dense in itself}; in this case we call the set \(P\) a \emph{separated set.}

The \emph{isolated} sets plainly form a special class of \emph{separated} sets. We should also point out that \emph{all closed sets of the first cardinality} are separated sets, since otherwise they would not be \emph{reducible}, and that all the sets of the first cardinality that occur in Theorems E, E' and G (\Go{en-M23-s16}{§ 16}) and were denoted there by \(R\) are also \emph{separated} sets.

For if \(R\) had a part \(M\) that was \emph{dense in itself}, \(R^{(\alpha)}\) would have the part \(M^{(1)}\), since \(M^{(1)}\) is a perfect set that is preserved in \emph{all} the derived sets of \(R\); since moreover \(M\), as a set dense in itself, is a part of \(M^{(1)}\), the part \(M\) of \(R\) would also be contained in \(R^{(\alpha)}\), which would contradict Bendixson’s theorem \emph{G} (\Go{en-M23-s16}{§ 16}). Thus \(R\) has no part that is \emph{dense in itself}, and so \(R\) always belongs to the class of \emph{separated sets.}

The \emph{separated} sets also \emph{always} include, whatever \(P\) may be, the set:
\[P - \mathfrak{D}(P, P^{(\Omega)}),\]
of which we can also always say that it is of the first cardinality, as is easily proved by Theorem III in \Go{en-M23-s15}{§ 15}. We shall return later to the question whether a \emph{separated} set can also be of cardinality higher than the first.

The concept “\emph{dense in itself}” is of course related in a certain way to “\emph{everywhere dense},” which I have often used before; all the more reason to keep them apart and guard against any confusion between them.

The expression “\emph{dense in itself}” denotes \emph{on its own} a definite property of a set; “\emph{everywhere dense},” on the other hand, does not by itself denote a property of a set, but comes to do so only when we use it in connection with a definite \NFolio{M23}{473}\(n\)-dimensional continuous part \(H\) of \(G_n\), by saying of a set \(P\) that it is “\emph{everywhere dense in \(H\)}.”

Once we are clear about this essential difference, it follows of itself that a set \(P\) may very well be \emph{dense in itself} \emph{without} being \emph{everywhere dense} in any subregion \(H\) of \(G_n\), and, conversely, that a set \(P\) may also be \emph{everywhere dense in a subregion \(H\)} without having to be \emph{dense in itself}, namely if \(P\) has points of its own outside the region \(H\) as well.~---

If, on the other hand, \(P\) lies entirely in the region \(H\) and is \emph{everywhere dense in it}, it is immediately clear that in such a case \(P\) must also be called \emph{dense in itself}.

\Head{\SecMark{M23-s18}{§ 18}§ 18.}
\emph{Every} point set \(P\) within \(G_n\), whether \emph{continuous} or \emph{discontinuous}, has a definite \emph{nonnegative numerical magnitude}, which we shall call its \emph{content} or its \emph{volume with respect to its share in the flat \(n\)-dimensional space \(G_n\)}, or, to put it more briefly, \emph{with respect to \(G_n\)}. In all the cases in which people have so far spoken of \emph{volume} or \emph{content} (namely, when \(P\) is a part of \(G_n\) consisting of one or more \(n\)-dimensional pieces), this numerical magnitude is \emph{equal} to the \(n\)-fold integral:
\[\int \partial x_1 \partial x_2 \ldots \partial x_n,\]
with the integration extended over all the elements of the part of space \(P\) in question. But in \emph{all other} cases too it has its \emph{definite meaning} and a \emph{single value}. Since this numerical magnitude depends both on \(P\) and on the flat space \(G_n\) in which \(P\) is contained, we shall denote it by:
\[I(P \text{ in } G_n),\]
or simply by:
\[I(P),\]
the latter in cases where the discussion at hand rules out bringing in several \emph{flat} spaces \(G_n, G_m', \ldots\) to which \(P\) might belong in common, so that no confusion is possible. We arrive at this generalization of the \emph{concept of content} by considering a certain function of a positive variable \(\varrho\) with no upper bound, which we shall \emph{call the characteristic function belonging to the given point set \(P\) with respect to \(G_n\)} and denote, as needed, by: \NFolio{M23}{474}\[F(\varrho, P \text{ in } G_n),\]
or, if this is enough, more simply by:
\[F(\varrho, P) = F(\varrho).\]

Given any point set \(P\) in \(G_n\) \emph{lying entirely within finite bounds}, form about \emph{each} point \(p\) belonging to the closed set:
\[\mathfrak{M}(P, P^{(1)}) \equiv P + P^{(1)},\]
an \(n\)-dimensional ball with center \(p\) and radius \(\varrho\); taken as a set with all its interior points and all the points lying on its boundary, we shall denote it by:
\[K(\varrho, p).\]

The totality of \emph{all} these balls, which we get by letting \(p\) run through \emph{all} the points of the set \(P + P^{(1)}\), now has a definite least common multiple:
\[\sum_{p} K(\varrho, p).\]
We shall give this point set the designation:
\[\Pi(\varrho, P \text{ in } G_n),\]
or the simpler:
\[\Pi(\varrho, P),\]
or
\[\Pi(\varrho),\]
as the circumstances require.

Now, since \(P\) is assumed to lie entirely \emph{within finite bounds}, this point set \(\Pi(\varrho)\) is always, as is easy to see, a part of the space \(G_n\) consisting of a \emph{finite number} of pieces, where \emph{each of these pieces is an \(n\)-dimensional continuum together with its boundary.} Thus the \(n\)-fold integral:
\[\int \partial x_1 \partial x_2 \ldots \partial x_n,\]
taken over all the elements of the part of space \(\Pi(\varrho)\), has a definite value that varies with \(\varrho\); we call this value \(F(\varrho)\), and so we have the following definition of the \emph{characteristic function belonging to a given point set \(P\) with respect to \(G_n\):}
\[F(\varrho, P \text{ in } G_n) = \int\limits_{(\Pi(\varrho, P \text{ in } G_n))} \partial x_1 \partial x_2 \ldots \partial x_n.\tag{1}\]
Now notice that \(F(\varrho)\), as is easy to see, is a continuous function of \(\varrho\) that decreases as \(\varrho\) decreases, and that even its derivative \(F'(\varrho)\) has a quite definite meaning, in that it expresses, in a certain sense, the content of the boundary of \(\Pi(\varrho)\). \NFolio{M23}{475}It follows that as the quantity \(\varrho\) decreases arbitrarily, the function \(F(\varrho)\) comes arbitrarily close to a definite, nonnegative limit \(\Lim_{\varrho=0} F(\varrho)\); \emph{we call this limit the content or volume of the set \(P\) with respect to the flat space \(G_n\)}, and so have the defining equation:
\[I(P \text{ in } G_n) = \Lim_{\varrho=0} F(\varrho, P \text{ in } G_n),\tag{2}\]
or, written more simply:
\[I(P) = \Lim_{\varrho=0} F(\varrho).\]
If \(P\) and \(Q\) are two point sets in such a relation of position \emph{that completely separate \(n\)-dimensional parts of space \(H\) and \(H'\) can be specified, with \(P\) contained entirely in \(H\) and \(Q\) entirely in \(H'\)}, then, as is easy to show, we have the theorem that:
\[I(P + Q) = I(P) + I(Q).\]
But if we drop the assumption made about \(P\) and \(Q\), this theorem does \emph{not} hold in general.

We shall now begin by proving the \emph{fundamental theorem that the content of a set \(P\) is always equal to the content of its derived set \(P^{(1)}\) with respect to the same flat space \(G_n\), or that the following equation always holds:}
\[I(P \text{ in } G_n) = I(P^{(1)} \text{ in } G_n).\tag{3}\]
The proof goes as follows: let \(\varepsilon\) be an arbitrary positive quantity, which for now we take as given but later shall let decrease to zero.

Let \(H\) further be an \(n\)-dimensional part of \(G_n\) lying entirely within finite bounds, which need only be taken large enough to contain the whole part of space \(\Pi(\varepsilon, P)\) and hence both sets \(P\) and \(P^{(1)}\).

While the characteristic function belonging to \(P\) is denoted by \(F(\varrho)\), we shall denote the characteristic function belonging to \(P^{(1)}\) by \(F_1(\varrho)\), so that \(F_1(\varrho)\), written out in full, is equal to \(F(\varrho, P^{(1)} \text{ in } G_n)\). Now consider the part of space \(\Pi(\varepsilon, P^{(1)})\); it is contained in \(\Pi(\varepsilon, P)\) and therefore also in \(H\).

The part of space:
\[\Delta_1 \equiv H - \Pi(\varepsilon, P^{(1)}),\]
together with its boundary, will now contain at most a \emph{finite} number of points of the set \(P\), since not a \emph{single} point of the set \(P^{(1)}\) occurs in it. We shall denote the set of these finitely many points by \(Q\).

By \(\varrho\) we shall now mean a positive quantity smaller than \(\varepsilon\) and converging to zero.

\NFolio{M23}{476}We then have, first:
\[F(\varrho) - F_1(\varrho) \geqq 0,\]
since \(\Pi(\varrho, P^{(1)})\) always lies \emph{inside} \(\Pi(\varrho, P)\).

On the other hand, we can always take \(\varrho\) \emph{so small} that \(\Pi(\varrho, P - Q)\) lies entirely in the part of space \(\Pi(\varepsilon, P^{(1)})\), since the points of the set \(P - Q\) nowhere come arbitrarily close to the boundary of \(\Pi(\varepsilon, P^{(1)})\) (otherwise this boundary would contain points of \(P^{(1)}\), which is contrary to its nature); so for all \emph{sufficiently small} \(\varrho\) we have:
\[F(\varrho, P - Q) < F_1(\varepsilon).\]
Consequently we have:
\[F(\varrho) - F_1(\varrho) < (F_1(\varepsilon) - F_1(\varrho)) + (F(\varrho) - F(\varrho, P - Q)),\]
while we have already seen that:
\[F(\varrho) - F_1(\varrho) \geqq 0.\]
Now the two sets \(P\) and \(P - Q\) have \emph{equal} contents, since they differ by only a \emph{finite} number of points, so the difference \(F(\varrho) - F(\varrho, P - Q)\) itself becomes infinitely small as \(\varrho\) goes on decreasing toward zero. We therefore conclude from the two inequalities just written that:
\[I(P) - I(P^{(1)}),\]
in absolute value, is no greater than:
\[F_1(\varepsilon) - I(P^{(1)}).\]
Here \(\varepsilon\) is an entirely arbitrary positive quantity, which we can therefore \emph{now} also let converge to zero; as it does so, the latter difference itself approaches zero, and so \(I(P)\) must be equal to \(I(P^{(1)})\), which is the theorem to be proved.

But the following more general theorem also holds:

\emph{If \(\gamma\) is any finite number or any transfinite number belonging to the second number class, and \(P\) is an arbitrary point set in \(G_n\), then we always have}
\[I(P \text{ in } G_n) = I(P^{(\gamma)} \text{ in } G_n). \tag{4}\]
To prove this we use complete induction; we assume that for \emph{every} point set \(P\) the equation has been proved for \emph{all values of \(\gamma'\) less than a given} \(\gamma\) belonging to the first or second number class:
\[I(P) = I(P^{(\gamma')}),\]
and we want to show that we then also have:
\[I(P) = I(P^{(\gamma)}).\]
If \(\gamma\) is a number of the \emph{first} kind, so that there is a number \(\gamma_{-1}\) \emph{immediately} preceding it, this presents no difficulty; for since in these circumstances \NFolio{M23}{477}\[(P^{(\gamma_{-1})})^{(1)} = P^{(\gamma)},\]
it follows from the theorem just proved that:
\[I(P^{(\gamma_{-1})}) = I(P^{(\gamma)}),\]
and therefore also:
\[I(P) = I(P^{(\gamma)}).\]
Let us now assume, \emph{second}, that \(\gamma\) is a \emph{transfinite} number of the \emph{second} kind.

Here we consider the part of space:
\[\Pi(\varepsilon, P^{(\gamma)}),\]
within \(H\), and denote the difference:
\[H - \Pi(\varepsilon, P^{(\gamma)}),\]
by \(\Delta_\gamma\).

As for the positive quantity \(\varepsilon\), we need only suppose it chosen so that not a \emph{single} point of the \emph{countable} point set \((P + P^{(1)}) - P^{(\gamma)}\) falls on the boundary of \(\Pi(\varepsilon, P^{(\gamma)})\); such a choice of \(\varepsilon\) is always possible, even \emph{below any prescribed positive bound}, as is easy to see using the theorem I proved in Ann., \Go{en-f-M15-5}{vol. XV, p. 5}.

The part of space \(\Delta_\gamma\) contains a certain part of \(P + P^{(1)}\), made up in general of infinitely many points, which we shall call \(Q_\gamma\).

Now the set \(Q_\gamma\) is plainly such that \emph{its \(\gamma\)th derived set is zero}; for otherwise at least one point of \(P^{(\gamma)}\) would lie outside the part of space:
\[\Pi(\varepsilon, P^{(\gamma)}),\]
which is not the case.

Since \(\gamma\) is a transfinite number of the \emph{second} kind, there must in fact be a smaller number \(\bar{\gamma} < \gamma\) (see near the end of \Go{en-M23-s16}{§ 16}) such that the \(\bar{\gamma}\)th derived set of \(Q_\gamma\) is also equal to zero.

But since the theorem we are to prove is assumed to hold for all point sets, and hence for \(Q_\gamma\) as well, provided only that \(\gamma' < \gamma\), we conclude that:
\[I(Q_\gamma) = I(Q_\gamma^{(\bar{\gamma})}) = 0.\tag{5}\]

Further, the two point sets \(Q_\gamma\) and \((P + P^{(1)}) - Q_\gamma\) lie so far apart that one lies in the part of space \(\Delta_\gamma\), the other in the completely separate part of space \(\Pi(\varepsilon - \varkappa, P^{(\gamma)})\) (for a sufficiently small \(\varkappa\), as will be shown in a moment). Thus we have:
\[I(P) = I(P + P^{(1)}) = I((P + P^{(1)}) - Q_\gamma) + I(Q_\gamma),\]
and since \(I(Q_\gamma) = 0\):
\[I(P) = I((P + P^{(1)}) - Q_\gamma). \tag{6}\]
\NFolio{M23}{478}By \(\varrho\) we now mean an arbitrary quantity that is smaller than \(\varepsilon\) and also \emph{so small} that \(\Pi(\varrho, (P + P^{(1)}) - Q_\gamma)\) lies entirely in the part of space \(\Pi(\varepsilon, P^{(\gamma)})\); this latter condition can be met because \(\varepsilon\) was chosen so that not a \emph{single} point of the set \((P + P^{(1)}) - P^{(\gamma)}\) lies on the boundary of \(\Pi(\varepsilon, P^{(\gamma)})\). It follows that the points of the set \(P + P^{(1)}\) \emph{cannot come arbitrarily close} to this boundary, since otherwise it would contain a point of \(P^{(\gamma)}\), which is plainly impossible, as \emph{all} points of \(P^{(\gamma)}\) are at \emph{least} a distance \(\varepsilon\) from this boundary.

We therefore have, for \emph{sufficiently small} values of \(\varrho\):
\[F(\varrho, (P + P^{(1)}) - Q_\gamma) < F(\varepsilon, P^{(\gamma)}),\]
and hence also:
\[\begin{gathered} F(\varrho, P) - F(\varrho, P^{(\gamma)}) < (F(\varepsilon, P^{(\gamma)}) - F(\varrho, P^{(\gamma)})) \\ + \left(F(\varrho, P) - F(\varrho, (P + P^{(1)}) - Q_\gamma)\right). \end{gathered}\]
On the other hand, it is plain that:
\[F(\varrho, P) - F(\varrho, P^{(\gamma)}) \geqq 0.\]

If we now let \(\varrho\) become infinitely small, it follows from (6) that the difference:
\[I(P) - I(P^{(\gamma)}),\]
in absolute value, is no greater than:
\[F(\varepsilon, P^{(\gamma)}) - I(P^{(\gamma)}).\]
Here \(\varepsilon\) is an arbitrary positive quantity subject only to certain conditions \emph{that do not, however, restrict how small it can be.} If we therefore let \(\varepsilon\) become infinitely small, it follows that:
\[I(P) = I(P^{(\gamma)}).\]

We can therefore take theorem (4) as proved by \emph{complete} induction; from it we now draw the following conclusions:

I. \emph{If \(P\) is a reducible set, its content \(I(P)\) is always equal to zero.}

Indeed, in this case there is a smallest \(\alpha\) such that:
\[P^{(\alpha)} \equiv 0;\]
consequently \(I(P^{(\alpha)})\), and therefore \(I(P)\) too, is equal to zero.

This theorem generalizes the theorem I proved in Ann., \Go{en-f-M21a-54}{vol. XXI, p. 54} for \emph{linear} reducible sets.

II. \emph{If \(P\) is not reducible, there is always a perfect set \(S\) that has the same content as \(P\), so that:}
\[I(P \text{ in } G_n) = I(S \text{ in } G_n). \tag{7}\]
\NFolio{M23}{479}For by Theorem \emph{F} in \Go{en-M23-s16}{§ 16} there is a perfect set \(S\) such that for a smallest \(\alpha\) belonging to the first or second number class:
\[P^{(\alpha)} \equiv S;\]
thus by (4) we have:
\[I(P) = I(S).\]
It follows \emph{that finding the contents of arbitrary point sets always reduces to finding the contents of perfect point sets.}

In a later paper I shall treat this last problem in detail and in its full generality, and so I limit myself here to the following remarks.

A perfect point set often has content equal to zero, but this can happen only if the perfect point set is \emph{everywhere dense} in \emph{no} \(n\)-dimensional subregion of \(G_n\).

I give an example of \emph{linear} perfect point sets with \emph{zero content} in Ann., \Go{en-f-M21b-590}{vol. XXI, p. 590}. Similar examples are easy to construct within \(G_n\) for \(n > 1\).

If, on the other hand, a perfect point set is \emph{everywhere dense} within a certain \(n\)-dimensional part of space \(H\), its content is plainly different from zero.

On the other hand, there are also perfect sets that \emph{are everywhere dense in no \(n\)-dimensional part of space, however small, and whose content nevertheless has a value different from zero.}

In the applications of set theory to mathematical physics, on which I shall shortly publish the investigations I have carried out, a still more general concept than the one denoted here by \(I(P)\) plays an essential role.

If \(\varphi(x_1, x_2, \ldots x_n)\) is any absolutely integrable function of the \(n\) coordinates of an arbitrary point of \(G_n\), \(P\) any point set in \(G_n\) lying entirely within finite bounds, and \(\Pi(\varrho, P \text{ in } G_n)\) the part of space defined above, then the integral:
\[\int\limits_{(\Pi(\varrho, P \text{ in } G_n))} \varphi(x_1, x_2, \cdots, x_n) \partial x_1 \partial x_2 \cdots \partial x_n,\]
represents a continuous function of \(\varrho\) whose limit for \(\Lim \varrho = 0\) gives a number depending both on \(P\) and on the function \(\varphi(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n)\), which I denote by \(I(\varphi(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n),\penalty300  P \text{ in } G_n)\) or, more briefly, by \(I(\varphi(x_1,\penalty300  x_2,\penalty300  \cdots,\penalty300  x_n),\penalty300  P)\), so that our \(I(P)\) is nothing other than \(I(1, P)\).

\NFolio{M23}{480}\Head{\SecMark{M23-s19}{§ 19}§ 19.}
We shall now turn to a closer study of \emph{perfect sets}.

Since every such point set is in a way \emph{bounded in itself}, \emph{closed}, and \emph{complete}, \emph{perfect sets} stand out from all other figures by their special properties.

But they probably also deserve a general and detailed treatment for the reason that all \emph{continua}, if we take that word in the sense in which I used it in the preceding number of this paper, in Ann., \Go{en-f-M21b-576}{vol. XXI, p. 576}, belong to them; for by a \emph{continuum} in the \emph{proper sense} I mean any \emph{perfect} point set that is \emph{connected in itself}; what I mean here by “\emph{connected}” is likewise explained at the place just mentioned.

All the \emph{other} continua, which I called \emph{semicontinua} in Ann., \Go{en-f-M21b-590}{vol. XXI, p. 590}, can in a way be made by \emph{addition} and \emph{subtraction} from perfect point sets and from point sets made up of a finite number of points or of an infinite number of the \emph{first cardinality}; for this reason it seems to me that the study of \emph{perfect continua} must precede that of \emph{semicontinua}.

For all the diversity we shall encounter in the \emph{rich class} of \emph{perfect point sets}, among which we find the most remarkable and in part the strangest varieties, both in their “\emph{content}” and in their \emph{inner} and \emph{outer form}, they nevertheless \emph{all} have \emph{something in common;} they are \emph{all} of \emph{equal cardinality} and consequently, since the \emph{continua} belong to them, they \emph{all have the cardinality of the linear continuum}, and so, for example, the cardinality of the \emph{totality of all rational and irrational numbers greater than or equal to zero and less than or equal to one.}

In Borchardt’s Journal, \Go{en-f-C84-242}{vol. 84, p. 242}, it has already been shown that the cardinality of \emph{\(n\)-dimensional continua} is the same as that of the \emph{one-dimensional linear continuum.} As this investigation proceeds, we shall have occasion to confirm this remarkable fact once more.

First, though, I want to confine my considerations once more to linear point sets and develop a proof of the theorem that all \emph{linear perfect sets are of equal cardinality}, or, what amounts to the same thing, that any two such sets can be put into a relation to each other in which we can in a way think of \emph{one as a single-valued function of the other.}

First let \(S\) be a \emph{linear, perfect point set contained in the interval} \((0 \ldots 1)\), \NFolio{M23}{481}\emph{everywhere dense in no interval, however small, and containing the points} 0 \emph{and} 1; all other point sets \emph{everywhere dense in no interval, however small,} can be reduced \emph{projectively} to those just characterized. If, then, we show that the cardinality of \(S\) is equal to that of the linear continuum \((0 \ldots 1)\), we shall have proved the same for all linear perfect sets \emph{that are everywhere dense in no interval.}

By the simple considerations given in Ann., \Go{en-f-M21a-55}{vol. XXI, pp. 55} and 56, there belongs to our set \(S\) a \emph{definite infinite set of} completely separate \emph{subintervals contained in} \((0 \ldots 1)\). Their endpoints, taken together, form a point set \emph{dense in itself but everywhere dense in no interval, however small,} and \emph{of the first cardinality}. These endpoints \emph{completely determine the perfect set \(S\)}, since it is the \emph{first derived set} of their set, which we shall call \(J\), so that:
\[S \equiv J^{(1)}. \tag{1}\]
Thus \(S\) consists of two parts to be distinguished, namely \(J\) and \emph{another point set dense in itself but everywhere dense in no interval, however small,} which we shall call \(L\), so that:
\[S \equiv J + L. \tag{2}\]
The latter set \(L\) is formed by all the \emph{limit points} of the set \(J\) that do not belong to \(J\) itself.

Let us think of the subintervals whose endpoints make up the set \(J\) as ordered by \emph{size}, so that the \emph{smaller} ones follow the \emph{larger} ones, and if any are of the same size, those farther to the left are written before those farther to the right; in \emph{this} order let them form the following infinite sequence:
\[(a_1 \ldots b_1), (a_2 \ldots b_2), \ldots, (a_\nu \ldots b_\nu) \ldots.\tag{3}\]
We shall denote the totality of all points \(a_\nu\) by \(\{a_\nu\}\) and that of all points \(b_\nu\) by \(\{b_\nu\}\), and choose the sign \(l\) for an arbitrary point belonging to the set \(L\), so that we have:
\[J \equiv \{a_\nu\} + \{b_\nu\}; \quad L \equiv \{l\}; \quad S \equiv \{a_\nu\} + \{b_\nu\} + \{l\}. \tag{4}\]
I also want to bring out expressly the following facts, which follow easily from the concept of \(S\):

The endpoints 0 and 1 belong to the part \(L\) of \(S\); between any two intervals \((a_\mu \ldots b_\mu)\) and \((a_\nu \ldots b_\nu)\) of sequence (3) there are always infinitely many other intervals of the same sequence; arbitrarily close to any one of the points \(a_\nu\) or \(b_\nu\) or \(l\) there are intervals of sequence (3) of arbitrarily small size.

\NFolio{M23}{482}Having thus fully analyzed the concept of our set \(S\), let us take \emph{any countable} linear point set:
\[\varphi_1, \varphi_2, \ldots, \varphi_\nu, \ldots, \tag{5}\]
subject only to the following conditions:

1) \emph{the points \(\varphi_\nu\) are all distinct from one another;}

2) \emph{they all lie in the interval} \((0 \ldots 1)\);

3) \emph{the endpoints} 0 \emph{and} 1 \emph{of this interval do not belong to the set \(\{\varphi_\nu\}\); and}

4) \emph{the set \(\{\varphi_\nu\}\) is everywhere dense in the interval \((0 \ldots 1)\).}

I now claim the following:

\emph{Between the point set \(\{\varphi_\nu\}\) on the one hand and the set of intervals \(\{(a_\nu \ldots b_\nu)\}\) on the other, we can always establish by a law a one-to-one and complete correspondence of their elements such that if \((a_\nu \ldots b_\nu)\) and \((a_\mu \ldots b_\mu)\) are any two intervals of the set of intervals, and \(\varphi_{\varkappa_\nu}\) and \(\varphi_{\varkappa_\mu}\) are the points of the point set \(\{\varphi_\nu\}\) that correspond to them, then \(\varphi_{\varkappa_\nu}\) always lies to the left or right of \(\varphi_{\varkappa_\mu}\) according as the interval \((a_\nu \ldots b_\nu)\) lies to the left or right of the interval \((a_\mu \ldots b_\mu)\), or, what is to mean the same thing, the relation of position of the points \(\varphi_{\varkappa_\nu}\) and \(\varphi_{\varkappa_\mu}\) is always the same as the relation of position of their corresponding intervals \((a_\nu \ldots b_\nu)\) and \((a_\mu \ldots b_\mu)\).}

To establish such a relation between the two sets \(\{\varphi_\nu\}\) and \(\{(a_\nu \ldots b_\nu)\}\), we \emph{can} proceed as follows:

Set \(\varkappa_1 = 1\), that is, assign the point \(\varphi_1\) to the interval \((a_1 \ldots b_1)\); to the interval \((a_2 \ldots b_2)\) assign the point \(\varphi_{\varkappa_2}\) with the \emph{smallest index}, and thus the \emph{first} to appear as we go through sequence (5), that has the same relation of position to \(\varphi_1\) as the interval \((a_2 \ldots b_2)\) has to the interval \((a_1 \ldots b_1)\); to the interval \((a_3 \ldots b_3)\) assign the point \(\varphi_{\varkappa_3}\) with the smallest index, that is, the first to appear as we go through sequence (5), that has, \emph{both} to \(\varphi_1\) and to \(\varphi_{\varkappa_2}\), the same relation of position as the interval \((a_3 \ldots b_3)\) has to the two intervals \((a_1 \ldots b_1)\) and \((a_2 \ldots b_2)\), respectively. We go on by this law, so that once the \emph{first} \(\nu\) intervals of sequence (3) have been assigned the points:
\[\varphi_{\varkappa_1}, \varphi_{\varkappa_2}, \ldots, \varphi_{\varkappa_\nu},\]
which have the same relation of position to one another as the corresponding intervals have, the next following interval \((a_{\nu+1} \ldots b_{\nu+1})\) of sequence (3) is assigned the point \(\varphi_{\varkappa_{\nu+1}}\) of sequence (5) with the \emph{smallest index} that has the same relation of position to \emph{all} the points \NFolio{M23}{483}\(\varphi_{\varkappa_1},\penalty300  \varphi_{\varkappa_2},\penalty300  \ldots,\penalty300  \varphi_{\varkappa_\nu}\) as the interval \((a_{\nu+1} \ldots b_{\nu+1})\) has to the corresponding intervals \((a_1 \ldots b_1),\penalty300  (a_2 \ldots b_2),\penalty300  \ldots,\penalty300  (a_\nu \ldots b_\nu)\).

It is clear to begin with that in this way \emph{all} the intervals of sequence (3) are assigned \emph{definite} points of sequence (5); for since the set \(\{\varphi_\nu\}\) is everywhere dense in the interval \((0 \ldots 1)\) and the endpoints 0 and 1 do not belong to \(\{\varphi_\nu\}\), there are infinitely many points in this sequence that have a \emph{required} relation of position to a given finite number of points of the same set \(\{\varphi_\nu\}\), and so the process of assigning points that follows from our rule \emph{never comes to a halt.}

The points \(\varphi_{\varkappa_\nu}\) thus make up a certain infinite sequence of points contained in (5):
\[\varphi_{\varkappa_1}, \varphi_{\varkappa_2}, \ldots, \varphi_{\varkappa_\nu}, \ldots.\tag{6}\]
The correspondence of the two sets \(\{(a_\nu \ldots b_\nu)\}\) and \(\{\varphi_{\varkappa_\nu}\}\) would fully meet our requirements if only we could convince ourselves that, conversely, sequence (5) is \emph{contained in its entirety} in sequence (6), so that the latter \emph{differs from it only in the order of the terms.} The following argument shows that this is indeed so.

Suppose we have carried out the first \(\nu\) assignments by our rule and have thus assigned the \(\nu\) points \(\varphi_{\varkappa_1}, \varphi_{\varkappa_2}, \ldots \varphi_{\varkappa_\nu}\) to the first \(\nu\) intervals of sequence (3), so that the corresponding elements have the same relation of position on both sides. Of the points \emph{still left} in our sequence (5), one will take the lowest place in the sequence or, what is the same thing, will have the smallest index. We call it \(\varphi_\varrho\); now, as our analysis of the concept of \(S\) above shows, there are infinitely many intervals of sequence (3) that \emph{have exactly the same relation of position} to the \(\nu\) intervals \((a_1 \ldots b_1) \ldots (a_\nu \ldots b_\nu)\) as the point \(\varphi_\varrho\) has to the corresponding points:
\[\varphi_{\varkappa_1}, \varphi_{\varkappa_2}, \ldots, \varphi_{\varkappa_\nu}.\]
Among these infinitely many intervals let \((a_\sigma \ldots b_\sigma)\) be the one whose index is smallest of all. We have \(\sigma > \nu\). By our rule, the point \(\varphi_\varrho\) must now plainly come up at the \(\sigma\)th assignment, that is:
\[\varrho = \varkappa_\sigma.\tag{7}\]
After the \(\sigma\)th assignment, then, \emph{at least} the first \(\varrho\) points of sequence (5):
\[\varphi_1, \varphi_2, \ldots, \varphi_\varrho,\]
have in any case \emph{all} been assigned.

\NFolio{M23}{484}But \(\varrho\) is a number that depends on \(\nu\), does not decrease as \(\nu\) increases, and itself grows beyond all bounds as \(\nu\) grows to infinity. Consequently \emph{all the terms} of our sequence (5) must \emph{eventually come up} for assignment by our rule, so that sequence (5) is contained in its entirety in sequence (6); apart from the order of their terms, these two sequences are identical. We have:
\[\{\varphi_\nu\} \equiv \{\varphi_{\varkappa_\nu}\}. \tag{8}\]
For greater simplicity we shall now write:
\[\varphi_{\varkappa_\nu} = \psi_\nu. \tag{9}\]
We can then express the preceding result as follows:

\emph{A point set of the first cardinality lying in the interval \((0 \ldots 1)\) and everywhere dense in it can always be set out in the form of the following sequence:}
\[\psi_1, \psi_2, \ldots, \psi_\nu, \ldots, \tag{10}\]
\emph{to which the endpoints} 0 \emph{and} 1 \emph{of the interval \((0 \ldots 1)\) do not belong, and which stands in such a relation to the set of intervals given in the form of sequence} (3):
\[(a_1 \ldots b_1), (a_2 \ldots b_2), \ldots, (a_\nu \ldots b_\nu), \ldots,\tag{3}\]
\emph{that any two points of} (10), \emph{\(\psi_\nu\) and \(\psi_\mu\), always have the same relation of position to each other as the corresponding intervals \((a_\nu \ldots b_\nu)\) and \((a_\mu \ldots b_\mu)\) of sequence} (3); \emph{indeed, any point set of the first cardinality that lies in the interval \((0 \ldots 1)\), is everywhere dense in it, and contains neither} 0 \emph{nor} 1 \emph{can be put into the form of a sequence in such a way that in this form it takes on the character of our sequence} (10).

We shall now denote the totality of all points of the interval \((0 \ldots 1)\) that do not occur in the set \(\{\psi_\nu\}\) by \(F\), and an arbitrary representative of this new set by \(f\), so that:
\[F \equiv \{f\}, \quad (0 \ldots 1) \equiv \{\psi_\nu\} + \{f\}. \tag{11}\]
The set \(F\) is, as I showed in Borchardt’s Journal, \Go{en-f-C84-254}{vol. 84, p. 254}, of equal cardinality with the linear continuum \((0 \ldots 1)\) and hence (see Ann., \Go{en-f-M15-5}{vol. XV, p. 5}) of cardinality higher than the first.

Our perfect set \(S\) is, by (4), made up of the three sets \(\{a_\nu\}\), \(\{b_\nu\}\) and \(\{l\}\); we had:
\[S \equiv \{a_\nu\} + \{b_\nu\} + \{l\}. \tag{4}\]
If we now write the second formula (11) as follows:
\[(0 \ldots 1) \equiv \{\psi_{2\nu}\} + \{\psi_{2\nu-1}\} + \{f\},\tag{12}\]
\NFolio{M23}{485}then comparing these two formulas shows, by Ann., \Go{en-f-M17-356}{vol. XVII, p. 356}, that we shall prove our theorem that \(S\) and \((0 \ldots 1)\) are of equal cardinality if we can show that the two sets \(L\) and \(F\) have equal cardinality. But this is indeed so, as we can now easily see.

If \(f\) is an arbitrary point of \(F\), then, since the set \(\{\psi_\nu\}\) is everywhere dense, we can set out an infinite sequence of points belonging to it:
\[\psi_{\lambda_1}, \psi_{\lambda_2}, \ldots, \psi_{\lambda_\nu}, \ldots,\tag{13}\]
such that:
\[\Lim_{\nu=\infty} \psi_{\lambda_\nu} = f.\]
This sequence of points determines a corresponding sequence of intervals:
\[(a_{\lambda_1} \ldots b_{\lambda_1}), (a_{\lambda_2} \ldots b_{\lambda_2}), \ldots, (a_{\lambda_\nu} \ldots b_{\lambda_\nu}), \ldots,\tag{14}\]
which must approach a definite point \(l\) of the set \(L\) as a limit.

That the intervals must approach a definite limit point follows easily from the relation of position of the two sequences (10) and (3), as does the fact that this limit point cannot be a point belonging to \(J\).

If instead of sequence (13) we take another sequence of points belonging to the set \(\{\psi_\nu\}\) but approaching the same point \(f\) as a limit point, we do get a different corresponding sequence of intervals in place of (14), but we see just as easily that this sequence can have no other limit point than the \(l\) already found.

If, conversely, we start with an arbitrary point \(l\) of the set \(L\) and choose any sequence of intervals (14) that approaches it indefinitely as a limit point, then with the help of (13) we arrive at a definite corresponding point \(f\) of the set \(F\), which remains the same so long as we start from one and the same point \(l\) of the set \(L\). All the points \(l\) of our set \(L\) have thus been put into a one-to-one and complete relation with all the points \(f\) of the set \(F\), that is, the two sets \(L\) and \(F\) are of equal cardinality, from which it follows, as noted above, that \emph{the given perfect linear set \(S\) has the same cardinality as the linear continuum} \((0 \ldots 1)\).

\ShortRule
In what precedes I have shown that any perfect linear set that is everywhere dense in no interval can be related to a linear continuum, for example to the full interval \((0 \ldots 1)\), in a complete and \NFolio{M23}{486}one-to-one way, and consequently is of equal cardinality with it. I shall now show how the same theorem can be proved for an \emph{entirely arbitrary} linear perfect set.

Let \(S\), then, be any such point set in the interval \((- \infty \cdots + \infty)\).

In general there will be certain intervals that do not abut one another and \emph{cannot be enlarged}, in which \(S\) is \emph{everywhere dense} and which consequently, since \(S\) is \emph{perfect}, belong to \(S\) \emph{with all their points}. Together they form a set of intervals of the \emph{first} cardinality, as was shown in Ann., \Go{en-f-M20-118}{vol. XX, p. 118}.

Let us write these intervals, taken in any order as a singly infinite sequence, as follows:
\[(c_1 \ldots d_1), (c_2 \ldots d_2), \ldots, (c_\nu \ldots d_\nu), \ldots.\tag{15}\]

Since we take them to be so large that if enlarged in any way they would lose their relation to \(S\), namely that \(S\) is everywhere dense in them, it follows easily that this condition completely determines them for each \(S\), that they do not abut one another, and that the set \(S\) is not everywhere dense in the space between any two of them.

Besides these intervals (15), all of whose points belong to the set \(S\), there will in general be another set of intervals, which, if it consists of infinitely many intervals, is likewise of the \emph{first} cardinality and is likewise determined by the set \(S\); each of these intervals is to contain a \emph{perfect part} of \(S\) that is everywhere dense in none of its subintervals and to which the endpoints of the interval belong. These intervals too are to be taken so large that if enlarged further they would cease to stand in the specified relation to \(S\). We shall denote this \emph{second} set of intervals by:
\[(e_1 \ldots f_1), (e_2 \ldots f_2), \ldots, (e_\nu \ldots f_\nu), \ldots.\tag{16}\]

We shall correspondingly denote the perfect parts of \(S\) contained in these intervals by:
\[S_1, S_2, \ldots, S_\nu, \ldots.\tag{17}\]

It follows at once from the explanation we have given that the intervals of (15) meet intervals of sequence (16) \emph{at most} at their endpoints, and otherwise lie entirely outside them.

We now have the following decomposition of the perfect set \(S\):
\[S \equiv \Sigma(c_\nu \ldots d_\nu) + \Sigma S_\nu. \tag{18}\]
\NFolio{M23}{487}Here we must note that, since \(e_\nu\) and \(f_\nu\) are always points of \(S_\nu\) and since intervals of sequence (15) may touch intervals of sequence (16), terms of the first sum in our equation (18) can have individual points in common with terms of the second sum. To free the decomposition (18) of the set \(S\) from this inconvenience, let \(\bar{S}_\nu\) be the set that results from \(S_\nu\) when we remove the point or the two points that \(S_\nu\) might have in common with at most two intervals of sequence (15) (namely, to the left or to the right), so that \(S_\nu \equiv \bar{S}_\nu\) in all cases where there are no such points of contact, while in the other cases we have either \(S_\nu \equiv \bar{S}_\nu + e_\nu + f_\nu\), or \(\equiv \bar{S}_\nu + e_\nu\), or \(\equiv \bar{S}_\nu + f_\nu\), according as \(S_\nu\) abuts intervals of sequence (15) on both sides, or has a point in common with one of these intervals only on its left or only on its right.

We can now plainly also write:
\[S \equiv \Sigma(c_\nu \ldots d_\nu) + \Sigma \bar{S}_\nu, \tag{19}\]
and here \(S\) is decomposed into parts \((c_\nu \ldots d_\nu)\) and \(\bar{S}_\nu\) that are without connection with one another.

Each part \((c_\nu \ldots d_\nu)\), since it is itself a continuum, has the cardinality of \((0 \ldots 1)\); but the same holds, as we proved above, for each part \(S_\nu\), and consequently also for the part \(\bar{S}_\nu\), since it comes from \(S_\nu\) by removing at most two points. (This last point is easy to prove using the method I used in Borchardt’s Journal, \Go{en-f-C84-254}{vol. 84, p. 254}.)

Thus in formula (19) we have now decomposed \(S\) into a \emph{finite} or \emph{countably infinite} number of subsets \((c_\nu \ldots d_\nu)\) and \(\bar{S}_\nu\), \emph{each} of which has the cardinality of the linear continuum.

By a well-known theorem proved in Borchardt’s Journal, vol. 84, the perfect set \(S\) therefore also has the cardinality of \((0 \ldots 1)\), and hence \emph{all} linear \emph{perfect} sets are of \emph{equal} cardinality.

In a later section I shall prove the same theorem for perfect sets belonging to a space of \(n\) dimensions.

For now, however, I want to stay with \emph{linear} point sets and show what conclusion we can draw from the theorem just proved about the cardinalities of \emph{closed} linear sets.

If the \emph{closed} linear set \(P\) is \emph{not} of the \emph{first} cardinality, that is, if it is irreducible, then by Theorem E' in \Go{en-M23-s17}{§ 17} it splits into a definite set \(R\) of the \emph{first} cardinality and a definite perfect set \(S\), so that: \NFolio{M23}{488}\[P \equiv R + S.\]
If we write \(R\) in the form \(\{r_\nu\}\), then we have:
\[P \equiv \{r_\nu\} + S. \tag{20}\]

Let \(\{\eta_\nu\}\) be any point set of the \emph{first} cardinality contained in the interval \((0 \ldots 1)\), \(\{u\}\) the set of the remaining points of this interval, \(\{\vartheta_\nu\}\) any point set of the \emph{first} cardinality contained in \(\{u\}\), and \(\{v\}\) the totality of all remaining points of the set \(\{u\}\); we then have:
\[\begin{aligned} (0 \ldots 1) &\equiv \{\eta_\nu\} + \{\vartheta_\nu\} + \{v\} \\ \{u\} &\equiv \{\vartheta_{2\nu}\} + \{\vartheta_{2\nu-1}\} + \{v\},\end{aligned}\]
and because:
\[\{\eta_\nu\} \sim \{\vartheta_{2\nu}\}; \quad \{\vartheta_\nu\} \sim \{\vartheta_{2\nu-1}\}; \quad \{v\} \sim \{v\},\]
it follows that:
\[(0 \ldots 1) \sim \{u\},\]
and hence also:
\[S \sim \{u\}. \tag{21}\]
Now we have:
\[(0 \ldots 1) \equiv \{\eta_\nu\} + \{u\}. \tag{22}\]
From formulas (20), (21), and (22) it now follows that:
\[P \sim (0 \ldots 1), \tag{23}\]
that is, if the closed linear point set \(P\) does not have the \emph{first} cardinality, it has the cardinality of the linear continuum.

We thus have the following theorem:

\emph{An infinite closed linear point set has either the first cardinality or the cardinality of the linear continuum, so it can be thought of either in the form Funct. \((\nu)\) or in the form Funct. \((x)\), where \(\nu\) is a finite whole number that varies without bound and \(x\) is an arbitrary number allowed to vary freely over the interval \((0 \ldots 1)\).}

That this remarkable theorem also holds more widely, for linear point sets that are \emph{not closed} and likewise for all \(n\)-dimensional point sets, will be proved in later sections. (Cf. Borchardt’s Journal, \Go{en-f-C84-257}{vol. 84, p. 257}.)

From this, with the help of the theorems \emph{proved} in \Go{en-f-M21b-582}{vol. XXI, p. 582}, we shall conclude that the \emph{linear continuum has the cardinality of the second number class (II.).}

\Sp{Halle}, November 15, 1883.

\Center{(To be continued).}
\UnitStart{A04}{1}{1884b. On the Cardinality of Perfect Sets}{1}
\Source{Acta Mathematica 4 (1884), pp. 381–392}
\NFolio{A04}{381}\ChapTitle{On the Cardinality of Perfect Sets of Points.}
\Center{Extract from a Letter to the Editor}
\Center{By}
\Center{G. Cantor}
\Center{in Halle.}
\(\ldots\) As for my theorem, which says that \emph{perfect} sets of points all have the same cardinality, namely the cardinality of the \emph{continuum}, I propose to prove it, restricting myself at first to perfect linear sets,\Fn{Mr. I. Bendixson, whom Mr. Cantor invited to try to prove this same theorem, presented a proof at the seminar meeting at the University of Stockholm on November 21, 1883. This proof, which was found without its author knowing of the research that Mr. Cantor is kind enough to let me publish here, was presented to the Royal Academy of Sciences in Stockholm on December 12, 1883. It appears in \Sp{Bihang till Svenska Vetenskapsakademiens Handlingar}. Mr. Bendixson's proof covers the case of a perfect set of \(n\) dimensions. \NPar \emph{The Editor.}} as follows. Let \(S\) be any perfect set of points \emph{that is not dense throughout any interval}, however small; we assume that \(S\) is contained in the interval \((0\ldots 1)\), whose endpoints \(0\) and \(1\) belong to \(S\). It is obvious that all the other cases in which the perfect set is not dense throughout any interval can be reduced to this one by projection.

Now, as my discussion in \Sp{Acta mathematica}, vol. 2, p. 378, shows, there are infinitely many distinct intervals, quite separate from one another, which we think of as arranged by size, \NFolio{A04}{382}so that the smaller intervals come after the larger ones; in this order we denote them by:
\[(a_1\ldots b_1), (a_2\ldots b_2), \ldots, (a_\nu\ldots b_\nu), \ldots. \tag{1}\]
In relation to the set \(S\), they are such that no point of \(S\) falls in the interior of any of them, while their endpoints \(a_\nu\) and \(b_\nu\), together with the other limit points of the set of points \(\{a_\nu, b_\nu\}\), belong to \(S\) and determine it. We denote by \(g\) any one of these other limit points of \(\{a_\nu, b_\nu\}\), and by \(\{g\}\) their set; we have:
\[S \equiv \{a_\nu\}+\{b_\nu\}+\{g\}. \tag{2}\]
Moreover, sequence (1) of intervals is such that the space between any two of them, \((a_\nu\ldots b_\nu)\) and \((a_\mu\ldots b_\mu)\), always contains infinitely many others, and, in addition, if \((a_\rho\ldots b_\rho)\) is any one of these intervals, there are others in the same sequence (1) that come arbitrarily close to the point \(a_\rho\), and also others that come arbitrarily close to the point \(b_\rho\); for \(a_\rho\) and \(b_\rho\), as \emph{points} belonging to the perfect set \(S\), are also its \emph{limit points.}

With that established, I take any set of the first cardinality:
\[\varphi_1, \varphi_2, \ldots, \varphi_\nu, \ldots, \tag{3}\]
a set of distinct points all lying in the interval \((0\ldots 1)\), \emph{throughout which they are dense}; I assume only that these endpoints \(0\) and \(1\) are not among the \(\varphi_\nu\).

As an example of a set of the kind we need here, let me recall the sequence in which I arranged the set of all rational numbers \(\geqq 0\) and \(\leqq 1\) in \Sp{Acta mathematica}, vol. 2, p. 319, and from which for our purpose we need only remove the first two terms, which are \(0\) and \(1\).

But I want to keep sequence (3) in its full generality.

Here is what I now claim: \emph{the set of points \(\{\varphi_\nu\}\) and the set of intervals \(\{(a_\nu\ldots b_\nu)\}\) can be put in one-to-one correspondence in such a way that if \((a_\nu\ldots b_\nu)\) and \((a_\mu\ldots b_\mu)\) are any two intervals belonging to sequence} (1), \emph{and \(\varphi_{k_\nu}\) and \(\varphi_{k_\mu}\) are the corresponding points of sequence} (3), \emph{then the number \(\varphi_{k_\nu}\) is always less than or greater than} \NFolio{A04}{383}\emph{\(\varphi_{k_\mu}\) according as, in the segment \((0\ldots 1)\), the interval \((a_\nu\ldots b_\nu)\) comes before or after the interval \((a_\mu\ldots b_\mu)\).}\Fn{So this is not about the positions \(\nu\) and \(\mu\) that these intervals occupy in sequence (1).}

Such a correspondence between the two sets \(\{\varphi_\nu\}\) and \(\{(a_\nu\ldots b_\nu)\}\) can be established, for example, by the following rule:

We assign to the interval \((a_1\ldots b_1)\) the point \(\varphi_1\). To the interval \((a_2\ldots b_2)\) we assign the term of smallest index in sequence (3)—we denote it by \(\varphi_{k_2}\)—that is greater or less than \(\varphi_1\) according as the interval \((a_2\ldots b_2)\) comes after or before \((a_1\ldots b_1)\) in the segment \((0\ldots 1)\). We then assign to the interval \((a_3\ldots b_3)\) the term of smallest index that is greater or less than \(\varphi_1\) and than \(\varphi_{k_2}\) according as, in the segment \((0\ldots 1)\), the interval \((a_3\ldots b_3)\) comes after or before the intervals \((a_1\ldots b_1)\) and \((a_2\ldots b_2)\), respectively.

In general, we assign to the interval \((a_\nu\ldots b_\nu)\) the term of smallest index in sequence (3)—we will call it \(\varphi_{k_\nu}\)—that is greater or less than each of the points \(\varphi_1,\penalty300  \varphi_{k_2},\penalty300  \ldots,\penalty300  \varphi_{k_{\nu-1}}\) already assigned according as the interval \((a_\nu\ldots b_\nu)\) comes after or before the corresponding intervals \((a_1\ldots b_1),\penalty300  (a_2\ldots b_2),\penalty300  \ldots,\penalty300  (a_{\nu-1}\ldots b_{\nu-1})\) in the segment \((0\ldots 1)\).

I claim that by this rule \emph{the points \(\varphi_1,\penalty300  \varphi_2,\penalty300  \ldots,\penalty300  \varphi_\nu,\penalty300  \ldots\) of sequence} (3) \emph{will, one after another, though in an order different from that prescribed by sequence} (3), \emph{be assigned}, \textbf{all} \emph{of them, to distinct intervals of sequence} (1); for every relation of greater or less among finitely many points of sequence (3) is matched several times by a like relation of position in the segment \((0\ldots 1)\) among the same number of intervals of sequence (1). This is because the set \(S\) is a perfect set that is not dense in any interval, however small.

For simplicity, we will set:
\[\varphi_1 = \psi_1; \varphi_{k_2} = \psi_2; \ldots; \varphi_{k_\nu} = \psi_\nu; \ldots.\]
Consequently, the following sequence
\[\psi_1, \psi_2, \ldots, \psi_\nu, \ldots\tag{4}\]
\NFolio{A04}{384}consists of exactly the same elements as sequence (3); \emph{the two sequences} (3) \emph{and} (4) \emph{differ only in the order of their terms.}

The sequence (4) of points \(\psi_\nu\) thus has this remarkable relation to the sequence (1) of intervals: whenever \(\psi_\nu\) is less or greater than \(\psi_\mu\), \(a_\nu\) and \(b_\nu\) are also less or greater than \(a_\mu\) and \(b_\mu\), respectively. And let me recall once more that the set \(\{\psi_\nu\}\), since it coincides with the given set \(\{\varphi_\nu\}\) apart from the order of the terms, is dense throughout the segment \((0\ldots 1)\), and that the endpoints of that segment, \(0\) and \(1\), do not belong to this set.

The consequences of such a correspondence between the two sets \(\{\psi_\nu\}\) and \(\{(a_\nu\ldots b_\nu)\}\) are now, as is \emph{easy} to prove, the following:

\emph{If \((a_{\lambda_1}\ldots b_{\lambda_1}),\penalty300  (a_{\lambda_2}\ldots b_{\lambda_2}),\penalty300  \ldots,\penalty300  (a_{\lambda_\nu}\ldots b_{\lambda_\nu}),\penalty300  \ldots\) is any sequence of intervals belonging to sequence} (1) \emph{that converge indefinitely either to the point \(a_\rho\) or to the point \(b_\rho\), then the corresponding sequence of points \(\psi_{\lambda_1},\penalty300  \psi_{\lambda_2},\penalty300  \ldots,\penalty300  \psi_{\lambda_\nu},\penalty300  \ldots\), all belonging to sequence} (4), \emph{converges indefinitely to the point \(\psi_\rho\), and conversely.}

\emph{If \((a_{\lambda_1}\ldots b_{\lambda_1}),\penalty300  (a_{\lambda_2}\ldots b_{\lambda_2}),\penalty300  \ldots,\penalty300  (a_{\lambda_\nu}\ldots b_{\lambda_\nu}),\penalty300  \ldots\) is any sequence of the same kind, but its terms converge indefinitely to a point \(g\) of the set \(S\) (see formula} (2) \emph{and the meaning of \(g\)), then the corresponding sequence \(\psi_{\lambda_1},\penalty300  \psi_{\lambda_2},\penalty300  \ldots,\penalty300  \psi_{\lambda_\nu},\penalty300  \ldots\) in turn converges indefinitely to a definite point of the segment \((0\ldots 1)\) that does not coincide with any point of sequence} (3) \emph{or} (4) \emph{and that, moreover, is entirely determined by \(g\). We will denote this point corresponding to \(g\) by \(h\). Conversely, let \(h\) be any point of the segment \((0\ldots 1)\) that does not belong to sequence} (3) \emph{or} (4); \emph{it determines a point \(g\) of the set \(S\) different from the points \(a_\nu\) and \(b_\nu\); so the two variable numbers \(g\) and \(h\) are each a single-valued function of the other, and the sets \(\{g\}\) and \(\{h\}\) are therefore certainly of the same cardinality.}

This gives the proof of the theorem in question.

For by formula (2) we have:
\[S \equiv \{a_\nu\}+\{b_\nu\}+\{g\}.\]

Then it is obvious that
\[(0\ldots 1) \equiv \{\varphi_{2\nu}\}+\{\varphi_{2\nu-1}\}+\{h\}.\]
\NFolio{A04}{385}But since we have the following formulas:
\[\{a_\nu\} \sim \{\varphi_{2\nu}\}; \{b_\nu\} \sim \{\varphi_{2\nu-1}\} \text{ and } \{g\} \sim \{h\},\]
we infer from Theorem (E) in \Sp{Acta Mathematica}, vol. 2, p. 318, the formula
\[S \sim (0\ldots 1);\]
that is, the perfect set \(S\) has the same cardinality as the continuous segment \((0\ldots 1)\), which was to be proved.

\ShortRule
\(\ldots\) This proof has the advantage of revealing to us a large, remarkable class of \emph{continuous} functions of a real variable \(x\), whose properties give rise to interesting investigations, whether we consider them in light of the definition that comes out of our argument \emph{or try to express them in the form of trigonometric series, which they certainly admit, because these continuous functions do not have infinitely many maxima and minima.}

Indeed, we can define in the interval \((0\ldots 1)\) a function \(\psi(x)\) that satisfies the following conditions:

When \(x\) lies in any one of the intervals \((a_\nu\ldots b_\nu)\), that is, for \(a_\nu \leqq x \leqq b_\nu\), \(\psi(x)\) is equal to \(\psi_\nu\); when \(x\) takes a value \(g\) that arises as the limit of a sequence of intervals \((a_{\lambda_1}\ldots b_{\lambda_1}),\penalty300  \ldots,\penalty300  (a_{\lambda_\nu}\ldots b_{\lambda_\nu}),\penalty300  \ldots\), we define:
\[\psi(g) = h = \lim_{\nu=\infty} \psi_{\lambda_\nu}. \tag{5}\]

\emph{Certainly, the function \(\psi(x)\)}, from what we have seen, \emph{is a continuous, monotone function}\Fn{This is an \emph{expression} introduced by Mr. Ch. Neumann (see \emph{Ueber die nach Kreis-, Kugel- und Cylinder-functionen fortschreitenden Entwickelungen.} Leipzig 1881, p. 26).} \emph{of the continuous variable \(x\); as \(x\) increases from \(0\) to \(1\), \(\psi(x)\) varies continuously from \(0\) to \(1\) without decreasing; its geometric picture} \NFolio{A04}{386}\emph{consists of a stairlike set of straight line segments, all parallel to the \(x\)-axis, and certain points in between that make the curve a continuum.} A particular case of these functions is already included in an example I mentioned in \Sp{Acta mathematica}, vol. 2, p. 407. If we set
\[z = \frac{c_1}{3}+\frac{c_2}{3^2}+\ldots+\frac{c_\rho}{3^{\rho}}+\ldots, \tag{6}\]
where the coefficients \(c_\rho\) may take either of the two values \(0\) and \(2\) at will and the series may consist of finitely or infinitely many terms, the set \(\{z\}\) is a \emph{perfect} set \(S\) lying in the interval \((0\ldots 1)\); the endpoints \(0\) and \(1\) belong to the set \(\{z\}\). Moreover, the set \(\{z\} = S\) here is such that it is not dense throughout any interval, however small. Finally, we can also verify that this set \(S = \{z\}\) has a \emph{size} \(\mathfrak{I}(S)\) (a \emph{notion} that I will explain in a moment) equal to zero.

Here we get the points we denoted by \(b_\nu\) from formula (6) for \(z\) by taking \(c_\rho = 0\) from some \(\rho\) greater than \(1\) onward, so that all the \(b_\nu\) are included in the formula:
\[b_\nu = \frac{c_1}{3}+\frac{c_2}{3^2}+\ldots+\frac{c_{\mu-1}}{3^{\mu-1}}+\frac{2}{3^{\mu}}. \tag{7}\]
We get the points \(a_\nu\) from the same formula for \(z\) by taking \(c_\rho\) always equal to \(2\) from some \(\rho\) onward. Thus, by the equation
\[1 = \frac{2}{3}+\frac{2}{3^2}+\frac{2}{3^3}+\ldots,\]
if we take \(c_\mu = 0\), \(c_{\mu+1} = c_{\mu+2} = \ldots = 2\), we have:
\[a_\nu = \frac{c_1}{3}+\frac{c_2}{3^2}+\ldots+\frac{c_{\mu-1}}{3^{\mu-1}}+\frac{1}{3^{\mu}}. \tag{8}\]
Let us now link the variable \(z\) to another variable \(y\), defined by the formula
\[y = \frac{1}{2}\left( \frac{c_1}{2}+\frac{c_2}{2^2}+\ldots+\frac{c_\rho}{2^{\rho}}+\ldots \right),\tag{9}\]
\NFolio{A04}{387}in which we agree that the coefficients \(c_\rho\) have the same values as in (6).

With this link, \(y\) obviously becomes a function of \(z\), which we call \(\psi(z)\). Notice now that the two values of \(\psi(z)\) for \(z = a_\nu\) and for \(z = b_\nu\) become equal, namely:
\[\psi(a_\nu) = \psi(b_\nu) = \frac{1}{2}\left( \frac{c_1}{2^1}+\frac{c_2}{2^2}+\ldots+\frac{c_{\mu-1}}{2^{\mu-1}}+\frac{2}{2^{\mu}} \right).\]
This gives a continuous and monotone function \(\psi(x)\) of the continuous variable \(x\), defined as follows:

For \(a_\nu < x < b_\nu\) we set \(\psi(x) = \psi(a_\nu) = \psi(b_\nu)\), and for \(x = z\) we have \(\psi(x) = y = \psi(z)\).

Mr. L. Scheeffer in Berlin has observed that this function \(\psi(x)\), like many others, contradicts a theorem of Mr. Harnack's (see \Sp{Math. Annalen}, vol. 19, p. 241, Theorem 5). Indeed, this function \(\psi(x)\) has derivative \(\psi'(x)\) equal to zero for all values of \(x\) except those we have called \(z\); these form a perfect set \(\{z\}\) whose size \(\mathfrak{I}(\{z\})\) is equal to zero. But Mr. Scheeffer also told me that he could replace this theorem with another that would leave no room for doubt. I hope he will soon publish in the \Sp{Acta} his research on this subject as well as on various other interesting questions he is working on.

\ShortRule
\(\ldots\) In the preceding discussion I proved that all perfect linear sets of points that are not dense in any part of the segment in which they lie, however small, have the same cardinality as the linear continuum.

Now take an \emph{arbitrary} perfect linear set of points \(S\) lying in the interval \((-\omega\ldots+\omega)\). I say that this set \(S\) too has the cardinality of the continuum \((0\ldots 1)\).

Indeed, since we have already dealt with the case where the set \(S\) is not dense in any continuous part of the segment \((-\omega\ldots+\omega)\), let us take \NFolio{A04}{388}any interval \((c\ldots d)\) in whose interior \(S\) is everywhere dense. All the points of \((c\ldots d)\) will also belong to \(S\), because \(S\) is a perfect set.

The set of points \((c\ldots d)\) is a subsystem of \(S\), and \(S\) is a subsystem of the segment \((-\omega\ldots+\omega)\). As the set \((c\ldots d)\) has the same cardinality as the set \((-\omega\ldots+\omega)\), we likewise conclude that \(S\) has the same cardinality as \((-\omega\ldots+\omega)\), that is, the cardinality of \((0\ldots 1)\); for we have the general theorem:

“\emph{Given a well-defined set \(M\) of any cardinality, a subset \(M'\) taken from \(M\), and a subset \(M''\) taken from \(M'\), if the last system \(M''\) has the same cardinality as the first \(M\), then the intermediate set \(M'\) always has the same cardinality as \(M\) and \(M''\) as well.}” (See \Sp{Acta mathematica}, vol. 2, p. 392.)

When a set \(P\) is such that its first derived set \(P^{(1)}\) is one of its divisors, I call \(P\) a \emph{closed set.}

Every \emph{closed} set \(P\) of cardinality greater than the first decomposes, as we know, in only one way into a set \(R\) of the first cardinality and a perfect set \(S\). From this, with the help of the theorems we have established, we conclude the following: “\emph{All closed sets of points fall into two classes: some are of the first cardinality, and the others have the cardinality of the arithmetic continuum.}” In a forthcoming communication I will show that this division into two classes also holds for sets of points that are \emph{not closed.} This will lead us, with the help of the principles of § 13 of my paper in \Sp{Acta mathematica}, vol. 2, p. 390, to determine the \emph{cardinality} of the \emph{arithmetic continuum} by proving that it coincides with that of the \emph{second number class (II).}

\ShortRule
\(\ldots\) There is a \emph{notion} of \emph{volume} or \emph{size} that applies to any set \(P\) lying in a flat space \(G_n\) of \(n\) dimensions, whether the set \(P\) is continuous or not.

When \(P\) reduces to a continuous set of \(n\) dimensions, or to a system of such sets, this notion coincides with the ordinary notion of volume.

\NFolio{A04}{389}When \(P\) is a continuum of fewer than \(n\) dimensions, the value of the volume becomes zero; the same happens when \(P\) is such that \(P^{(1)}\) has the first cardinality, and in various other cases too. But what may seem surprising at first is that this volume, which I denote by \(\mathfrak{I}(P)\), sometimes has a value different from zero for sets \(P\) contained in \(G_n\) of the kind that are not dense in any continuous \(n\)-dimensional part of \(G_n\), however small.

I arrive at this general notion of the \emph{volume} or \emph{size} \(\mathfrak{I}(P)\) of an \emph{arbitrary} set \(P\) contained in \(G_n\) by taking \emph{each} point \(p\) belonging to \(P\) or to \(P^{(1)}\) as the center of an \(n\)-dimensional ball of radius \(\rho\), which we will call \(K(p, \rho)\). The least common multiple of all these balls \(K(p, \rho)\) (see the definition of the least common multiple, \Sp{Acta mathematica}, vol. 2, p. 357), namely
\[\mathfrak{M}[K(p, \rho)]\]
(where \(\rho\) is a constant), is, for each value of \(\rho\), a set made up of continuous pieces of \(n\) dimensions, and its volume can be found by the usual rules using an \(n\)-fold integral.

Let \(f(\rho)\) be the value of this integral; \(f(\rho)\) is a continuous function of \(\rho\) that decreases as \(\rho\) decreases. I use the limit of \(f(\rho)\) as \(\rho\) tends to zero to define the volume \(\mathfrak{I}(P)\), so that we have:
\[\mathfrak{I}(P) = \lim_{\rho=0} f(\rho). \tag{10}\]

\emph{I point out expressly} that this value of the \emph{volume} or \emph{size} of any set \(P\) contained in a flat continuous space \(G_n\) of \(n\) dimensions depends entirely on the flat space \(G_n\) itself, of which \(P\) is taken to be a part, and in particular on the number \(n\). Thus, if we consider \emph{the same set \(P\)} as a constituent part of another flat continuous space \(H_m\), the value of the volume of \(P\) relative to the space \(H_m\) generally differs from that for the same set \(P\) considered as a constituent part of \(G_n\).

A square of side length one, for example, has \emph{size} zero when it is considered a constituent part of space of three \NFolio{A04}{390}dimensions, but it has size \(1\) when we consider it part of a two-dimensional plane. This general notion of \emph{volume} or \emph{size} is indispensable to me for the research on the \emph{dimensions} of \emph{continuous sets} that I promised in \Sp{Acta mathematica}, vol. 2, p. 407, and that I will send you later for your journal.

If we confine ourselves here to \emph{linear} sets of points lying in the interval \((0\ldots 1)\), the \emph{volume} or \emph{size} of such a set \(P\) is easily found by following the method described in \Sp{Acta mathematica}, vol. 2, p. 378, where we considered intervals denoted by \((c_\nu\ldots d_\nu)\) and linked by a clear rule to \(P\) and \(P^{(1)}\), or, as I put it there, to \(\mathfrak{M}(P, P^{(1)})\). There we set:
\[\sum (d_\nu-c_\nu) = \sigma,\]
where \(\sigma\) is a definite positive quantity \(\leqq 1\). Now in our case you can easily convince yourself that we have:
\[\mathfrak{I}(P) = 1-\sigma. \tag{11}\]

\ShortRule
\(\ldots\) Perfect linear sets of points \(S\) that are not dense in any interval, however small, generally have a size \(\mathfrak{I}(S)\) different from zero, but they may also have a size \(\mathfrak{I}(S)\) equal to zero.

As for those for which \(\mathfrak{I}(S)\) is different from zero, they can be reduced by composition (addition) both to those for which \(\mathfrak{I}(S) = 0\) and to perfect sets that not only have a size different from zero, but all of whose \emph{perfect} parts that we get by restricting to subintervals of \((0\ldots 1)\) have \emph{in turn} a size different from zero.

For \emph{this last class} of perfect linear sets there is a very simple proof of the theorem proved above, that their cardinality is that of the continuum.

\NFolio{A04}{391}Indeed, take such a perfect set \(S\) in the interval \((0\ldots 1)\) and suppose that the endpoints \(0\) and \(1\) belong to \(S\); we first form the sequence (1) of intervals \((a_\nu\ldots b_\nu)\) that belong, in the sense already explained, to the perfect set \(S\).

Let \(x\) be any quantity \(> 0\) and \(\leqq 1\). We denote by \(S_x\) the set made up of all the points of \(S\) that lie in the interval \((0\ldots x)\), and define a function \(\varphi(x)\) by the following conditions:
\[\varphi(0) = 0, \quad \varphi(x) = \mathfrak{I}(S_x) \quad \text{ for } x > 0 \text{ and } \leqq 1.\]
This function \(\varphi(x)\) is, as we readily see, continuous and monotone in the interval \((0\ldots 1)\); for the value \(x = 1\) it takes the value \(\varphi(1) = \mathfrak{I}(S) = c\), which is different from zero by the assumption about \(S\). Moreover, in each of the intervals \((a_\nu\ldots b_\nu)\), that is, for \(a_\nu \leqq x \leqq b_\nu\), it keeps a constant value \(\varphi(x) = \varphi(a_\nu) = \varphi(b_\nu)\); when \(x\) is less than \(a_\nu\) we always have \(\varphi(x) < \varphi(a_\nu)\), and when \(x\) is greater than \(b_\nu\) we have \(\varphi(x) > \varphi(b_\nu)\). \emph{This is because} we have assumed a set \(S\) such that every perfect subset that we get by restricting to subintervals of \((0\ldots 1)\) in turn has a \emph{size} different from zero.

The continuous function \(\varphi(x)\) takes all values between \(0\) and \(c\); it takes each of the values equal to \(\varphi(a_\nu) = \varphi(b_\nu)\) infinitely many times, namely for all \(x\) that are \(\geqq a_\nu\) and \(\leqq b_\nu\); but it takes \emph{only once} each value \(h\) of the interval \((0\ldots c)\) that is different from the values \(\varphi(a_\nu) = \varphi(b_\nu)\), at a \emph{distinct} value \(g\) of \(x\), where \(g\) differs from all the values belonging to the intervals \((a_\nu\ldots b_\nu)\), whether the endpoints \(a_\nu\) and \(b_\nu\) or the values in between.

And since each of these values \(g\) of \(x\) has a corresponding value \(h = \varphi(g)\) different from the values \(\varphi(a_\nu) = \varphi(b_\nu)\), and vice versa, we have, as in our first proof:
\[\{g\} \sim \{h\},\]
from which we conclude, as above, that the cardinality of \(S\) is that of the continuum \((0\ldots c)\).

\ShortRule
\NFolio{A04}{392}\(\ldots\) After arriving at these results I went back to my research on trigonometric series, which I published thirteen years ago now and had long since set aside. Not only have I managed to prove that the theorem in \Sp{Acta mathematica}, vol. 2, p. 348, still holds when the system of points I denoted there by \(P\) is such that its derived set \(P^{(1)}\) has the first cardinality, but I now even have some results for the case in which \(P^{(1)}\) has a cardinality greater than the first; I will send them to you another time.

Halle, November 15, 1883.

\UnitStart{R84}{1}{1884c. Review of H. Cohen}{1}
\Source{Deutsche Litteraturzeitung 5 (1884), columns 266–268}
\NFolio{R84}{266}\Center{Philosophy.}
\noindent \textbf{Herm. Cohen}, Das Princip der Infinitesimalmethode und seine Geschichte. Ein Kapitel zur Grundlegung der Erkenntniskritik. Berlin, Dümmler, 1883. VII and 162 pp. large \(8^{\text{o}}\). M. 3.60.

This work sets out to incorporate the concept of the infinitely small, or differential, which has proved so successful both in mathematics and in its applications to natural science, into the system of transcendental idealism, and to show that it is indispensable there, that it is connected as closely as possible with the concepts of “quality” and “reality,” that it sprang from a “mechanical motive,” and that it coincides with “intensive” magnitude or, what is supposed to mean the same thing, with “inextensive” and “protensive” magnitude.

Anyone at all familiar both with the nature of the subject and with the extensive literature on it, representing the most diverse points of view, anyone who knows the uncertainty and contradictions found in accounts of the subject even among outstanding mathematicians and no less among noted philosophers, will not overlook the difficulties that confronted the author, not only in the peculiar nature of the material but also in the multiplicity of views he had to take into account. Through his acquaintance with the works of mathematicians and physicists both ancient and modern, he seems particularly well qualified to restore Plato’s motto, “Μηδεὶς ἀγεωμέτρητος εἰσίτω μοῦ τὴν στέγην,”\Qm{58}\Qt{58}{“Let no one unversed in geometry come under my roof.”} all too much neglected in recent times, to \NFolio{R84}{267}its rightful place; we learned this already from his paper “Platons Ideenlehre und die Mathematik, 1878.” In the present work we see the incisive and learned work of the Kantian who holds consistently to a firm, immovable standpoint and makes it his business to seek out the material on the differential in the extensive literature of mathematics and natural science, to gather it and make it his own, with the intention of giving it the form that accords with the philosophical system he upholds.

We do not dispute the scientific value of this attempt when we judge the author’s essential assumptions, as well as his results, inadmissible.

Following Kant, the author nowhere properly distinguishes the psychological foundation of the concept of number from its essential, logical content, which leads to the mistaken basic view that “the concept of magnitude presupposes time unconditionally.” The same could be said with equal justification of any other concept if one did not free it altogether from the soil of its psychological birthplace. The appeal to more recent mathematical accounts, which are supposed to confirm this opinion, rests on a misunderstanding, because the expression “inner intuition” is used there in a different, purely logical and metaphysical sense, and not in the sense of Kant’s transcendental aesthetic.

Recent investigations have shown that the general concept of number can be founded independently of the intuitions of time and space, so that, on the contrary, time and space borrow their most essential determining features from the arithmetical material of all rational and irrational numbers, whose totality is called the continuum of numbers. Every particular rational or irrational number is fully determined and delimited in purely conceptual terms, both in itself and in its relation to all the others; in a certain sense it presents us with a modification of \Sp{Being}. As for the so-called infinitely small numbers or differentials, they do not belong to the sphere of \Sp{Being}, but are nothing but modes of \Sp{Nonbeing}, of the \Sp{Changeable}, or of \Sp{Becoming}. Therefore they cannot under any circumstances be understood as magnitudes in the proper sense, as they are here, even if they are to have only the meaning of so-called “intensive” or “protensive” magnitudes. This is at bottom also Leibniz’s view, as Erdmann’s edition of his philosophical works, p. 436, makes unmistakably clear. In just the same way Gauss, in a letter to Schumacher dated July 12, 1831, takes issue with the view that differentials are magnitudes in the proper sense; he says that in their case “the infinite is only a façon de parler\Qm{59}\Qt{59}{“manner of speaking”},” “since what one is really speaking of is limits that certain ratios come as close to as one wishes, while others are allowed to grow without restriction.” To be sure, a little earlier in the same passage Gauss falls into another, no less disastrous error, by protesting without qualification “against the use of an infinite magnitude as a \Sp{completed} one, a use that in \NFolio{R84}{268}mathematics is \Sp{never} permitted.” Anyone familiar with the history of the sciences knows that this latter view is the prevailing one in nearly all systems, so it is no surprise to see Gauss uphold it so emphatically. Since we are imbued with the opposite conviction, we would instead rule out the use of the completed infinite \Sp{only where} it can be shown that there is nothing there but something finite that varies, as \Sp{for example} with \Sp{differentials}.

Halle on the Saale.

\Right{Georg Cantor.}
\UnitStart{R85}{1}{1885a. Review of G. Frege}{1}
\Source{Deutsche Litteraturzeitung 6 (1885), columns 728–729}
\NFolio{R85}{728}\Center{Mathematical Sciences.}
\noindent \textbf{G. Frege}, Die Grundlagen der Arithmetik. Eine logisch mathematische Untersuchung über den Begriff der Zahl. Breslau, Koebner, 1884. XIX and 119 pp. Large \(8^{\text{o}}\). M. 2.80.

The aim of this little book, to submit the foundations of arithmetic to a fresh inquiry, is a laudable one, for there is no doubt that this branch of mathematics, which serves as the basis of all the other mathematical disciplines, calls for a far deeper inquiry into its basic concepts and methods than it has in general received so far. It must also be acknowledged that the author has found the right point of view in insisting that both spatial and temporal intuition, and likewise all psychological factors, must be kept out of the concepts and principles of arithmetic, for only in this way can we secure their strictly logical purity and with it the right to apply the instrument of arithmetic to the objects of intuitive knowledge.

The author devotes by far the most space to a critical examination, from this point of view, of previous attempts to lay the foundations of arithmetic; the objections he raises to the relevant doctrines of Kant, Stuart Mill, and others are for the most part sound and deserve attention.

Less successful, however, it seems to me, is his own attempt to give the concept of number a rigorous foundation. For the author hits upon the unfortunate idea—and in this he seems to have followed a hint of Ueberweg’s in § 53 of his “System der Logik”—of taking what textbook logic calls the “extension of a concept” as the basis of the concept of number. He entirely overlooks the fact that the “extension of a concept” is in general quantitatively something completely indeterminate. Only in certain cases is the “extension of a concept” quantitatively determinate; then a definite number does indeed belong to it if it is finite, and a definite cardinality if it is infinite. But for any such quantitative determination of the “extension of a concept,” the concepts of “number” and “cardinality” must already be given from another source, and it is \Sp{getting things the wrong way around} to try to base these latter concepts on the concept of the “extension of a concept.”

If the author has missed this state of affairs, this must, I think, be put down to the fact that his error of principle does lie rather well hidden beneath the wrapping of his extremely subtle distinctions.

I therefore do not think the author is right, either, when he expresses the opinion in § 85 that what I call “cardinality” agrees with what he calls “Anzahl” (number). By the “cardinality of a \NFolio{R85}{729}totality or set of elements” (which may be of like or unlike kinds, simple or compound) I mean the general concept under which all sets equivalent to the given set, and only those, fall. Two sets are here called “equivalent” if they can be put into one-to-one correspondence with each other, element by element.

What I call an “enumeral or ordinal number” is another matter. I ascribe it only to “well-ordered sets,” and by the “enumeral or ordinal number of a well-ordered set” I mean the general concept under which all well-ordered sets similar to the given one, and only those, fall. I call two well-ordered sets “similar” if they can be mapped onto each other one-to-one, element by element, preserving the given order of the elements on both sides. For finite sets the two aspects, “cardinality” and “enumeral,” coincide in a way, because a finite set, as a “well-ordered set,” has one and the same ordinal number however its elements are arranged. With infinite sets, on the other hand, the difference between “cardinality” and “ordinal number” stands out as sharply as possible, as I showed clearly in my little book “Grundlagen einer allgemeinen Manigfaltigkeitslehre,” Leipzig 1883.

What the author says against my use of the word “Anzahl” seems to have little foundation. He appeals to popular usage, which in any case must not govern the fixing of scientific concepts, and which in this case, where it presumably refers only to finite sets, is hardly likely to be infringed by the way I have sharpened the concept of the enumeral.

Halle on the Saale.

\Right{Georg Cantor.}
\UnitStart{A07}{1}{1885b. Various Theorems}{1}
\Source{Acta Mathematica 7 (1885), pp. 105–124}
\NFolio{A07}{105}\ChapTitle{On Various Theorems in the Theory of Point Sets in an \(n\)-Fold Extended Continuous Space \(G_n\).}
\Center{Second Communication \Fn{Continuation of the paper in \Sp{Acta mathematica}, \Go{en-f-A02-409}{vol. 2, p. 409}.}}
\Center{By}
\Center{Georg Cantor}
\Center{in \Sp{Halle}.}
As I continue the account of my investigations of point sets, I shall \emph{first} set out briefly in \Go{en-A07-s1}{§ 1} the theorems that belong here, some of which already appear in a paper I published in vol. XXIII of the \Sp{Mathematische Annalen}, p. 453, and some of which have also been treated from different points of view in papers by Messrs. Bendixson and Phragmén (\Sp{Acta mathematica}, vol. 2, p. 415 and vol. 5, p. 47). I would like to confine myself here to a simple explanation and statement of the theorems in question and to a sketch of their proofs, for the full development can be found in the \Sp{Annalen} paper I have mentioned.

\Head{\SecMark{A07-s1}{§ 1}§ 1.}
In the theory of point sets it is very common to encounter \emph{properties} of point sets that satisfy the following \emph{two} conditions:

\NFolio{A07}{106}\emph{First:} if \(P\) denotes \emph{any} point set with the \emph{property in question} in a region \(H\) of \(G_n\), where \(H\) lies \emph{entirely} within finite bounds, and we divide \(H\), \emph{assigning the pieces of the boundary appropriately}, into a \emph{finite} number of \emph{subregions} \(H_1\), \(H_2\), \ldots, \(H_m\), in which the \emph{subsets} \(P_1\), \(P_2\), \ldots, \(P_m\) of \(P\) respectively lie, then \emph{there is always at least one} of these \emph{subsets} that also has the \emph{property in question.}

\emph{Second:} if \(P\) is \emph{any} point set with the \emph{property in question}, then \(P + Q\) always has the \emph{same} property, whatever \(Q\) may be.

Let \(\Upsilon\) now stand for \emph{any property of point sets} that satisfies these \emph{two} conditions; then the following general theorem holds:

\textbf{Theorem I.} \emph{“If \(H\) is any continuous part of \(G_n\) lying entirely within finite bounds, and \(P\) is a point set contained in \(H\) with the property \(\Upsilon\), then there is at least one point \(g\) of \(H\) situated so that, if \(K(\varrho)\) is the \(n\)-dimensional ball with center \(g\) and radius \(\varrho\), the part of \(P\) that lies in the region \(K(\varrho)\) always has the property \(\Upsilon\), however small the radius \(\varrho\) of the ball is taken to be.”}

By a \emph{closed} point set (ensemble fermé) I mean a set \(P\) for which the condition
\[\mathfrak{D}(P, P^{(1)}) = P^{(1)} \tag{1}\]
is satisfied. On the other hand, I call a point set \(P\) \emph{dense in itself} (ensemble condensé en soi) if it satisfies the equation
\[\mathfrak{D}(P, P^{(1)}) = P. \tag{2}\]
If a point set has \emph{no part dense in itself}, I call it a \emph{separated} point set.

To illustrate these definitions, let me point out that every \emph{perfect} point set is \emph{both closed and} \emph{dense in itself}, that the \emph{derived set} of a point set \emph{dense in itself} is always \emph{perfect}, and that \emph{isolated} point sets are a special kind of \emph{separated} set. Moreover, all \emph{closed} point sets of the \emph{first} cardinality (by Theorem A), \NFolio{A07}{107}as well as all sets of the form \(P - \mathfrak{D}(P, P^{(\Omega)})\), are \emph{separated} sets; the latter assertion can easily be proved with the help of Theorem III, which follows shortly. Later in this paper we shall find that \emph{all separated} sets have at most the \emph{first} cardinality.

\textbf{Theorem II.} \emph{“If a point set \(P\) in \(G_n\) is such that whenever \(H\) is a part of \(G_n\) lying entirely within finite bounds, the part of \(P\) contained in \(H\) is always finite or has the first cardinality, then \(P\) itself is either finite or of the first cardinality.”}

\textbf{Theorem III.} \emph{“Let \(Q\) be any closed point set, and let \(R\) be a point set such that, first, \(R\) has no point in common with \(Q\) and, second, if \(H\) is any continuous part of \(G_n\) containing not a single point of \(Q\), then the part of \(R\) lying in the region \(H\) is finite or has the first cardinality. Then \(R\) itself has at most the first cardinality.”}

To prove the last theorem I use an \(n\)-fold extended part of space made up of one or more separate \emph{continuous parts}, which I denote by
\[\Pi(\varrho, Q)\]
because it depends both on an arbitrary positive quantity \(\varrho\) and on the closed set \(Q\). It is formed from the set \(Q\) by taking together \emph{all} the \(n\)-dimensional balls of radius \(\varrho\) whose \emph{centers} are points of \(Q\). By the assumptions about \(R\), the part of \(R\) lying in the part of space
\[G_n - \Pi(\varrho, Q)\]
always has at most the \emph{first} cardinality, however small \(\varrho\) may be. On the other hand, \(\varrho\) can always be chosen small enough for this part of space \(G_n - \Pi(\varrho, Q)\) to contain any point \(r\) of \(R\) picked out beforehand, since otherwise that point would also belong to the \emph{closed} set \(Q\). From this it is easy to conclude, by letting \(\varrho\) become infinitely small, that \(R\) itself has \emph{at most} the first cardinality.

\textbf{Theorem D.} \emph{“If \(P\) is a point set in \(G_n\) such} \NFolio{A07}{108}\emph{that its first derived set \(P^{(1)}\) has a cardinality higher than the first, then there are always points that belong at once to all the derived sets \(P^{(\alpha)}\), where \(\alpha\) is any number of the first or second number class, and the totality of all these points, which is nothing other than \(P^{(\Omega)}\), is always a perfect set.”}

\textbf{Theorem E.} \emph{“If \(P\) is as in Theorem D and \(S = P^{(\Omega)}\) is the perfect set whose existence is asserted in Theorem D, then the difference}
\[R = P^{(1)} - S\]
\emph{always has at most the first cardinality, so the first derived set \(P^{(1)}\) of such a point set \(P\) can be divided into two parts \(R\) and \(S\) in such a way that}
\[P^{(1)} = R + S,\]
\emph{where \(R\) has at most the first cardinality and \(S\) is a perfect set.”}

\textbf{Theorem F.} \emph{“If \(P\) is as in Theorems D and E, then there is always a least number \(\alpha\) belonging to the first or second number class such that}
\[P^{(\alpha)} = P^{(\alpha+1)} = P^{(\alpha+\lambda)},\]
\emph{where \(\lambda\) is an entirely arbitrary finite or transfinite number. Thus already the \(\alpha\)th derived set of \(P\) is equal to the perfect set \(S\); that is, we have}
\[P^{(\alpha)} = P^{(\Omega)} = S.\text{”}\]

\textbf{Theorem G.} \emph{“If \(R\) is the set in Theorem E and \(\alpha\) the number so designated in Theorem F, then we always have}
\[\mathfrak{D}(R, R^{(\alpha)}) = 0\]
\emph{and all the more so}
\[\mathfrak{D}(R, R^{(\Omega)}) = 0.\text{”}\]

This last theorem, G, is due to Mr. Bendixson. The proofs of Theorems D, E, F, and G rest on Theorems I and III as well as on Theorems A, B, and C given earlier; the details can be found in the \Sp{Mathematische Annalen}, vol. XXIII.

The derived set \(P^{(1)}\), and hence all the higher derived sets of \emph{any} point set \(P\), are always \emph{closed} sets, and it is \NFolio{A07}{109}also easy to prove the converse, that \emph{every closed} set can be represented as the \emph{first} (or a higher) derived set of other sets (\Sp{Mathematische Annalen}, \Go{en-f-M23-470}{vol. XXIII, p. 470}). By our theorems we can therefore make the following assertion about \emph{closed} sets:

\textbf{Theorem H.} \emph{“If \(P\) is any closed point set, then it always consists of two essentially different, separate parts \(R\) and \(S\) (one of which may also be zero), so that}
\[P = R + S, \tag{3}\]
\emph{where \(R\) is a separated set and has at most the first cardinality, while \(S\), if it is not equal to zero, is a perfect set and therefore} (\Sp{Acta mathematica}, \Go{en-f-A04-381}{vol. 4, p. 381})\Fn{See also I. Bendixson, \emph{Sur la puissance des ensembles parfaits de points} (\Sp{Bihang till Svenska Vetenskapsakademiens handlingar} vol. 9, no. 6, 1884).} \emph{has the cardinality of the linear continuum. If the closed set \(P\) is finite or of the first cardinality, the part \(S\) vanishes, and from a certain least \(\alpha\) of the first or second number class on (this least \(\alpha\) is always of the first kind) we then have}
\[P^{(\alpha)} = 0.\]
\emph{But if the closed set \(P\) has a cardinality higher than the first, then \(S\) is always a nonzero perfect set, and from a certain least \(\alpha\) of the first or second number class on we have}
\[P^{(\alpha)} = P^{(\alpha+\lambda)} = S\]
\emph{and hence also}
\[P^{(\Omega)} = S.\]
\emph{The separated set \(R\) then has the property that}
\[\mathfrak{D}(R, R^{(\alpha)}) = \mathfrak{D}(R, R^{(\Omega)}) = 0.\]
\emph{All infinite closed point sets are either of the first cardinality or of the cardinality of the linear continuum} (\Sp{Mathematische Annalen}, \Go{en-f-M23-488}{vol. XXIII, p. 488}).”

I now want to show how all these theorems can be \emph{generalized} to \emph{arbitrary} point sets and hence also to point sets that are \emph{not closed}.

\NFolio{A07}{110}\Head{\SecMark{A07-s2}{§ 2}§ 2.}
If a point set \(P\) \emph{dense in itself} is such that the part of it lying in a sufficiently small neighborhood (that is, a ball with the point in question as center) of each of its points \emph{always}, that is, for \emph{all} its points, has \emph{one and the same cardinality}, we shall call such a set dense in itself a \emph{homogeneous} point set; and if that cardinality is the \(\alpha\)th, let \(P\) be called a \emph{homogeneous point set of the \(\alpha\)th order}. It is easy to show that a homogeneous set of the \(\alpha\)th order is itself always of the \(\alpha\)th cardinality.

Thus, for example, the set of \emph{all rational} numbers is a \emph{homogeneous} set of the \emph{first} order, while the set of \emph{all irrational} numbers is a \emph{homogeneous} set \emph{of the cardinality of the linear continuum.}

Now let \(P\) be an \emph{entirely arbitrary} point set in \(G_n\). It will consist of \emph{two kinds} of points. The \emph{first} are situated so that no other points of \(P\) lie in a \emph{sufficiently small} neighborhood of them; these are what are called the \emph{isolated} points of \(P\). The \emph{other} points of \(P\) are \emph{at the same time limit points} of \(P\) and so belong as \emph{points} to \(P^{(1)}\) as well.

We shall denote the totality of the \emph{former} by \(Pa\) and call it the \emph{adherence} of \(P\); let the totality of the latter be denoted by \(Pc\) and called the \emph{coherence} of \(P\).

We then have
\[Pc = \mathfrak{D}(P, P^{(1)})\tag{4}\]
\[P = Pa + Pc. \tag{5}\]
So \(Pa\) and \(Pc\) are definite parts of \(P\).

\(Pa\) is always an \emph{isolated} set or zero; \(Pc\) need be neither. It is also clear that \emph{every part of \(P\) that is dense in itself is also a part of \(Pc\), and that \(Pc\) is equal to \(P\) (so that \(Pa = 0\), and conversely) if and only if \(P\) is a set dense in itself.}

We can apply the same decomposition to \(Pc\), and if \(Pcc\) is denoted by \(Pc^2\), we have
\[Pc = Pca + Pc^2; \quad P = Pa + Pca + Pc^2.\]
\NFolio{A07}{111}If we write \(Pc^{\nu}\) for the \(\nu\)-fold iteration of the \emph{operation} \(c\) on \(P\), we also have
\[P = Pa + Pca + Pc^2a + \ldots + Pc^{\nu-1}a + Pc^{\nu}.\]
Let \(Pc^{\nu}\) be called the \(\nu\)th \emph{coherence} of \(P\).

But we can now also define by \emph{complete induction} the concept of the \(\gamma\)th \emph{coherence} of \(P\), where \(\gamma\) is an arbitrary \emph{transfinite} number.

If \(\gamma\) is a \emph{transfinite} number of the \emph{first} kind, we define
\[Pc^{\gamma} = (Pc^{\gamma-1})c. \tag{6}\]
But if \(\gamma\) is a \emph{transfinite} number of the \emph{second} kind, let
\[Pc^{\gamma} = \mathfrak{D}(\ldots, Pc^{\gamma'}, \ldots),\tag{7}\]
where \(\gamma'\) is to run through \emph{all} numbers less than \(\gamma\). To understand the last equation (7), note that \(Pc^{\gamma'}\) is \emph{always} contained \emph{entirely} in \(Pc^{\gamma''}\) if \(\gamma'' < \gamma'\).

With these conventions the equation
\[(Pc^{\gamma})c^{\delta} = Pc^{\gamma+\delta}\tag{8}\]
holds for all pairs of numbers \(\gamma\) and \(\delta\), and whatever \emph{finite} or \emph{transfinite} number \(\gamma\) may be, the following theorem holds, as is easy to prove:
\[P = \sum_{\gamma'=0,1,\ldots<\gamma} Pc^{\gamma'}a + Pc^{\gamma}. \tag{9}\]
Here the different parts on the right, \(Pc^{\gamma'}a\) and \(Pc^{\gamma}\), have no connection with one another, that is, no points in common; each term \(Pc^{\gamma'}a\), as the \emph{adherence} of \(Pc^{\gamma'}\), is an \emph{isolated} set, and the sum \(\sum_{\gamma'=0,1,\ldots<\gamma} Pc^{\gamma'}a\) \emph{itself} is obviously always a \emph{separated} set, since \emph{every part of \(P\) dense in itself} is also a part of \(Pc^{\gamma}\), so that the sum can have \emph{no part dense in itself}.

We are now to prove \emph{“that if \(P\) is a separated set, then there is a least number \(\alpha\) belonging to the first or second number class such that \(Pc^{\alpha} = 0\) and hence also \(Pc^{\alpha+\lambda} = 0\), but that if \(P\)} \NFolio{A07}{112}\emph{is not a separated set, then there is a number \(\alpha\) of the same sort in the first or second number class such that \(Pc^{\alpha}\), and hence also \(Pc^{\alpha+\lambda}\), is a set \Sp{dense in itself}.”}

Here is how we \emph{prove} the theorem just stated.

\(1^{\text{o}}\). Let us \emph{first} consider the case \emph{where \(P\) has the first cardinality} and apply the theorem stated in (9) with \(\gamma = \Omega\), where \(\Omega\) is the \emph{least} number of the \emph{third} number class. We have
\[P = \sum_{\gamma'=0,1,2,\ldots,\omega,\ldots<\Omega} Pc^{\gamma'}a + Pc^{\Omega}.\]
Now if every term \(Pc^{\gamma'}a\) on the right were different from zero, that side of our equation would have \emph{at least the second cardinality}, and the same would then hold for the left side, that is, for \(P\), contrary to our assumption that \(P\) has the \emph{first} cardinality. So there must be numbers \(\gamma'\) and among them a \emph{least} one \(\alpha\) (for it is a peculiarity of \emph{whole} numbers that \emph{every} totality of them, whether it consists of \emph{finite} or \emph{transfinite} numbers, has a \emph{minimum}), such that
\[Pc^{\alpha}a = 0.\]
But we have
\[Pc^{\alpha} = Pc^{\alpha}a + Pc^{\alpha+1},\]
hence
\[Pc^{\alpha} = Pc^{\alpha+1} = (Pc^{\alpha})c.\]
If \(Pc^{\alpha}\) here is different from zero, it follows from the last equation that \(Pc^{\alpha}\), and hence also \(Pc^{\alpha+\lambda}\), is a set \emph{dense in itself}. If \(P\) is a separated set, then \(Pc^{\alpha}\) cannot be a set dense in itself and is consequently \emph{zero}; but if \(P\) is not a separated set, then \(Pc^{\alpha}\) cannot be zero and is consequently \emph{dense in itself.}

\(2^{\text{o}}\). Let us now turn to the assumption \emph{that \(P\) has a cardinality higher than the first.}

The \emph{property} of having a \emph{higher} cardinality than the \emph{first} satisfies the \emph{two} conditions we set out at the \emph{beginning} of this paper. It is therefore a property to which Theorem I applies, and in that theorem we may take \(\Upsilon\) to be the \emph{property of sets} just described. If we also take Theorem II into account, it follows that there must be points \(q\) in the space \(G_n\) such that \emph{every} \NFolio{A07}{113}\(n\)-dimensional ball \(K(\varrho)\) drawn with \(q\) as center and radius \(\varrho\) contains a part of \(P\) of \emph{higher} cardinality than the \emph{first.} If we denote the \emph{totality of all these points} \(q\) by \(Q\), we easily see that \(Q\) is a \emph{closed} set, for every \emph{limit point} of \(Q\) satisfies the same condition by which we defined the points \(q\), and therefore itself belongs to \(Q\).

Now the two sets \(P\) and \(Q\) must have \emph{points in common}, or in other words, \(\mathfrak{D}(P, Q)\) is \emph{different from zero.}

This follows from Theorem III if we put our set \(P\) in place of the set denoted by \(R\) there, while the set denoted by \(Q\) there takes on the meaning of the set \(Q\) \emph{we have here}.

For consider a continuous part \(H\) of \(G_n\) containing \emph{no} point of \(Q\). Then \emph{the part \(P_1\) of \(P\) that lies in the region \(H\) has at most the first cardinality.} For if \(P_1\) were of \emph{higher} cardinality, then by what we have \emph{just proved} there would be a set \(Q_1\) standing in the same relation to \(P_1\) as \(Q\) does to \(P\), and \(Q_1\) would obviously be a part of \(Q\) lying entirely within the region \(H\), contrary to the assumption we made about \(H\).

Thus if \(\mathfrak{D}(P, Q) = 0\), \emph{both} conditions of Theorem III would be met, and we could conclude that \(P\) itself was a set of \emph{at most the first} cardinality, though here we are dealing with a set \(P\) of \emph{higher} cardinality. \emph{So \(\mathfrak{D}(P, Q)\) is different from zero.}

Let us now look more closely at the set \(\mathfrak{D}(P, Q)\) and denote it by \(V\). It consists of the points \(v\) belonging to \(P\) so situated that \emph{every} neighborhood of \(v\) contains points of \(P\) whose totality has a \emph{higher} cardinality than the first. \emph{No point} \(v\) of \(V\) is an \emph{isolated} point of either \(V\) or \(P\); for if we draw an arbitrary ball \(K(\varrho)\) with \(v\) as its center, it contains a part \(V_1\) of \(P\) of \emph{higher} than the \emph{first} cardinality. We can say the same of the set \(V_1 - v\), formed from \(V_1\) by taking away the \emph{single} point \(v\). So, from what we proved earlier for \(P\), there must also be \emph{some} among the points of \(V_1 - v\) such that the parts of \(V_1 - v\) lying in every neighborhood of them have a \emph{higher} than the \emph{first} cardinality, \NFolio{A07}{114}and these points are obviously points of \(V\) as well. We see, then, that if an arbitrary point \(v\) is taken as the center of a ball \(K(\varrho)\) of arbitrarily small radius \(\varrho\), there are still \emph{other} points of \(V\) besides \(v\) in the interior of the ball. So \(v\) is certainly \emph{not an isolated} point of \(V\).

Now that we have proved that \emph{every} point \(v\) of \(V\) is a \emph{limit point} of \(V\), it follows that \(V\) is a \emph{set dense in itself.}

We see, then, that every point set \(P\) of \emph{higher than the first} cardinality has a \emph{definite part dense in itself}, \(V\), made up of \emph{all the points} \(v\) of \(P\) situated so that every ball \(K(\varrho)\) drawn with \(v\) as its center contains a part of \(P\) of \emph{higher than the first cardinality}.

It follows first that an \emph{infinite separated set is always of the first cardinality}, for we called a set \emph{separated} if it had \emph{no part dense in itself}. If it had a \emph{higher} than the \emph{first cardinality,} it would, by what we have just proved, have to contain a part \emph{dense in itself}. Let me mention in this connection that Mr. Bendixson, too, as I learned from a letter of his, has found a similar proof of this last theorem, after I prompted him to look into the question. Let us now return, under the \emph{present assumption} that \(P\) is of \emph{higher} cardinality than the \emph{first}, to equation (9) and put \(\gamma = \Omega\) here too, so that we are considering the following equation:
\[P = \sum_{\gamma'=0,1,\ldots,\omega,\ldots<\Omega} Pc^{\gamma'}a + Pc^{\Omega}.\]
The part \(\sum_{\gamma'=0,1,\ldots,\omega,\ldots<\Omega} Pc^{\gamma'}a\) of the right side, which we shall call \(R\), is, as we have already pointed out, a \emph{separated} set, because every part of \(P\) \emph{dense in itself} is contained in \emph{every coherence} of \(P\), and thus in \(Pc^{\Omega}\) as well. Any part of \(R\) \emph{dense in itself} would be such a part of \(P\) too, and therefore of \(Pc^{\Omega}\), which is ruled out by the fact that \(\mathfrak{D}(R, Pc^{\Omega}) = 0\).

\(R\), being a \emph{separated} set, has, as we have seen, at most the \emph{first} cardinality.

Now we have
\[R = \sum_{\gamma'=0,1,\ldots,\omega,\ldots<\Omega} Pc^{\gamma'}a,\tag{10}\]
\NFolio{A07}{115}and we conclude from this equation that among the terms \(Pc^{\gamma'}a\) on the right there must be some that vanish, since otherwise \(R\) would have a \emph{higher than the first cardinality}. If, then, \(\alpha\) is the \emph{least} number belonging to the \emph{first} or \emph{second} number class for which
\[Pc^{\alpha}a = 0,\]
it follows that
\[Pc^{\alpha} = (Pc^{\alpha})c.\]
The case \(Pc^{\alpha} = 0\) is ruled out here, because \(Pc^{\alpha}\) contains \emph{at least} the part \(V\) of \(P\) that is \emph{dense in itself}; so \(Pc^{\alpha}\), and hence also \(Pc^{\alpha+\lambda} = Pc^{\Omega}\), is a set \emph{dense in itself}.

The part of \(P\) that is \emph{dense in itself} and is denoted by \(V\), whose existence has been shown when \(P\) has a higher cardinality than the \emph{first}, is part of the set \(Pc^{\alpha} = Pc^{\Omega}\), which is \emph{dense in itself}. If we now denote the totality of \emph{all} the other points of \(Pc^{\alpha}\) by \(U\), so that
\[Pc^{\alpha} = Pc^{\Omega} = U + V, \tag{11}\]
we easily see \emph{that \(U\) can only be zero} or a \emph{homogeneous} set of the \emph{first order}. For since \(Pc^{\alpha}\) is \emph{dense in itself}, infinitely many points of \(Pc^{\alpha}\) lie arbitrarily close to any point \(u\) of \(U\). But when sufficiently close they can belong only to the part \(U\), not to the part \(V\), for otherwise, by the definition of \(V\), \(u\) would be a point of the latter set. So in \emph{every} neighborhood of \(u\) there are other points of \(U\), but their totality can have \emph{no} higher cardinality than the \emph{first}, since otherwise, here too, \(u\) would belong to \(V\).

Let us also note that, since \(Pc^{\alpha}a = Pc^{\alpha+\lambda}a = 0\), we can write equation (10) as follows:
\[R = \sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a.\tag{12}\]
We sum up the results we have reached in the following theorems.

\textbf{Theorem J.} \emph{“If \(P\) is an infinite separated set, then it is of the first cardinality and there is a least number \(\alpha\) of the first or second number class such that}
\[Pc^{\alpha} = 0;\]
\NFolio{A07}{116}\emph{so in this case (by (9), with \(\gamma = \alpha\)) we have}
\[P = \sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a.\text{”}\]

\textbf{Theorem K.} \emph{“If \(P\) is of the first cardinality without being a separated set, then there is a least number \(\alpha\) belonging to the first or second number class such that \(Pc^{\alpha}\) becomes a homogeneous set of the first order. If we denote it by \(U\) and \(\sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a\) by \(R\), then \(R\) is either zero or a separated set, and we have}
\[P = R + U.\]
\emph{Here we also have}
\[\mathfrak{D}(R, U^{(1)}) = 0.\text{”}\]

The reason for the last assertion is that if a point \(r\) of \(R\) were to belong to \(U^{(1)}\), then \(r + U\), like \(U\), would be a set \emph{dense in itself} and hence a part of \(U = Pc^{\alpha}\).

\textbf{Theorem L.} \emph{“If \(P\) is of a cardinality higher than the first, there is a least number \(\alpha\) belonging to the first or second number class such that \(Pc^{\alpha}\) is a set dense in itself. This set consists of a part \(V\), which is dense in itself and includes all points of \(P\) situated so that every neighborhood of them contains parts of \(P\) of a cardinality higher than the first, and a part \(U\), which, if it is not zero, is made up of the remaining points of \(Pc^{\alpha}\) and forms a homogeneous set of the first order. If the sum \(\sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a\) is denoted by \(R\), then \(R\) is either zero or a separated set, and we have}
\[P = R + U + V.\]
\emph{Here we also have}
\[\mathfrak{D}(R, U^{(1)}) = 0; \quad \mathfrak{D}(R, V^{(1)}) = 0; \quad \mathfrak{D}(U, V^{(1)}) = 0.\text{”}\]

The last relations are proved in just the same way as the corresponding assertion in Theorem K.

\NFolio{A07}{117}\Head{\SecMark{A07-s3}{§ 3}§ 3.}
The essentially different and separate parts of an \emph{arbitrary} point set \(P\) that we established in \Go{en-A07-s2}{§ 2} seem to me important enough to warrant special \emph{symbols} and \emph{names}.

We shall call \(R\) the \emph{remainder} or \emph{residue} of \(P\) and denote it by \(Pr\). On the other hand, let \(Pc^{\Omega} = U + V\) be called the \emph{total inherence} of \(P\) and be denoted by \(Pi\), so that we have
\[Pr = \sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a\tag{13}\]
\[Pi = Pc^{\alpha} = Pc^{\Omega}\tag{14}\]
\[P = Pr + Pi. \tag{15}\]
Let \(U\) be called the \emph{first-order inherence} of \(P\), or the \emph{first inherence} of \(P\), and let the symbol \(Pi_1\) be used for it.

As for the set \(V\) that is \emph{dense in itself}, it is easy enough to see from \Go{en-A07-s2}{§ 2} that in every neighborhood of \emph{each} of its points \(v\) there are points, not merely of the set \(P\) \emph{but of \(V\) itself}, of a higher cardinality than the first. It is not yet settled, however, that it is always a \emph{homogeneous} set if it does not vanish. That will not be certain until we have shown that among \emph{point sets within \(G_n\) no cardinality higher} than the \emph{second} can occur; for as soon as this were proved, it would follow that \(V\), if it does not vanish, is a \emph{homogeneous set of the second order}. Since for now, then, we have to allow for the possibility of \emph{higher cardinalities} than the \emph{second}, we have the following in general.

If \(v\) is any point of \(V\) and \(\varrho_1\), \(\varrho_2\), \ldots, \(\varrho_\nu\), \ldots is any sequence of positive quantities such that
\[\varrho_\nu > \varrho_{\nu+1} \text{ and } \lim_{\nu=\infty} \varrho_\nu = 0\]
and if we denote by \(V_\nu\) the part of \(V\) lying in the ball \(K(\varrho_\nu)\) drawn with \(v\) as \emph{center}, and by \(\alpha_\nu\) the \emph{ordinal number} \NFolio{A07}{118}of the \emph{cardinality} of \(V_\nu\), then it is clear that \(\alpha_\nu\) \emph{cannot be less} than \(\alpha_{\nu+1}\), so that
\[\alpha_\nu \geqq \alpha_{\nu+1},\]
for \(V_{\nu+1}\) is a \emph{part} of \(V_\nu\).

So we have a singly infinite sequence of \emph{finite} or \emph{transfinite whole} numbers \(\alpha_\nu\) that do \emph{not} increase as \(\nu\) increases. Now it is \emph{easy} to show that the terms of \emph{such} a sequence of \emph{whole} numbers must, from a certain \(\nu = \nu_0\) on, be \emph{all equal to one another}, so that
\[\alpha_{\nu_0} = \alpha_{\nu_0+1} = \alpha_{\nu_0+2} = \ldots.\]
Set the common value of all these numbers \(= \beta\).

We see, then, that \(V_{\nu_0}\), \(V_{\nu_0+1}\), \(V_{\nu_0+2}\), \ldots are \emph{all} of the \(\beta\)th cardinality, and from this we easily see that if \(\varrho \leqq \varrho_{\nu_0}\), the part of \(V\) lying in the ball \(K(\varrho)\) drawn with \(v\) as \emph{center} \emph{always} has the \(\beta\)th \emph{cardinality}. For the value of \(\varrho\) lies between two definite terms of the sequence \(\varrho_{\nu_0}\), \(\varrho_{\nu_0+1}\), \(\varrho_{\nu_0+2}\), \ldots, so we run into a contradiction whether we assume that the cardinality of the part of \(V\) in question is \emph{greater} than \(\beta\) or that it is \emph{less} than \(\beta\).

We see from this that to every point \(v\) of \(V\) there corresponds a quite definite \emph{finite} or \emph{suprafinite} number \(\beta\), such that for \emph{sufficiently small} values of \(\varrho\) the part of \(V\) lying in the ball \(K(\varrho)\) drawn with \(v\) as \emph{center} has the \(\beta\)th \emph{cardinality}. We shall therefore also call \(\beta\) the \emph{ordinal number} belonging to the point \(v\), and \(v\) a \emph{point of the \(\beta\)th order in \(V\) or \(P\)}.

The totality of \emph{all} points of the \(\beta\)th \emph{order} in \(V\), if there are any such points at all, forms, as is easy to see, a \emph{homogeneous point set of the \(\beta\)th order} and \emph{cardinality}. We call it the \(\beta\)th \emph{inherence} or the \emph{inherence of the \(\beta\)th order} of \(P\), and denote it by \(Pi_\beta\).

We now have
\[V = \sum_{\beta=2,3,\ldots} Pi_\beta, \tag{16}\]
where the individual terms on the right may also be zero and \(\beta\) is to run through \emph{all finite} and \emph{suprafinite} whole numbers greater than 1.

\NFolio{A07}{119}Now by (14) \(Pi = Pc^{\Omega} = U + V\) and \(U = Pi_1\), so we can write
\[Pi = \sum_{\beta=1,2,\ldots} Pi_\beta, \tag{17}\]
where \(\beta\) is to run through all positive whole numbers from 1 on. Certain relations hold in general between the different parts we have identified in a point set, and they deserve to be singled out.

Let us first consider the definitions of \(Pa\) and \(Pc\) as given in formulas (4) and (5). We see that
\[\mathfrak{D}(Pa, Pc) = 0, \tag{18}\]
\[\mathfrak{D}[Pa, (Pa)^{(1)}] = 0, \tag{19}\]
\[\mathfrak{D}[Pa, (Pc)^{(1)}] = 0. \tag{20}\]
Equation (18) says that the two sets \(Pa\) and \(Pc\) are entirely separate (without connection), that is, they have no points in common; (19) says that \(Pa\) is an \emph{isolated} set; (20) shows that \(Pa\) does not have any point that is a limit point of \(Pc\) either.

The \emph{isolated} points of \(P\) form \(Pa\); we shall call them \emph{points of the \(0\)th kind in \(P\)}. The \emph{isolated} points of \(Pc\) form \(Pca\); we shall call them \emph{points of the \(1\)st kind in \(P\)}.

In general we shall call the points of the \emph{isolated} set \(Pc^{\alpha'}a\) \emph{points of the \({\alpha'}\)th kind in \(P\)}.

The formula that follows from (13), (15), and (17),
\[P = \sum_{\alpha'=0,1,\ldots<\alpha} Pc^{\alpha'}a + \sum_{\beta=1,2,\ldots} Pi_\beta,\tag{21}\]
shows that any point \(p\) of \(P\) either belongs to a part \(Pc^{\alpha'}a\) of \(P\), in which case \(p\) is a \emph{point of the \({\alpha'}\)th kind in \(P\)} and \(\alpha'\) is a definite number of the \emph{first} or \emph{second} number class less than \(\alpha\), or is \(0\); or else \(p\) belongs to a part \(Pi_\beta\) of \(P\) and is then a \emph{point of the \(\beta\)th order in \(P\)}. Thus \emph{all} the points of the \({\alpha'}\)th \emph{kind} in \(P\) form, if there are any at all, an \emph{isolated} set; all the points of the \(\beta\)th \emph{order} in \(P\), by contrast, form, if there are any at all, a \emph{homogeneous} set of the \(\beta\)th order.

\NFolio{A07}{120}We can call the points contained in \(Pr\) \emph{kind points} of \(P\), and those in \(Pi\) \emph{order points} of \(P\).

The \emph{absence} of points of the \({\alpha'}\)th kind in \(P\) also implies that there are \emph{no} points of the \((\alpha' + \lambda)\)th kind, where \(\lambda\) is any number of the first or second number class. For if \(Pc^{\alpha'}a = 0\), then \(Pc^{\alpha'}\) is either \emph{zero} or a set \emph{dense in itself}, and we therefore have in general \(Pc^{\alpha'+\lambda} = Pc^{\alpha'}\) and \(Pc^{\alpha'+\lambda}a = 0\). So, \emph{conversely}, the \emph{presence} of points of the \({\alpha'}\)th kind \emph{always} indicates the \emph{presence} of points of \emph{every lower} kind.

By contrast, the \emph{absence} or \emph{presence} of points of the \(\beta\)th \emph{order} has no bearing whatever on whether \emph{order points} with \emph{another} ordinal number or \emph{kind points} \emph{occur} or \emph{do not occur.}

Applying relation (20) to \(Pc^{\alpha'}\) in place of \(P\), we have
\[\mathfrak{D}[Pc^{\alpha'}a, (Pc^{\alpha'})^{(1)}] = 0. \tag{22}\]
Now both \(Pc^{\alpha'+\lambda}a\) and \(Pi_\beta\) are parts of \(Pc^{\alpha'}\); so we also have
\[\mathfrak{D}[Pc^{\alpha'}a, (Pc^{\alpha'+\lambda}a)^{(1)}] = 0\tag{23}\]
\[\mathfrak{D}[Pc^{\alpha'}a, (Pi_\beta)^{(1)}] = 0. \tag{24}\]
We see, then, that the part \(Pc^{\alpha'}a\) of \(P\) has as its \emph{points} neither \emph{limit points} of \(Pc^{\alpha'+\lambda}a\) nor \emph{limit points} of \(Pi_\beta\).

\emph{All the points} on the right of (21), \emph{except those contained in the first term \(Pa\)}, are at the same time \emph{limit points} of \(P\). We are therefore entitled to call a \emph{point} of the \({\alpha'}\)th kind in \(P\), when \(\alpha' > 0\), also a \emph{limit point of the \({\alpha'}\)th kind in \(P\)}, and to call a \emph{point} of the \(\beta\)th order in \(P\) also a \emph{limit point of the \(\beta\)th order in \(P\)}; only the points of the \(0\)th \emph{kind} in \(P\) \emph{cannot} also be called \emph{limit points of \(P\)}, since they are \emph{isolated points} of \(P\).

We can obviously characterize \(Pc^{\alpha'}\) as the totality of both \emph{all kind points of \(P\) whose kind number} is \(\geqq \alpha'\) and \emph{all order points} of \(P\); \(Pi = U + V = Pc^{\Omega}\) is the totality of \emph{all order points of \(P\).}

As for how the \emph{inherences} are related to one another and also to \NFolio{A07}{121}the \emph{remainder} of \(P\), we can say the following in general:
\[\mathfrak{D}[Pr, (Pi)^{(1)}] = 0,\tag{25}\]
and hence we also have
\[\mathfrak{D}[Pr, (Pi_\beta)^{(1)}] = 0. \tag{26}\]
For since \(Pi\) is a set \emph{dense in itself}, so is \(Pi + Z\) if \(Z\) is any part of \((Pi)^{(1)}\). Thus if \(\mathfrak{D}[Pr, (Pi)^{(1)}]\) differed from zero and we denoted this set by \(Z\), then \(Pi + Z\) would be a part of \(P\) \emph{dense in itself} and consequently a part of \(Pi = Pc^{\Omega}\) as well, though \(Z\), as a part of \(Pr\), cannot be contained in \(Pi\).

We can further say that
\[\mathfrak{D}[Pi_\beta, (Pi_{\beta'})^{(1)}] = 0,\tag{27}\]
\emph{provided that} \(\beta' > \beta\).

For every \emph{limit point} of \(Pi_{\beta'}\), if it is a \emph{point} of \(P\), is necessarily an \emph{order point} of \(P\) of \emph{at least} the \({\beta'}\)th order, and so cannot be a \emph{point} of \(Pi_\beta\), since all points of \(Pi_\beta\) are \emph{points} of the \(\beta\)th order in \(P\), and we have assumed \(\beta < \beta'\).

We could round out our considerations in several directions, but we leave that for another occasion.

\ShortRule
I now want to show how our earlier theorems, which we gathered together in Theorem H, follow from the new results once we simply assume that the set \(P\) is \emph{closed}.

By a \emph{closed} set, according to (1), we meant a set \(P\) whose derived set \(P^{(1)}\) is contained \emph{entirely} in it, so that
\[\mathfrak{D}(P, P^{(1)}) = P^{(1)}.\]
Thus for \emph{closed} sets, by (4), the \emph{first coherence} of \(P\), which we call \(Pc\), coincides with the \emph{first derived set}; we have
\[Pc = P^{(1)}, \tag{28}\]
\emph{provided} \(P\) is \emph{closed}.

\NFolio{A07}{122}But we know that \emph{all} the derived sets \(P^{(\gamma)}\) are also \emph{closed} sets, so that in our case we have, \emph{in general},
\[Pc^{\gamma} = P^{(\gamma)}, \tag{29}\]
and hence
\[Pc^{\gamma}a = P^{(\gamma)} - P^{(\gamma+1)}, \tag{30}\]
where for \(\gamma = 0\) we mean by \(P^{(0)}\) nothing other than \(P\).

Finally, we have here
\[Pi = Pc^{\Omega} = P^{(\Omega)}. \tag{31}\]
Thus \(P^{(\Omega)}\), if it is not zero, is a set \emph{dense in itself}, and since it is also a \emph{closed} set as a \emph{derived set} of \(P\), it follows that \(P^{(\Omega)}\), if it does not vanish, is a \emph{perfect} set.

We see, then, that in the present case the part \(U = Pi_1\) of \(Pi\) \emph{always vanishes}, so that \(Pi\) reduces to \(V\). For since \(Pi\) is a \emph{perfect} set, by Theorem A the part of \(Pi\) lying in a ball around a point of \(Pi\) always has a cardinality \emph{higher} than the \emph{first}; thus \emph{no} point of \(Pi\) can be a point of the \emph{first} order.

Therefore every \emph{closed} set of the \emph{first} cardinality is a \emph{separated} set. According as the \emph{closed} set \(P\) has the \emph{first} or a \emph{higher} cardinality, the various assertions in Theorem H follow from Theorems J and L and the results that follow them.

\ShortRule
From the start I undertook the investigations of \emph{point sets} that have now reached a kind of conclusion not merely out of speculative interest, but also with an eye to the applications I hoped for in \emph{mathematical physics} and in other sciences.

The \emph{hypotheses} underlying most theoretical investigations of \emph{natural phenomena} have never satisfied me very much, and I thought this must be because most \emph{theorists} either leave the \emph{ultimate} elements of \emph{matter} \NFolio{A07}{123}wholly indeterminate or assume that they are so-called \emph{atoms} of \emph{very small}, but still \emph{not altogether vanishing volume}. I had no doubt that to arrive at a more satisfactory \emph{explanation of nature}, we must assume an \emph{actually infinite number} of ultimate or genuinely \emph{simple} elements of matter and, as far as \emph{space} is concerned, consider them \emph{entirely without extension} and \emph{strictly pointlike}. My view was strengthened when I noticed that in more recent times such distinguished \emph{physicists} as Faraday, Ampère, and Wilh. Weber, as well as Cauchy and other \emph{mathematicians}, had held the same conviction.

But to carry through this \emph{basic conception}, it seemed to me that general investigations of \emph{point sets}, such as those I have undertaken, had to come first. Following Leibniz, I call the \emph{simple} elements of nature, from whose combination \emph{matter} in a certain sense arises, \emph{monads} or \emph{units} (see in particular Leibniz’s two papers, “\emph{La Monadologie},” ed. Erdmann, p. 705 or ed. Dutens, vol. II, p. 20 and “\emph{Principes de la nature et de la grâce, fondés en raison},” ed. Erdmann, p. 714 and ed. Dutens, vol. II, p. 32), and I start from the view, in which I believe I agree with present-day physics, that we must take as our basis, side by side, \emph{two kinds of matter distinct in nature and acting on each other} and accordingly \emph{two} different classes of \emph{monads}: \emph{corporeal matter} and \emph{ethereal matter}, \emph{corporeal monads} and \emph{ethereal monads}. For these two \emph{substrates} seem sufficient to \emph{explain} the \emph{perceptible phenomena observed so far}.

From this standpoint the \emph{first question} to arise, though neither Leibniz nor those who came after him thought of it, is what \emph{cardinalities} belong to those two kinds of matter in respect of their elements, when we consider them as \emph{sets} of \emph{corporeal monads} in the one case and \emph{ethereal monads} in the other. On this point I formed the \emph{hypothesis} years ago that the \emph{cardinality} of \emph{corporeal matter} is what I call the \emph{first} cardinality in my investigations, whereas the \emph{cardinality} of \emph{ethereal matter} is the \emph{second}.

\emph{Very many} reasons can be brought forward for this view and opinion, as I intend to explain on a later occasion. \NFolio{A07}{124}If we accept it provisionally, then at each \emph{instant of time} we must picture \emph{corporeal matter} (whether in the whole of space \(G_3\) or in any delimited part \(H_3\) of it) as a point set \(P\) of the first cardinality, and \emph{ethereal matter} in the same space as a point set \(Q\) of the second cardinality existing \emph{alongside it}; these two point sets \(P\) and \(Q\) would in a way have to be considered as functions of \emph{time}. But from the investigations of \Go{en-A07-s2}{§ 2} it follows that
\[P = Pr + Pi_1,\]
where \(Pr\) is the \emph{separated} set we have called the \emph{remainder} of \(P\), and where \(Pi_1\), if it does not vanish, is the \emph{first inherence} of \(P\), a \emph{homogeneous} point set of the \emph{first} order. The \emph{remaining inherences} drop out here because \(P\) is of the \emph{first} cardinality. Likewise we have
\[Q = Qr + Qi_1 + Qi_2,\]
since \(Q\) is of the \emph{second} cardinality and so no \emph{higher inherences} than the \emph{second} occur here.

The first thing to decide will be whether the \emph{five} essentially different parts into which \emph{corporeal} and \emph{ethereal matter} thus appear divided at each instant of time, and possibly also the various parts into which \(Pr\) and \(Qr\) break down according to (13), might correspond to essentially different \emph{forms of manifestation and modes of action} of matter, such as \emph{states of aggregation, chemical differences, light} and \emph{heat, electricity} and \emph{magnetism}.

But I would prefer not to state the conjectures I have on this point in definite form until they have been examined more closely.

Halle, January 29, 1885.

\UnitStart{S85}{1}{1885c. Ludwig Scheeffer}{1}
\Source{Bibliotheca Mathematica 1885, pp. 197–199; given here after the collected edition of 1932, pp. 368–369}
\NFolio{Z32}{368}\ChapTitle{Ludwig Scheeffer (Obituary).}
This year mathematical science has had to mourn the loss of one of its most able younger workers, whom an early death tore away from his promising scientific work.

Karl Ludwig Scheeffer was born in Königsberg in Prussia on June 1, 1859. He received his secondary schooling there and finished it in Berlin, and from Easter 1876 he studied mathematics in Heidelberg, Leipzig, and Berlin. On March 1, 1880, he earned his doctorate in Berlin with a paper, \emph{Über Bewegungen starrer Punktsysteme in einer ebenen \(n\)-fachen Mannigfaltigkeit}, but had no inclination for a university career: he feared the one-sidedness of mathematics, although he had, on the other hand, devoted himself to this science out of the fullest conviction. So in the course of the following year he took the examination \emph{pro facultate docendi\Qm{60}\Qt{60}{“for authorization to teach”}} (in mathematics, physics, introductory philosophy, and the descriptive natural sciences), and from Easter 1881 to Easter 1882 completed his probationary year of teaching at the Friedrich-Wilhelms-Gymnasium in Berlin (Schellbach Seminar). During that time he began to feel that he was after all called to teach at the higher [academic] level, and after spending the summer of 1882 in the Alps for his health, he set courageously to work. He chose Munich because he was drawn by the nearness of the mountains, which he loved above all else, and qualified there as a university lecturer (around Easter 1884). Fate allowed him only one more year for his scientific work, and then death took him. On his return from a vacation trip to Italy he came down with typhoid fever, to which he succumbed on June 11, 1885, having just completed his \(26\)th year.

Here is a list of his mathematical publications, apart from the doctoral dissertation already mentioned:

1. Über einige bestimmte Integrale betrachtet als Funktionen eines komplexen Parameters. Berlin, Dreijer 1883.

\(4^{0}\), 21 pp. — Habilitation thesis (Munich).

2. Beweis des Laurent'schen Satzes.

Acta Mathem. \textbf{4}, 375--380 (1884).

3. Allgemeine Untersuchungen über Rektifikation der Kurven.

Acta Mathem. \textbf{5}, 49--82 (1884).

\NFolio{Z32}{369}4. Zur Theorie der stetigen Funktionen einer reellen Veränderlichen.

Acta Mathem. \textbf{5}, 1884, 183--194, 279--296.

5. Zur Theorie der Funktionen
\[\Gamma(z), \quad Q(z), \quad P(z).\]

Journ. für Mathem. \textbf{97}, 1884, 230--241.

6. Über die Bedeutung der Begriffe “Maximum und Minimum” in der Variationsrechnung.

Berichte d. Sächs. Gesellsch. d. Wissensch. (Math. Kl.) 1885, 92--105. Reprinted: Mathem. Ann. \textbf{26}, 1885, 197--208.

7. Die Maxima und Minima der einfachen Integrale zwischen festen Grenzen.

Mathem. Ann. \textbf{25}, 1885, 522--595.

Besides these papers, which appeared in the author’s lifetime, there is another work of his on maxima and minima of functions of two variables, which is to appear shortly, as the late author wished, in the \emph{Journal für die reine und angewandte Mathematik}.

Even this list shows that the author was distinguished by a rare versatility; a closer study of his work also gives us grounds for concluding that he had exceptional gifts.

What marks his work above all is a thorough scholarship, coupled with a wealth of ideas of his own, expressed with exemplary simplicity, clarity, and elegance of language. Among the fine results he reached in the investigations he pursued with unremitting diligence, let me single out the proof given in no. 4 of the following theorem:

“If a continuous function of one variable is known to have its derivative equal to zero for all values in an interval, \emph{except those corresponding to some given infinite point set of the first cardinality}, it follows that the function is constant on the interval in question.”

Finally, let me also draw particular attention to nos. 6 and 7 of his papers, since they seem to introduce into the calculus of variations some new ideas capable of further development.

\UnitStart{P88}{1}{1886. Standpoints on the Actual Infinite}{1}
\Source{Zeitschrift für Philosophie und philosophische Kritik 88 (1886), pp. 224–233}
\NFolio{P88}{224}\ChapTitle{On the Various Standpoints Concerning the Actual Infinite.}
\Center{By}
\Center{Georg Cantor}
\Center{in Halle.}
\Center{(From a letter the author wrote to Mr. G. Eneström in Stockholm on November 4, 1885.)}
\noindent \ldots Your letter of October 31 of this year, which reached me today, contains the following question: “Avez vous vu et étudié l'écrit de l'Abbé Moigno intitulé: ‘Impossibilité du nombre actuellement infini; la science dans ses rapports avec la foi.’ (Paris, Gauthier-Villars, 1884)?”\Qm{61}\Qt{61}{“Have you seen and studied the work by Abbé Moigno entitled ‘The Impossibility of an Actually Infinite Number; Science in Its Relations with Faith.’ (Paris, Gauthier-Villars, 1884)?”} I did indeed get hold of this little work a few weeks ago. What Moigno says here about the alleged impossibility of actually infinite numbers, and the use he makes of this false proposition to support certain articles of faith, I already knew in substance from Cauchy’s “Sept leçons de physique générale” (Paris, Gauthier-Villars, 1868). Cauchy seems to have been led to this speculation, so very strange in a mathematician, by studying Father Gerdil. The latter (Hyacinth, Sigmund, 1718–1802) was a very respectable person of high standing and a respected philosopher. He taught for a time as a professor in Turin, later became tutor to the future King Charles Emmanuel IV of Piedmont, was then called to Rome by Pope Pius VI in 1776 and employed in various affairs of the Holy See, and was finally made Bishop of Ostia as well as a cardinal. You may know him as the author of some works on geometry and on historical subjects. On p. 26 Cauchy refers to a paper by Gerdil entitled “Essai d'une démonstration mathématique contre l'existence éternelle de la matière et du mouvement, déduite de l'impossibilité démontrée d'une suite actuellement infinie de termes, soit permanents, soit successifs.”\Qm{62}\Qt{62}{“Essay on a Mathematical Demonstration Against the Eternal Existence of Matter and Motion, Deduced from the Demonstrated Impossibility of an Actually Infinite Sequence of Terms, Whether Permanent or Successive”} \NFolio{P88}{225}(Opere edite ed inedite del cardinale Giacinto Sigismondo Gerdil, vol. IV, p. 261, Rome 1806). He also treats the same subject in “Mémoire de l'infini absolu considéré dans la grandeur”\Qm{63}\Qt{63}{“Memoir on the Absolute Infinite Considered in Relation to Magnitude”} (ibid., vol. V, p. 1, Rome 1807).

I am by no means at odds with these authors in principle, insofar as they seek harmony between faith and knowledge, but I think the means they use to that end here are altogether misguided.

If the articles of faith needed the support of so \Sp{fundamentally false} a proposition as that of the impossibility of actually infinite numbers (a proposition that is age-old in the well-known formulation “numerus infinitus repugnat”\Qm{64}\Qt{64}{“An infinite number is self-contradictory.”}; more recently it can be found, for example, in Tongiorgi, “Instit. philos. t. II, l. 3, a. 4, pr. 10,” in the form “Multitudo actu infinita repugnat,”\Qm{65}\Qt{65}{“An actually infinite multiplicity is self-contradictory.”} and also, among others, in Chr. Sigwart, “Logik,” vol. II, p. 47, Tübingen 1878, and in K. Fischer, “System der Logik und Metaphysik oder Wissenschaftslehre,” p. 275, Heidelberg 1865), they would be in a very bad way. And it seems to me highly remarkable that St. Thomas Aquinas, in I p, q. 2, a. 3 of his “Summa theologica,” where he proves the existence of God by five arguments, makes \Sp{no} use of this faulty proposition, although otherwise he is no opponent of it; in any event, it seemed to him too uncertain for this purpose. (Cf. Constantin Gutberlet, “Das Unendliche metaphysisch und mathematisch betrachtet,” p. 9, Mainz 1878.) Much as I esteem Cauchy as a mathematician and physicist, much as his piety appeals to me, and much as I like those “Sept Leçons de physique générale” in particular, apart from the error at issue, I must nevertheless firmly protest against his authority where he has gone wrong.

It is now exactly two years since Mr. Rudolf Lipschitz in Bonn drew my attention to a passage in the correspondence between Gauss and Schumacher in which the former speaks against bringing the actual infinite into mathematics in \Sp{any} way (letter of July 12, 1831). I replied at length \NFolio{P88}{226}and declined to accept the authority of Gauss, which I hold so high in every other respect, \Sp{on this point}, just as today I set aside Cauchy’s testimony, and just as in my little book “Grundlagen einer allgemeinen Mannigfaltigkeitslehre, Leipzig 1883” I reject, among others, the authority of Leibniz, who was curiously inconsistent on this question.

If you were to look more closely at the little book I have just named (not the translation in Acta mathematica, vol. II, where only part of it is printed), you would find that in §§ 4–8 I have in substance answered every objection that can be raised against introducing actually infinite numbers. Although I did not yet know the writings of Gerdil, Cauchy, and Moigno on our subject at the time, the specious arguments of these authors are met just as well as the petitiones principii of the philosophers I cited so copiously there.

\Sp{All the so-called proofs against the possibility of actually infinite numbers are faulty, as can be shown in each case in particular and can also be inferred on general grounds, chiefly because—and here lies their πρῶτον ψεῦδος\Qm{66}\Qt{66}{“first falsehood”}—from the very start they expect of the numbers in question, or rather force upon them, all the properties of finite numbers. Yet if infinite numbers are to be conceivable in any form at all, their very contrast with finite numbers must make them an entirely new genus of numbers, whose character depends wholly on the nature of things and is a subject for inquiry, not a matter of our whim or our prejudices.}

Pascal, as I saw only recently, clearly recognized what is questionable, if not absurd, in such deductions as we find in the \NFolio{P88}{227}writers just named. That is why he too, like his friend Antoine Arnauld, comes out in favor of actually infinite numbers; only, for another reason that can be refuted and that I will not go into here, he thinks too little of the human mind’s power to grasp the actual infinite. (Cf. Pascal, Oeuvres complètes, vol. I, pp. 302–303, Paris, Hachette \& Co. 1877; also Logique de Port-Royal, ed. by C. Jourdin, \(4^{\text{e}}\) partie, chap. 1, Paris, Hachette \& Co. 1877.)

If we want to group clearly the different views on our subject, the \Sp{actual infinite}, that have asserted themselves in the course of history, there are several points of view from which we can do so. Today I would like to single out just one.

We can raise the question of the actual infinite in \Sp{three main respects}: \Sp{first}, insofar as it is \Sp{in Deo extramundano aeterno omnipotenti sive natura naturante\Qm{67}\Qt{67}{“in the eternal, omnipotent God beyond the world, or in nature as creating”}}, where it is called the \Sp{Absolute}; \Sp{second}, insofar as it occurs \Sp{in concreto seu in natura naturata\Qm{68}\Qt{68}{“in the concrete, or in created nature”}}, where I call it the \Sp{Transfinitum}; and \Sp{third}, we can raise the question of the actual infinite \Sp{in abstracto}, that is, whether human knowledge can grasp it in the form of \Sp{actually infinite} numbers, or, as I have called them, \Sp{transfinite numbers}, or in the still more general form of \Sp{transfinite order types} (ἀριθμοὶ νοητοὶ or εἰδητικοί\Qm{69}\Qt{69}{“intelligible numbers, or numbers of forms”}).

If we leave aside the \Sp{first} of these three problems for the moment and confine ourselves to the other two, we arrive at once at \Sp{four different standpoints}, all of which have in fact had their advocates, past and present.

\Sp{First}, one can reject the actual infinite both \Sp{in concreto} and \Sp{in abstracto}, as do, for example, Gerdil, Cauchy, and Moigno in the works cited, Mr. Ch. Renouvier (cf. his Esquisse d'une classification systématique des doctrines philosophiques, vol. I, p. 100, Paris, \NFolio{P88}{228}au Bureau de la Critique philosophique, 1885), and all the so-called \Sp{positivists} and those allied with them.

\Sp{Second}, one can affirm the actual infinite \Sp{in concreto} but reject it \Sp{in abstracto}; this standpoint is found, as I pointed out in my “Grundlagen,” p. 16, in Descartes, Spinoza, Leibniz, Locke, and many others. To name a more recent author here as well, I would mention Hermann Lotze, who defends the actual infinite in concreto in an essay entitled “L'Infini actuel est-il contradictoire? Réponse à Monsieur Renouvier”\Qm{70}\Qt{70}{“Is the Actual Infinite Contradictory? A Reply to Mr. Renouvier”} in the Revue philos. de Ribot, vol. IX, 1880; Renouvier’s reply is in the same volume of that journal.

\Sp{Third}, one can affirm the actual infinite \Sp{in abstracto} but deny it \Sp{in concreto}. This is the standpoint of one part of the \Sp{Neo-Scholastics}, while another, and perhaps the larger part of this school, which received a powerful impetus from Leo XIII’s encyclical of August 4, 1879, “De philosophia Christiana ad mentem Sancti Thomae Aquinatis Doctoris Angelici in scholis catholicis instauranda,”\Qm{71}\Qt{71}{“On Restoring Christian Philosophy in Catholic Schools in Accordance with the Mind of St. Thomas Aquinas, the Angelic Doctor”} still seeks to defend the first of these four standpoints.

Finally, \Sp{fourth}, one can affirm the actual infinite both \Sp{in concreto} and \Sp{in abstracto}. Few stand on this ground, which I take to be the \Sp{only right one}; perhaps I am the first in time to hold this standpoint with complete definiteness and in all its consequences, but this I know for certain: I shall not be the last to defend it!

If we also take into account where philosophers stand on the problem of the actual infinite \Sp{in Deo\Qm{72}\Qt{72}{“in God”}}, we get a classification of the schools into \Sp{eight standpoints}, all of which, curiously enough, seem to have their advocates. A difficulty in assigning authors to these \Sp{eight} classes could arise only for those who have taken no definite position on one or more of the \Sp{three} questions about the actual infinite.

\NFolio{P88}{229}The reason why the so-called \Sp{potential} or \Sp{syncategorematic infinite} (Indefinitum\Qm{73}\Qt{73}{“the indefinite”}) gives rise to no such classification is that it has significance solely as a \Sp{relational concept}, as an \Sp{auxiliary representation} in our thinking, but designates no \Sp{idea} in its own right. In that role, to be sure, it has shown its great value as a means of gaining knowledge and an instrument of our mind through the differential and integral calculus invented by Leibniz and Newton; it cannot claim any further significance.

Perhaps what prompted your question was a remark in my paper “Über verschiedene Theoreme aus der Theorie der Punktmengen” in Acta mathematica, vol. VII, p. 123, where I named Cauchy, among others, as an authority for my view of the \Sp{constitution of matter}. What I had particularly in mind was the part of my hypothesis in which I maintain the \Sp{strictly pointlike character in space} or \Sp{lack of extension of the ultimate elements}, a view that Father Boscovich also taught, following Leibniz, in his work “Theoria philosophiae naturalis redacta ad unicam legem virium in natura existentium, Venetiis, 1763.” And indeed this view is masterfully defended by Cauchy in his “Sept leçons,” before him by André Marie Ampère (Cours du collège de France 1835–1836), after him by de Saint-Venant (cf. his “Mémoire sur la question de savoir s'il existe des masses continues, et sur la nature probable des dernières particules des corps,”\Qm{74}\Qt{74}{“Memoir on the Question of Whether Continuous Masses Exist, and on the Probable Nature of the Ultimate Particles of Bodies”} Bulletin de la Société philomatique de Paris, January 20, 1844; also his longer work in the Annales de la Société scientifique de Bruxelles, \(2^{\text{e}}\) année), and here in Germany chiefly by H. Lotze (cf. his “Mikrokosmos,” vol. I) and by G. Th. Fechner (cf. his “Über die physikalische und philosophische Atomenlehre,” Leipzig, 1864). I cannot deny, on the other hand, that Cauchy, at least \NFolio{P88}{230}in that little work (and probably the other authors just named as well, apart from Leibniz), argues against the second part of my hypothesis, the \Sp{actually infinite number of ultimate elements}; with what right, I have shown above. That Cauchy, however, did not remain true to this opinion about the actual infinite \Sp{on other occasions}, as indeed could not have been otherwise, I will show another time. \ldots

However different the concepts of the \Sp{potential} and \Sp{actual} infinite are—the former means a \Sp{variable} finite magnitude, \Sp{growing} beyond all finite bounds, the latter a quantum \Sp{fixed in itself}, \Sp{constant}, yet lying beyond all finite magnitudes—it unfortunately happens only too often that the one is confused with the other. Thus, for example, the not uncommon view of \Sp{differentials} as \Sp{definite} infinitely small quantities (whereas they are only \Sp{variable} auxiliary quantities that can be taken arbitrarily small, that disappear entirely from the final results of the calculations, and that Leibniz therefore already describes as mere \Sp{fictions}, for example, on p. 436 of the Erdmann edition) rests on a confusion of those concepts. But if a justified aversion to such an \Sp{illegitimate} actual infinite has given rise, in wide circles of science and under the influence of the modern Epicurean and materialist temper of the age, to a certain \Sp{Horror Infiniti\Qm{75}\Qt{75}{“dread of the infinite”}} that found its classic expression and support in the letter from Gauss I mentioned, then the accompanying uncritical rejection of the \Sp{legitimate} actual infinite seems to me no less an offense against the nature of things, which we have to take as they are. We can also see this attitude as a kind of \Sp{shortsightedness} that robs us of the possibility of seeing the actual infinite, although in its highest, absolute bearer it created us and sustains us, and in its secondary, transfinite forms it surrounds us everywhere and even dwells within our mind itself.

\NFolio{P88}{231}\Sp{Another} frequent \Sp{confusion} concerns the two forms of the \Sp{actual} infinite: the \Sp{transfinite} is confounded with the \Sp{Absolute}, although these concepts are strictly distinct, in that the former is \Sp{indeed infinite} but \Sp{still capable of increase}, while the latter must be thought of as essentially \Sp{incapable of increase} and hence mathematically \Sp{indeterminable}. We meet this mistake, for example, in \Sp{pantheism}, and it is the \Sp{Achilles’ heel} of \Sp{Spinoza’s Ethics}, although F. H. Jacobi did maintain that it could not be refuted by rational arguments. We can also see that since Kant the false notion has been taking root among philosophers that the \Sp{Absolute} is the ideal limit of the \Sp{finite}, whereas in truth this limit can be conceived only as a \Sp{Transfinitum}, and specifically as the \Sp{minimum of everything transfinite} (corresponding to the \Sp{least} suprafinite number, which I denote by \(\omega\)). Without any serious preliminary critical examination, Kant takes up the concept of infinity in connection with \Sp{four} questions in the chapter on the “Antinomies of Pure Reason” in his “Kritik der reinen Vernunft,” to show that they can be \Sp{affirmed} and \Sp{denied} with equal rigor. Even if we take into account Pyrrhonian and Academic skepticism, with which Kant has so many points of contact, hardly more can ever have been done to discredit human reason and its powers than in this section of the “critical transcendental philosophy.” I will show on another occasion that this author succeeded in giving his antinomies currency only by using the concept of infinity \Sp{vaguely} and \Sp{without making distinctions} (if under such circumstances one can still speak of concepts at all), and even then only among those who, like him, are glad to avoid a thorough mathematical treatment of such questions.

Here I would also like to answer \Sp{two} attacks that have been made on my work.

\NFolio{P88}{232}Herbart, as is well known, frames the definition of the infinite so that only the \Sp{potential infinite} can come under it, and then bases on it a so-called proof that the actual infinite is self-contradictory. He might with \Sp{equal right} have defined a conic section as a curve whose points are all equidistant from a center, and then, on the strength of that definition, maintained against Apollonius of Perga: “There are no conic sections other than the \Sp{circle}, and what you call an \Sp{ellipse}, a \Sp{hyperbola}, and a \Sp{parabola} are contradictory concepts.” That is the sort of merchandise the gentlemen of the Herbartian school have offered as objections to my “Grundlagen.” (Cf. Zeitschr. f. exakte Philos. by Th. Allihn and O. Flügel, vol. XII, p. 389.)

Mr. W. Wundt refers to my work in \Sp{two} of his writings, his “Logik,” vol. II, and the paper “Kant's kosmologische Antinomien und das Problem der Unendlichkeit, Philos. Studien, Bd. II,” though in a manner of his own, and the words \Sp{I introduced}, “transfinite = suprafinite,” occur there more than once; but I cannot see that he has understood me correctly.

In the \Sp{former} work, for example, the whole sentence at the bottom of p. 127, which begins with the words “Wenn wir eine \ldots” (“If we \ldots a \ldots”), states the exact \Sp{opposite of what is right}. The concepts of the \Sp{potential} and \Sp{actual infinite} (which I called the \Sp{improper infinite} and the \Sp{proper infinite} in my “Grundlagen”) are also defined quite wrongly by him. The comparison with Hegel must likewise be rejected as inaccurate. The \Sp{pantheistic Hegel} knows of no essential distinctions within the actual infinite, whereas what is distinctive about my work is precisely that I brought out sharply such differences as I found and developed them in rigorous mathematical form by uncovering the \Sp{fundamental} contrast between “\Sp{cardinality}” and “\Sp{ordinal number}” in sets, which Mr. Wundt seems to have missed completely, though it comes into play on almost every page of my work. My investigations bear no more \NFolio{P88}{233}resemblance to the “metamathematical” ones, though Mr. Wundt puts them on the same footing. The fluctuations in concepts and the confusion that goes with them, which for about a \Sp{hundred} years have been brought into philosophy, originally from the far east of Germany, show themselves nowhere more plainly than in questions about the \Sp{infinite}, as countlessly many publications in our present philosophical literature show, whether they are \Sp{criticist} or \Sp{positivist}, \Sp{psychologistic} or \Sp{philologistic} in cast. So I cannot leave it unmentioned that Mr. Wundt wants to use the word “Infinitum” exclusively in the sense of the potential infinite. Yet \Sp{from ancient times and quite generally} this word has been applied to the most positive of all concepts, that of God. One can only marvel at the curious notion that the word “Infinitum” should from now on be used only in the very narrowest, syncategorematic sense.

\UnitStart{P91a}{1}{1887a. Theory of the Transfinite, I–VIII}{1}
\Source{Zeitschrift für Philosophie und philosophische Kritik 91 (1887), pp. 81–125}
\NFolio{P91a}{81}\ChapTitle{Communications on the Theory of the Transfinite.}
\Center{\Sp{By}}
\Center{Georg Cantor.}
In an essay in vol. 88 of this journal (p. 224), prompted by certain older and more recent works written against the possibility of infinite numbers, I tried to mark out the questions connected with the actual infinite according to their broadest distinctions, from the most general point of view, so as to give an overview of the principal positions that can be taken on the subject. I distinguished the actual infinite in \Sp{three} respects: \Sp{first}, insofar as it is realized in the highest perfection, in wholly independent being outside the world, \Sp{in Deo}, where I call it the \Sp{Absolutely Infinite} \NFolio{P91a}{82}or simply the \Sp{Absolute}; \Sp{second}, insofar as it is found in the dependent, created world; \Sp{third}, insofar as thought can grasp it \Sp{in abstracto} as a mathematical magnitude, number, or order type. In the \Sp{last two} respects, where it plainly presents itself as a limited actual infinite, still capable of further increase and \Sp{in this sense akin to the finite}, I call it the \Sp{Transfinitum} and set it in the strictest opposition to the \Sp{Absolute}.

In each of the three respects the possibility of the actual infinite can be affirmed or denied. This gives in all \Sp{eight} different standpoints, all represented in philosophy, and the one I take is \Sp{unconditionally affirmative}, \Sp{in all three respects}.

It falls particularly to \Sp{speculative theology} to inquire into the Absolutely Infinite and establish what we human beings can say about it; the questions directed at the \Sp{transfinite}, on the other hand, fall chiefly within the province of \Sp{metaphysics} and \Sp{mathematics}. It is primarily these that have occupied me for years.

I have been fortunate enough to correspond on this subject with several scholars who have taken a friendly interest in my work. This has given me the opportunity to explain and clarify in readily understandable terms what I have published so far, and the material that has come out of this lively exchange seems to me to offer suitable points of departure for a fuller discussion that might interest a wider public. So I would like first to publish below several of the letters I wrote, without making substantial changes to them. Where I think it necessary, however, I will add explanations in notes below the text.

I would like to preface Letters I, III, IV, and VIII with the following remarks.

On I and VIII. Here we find the view, which I have held for about \Sp{four} years and developed extensively in my lectures, of \NFolio{P91a}{83}\Sp{whole numbers} and \Sp{order types} as \Sp{universals} that refer to \Sp{sets} and arise from them when we \Sp{abstract from the nature of the elements}. Every set of well-distinguished things can be looked on \Sp{as a unified thing in its own right}, in which those things are constituent parts or constitutive elements. If we abstract \Sp{both} from the nature of the elements \Sp{and} from the ordering in which they are given, we get the \Sp{cardinal number} or \Sp{cardinality} of the set, a general concept in which the elements, as so-called ones, have grown into one another, as it were organically, into a single whole, with none taking precedence in rank over the others. On closer reflection it follows that two different sets have one and the same cardinal number if and only if they are what I call \Sp{equivalent} to each other. And \Sp{there is no contradiction} when, as often happens with \Sp{infinite} sets, two sets, one of which is a \Sp{part} or \Sp{constituent part} of the other, have \Sp{exactly the same} cardinal number. In \Sp{the failure to recognize this fact} I see the main obstacle that, from earliest times, has stood in the way of introducing infinite numbers.

If, in the case of a given set ordered in one or more relations (dimensions), we carry out that act of abstraction only as regards the nature of the elements, so that the order of precedence in which they stand to one another is kept in the general concept as well—a concept that thus becomes, so to speak, a single organic formation made up of distinct ones that retain a definite order of precedence among themselves in one or more relations—then we have a universale\Qm{76}\Qt{76}{“a universal”} of the kind I call, in general, an \Sp{order type} or \Sp{ideal number}, but, in the particular case of well-ordered sets, an \Sp{ordinal number}\Fn{Cf. Gutberlet, das Problem des Unendlichen, this journal, vol. 88, p. 183.}; \NFolio{P91a}{84}the latter agrees with what I earlier (Grundl. e. allg. Mannigfaltigkeitslehre, Leipzig 1883) called the “enumeral of a well-ordered set.” Two ordered sets have \Sp{one and the same order type} if and only if they stand in the relation of \Sp{similarity} or \Sp{conformity} to each other, a relation that will be defined precisely.

Here the \Sp{roots} are uncovered from which the \Sp{organism} of the transfinite \Sp{theory of types}, or theory of \Sp{ideal numbers}, and in particular of transfinite \Sp{ordinal numbers}, develops with logical necessity. I hope soon to be able to publish it in systematic form.

In a review I had to write for the “Deutsche Litteraturzeitung” (May 16, 1885), I formulated the definitions of \Sp{cardinal} and \Sp{ordinal number} as follows: “I call the cardinality of a totality or set of elements (where the elements may be of the same or different kinds, simple or composite) the general concept under which all sets equivalent to the given set, and only those, fall. Two sets are called equivalent here if they can be put in one-to-one correspondence, element by element. What I call ‘enumeral or ordinal number’ is another matter. I ascribe it only to ‘well-ordered sets,’ and by the ‘enumeral or ordinal number of a given well-ordered set’ I mean the general concept under which all well-ordered sets similar to the given one, and only those, fall. I call two well-ordered sets ‘similar’ if they can be mapped onto each other one-to-one and completely, with the given sequence of elements preserved on both sides. For \Sp{finite} sets the two aspects, ‘cardinality’ and ‘enumeral,’ coincide in a way, because a finite set, in any ordering of its elements, has one and the same ordinal number as a ‘well-ordered’ set; for infinite sets, by contrast, the difference between ‘cardinality’ and ‘ordinal number’ stands out \NFolio{P91a}{85}as sharply as possible, as I showed in my little book ‘Grundl. e. allgem. Mannigfaltigkeitslehre, Leipzig 1883.’”

Cardinal numbers and order types alike are \Sp{simple} concepts; each is a \Sp{true unity} (μονάς\Qm{77}\Qt{77}{“a unit; a monad”}), because it joins a multiplicity and diversity of \Sp{ones into a unity}.

We have to think of the elements of the set \(M\) before us as separate; in its intellectual image \(\bar{M}\) (see sec. VIII, no. 9 of this essay), which I call its order type, the ones are united into an organism. In a certain sense every order type can be viewed as a compositum\Qm{78}\Qt{78}{“a composite”} of \Sp{matter} and \Sp{form}; the conceptually distinct ones it contains supply the \Sp{matter}, while the ordering that holds among them corresponds to \Sp{form}.

If we look at Euclid’s definition of the finite cardinal number, we must first \Sp{acknowledge} that, as we do, he refers number to the \Sp{set}, \Sp{true to its real origin}, and does not, for instance, make number into a mere “sign” attached to \Sp{individual things} in the subjective process of counting. In his Elements, book VII, we read: Μονάς ἐστιν\Qm{79}\Qt{79}{“A unit is that by virtue of which each of the things that exist is called one.”}, καθ' ἣν ἕκαστον τῶν ὄντων ἓν λέγεται and: Ἀριθμὸς δὲ\Qm{80}\Qt{80}{“A number, in turn, is the multiplicity composed of units.”} τὸ ἐκ μονάδων συγκείμενον πλῆθος.

But it then seems to me that he supposes the \Sp{ones} in the number to be just as separate as the elements of the discrete set to which it refers. At least, Euclid’s definition makes no express mention of the \Sp{unified character} of number, which is \Sp{absolutely essential} to it.

It is not superfluous to point out that in the case of finite ordinal numbers the concept of ordinal number, as defined just now, by no means coincides with what are ordinarily called “ordinal number words” (first, second, etc.). These are nothing but labels for the rank in the ordering of the elements of a well-ordered set, and follow \Sp{at once} if we start from \Sp{our ordinal numbers}: we call the \NFolio{P91a}{86}\Sp{last} element of a finite well-ordered set the \(n\)th in the given sequence if \(n\) is the ordinal number of that well-ordered set.

Thus from my standpoint the “ordinal number words” emerge as the \Sp{last} and \Sp{least essential} thing in the scientific theory of numbers, yet two recently published papers take them as the starting point for developing the concept of number. This is what Mr. H. von Helmholtz and Mr. L. Kronecker do in the two papers they had printed in the collection “Philosophische Aufsätze. Eduard Zeller zu seinem fünfzigjährigen Doktor-Jubiläum gewidmet. Leipzig, bei Fues, 1887”\Fn{Both authors call “ordinal number” what I call an “ordinal number word,” whereas in my usage “ordinal number” has a different meaning. I would translate my “ordinal number” by “numerus ordinarius,”\Qm{81} but “ordinal number word” by “nota ordinalis.”\Qm{82} It is these \Sp{notae ordinales\Qm{83}} that, according to the two authors just named, are supposed to determine the nature of numbers.}\Qt{81}{“ordinal number”}\Qt{82}{“ordinal mark”}\Qt{83}{“ordinal marks”}. They hold the extreme empiricist and psychological standpoint with a harshness that one would not think possible if it did not come to meet us here twice over, in flesh and blood. It would be a mistake to think that the difference between these views and mine is, say, a contrast between \Sp{nominalism} or \Sp{conceptualism} on the one hand and the moderate \Sp{Aristotelian realism} I hold on the other. Rather, it is \Sp{most instructive} to see for oneself that for these two researchers numbers are in the first place \Sp{signs}, but not signs for concepts that refer to sets; they are supposed to be \Sp{signs for the things counted in the subjective process of counting}. It goes without saying, then, that from my standpoint the reasoning in these papers presents itself as a perfect \Sp{Hysteron-Proteron\Qm{84}\Qt{84}{“the later put first”}}.

Their position is just as opposed, however, to the views about numbers that we find in Greek antiquity, \NFolio{P91a}{87}not only among philosophers but among mathematicians as well. Euclid’s definition quoted above is evidence of this, and in the case of Plato and Aristotle it scarcely needs pointing out.

Whatever position we may take on the ancients, everyone is likely to find it improbable from the outset that the best of them went very far astray on the simplest, most definite, and best-known things, and that not until the nineteenth century AD did anyone reach a correct understanding of this subject. And indeed, there was already in the distant past a \Sp{sect} of which the papers of Messrs. von Helmholtz and Kronecker are a vivid reminder: that of \Sp{ancient skepticism}. As for numbers in particular, I refer to Sextus Empiricus’s Pyrrhoniarum Hypotyposeon\Qm{85}\Qt{85}{“Outlines of Pyrrhonism”}, book 3, chap. 18. But there is also an excellently crafted work to be recorded from the “Age of Enlightenment,” which exerted such a lasting influence, still with us today, on the distinguished and learned academies. It was even written by a member of the \Sp{Berlin Academy of Sciences}:

Louis Bertrand, Développement nouveau de la partie élémentaire\Qm{86}\Qt{86}{“A New Development of the Elementary Part of Mathematics”} des Mathématiques; Genève; aux dépens de l'Auteur; 1778.

The title page of this two-volume work shows a copper engraving: in the foreground a shepherd looking over his returning flock, in the background a hunter whose arrow flies through extended space; with it the motto: Tu Pastor numeros\Qm{87}\Qt{87}{“You, shepherd, explain numbers; you, hunter, explain the ratios of extension.”}, extensi tu rationes Pandito Venator.

The very first chapter begins like this: “Dans les commencemens, les hommes furent chasseurs ou bergers. \Sp{Ces derniers eurent d'abord occasion de compter}: il leur importait de ne pas perdre leurs bestiaux; et pour cela il fallait s'assurer le soir si tous étaient revenus du pâturage: celui qui n'en aurait que quatre ou cinq, aurait pu voir d'un \NFolio{P91a}{88}coup d'oeil si tous étaient rentrés; \Sp{mais un coup d'oeil n'aurait pas suffi à celui qui en aurait eu vingt}. Considérant donc ces bestiaux revenant \Sp{les uns après les autres}, il aurait imaginé \Sp{une suite de mots} en pareil nombre, et \Sp{gardant ces mots dans sa mémoire} il les aurait répétés le lendemain à mesure que ses bestiaux seraient rentrés; afin d'être sûr, s'ils eussent cessé d'entrer avant qu'il eût achevé ses mots, \Sp{qu'autant qu'il lui restait de mots à prononcer, autant il lui manquait des bestiaux} etc.”\Qm{88}\Qt{88}{“In the beginning, men were hunters or shepherds. The latter first had occasion to count: it was important to them not to lose their livestock, and for that they had to check in the evening whether all had returned from pasture. A man who had only four or five could have seen at a glance whether they had all come in; but a glance would not have sufficed for a man who had twenty. So, watching these animals return one after another, he would have thought up a sequence of words equal in number to them, and, keeping these words in his memory, he would have repeated them the next day as his animals came in, so as to be sure that, if they had stopped coming in before he had finished his words, he was missing as many animals as he still had words to say, etc.”}

We see that it is, mutatis mutandis, the same principle of number as in Messrs. von Helmholtz and Kronecker. So what we have here is nothing new, only, as so often, “an old, unrecognized truth” all over again (Ben Akiba).

Besides, in both scholars the \Sp{motive of opposition} to the actual infinite is out in the open; and since it is acknowledged that even the “\Sp{finite}” irrational numbers \Sp{cannot} be given a scientifically rigorous foundation without \Sp{unreserved} recourse to actually infinite sets\Fn{Cf. my “Grundlagen,” p. 21, and the last section of my paper in Bihang till K. Svenska Vet.-Akad. Handlingar, vol. 11, no. 19.}, both of them—and Mr. Kronecker in particular, with inexorable consistency and rigor—are set on making the irrational numbers that have been generally recognized since Pythagoras and Plato altogether “unnecessary” and superfluous by means of artificially devised auxiliary theories that seem suitable to him\Fn{Cf. Kronecker, Crelle J., vol. 99, p. 336, and Molk’s paper in Acta mathematica, vol. VI.} — instead of investigating and explaining them in a way true to their nature. Thus we see the \Sp{academic positivist skepticism} that arose in Germany as a reaction against the overstrained idealism of Kant, Fichte, Hegel, and Schelling, and is now dominant and powerful, finally reach \Sp{arithmetic} too, where it seems, with the utmost and perhaps for itself most disastrous consistency, to draw the last conclusions \NFolio{P91a}{89}still open to it. For now that it has called up \Sp{such} acumen and \Sp{such} forces, what could it still lack to bring it to completion?

I do not intend to assess the two papers in detail. Given the standing of their authors, we may expect \Sp{others} to take notice of them and examine them too. Let me make just a few more remarks.

Mr. Kronecker’s paper (Philos. Aufsätze, p. 263) is confined to the elements of number theory, but it is closely connected with his earlier algebraic and number-theoretic investigations, and so can probably be fully appreciated only in connection with them. Some indications in the paper give reason to expect that the theory will later be carried further in extenso. Only when we see the relation of his numbers to geometry and mechanics established will we be able to pass a final judgment on his system. As long as that is not the case, anyone is entitled to doubt the usefulness of his theory. I believe I can even predict without any doubt that with the “ideal stock” (p. 266) of his “designations” he will not be able to “describe completely and in the simplest way” the \Sp{actually infinite stock of points} of the spatial and temporal continuum (this wording refers to G. Kirchhoff, Vorl. üb. math. Phys., 1st lecture; Kronecker, Crelle J., vol. 92, p. 93). This conviction of mine is bound up with the fact that in 1873 I proved the theorem that the cardinality of a continuum is greater than the cardinality of the totality of all finite whole numbers (cf. Crelle J., \Go{en-f-C77-258}{vol. 77, p. 258} ff.).

In the introduction to Kronecker’s paper (Phil. Aufs., p. 264), a little poem by Schiller (Archimedes und der Jüngling) is printed in parody, dedicated to “eternal number.” If, as here and in von Helmholtz’s paper, the original meaning of numbers is to be reduced to mere “number signs,” then their connection with \NFolio{P91a}{90}“eternity” is not altogether clear to me, because I always have in mind, when I hear this word, Boethius’s unsurpassed definition (De consolatione philosophiae, book 5, prose 6).

Finally, I would point out that the proof of the main theorem (p. 268) in Mr. Kronecker’s line of reasoning does not seem conclusive to me. It is supposed to show that the “number” is independent of the ordering followed in counting. If we follow the proof closely, we find that it assumes and uses, in another form, the very theorem to be proved; the error is thus a petitio principii.

I would like to take this opportunity to correct another mistake Mr. Kronecker made in connection with my late friend and colleague Eduard Heine. In Crelle J., vol. 99, p. 336, 1886, Heine is held chiefly responsible for the theory of irrational numbers that he developed, on the basis of the concept of a “fundamental sequence” (which Mr. Heine calls a “sequence of numbers”), in his paper “Elemente der Funktionentheorie,” Crelle J., vol. 74, 1872. Yet Mr. Heine said expressly in the introduction to his paper that he had “borrowed” the basic idea from me and was “indebted to me for oral communications” that had exerted a “considerable influence” on the shape of his work. At the same time, in the same year 1872, a paper of mine appeared in vol. V of the “Mathematische Annalen” under the title “Über die Ausdehnung eines Satzes aus der Theorie der trigonometrischen Reihen,” in which I briefly developed the essential points of my theory of irrational numbers; later I returned to this subject once again in the “Grundlagen,” p. 23. So I must claim for \Sp{myself} responsibility for the theory that Mr. Kronecker has attacked so severely, and in doing so I absolve the late Mr. Heine of the supposed chief blame that Mr. Kronecker has laid on him.

\NFolio{P91a}{91}On III and IV. From the \Sp{theological} side the objection has been made to me that what I called Transfinitum in natura naturata\Qm{89}\Qt{89}{“the transfinite in created nature”} (cf. this journal, \Go{en-f-P88-227}{vol. 88, p. 227}) “could not be defended and, in a certain sense,” which, however, I “did not seem to give” the concept, “would contain the error of pantheism.” I answered this concern with Letter III, in response to which I was favored with a detailed letter addressed to me. Allow me to print it here verbatim, leaving out a few epithets of a courteous and complimentary kind.

I received the following reply to Letter III:

“From your essay\Fn{This is an offprint of the second half of my essay published in vol. 88 of this journal, starting with the words “Despite the essential difference, etc.,” on p. 230.} ‘on the problem of the actual infinite’ I see with satisfaction how clearly you distinguish the Absolutely Infinite from what you call the \Sp{actual infinite} in creation. Since you expressly declare that the latter is ‘\Sp{still capable of increase}’ (naturally in indefinitum\Qm{90}\Qt{90}{“indefinitely”}, that is, without ever being able to become something incapable of further increase), and set it against the Absolute as ‘essentially incapable of increase’—which, of course, must apply just as well to the possibility and impossibility of reduction or decrease—the two concepts of the Absolutely Infinite and of the actual infinite in creation, or Transfinitum, are essentially different. On comparing them, then, we must call only the one \Sp{properly infinite} and the other improperly and aequivoce\Qm{91}\Qt{91}{“equivocally”} infinite. Understood in this way, your concept of the Transfinitum holds, as far as I can see at present, no danger for religious truths. On one point, however, you quite certainly go wrong, against the indubitable truth; but this error does not follow from your concept of the Transfinitum, but from your defective conception of the Absolute. For in your kind letter to me you rightly say, first (provided that your concept of the Transfinitum is not just unobjectionable on religious grounds but \Sp{true} \NFolio{P91a}{92}as well, on which I pass no judgment), that a proof starts from the concept of God and infers first from the highest perfection of God’s being the possibility of creating a Transfinitum ordinatum\Qm{92}\Qt{92}{“an ordered transfinite”}. On the assumption that your Transfinitum \Sp{actuale} contains no contradiction in itself, your inference from the concept of God’s omnipotence to the \Sp{possibility of creating} a Transfinitum is quite right. But to my regret you go further and infer ‘from his perfect goodness and glory \Sp{the necessity} of the Transfinitum’s having actually been created.’ Precisely because God is in himself the absolute infinite good and absolute glory, a good and a glory to which nothing can be added and from which nothing can be taken away, the \Sp{necessity} of a creation, whatever it may be, is a contradiction, and \Sp{freedom} in creation is as necessary a perfection of God as any of his other perfections. Or, to put it better, God’s infinite perfection is (according to the distinctions we have to make) just as much \Sp{freedom} as it is omnipotence, wisdom, justice, etc. By your inference to the \Sp{necessity} of a creation of the Transfinitum, you would have to go much further still. Your Transfinitum actuale\Qm{93}\Qt{93}{“an actual transfinite”} is something capable of increase; now, if God’s infinite goodness and glory necessarily require that the Transfinitum be created at all, then it follows, on precisely the same grounds of the infinity of his goodness and glory, that it must be increased until it is no longer capable of increase, which contradicts your own concept of the Transfinitum. In other words, whoever infers the necessity of a creation from the infinity of God’s goodness and glory must maintain that everything that can be created has actually been created from eternity, and that in God’s sight there is nothing possible that his omnipotence might call into existence. This unfortunate opinion of yours about the necessity of creation will also be a serious hindrance to you in your arguments against the pantheists, and will at least weaken the persuasiveness of your proofs. I have dwelt on this point so long because I earnestly wish that your \NFolio{P91a}{93}keen mind might free itself from so disastrous an error, to which, admittedly, many others have fallen prey, even some who think themselves orthodox.”

I agree completely with everything in this letter, as the few lines printed under V show. For since God’s absolute freedom was beyond question for me, I did not understand “necessity” at the place in Letter IV in question in the sense assumed here and rightly opposed. But if one looks more closely at the true sense of my argument, then, as I intend to explain on another occasion, the a priori proof tentatively outlined in IV that the creation of a transfinite world actually \Sp{took place} seems to deserve further consideration and scrutiny.

\Head{\SecMark{P91a-h1870}{I}I.\Fn{This letter was written three years ago, on February 15, 1884, to Professor Kurd Laßwitz in Gotha. It gives in substance the contents of a talk I gave in September 1883 in the mathematical section of the meeting of natural scientists in Freiburg (Baden). As a result of the talk I soon afterward received a letter from Mr. R. Lipschitz (whom I mentioned in vol. 88, p. 225 of this journal), in which this distinguished mathematician draws my attention to the correspondence (of July 12, 1831) between Gauss and Schumacher, in which Gauss speaks against bringing the actual infinite into mathematics in any way.}}
By the \Sp{cardinality} or \Sp{cardinal number} of a set \(M\) (which consists of well-distinguished, conceptually separate elements \(m, m', \ldots\) and to this extent is definite and delimited) I mean the general or generic concept (universale) that we get when, in considering the set, we abstract both from the nature of its elements and from all relations the elements have, whether to one another or to other things—in particular, from any ordering that may hold among the elements—and reflect only on what is common to all sets \Sp{equivalent} to \(M\). Now I call two sets \(M\) and \(N\) \Sp{equivalent} \NFolio{P91a}{94}when they can be put in one-to-one correspondence, element by element (cf. Borchardt's Journal, \Go{en-f-C84-242}{vol. 84, p. 242}). Hence I also use the shorter term \Sp{valence} for cardinality or cardinal number. Of sets of equal valence I say that they belong to the same cardinality class. The \Sp{valence} of a set \(M\) is thus the general concept under which all sets of the same class as \(M\) fall.

One of the most important tasks of set theory, which I believe I have solved in its essentials in the paper “Grundlagen einer allgemeinen Mannigfaltigkeitslehre, Leipzig 1883,” is to determine the various valences or cardinalities of the manifolds that occur in nature as a whole, insofar as it opens itself to our knowledge. I arrived at this by developing the general \Sp{concept of the enumeral of well-ordered sets}, or, what means the same thing, the \Sp{concept of ordinal number}\Fn{The concept of \Sp{ordinal number} is a particular case of the concept of \Sp{order type}, which relates to every \Sp{simply} or \Sp{multiply ordered} set in the same way as the ordinal number relates to a \Sp{well-ordered} set. At my request Mr. C. Gutberlet incorporated material on this point from a manuscript of mine into his essay (this journal, vol. 88, p. 183).}.

The definition of what I mean by a \Sp{well-ordered} set \(\mathfrak{M}\) can be found in the “Grundlagen,” p. 4.

I call two \Sp{well-ordered} sets \(\mathfrak{M}\) and \(\mathfrak{N}\) of the same \Sp{type}, or \Sp{similar to each other}, if they can be related to each other one-to-one in \Sp{such a way} that if \(m\) and \(m'\) are any two elements of the first and \(n\) and \(n'\) the corresponding elements of the other, \Sp{then} the relation of rank of \(m'\) to \(m\) is always the same as that of \(n'\) to \(n\). I also say of two such \Sp{well-ordered} sets \(\mathfrak{M}\) and \(\mathfrak{N}\) that they are \Sp{countable onto each other}.

Thus, for example, the well-ordered sets
\[(a, a', a'') \text{ and } (b, b', b''),\]
and likewise the well-ordered sets \NFolio{P91a}{95}\[(a, a', a'' \ldots a^{(\nu)} \ldots) \text{ and } (b, b', b'' \ldots b^{(\nu)} \ldots),\]
and also
\[(a, a', a'' \ldots a^{(\nu)} \ldots c, c', c'') \text{ and } (b, b', b'' \ldots b^{(\nu)} \ldots d, d', d''),\]
are of the same type or, what comes to the same thing, countable onto each other.

By the \Sp{enumeral} or \Sp{ordinal number} of a well-ordered set \(\mathfrak{M}\) I mean the \Sp{general concept} (generic concept, universale) that we get when we abstract from the nature and names of the elements of the well-ordered set \(\mathfrak{M}\) and reflect only on the order of precedence that relates the elements to one another. The \Sp{enumeral} or \Sp{ordinal number} of \(\mathfrak{M}\) is thus common to all well-ordered sets \Sp{of the same type}, something, so to speak, inherent in them all. Here we are faced with the task of determining the ordinal numbers or enumerals of well-ordered sets that occur in nature, and of distinguishing them appropriately with suitable signs. The following definitions and theorems lead to this:

Let \(\mathfrak{M}\) and \(\mathfrak{N}\) be any two \Sp{well-ordered sets}, and \(\alpha\) and \(\beta\) their ordinal numbers. Then
\[\mathfrak{M} \text{ united with and followed by } \mathfrak{N}\]
is always again a \Sp{well-ordered set of definite} type; let \(\gamma\) be its ordinal number. We define \(\gamma\) as the sum of \(\alpha\) and \(\beta\), \(\gamma = \alpha + \beta\), and call \(\alpha\) the augend and \(\beta\) the addend of this sum. If \(\alpha\) and \(\beta\) are any two different ordinal numbers, that is, ones corresponding to different types, it can be proved that \Sp{either} the equation \(\beta = \alpha + \xi\) or the equation \(\alpha = \beta + \xi\) can be solved for \(\xi\) (that is, for the \Sp{addend}), and in only one way. In the first case we call \(\alpha\) smaller than \(\beta\), in the second we call \(\alpha\) greater than \(\beta\); \(\xi\) is called the difference of the two numbers. In the first case \(\xi = \beta - \alpha\), in the second \(\xi = \alpha - \beta\).

We easily prove that if \(\alpha < \beta\) and \(\beta < \gamma\), then \(\alpha < \gamma\). We also show that the associative law always holds:
\[(\alpha + \beta) + \gamma = \alpha + (\beta + \gamma).\]

\NFolio{P91a}{96}The product of two ordinal numbers is defined in much the same way, except that we must carefully distinguish the \Sp{multiplier} from the \Sp{multiplicand}, for in general \(\alpha \cdot \beta\) differs from \(\beta \cdot \alpha\). Here again, on the other hand, we can prove, at a glance, I am tempted to say, that
\[(\alpha \cdot \beta) \cdot \gamma = \alpha . (\beta \cdot \gamma) \text{ (Associative law.)}\]
and also that
\[\alpha . (\beta + \gamma) = \alpha\beta + \alpha\gamma \text{ (Distributive law with } \alpha \text{ as multiplicand.)}.\]

In the “Grundlagen” I wrote the multiplier \Sp{on the left} and the multiplicand \Sp{on the right}; but I have found that the opposite practice, writing the \Sp{multiplicand first, on the left}, and \Sp{then the multiplier on the right}, is more suitable, indeed almost indispensable, for the further development of the theory of transfinite ordinal numbers. For this reason, from now on I \Sp{always} reverse the notation of the “Grundlagen” as far as \Sp{products} are concerned. We see the importance of this change as soon as we consider transfinite ordinal numbers of the form \(\alpha^{\beta}\), for which in \Sp{this} notation the general law holds: \(\alpha^{\beta} \cdot \alpha^{\gamma} = \alpha^{\beta + \gamma}\). In the notation of the “Grundlagen,” however, the very same law would take the repellent form:
\[\alpha^{\beta} \cdot \alpha^{\gamma} = \alpha^{\gamma + \beta}.\]

I would also point out the following: if any two elements \(m\) and \(m'\) of a well-ordered set \(\mathfrak{M}\) exchange places in the overall order of precedence, this does not change the type, and so does not change the enumeral or ordinal number. It follows that \Sp{such rearrangements} of a well-ordered set as can be reduced to a finite or infinite sequence of \Sp{transpositions} of pairs of elements leave its \Sp{enumeral} unchanged. Now for a \Sp{finite} set, as long as the totality of its elements remains the same, \Sp{every} rearrangement can be reduced to a sequence of transpositions, and this is why, \NFolio{P91a}{97}for \Sp{finite} sets, ordinal number and cardinal number coincide in a way: here sets of the same valence, whatever their form when thought of as well-ordered sets, always have one and the same ordinal number. For infinite sets, however, the difference between \Sp{cardinal number} and \Sp{ordinal number} at once stands out \Sp{most distinctly}. The commutative laws of addition and multiplication for \Sp{finite} sets are also connected with this fact, for from it we can prove very easily that if \(\mu\) and \(\nu\) are two finite ordinal numbers, then always \(\mu + \nu = \nu + \mu\) and \(\mu \cdot \nu = \nu \cdot \mu\).

For the least transfinite ordinal number, the one that belongs to well-ordered sets of the type
\[(a, a', a'' \ldots, a^{(\nu)}, \ldots),\]
we need a new sign. I have chosen for it the last letter of the Greek alphabet, \(\omega\).

By the ordinal numbers of the \Sp{second} number class I mean those numbers that belong to well-ordered sets of the cardinality of the \Sp{first} number class \(1, 2, 3 \ldots \nu \ldots\); this totality of ordinal numbers constitutes a \Sp{new} valence, the \Sp{next following} the preceding valence, as I have rigorously shown (Grundlagen pp. 35–38). And the same line of reasoning leads us to higher number classes and to the higher valences that belong to them. — This is a wonderful harmony that reaches out into the large, and to carry it through exactly is the theme of the theory of transfinite numbers.

I thought I had to set all this out first, in very condensed form to be sure, before I could take up a few remarks I find in your letter. To begin with, I draw your attention to the \Sp{generality}, \Sp{sharpness}, and \Sp{definiteness} of my definitions of numbers. They are \Sp{worded alike} whether they are applied to \Sp{finite} or to \Sp{infinite} sets. Every transfinite number of the second number class, for example, has by its definition \Sp{the same definiteness, the same completeness in itself as any finite number}.

\NFolio{P91a}{98}The concept of \(\omega\), for example, contains \Sp{nothing fluctuating}, nothing \Sp{indefinite}, \Sp{nothing variable}, \Sp{nothing potential}; it is not an ἄπειρον\Qm{94}\Qt{94}{“something unbounded or indefinite”} but an ἀφωρισμένον\Qm{95}\Qt{95}{“something delimited or determinate”}, and the same holds for all other transfinite numbers. Like any finite number, for example 7 or 3, it stands in \Sp{contrast} to the indefinite signs \(x\), \(a\), \(b\) of algebra, with which \Sp{you} mistakenly compare the transfinite numbers in your letter. In this you depart from the sense the transfinite numbers have for me, just as Mr. Wundt did in the account of this subject in his treatment of methodology, Logik, vol. II, pp. 126–129. Wundt’s discussion shows that he is not clearly and distinctly aware of the fundamental difference between the improper infinite \(=\) the variable finite \(=\) synkategorematice infinitum\Qm{96}\Qm{97}\Qt{96}{“categorematically infinite”}\Qt{97}{“syncategorematically infinite”} (ἄπειρον) on the one hand, and the proper infinite \(=\) Transfinitum \(=\) the completed infinite \(=\) \Sp{the existent infinite} \(=\) kategorematice infinitum (ἀφωρισμένον) on the other. Otherwise he would not call \Sp{the one} a \Sp{limit} as well as \Sp{the other}; a limit is always in itself something \Sp{fixed}, \Sp{invariable}, and so of the two concepts of infinity only the \Sp{Transfinitum} can be thought of as \Sp{existing} and, under certain circumstances and in a certain sense, as a \Sp{fixed limit} as well. Wundt is therefore also mistaken when he thinks that the Transfinitum has no physical significance but the potential infinite does. Strictly speaking, the \Sp{opposite} is true, because the potential infinite is only an auxiliary and relational concept and always points to an underlying \Sp{Transfinitum} without which it can neither be nor be thought. The difference between the improper infinite and the proper infinite was recognized by philosophers very early, that is, already by the ancient Greeks, though not everywhere with equal clarity. We find it clearly expressed among more recent thinkers too, with the possible exception of Kant, Herbart, and the materialists, empiricists, positivists, etc. But Hegel does not deserve special mention here, as Wundt seems to think, \NFolio{P91a}{99}especially since in Hegel everything is contradictory, dark, and confused, and contradiction itself, as a prominent element of his philosophy, was even raised by him to the characteristic property of his way of thinking, a property for which I, at least, do \Sp{not} envy him. What is more, whatever Hegel may have said that was right about the distinction under discussion was borrowed, like so much else in his work, from Spinoza. In all the philosophers, however, what is missing is the \Sp{principle of distinction} within the Transfinitum, which leads to different transfinite numbers and different cardinalities. Most of them even confuse the Transfinitum with the \Sp{undifferentiated supreme One}, with the Absolute, the absolute maximum, which of course cannot be determined and is therefore not subject to mathematics.

The comparison in Wundt’s criticism of the more recent so-called “metamathematical” speculations with my work is also quite inaccurate: they have not the slightest resemblance and no real point of contact. And the Transfinitum must \Sp{not} be called “transcendent” (that is, presumably, beyond the powers of human understanding).

In Ballauf’s review\Fn{Zeitschrift f. exacte Philosophie, vol. 12, p. 375.}, which in the editorial notes in particular reaches the height of inaccuracy, \Sp{not even} the closing turn, which \Sp{is meant to be witty}, is right: it rests instead on a plain error. Suppose we have an infinite straight line \(AO\) starting at \(A\), and add the finite segment \(BA\) at its starting point \(A\). We get another infinite straight line, \(BO\), starting at \(B\), in which the straight segment added has not made the slightest difference in “magnitude,” as we can see from the fact that the new line can be brought into complete congruence with the old one. The gain it has made from the added segment \(BA\) is real and undeniable, but it \Sp{vanishes} completely if we look only at the \NFolio{P91a}{100}\Sp{accident} of magnitude attaching to the two lines \(AO\) and \(BO\). Whoever finds here, or in actually infinite quantities generally, an offense against the principle of noncontradiction is quite mistaken: they lose sight of the abstract character of “magnitude” and wrongly identify it with the substantial entity of the quantum at hand\Fn{Many base their so-called proofs of the impossibility of actually infinite quantities or numbers on this error; compare, for example, Ch. Renouvier, Esquisse d'une classification systématique des doctrines philosophiques, vol. I, p. 100, Paris 1885. Salv. Tongiorgi, Inst. philos. ed. X, vol. II, ontol. § 350; \(3^{\text{o}}\). T. Pesch, Inst. phil. nat. § 412; \(1^{\text{o}}\), \(2^{\text{o}}\), \(3^{\text{o}}\), \(4^{\text{o}}\).}. But Wundt, too, seems to have made a similar mistake on p. 128. It therefore needs no further justification that at the very beginning of the “Grundlagen” I distinguish two concepts different toto genere\Qm{98}\Qt{98}{“in their entire nature; different in kind”} from each other, which I call the improper infinite and the proper infinite. We must regard them as in \Sp{no} way compatible or related. I am firmly convinced that joining or confusing these two wholly disparate concepts, as has so often been allowed in every age, is the cause of countless errors. In particular, I see in it the reason why people did not sooner \Sp{discover the transfinite numbers}.

To rule out this confusion from the start, I denote the least transfinite number by a sign different from the customary sign \(\infty\), which expresses the meaning of the improper infinite, namely, by \(\omega\).

Admittedly, \(\omega\) can in a way be viewed as the limit toward which the variable finite whole number \(\nu\) tends, but only in the sense that \(\omega\) is the \Sp{least} transfinite ordinal number, that is, the least \Sp{definitely fixed} number greater than \Sp{all} finite numbers \(\nu\). It is just as \(\sqrt{2}\) is the limit of certain variable, increasing rational numbers, except that here the difference between \(\sqrt{2}\) and these approximating fractions also becomes arbitrarily small, whereas \(\omega - \nu\) is always equal to \(\omega\). But this difference changes \Sp{nothing} about the fact that \(\omega\) \NFolio{P91a}{101}is to be viewed as just as definite and complete as \(\sqrt{2}\), nor does it change the fact that \(\omega\) bears no more trace of the numbers \(\nu\) tending toward it than \(\sqrt{2}\) does of the rational approximating fractions.

In a certain sense the transfinite numbers are themselves \Sp{new irrationalities}, and indeed what I take to be the best method of defining the \Sp{finite} irrational numbers is very similar to, indeed I would even say in principle the same as, the method of introducing transfinite numbers described above. We can say without qualification that the transfinite numbers \Sp{stand or fall} with the finite irrational numbers; they are alike in their innermost nature, for both are definite, delimited formations or modifications (ἀφωρισμένα\Qm{99}\Qt{99}{“delimited things”})\Fn{Cf. Conimbricenses Phys., book III, chap. 8, question 1, art. 1.} of the actual infinite.

\Head{\SecMark{P91a-h1891}{II}II.\Fn{This letter was addressed to Professor Gutberlet in Fulda and is dated January 24, 1886.}}
Much as it goes against my inclinations to criticize other people’s views, in view of the importance of the subject and at your express, repeated request I have looked closely at the reasons you give in your essay\Fn{Zeitschr. für Philos. u. philos. Kritik by Fichte and Ulrici, vol. 88, p. 199.} “Das Problem des Unendlichen” against the “Infinitum actuale existens seu in concreto,”\Qm{100}\Qt{100}{“the actually infinite that exists, or the actually infinite in the concrete”} which in your opinion would not apply in the same way against the “Inf. act. possibile.”\Qm{101}\Qt{101}{“the possible actual infinite”} I have found that here too, as in all proofs pursuing the same aim, there is a hidden circular argument at the bottom of it. In my letter to Mr. G. Eneström I said that all so-called proofs against actually infinite numbers rest on a πρῶτον ψεῦδος that one does not fully recognize for what it is, but that I undertake to point out in every case put before me. It consists in expecting from the outset that an actually infinite magnitude have \NFolio{P91a}{102}all the properties of a finite magnitude, from which one can easily infer a contradiction with its not being finite. With that, people think they have a finished proof of its impossibility, when in truth they have only gone round in a circle. I am of exactly the same conviction about all attempts at proof intended to deny the actual infinite in concreto seu in natura creata\Qm{102}\Qt{102}{“in the concrete, or in created nature”}. Only here there are other, far weightier reasons that can be added, which flow from God’s absolute omnipotence and in the face of which any denial of the possibility of a “Transfinitum seu Infinitum actuale creatum”\Qm{103}\Qt{103}{“a transfinite, or created actual infinite”} seems like an affront to that attribute of the Deity. But I will not pursue the latter argument today, for it will be enough to point out what, in keeping with the conviction I just expressed and in my humble opinion, is wrong with your proof.

Your argument reads, word for word, as follows: “At this point, however, I believe I ought to show that an actually infinite magnitude cannot exist. If an infinite line, an infinitely long wire, existed, one could cut out a finite piece where it brushes against me, then pull the two remaining pieces together and join them again. But now neither piece is infinite anymore, for both have been moved out of infinity: each is short of infinity by just as much as it has been shifted toward the middle. Both are thus bounded on the side toward infinity, and bounded toward the middle as well. A line may, to be sure, be bounded on one side and yet infinite on the other; but if it is bounded on both sides, it is quite certainly finite. But if both pieces are finite, so is the whole line, and if it turns out to be finite now, after the removal of a finite intervening piece, it was finite with that finite intervening piece as well, for two finite things do not make an infinite one.”

The error I see in this reasoning is that the properties of a finite rigid line are simply carried over to an \NFolio{P91a}{103}infinite rigid line, whose properties depend on the nature of the infinite.

If you move a finite straight line \(AB\) along its own direction so that its starting point \(A\) is shifted by the segment \(AA'=1\) to \(A'\), that can happen only if \Sp{every other point on it}, for example \(M\), is moved to \(M'\) by an equal segment \(MM'=1\), and \Sp{in particular if the endpoint \(B\)} is moved by the segment \(BB'=1\) to \(B'\).

\Drawing{P91a_103}
But if, instead of the finite line \(AB\), we imagine an actually infinite line \(AO\) in the same direction and with the same starting point, with its terminal point \(O\) at infinity, it is still true that every point \(M\) in the finite is shifted by \(MM'=1\) to \(M'\) if \(A\) goes to \(A'\); \Sp{but who tells you that the same holds here for the infinitely distant terminal point \(O\)?}

On the contrary, the latter assumption leads to a contradiction, as you yourself have shown. But this contradiction does not entitle you, as you suppose, to deny the possibility that an actually infinite straight line \(AO\) exists. It leads instead to the entirely noncontradictory property of the actually infinite straight line \(AO\) that, while \Sp{all the other} points \(M\), \(A\), \(B\) of the straight line \(AO\) are pulled to the left by the same segment \(MM'=AA'=BB'=1\), \Sp{the infinitely distant point \(O\) alone stays where it is}; that is, it cannot in this way be brought from infinite distance into the finite at all, \Sp{not even} if you resort to the hypothesis of an infinite pulling force.

Since the actually infinite straight line \(AO\) that we are imagining corresponds in magnitude to the \Sp{least} transfinite ordinal number, which I denote by \(\omega\), we can also find what I have just asserted in the familiar equation \(1+\omega=\omega\), which involves not the slightest contradiction. On the left-hand side \(1=A'A\) has the role of the \Sp{augend} and \(\omega=AO\) that of the \NFolio{P91a}{104}\Sp{addend}. By contrast, \(\omega+1\), where \(\omega\) figures as the \Sp{augend} and \(1\) as the \Sp{addend}, is indeed, as follows from the principles of my “Grundlagen,” a transfinite number \Sp{different} from \(\omega\), namely the \Sp{next whole transfinite} ordinal number after the least one, \(\omega\). But the latter has no application to your example, for in your case the \Sp{augend} is a finite magnitude \(A'A=1\) lying in the finite, and the addend \(AO=\omega\) is an actually infinite one.

Since I have discussed the same subject from other points of view in a letter I wrote a few days ago, I would like to send you the enclosed copy of an excerpt\Fn{See III below.} from it, in the hope that you will be kind enough to write and tell me your opinion of both what I have set out here and what I said in the letter just mentioned.\Fn{As for the argument above, the following, it seems, can be said. Precisely because the line to be moved is assumed to be \Sp{rigid}, when \(A\) is shifted to \(A'\) \Sp{every} point on the line must be shifted by the same amount, and so must the infinitely distant endpoint \(O\). Infinity could make the shift impossible only if the pulling force sufficed to move a finite wire but not an infinite one. But we can assume an infinite pulling force for that very reason.\NPar Now one can, to be sure, object that because drawing an infinite line into the finite is \Sp{metaphysically} impossible, it still cannot be done even when all the \Sp{physical} conditions are met, even assuming an infinitely strong influence. We find ourselves here in the same case that Suárez posits when he assumes an eternal (unchanging) world. Fire, he thinks, applied to tow for all eternity, would not be able to set it alight, despite its great combustibility. For a burning process lasting a few minutes would have to cut a piece off eternity and thus make it finite.\NPar But I hardly think anyone will agree to suppose that the fire leaves the tow intact for all eternity. That is precisely why the assumption of an eternal world in which changes occur must be declared inadmissible. Something similar seems to hold for the infinite wire as well. (Note by Professor Gutberlet.)}

I meant to add to today’s letter some further remarks and reservations, both about the conclusions in your essay and about various points in your work “Das Unendliche mathem. und metaph. betrachtet,” but other obligations keep me from doing so, and I am leaving that task for next time \ldots

\NFolio{P91a}{105}\Head{\SecMark{P91a-h1902}{III}III.\Fn{The following two letters (III and IV), dated January 22 and 29, 1886, were addressed to a great theologian; he was called into eternity on December 11, 1886, as I grieve to say.}}
The lines that Your \ldots was kind enough to address to me on December 25, 1885, contain some doubts about the philosophical foundation of the works I sent you for examination. Presumably it is certain words I have used, whose meaning I have not explained more precisely, that make my view seem less than definite, and so I would like to say a little more precisely, and briefly, what I mean.

I use the expressions “Natura naturans”\Qm{104}\Qt{104}{“nature that produces”} and “Natura naturata”\Qm{105}\Qt{105}{“Nature that is produced.”} in my short paper “Über die verschiedenen Standpunkte inbezug auf das actuale Unendliche” in the same sense the Thomists gave them. Thus the \Sp{former} expression denotes God as the creator and sustainer of the substances he created out of nothing and outside which he stands, while the latter denotes the world he created. Accordingly, I distinguish between an “Infinitum aeternum increatum sive Absolutum,”\Qm{106}\Qt{106}{“the eternal uncreated infinite, or the Absolute”} which refers to God and his attributes, and an “Infinitum creatum sive Transfinitum,”\Qm{107}\Qt{107}{“the created infinite, or the Transfinite”} which is predicated wherever an actual infinite must be recognized in the Natura creata\Qm{108}\Qt{108}{“created nature”}. One example is the number of created individual beings, which I am firmly convinced is actually infinite, both in the universe and already on our earth and, in all probability, even in every extended part of space, however small. On this point I am in complete agreement with Leibniz (Epistola ad Foucher, vol. 2 of the works ed. Dutens, part I, p. 243).

\NFolio{P91a}{106}I know that the doctrine of the “Infinitum creatum”\Qm{109}\Qt{109}{“the created infinite”} is opposed, if not by all, then by most doctors of the Church, and that in particular certain opinions are brought against it by the great St. Thomas Aquinas in his S. theol. p. 1. q. 7. a. 4. Yet the reasons that have pressed themselves on me from within in the course of twenty years of research—I can say against my will, since they run counter to a tradition I have always held in high esteem—and in a way taken me captive are stronger than anything I have so far found said against it, though I have examined the case against it extensively. I also believe that the words of Holy Scripture that have been thought to contradict actually infinite numbers—for example, Sap. c. 11. v. 21: “Omnia in pondere, numero et mensura disposuisti.”\Qm{110}\Qt{110}{“You have arranged all things by weight, number, and measure.”}—have no such meaning. For suppose there were, as I believe I have proved, actually infinite “cardinalities,” that is, cardinal numbers, and actually infinite “enumerals of well-ordered sets,” that is, ordinal numbers (two concepts that, as I have found, differ enormously for actually infinite sets, while for finite sets their difference is scarcely noticeable). Then these transfinite numbers, too, would most certainly be covered by that sacred pronouncement, and so, in my opinion, it must not be taken as an argument against actually infinite numbers if a circular argument is to be avoided.

But that an “Infinitum creatum” must be admitted to exist can be proved in several ways. So as not to detain Your \ldots too long, I would like to limit myself here to two brief indications.

One proof starts from the concept of God and infers, first, from the supreme perfection of God’s being the possibility of creating a Transfinitum\Qm{111}\Qt{111}{“a transfinite”} ordinatum\Qm{112}\Qt{112}{“an ordered transfinite”}, and then from his perfect goodness and glory the necessity of a Transfinitum’s having actually been created. Another proof shows a posteriori that assuming a Transfinitum in natura naturata allows a better, because more perfect, explanation of the phenomena, \NFolio{P91a}{107}in particular of organisms and mental phenomena, than does the opposite hypothesis. \ldots

\ShortRule
\Head{\SecMark{P91a-h1909}{IV}IV.}
\ldots I thank Your \ldots most warmly for the explanations in your kind letter of January 26, 1886, with which I agree with full conviction. For at the point in question in the brief indication in my letter of the 22nd of this month, I did not mean to speak of an objective, metaphysical necessity to create, to which God, who is \Sp{absolutely free}, would have been subject. I meant only to point to a certain subjective necessity \Sp{for us} to infer from God’s perfect goodness and glory that there had in fact \Sp{been} a creation (\Sp{not} that one a parte Dei\Qm{113}\Qt{113}{“on God’s part”} \Sp{had to take place}), \Sp{not merely} of a \Sp{Finitum ordinatum\Qm{114}\Qt{114}{“an ordered finite”}}, \Sp{but} of a \Sp{Transfinitum ordinatum}. \ldots

\Head{\SecMark{P91a-h1911}{V}V.\Fn{This letter, dated February 28, 1886, is addressed to Professor A. Eulenburg, M.D., in Berlin.}}
I am pleased to learn from your letter of the 23rd of this month that you take an interest in the subject of my investigations. I am all the more grateful for it because eminent natural scientists and physicians so seldom show me such interest; for in these circles, in the most varied respects and for the most diverse reasons, what I call “horror infiniti”\Qm{115}\Qt{115}{“dread of the infinite”} is in general a deeply rooted ill.

If we look closely at the definitions of the potential and actual infinite, the difficulties you write to me about should soon clear up.

I. We speak of the potential infinite\Fn{The ἄπειρον\Qm{116}.}\Qt{116}{“the unbounded”} chiefly wherever there is an indeterminate, \Sp{variable finite} quantity \NFolio{P91a}{108}that either grows beyond all finite bounds (this is how we picture, for example, so-called time as counted from a definite initial moment) or decreases below any finite bound, however small (which, for example, is the legitimate way to picture a so-called differential); more generally, I speak of a potential infinite wherever we are dealing with an \Sp{indeterminate} quantity capable of countlessly many determinations.

II. An actual infinite\Fn{The ἀφωρισμένον\Qm{117}.}\Qt{117}{“something delimited”}, by contrast, is to be understood as a quantum that on the one hand is \Sp{not variable} but fixed and definite in all its parts, a genuine \Sp{constant}, while on the other hand it exceeds \Sp{every finite magnitude} of the same kind in size. As an example I give the totality, the collection of \Sp{all} finite positive whole numbers; this set is \Sp{a thing in its own right} and, quite apart from the natural sequence of the numbers belonging to it, forms a quantum fixed and definite in all its parts, an ἀφωρισμένον that is obviously to be called greater than any finite number.\Fn{Compare the view, in agreement with this one, of the entire sequence of numbers as an actually infinite quantum in St. Augustine, De civitate Dei, book XII, chap. 19: Contra eos, qui dicunt\Qm{118} ea, quae infinita sunt, nec Dei posse scientia conprehendi.}\Qt{118}{“Against those who say that things that are infinite cannot be comprehended even by God’s knowledge.”} Another example is the totality of \Sp{all} the points lying on a given circle (or any other definite curve). A third example is the totality of all monads, to be pictured as strictly pointlike, that contribute as constituent parts to the phenomenon of a given natural body.

It follows from definition I that you are quite right to ask: “Would it not be better to drop the term \Sp{infinite} altogether for the potential infinite?”

The potential infinite is indeed not, properly speaking, an infinite at all; that is why in my “Grundlagen” I called it the \Sp{improper} infinite. But it will be hard to put an end to this usage, all the harder because the potential infinite is the easier, more agreeable, more superficial, less self-sufficient concept, and because what usually goes with it is the flattering \NFolio{P91a}{109}illusion that in it we have something genuine, something genuinely infinite. In truth, though, the potential infinite has only a borrowed reality, since it always points to an actual infinite, which alone makes it possible. Hence the fitting epithet that the Scholastics gave the potential infinite: συγκατηγορηματικῶς\Qm{119}\Qt{119}{“syncategorematically”}.

If we look next at definition II, the first thing we see is that we can \Sp{by no means} infer from it that the actual infinite \Sp{must be incapable of increase} in magnitude. This erroneous assumption is, one might almost say, universal, not only in \Sp{ancient} philosophy and the \Sp{scholastic} philosophy that followed it, but also in \Sp{modern} and \Sp{the most recent} philosophy. Instead, we are forced to draw a \Sp{fundamental distinction} here, and to distinguish the following:

II\(^{\text{a}}\) The actual infinite that can be increased, or \Sp{Transfinitum}.

II\(^{\text{b}}\) The actual infinite that cannot be increased, or \Sp{Absolutum\Qm{120}\Qt{120}{“the Absolute”}}.

All three examples given above of the actual infinite belong to class II\(^{\text{a}}\) of the transfinite. So does \Sp{the least suprafinite ordinal number}, which I denote by \(\omega\); for it can be enlarged or increased to the next greater ordinal number \(\omega + 1\), and this in turn to \(\omega + 2\), and so on. But \Sp{the least actually infinite cardinality or cardinal number} is a Transfinitum too, and the same holds for the next greater cardinal number, and so on.

The \Sp{transfinite}, with its abundance of configurations and forms, necessarily points to an \Sp{Absolute}, to the “truly infinite,” whose magnitude admits neither addition nor diminution of any kind and which must therefore be taken, quantitatively, as an \Sp{absolute} maximum. The latter in a way surpasses the human power of comprehension and in particular eludes mathematical determination; the \Sp{transfinite}, by contrast, not only fills the vast domain of the possible in God’s knowledge but also offers a rich and ever-growing field of ideal research and, I am convinced, attains reality and existence even in the created world, to a certain degree and in various \NFolio{P91a}{110}respects, so as to express the glory of the Creator, by his absolutely free decree, more fully than a merely “finite world” could have done. But this will have to wait a long time yet for general acceptance, especially among \Sp{theologians}, however valuable this knowledge would prove in helping to advance the cause they represent (religion).

Finally, I still have to explain to you in what sense I take the \Sp{minimum} of the transfinite to be the \Sp{limit of the increasing finite}. For this, notice that in the domain of \Sp{finite} numbers the concept of a “limit” has \Sp{two} essential characteristic marks, each of which here follows from the other. The number 1, for example, is the limit of the numbers \(z_{\nu} = 1 - \frac{1}{\nu}\) (where \(\nu\) stands for a variable finite whole number increasing beyond all finite bounds) and, \Sp{as a limit}, has the following two characteristic marks, \Sp{each derivable from the other}.

\Sp{First}, the difference \(1 - z_{\nu} = \frac{1}{\nu}\) is a quantity that becomes infinitely small; that is, the numbers \(z_{\nu}\) \Sp{approach} the limit 1 as closely as we please.

\Sp{Second}, 1 is the \Sp{least of all numerical magnitudes that are greater than all the magnitudes} \(z_{\nu}\); for if we take any magnitude \(1 - \varepsilon\) less than 1, then \(1 - \varepsilon\) will indeed be greater than some of the \(z_{\nu}\), but from a certain \(\nu\) onward, namely for \(\nu > \frac{1}{\varepsilon}\), we will always have \(z_{\nu} > 1 - \varepsilon\); so 1 is the \Sp{minimum} of all numerical magnitudes greater than all the \(z_{\nu}\).

As I said, each of these two characteristic marks by itself fully characterizes the \Sp{finite} number 1 as the \Sp{limit} of the variable quantity \(z_{\nu} = 1 - \frac{1}{\nu}\).

\NFolio{P91a}{111}If we now want to extend the concept of a limit to transfinite limits as well, only \Sp{the second} of the characteristic marks just given will serve. The first must be dropped here, because it has meaning only for finite limits and makes no sense for transfinite ones.

Accordingly, for example, I call \(\omega\) the limit of the increasing finite whole numbers \(\nu\) because \(\omega\) is the \Sp{least} of all numbers greater than all the finite numbers \(\nu\), just as 1 is found to be the least of all numbers greater than all the magnitudes \(z_{\nu} = 1 - \frac{1}{\nu}\); any number less than \(\omega\) is a finite number and is exceeded in magnitude by other finite numbers \(\nu\). Here, by contrast, \(\omega - \nu\) is always equal to \(\omega\), so we cannot say that the increasing finite numbers \(\nu\) come arbitrarily close to their goal \(\omega\); rather, every number \(\nu\), however large, remains \Sp{just as far} from \(\omega\) as the least finite number.

Here we see particularly clearly the immensely important and decisive fact that my least transfinite ordinal number \(\omega\), and therefore all greater ordinal numbers as well, lie \Sp{entirely outside} the \Sp{endless sequence of numbers} 1, 2, 3, and so on. \(\omega\) is \Sp{not} a \Sp{maximum} of the finite numbers (there is no such thing, of course); rather, \(\omega\) is the \Sp{minimum of all infinite} ordinal numbers. It was Fontenelle’s unfortunate oversight\Fn{See Fontenelle, Élémens de la Géométrie de l'infini. Paris 1727.} to look for the transfinite \Sp{within} the sequence of numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu,\penalty300  \ldots\), albeit in a way at its end (which, of course, it does not have). By saddling his infinite numbers in this way from the outset with an irresolvable contradiction, he sealed the fate of his barren theory: it had to yield the \NFolio{P91a}{112}field to entirely justified criticism\Fn{See Maclaurin, Traité des Fluxions. Traduction du R. P. Pezenas, Paris 1749; vol. I, introduction, p. XLI; see also Gerdil, opere edite ed ined. Rome 1806, vol. IV, p. 261; vol. V, p. 1.}. But if the stillbirth of Fontenelle’s infinite numbers led that criticism to go further and condemn actually infinite numbers altogether, I know that it is in turn \Sp{refuted} by the very fact of my theory, utterly different from Fontenelle’s and entirely free of contradiction.

\Head{\SecMark{P91a-h1930}{VI}VI.\Fn{What follows appears in almost identical form in two letters; I wrote one, dated May 13, 1887, to Mr. F. Goldscheider, a secondary-school teacher in Berlin, and the other, dated May 16, 1887, to Professor Dr. K. Weierstrass.}}
In your letter you raise the question of actually \Sp{infinitely small} quantities. In several places in my works you will find me expressing the view that these are \Sp{impossible}, that is, \Sp{self-contradictory} objects of thought, and already in my little book “Grundlagen e. allg. Mannigfaltigkeitslehre,” p. 8, § 4, I suggested, though still with some reserve at the time, that a rigorous justification of this position could be derived from the theory of transfinite numbers. Only this winter did I find the time to put my ideas on this subject into the form of a formal proof. The theorem at issue is this:

“\Sp{There are no nonzero linear numerical magnitudes \(\zeta\) (that is, briefly, numerical magnitudes that can be pictured as bounded continuous straight-line segments) that are smaller than every finite numerical magnitude, however small; that is, they contradict the concept of linear numerical magnitude.}” My proof runs simply as follows: I start from the \Sp{assumption} that there is a linear magnitude \(\zeta\) so small that its \(n\)-fold multiple
\[\zeta \cdot n\]
is less than unity whenever \(n\) is \Sp{a finite whole number, however large}, and now prove from the concept of linear \NFolio{P91a}{113}magnitude and with the help of certain theorems of the theory of transfinite numbers that
\[\zeta . \nu\]
too is smaller than \Sp{every finite magnitude, however small}, if \(\nu\) stands for any \Sp{transfinite} ordinal number, however large (that is, the enumeral or type of a well-ordered set), from any number class, however high. But this surely means that \(\zeta\) cannot be made \Sp{finite} by \Sp{even the most powerful actually infinite} multiplication and so certainly cannot be an \Sp{element} of finite magnitudes. Thus the assumption we made contradicts the concept of linear magnitudes, which is such that every linear magnitude must be thought of as an integral part of others, in particular of finite linear magnitudes. We therefore have no choice but to drop the assumption that there is a magnitude \(\zeta\) that, for every finite whole number \(n\), is smaller than \(\frac{1}{n}\), and with that our theorem is proved.

This seems to me an important application of the theory of transfinite numbers, a result that can dispel old, widespread, deeply rooted prejudices.

\Sp{The fact of actually infinitely large numbers is thus so far from being a reason for the existence of actually infinitely small quantities that, on the contrary, it is precisely with the help of the former that the impossibility of the latter is proved.}

Nor do I believe that this result can be reached \Sp{fully} and \Sp{rigorously} by any other route.

The \Sp{need} for our theorem is especially clear in the face of recent attempts by O. Stolz and P. Dubois-Reymond to derive the legitimacy of actually infinitely small quantities from the so-called “Archimedean axiom.” (See O. Stolz, Math. Annalen, vol. XVIII, p. 269; see also his papers in the Berichten des naturw. medizin. Vereines in Innsbruck for the years 1881--82 and 1884; they are \NFolio{P91a}{114}entitled “Zur Geometrie der Alten, insbesondere über ein Axiom des Archimedes” and “Die unendlich kleinen Größen”; finally, see the same author’s “Vorlesungen über allgemeine Arithmetik,” Leipzig 1885, part I, p. 205.)

For Archimedes seems to have been the first to notice that the theorem used in Euclid’s Elements, according to which \Sp{arbitrarily large finite} segments can be produced from any bounded straight-line segment, however small, by \Sp{finite, sufficiently large} multiplication, needed a proof, and so he thought he should call this theorem an “assumption” (λαμβανόμενον\Qm{121}\Qt{121}{“something taken for granted; an assumption”}).

(See \Sp{Eucl. Elem}. book V, def. 4: λόγον ἔχειν πρὸς ἄλληλα\Qm{122}\Qt{122}{“Magnitudes are said to have a ratio to one another if they can, when multiplied, exceed one another.”} μεγέθη λέγεται, ἃ δύναται πολλαπλασιαζόμενα ἀλλήλων ὑπερέχειν; see also, in particular, Elem. book X, prop. 1. Archimedes: de sphaera et cylindro I, postulate 5, and the preface to his work de quadratura parabolae.)

Now the reasoning of those authors (O. Stolz, loc. cit.) is that if we dropped this supposed “axiom,” we would be entitled to admit actually infinitely small quantities, which they call “moments.” But the theorem I stated above, when applied to continuous straight-line segments, immediately implies the \Sp{necessity of Euclid’s assumption}. So the so-called “Archimedean axiom” is \Sp{no axiom at all, but a theorem that follows by logical necessity from the concept of linear magnitude}.

\Head{\SecMark{P91a-h1940}{VII}VII.\Fn{This letter was addressed to Mr. Giulio Vivanti in \Sp{Mantua} in May 1886. Its contents were incorporated in the last section of the paper Über die verschiedenen Ansichten inbezug auf die actualunendlichen Zahlen in Bihang till K. Svenska Vet. Akad. Handlingar, vol. 11, no. 19.}}
If we want to understand fully where the widespread prejudice against the actual infinite, the horror infiniti in mathematics, comes from, we must above all \NFolio{P91a}{115}bring into sharp focus the contrast between the actual and the potential infinite. Whereas the potential infinite means nothing more than an indeterminate, variable quantity that always remains finite and is to take values that either become smaller than any finite bound, however small, or grow larger than any finite bound, however large, the actual infinite refers to a quantum fixed in itself, constant, and greater than every finite magnitude of the same kind. Thus, for example, a variable quantity \(x\) that is to take in succession the different finite whole-number values \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  \nu,\penalty300  \ldots\) presents us with a potential infinite, whereas the set \((\nu)\) of all finite whole numbers \(\nu\), fully determined in concept by a law, gives the simplest example of an actually infinite quantum.

Strangely enough, this essential difference between the concepts of the potential and actual infinite has not prevented the two ideas from being confused on several occasions in the development of modern mathematics, so that an actual infinite is mistakenly assumed where only a potential infinite is present or, conversely, concepts that have meaning only from the standpoint of the actual infinite are taken for a potential infinite.

Both kinds of confusion must be considered errors.

The first occurs, among other places, when, as Poisson did, for example (Traité de Mécanique, 2:e édit. vol. I, p. 14), the so-called differentials are taken to be actually infinitely small quantities, although they admit only the interpretation of variable auxiliary quantities that can be taken as small as we please, as both discoverers of the infinitesimal calculus, Newton and Leibniz, had already stated plainly. Thanks to the development of the so-called method of limits, in which the French mathematicians under the leadership of the great Cauchy played so distinguished a part, this error can probably be considered overcome.

\NFolio{P91a}{116}But the danger of the other error seems to me all the greater today: wanting nothing to do with the actual infinite and denying it even where there is no way to get to the bottom of things without making proper use of it.

First to be mentioned here is the theory of irrational numerical magnitudes, which cannot be put on a firm footing without appealing to the actual infinite in some form. That this can be done in several ways is briefly explained in § 9 of the “\Sp{Grundlagen einer allgemeinen Mannigfaltigkeitslehre}.” I had already used for this purpose (Math. Annalen, \Go{en-f-M05a-123}{vol. 5, p. 123}) certain actually infinite sets of rational numbers that I call \Sp{fundamental sequences}. Mr. E. Heine followed me in this (Borchardt’s Journal, vol. 74, p. 172); he differs from me only in his way of expressing it, and on the substance he agrees with me entirely. Let me mention here Mr. Molk’s peculiar and, in my opinion, backward-looking attempt (Acta math., vol. VI) to drive irrational numbers out of the domain of higher arithmetic altogether; Mr. Kronecker goes further still and will not tolerate these numbers even in the theory of functions, from which he seeks to dislodge them \Sp{by means of highly artificial auxiliary theories}; it remains to be seen what success these efforts will have.

But from another standpoint as well we can show irrefutably that the actual infinite occurs and is indispensable in analysis as well as in number theory and algebra. For there is no doubt that we cannot do without \Sp{variable} quantities in the sense of the potential infinite, and from this we can prove the necessity of the actual infinite as follows. If such a variable quantity is to be of use in a mathematical investigation, then, strictly speaking, the “domain” of its variation must be known in advance through a definition; but this “domain” cannot itself in turn be something variable, since otherwise the investigation would have no firm \NFolio{P91a}{117}footing; so this “domain” is a definite actually infinite set of values.

So every potential infinite presupposes an actual infinite if it is to be used with mathematical rigor.

These “domains of variation” are the real foundations of analysis as well as of arithmetic, which is why they so thoroughly deserve to be made the subject of investigations themselves, as I have done in “set theory” (théorie des ensembles\Qm{123}\Qt{123}{“theory of sets”}).

But once the actual infinite has thus made good its right of citizenship in mathematics in the form of actually infinite \Sp{sets}, we can no longer avoid the demand to develop the \Sp{concept of number} for the actual infinite as well, through appropriate \Sp{natural abstractions}, much as the concepts of finite numbers, the material of arithmetic up to now, were gained by abstraction from finite sets. This line of thought led me to the \Sp{theory of transfinite numbers}, whose beginnings can be found in the “Grundlagen einer allgemeinen Mannigfaltigkeitslehre.”

\Head{\SecMark{P91a-h1951}{VIII}VIII.\Fn{This section VIII gives a brief outline of the foundations of the \Sp{theory of order types}; it was written, for the most part, almost three years ago and was already intended then for another journal. After the first sheet had been set in type, considerations of expediency came into play, to my surprise, and led me to withdraw the paper. Habent sua fata libelli.\Qm{124} \NPar The first eight numbered items of this section VIII appear in this issue; the remaining items, as well as the following sections of this publication, are to appear in one of the next issues of this journal.}}\Qt{124}{“Books have their own fates.”}
1. Let a set \(M\) be given that consists of definite, well-distinguished concrete things or abstract concepts, called elements of the set, and is thought of as a thing in its own right. If we abstract both from the nature of the elements and from the order in which they are given, a definite general concept takes shape in us (universale\Qm{125}\Qt{125}{“a universal”}, \NFolio{P91a}{118}unum versus alia\Qm{126}\Qt{126}{“one in relation to others”}, in the sense of unum aptum inesse multis\Qm{127}\Qt{127}{“one capable of inhering in many”})\Fn{See P. Matth. Liberatore S. J., Inst. philos., 2a ed. novae formae, Prati 1883; vol. 1, Logica pars II, 104. To anyone who wants to get a faithful picture of Thomistic philosophy, whether gladly or grudgingly, I can recommend this inexpensive work (2 vols., 8 francs, 50 centimes) as, in my opinion, the finest introduction to the system. There are also, by the same author, a shorter one-volume handbook: Comp. Logicae et Metaphysicae, 2a ed., Naples 1869 (4 francs, 30 centimes), and other ingenious works, written with the greatest care.}, which I call the cardinality of \(M\) or the \Sp{cardinal number} belonging to the set \(M\). I stipulate that \(\bar{\bar{M}}\) is a symbol for the cardinality of \(M\). The \Sp{two} bars over the \(M\) are meant to show that we have performed a \Sp{twofold} act of abstraction on \(M\), both from the nature of the elements and from their order in relation to one another. In no. 9 we will meet the notation \(\bar{M}\) with \Sp{only} one bar for the universale that comes from \(M\) when we perform only the first kind of abstraction on it. The elements then retain, in the concept too, the order in relation to one another that they are thought of as having in concreto in \(M\); this will give us what I call the \Sp{order type} of \(M\). For now, though, we will stay with \Sp{cardinal numbers}.

2. We call two definite sets \(M\) and \(M_1\) \Sp{equivalent} (in symbols: \(M \sim M_1\)) if they can be put into one-to-one and complete correspondence with each other by a law, element by element. (See Crelle J., \Go{en-f-C84-242}{vol. 84, p. 242}; Math. Ann., \Go{en-f-M15-3}{vol. 15, p. 3}; Acta math., vol. 2, p. 311.)

If \(M \sim M_1\) and \(M_1 \sim M_2\), then \(M \sim M_2\) as well.

\Sp{Examples}. a) The set of \Sp{colors of the rainbow} (red, orange, yellow, green, blue, indigo, violet) and the set of \Sp{notes of the scale} (C, D, E, F, G, A, B) are equivalent sets, and both fall under the general concept \Sp{seven}.

b) The set of \Sp{fingers} on my \Sp{two hands} and the set of \Sp{points} in the so-called \Sp{arithmetical triangle} \(\TenPoints\) (see Pascal, Oeuvres compl. Paris, 1877, Hachette \& Cie., \NFolio{P91a}{119}vol. III, p. 243: Traité du triangle arithmétique) are equivalent; they have the cardinal number \Sp{ten}.

c) The actually infinite set \((\nu)\) of all positive finite whole numbers \(\nu\) is equivalent to the set \((\mu + \nu i)\) of all complex integers of the form \(\mu + \nu i\), where \(\mu\) and \(\nu\) range independently over all positive whole-number values; both sets are equivalent to the set \(\left(\frac{\mu}{\nu}\right)\) of all positive rational numbers \(\frac{\mu}{\nu}\), with \(\mu\) and \(\nu\) taken to be relatively prime to each other. The latter fact seems all the more remarkable since the so-called rational points of a straight line that correspond to the rational numbers are “everywhere dense” in it (see Math. Ann., \Go{en-f-M15-2}{vol. 15, p. 2}), whereas the points of the line corresponding to the whole numbers \(\nu\) follow one another at intervals equal to the chosen unit of length. But the totality of all so-called algebraic numbers also has, as I have proved, \Sp{only} the cardinality of the totality \((\nu)\), which is the \Sp{least} of all cardinalities that occur at all among actually infinite sets. (See Crelle J., \Go{en-f-C77-258}{vol. 77, p. 258}; \Go{en-f-C84-243}{vol. 84, pp. 243}, 250; Math. Ann., \Go{en-f-M15-3}{vol. 15, pp. 3} and 4; \Go{en-f-M20-114}{vol. 20, p. 114}; Acta math., vol. 2, pp. 312, 319.)

d) By contrast, the set of \Sp{all} real numerical magnitudes (that is, rational and irrational, algebraic and transcendental) is \Sp{not} equivalent to the set \((\nu)\), as I first proved in vol. 77 of Crelle’s J., pp. 259 ff., and later proved once more in vol. 15 of Math. Ann., p. 5, and in Acta math., vol. 2, pp. 306 ff. But I have also proved the no less remarkable theorem that so-called \(n\)-dimensional continuous figures, considered as sets of points, are \Sp{equivalent} to the linear continuum and thus have the \Sp{same} cardinality as it, a cardinality different from \(\overline{\overline{(\nu)}}\). (See Crelle J., \Go{en-f-C84-254}{vol. 84, pp. 254} ff.; Acta math., vol. 2, pp. 314 ff.)

3. From nos. 1 and 2 we prove that equivalent sets always have one and the same cardinality or cardinal number \NFolio{P91a}{120}and that, conversely, sets with the same cardinal number are equivalent. In symbols we can state the two parts of this theorem as follows: if \(M \sim M_1\), then \(\bar{\bar{M}} = \bar{\bar{M}}_1\), and conversely.

Knowing just one \Sp{law of correspondence} for two sets \(M\) and \(M_1\) \Sp{is enough} to establish their equivalence; yet there are always many, and in general even countlessly many, laws of correspondence that can put two equivalent sets into one-to-one and complete relation with each other.

4. If some proof has established that two given sets \(M\) and \(N\) are \Sp{not} equivalent, one of the following two cases occurs: \Sp{either} a part \(N'\) can be separated off from \(N\) such that \(M \sim N'\), or a part \(M'\) can be separated off from \(M\) such that \(M' \sim N\). In the \Sp{first} case we say that \(\bar{\bar{M}}\) is smaller than \(\bar{\bar{N}}\); in the \Sp{second} we say that \(\bar{\bar{M}}\) is greater than \(\bar{\bar{N}}\).

We cannot stress enough here that the mutual exclusivity of the two cases, on which the definition of greater and smaller for \Sp{cardinal numbers} rests, depends essentially on the assumption we made that \(M\) and \(N\) do \Sp{not} have the same cardinality. For if the two sets are equivalent, they may very well have parts \(M'\) and \(N'\) for which both \(\bar{\bar{M}} = \overline{\overline{N'}}\) and \(\overline{\overline{M'}} = \bar{\bar{N}}\) hold. We have the theorem: if \(M\) and \(N\) are two sets from which parts \(M'\) and \(N'\) can be separated off such that it can be shown that \(\bar{\bar{M}} = \overline{\overline{N'}}\) and \(\bar{\bar{M}}' = \bar{\bar{N}}\), then \(M\) and \(N\) are equivalent sets.

5. Let the set formed by the union of two sets \(M\) and \(N\) be denoted by \(M + N\). More will be said later about the ordering of the elements of this new set, an ordering that, of course, does not matter here, where we are dealing with cardinal numbers. If we have two other sets \(M'\) and \(N'\) such that \(M \sim M'\) and \(N \sim N'\), we can easily see that \(M + N \sim M' + N'\) as well.

The definition of the \Sp{sum} of two and hence of several \Sp{cardinal numbers} or \Sp{cardinalities} \NFolio{P91a}{121}rests on this theorem: if \(\mathfrak{a} = \bar{\bar{M}}\) and \(\mathfrak{b} = \bar{\bar{N}}\), then by \(\mathfrak{a} + \mathfrak{b}\) we mean the cardinal number belonging to the set \(M + N\), that is, we define
\[\mathfrak{a} + \mathfrak{b} = \overline{\overline{M + N}}.\]

The \Sp{commutative} law (\(\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a}\)) and the \Sp{associative} law (\(\mathfrak{a} + (\mathfrak{b} + \mathfrak{c}) = (\mathfrak{a} + \mathfrak{b}) + \mathfrak{c}\)), as we can easily see, require \Sp{no lengthy proofs here for cardinal numbers}, because by the act of abstraction that gives it to us (see no. 1), the cardinal number is from the outset \Sp{independent} of the ordering of its elements.

6. If \(M\) and \(N\) are two sets, let \(M . N\) stand for any third set formed from \(N\) by putting \Sp{in place of each} individual element of \(N\) a set equivalent to \(M\); the ordering of the elements of this new set will not be specified until no. 11; here it does not matter. It is then very easy to prove that \Sp{all} sets \(M . N\) formed in the way described are equivalent to one another, and on this we base the definition of the product of two cardinal numbers. If \(\mathfrak{a}\) is the cardinality of \(M\) and \(\mathfrak{b}\) that of \(N\), we define
\[\mathfrak{a} . \mathfrak{b} = \overline{\overline{M . N}}.\]
\(\mathfrak{a}\) is called the \Sp{multiplicand} and \(\mathfrak{b}\) the \Sp{multiplier} in this product.

Here too it is easy to prove that the \Sp{commutative} law, \(\mathfrak{a} . \mathfrak{b} = \mathfrak{b} . \mathfrak{a}\), and the \Sp{associative} law, \(\mathfrak{a} . (\mathfrak{b} . \mathfrak{c}) = (\mathfrak{a} . \mathfrak{b}) . \mathfrak{c}\), hold universally for \Sp{cardinalities} or \Sp{cardinal numbers}. Likewise, as we can easily show, the \Sp{distributive} law holds: \(\mathfrak{a} (\mathfrak{b} + \mathfrak{c}) = \mathfrak{a}\mathfrak{b} + \mathfrak{a}\mathfrak{c}\).

7. Everything up to this point applies equally to \Sp{finite} and \Sp{actually infinite} sets and cardinal numbers.

For \Sp{finite} sets we can now \Sp{prove further} that if, of three \Sp{finite} cardinal numbers \(\mathfrak{a}\), \(\mathfrak{b}\), and \(\mathfrak{c}\), the last is the sum of the first two, \(\mathfrak{a} + \mathfrak{b} = \mathfrak{c}\), then \NFolio{P91a}{122}\(\mathfrak{c}\) can never equal either of the summands \(\mathfrak{a}\) and \(\mathfrak{b}\). But if we drop the assumption of \Sp{finiteness} for the three numbers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), the theorem ceases to hold, and here lies the \Sp{deepest} reason for the \Sp{essential difference} between \Sp{finite} and \Sp{actually infinite} numbers and sets, a difference so great that we are entitled to call the infinite numbers a \Sp{wholly new genus of numbers}.

Here, then, is \Sp{the great stumbling block} that philosophers and mathematicians have been unable to clear away since ancient times, and that has led most of them to oppose, steadfastly and stubbornly, with all the tenacity of an age-old principle no less firmly rooted for being false, every attempt to carry the theory of the infinite a step further. \Sp{They deluded themselves with the assumption that it was a contradiction for an infinite set \(M\) to have the same number as a part \(M'\) of \(M\)}. We can prove as follows that this assumption rests on a fallacy. Suppose, for example, that \(M = M' + M''\). Then, by no. 1, the assertion that the set \(M\) has the same cardinal number as the set \(M'\) has the \Sp{same meaning} as the proposition that the sets \(M\) and \(M'\) fall under one and the same general concept, which we get by abstracting from the nature and arrangement of their elements; in other words, that assertion says that \(\bar{\bar{M}} = \overline{\overline{M'}}\). But since when is it a contradiction for a part of a whole, in some respect or other, to fall under one and the same “universale” as the whole? Someone may reply that we may well grant in general that a whole and a part of it can fall under one and the same “universale,” but that here we are dealing with a special kind of general concept, with \Sp{numbers}, and for \Sp{numbers} this does not hold. Then I might ask, for my part, that this last assertion, that numbers are an exception in the respect just indicated, be \NFolio{P91a}{123}proved. It may well be that someone here and there will try to prove it. But they will \Sp{succeed} \Sp{only if} they tacitly add the assumption that we are dealing with finite sets; and that, of course, is precisely the assumption that must be avoided here. But to do what I can to forestall \Sp{useless} efforts that would only go in circles, let me put the matter in a still clearer light and make this observation: the assertion that the set \(M\) has the same cardinal number as its part \(M'\) \Sp{does not mean the same thing} as the statement \Sp{that the concrete sets \(M\) and \(M'\) have one and the same reality}; for even if the corresponding general concepts \(\bar{\bar{M}}\) and \(\overline{\overline{M'}}\) satisfy the condition of equality, \Sp{this in no way contradicts the assumed fact that the set \(M\) includes the reality of \(M'\) as well as that of \(M''\)}. Are \Sp{a set} and \Sp{the cardinal number belonging to it} not altogether different things? Does not \Sp{the former} stand \Sp{before} us as an object, while the latter is an abstract image of it \Sp{in our} minds? The old proposition, repeated so often, “Totum est majus sua parte”\Qm{128}\Qt{128}{“The whole is greater than its part.”} may be granted without proof only for the \Sp{entities} underlying the whole and the part; \Sp{then}, and \Sp{only then}, does it follow immediately from the concepts “totum” and “pars.” Unfortunately, however, this “axiom” has been used countless times\Fn{Below I give a list, vanishingly small in relation to the material available, of authors who seem to have made the mistake described here and must therefore be counted as opponents of actually infinite numbers: \NPar Fullerton, the conception of the infinite, Philadelphia, 1887, chap. 2. \NPar Renouvier, Esq. d'une classif. syst. d. doctr. philos., Paris 1885, vol. 1, p. 100. \NPar Moigno, Imposs. d. nombre act. inf., Paris 1884. Galileo, Gerdil, Torricelli, Guldin, Cavalieri, Newton, and Leibniz are cited here as having given so-called proofs against the possibility of actually infinite numbers. \NPar Cauchy, Sept leçons d. phys. gén. Paris 1868, p. 23. \NPar Salv. Tongiorgi, S. J. Inst. phil. Paris. ed. 10a, vol. 2, Ont. § 350 ff. \NPar Sanseverino, Él. d. l. phil. chrétienne, Avignon 1876, vol. 2e, Ontol. § 252. \NPar Tilm. Pesch, S. J. Inst. phil. nat. Freiburg 1880, § 412. \NPar Card. Th. Maria Zigliara, O. P. Summa phil. Ed. 5a. Vol. 1, Ont. book 2, chap. 3, art. 5, II. \NPar Card. Gerdil, Op. ed. et ined. Rome 1806, vol. 4, p. 261; vol. 5, p. 1. \NPar Leibniz, ed. Erdmann, pp. 138, 244, 236. \NPar Goudin, O. P. Phil. juxta D. Thomae dogm. Paris 1851, vol. 2, p. 189. \NPar Bened. Pererius, S. J., De comm. omn. rer. nat. princ. et affect. Lugduni, 1585, book 10, chap. 9.}, without any \NFolio{P91a}{124}justification and with no attention to the necessary distinction between the “reality” and the “magnitude or number” of a set, in precisely the sense in which it becomes \Sp{false in general} as soon as we are dealing with \Sp{actually infinite} sets, and in which it is true for \Sp{finite} sets only because in that case we can prove it to be true. Let an example make it all clear.

Let \(M\) be the totality \((\nu)\) of all finite numbers \(\nu\), and \(M'\) the totality \((2\nu)\) of all even numbers \(2\nu\). Here it is unconditionally true that, as an entity, \(M\) is \Sp{richer} than \(M'\); besides the even numbers that make up \(M'\), after all, \(M\) also contains all the odd numbers \(M''\). On the other hand, it is just as unconditionally true that, by nos. 2 and 3, the two sets \(M\) and \(M'\) have \Sp{the same} cardinal number. Both are certain, and neither stands in the way of the other, provided we pay attention to the distinction between \Sp{reality} and \Sp{number}. So we must say: \Sp{the set \(M\) has more reality than \(M'\), because it contains \(M'\) and also \(M''\) as parts; but the cardinal numbers belonging to the two sets \(M\) and \(M'\) are equal}. When will all thinkers finally acknowledge these truths, so simple and so plain (certainly not to their detriment)?

8. After the discussion and explanations of the previous item, we will, in the case of theorems such as the following: \NFolio{P91a}{125}\[\mathfrak{a} + \bar{\nu} = \mathfrak{a}; \quad \mathfrak{a} . \bar{\nu} = \mathfrak{a}; \quad \mathfrak{a}^{\bar{\nu}} = \mathfrak{a}\]
(where \(\bar{\nu}\) stands for any \Sp{finite} cardinal number and \(\mathfrak{a}\) for any \Sp{transfinite cardinal number}), we will, I say, no longer be able to take exception to such theorems if the only objection we can find against them is that they do not agree with the traditional theorems for \Sp{merely finite} numbers. For, as I have already said, our \Sp{transfinite} numbers are a \Sp{new genus of numbers} whose nature we must investigate, not fashion as we please according to the recipe of prejudices. Those theorems, along with all the others I cannot cite in this brief outline, owe their \Sp{firm standing to the logical force of proofs that start from the definitions given above—not arbitrary or contrived definitions, but ones that spring from the source of natural abstraction—and reach their goal with the help of syllogisms}. In particular, it makes sense to develop further the methods introduced in Crelle J., \Go{en-f-C84-253}{vol. 84, p. 253}, Acta math., \Go{en-f-A04-381}{vol. 4, p. 381}, \Go{en-f-A07-105}{vol. 7, p. 105}, Math. Ann., \Go{en-f-M23-453}{vol. 23, p. 453}.

\UnitStart{P91b}{1}{1887b. Theory of the Transfinite, VIII}{1}
\Source{Zeitschrift für Philosophie und philosophische Kritik 91 (1887), pp. 252–270}
\NFolio{P91b}{252}\ChapTitle{Communications on the Theory of the Transfinite.}
\Center{By}
\Center{Georg Cantor.}
\Center{(Continued.\Fn{Cf. the first issue of this 91st volume, p. 81. The remaining parts of this paper are planned for the next volumes of this journal. I call attention to the following misprints in the \Sp{first} part. On p. 97, line 16 from the bottom, read \Sp{von} instead of \Sp{der}. On p. 120, line 10 from the top, put the number 4 at the beginning, since the fourth numbered item of Section VIII begins here. On p. 121, line 7 from the top, delete the word \Sp{bei}.})}
I will begin by publishing several discussions that follow directly from the text of the first article and may help to make it understood. They had to be left out at the time for lack of space, with the intention of publishing them later. In each case I will first indicate exactly where the addition belongs.

On p. 85, line 8 from the bottom.

Nicomachus seems to come closer to meeting the need, emphasized here, to bring out the organic, inwardly unified character of number, when he says (Arith. intr. I, 7, 1): Ἀριθμός ἐστι πλῆθος ὡρισμένον\Qm{129}\Qt{129}{“Number is a determinate multitude, or a system of units, or an outpouring of quantity made up of units.”} ἢ μονάδων σύστημα ἢ ποσότητος \Sp{χύμα} (from χέω, to pour) ἐκ μονάδων συγκείμενον. And Boethius, inst. arithm. I, 3, says: numerus est unitatum collectio\Qm{130}\Qt{130}{“Number is a collection of units, or a heap of quantity poured out from units.”}, vel quantitatis acervus ex unitatibus profusus. In 1666, when Leibniz was still closer in his development to the philosophy of earlier times, he expressed himself about the concept of number as follows in the Prooemium\Qm{131}\Qt{131}{“the preface”} to his Dissertatio de arte combinatoria: “Omnis \Sp{relatio} aut est \Sp{unio} aut \Sp{convenientia}. In unione autem res, inter quas haec relatio est, dicuntur \Sp{partes}, sumtae cum unione, \Sp{totum}. Hoc contingit quoties plura simul tanquam \Sp{unum} supponimus. \Sp{Unum} autem esse intelligitur quicquid \Sp{uno actu intellectus}, s. simul, cogitamus, v. g. quemadmodum numerum aliquem quantumlibet magnum, saepe caeca quadam cogitatione simul apprehendimus, cyphras nempe in charta \NFolio{P91b}{253}legendo, cui explicate intuendo ne Methusalae quidem aetas suffectura sit. Abstractum autem ab uno est unitas, \Sp{ipsumque totum abstractum ex unitatibus, seu totalitas dicitur numerus}.\Qm{132}\Qt{132}{“Every relation is either a union or an agreement. In a union, the things between which this relation holds are called parts; taken together with their union, they are called a whole. This happens whenever we take several things together as one. Now whatever we think in one act of the intellect, that is, all at once, is understood to be one. Thus, for example, we often grasp a number, however large, all at once by a sort of blind thought, namely by reading the digits on paper, though not even the lifetime of Methuselah would suffice to contemplate it in detail. What is abstracted from the one is unity, and the whole itself abstracted from units, or totality, is called number.”}” \Sp{Only three} years later, in a letter to Thomasius (Edit. Erdmann p. 53), we find the \Sp{dubious} declaration by the same author: “numerum definio unum, et unum, et unum etc., seu unitates.”\Qm{133}\Qt{133}{“I define number as one, and one, and one, etc., or units.”} But adding ones can never serve to define a number, because the main thing we need to state here, namely \Sp{how many times} the ones are to be added, cannot be stated without the very number to be defined. This proves that number, arrived at in a single act of abstraction, can only be explained as an organic unity of ones. It follows, further, how fundamentally wrong it is to try to make the concept of number depend on the concept of time or on the so-called intuition of time. This has often been done in modern philosophy since Kant carried it forward; Sir William Rowan Hamilton, for example, described arithmetic as “The science of pure time” and many others do the same. They could present \Sp{any other science with exactly the same right}, geometry for example, as “the sc. of pure time,” because in forming geometrical or other \Sp{concepts} we are subjectively no less dependent on “time,” as the form in which life in this world exists, than we are in acquiring the concepts of arithmetic.

On p. 99, line 13 from the bottom.

I came away from this review with the impression that the critic, who understood my ideas very well in several respects, was forced by the terrorism of the leaders of the school to take a much sharper stand against me than seems consistent with his own convictions. This comes out most strikingly on p. 389, where the editors (Theod. Allihn and Otto Flügel) suddenly seize the reins of his free, unprejudiced reflection to lead the poor thing back into the dark, underground prison of Herbartian dogmatics, where no rescuing ray of light penetrates. What the editors say in this note \NFolio{P91b}{254}below the text cannot go without two replies. \Sp{First}, they seem not to have read my work, for they take no account of the fact that in the “Grundlagen” I distinguish most strictly between the potential infinite, which I there called the improper infinite, and the actual infinite, which I there called the proper infinite. Herbart and his followers acknowledge only the \Sp{former}, give it alone the name of the infinite, and know nothing of the transfinite. Formally there would be no objection to that, non cuivis homini contingit adire Corinthum\Qm{134}\Qt{134}{“Not every man gets to go to Corinth.”}, and in their usage it would indeed be a contradictio in terminis to ascribe to the infinite the predicate of being determinate. How, though, can the charge against \Sp{me} be formally justified, the charge that \Sp{I} am supposed to have wanted to unite the predicates of determinateness and indeterminateness so as to make an “indeterminate determinate” out of them, when on the contrary I have separated the potential infinite from the transfinite so strictly that in my work they appear everywhere as toto genere\Qm{135}\Qt{135}{“in their very kind”} different? The \Sp{other} reply concerns substance and is directed more at the master than at his unfortunate pupils. According to Herbart IV, 88 ff., the concept of the infinite is supposed to rest “\Sp{on a movable boundary}, which at any moment can, or rather must, be pushed farther.” “To disregard this \Sp{movability} of the boundary means to abolish the concept of the infinite, to think not of anything infinite, but of something finite. But one disregards this \Sp{movability of the boundary}, or the constant possibility of going farther, as soon as one posits the infinite as finished or as really existing; one is then simply positing not an infinite but a finite set. What is at issue here is not at all the subjective inability ever to finish the business of counting or positing, but the concept of the infinite itself, whose essential, indispensable characteristic mark is precisely that \Sp{movable boundary, beyond which there is always something still to be found}. As for counting, what has just been said \NFolio{P91b}{255}can also be put like this: for any finite set of things, however large it may be, the possibility of objective counting presents itself at once [if the set contains, say, a thousand million objects, I would venture to doubt whether it will be \Sp{possible} for the gentlemen editors to carry out the objective count \Sp{at once}; author’s note]. With an \Sp{infinite} set [so there is some acknowledgment of the infinite set after all!], on the other hand, the possibility of counting is ruled out altogether [which no one doubts in the sense intended here], just because the \Sp{truly infinite can be conceived only as something indeterminate and unfinished}. [So the ‘truly infinite’ is supposed to be worse than the finite!?] And so on.” Have the gentlemen quite forgotten that, apart from the journeys people take in their imagination or in dreams, that, I say, to walk or wander safely, \Sp{firm ground} and \Sp{a level road} are absolutely necessary, a road that breaks off nowhere but must be and remain passable wherever the journey leads? Can it be that the Herbartian gentlemen alone took no impression from the warning that Heinrich Hoffmann brought home so clearly to all of us in his “Struwelpeter” (Frankfurt am Main, published by Loening) with “Hans guck in die Luft” (Johnny Head-in-Air)? The long journey Herbart prescribes for his “\Sp{movable boundary}” is \Sp{admittedly not} confined to a finite road; so its \Sp{road} must be an \Sp{infinite one}, and, since it is \Sp{not itself anything that moves} but is fixed everywhere, it must be an \Sp{actually infinite road}. Thus \Sp{every potential infinite} (the moving boundary) requires a \Sp{Transfinitum} (the safe road to walk on) \Sp{and cannot be thought without the latter} (compare Sections V and VII of this paper). Our work, however, has secured for us the broad highway of the transfinite; we have laid it on firm foundations and paved it with care. So we open it to traffic, and willingly offer it for use, as an iron foundation, to all friends of the potential \NFolio{P91b}{256}infinite, and in particular to Herbart’s travel-hungry “boundary”; gladly and calmly we leave the restless wanderer to the monotony of its thoroughly unenviable fate. Let it just keep on walking; from now on the ground will never again give way under its feet. Good luck on the journey!

On p. 100, note below the text.

Let me take this opportunity to point out some further oversights found in these last two authors as well as in many others. Tongiorgi says in ontol. § 349, prop. 9: “Danturne in eadem linea puncta, quae ab X actu infinite distent, an non? \Sp{Si non dantur haec puncta, linea est finita}.”\Qm{136}\Qt{136}{“Are there points on the same line that are actually infinitely distant from X, or not? If there are no such points, the line is finite.”} Pesch likewise maintains, § 425, arg. 3, \(1^{\text{o}}\): “\Sp{Linea autem cujus omnia puncta inter se distantiam habent finitam, ipsa finita est}.”\Qm{137}\Qt{137}{“But a line all of whose points are at a finite distance from one another is itself finite.”} While the premise assumes \Sp{finiteness} in a \Sp{distributive} sense, \Sp{secundum partes\Qm{138}\Qt{138}{“with respect to the parts”}}, the conclusion infers, without any warrant, \Sp{finite}ness in the collective sense, \Sp{quoad totum\Qm{139}\Qt{139}{“with respect to the whole”}}; according to St. Thomas Aquinas, Opusc. de fallaciis, ch. XI, this reveals itself as a \Sp{fallacia secundum quid et simpliciter\Qm{140}\Qt{140}{“the fallacy of confusing what holds in a qualified respect with what holds without qualification”}}.

Consider further the following argument in Tongiorgi § 350, \(2^{\text{o}}\) (Pesch, § 412, \(3^{\text{o}}\), \(4^{\text{o}}\)): “Supponatur ex unitatum accumulatione multitudo infinita. Haec erit numerus infinitus, aequabitque \Sp{numerum qui ipsum immediate praecedit}, unitate adjecta. Iam \Sp{numerus praecedens} eratne infinitus, an vero non erat? Infinitum illum dicere non potes; nam crescere adhuc poterat, ac reipsa crevit additione unitatis. Erat ergo finitus, et unitate addita, factus est infinitus. Nimirum ex duobus finitis infinitum emersit; id quod absurdum est.”\Qm{141}\Qt{141}{“Suppose an infinite multitude arises from the accumulation of units. This will be an infinite number, and it will equal the number immediately preceding it with one unit added. Now was the preceding number infinite, or was it not? You cannot call it infinite, for it could still increase and in fact did increase by the addition of a unit. It was therefore finite and, with a unit added, became infinite. An infinite has plainly emerged from two finites, which is absurd.”} It is falsely assumed here that an actually infinite number must necessarily (because we are used to this with finite numbers) have a whole number immediately preceding it, from which it would arise by the addition of a one. This assumption is not met, for example, either by the least cardinal number \(\bar{\omega}\) or by the least ordinal number \(\omega\); before the first come the finite \NFolio{P91b}{257}cardinal numbers, of which none is greatest, and before the second the finite ordinal numbers, which likewise have no maximum. It would therefore be absurd to speak of a cardinal number immediately preceding the cardinal number \(\bar{\omega}\) or an ordinal number immediately below the ordinal number \(\omega\). But no true conclusion can be expected from false premises. It is further assumed, however, that an infinite cannot be increased, which is not true in any case in which we have a Transfinitum. The entire argument must therefore be rejected once and for all.

In his work “das Unendliche metaph. und mathem. betrachtet, Mainz 1878” p. 18, Mr. Gutberlet seeks to refute the same argument by giving up, much as Leibniz had already done, the \Sp{infinite} “\Sp{number},” while trying to save the infinite “set.” But in my opinion no greater favor can be done for the opponents of the transfinite than by taking this turn; for infinite number and set are inseparably bound to each other. Give up the one, and you no longer have any right to the other. Nor can I agree with Gutberlet when, misled by ambiguous statements in Leibniz and Newton and invoking more recent “mathematical authorities,” such as Lübsen, Klügel, and R. Hoppe, he tries, by contriving inadmissible divisions, to get support for the actual infinite from “differentials” (which are to be understood only as quantities \Sp{becoming} arbitrarily small and all of which have \Sp{zero} as their common limit; see Sections VI and VII of this paper). On this point the Rev. Fr. T. Pesch (Inst. phil. nat. §§ 421, 422) refutes him with the most apposite arguments.

All the more praise is due to Professor Gutberlet for pointing out, forcefully and successfully (part 1, section 1, §§ 3, 5, and 6 of his work), how the potential infinite depends on an underlying actual infinite; he rightly stresses that a parte rei\Qm{142}\Qt{142}{“on the side of reality”} there is, strictly speaking, no potential infinite at all. This, too, has been acknowledged by Stöckl, who declares the potential infinite to be an ens rationis\Qm{143}\Qt{143}{“a being of reason”}.

\NFolio{P91b}{258}On the other hand, I find Gutberlet stating in several places (e.g. p. 45 of his work) the altogether untenable thesis that “the concept of a magnitude conceived as infinite excludes every possibility of increase.” This can be granted only for the absolutely infinite; the transfinite, though conceived as determinate and greater than anything finite, shares with the finite the capacity for unlimited increase.

The work of the Rev. Fr. Tilm. Pesch, distinguished by its learning and acumen, prompts me to make one more remark about the section it devotes to the infinite.

In § 403 the author bases his inquiry on \Sp{two} different definitions of the infinite, which he uses promiscue\Qm{144}\Qt{144}{“indiscriminately”} in his proofs without having shown that they refer to convertible concepts. That is certainly inadmissible on formal grounds alone; in this case, however, even the attempt to prove a correlation between the two concepts would have led to the conviction that we are dealing with two things different toto genere. The \Sp{first} definition, “infinitum illud dicitur, cujus aliquid semper est extra”\Qm{145}\Qt{145}{“That is called infinite of which something always lies outside.”} (Aristotle phys. bk. 3, ch. 6, 207a 1), really fits only the ἄπειρον\Qm{146}\Qt{146}{“the boundless or indefinite”} or potential infinite; the second definition, “infinitum id est, quo non sit majus nec esse possit”\Qm{147}\Qt{147}{“The infinite is that than which there is, and can be, nothing greater.”} (which, incidentally, does \Sp{not} occur in the passage Pesch cites, Aristotle bk. 1 de coelo ch. 5), corresponds, on the other hand, only to the absolutely infinite. The Transfinitum, then, has been left entirely out of account in this work.

On p. 101, first note below the text.

This passage refers to Aristotle Φγ 8 · \(208^{\text{a}}\) 6, where an ἄπειρον ὡς ἀφωρισμένον\Qm{148}\Qt{148}{“an infinite as something determinate”} is set against the ἄπειρον δυνάμει\Qm{149}\Qt{149}{“an infinite in potentiality”} and, as I shall prove in extenso on another occasion, is attacked on wholly inadequate grounds. See also St. Thomas in phys. III, lectio 13. The Stagirite’s reasons prove nothing other than that the arguments the ancient natural philosophers brought forward for the \Sp{necessary} existence of an ἄπειρον ἀφωρισμένον\Qm{150}\Qt{150}{“a determinate infinite”} are not compelling; \Sp{but he does} \NFolio{P91b}{259}\Sp{not prove the impossibility} of an existing ἄπειρον ἀφωρισμένον. In other words, \Sp{he does not prove} that the latter concept, if conceived as a Transfinitum, is contradictory, and it would have been hard, or, more correctly, impossible for him to do so.

On p. 108, second note below the text.

Because this passage of Augustine is so important for my standpoint, I want to reproduce it here word for word, and I will reserve a detailed discussion of it for a later occasion. The chapter reads: “Illud autem aliud quod dicunt, nec Dei scientia quae infinita sunt posse conprehendi: restat eis, ut dicere audeant atque huic se voragini profundae inpietatis inmergant, quod non omnes numeros Deus noverit. Eos quippe infinitos esse, certissimum est; quoniam in quocumque numero finem faciendum putaveris, idem ipse, non dico uno addito augeri, sed quamlibet sit magnus et quamlibet ingentem multitudinem continens, in ipsa ratione atque scientia numerorum non solum duplicari, verum etiam multiplicari potest. \Sp{Ita vero suis quisque numerus proprietatibus terminatur, ut nullus eorum par esse cuicumque alteri possit}. \Sp{Ergo et dispares inter se atque diversi sunt, et singuli quique finiti sunt, et omnes infiniti sunt}. Itane numeros propter infinitatem nescit omnes Deus, et usque ad quandam summam numerorum scientia Dei pervenit, ceteros ignorat? \Sp{Quis hoc etiam dementissimus dixerit}? Nec audebunt isti contemnere numeros et eos dicere ad Dei scientiam non pertinere, apud quos Plato Deum magna auctoritate commendat numeris mundum fabricantem. Et apud nos Deo dictum \Sp{legitur}: \Sp{Omnia in mensura et numero et pondere disposuisti} (Sap. 11, 21); de quo et propheta dicit: \Sp{Qui profert numerose saeculum} (Esai. 40, 26) et Salvator in evangelio: Capilli, inquit, \Sp{vestri omnes numerati sunt} (Mt. 10, 30). Absit itaque ut dubitemus, quod ei notus sit omnis numerus, \Sp{cujus intelligentiae} [absolutae], \NFolio{P91b}{260}sicut in psalmo canitur, \Sp{non est numerus} (Ps. 147, 5). Infinitas itaque numeri, quamvis infinitorum numerorum nullus sit numerus [finitus], non est tamen inconprehensibilis ei, cujus intelligentiae [absolutae] non est numerus. Quapropter si, quidquid scientia conprehenditur, scientis conprehensione finitur: profecto et \Sp{omnis infinitas} quodam ineffabili modo Deo [de] finita [ἀφωρισμένον] est, quia scientiae ipsius inconprehensibilis non est. Quare si infinitas numerorum scientiae Dei, qua conprehenditur, esse non potest in [de] finita: qui tandem nos sumus homunculi, qui ejus scientiae limites figere praesumamus, dicentes quod, nisi eisdem circuitibus temporum eadem temporalia repetantur, non potest Deus cuncta quae facit vel praescire ut faciat, vel scire cum fecerit? cujus sapientia \Sp{simpliciter multiplex} et \Sp{uniformiter multiformis} tam inconprehensibili conprehensione omnia inconprehensibilia conprehendit, ut, \Sp{quaecumque nova et dissimilia consequentia praecedentibus si semper facere vellet, inordinata et inprovisa habere non posset, nec ea provideret ex proximo tempore, sed aeterna praescientia contineret}.”\Qm{151}\Qt{151}{“As for that other thing they say, that not even God’s knowledge can comprehend what is infinite, it remains for them to dare to say, and to plunge themselves into this deep abyss of impiety, that God does not know all numbers. For it is quite certain that they are infinitely many: whatever number you think should be the last, that very number, I do not say can be increased by adding one, but, however large it may be and however vast a multitude it may contain, can not only be doubled but even be multiplied in the very theory and science of numbers. Yet each number is so bounded by properties of its own that none of them can be equal to any other. Thus they are unequal to and different from one another, and each singly is finite, while all together are infinite. Is it then because of their infinitude that God does not know all numbers, and does God’s knowledge reach only as far as a certain sum of numbers, leaving the rest unknown to him? Who, even the most insane, would say this? Nor will these people dare to despise numbers and say that they do not belong to God’s knowledge, for among them Plato, with great authority, presents a God who fashions the world by numbers. And in our writings we read these words addressed to God: You have arranged all things in measure and number and weight (Wis. 11, 21); of him the prophet also says: He who brings forth the world by number (Isa. 40, 26); and the Savior says in the Gospel: The hairs of your head are all numbered (Mt. 10, 30). Far be it from us, then, to doubt that every number is known to him whose [absolute] understanding, as the psalm sings, has no number (Ps. 147, 5). The infinitude of number, then, though there is no [finite] number of the infinitely many numbers, is still not incomprehensible to him whose [absolute] understanding has no number. Therefore, if whatever is comprehended by knowledge is bounded by the comprehension of the knower, then surely all infinitude is in some ineffable way [de]limited [determinate] for God, since it is not incomprehensible to his knowledge. So if the infinitude of numbers cannot be in[de]finite to the knowledge by which God comprehends it, who, after all, are we petty human beings to presume to set limits to his knowledge by saying that, unless the same temporal things recur in the same circuits of time, God cannot either know beforehand all that he does, so as to do it, or know it once he has done it? His wisdom, simply manifold and uniformly multiform, comprehends all incomprehensible things with so incomprehensible a comprehension that, if he wished always to make new things in succession, unlike the things that preceded them, he could not have them unordered and unforeseen, nor would he foresee them from a point close in time, but would hold them in eternal foreknowledge.”} At a few points I have taken the liberty of making insertions, indicated by brackets, to bring out more clearly the sense that, in my opinion, the words in question have in those places in St. Augustine. The \Sp{Transfinitum} cannot be called for more vigorously than St. Augustine calls for it here, nor can it be grounded and defended more perfectly. For surely no one will doubt that the infinite set \((\nu)\) of all finite whole numbers \(\nu\) is not a case of the absolutely infinite (\(\text{II}^{\text{b}}\)).

When St. Augustine asserts the total, intuitive perception of the set \((\nu)\), “quodam ineffabili modo,”\Qm{152}\Qt{152}{“in some ineffable way”} a parte Dei\Qm{153}\Qt{153}{“on God’s part”}, he at the same time acknowledges this set \Sp{formaliter\Qm{154}\Qt{154}{“formally”}} as an actually infinite whole, as a \Sp{Transfinitum}, and we are compelled to follow him in this. At this point, however, someone may object that even if we are \NFolio{P91b}{261}obliged to regard the set \((\nu)\) as a categorematic infinite, on the other hand we are not entitled to consider the ordinal number \(\omega\) corresponding to this set, or the cardinal number \(\bar{\omega}\) that belongs to it. And we are said not to be entitled to do this because \Sp{we}, with the limitations of our nature, cannot actually think uno intuitu\Qm{155}\Qt{155}{“in a single intuition”} all the infinitely many individual numbers \(\nu\) belonging to the set \((\nu)\). But I would like to see the person who, for the \Sp{finite} number “a thousand million,” say, or even for much smaller numbers, can represent to themselves all the units in it uno intuitu, distinctly and precisely. Such a person is certainly \Sp{not} alive among us today. And yet we have the right to regard finite numbers, however large they may be, as objects of \Sp{discursive}, \Sp{human} knowledge, and to investigate scientifically what they are like; \Sp{we have the same right where transfinite numbers are concerned}. There is therefore only one answer to that objection: the condition that you yourselves are unable to satisfy and fulfill even for \Sp{small}, \Sp{finite} numbers is the very condition you demand that we meet for \Sp{infinite} numbers! Have human beings ever made a more unfair demand of other human beings? Given the way we are constituted, we rarely have a concept of which we could say that it was a “conceptus rei proprius ex propriis,”\Qm{156}\Qt{156}{“a concept proper to a thing, drawn from its proper attributes”} by which we grasp and know a thing adequately, without the help of a negation, a symbol, or an example, as it is in and of itself. Rather, in coming to know things we mostly have to rely on a “conceptus proprius ex communibus,”\Qm{157}\Qt{157}{“a proper concept drawn from common attributes”} which enables us, from general predicates and with the help of comparisons, exclusions, symbols, or examples, to determine a thing in such a way that it is well distinguished from every other thing. Compare, for example, the method by which I defined \Sp{irrational} numerical magnitudes in the “Grundlagen” (1883) and earlier still in “Mathem. Annalen, vol. V” (1872). I now go \Sp{so far} as \Sp{to assert \NFolio{P91b}{262}without qualification} that this second way of determining and delimiting things is \Sp{incomparably simpler}, \Sp{more convenient}, and \Sp{easier} for the \Sp{smaller transfinite numbers} (e.g. for \(\omega\) or \(\omega + 1\) or \(\omega^{\nu}\), with a small finite whole number \(\nu\)) than for very large \Sp{finite} numbers, for which, all the same, we have nothing to rely on but the same resource suited to our imperfect nature.

In contrast to Augustine, we find in Origen a decided stand against the actual infinite, and he goes so far that one might almost think he did not wish even the infinity of God to be affirmed. For he says that we must not, out of a false euphemism (εὐφημίας χάριν\Qm{158}\Qt{158}{“for the sake of speaking auspiciously”}), deny the limitation (circumscriptio = περιγραφὴ\Qm{159}\Qt{159}{“circumscription = delimitation”}) of divine power. Let me recall that πέρας\Qm{160}\Qt{160}{“goal, limit, or completion”} in Greek means goal, limit, and completion all at once: so it is really the concept of the indeterminate, the imperfect, that is associated with the ἄπειρον\Qm{161}\Qt{161}{“the boundless or indefinite”}. In Latin too, in Cicero and Quintilian, infinitum\Qm{162}\Qt{162}{“infinite; in the usage discussed here, indeterminate”} occurs in the sense of “indeterminate” (e.g. infinitior distributio partium\Qm{163}\Qt{163}{“an overly indefinite division of the parts”}, a logical error in speech; infinitas quaestiones\Qm{164}\Qt{164}{“indefinite questions”}, imprecisely specified questions, etc.). Like πέρας, finis\Qm{165}\Qt{165}{“end or completion”} also denotes completion, as in the familiar title of Cicero’s work de finibus bonorum\Qm{166}\Qt{166}{“on the ends of good things”}, in Tacitus’s finis aequi juris\Qm{167}\Qt{167}{“the completion of equitable law”}, etc.

In Origen’s de principiis (περὶ ἀρχῶν)\Qm{168}\Qt{168}{“On First Principles”}, ed. Redepenning (p. 10 in the fragments preserved in Greek, p. 214 in Rufinus’s translation), we read, word for word: “--- intueamur creaturae initium, quodcunque illud initium creantis Dei mens potuerit intueri. In illo ergo initio putandum est tantum numerum rationabilium creaturarum, vel intellectualium, vel quoquomodo appellandae sunt, quas mentes superius diximus, fecisse Deum quantum sufficere posse prospexit. Certum est quippe quod praefinito aliquo apud se numero eas fecit: \Sp{non enim, ut quidam volunt, finem putandum est non habere creaturas; quia ubi finis non est, nec conprehensio ulla nec circumscriptio esse potest}. [It is \Sp{highly probable} that \Sp{that} discussion \NFolio{P91b}{263}in Augustine was written in \Sp{quite conscious} opposition to this passage in Origen.] \Sp{Quod si fuerit, utique nec contineri vel dispensari a Deo, quae facta sunt, poterunt}. Naturaliter nempe quidquid infinitum [Origen always has only the ἄπειρον in mind and says that if divine power were ἄπειρος, God could not know himself] fuerit, et incomprehensibile erit. Porro autem, sicut scriptura dicit: ‘In numero et mensura universa’ (Sap. 11, 21) condidit Deus, et idcirco numerus quidem recte adaptabitur rationabilibus creaturis, vel mentibus, ut tantae sint, quantae a providentia Dei dispensari, regi et contineri possint. Mensura vero materiae corporali consequenter aptabitur: quam utique tantam a Deo esse creatam credendum est, quantum sibi sciret ad ornatum mundi posset sufficere (Gr. τοσαύτην ὕλην ὅσην ἠδύνατο κατακοσμῆσαι).”\Qm{169}\Qt{169}{“Let us consider the beginning of creation, whatever beginning of God’s creating our mind may be able to contemplate. We must suppose, then, that at that beginning God made as many rational or intellectual creatures, or whatever they should be called, which we have called minds above, as he foresaw could suffice. For it is certain that he made them in some number predetermined in his own mind: for we must not think, as some would have it, that creatures have no limit, because where there is no limit there can be no comprehension or circumscription. [It is highly probable that that discussion in Augustine was written in quite conscious opposition to this passage in Origen.] If this were so, of course the things that have been made could not be either held together or administered by God. For by its very nature whatever is infinite [Origen always has only the indefinite in mind and says that if divine power were indefinite, God could not know himself] will also be incomprehensible. Furthermore, as Scripture says, God made ‘all things in number and measure’ (Wis. 11, 21), and for that reason number will properly be applied to rational creatures, or minds, so that there are as many of them as can be administered, ruled, and held together by God’s providence. Measure, on the other hand, will accordingly be applied to corporeal matter: we must of course believe that God created as much of it as he knew could suffice for him to furnish the world (Gr. as much matter as he could set in order).”} I have reproduced this \Sp{profound} reflection of Origen in full because I see in it the \Sp{origin} of what I must acknowledge to be the \Sp{most significant} and \Sp{most substantial} arguments that have been brought to bear against the Transfinitum. They are often repeated; I will give them here in the most accomplished form they have been given. In St. Thomas’s Summa theol. I, q. 7, a. 4 we read: “1) Multitudinem actu infinitam dari, impossibile est, quia omnem multitudinem oportet esse in \Sp{aliqua specie} multitudinis. \Sp{Species autem multitudinis sunt secundum species numerorum}. \Sp{Nulla autem species numeri est infinita}; quia quilibet numerus est multitudo mensurata per unum. Unde impossibile est esse multitudinem infinitam actu; sive per se, sive per accidens. 2) Item omnis multitudo in rerum natura existens est creata; et omne creatum \Sp{sub aliqua certa intentione} creantis comprehenditur, \Sp{non enim in vanum agens aliquod operatur}. Unde necesse est quod sub certo numero omnia creata comprehendantur. Impossibile est ergo esse multitudinem infinitam in actu, etiam per accidens.”\Qm{170}\Qt{170}{“1) It is impossible for there to be an actually infinite multitude, because every multitude must belong to some species of multitude. Now the species of multitude follow the species of numbers. But no species of number is infinite, because every number is a multitude measured by one. Hence it is impossible for there to be an actually infinite multitude, whether essentially or accidentally. 2) Again, every multitude existing in nature is created, and everything created is comprehended under some definite intention of its creator, for no agent acts in vain. Hence all created things must be comprehended under a definite number. It is therefore impossible for there to be an actually infinite multitude, even accidentally.”}

\NFolio{P91b}{264}These are the two weightiest reasons that have been put forward against the Transfinitum in the course of time; all the other arguments one finds stated can be countered \Sp{negatively} with relative ease, by pointing out that they rest on an error in reasoning. \Sp{These two reasons}, on the other hand, are \Sp{very well} founded and could be resolved and put to rest \Sp{only positively}, \Sp{by proving and showing that transfinite numbers and order types exist in the realm of the possible just as finite numbers do, and that in the transfinite there is even a much greater wealth of forms and of} “\Sp{species numerorum}”\Qm{171}\Qt{171}{“species of numbers”} \Sp{present and, as it were, stored up than in the comparatively small field of the unrestricted finite}. \Sp{Thus the transfinite species stood just as much at the disposal of the Creator’s intentions and his absolutely immeasurable strength of will as did the finite numbers}. One would like to believe that St. Thomas sensed this connection, or even knew and saw through it, and that this is just why he disdained to reproduce the other, \Sp{featherlight} arguments against actually infinite magnitudes and numbers, which are found, among other places, in the writings of his teacher Albertus Magnus. He held fast, \Sp{with every right}, to those \Sp{two weighty} and \Sp{substantial} reasons, which could be resolved \Sp{only positively}; but he was quite happy to give up the others in his famous exclamation against the Murmurantes\Qm{172}\Qt{172}{“the murmurers”}: “\Sp{Praeterea adhuc non est demonstratum, quod Deus non possit facere ut sint infinita actu}.”\Qm{173}\Qt{173}{“Furthermore, it has not yet been demonstrated that God cannot make an actual infinity of things exist.”} (Opusc. de aeternitate mundi.)

On p. 109, line 11 from the top.

In the four years since the “Grundlagen” appeared, I have found time to look a little more closely into the literature of ancient and scholastic philosophy, so I now also know that the actual infinite in natura creata\Qm{174}\Qt{174}{“in created nature”} has had its defenders \NFolio{P91b}{265}in Christian speculation in every age. It was through Bayle’s Diktionnaire that about three years ago I became aware, among others, of the distinguished Franciscan friar the Rev. Fr. Emanuel Maignan of Toulouse (Cursus philosophicus, Lugduni, 1673), who assigns the categorematic infinite a very wide sphere. In this he is joined by his pupil, the Franciscan Rev. Fr. Joh. Saguens (see his work De perfectionibus divinis, Coloniae 1718). By far the greater part of the Nominalists (following Avicenna) are said to have maintained the “infinite number.” The same is said of the \Sp{Scotists}. In his inst. phil. nat. § 409, the Rev. Fr. T. Pesch also lists the following authors among the defenders of the possibility of infinite numbers: Gabriel Vásquez (Comm. in Summ. p. 1, d. 26, c. 1), Hurtado (Phys. d. 13, § 16), Arriaga (Phys. d. 13, n. 32), and Oviedo (Phys. controv. 14, punct. 4, n. 6; punct. 5). An intermediate standpoint can be found in the Conimbricenses\Qm{175}\Qt{175}{“the Coimbra commentators”} (Phys. bk. 3, ch. 8, q. 2) and in \Sp{Amicus} (Phys. tr. 18, q. 6, dub. 2).

On p. 120, line 3 from the top.

By no. 1, the cardinal number \(\bar{\bar{M}}\) of a set \(M\) remains unchanged if other things are substituted for the elements \(m,\penalty300  m',\penalty300  m'',\penalty300  \ldots\) of \(M\). Now if \(M \sim M_1\), there is a law of correspondence that assigns to the elements \(m,\penalty300  m',\penalty300  m'',\penalty300  \ldots\) of \(M\) the corresponding elements \(m_1,\penalty300  m_1',\penalty300  m_1'',\penalty300  \ldots\) of \(M_1\). We can think of the elements \(m_1,\penalty300  m_1',\penalty300  m_1'',\penalty300  \ldots\) as substituted all at once for the elements \(m,\penalty300  m',\penalty300  m'',\penalty300  \ldots\) in \(M\); the set \(M\) thus becomes \(M_1\), and since the cardinal number does not change in this transition, we have \(\bar{\bar{M}}_1 = \bar{\bar{M}}\).

The converse of this theorem follows from the observation that there is a one-to-one and complete correspondence between the elements of a set \(M\) and the ones of its cardinal number \(\bar{\bar{M}}\), so that we can say \(M \sim \bar{\bar{M}}\). If, then, we have two sets \(M\) and \(M_1\) with \NFolio{P91b}{266}the \Sp{same} cardinal number, the latter is equivalent both to the set \(M\) and to the set \(M_1\); consequently, \(M\) and \(M_1\) are also equivalent, for we have the theorem: if two sets are equivalent to a third, they are also equivalent to each other.

On p. 122, line 1 from the top.

The proof of this theorem must be carried out with the greatest care; for precisely because of its fundamental simplicity and because it is taken to be self-evident, there is a particular danger here of smuggling something in.

Here is what it says: if \(M\) is a \Sp{finite} set and \(M'\) is a part of \(M\), then \(M\) and \(M'\) are \Sp{not} equivalent.

By a \Sp{finite} set we mean a set \(M\) that arises from \Sp{one} original element by the successive addition of new elements, in such a way that we can also work \Sp{backward} from \(M\) and recover the original element by removing the elements \Sp{successively} and \Sp{in reverse order}.

I begin with the following quite obvious \Sp{lemma}: if any two sets \(M\) and \(N\) are equivalent, they can be put (in general, in many ways) into one-to-one and complete correspondence so that in \Sp{this} correspondence an arbitrarily specified element \(m\) of \(M\) corresponds to an equally arbitrarily chosen element \(n\) of \(N\).

And now, to prove the theorem at issue, we begin a \Sp{procedure of complete induction}.

Suppose a set \(M\) is equivalent to none of its parts; I want to show that the set \(M + l\) that arises from \(M\) by adding \Sp{one} new element \(l\) then has \Sp{the same property} of being equivalent to none of \Sp{its} parts. Let \(N\) be any part of \(M + l\); there are two possibilities. 1) The element \(l\) belongs to \(N\), so that \(N = N' + l\). Then \(N'\) is clearly also a part of \(M\). Now if \(N \sim M + l\), the \Sp{lemma} above would allow us to set up a one-to-one and complete correspondence between the sets \(N\) and \(M + l\) \NFolio{P91b}{267}in which the element \(l\) of \(N\) corresponds to the element \(l\) of \(M + l\); this correspondence would also set up a correspondence between \(N'\) and \(M\), and \(M\) would be equivalent to its part \(N'\), contrary to our hypothesis. 2) The element \(l\) does not belong to \(N\); then \(N\) is a part not only of \(M + l\) but also of \(M\). If in this case \(N \sim M + l\), take \Sp{any} one-to-one and complete correspondence between the two sets \(M + l\) and \(N\), and let the element \(l\) of \(M + l\) correspond in it to the element \(n\) of \(N\). If \(N = N' + n\), this correspondence would also set up a one-to-one and complete correspondence between \(N'\) and \(M\), which, since here too \(N'\) is a part of \(M\), conflicts with our hypothesis that \(M\) is equivalent to none of its parts.

The theorem at issue is immediately clear in the case of a set with two elements. By what we have just proved, its truth carries over to \Sp{every finite} set.

We must regard it as an \Sp{absolutely essential} characteristic mark of \Sp{finite} sets that such a set is equivalent to \Sp{none of its parts}. For an actually infinite set \Sp{always} has the property that in more than one way we can specify a part of it that is equivalent to it.

On p. 125, line 20 from the top.

In nos. 1--8 of this section the foundations of the general theory of cardinal numbers, finite as well as transfinite, have been laid as briefly as possible. To round it out, I want to add a few things about the \Sp{finite} cardinal numbers. By a \Sp{finite} cardinal number I mean one that corresponds to a \Sp{finite} set in the way explained in nos. 1--3. What is to be understood here by a \Sp{finite set} can be found in the note to no. 7, p. 266. With this in mind, I first emphasize that each finite cardinal number (like each transfinite one) has for itself a \Sp{wholly independent} ideal existence \NFolio{P91b}{268}and position in relation to all the other cardinal numbers. To form the general concept “five,” we need \Sp{only} a set (e.g. the full complement of fingers on my right hand) to which this cardinal number belongs; the act of abstracting from the nature of these well-distinguished things and from the order in which they are presented to me produces, or rather awakens, the concept “five” in my mind. Thus “five” is in and of itself independent of “four” or “three” and of any other number. Every number is in its essence a \Sp{simple} concept in which a multiplicity of ones is gathered into an organic unity \Sp{in a specific way}, so that the various ones, as well as the numbers that arise from gathering some of them together, are \Sp{virtual} parts. The fact that, by the definition of the sum given in no. 5, we have the equation
\[\bar{5} = \bar{2} + \bar{3},\]
\Sp{must not mislead us into supposing} that the concepts \(\bar{2}\) and \(\bar{3}\) are \Sp{really} contained as parts in the concept \(\bar{5}\); if that were the case, \(\bar{5}\) could never also be \(= \bar{1} + \bar{4}\). But we can call \(\bar{1}\), \(\bar{2}\), \(\bar{3}\), and \(\bar{4}\) \Sp{virtual parts} of \(\bar{5}\), if we mean nothing more by this than that in every \Sp{concrete} set \(M\) of cardinal number \(\bar{5}\) there are subsets \(M'\) to which the cardinal numbers \(\bar{1}\), \(\bar{2}\), \(\bar{3}\), or \(\bar{4}\) correspond. The equation thus signifies a definite \Sp{ideal relation} among the three independently existing cardinal numbers \(\bar{2}\), \(\bar{3}\), and \(\bar{5}\), and the correlate of this ideal relation is the \Sp{fact} that every \Sp{concrete} set of cardinal number \(\bar{5}\) can \Sp{really} be made up of two subsets to which the cardinal numbers \(\bar{2}\) and \(\bar{3}\) correspond.

\Sp{All the equations and inequalities that hold between cardinal numbers and are built on the definitions in nos.} 1--6 \Sp{are to be understood in the same way; they express fixed ideal relations and laws among concepts of number, which have their correlate and, in} \NFolio{P91b}{269}\Sp{a certain sense, namely for our human way of knowing, their foundation in definite relations between concrete sets}.

Among the relations governed by laws that, in a chain interwoven in the most varied ways, bind the realm of finite cardinal numbers into an ideal, organic whole, the first that deserves to be singled out is the one by which, according to the definition given in no. 4 (see also the note on p. 266 to no. 7), of \Sp{any two distinct} cardinal numbers \(\mathfrak{a}\) and \(\mathfrak{b}\) we must call one the smaller and the other the greater. If we have a third, \(\mathfrak{c}\), it is easy to prove that if \(\mathfrak{a} < \mathfrak{b}\) and \(\mathfrak{b} < \mathfrak{c}\), then we always also have \(\mathfrak{a} < \mathfrak{c}\).

Thus if the smaller numbers are assigned a lower rank than the greater ones, the \Sp{totality of all finite cardinal numbers} forms, \Sp{in this order of precedence}, what I call a \Sp{simply ordered set}. But there is more; \Sp{in this order of precedence} it presents itself to us as a \Sp{well-ordered set} (see Grundlagen e. allg. Mannigfaltigkeitslehre, p. 4). For here we have an \Sp{element lowest in rank}, the least cardinal number \(\bar{1}\), and for each finite cardinal number \(\bar{\nu}\) we have a finite cardinal number \(\bar{\nu} + \bar{1}\) that comes next \Sp{in rank}, that is, here, in size. In this way we get the \Sp{totality of all finite cardinal numbers} in the so-called \Sp{natural endless sequence}
\[\bar{1}, \bar{2}, \bar{3}, \ldots, \bar{\nu}, \ldots,\]
in which it is a \Sp{well-ordered set of order type} \(\omega\).

That this sequence has no end proves that the totality of all finite \Sp{numbers}, considered as \Sp{a thing in its own right}, is an \Sp{actually infinite set}, a \Sp{Transfinitum}. \Sp{For all that matters in asserting that a set is actually infinite is that all its elements be determinate and that their number be greater \NFolio{P91b}{270}than any finite number; it is not required that the set be bounded in any way by a last term that belongs to it}. \Sp{A set is already perfectly delimited if everything that belongs to it is determinate in itself and well distinguished from everything that does not belong to it}. This agrees completely with what St. Augustine says in the chapter of his major work de Civitate Dei, bk. XII, ch. 19, printed on p. 259: “Ita vero suis quisque numerus proprietatibus terminatur, ut nullus eorum par esse cuicumque alteri possit. Ergo et dispares inter se atque diversi sunt, et \Sp{singuli quique finiti sunt, et omnes infiniti sunt}.”\Qm{176}\Qt{176}{“Yet each number is so bounded by properties of its own that none of them can be equal to any other. Thus they are unequal to and different from one another, and each singly is finite, while all together are infinite.”}

Though the arrangement \(\bar{1},\penalty300  \bar{2},\penalty300  \bar{3},\penalty300  \ldots,\penalty300  \bar{\nu},\penalty300  \ldots\) of the finite cardinal numbers presents itself, as it were, \Sp{of its own accord}, and though this is why it is generally called the “natural sequence of the whole numbers,” we must not overlook that this representation of the set \((\bar{\nu})\) by a law, given what we stressed above about the \Sp{ideal independence of each number from all the others, and because of the variety of relations among the numbers, is only one of countlessly many possible ways of gathering together and arranging all finite cardinal numbers by a law}; so in a certain sense we must no doubt call it arbitrary that precisely this order of precedence among finite cardinal numbers, \Sp{based on the relation of magnitude}, is called their “natural sequence.” Later we will see that even the totality of \Sp{all cardinal numbers or cardinalities} (the finite and the suprafinite ones), if we think of them as ordered by size, forms a \Sp{well-ordered} set.

\UnitStart{P92}{1}{1888. Theory of the Transfinite, End}{1}
\Source{Zeitschrift für Philosophie und philosophische Kritik 92 (1888), pp. 240–265}
\NFolio{P92}{240}\ChapTitle{Communications on the Theory of the Transfinite.}
\Center{By}
\Center{Georg Cantor.}
\Center{(Continuation of Section VIII and Conclusion of the Paper.\Fn{Cf. \Go{en-f-P91a-81}{vol. 91, pp. 81} and 252.})}
To carry the \Sp{theory of cardinal numbers}, for which the most fundamental definitions were given in the first eight numbered items of this Section VIII, safely over into the domain of the \Sp{transfinite} and develop it rigorously there, we have to bring in, as I indicated in Section I, the transfinite \Sp{ordinal numbers}, which are themselves only special forms of \Sp{order types} or \Sp{ideal numbers} (ἀριθμοὶ νοητοὶ or εἰδητικοὶ\Qm{177}\Qt{177}{“intelligible numbers or numbers of forms”}). For the transfinite \Sp{ordinal numbers} are nothing other than the types of those infinite simply ordered sets that I have called well-ordered sets. (See Grundlagen e. allg. Mannigfaltigkeitsl. p. 4.) In the following numbered items of this Section VIII, then, I first develop the principles of the general theory of order types; the outlines of the special theory of ordinal numbers, together with its application to the theory of cardinal numbers, are then to follow in a later paper.

\ShortRule
9. Let us imagine, as in no. 1 of this section, a definite set \(M\) consisting of given, well-distinguished elements \(E,\penalty300  E',\penalty300  E'',\penalty300  \ldots\), which may be concrete things or abstract concepts (the latter, like the former, thought of as objects standing before us); let them be \Sp{ordered} by \(n\)\Fn{\(n\) here means a finite cardinal number, including \(n = 1\).} mutually independent relations, which I will call \Sp{directions} (taking this word not merely in its geometrical sense but in a more general one). Let these \(n\) directions be distinguished as the \(1\)st, \(2\)nd, \(\ldots\), \(\nu\)th, \(\ldots\) \(n\)th \NFolio{P92}{241}direction. We call such a set \(M\) an \(n\)-\Sp{fold ordered set}.

To understand this concept exactly, let us single out the following properties and stipulations.

If \(E\) and \(E'\) are \Sp{any two} elements of \(M\), there is between them \Sp{in each of the} \(n\) \Sp{directions} a definite relation of \Sp{lower}, \Sp{equal}, or \Sp{higher rank} (of πρότερον καὶ ὕστερον κατὰ τάξιν\Qm{178}\Qt{178}{“prior and posterior in order”}). If we use the customary signs \(<, =, >\) for less than, equal to, and greater than to indicate these three \Sp{rank relations}, then, if \(\nu\) denotes one of the numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots n\), in the \(\nu\)th direction \(E\) will be either \(<\), or \(=\), or \(>\) compared with \(E'\). In \Sp{different} directions the rank relation of \(E\) to \(E'\) may be the same or may differ.

If \(E\), \(E'\), and \(E''\) are \Sp{any} three elements of \(M\) and in the \(\nu\)th direction we have the relations
\[E \leqq E' \text{ and } E' \leqq E'',\]
then \Sp{in the same} \(\nu\)th direction we always also have
\[E \leqq E'',\]
where the sign \(=\) applies \Sp{if and only if} it applies in \Sp{both} preceding relations.

These are the hypotheses under which I call a given set \(M\) an \(n\)-\Sp{fold ordered set with respect to those} \(n\) \Sp{directions of ordering, the latter taken in a definite sequence as the} \(1\)st, \(2\)nd, \(\ldots\) \(n\)th \Sp{direction}.

To illustrate, I give a few examples of multiply ordered sets in which the order of precedence of the elements in several directions is given by \Sp{nature} or \Sp{art}.

\Sp{First Example}. Let \(m\) definite points be situated in \Sp{space} in any way. If we refer them in the usual way to a three-axis orthogonal coordinate system, take the \(x\)-axis as the first, the \(y\)-axis as the second, and the \(z\)-axis as the third direction of ordering, and accordingly let the rank relation between any two points \(E\) and \(E'\) in the \(1\)st, \(2\)nd, and \(3\)rd directions be determined by \NFolio{P92}{242}how their respective coordinates \(x\) and \(x'\), \(y\) and \(y'\), and \(z\) and \(z'\) compare in magnitude, we have conceived our system of \(m\) points as a \Sp{threefold ordered set}. From this point of view the distances and other geometrical relations of the \(m\) points do not matter at all; all that matters here is the order of precedence of the \(m\) points among themselves in the three directions of ordering.

\Sp{Second Example}. In the same way, using a two-axis orthogonal coordinate system, we can conceive \(m\) points in a \Sp{plane} as a \Sp{twofold ordered set}, again leaving the distances and other geometrical relations of the \(m\) points out of account.

\Sp{Third Example}. Take a \Sp{piece of music}, whether a simple melody or a complicated musical work of art, say a symphony or an oratorio. It is made up of a definite number \(m\) of distinct tones, ordered in four mutually independent directions.

As the \Sp{first} direction let us take the \Sp{succession} of the tones in \Sp{time}; in this respect the two tones \(E\) and \(E'\) are given equal rank if they occur simultaneously or, as one says, belong to a chord; otherwise \(E\) has a lower or higher rank than \(E'\) according as \(E\) begins earlier or later than \(E'\).

Let the \Sp{second} direction be determined by the \Sp{duration} of each individual tone in time, so that in this respect two tones \(E\) and \(E'\) are given equal rank if they have the same duration, whereas the rank of \(E\) is here lower or higher than that of \(E'\), according as the duration of \(E\) is shorter or longer than that of \(E'\).

Let the \Sp{third} direction be given by the \Sp{pitch} of the tones, so that here \(E\) and \(E'\) are given equal rank if they have the same pitch, whereas \(E\) is given a lower or higher rank than \(E'\) according as \(E\) is lower or higher in pitch than \(E'\).

Finally, let the \Sp{fourth} direction of ordering be determined in an analogous sense by the \Sp{intensity} of the tones. Viewed like this, \NFolio{P92}{243}every piece of music is thus a \Sp{fourfold ordered set}.

\Sp{Fourth Example}. Consider a painting and pick out \(m\) definite points in it, say enough points, chosen in such a way that from the distance at which the picture is viewed they give the impression of the continuous whole. If we refer the picture to a horizontal and a vertical direction as a two-axis coordinate system, we can conceive of it as a \Sp{fourfold ordered set} from the following points of view.

Let the \(x\)-coordinates determine the \Sp{first} direction of ordering and the \(y\)-coordinates the \Sp{second}. Let the \Sp{third} direction be given by the \Sp{color} of the points, so that two points \(E\) and \(E'\) have equal rank in this direction if they are of the same color, whereas \(E\) takes a lower or higher rank than \(E'\) according as the color of \(E\) corresponds to a shorter or a longer wavelength than that of \(E'\). Finally, let the \Sp{intensity of color} of the \(m\) points determine the \Sp{fourth} direction of ordering.

In these four examples we have considered \Sp{finite} multiply ordered sets, that is, sets made up of a finite number of elements. But our concept applies also to sets with an \Sp{infinite number} of elements; in that case, however, we are always dealing only with the \Sp{actual infinite}, since the only sets that interest us are those that are determinate in themselves and whose elements must therefore all be thought of as finished and existing together. The potential infinite does not come into play here, because by its very concept it can be applied only to indeterminate or variable things.

Thus, for example, we can consider \Sp{all} the points of space for which, in a three-axis orthogonal coordinate system, all three coordinates stand in a rational ratio to the unit of length; if, as in the first example, we use the magnitude of their coordinates to determine \NFolio{P92}{244}their order of precedence, they form a definite \Sp{threefold ordered, actually infinite point set}.

After these illustrations I go straight on to explain what I call the \Sp{order type} or \Sp{ideal number} of an ordered set.

\Sp{Let} \(M\) \Sp{be any definite} \(n\)-\Sp{fold ordered set consisting of a finite or actually infinite number of elements} \(E,\penalty300  E',\penalty300  E'',\penalty300  \ldots\). \Sp{If we abstract from the nature of its elements while retaining their order of precedence in the} \(n\) \Sp{different directions, an intellectual image is produced in us, a general concept (universale\Qm{179}\Qt{179}{“a universal”}) that I call the} \(n\)-\Sp{fold order type belonging to the set} \(M\) \Sp{or the ideal number corresponding to the set} \(M\), \Sp{and that I denote by} \(\bar{M}\).

Thus a \Sp{definite} order type corresponds to each system of points in space (in the sense of Example 1), to each system of points in the plane (in the sense of Example 2), and to each point set on the straight line: a threefold type to the first, a twofold type to the second, and a simple type to the third, while definite fourfold order types belong to a piece of music (as in our Example 3) and to a painting (as understood in our Example 4). Since, then, it is not inconceivable that by chance one and the same order type might underlie a piece of music and a painting, we can see how in some circumstances the most heterogeneous things can be joined by the \Sp{common bond of ideal numbers}.

10. Let us take a closer look at the order type \(\bar{M}\) arrived at from an ordered set \(M\) by the act of abstraction just described.

To the individual elements \(E,\penalty300  E',\penalty300  E'',\penalty300  \ldots\) of the set \(M\) there correspond in its order type \(\bar{M}\) nothing but \Sp{ones} \(e = 1\), \(e' = 1\), \(e'' = 1, \ldots\), which as such are indeed all equal, but by their position within the order type \(\bar{M}\) are \NFolio{P92}{245}distinguished from one another; the same order of precedence holds among them as among the elements of the set \(M\).

We should therefore think of an \(n\)-fold order type as the \Sp{ideal paradigm} of an \(n\)-fold ordered set, as, in a way, an \(n\)-\Sp{dimensional real whole number}, that is, a conceptual gathering into an organic unity of \Sp{ones} \(e = 1\), \(e' = 1\), \(e'' = 1, \ldots\) ordered by \(n\) different and mutually independent relations, which are again to be called directions. Take \Sp{any} two of these ones \(e\) and \(e'\); then in the \(\nu\)th direction (for \(\nu = 1, 2, \ldots n\)) either \(e\) is equal in rank to \(e'\), or the rank of \(e\) is lower, or it is higher, than that of \(e'\). The rank relation of the same two ones \(e\) and \(e'\) in the \(\nu\)th direction and in another, the \(\mu\)th, may agree or differ. If \(e\), \(e'\), \(e''\) are \Sp{any} three of those ones and in the \(\nu\)th direction we have
\[e \leqq e' \text{ and } e' \leqq e'',\]
then in that same \(\nu\)th direction we have
\[e \leqq e'',\]
where the sign \(=\) applies if and only if the sign \(=\) applies in \Sp{both} preceding relations.\Fn{Let me recall that (see no. 9) the signs \(<\), \(=\), and \(>\) are used here to indicate \Sp{rank relations}.}

I call an order type a \Sp{pure order type} if \Sp{any two} of its ones \(e\) and \(e'\) have \Sp{different ranks} \Sp{in at least one} of the \(n\) directions.

Otherwise I call it a \Sp{mixed order type}; in this case the ones come together in definite groups, so that the ones belonging to one and the same group have equal rank \Sp{in all} \(n\) \Sp{directions} and therefore merge into a \Sp{definite cardinal number}, whereas ones belonging to different groups differ in rank in at least one of the \(n\) directions.

\NFolio{P92}{246}\Sp{Every mixed order type thus arises from a definite pure order type by substituting certain cardinal numbers for the ones in the latter}.

The question now arises: \Sp{when} do two distinct \(n\)-fold ordered sets \(M\) and \(N\) \Sp{have one and the same order type}, and \Sp{when do they not}? To answer it, we use the relational concept of \Sp{similarity of ordered sets}.

\Sp{Two} \(n\)-\Sp{fold ordered sets} \(M\) \Sp{and} \(N\) \Sp{are called similar if they can be put into one-to-one and complete correspondence, element by element, in such a way that, if} \(E\) \Sp{and} \(E'\) \Sp{are any two elements of} \(M\) \Sp{and} \(F\) \Sp{and} \(F'\) \Sp{are the two corresponding elements of} \(N\), \Sp{then for} \(\nu = 1, 2, \ldots n\) \Sp{the rank relation of} \(E\) \Sp{to} \(E'\) \Sp{in the} \(\nu\)th \Sp{direction within the set} \(M\) \Sp{is exactly the same as the rank relation of} \(F\) \Sp{to} \(F'\) \Sp{in the} \(\nu\)th \Sp{direction within the set} \(N\). \Sp{We will call such a correspondence between two similar sets a mapping of one onto the other}.

Let the similarity of two sets \(M\) and \(N\) be expressed by the following formula:
\[M \simeq N.\]

We can now answer the question we raised by the following theorem:

\Sp{Two} \(n\)-\Sp{fold ordered sets} \(M\) \Sp{and} \(N\) \Sp{have one and the same order type if and only if they are similar; in symbols: if} \(M \simeq N\), \Sp{then} \(\bar{M} = \bar{N}\), \Sp{and conversely: if} \(\bar{M} = \bar{N}\), \Sp{then} \(M \simeq N\).

Both parts of this two-way theorem follow easily by going back to the concepts of order type and similarity of ordered sets, much as we proved in no. 3 of this \NFolio{P92}{247}Section VIII the theorem that two sets have the same cardinal number if and only if they are equivalent.

\Sp{The order type of a given} \(n\)-\Sp{fold ordered set} \(M\) \Sp{is therefore the general concept under which the set} \(M\) \Sp{and all sets similar to it fall, but under which no other things fall, so that its extension is exactly determined by} \(M\) \Sp{and the sets similar to} \(M\).

The similarity of two sets \(M\) and \(N\), as we see at once (see no. 2), also implies their equivalence, whereas conversely equivalent sets need not be similar.

We can therefore say:

\Sp{If two ordered sets} \(M\) \Sp{and} \(N\) \Sp{have one and the same order type, then one and the same cardinal number always belongs to them as well; in symbols: if} \(\bar{M} = \bar{N}\), \Sp{then we also have} \(\bar{\bar{M}} = \bar{\bar{N}}\).

The cardinal number of an ordered set \(M\) is therefore always also the cardinal number of its order type \(\bar{M}\), and arises from the latter by abstraction from the particular order of precedence of its ones. If \(\alpha\) is a sign for the order type \(\bar{M}\), let \(\bar{\alpha}\) be a sign for the cardinal number \(\bar{\bar{M}}\). It is in this sense that in nos. 1--8 of this section we used the signs \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  \nu,\penalty300  \ldots\) for the finite \Sp{ordinal numbers}, but the signs \(\bar{1},\penalty300  \bar{2},\penalty300  \bar{3},\penalty300  \ldots,\penalty300  \bar{\nu},\penalty300  \ldots\) for the finite \Sp{cardinal numbers}.

According as the cardinal number of a set is finite or transfinite, we call the set itself and its order type finite or transfinite.

When two \Sp{transfinite} \(n\)-fold ordered sets are similar, it may happen that there is not just one mapping of one onto the other, but several, or even infinitely many, mappings of the same two similar sets onto each other. In these cases every set of the corresponding order type can be mapped onto itself in more than one way, \NFolio{P92}{248}and likewise we can say of the order type in question that it is similar to itself in more than one way. With \Sp{finite} \(n\)-fold ordered sets of \Sp{pure} order type, there is always only \Sp{a single mapping} for any two similar sets. But this property is not confined to finite sets; there are also classes of transfinite ordered sets that admit \Sp{only one} mapping between two similar sets, and these include, for example, all the \Sp{simply ordered} sets that I have called \Sp{well-ordered sets}\Fn{See Grundlagen e. allg. Mannigfaltigkeitslehre, p. 4.}.

11. An \(n\)-fold type \(\alpha\), as we saw in no. 10, is made up of certain ones \(e,\penalty300  e',\penalty300  e'',\penalty300  \ldots\), which have a definite rank relation to one another in \(n\) directions. If we look at only a certain part of these ones, rather than all of them, that part in the given order of precedence determines a type \(\gamma\) of its own, which we can look on as a part of \(\alpha\) (though of course only in the virtual sense). So every type \(\alpha\) contains other types \(\gamma,\penalty300  \gamma',\penalty300  \gamma'',\penalty300  \ldots\) as virtual \Sp{parts}, some of which, as it were, lie apart from one another, while others run into one another. The variety of relations between whole and parts in types is so great that it seems advisable to confine ourselves for now to the simplest relations; these are connected with the operations of \Sp{adding} and \Sp{multiplying} two \(n\)-fold types \(\alpha\) and \(\beta\), and I will now explain these in the detail they require.

a) \Sp{Definition of} \(\alpha + \beta\). We imagine two sets \(M\) and \(N\) to which the types \(\bar{M} = \alpha\), \(\bar{N} = \beta\) belong, and put them together into a new ordered set, which we denote by \(M + N\), with the following stipulations about the order of precedence of the elements. Within \(M + N\), let the elements of \(M\) retain \Sp{among themselves} the same order of precedence in all \(n\) directions that they had in \(M\); likewise let \NFolio{P92}{249}the elements of \(N\) retain \Sp{among themselves} within \(M + N\) the same order of precedence in all \(n\) directions that belonged to them in \(N\); finally, within \(M + N\) let all the elements of \(N\) rank higher in each of the \(n\) directions than all the elements of \(M\).

All sets \(M + N\) that satisfy these requirements are plainly similar to one another as \(n\)-fold ordered sets, and determine the type that we will take as the sum \(\alpha + \beta\). We therefore have the following defining equation:
\[\alpha + \beta = \overline{M + N},\]
and here \(\alpha\) is called the \Sp{augend} and \(\beta\) the \Sp{addend}.

From this it is easy to prove the \Sp{associative} law:
\[\alpha + (\beta + \gamma) = (\alpha + \beta) + \gamma.\]

The commutative law, on the other hand, does not hold in general here; apart from exceptions, \(\alpha + \beta\) and \(\beta + \alpha\) are different types.

Note also that the cardinal number of \(\alpha + \beta\) is equal to the sum of the cardinal numbers of \(\alpha\) and \(\beta\) (see no. 5); in symbols:
\[\overline{\alpha + \beta} = \bar{\alpha} + \bar{\beta}.\]

b) \Sp{Definition of} \(\alpha \cdot \beta\). Start with a set \(N\) of type \(\beta\), so that \(\bar{N} = \beta\), and denote the elements making up \(N\) by \(F_1,\penalty300  F_2,\penalty300  \ldots,\penalty300  F_\lambda,\penalty300  \ldots\).

Further, let \(M_1,\penalty300  M_2,\penalty300  \ldots,\penalty300  M_\lambda,\penalty300  \ldots\) all be sets of type \(\alpha\), so that
\[\bar{M}_1 = \bar{M}_2 = \ldots = \bar{M}_\lambda = \ldots = \alpha.\]

We imagine these mutually similar sets mapped onto one another. Let their elements be as follows:
\[\begin{aligned} & E_{1,1}, E_{1,2}, \ldots, E_{1,\mu}, \ldots \text{ the elements of } M_1 \\ & E_{2,1}, E_{2,2}, \ldots, E_{2,\mu}, \ldots \text{ the elements of } M_2 \\ & \ldots \\ & E_{\lambda,1}, E_{\lambda,2}, \ldots, E_{\lambda,\mu}, \ldots \text{ the elements of } M_\lambda, \ldots;\end{aligned}\]
specifically, let
\[E_{1,\mu}, E_{2,\mu}, \ldots, E_{\lambda,\mu}, \ldots\]
be corresponding elements of \(M_1,\penalty300  M_2,\penalty300  \ldots,\penalty300  M_\lambda,\penalty300  \ldots\) under the mappings we have chosen.

\NFolio{P92}{250}Now let a new set, which I denote by \(M \cdot N\), be formed from \(N\) by substituting for the \Sp{elements} \(F_1,\penalty300  F_2,\penalty300  \ldots,\penalty300  F_\lambda,\penalty300  \ldots\) the respective \Sp{sets} \(M_1,\penalty300  M_2,\penalty300  \ldots,\penalty300  M_\lambda,\penalty300  \ldots\), with the order of precedence subject to the following stipulations. Within \(M \cdot N\) let all elements \(E_{\lambda,\mu},\penalty300  E_{\lambda,\mu'}\) of \Sp{one and the same} set \(M_\lambda\) retain \Sp{among themselves, in all} \(n\) \Sp{directions}, the same rank relation as they had in \(M_\lambda\). But for two elements \(E_{\varkappa,\mu}\) and \(E_{\lambda,\mu'}\) that belong to two different sets \(M_\varkappa\) and \(M_\lambda\), a distinction must be made: 1) If \(F_\varkappa\) and \(F_\lambda\) have different ranks within \(N\) in the \(\nu\)th direction, let the rank relation of \(E_{\varkappa,\mu}\) to \(E_{\lambda,\mu'}\) within \(M \cdot N\) in the \(\nu\)th direction be the same as that of \(F_\varkappa\) to \(F_\lambda\) within \(N\) in the \(\nu\)th direction. 2) If \(F_\varkappa\) and \(F_\lambda\) have equal rank within \(N\) in the \(\nu\)th direction, let the rank relation of \(E_{\varkappa,\mu}\) to \(E_{\lambda,\mu'}\) within \(M \cdot N\) in the \(\nu\)th direction be the same as that of \(E_{\varkappa,\mu}\) to \(E_{\varkappa,\mu'}\) within \(M_\varkappa\) or, what amounts to the same thing by the mapping of \(M_\varkappa\) onto \(M_\lambda\), the same as that of \(E_{\lambda,\mu}\) to \(E_{\lambda,\mu'}\) within \(M_\lambda\) in the \(\nu\)th direction.

It is easy to see that all \(n\)-fold ordered sets \(M \cdot N\) formed by this rule are similar to one another, and this holds in particular if we assume other mappings of the sets \(M_1,\penalty300  M_2,\penalty300  \ldots,\penalty300  M_\lambda,\penalty300  \ldots\) instead of the ones we started with, when several are possible.

The set \(M \cdot N\) thus gives us a definite type, and this is what we will call the product of the \Sp{multiplicand} \(\alpha\) by the \Sp{multiplier} \(\beta\). We therefore have the following definition:
\[\alpha \cdot \beta = \overline{M \cdot N}.\]

Here too we can prove the \Sp{associative} law:
\[\alpha \cdot (\beta \cdot \gamma) = (\alpha \cdot \beta) \cdot \gamma,\]
while \(\alpha \cdot \beta\) is in general different from \(\beta \cdot \alpha\).

We also have the \Sp{distributive} law: \NFolio{P92}{251}\[\alpha \cdot (\beta + \gamma) = \alpha \cdot \beta + \alpha \cdot \gamma,\]
with \(\alpha\) as \Sp{multiplicand}.

Further, looking back at no. 6, we see that the cardinal number of the product of two types is equal to the product of the cardinal numbers of its two factors; in symbols:
\[\overline{\alpha \cdot \beta} = \bar{\alpha} \cdot \bar{\beta}.\]
If a type \(\pi\) can be represented as a product of two types \(\alpha\) and \(\beta\) only when the \Sp{multiplier} \(\beta\) is equal to the type \(\pi\) itself or to the one in the \(n\)-fold system of ordering, we call \(\pi\) a \Sp{prime type}.

12. Certain other types are closely connected with a given \(n\)-fold type \(\alpha\); I call them the \Sp{types conjugate to} \(\alpha\).

We can alter the order of precedence peculiar to the type \(\alpha\) so that all the rank relations of the ones \(e,\penalty300  e',\penalty300  e'',\penalty300  \ldots\) in the \(\mu\)th and \(\nu\)th directions are interchanged, while those in all the other directions are kept.

In the transformed type, then, two ones \(e\) and \(e'\) have in the \(\mu\)th and \(\nu\)th directions the same rank relations as they have in \(\alpha\) in the \(\nu\)th and \(\mu\)th directions, respectively, while in the other \(n - 2\) directions the order of precedence of the ones does not change. We call this transformation the \Sp{interchange transformation for the} \(\mu\)th \Sp{and} \(\nu\)th \Sp{directions}.

There are \(n \frac{(n - 1)}{2}\) such interchange transformations; applying them repeatedly yields, counting the type \(\alpha\) itself, a total of \(\Pi n = 1. 2. 3 \ldots n\) conjugate types that are in general distinct.

But we can also produce from \(\alpha\) a type that is in general new by \Sp{reversing} all rank relations in the \(\nu\)th direction while preserving those in the other directions. Here any two ones \(e\) and \(e'\) in the transformed type have in the \(\nu\)th direction the opposite rank relation to the one they have in that same \NFolio{P92}{252}\(\nu\)th direction in \(\alpha\); if the ones \(e\) and \(e'\) have equal rank in \(\alpha\) in the \(\nu\)th direction, it of course remains equal under the transformation; in all the other directions the rank relations of \(e\) and \(e'\) are the same in both types. We call this transformation the \Sp{reversal transformation for the} \(\nu\)th \Sp{direction}. There are \(n\) such reversal transformations; applying them successively gives, counting \(\alpha\) itself, a total of \(2^n\) distinct conjugate types.

If we combine the interchange transformations and the reversal transformations in all possible ways, we get, including \(\alpha\), a total of \(2^n \cdot \Pi n\) conjugate types that are in general distinct. In special cases they reduce to a smaller number; in some circumstances they are even all the same.

13. Let us first restrict our further considerations to \Sp{finite} \(n\)-fold types, that is, those whose cardinal number \(m\) is \Sp{finite}.

Here the \Sp{pure} simple types \((n = 1)\) coincide with the \Sp{finite} ordinal numbers \(1,\penalty300  2,\penalty300  3,\penalty300  4,\penalty300  \ldots\), because \Sp{finite simply} ordered sets of \Sp{pure} type are always well-ordered sets as well (on this concept see Grundl. e. allg. Mannigfaltigkeit. p. 4), whose types I call \Sp{ordinal numbers} in general. To each finite cardinal number \(m\) there corresponds only a single \Sp{pure} simple type, that is, \Sp{only one} ordinal number; this is directly connected with the theorem proved in no. 7, according to which a \Sp{finite set} is never equivalent to one of its parts.

By contrast, the number of \Sp{all} simple types \((n = 1)\), that is, of both pure and mixed types, of a given cardinal number \(m\) is, as we can easily see, \(2^{m-1}\).

Let us now look more closely at the \Sp{twofold} types \((n = 2)\) of finite cardinal number \(m\).

Such a type \(\alpha\) consists (see no. 10) of \(m\) \Sp{ones} that have a definite order of precedence in two mutually independent directions.

\NFolio{P92}{253}Let there be altogether \(s\) distinct rank levels among these \(m\) ones in the \Sp{first} direction, and let \(t\) be the number of distinct rank levels in the \Sp{second} direction.

Let us distinguish the various rank levels of the first direction as the \(1\)st, \(2\)nd, \(\ldots\) \(s\)th rank levels, in such a way that the \(1\)st rank level takes in all the ones of \(\alpha\) that have the lowest rank in the first direction, the second contains all the ones with the next higher rank in the first direction, and so on; let \(g_1\) also denote the number of distinct ones that have first rank in the first direction, \(g_2\) the number of ones of second rank, and so on, and let \(g_s\) denote the number of ones of \(s\)th rank in the first direction.

In just the same way we distinguish the \(1\)st, \(2\)nd, \(\ldots\) \(t\)th rank levels in the second direction and denote by \(h_1, h_2, \ldots h_t\) the numbers of ones that have the \(1\)st, \(2\)nd, \(\ldots\) \(t\)th ranks, respectively, in the second direction.

Thus to each type \(\alpha\) there correspond certain \Sp{positive} whole numbers \(s,\penalty300  t,\penalty300  g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  h_1,\penalty300  h_2,\penalty300  \ldots h_t\). From their meaning they are all \(\leqq m\), and we always have
\[g_1 + g_2 + \ldots + g_s = h_1 + h_2 + \ldots + h_t = m.\tag{1}\]

To determine the twofold type \(\alpha\) completely, we introduce a system of \(s. t\) quantities \(k_{\mu,\nu}\), where the index \(\mu\) takes the values \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots s\) and the index \(\nu\) the values \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots t\). Let \(k_{\mu,\nu}\) denote the number of ones in \(\alpha\) that have the \(\mu\)th rank in the first direction and the \(\nu\)th in the second; if there are no such ones in \(\alpha\), let \(k_{\mu,\nu}\) have the value zero.

We will call the system so determined,
\[\begin{vmatrix} k_{1,t}, & k_{2,t}, & \ldots, & k_{s,t} \\ k_{1,t-1}, & k_{2,t-1}, & \ldots, & k_{s,t-1} \\ \ldots & \ldots & \ldots & \ldots \\ \ldots & \ldots & \ldots & \ldots \\ k_{1,2}, & k_{2,2}, & \ldots, & k_{s,2} \\ k_{1,1}, & k_{2,1}, & \ldots, & k_{s,1} \end{vmatrix},\tag{2}\]
the \Sp{characteristic} of \(\alpha\).

\NFolio{P92}{254}If \(\alpha\) is a \Sp{pure} type, the quantities \(k_{\mu,\nu}\) take only the values 0 and 1; for \Sp{mixed} types \(\alpha\) at least one of the quantities \(k_{\mu,\nu}\) is greater than 1.

The following equations hold here and follow at once from the meaning of the letters in them:
\[\left.\begin{aligned} \sum_{\substack{\mu = 1, 2, \ldots s \\ \nu = 1, 2, \ldots t}} k_{\mu,\nu} &= m \\ \sum_{\nu = 1, 2, \ldots t} k_{\mu,\nu} &= g_\mu \\ \sum_{\mu = 1, 2, \ldots s} k_{\mu,\nu} &= h_\nu.\end{aligned}\right\} \tag{3}\]
The system (2) of \Sp{nonnegative} whole numbers \(k_{\mu,\nu}\) therefore represents the \Sp{characteristic} of a twofold type \(\alpha\) \Sp{if and only if} the sums \(m\), \(g_\mu\), and \(h_\nu\) that result from it by (3) are \Sp{nonzero} positive whole numbers, as follows from the meaning of \(m\), \(g_\mu\), and \(h_\nu\).

Let our task now be to find the \Sp{number of all pure twofold order types of a given cardinal number} \(m\); let this number, thought of as a function of \(m\), be denoted by \(\Phi(m)\).

Before developing the solution, I would like to illustrate in the following plate\Fn{I am indebted to Dr. H. Wiener, Privatdozent in mathematics at the University of Halle, for preparing it in this useful form.} the various twofold \Sp{pure} types for \(m = 1, 2\) and 3. For \(m = 1\) there is \Sp{one}: \(\alpha_1\); for \(m = 2\) there are \Sp{four}: \(\beta_1,\penalty300  \beta_2,\penalty300  \beta_3,\penalty300  \beta_4\); for \(m = 3\) there are \Sp{twenty-four}: \(\gamma_1\) to \(\gamma_{24}\). They are represented by \Sp{sets of points} in the plane, which we are to take as twofold ordered sets in the following sense: the first direction of ordering is given by the horizontal direction from left to right, the second by the vertical direction from bottom to top. Each \Sp{point} represents a \Sp{one} in the order type in question. Points lying on the same vertical line \NFolio{P92}{255}correspond in the type to ones of equal rank in the first direction; but if two points do not lie on the same vertical line, \NFolio{P92}{256}then of the two ones they represent, the one corresponding to the point to the left of the other has the lower rank in the first direction of ordering. Likewise, ones whose points lie on the same horizontal line have equal rank in the type in the second direction of ordering, whereas of two ones whose points do not lie on the same horizontal line, the one whose point lies lower in the plane has the lower rank in the second direction of ordering.

\Drawing{P92_255}
To illustrate the numbers \(s,\penalty300  t,\penalty300  g,\penalty300  h\), I note that in \(\alpha_1\) we have \(s = 1\), \(t = 1\); in \(\beta_1\), \(s = 2\), \(t = 1\); in \(\beta_2\), \(s = 1\), \(t = 2\); in \(\beta_3\) and \(\beta_4\), \(s = 2\), \(t = 2\); in \(\gamma_1\), \(s = 3\), \(t = 1\); in \(\gamma_2\), \(s = 1\), \(t = 3\); in \(\gamma_3\) to \(\gamma_6\), \(s = 2\), \(t = 2\); in \(\gamma_7\) to \(\gamma_{12}\), \(s = 3\), \(t = 2\); in \(\gamma_{13}\) to \(\gamma_{18}\), \(s = 2\), \(t = 3\); and in \(\gamma_{19}\) to \(\gamma_{24}\), \(s = 3\), \(t = 3\). Further, for example, in \(\gamma_6\) we have \(g_1 = 2\), \(g_2 = 1\), \(h_1 = 1\), \(h_2 = 2\), and in \(\gamma_{19}\) to \(\gamma_{24}\), \(g_1 = g_2 = g_3 = h_1 = h_2 = h_3 = 1\).

The last four rows in our plate are meant to illustrate the operations of \Sp{addition} and \Sp{multiplication} of types explained in no. 11.

Let \(\varphi'(g_1,\penalty300  g_2,\penalty300  \ldots,\penalty300  g_s,\penalty300  t)\) now denote the number of \Sp{pure} twofold types in which \(s\) and \(t\) (both \(\leqq m\)), as well as \(g_1, g_2, \ldots g_s\), have given positive values for which the condition expressed by equation (1) is satisfied. Then clearly the following sum gives \(\Phi(m)\):
\[\Phi(m) = \sum_{\substack{g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2, \ldots m \\ t = 1, 2, \ldots m}} \varphi'(g_1, g_2, \ldots, g_s, t).\tag{4}\]

The summation is to be understood as follows: the letters \(s\) and \(t\) take all values from 1 to \(m\), and for each pair of values \(s, t\) the letters \(g_1, g_2, \ldots g_s\) run through all \Sp{positive} systems of values that satisfy the condition expressed by equation (1).

By (3), \(\varphi'(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) is the number of solutions \((k_{\mu,\nu})\) that satisfy the following \(s\) equations: \NFolio{P92}{257}\[\left.\begin{aligned} k_{1,1} + k_{1,2} + \ldots + k_{1,t} &= g_1 \\ k_{2,1} + k_{2,2} + \ldots + k_{2,t} &= g_2 \\ \ldots \\ k_{s,1} + k_{s,2} + \ldots + k_{s,t} &= g_s,\end{aligned}\right\} \tag{5}\]
as well as the \(t\) \Sp{side conditions}:
\[h_1 > 0, h_2 > 0, \ldots h_t > 0,\tag{6}\]
where the \(s . t\) unknowns \(k_{\mu,\nu}\) may take \Sp{only the values} 0 and 1, and the \(h_\nu\) stand for the sums written in (3).

Let \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) be the number of solutions \((k_{\mu,\nu})\) of the same system of equations (5) \Sp{when the side conditions} (6) \Sp{are dropped}; since the equations (5) are now to be solved independently of one another, this number is the \Sp{product} of the numbers of solutions of the individual equations (5), each taken on its own.

The number of solutions of an equation of the form
\[k_1 + k_2 + \ldots + k_t = g\]
in whole numbers \(k_1, k_2, \ldots k_t\) that can take only the values 0 and 1 is equal to the binomial coefficient
\[\binom{t}{g} = \frac{t (t - 1) (t - 2) \ldots (t - g + 1)}{1. 2. 3. \ldots g.}\tag{7}\]

Consequently we have
\[\varphi(g_1, g_2, \ldots g_s, t) = \binom{t}{g_1} \cdot \binom{t}{g_2} \cdots \binom{t}{g_s}.\tag{8}\]

But the following relation holds between the functions \(\varphi\) and \(\varphi'\):
\[\varphi(g_1, g_2, \ldots g_s, t) = \sum_{\nu = 0, 1, 2, \ldots, t - 1.} \binom{t}{\nu} \cdot \varphi'(g_1, g_2, \ldots g_s, t - \nu).\tag{9}\]

For the general term of this sum is equal to the number of solutions of (5) for which \(\nu\) of the sums \(h_1, h_2, \ldots h_t\) are zero and the remaining \(t - \nu\) of them have nonzero values; summing from \(\nu = 0\) to \(\nu = t - 1\) therefore gives the number \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\).

\NFolio{P92}{258}It follows easily from (9), on putting \(t = 1,\penalty300  2,\penalty300  3,\penalty300  \ldots m\) there and solving these \(m\) equations for the values of the function \(\varphi'\), that we have the following inversion:
\[\varphi'(g_1, g_2, \ldots g_s, t) = \sum_{\nu = 0, 1, 2, \ldots t - 1.} (-1)^{\nu} \binom{t}{\nu} \cdot \varphi(g_1, g_2, \ldots g_s, t - \nu).\tag{10}\]

If we substitute this value of \(\varphi'\) in formula (4), after first changing the letter \(t\) to \(t'\), we get
\[\Phi(m) = \sum_{\substack{\nu = 0, 1, 2, \ldots t' - 1 \\ g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2, \ldots m \\ t' = 1, 2, \ldots m}} (-1)^{\nu} \binom{t'}{\nu} \cdot \varphi(g_1, g_2, \ldots g_s, t' - \nu).\]

If we collect the terms in which \(t' - \nu\) has one and the same value \(t\), the coefficient of \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) takes the following value:
\[\sum_{\nu = 0, 1, 2, \ldots m - t} (-1)^{\nu} \binom{t + \nu}{\nu} = (-1)^{m - t} C(m, t),\]
where, since \(\binom{t + \nu}{\nu} = \binom{t + \nu}{t}\), the function \(C(m, t)\) introduced here is thus defined by the equation
\[C(m, t) = \binom{m}{t} - \binom{m - 1}{t} + \binom{m - 2}{t} - \ldots (-1)^{m - t} \binom{t}{t}.\tag{11}\]

We therefore have
\[\Phi(m) = \sum_{\substack{g_1 + g_2 + \ldots g_s = m \\ s = 1, 2, \ldots m \\ t = 1, 2, \ldots m}} (-1)^{m - t} C(m, t) \cdot \varphi(g_1, g_2, \ldots g_s, t).\]
If, then, we introduce the function
\[D(m, t) = \sum_{\substack{g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2, \ldots m}} \varphi(g_1, g_2, \ldots g_s, t),\tag{12}\]
we have
\[\Phi(m) = \sum_{t = 1, 2, \ldots m} (-1)^{m - t} C(m, t) \cdot D(m, t).\tag{13}\]
\NFolio{P92}{259}We have thus reduced the function \(\Phi(m)\) we were looking for to the two functions \(C(m, t)\) and \(D(m, t)\), defined by formulas (11) and (12).

For practical computation, recurrence formulas suggest themselves.

For \(C(m, t)\) it is easy to prove the functional equation
\[C(m + 1, t + 1) = C(m, t + 1) + C(m, t).\tag{14}\]

For this function we also have the values
\[\left.\begin{aligned} & C(2m, 1) = m; \quad C(2m + 1, 1) = m + 1; \\ & C(m, m) = 1; \quad C(m, t) = 0, \text{ when } t > m.\end{aligned}\right\} \tag{15}\]

This gives the following table for \(C(m, t)\), which is easy to extend:
\[\begin{array}{c|c|c|c|c|c|c|c} m = \quad t = & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 1 & 1 & & & & & & \\ \hline 2 & 1 & 1 & & & & & \\ \hline 3 & 2 & 2 & 1 & & & & \\ \hline 4 & 2 & 4 & 3 & 1 & & & \\ \hline 5 & 3 & 6 & 7 & 4 & 1 & & \\ \hline 6 & 3 & 9 & 13 & 11 & 5 & 1 & \\ \hline & & & & & & &\end{array}\]
On the other hand, by (12) we have
\[D(m + 1, t) = \sum_{\substack{g_0 + g_1 + \ldots + g_s = m + 1 \\ s = 0, 1, 2, \ldots m}} \varphi(g_0, g_1, \ldots g_s, t).\]

For \(s = 0\), \(g_0 = m + 1\) the general term of the last sum takes the value \(\binom{t}{m + 1}\); since \(g_1, g_2, \ldots g_s\) are positive and hence \(s \leqq m + 1 - g_0\) must hold, we can write
\[D(m + 1, t) = \binom{t}{m + 1} + \sum_{\substack{g_1 + g_2 + \ldots + g_s = m + 1 - g_0 \\ s = 1, 2, 3, \ldots, m + 1 - g_0 \\ g_0 = 1, 2, 3, \ldots m}} \binom{t}{g_0} \varphi(g_1, g_2, \ldots g_s, t).\]

\NFolio{P92}{260}So we have
\[D(m + 1, t) = \binom{t}{m + 1} + \binom{t}{m} D(1, t) + \binom{t}{m - 1} D(2, t) + \ldots + \binom{t}{1} D(m, t).\]

If, then, we stipulate that
\[D(0, t) = 1,\tag{16}\]
we have the following recurrence formula:
\[D(m + 1, t) = \binom{t}{1} D(m, t) + \binom{t}{2} D(m - 1, t) + \ldots + \binom{t}{m + 1} D(0, t).\tag{17}\]
Note also that we always have
\[D(m, 1) = 1.\tag{18}\]

To compute \(D(m, t)\) from this, we need the following table of the binomial coefficient \(\binom{t}{m}\):
\[\begin{array}{c|c|c|c|c|c|c|c} m = \quad t = & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 0 & 1 & 1 & 1 & 1 & 1 & 1 & \\ \hline 1 & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 2 & & 1 & 3 & 6 & 10 & 15 & \\ \hline 3 & & & 1 & 4 & 10 & 20 & \\ \hline 4 & & & & 1 & 5 & 15 & \\ \hline 5 & & & & & 1 & 6 & \\ \hline 6 & & & & & & 1 & \\ \hline & & & & & & &\end{array}\]
This gives the following table for \(D(m, t)\), which can be extended:
\[\begin{array}{c|c|c|c|c|c|c|c} m = \quad t = & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 0 & 1 & 1 & 1 & 1 & 1 & 1 & \\ \hline 1 & 1 & 2 & 3 & 4 & 5 & 6 & \\ \hline 2 & 1 & 5 & 12 & 22 & 35 & 51 & \\ \hline 3 & 1 & 12 & 46 & 116 & 235 & 416 & \\ \hline 4 & 1 & 29 & 177 & 613 & 1580 & 3396 & \\ \hline 5 & 1 & 70 & 681 & 3240 & 10626 & 27732 & \\ \hline 6 & 1 & 169 & 2620 & 17124 & 71460 & 226454 & \\ \hline & & & & & & &\end{array}\]

\NFolio{P92}{261}With these tables, (13) gives the following values of the function \(\Phi(m)\):
\[\begin{gathered} \Phi(1) = 1; \quad \Phi(2) = 4; \quad \Phi(3) = 24; \quad \Phi(4) = 196; \\ \Phi(5) = 2016; \quad \Phi(6) = 24976. \end{gathered}\]
These are the numbers of \Sp{pure} twofold order types for \(m = 1\) to 6. If, on the other hand, the question is the number of \Sp{all} twofold order types (pure and mixed) for a given cardinal number \(m\), which we will denote by \(\Psi(m)\), we can take the same path as in computing \(\Phi(m)\).

The system of equations (5) is now to be solved so that the unknowns \(k_{\mu,\nu}\) can take not merely the values 0 and 1 but arbitrary nonnegative whole-number values.

Here the function \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) is replaced by another, which we will call \(\psi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) and which is defined by the equation
\[\psi(g_1, g_2, \ldots g_s, t) = \binom{t + g_1 - 1}{g_1} \cdot \binom{t + g_2 - 1}{g_2} \cdots \binom{t + g_s - 1}{g_s}.\tag{19}\]
If, then, we take \(E(m, t)\) to mean the function
\[E(m, t) = \sum_{\substack{g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2, \ldots m}} \psi(g_1, g_2, \ldots g_s, t),\tag{20}\]
we have
\[\Psi(m) = \sum_{t = 1, 2, \ldots m} (-1)^{m - t} C(m, t) E(m, t).\tag{21}\]
But there is also a simple connection between \(\Phi(m)\) and \(\Psi(m)\), which we can infer directly by going back to the meaning of these numbers, in the form of the following equations:
\[\Psi(m) = \Phi(m) + \binom{m - 1}{1} \Phi(m - 1) + \binom{m - 1}{2} \Phi(m - 2) + \ldots + \binom{m - 1}{m - 2} \Phi(2) + \Phi(1),\tag{22}\]
\[\Phi(m) = \Psi(m) - \binom{m - 1}{1} \Psi(m - 1) + \binom{m - 1}{2} \Psi(m - 2) + \ldots + (-1)^{m - 2} \binom{m - 1}{m - 2} \Psi(2) + (-1)^{m - 1} \Psi(1).\tag{23}\]

With the values found for \(\Phi(m)\), (22) gives
\[\begin{gathered} \Psi(1) = 1; \quad \Psi(2) = 5; \quad \Psi(3) = 33; \quad \Psi(4) = 281; \\ \Psi(5) = 2961; \quad \Psi(6) = 37277. \end{gathered}\]

\NFolio{P92}{262}14. The procedure by which we determined the numbers \(\Phi(m)\) and \(\Psi(m)\) of \Sp{twofold} order types in no. 13 can be extended to an arbitrary \(n\).

Let \(\Phi(m, n)\) denote the number of \Sp{pure}, and \(\Psi(m, n)\) the number of \Sp{pure and mixed}, \(n\)-fold order types of cardinal number \(m\).

In an \(n\)-fold type \(\alpha\) the ones are ordered in \(n\) different, mutually independent directions, which we distinguish as the \(1\)st, \(2\)nd, \(\ldots\) \(\nu\)th, \(\ldots\) \(n\)th direction.

We denote by \(s_\nu\) the number of distinct \Sp{rank levels} that occur in \(\alpha\) in the \(\nu\)th direction.

Let \(g_{\nu,\mu}\) be the number of distinct ones in \(\alpha\) that have the \(\mu\)th rank in the \(\nu\)th direction; the index \(\mu\) therefore takes the values \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots s_\nu\).

All the \(s_\nu\) and \(g_{\nu,\mu}\) are \Sp{positive} whole numbers \(\leqq m\), and for \Sp{each fixed} \(\nu = 1,\penalty300  2,\penalty300  3,\penalty300  \ldots n\) we have
\[\sum_{\mu = 1, 2, \ldots s_\nu} g_{\nu,\mu} = m.\tag{24}\]

By the \Sp{characteristic} of the type \(\alpha\) we understand a system of \(s_1 . s_2 \ldots s_n\) numbers
\[\left| k_{\lambda_1, \lambda_2, \ldots, \lambda_n} \right|,\tag{25}\]
where the index \(\lambda_\nu\) is to take the values \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots s_\nu\), and \(k_{\lambda_1, \lambda_2, \ldots \lambda_n}\) means the number of all ones occurring in \(\alpha\) that have the \(\lambda_1\)th rank in the first direction, the \(\lambda_2\)th in the second direction, and so on through the \(\lambda_n\)th rank in the \(n\)th direction; if there are no such ones in \(\alpha\), \(k_{\lambda_1, \lambda_2, \ldots \lambda_n}\) is to have the value zero. If \(\alpha\) is a \Sp{pure} type, the quantities \(k\) take only the values 0 and 1.

The meaning of the quantities \(k\) and \(g\) immediately gives the equations
\[\sum_{\substack{\lambda_1 = 1, 2, \ldots s_1 \\ \lambda_2 = 1, 2, \ldots s_2 \\ \ldots \\ \lambda_n = 1, 2, \ldots s_n}} k_{\lambda_1, \lambda_2, \ldots \lambda_n} = m\tag{26}\]
\NFolio{P92}{263}and
\[\sum k_{\lambda_1, \lambda_2, \ldots, \lambda_\nu, \ldots \lambda_n} = g_{\nu, \lambda_\nu},\tag{27}\]
where the summation is to extend over all values of the indices \(\lambda_1, \ldots \lambda_n\) \Sp{except} the index \(\lambda_\nu\), which keeps a \Sp{fixed value} from the sequence \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots s_\nu\) during the summation.

The system (25) of \Sp{nonnegative} whole numbers \(k_{\lambda_1, \lambda_2, \ldots \lambda_n}\) is the characteristic of a definite \(n\)-fold type \(\alpha\) \Sp{if and only if} the sums \(m\), \(g_{\nu,\mu}\) that result from them by (26) and (27) are \Sp{nonzero positive} whole numbers.

In what follows the \Sp{first} of the \(n\) directions of ordering plays a preferred role, so we will introduce simpler symbols for the quantities relating to it. We set
\[s_1 = s, g_{1,1} = g_1, g_{1,2} = g_2, \ldots g_{1,s} = g_s.\]

Let \(\varphi'(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  s_2,\penalty300  s_3,\penalty300  \ldots s_n)\) be the number of \Sp{pure} \(n\)-fold types for which the quantities \(s, s_2, \ldots s_n\) have definite positive whole-number values \(\leqq m\) and the quantities \(g_1, g_2, \ldots g_s\) likewise have definite positive whole-number values satisfying the equation
\[g_1 + g_2 + \ldots + g_s = m.\]

Then we have
\[\Phi(m, n) = \sum_{\substack{g_1 + g_2 + \ldots + g_s = m \\ s = 1, 2 \ldots m \\ s_2 = 1, 2 \ldots m \\ \ldots \\ s_n = 1, 2, \ldots m}} \varphi'(g_1, g_2, \ldots g_s, s_2, s_3, \ldots s_n).\tag{28}\]

The function \(\varphi'\) can now, like the function denoted by the same sign in no. 13, be reduced to the function \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  t)\) defined by formula (8); if we fix the notation
\[s_2 = t_1, s_3 = t_2, \ldots s_n = t_{n - 1},\]
the following equation holds:
\[\begin{aligned} &\varphi'(g_1, g_2, \ldots g_s, t_1, t_2, \ldots t_{n - 1}) \\ &\quad = \sum_{\substack{\mu_1 = 0, 1, \ldots t_1 \\ \mu_2 = 0, 1, \ldots t_2 \\ \mu_{n - 1} = 0, 1, \ldots t_{n - 1}}} (-1)^{\mu_1 + \mu_2 + \ldots + \mu_{n - 1}} \binom{t_1}{\mu_1} \cdot \binom{t_2}{\mu_2} \cdots \binom{t_{n - 1}}{\mu_{n - 1}} \varphi(g_1, g_2, \ldots, g_s, t).\end{aligned}\tag{29}\]
\NFolio{P92}{264}In this sum the letter \(t\) means \(t = (t_1 - \mu_1). (t_2 - \mu_2) \ldots (t_{n - 1} - \mu_{n - 1})\). If this value is substituted in (28), then, on putting \(t'_1, t'_2, \ldots t'_{n - 1}\) in place of \(t_1, t_2, \ldots t_{n - 1}\) and \(t'\) in place of \(t\), we get
\[\begin{aligned} &\Phi(m, n) = \sum_{\begin{array}{ll} \mu_1 = 0, 1, \ldots t'_1 & g_1 + g_2 + \ldots + g_s = m \\ \mu_2 = 0, 1, \ldots t'_2 & s = 1, 2 \ldots m \\ \ldots & t'_1 = 1, 2, \ldots m \\ \mu_{n - 1} = 0, 1, \ldots t'_{n - 1} & t'_{n - 1} = 1, 2 \ldots m \end{array}} (-1)^{\mu_1 + \mu_2 + \ldots + \mu_{n - 1}} \\ &\qquad\qquad \binom{t'_1}{\mu_1} \binom{t'_2}{\mu_2} \ldots \binom{t'_{n - 1}}{\mu_{n - 1}} \varphi(g_1, g_2, \ldots g_s, t').\end{aligned}\]
Here \(t' = (t'_1 - \mu_1) (t'_2 - \mu_2) \ldots (t'_{n - 1} - \mu_{n - 1})\).

If we collect the terms in which \(t'_1 - \mu_1, t'_2 - \mu_2, \ldots t'_{n - 1} - \mu_{n - 1}\) have the respective fixed values \(t_1, t_2, \ldots t_{n - 1}\), the coefficient of \(\varphi(g_1,\penalty300  g_2,\penalty300  \ldots g_s,\penalty300  (t_1 . t_2 \ldots t_{n - 1}))\) takes the value
\[(-1)^{m(n - 1) - t_1 - t_2 - \ldots - t_{n - 1}} C(m, t_1) . C(m, t_2) \ldots C(m, t_{n - 1}).\]

If we therefore introduce the function
\[C(m, n, t) = \sum_{t_1 . t_2 \ldots t_{n - 1} = t} (-1)^{m(n - 1) - t_1 - t_2 - \ldots - t_{n - 1}} C(m, t_1) . C(m, t_2) \ldots C(m, t_{n - 1}),\tag{30}\]
where \(t_1, t_2, \ldots t_{n - 1}\) are to take all systems of positive whole-number values for which the equation
\[t_1 . t_2 \ldots t_{n - 1} = t\tag{31}\]
and the side conditions
\[t_1 \leqq m, t_2 \leqq m, \ldots t_{n - 1} \leqq m\tag{32}\]
are satisfied, the formula
\[\Phi(m, n) = \sum_{t = 1, 2, 3, \ldots m^{n - 1}} C(m, n, t) . D(m, t)\tag{33}\]
follows at once.

For the case \(n = 2\) we have \(C(m,\penalty300  2,\penalty300  t) = (-1)^{m - t} C(m,\penalty300  t)\), and formula (33) becomes formula (13) for \(\Phi(m)\).

In the same way we find
\[\Psi(m, n) = \sum_{t = 1, 2, 3, \ldots m^{n - 1}} C(m, n, t) . E(m, t).\tag{34}\]

\NFolio{P92}{265}The following equations also hold between \(\Phi(m, n)\) and \(\Psi(m, n)\):
\[\Psi(m, n) = \Phi(m, n) + \binom{m - 1}{1} \Phi(m - 1, n) + \binom{m - 1}{2} \Phi(m - 2, n) + \ldots + \binom{m - 1}{m - 2} \Phi(2, n) + \Phi(1, n),\tag{35}\]
\[\begin{aligned} \Phi(m, n) = {} & \Psi(m, n) - \binom{m - 1}{1} \Psi(m - 1, n) + \binom{m - 1}{2} \Psi(m - 2, n) \\ & - \ldots (-1)^{m - 2} \binom{m - 1}{m - 2} \Psi(2, n) + (-1)^{m - 1} \Psi(1, n).\end{aligned}\tag{36}\]

\UnitStart{M33}{1}{1889. Remark: Irrational Numbers}{1}
\Source{Mathematische Annalen 33 (1889), p. 476}
\NFolio{M33}{476}\ChapTitle{Remark on the Paper: Zur Weierstrass'-Cantor'schen Theorie der Irrationalzahlen in Math. Annalen vol. XXXIII, p. 154.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale}
Allow me to reply only \emph{very briefly} to the misgivings Mr. Illigens has expressed about my theory of irrational numbers. His objections all seem to me to come down to this: the irrational number concepts \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots\) introduced by means of so-called fundamental sequences cannot be taken to mean a \emph{multiplicity} given in intuition. He is certainly right about that; but neither I nor anyone else has ever claimed that the symbols \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots\) are \emph{concrete} magnitudes in the literal sense of the word. As \emph{abstract objects of thought} they are magnitudes only in an improper or figurative sense of the word. What must count as \emph{decisive} here is that, as anyone familiar with my theory knows, we can use these abstract magnitudes \(b,\penalty300  b',\penalty300  b'',\penalty300  \ldots\) to determine \emph{genuinely concrete} magnitudes, such as geometric line segments and so on, with quantitative exactness (see Math. Ann. \Go{en-f-M05a-127}{vol. V, p. 127}). Once due account is taken of this, all of Mr. I.’s objections to the terms “greater,” “smaller,” and “being equal” as used \emph{in a figurative sense} for the various numerical magnitudes fall away; nor will anyone take exception to calling a numerical magnitude \(b\), \emph{in a figurative sense}, the limit of the terms of its associated fundamental sequence.

But we can see that Mr. I. himself, who expressly acknowledges irrational numbers at the end of his paper, lacks a definition of them from his solution of the equation \(x^2 = 3\), which he supposes is given by \(\sqrt{3}\); yet \(\sqrt{3}\) is plainly nothing more than a rephrasing of the question posed: to find a number whose square is \(3\). So \(\sqrt{3}\) is only a symbol for a number still to be found, not its definition. The definition, however, is given satisfactorily by my method, for example by
\[(1 \cdot 7, 1 \cdot 73, 1 \cdot 732, \cdots).\]

\Sp{Halle}, January 1889.

\UnitStart{J01}{1}{1892. An Elementary Question}{1}
\Source{Jahresbericht der Deutschen Mathematiker-Vereinigung 1 (1892), pp. 75–78}
\NFolio{J01}{75}\ChapTitle{On an Elementary Question in the Theory of Manifolds.}
\Center{By}
\Center{\textbf{Georg Cantor} (Halle on the Saale).}
In the paper entitled Ueber eine Eigenschaft des Inbegriffs aller reellen algebraischen Zahlen (Journ. für Math. \Go{en-f-C77-258}{vol. 77, p. 258}), there is, I believe for the first time, a proof of the theorem that there are infinite manifolds that cannot be put in one-to-one correspondence with the totality of all finite whole numbers \(1\), \(2\), \(3\), \ldots, \(\nu\), \ldots, or, as I usually put it, that do not have the cardinality of the sequence of numbers \(1\), \(2\), \(3\), \ldots, \(\nu\), \ldots. Indeed, it follows at once from what is proved in § 2 that, for example, the totality of all real numbers in any interval \((\alpha\ldots\beta)\) cannot be presented in the form of a sequence:
\[\omega_1, \omega_2, \ldots, \omega_\nu, \ldots.\]

But a much simpler proof of that theorem can be given, one that does not depend on considering irrational numbers.

Indeed, let \(m\) and \(w\) be any two mutually exclusive characters. We consider a totality \(M\) of elements
\[E = (x_1, x_2, \ldots, x_\nu, \ldots),\]
\NFolio{J01}{76}which depend on infinitely many coordinates \(x_1\), \(x_2\), \ldots, \(x_\nu\), \ldots, each of which is either \(m\) or \(w\). Let \(M\) be the totality of all elements \(E\).

The elements of \(M\) include, for example, the following three:
\[\begin{aligned} E^{\text{I}} &= (m, m, m, m, \ldots), \\ E^{\text{II}} &= (w, w, w, w, \ldots), \\ E^{\text{III}} &= (m, w, m, w, \ldots). \end{aligned}\]
I now claim that such a manifold \(M\) does not have the cardinality of the sequence \(1\), \(2\), \ldots, \(\nu\), \ldots.

The following theorem shows this:

“If \(E_1\), \(E_2\), \ldots, \(E_\nu\), \ldots is any singly infinite sequence of elements of the manifold \(M\), there is always an element \(E_0\) of \(M\) that agrees with none of the \(E_\nu\).”

For the proof, let
\[\begin{aligned} E_1 &= (a_{1,1}, a_{1,2}, \ldots, a_{1,\nu}, \ldots), \\ E_2 &= (a_{2,1}, a_{2,2}, \ldots, a_{2,\nu}, \ldots), \\ &\ldots \\ E_\mu &= (a_{\mu,1}, a_{\mu,2}, \ldots, a_{\mu,\nu}, \ldots). \\ &\ldots.\end{aligned}\]
Here the \(a_{\mu,\nu}\) are \(m\) or \(w\) in a definite arrangement. Now define a sequence \(b_1\), \(b_2\), \ldots, \(b_\nu\), \ldots, so that \(b_\nu\) too can only be \(m\) or \(w\), and is different from \(a_{\nu,\nu}\).

Thus if \(a_{\nu,\nu} = m\), then \(b_\nu = w\), and if \(a_{\nu,\nu} = w\), then \(b_\nu = m\).

Now consider the element
\[E_0 = (b_1, b_2, b_3, \ldots)\]
of \(M\). We see at once that the equation
\[E_0 = E_\mu\]
cannot hold for any positive whole-number value of \(\mu\), for otherwise, for that \(\mu\) and for all whole-number values of \(\nu\), we would have
\[b_\nu = a_{\mu,\nu},\]
and so in particular
\[b_\mu = a_{\mu,\mu},\]
which the definition of \(b_\nu\) rules out. It follows directly from this theorem that the totality of all elements of \(M\) cannot be put in the form of a sequence: \(E_1\), \(E_2\), \ldots, \(E_\nu\), \ldots, for otherwise we would face the contradiction that a thing \(E_0\) would both be an element of \(M\) and not be an element of \(M\).

This proof seems remarkable not only for its great simplicity, \NFolio{J01}{77}but in particular because the principle it uses extends directly to the general theorem that the cardinalities of well-defined manifolds have no maximum, or, what amounts to the same thing, that we can set beside any given manifold \(L\) another \(M\) of greater cardinality than \(L\).

Let \(L\), for example, be a linear continuum, say the totality of all real numerical magnitudes \(z\) that are \(\geqq 0\) and \(\leqq 1\).

Let \(M\) be the totality of all single-valued functions \(f(x)\) that take only the two values \(0\) or \(1\), as \(x\) ranges over all real values that are \(\geqq 0\) and \(\leqq 1\).

That \(M\) is of no smaller cardinality than \(L\) follows because we can specify subsets of \(M\) of the same cardinality as \(L\), for example the subset consisting of all functions of \(x\) that have the value \(1\) at a single value \(x_0\) of \(x\) and the value \(0\) at all other values of \(x\).

But \(M\) does not have the same cardinality as \(L\) either. Otherwise the manifold \(M\) could be put in one-to-one correspondence with the variable \(z\), and \(M\) could be thought of in the form of a single-valued function of the two variables \(x\) and \(z\):
\[\varphi(x, z),\]
so that each choice of \(z\) would give an element \(f(x) = \varphi(x, z)\) of \(M\), and conversely every element \(f(x)\) of \(M\) would arise from \(\varphi(x, z)\) by a single definite choice of \(z\). But this leads to a contradiction. For if we let \(g(x)\) be the single-valued function of \(x\) that takes only the values \(0\) or \(1\) and differs from \(\varphi(x, x)\) at every value of \(x\), then on the one hand \(g(x)\) is an element of \(M\), while on the other it cannot arise from \(\varphi(x, z)\) by any choice \(z = z_0\), because \(\varphi(z_0, z_0)\) differs from \(g(z_0)\).

Since the cardinality of \(M\) is thus neither smaller than nor equal to that of \(L\), it follows that it is greater than the cardinality of \(L\). (Cf. Crelle’s Journal, \Go{en-f-C84-242}{vol. 84, p. 242}.)

I have already shown in the “Grundlagen einer allgemeinen Mannigfaltigkeitslehre” (Leipzig 1883; Math. Annalen vol. 21), by quite different means, that cardinalities have no maximum. It was even proved there that the totality of all cardinalities, if we think of them arranged by size, forms a “well-ordered set,” so that in nature there is a next greater one for every cardinality, \NFolio{J01}{78}and every set of cardinalities that increases without end is also followed by a next greater one.

The “cardinalities” represent the sole and necessary generalization of the finite “cardinal numbers.” They are nothing other than the actually infinitely large cardinal numbers, and they have the same reality and definiteness as the finite ones; it is only that the relations among them governed by laws, the “number theory” that concerns them, are in part of a different kind from those in the domain of the finite.

The further exploration of this field is a task for the future.

\UnitStart{M46}{1}{1895a. Transfinite Set Theory, 1}{1}
\Source{Mathematische Annalen 46 (1895), pp. 481–512}
\NFolio{M46}{481}\ChapTitle{Contributions to the Founding of Transfinite Set Theory.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale}
\Center{(First Article.)}
\ShortRule
\Center{“Hypotheses non fingo.”\Qm{180}}\Qt{180}{“I frame no hypotheses.”}
\Center{“Neque enim leges intellectui aut rebus damus ad arbitrium nostrum, sed tanquam scribae fideles ab ipsius naturae voce latas et prolatas excipimus et describimus.”\Qm{181}}\Qt{181}{“For we do not give laws to the understanding or to things at our own discretion; rather, like faithful scribes, we receive and transcribe the laws laid down and proclaimed by the voice of nature itself.”}
\Center{“Veniet tempus, quo ista quae nunc latent, in lucem dies extrahat et longioris aevi diligentia.”\Qm{182}}\Qt{182}{“A time will come when the passage of time and the diligence of a longer age will bring to light these things that now lie hidden.”}
\Head{\SecMark{M46-s1}{§ 1. The Concept of Cardinality or the Cardinal Number}§ 1.}
\Head{The Concept of Cardinality or the Cardinal Number.}
By a ‘set’ we understand any gathering \(M\) of definite, well-distinguished objects \(m\) of our intuition or our thought (which are called the ‘elements’ of \(M\)) into a whole.

In symbols we express it this way:
\[M = \{m\}. \tag{1}\]
We denote the union into a single set of several sets \(M,\penalty300  N,\penalty300  P,\penalty300  \ldots\) that have no elements in common by
\[(M, N, P, \ldots). \tag{2}\]
The elements of this set are thus the elements of \(M\), of \(N\), of \(P\), and so on, taken together.

By a ‘part’ or ‘subset’ of a set \(M\) we mean any \emph{other} set \(M_1\) whose elements are also elements of \(M\).

If \(M_2\) is a part of \(M_1\) and \(M_1\) is a part of \(M\), then \(M_2\) is also a part of \(M\).

Every set \(M\) has a definite ‘cardinality,’ which we also call its ‘cardinal number.’

\emph{By the ‘cardinality’ or ‘cardinal number’ of \(M\) we mean the general concept that arises from the set \(M\) when, by the active use of our power of thought, we abstract from the nature of its various elements \(m\) and from the order in which they are given.}

\NFolio{M46}{482}We denote the result of this twofold act of abstraction, the cardinal number or cardinality of \(M\), by
\[\bar{\bar{M}}. \tag{3}\]

Since each individual element \(m\) becomes a ‘one’ when we disregard its nature, the cardinal number \(\bar{\bar{M}}\) is itself a definite set made up entirely of ones, which exists in our mind as an intellectual image or projection of the given set \(M\).

\emph{We call two sets \(M\) and \(N\) ‘equivalent’ and denote this by}
\[M \sim N \text{ \emph{or} } N \sim M \tag{4}\]
\emph{if they can be related to each other by a law in such a way that each element of either corresponds to one and only one element of the other.}

Each part \(M_1\) of \(M\) then corresponds to a definite equivalent part \(N_1\) of \(N\), and conversely.

Once we have such a law of correspondence for two equivalent sets, we can modify it in many ways (except when each set consists of just one element). In particular, we can always arrange for a particular element \(m_0\) of \(M\) to correspond to any particular element \(n_0\) of \(N\). For if under the initial law the elements \(m_0\) and \(n_0\) do not yet correspond to each other, but instead the element \(m_0\) of \(M\) corresponds to the element \(n_1\) of \(N\), and the element \(n_0\) of \(N\) to the element \(m_1\) of \(M\), we take the modified law under which \(m_0\) and \(n_0\), and likewise \(m_1\) and \(n_1\), become corresponding elements of the two sets, while for the other elements the original law stays in place. This achieves the purpose.

\emph{Every set is equivalent to itself:}
\[M \sim M. \tag{5}\]
\emph{If two sets are equivalent to a third, they are also equivalent to each other:}
\[\text{\emph{from} } M \sim P \text{ \emph{and} } N \sim P \text{ \emph{it follows that} } M \sim N. \tag{6}\]

It is of fundamental importance \emph{that two sets \(M\) and \(N\) have the same cardinal number if and only if they are equivalent:}
\[\text{\emph{from} } M \sim N \text{ \emph{it follows that} } \bar{\bar{M}} = \bar{\bar{N}}, \tag{7}\]
\emph{and}
\[\text{\emph{from} } \bar{\bar{M}} = \bar{\bar{N}} \text{ \emph{it follows that} } M \sim N. \tag{8}\]
\emph{The equivalence of sets is thus the necessary and infallible criterion for the equality of their cardinal numbers.}

\NFolio{M46}{483}In fact, by the definition of cardinality above, the cardinal number \(\bar{\bar{M}}\) remains unchanged if we substitute another thing for one element, or another thing apiece for several or even all the elements \(m\) of \(M\).

Now if \(M \sim N\), there is an underlying law of correspondence that relates \(M\) and \(N\) to each other one-to-one; let the element \(m\) of \(M\) correspond under it to the element \(n\) of \(N\). We can then imagine substituting for each element \(m\) of \(M\) the corresponding element \(n\) of \(N\), and so \(M\) becomes \(N\) without any change in cardinal number. Consequently
\[\bar{\bar{M}} = \bar{\bar{N}}.\]

The converse follows from the observation that the elements of \(M\) stand in one-to-one correspondence with the distinct ones of its cardinal number \(\bar{\bar{M}}\). For as we saw, \(\bar{\bar{M}}\) in a way grows out of \(M\), with each element \(m\) of \(M\) turning into a separate one of \(\bar{\bar{M}}\). We can therefore say that
\[M \sim \bar{\bar{M}}. \tag{9}\]
Likewise \(N \sim \bar{\bar{N}}\). So if \(\bar{\bar{M}} = \bar{\bar{N}}\), it follows from (6) that \(M \sim N\).

We single out one more theorem that follows directly from the concept of equivalence:

\emph{If \(M,\penalty300  N,\penalty300  P,\penalty300  \ldots\) are sets that have no elements in common, \(M',\penalty300  N',\penalty300  P',\penalty300  \ldots\) are corresponding sets of the same kind, and}
\[M \sim M', N \sim N', P \sim P', \ldots,\]
\emph{then we always have}
\[(M, N, P, \ldots) \sim (M', N', P', \ldots).\]

\Head{\SecMark{M46-s2}{§ 2. ‘Greater’ and ‘Smaller’ for Cardinalities}§ 2.}
\Head{‘Greater’ and ‘Smaller’ for Cardinalities.}
If two sets \(M\) and \(N\) with cardinal numbers \(\mathfrak{a} = \bar{\bar{M}}\) and \(\mathfrak{b} = \bar{\bar{N}}\) satisfy the \emph{two} conditions:

1) \emph{there is no part of \(M\) equivalent to \(N\),}

2) \emph{there is a part \(N_1\) of \(N\) such that \(N_1 \sim M\),} then it is clear, first of all, that these conditions still hold when \(M\) and \(N\) are replaced in them by two sets \(M'\) and \(N'\) equivalent to them; \emph{they therefore express a definite relation between the cardinal numbers \(\mathfrak{a}\) and \(\mathfrak{b}\).}

\NFolio{M46}{484}Furthermore, \emph{the equivalence of \(M\) and \(N\), and hence the equality of \(\mathfrak{a}\) and \(\mathfrak{b}\), is ruled out;} for if \(M \sim N\), then since \(N_1 \sim M\) we would also have \(N_1 \sim N\), and by \(M \sim N\) there would have to be a part \(M_1\) of \(M\) such that \(M_1 \sim M\), hence also \(M_1 \sim N\), contrary to condition 1).

Third, \emph{the relation of \(\mathfrak{a}\) to \(\mathfrak{b}\) is such as to make that same relation of \(\mathfrak{b}\) to \(\mathfrak{a}\) impossible;} for if we interchange the roles of \(M\) and \(N\) in 1) and 2), we get two conditions that are the logical negations of the original two.

\emph{We express the relation of \(\mathfrak{a}\) to \(\mathfrak{b}\) characterized by} 1) \emph{and} 2) \emph{by saying that \(\mathfrak{a}\) is smaller than \(\mathfrak{b}\) or, equivalently, that \(\mathfrak{b}\) is greater than \(\mathfrak{a}\),} in symbols:
\[\mathfrak{a} < \mathfrak{b} \text{ or } \mathfrak{b} > \mathfrak{a}. \tag{1}\]
It is easy to prove that
\[\text{if } \mathfrak{a} < \mathfrak{b}, \quad \mathfrak{b} < \mathfrak{c}, \text{ then always } \mathfrak{a} < \mathfrak{c}. \tag{2}\]
It follows just as readily from that definition that \emph{if \(P_1\) is a part of a set \(P\), \(\mathfrak{a} < \bar{\bar{P}}_1\) always implies \(\mathfrak{a} < \bar{\bar{P}}\) and \(\bar{\bar{P}} < \mathfrak{b}\) always implies \(\bar{\bar{P}}_1 < \mathfrak{b}\).}

We have seen that each of the three relations
\[\mathfrak{a} = \mathfrak{b}, \quad \mathfrak{a} < \mathfrak{b}, \quad \mathfrak{b} < \mathfrak{a}\]
excludes the other two.

\emph{But it is by no means obvious, and could hardly be proved at this point in our argument, that for any two cardinal numbers \(\mathfrak{a}\) and \(\mathfrak{b}\) one of these three relations must hold.}

Only later, when we have gained an overview of the ascending sequence of transfinite cardinal numbers and seen how they are connected, will the truth of the following theorem become clear:

A. \emph{“If \(\mathfrak{a}\) and \(\mathfrak{b}\) are two arbitrary cardinal numbers, then either \(\mathfrak{a} = \mathfrak{b}\) or \(\mathfrak{a} < \mathfrak{b}\) or \(\mathfrak{a} > \mathfrak{b}\).”}

The following theorems can be deduced from this one in the simplest way, but for now we must not make any use of them:

B. \emph{“If two sets \(M\) and \(N\) are such that \(M\) is equivalent to a part \(N_1\) of \(N\) and \(N\) to a part \(M_1\) of \(M\), then \(M\) and \(N\) are also equivalent.”}

C. \emph{“If \(M_1\) is a part of a set \(M\), \(M_2\) is a part of the set \(M_1\), and the sets \(M\) and \(M_2\) are equivalent, then \(M_1\) is also equivalent to the sets \(M\) and \(M_2\).”}

D. \emph{“If two sets \(M\) and \(N\) satisfy the condition that \(N\) is equivalent neither to \(M\) itself nor to a part of \(M\), then there is a part \(N_1\) of \(N\) equivalent to \(M\).”}

E. \emph{“If two sets \(M\) and \(N\) are not equivalent, and there is a part \(N_1\) of \(N\) equivalent to \(M\), then no part of \(M\) is equivalent to \(N\).”}

\NFolio{M46}{485}\Head{\SecMark{M46-s3}{§ 3. The Addition and Multiplication of Cardinalities}§ 3.}
\Head{The Addition and Multiplication of Cardinalities.}
The union of two sets \(M\) and \(N\) that have no elements in common was denoted in \Go{en-M46-s1}{§ 1}, (2) by \((M, N)\). We call it the \emph{‘union set of \(M\) and \(N\)’}.

If \(M', N'\) are two other sets with no elements in common, and \(M \sim M', N \sim N'\), then, as we saw, we also have
\[(M, N) \sim (M', N').\]
It follows that the cardinal number of \((M, N)\) depends only on the cardinal numbers \(\bar{\bar{M}} = \mathfrak{a}\) and \(\bar{\bar{N}} = \mathfrak{b}\).

This leads to the definition of the sum of \(\mathfrak{a}\) and \(\mathfrak{b}\): we set
\[\mathfrak{a} + \mathfrak{b} = (\overline{\overline{M, N}}). \tag{1}\]
Since in the concept of cardinality we abstract from the order of the elements, it follows at once that
\[\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a},\tag{2}\]
and for any three cardinal numbers \(\mathfrak{a}, \mathfrak{b}, \mathfrak{c}\), that
\[\mathfrak{a} + (\mathfrak{b} + \mathfrak{c}) = (\mathfrak{a} + \mathfrak{b}) + \mathfrak{c}. \tag{3}\]
We turn to multiplication.

We can combine each element \(m\) of a set \(M\) with each element \(n\) of another set \(N\) to form a new element \((m, n)\); we fix the notation \((M . N)\) for the set of all these bindings \((m, n)\). We call it the \emph{‘set of bindings of \(M\) and \(N\)’}. Thus
\[(M . N) = \{(m, n)\}. \tag{4}\]
We can see that the cardinality of \((M . N)\) likewise depends only on the cardinalities \(\bar{\bar{M}} = \mathfrak{a}\), \(\bar{\bar{N}} = \mathfrak{b}\). For if we replace the sets \(M\) and \(N\) by the equivalent sets
\[M' = \{m'\} \text{ and } N' = \{n'\}\]
and take \(m, m'\) and \(n, n'\) as corresponding elements, we put the set
\[(M' . N') = \{(m', n')\}\]
into one-to-one correspondence with \((M . N)\) by taking \((m, n)\) and \((m', n')\) as corresponding elements. Thus
\[(M' . N') \sim (M . N). \tag{5}\]

We now define the product \(\mathfrak{a} . \mathfrak{b}\) by the equation
\[\mathfrak{a} . \mathfrak{b} = (\overline{\overline{M . N}}). \tag{6}\]
\NFolio{M46}{486}A set with cardinal number \(\mathfrak{a} . \mathfrak{b}\) can also be constructed from two sets \(M\) and \(N\) with cardinal numbers \(\mathfrak{a}\) and \(\mathfrak{b}\) by the following rule: start with the set \(N\) and replace each of its elements \(n\) by a set \(M_n \sim M\); if we gather the elements of all these sets \(M_n\) together into a whole \(S\), we readily see that
\[S \sim (M . N), \tag{7}\]
hence
\[\bar{\bar{S}} = \mathfrak{a} . \mathfrak{b}.\]
For if, under any given law of correspondence between the two equivalent sets \(M\) and \(M_n\), we denote the element of \(M_n\) corresponding to the element \(m\) of \(M\) by \(m_n\), we have
\[S = \{m_n\}, \tag{8}\]
and so the sets \(S\) and \((M . N)\) can be related to each other one-to-one by taking \(m_n\) and \((m, n)\) as corresponding elements.

From our definitions it is easy to derive the theorems
\[\mathfrak{a} . \mathfrak{b} = \mathfrak{b} . \mathfrak{a}, \tag{9}\]
\[\mathfrak{a} . (\mathfrak{b} . \mathfrak{c}) = (\mathfrak{a} . \mathfrak{b}) . \mathfrak{c}, \tag{10}\]
\[\mathfrak{a}(\mathfrak{b} + \mathfrak{c}) = \mathfrak{a}\mathfrak{b} + \mathfrak{a}\mathfrak{c}, \tag{11}\]
because
\[\begin{gathered} (M . N) \sim (N . M), \\ \left(M . (N . P)\right) \sim \left((M . N) . P\right), \\ \left(M . (N, P)\right) \sim \left((M . N), (M . P)\right). \end{gathered}\]
\emph{Addition and multiplication of cardinalities therefore obey the commutative, associative, and distributive laws in general.}

\Head{\SecMark{M46-s4}{§ 4. The Exponentiation of Cardinalities}§ 4.}
\Head{The Exponentiation of Cardinalities.}
By a \emph{‘covering of the set \(N\) with elements of the set \(M\)’} or, more simply, a \emph{‘covering of \(N\) with \(M\)’} we mean a law that binds each element \(n\) of \(N\) to a definite element of \(M\), with one and the same element of \(M\) allowed to be used more than once. The element of \(M\) bound to \(n\) is, so to speak, a single-valued function of \(n\), and can be denoted, say, by \(f(n)\); let it be called a ‘\emph{covering function} of \(n\),’ and let the corresponding covering of \(N\) be called \(f(N)\).

\NFolio{M46}{487}Two coverings \(f_1(N)\) and \(f_2(N)\) are called equal if and only if the equation
\[f_1(n) = f_2(n) \tag{1}\]
holds \emph{for all elements \(n\) of \(N\)}, so that if this equation fails for even a single particular element \(n = n_0\), this marks \(f_1(N)\) and \(f_2(N)\) as different coverings of \(N\).

For example, if \(m_0\) is a particular element of \(M\), we can stipulate that for all \(n\) we have
\[f(n) = m_0;\]
this law constitutes a particular covering of \(N\) with \(M\).

When \(m_0\) and \(m_1\) are two distinct particular elements of \(M\) and \(n_0\) is a particular element of \(N\), another kind of covering comes from stipulating
\[\begin{gathered} f(n_0) = m_0, \\ f(n) = m_1\end{gathered}\]
for all \(n\) different from \(n_0\).

The totality of all distinct coverings of \(N\) with \(M\) forms a definite set with elements \(f(N)\); we call it the \emph{‘covering set of \(N\) with \(M\)’} and denote it by \((N | M)\). Thus
\[(N | M) = \{f(N)\}. \tag{2}\]
If \(M \sim M'\) and \(N \sim N'\), we easily find that we also have
\[(N | M) \sim (N' | M'). \tag{3}\]
So the cardinal number of \((N | M)\) depends only on the cardinal numbers \(\bar{\bar{M}} = \mathfrak{a}\) and \(\bar{\bar{N}} = \mathfrak{b}\); we use it to define the power \(\mathfrak{a}^{\mathfrak{b}}\):
\[\mathfrak{a}^{\mathfrak{b}} = (\overline{\overline{N | M}}). \tag{4}\]
For any three sets \(M\), \(N\), and \(P\) it is easy to prove the theorems
\[\left((N | M) . (P | M)\right) \sim \left((N, P) | M\right), \tag{5}\]
\[\left((P | M) . (P | N)\right) \sim \left(P | (M . N)\right), \tag{6}\]
\[\left(P | (N | M)\right) \sim \left((P . N) | M\right). \tag{7}\]
From these, if we set \(\bar{\bar{P}} = \mathfrak{c}\), we get by (4) and in view of \Go{en-M46-s3}{§ 3} the following theorems, valid for any three cardinal numbers \(\mathfrak{a}\), \(\mathfrak{b}\), and \(\mathfrak{c}\):
\[\mathfrak{a}^{\mathfrak{b}} . \mathfrak{a}^{\mathfrak{c}} = \mathfrak{a}^{\mathfrak{b} + \mathfrak{c}}, \tag{8}\]
\[\mathfrak{a}^{\mathfrak{c}} . \mathfrak{b}^{\mathfrak{c}} = (\mathfrak{a} . \mathfrak{b})^{\mathfrak{c}}, \tag{9}\]
\[(\mathfrak{a}^{\mathfrak{b}})^{\mathfrak{c}} = \mathfrak{a}^{\mathfrak{b} \cdot \mathfrak{c}}. \tag{10}\]

\NFolio{M46}{488}How rich and far-reaching these simple formulas are when extended to cardinalities can be seen from the following example:

If we denote the cardinality of the linear continuum \(X\) (that is, the totality \(X\) of all real numbers \(x\) that are \(\geqq 0\) and \(\leqq 1\)) by \(\mathfrak{o}\), it is easy to see that it can be expressed, among other ways, by the formula
\[\mathfrak{o} = 2^{\aleph_0};\tag{11}\]
\Go{en-M46-s6}{§ 6} explains what \(\aleph_0\) means.

Indeed, by (4), \(2^{\aleph_0}\) is nothing other than the cardinality of all representations
\[x = \frac{f(1)}{2} + \frac{f(2)}{2^2} + \cdots + \frac{f(\nu)}{2^\nu} + \cdots \quad (\text{where } f(\nu) = 0 \text{ or } 1)\tag{12}\]
of the numbers \(x\) in the binary system. If we note that each number \(x\) is represented only once, except for the numbers \(x = \frac{2\nu + 1}{2^\mu} < 1\), which are represented twice, then, denoting the “countable” totality of the latter by \(\{s_\nu\}\), we have first
\[2^{\aleph_0} = \overline{\overline{(\{s_\nu\}, X)}}.\]
If we take any “countable” set \(\{t_\nu\}\) out of \(X\) and denote the remainder by \(X_1\), then
\[\begin{gathered} X = (\{t_\nu\}, X_1) = (\{t_{2\nu-1}\}, \{t_{2\nu}\}, X_1), \\ (\{s_\nu\}, X) = (\{s_\nu\}, \{t_\nu\}, X_1), \\ \{t_{2\nu-1}\} \sim \{s_\nu\}, \quad \{t_{2\nu}\} \sim \{t_\nu\}, \quad X_1 \sim X_1, \end{gathered}\]
hence
\[X \sim (\{s_\nu\}, X),\]
and so (\Go{en-M46-s1}{§ 1})
\[2^{\aleph_0} = \bar{\bar{X}} = \mathfrak{o}.\]

Squaring (11) gives (by \Go{en-M46-s6}{§ 6}, (6))
\[\mathfrak{o} \cdot \mathfrak{o} = 2^{\aleph_0} \cdot 2^{\aleph_0} = 2^{\aleph_0 + \aleph_0} = 2^{\aleph_0} = \mathfrak{o},\]
and from this, by repeated multiplication by \(\mathfrak{o}\), we get
\[\mathfrak{o}^\nu = \mathfrak{o}, \tag{13}\]
where \(\nu\) is any finite cardinal number.

Raising both sides of (11) to the power \(\aleph_0\) gives
\[\mathfrak{o}^{\aleph_0} = \left(2^{\aleph_0}\right)^{\aleph_0} = 2^{\aleph_0 \cdot \aleph_0}.\]
But by \Go{en-M46-s6}{§ 6}, (8), \(\aleph_0 \cdot \aleph_0 = \aleph_0\), so
\[\mathfrak{o}^{\aleph_0} = \mathfrak{o}. \tag{14}\]
The formulas (13) and (14) mean nothing other than this: “The \(\nu\)-dimensional continuum and the \(\aleph_0\)-dimensional continuum both have the cardinality of the one-dimensional continuum.” Thus \emph{the entire content} of the paper in the \(84\)th volume of Crelle’s Journal, p. 242, is derived in a purely algebraic way \emph{with these few strokes} from \emph{the basic formulas for calculating with cardinalities}.

\NFolio{M46}{489}\Head{\SecMark{M46-s5}{§ 5. The Finite Cardinal Numbers}§ 5.}
\Head{The Finite Cardinal Numbers.}
We will first show how the principles set out above, on which the theory of actually infinite or transfinite cardinal numbers is to be built later, also give the most natural, shortest, and most rigorous foundation for the theory of finite numbers.

For a single thing \(e_0\), when we bring it under the concept of a set \(E_0 = (e_0)\), the corresponding cardinal number is what we call ‘one’ and denote by \(1\). We have
\[1 = \bar{\bar{E}}_0. \tag{1}\]
Now let us unite \(E_0\) with another thing \(e_1\) and call the union set \(E_1\), so that
\[E_1 = (E_0, e_1) = (e_0, e_1). \tag{2}\]
The cardinal number of \(E_1\) is called ‘two’ and is denoted by \(2\):
\[2 = \bar{\bar{E}}_1. \tag{3}\]

By adding new elements we get the sequence of sets
\[E_2 = (E_1, e_2), \quad E_3 = (E_2, e_3), \ldots,\]
which in an unlimited succession give us one after another the remaining so-called \emph{finite cardinal numbers}, denoted by \(3,\penalty300  4,\penalty300  5,\penalty300  \ldots\). The auxiliary use made here of the same numbers as indices is justified because a number is used in this sense only after it has been defined as a cardinal number. If by \(\nu - 1\) we mean the number immediately preceding \(\nu\) in that sequence, we have
\[\nu = \bar{\bar{E}}_{\nu-1}, \tag{4}\]
\[E_\nu = (E_{\nu-1}, e_\nu) = (e_0, e_1, \ldots e_\nu). \tag{5}\]
From the definition of the sum in \Go{en-M46-s3}{§ 3} it follows that
\[\bar{\bar{E}}_\nu = \bar{\bar{E}}_{\nu-1} + 1; \tag{6}\]
that is, every finite cardinal number (except \(1\)) is the sum of the one immediately preceding it and \(1\).

The following three theorems now come to the fore in our argument:

A. \emph{“The terms of the unlimited sequence of finite cardinal numbers}
\[1, 2, 3, \ldots \nu, \ldots\]
\emph{are all distinct from one another} (that is, the corresponding sets do not satisfy the condition for equivalence laid down in \Go{en-M46-s1}{§ 1}).”

\NFolio{M46}{490}B. \emph{“Each of these numbers \(\nu\) is greater than those preceding it and smaller than those that follow it} (\Go{en-M46-s2}{§ 2}).”

C. \emph{“There are no cardinal numbers that lie in size between two consecutive numbers \(\nu\) and \(\nu + 1\)} (\Go{en-M46-s2}{§ 2}).”

We base the proofs of these theorems on the following two, D and E, which we must therefore establish first.

D. \emph{“If \(M\) is a set that does not have the same cardinality as any of its subsets, then the set \((M, e)\) formed from \(M\) by adding a single new element \(e\) likewise does not have the same cardinality as any of its subsets.”}

E. \emph{“If \(N\) is a set with finite cardinal number \(\nu\) and \(N_1\) is any subset of \(N\), then the cardinal number of \(N_1\) is equal to one of the preceding numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu - 1\).”}

\Sp{Proof of} D. Suppose the set \((M, e)\) had the same cardinality as one of its subsets, which we will call \(N\). There are two cases to distinguish, both leading to a contradiction:

1) The set \(N\) contains \(e\) as an element; let \(N = (M_1, e)\). Then \(M_1\) is a part of \(M\), because \(N\) is a part of \((M, e)\). As we saw in \Go{en-M46-s1}{§ 1}, the law of correspondence between the two equivalent sets \((M, e)\) and \((M_1, e)\) can be modified so that the element \(e\) of one corresponds to the same element \(e\) of the other. Then \(M\) and \(M_1\) are automatically related to each other one-to-one as well. But this goes against the hypothesis that \(M\) does not have the same cardinality as its part \(M_1\).

2) The subset \(N\) of \((M, e)\) does not contain \(e\) as an element, so \(N\) is either \(M\) or a part of \(M\). Under the law of correspondence assumed between \((M, e)\) and \(N\), let the element \(e\) of the former correspond to the element \(f\) of the latter. Let \(N = (M_1, f)\); then the set \(M\) will at the same time be put in one-to-one correspondence with \(M_1\). But \(M_1\), as a part of \(N\), is in any case also a part of \(M\). So here too \(M\) would be equivalent to one of its parts, contrary to the hypothesis.

\Sp{Proof of} E. Assume that the theorem holds up to some \(\nu\). We then infer that it holds for the next number \(\nu + 1\) as follows.

Take \(E_\nu = (e_0, e_1, \ldots e_\nu)\) as our set with cardinal number \(\nu + 1\). If the theorem holds for this set, it follows at once (\Go{en-M46-s1}{§ 1}) that it also holds for any other set with the same cardinal number \(\nu + 1\). Let \(E'\) be any part of \(E_\nu\); we distinguish the following cases:

1) \(E'\) does not contain \(e_\nu\) as an element. Then \(E'\) is either \(E_{\nu-1}\) \NFolio{M46}{491}or a part of \(E_{\nu-1}\), so it has as its cardinal number either \(\nu\) or one of the numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu - 1\), since we are assuming that our theorem holds for the set \(E_{\nu-1}\) with cardinal number \(\nu\).

2) \(E'\) consists of the single element \(e_\nu\), so \(\overline{\overline{E'}} = 1\).

3) \(E'\) consists of \(e_\nu\) and a set \(E''\), so that \(E' = (E'', e_\nu)\); \(E''\) is a part of \(E_{\nu-1}\), so by hypothesis it has as its cardinal number one of the numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu - 1\).

But now \(\overline{\overline{E'}} = \overline{\overline{E''}} + 1\), so the cardinal number of \(E'\) is one of the numbers \(2, 3, \ldots \nu\).

\Sp{Proof of} A. Each of the sets we have denoted by \(E_\nu\) is equivalent to none of its subsets. For if we assume that this holds for some \(\nu\), Theorem D gives the same result for the next number \(\nu + 1\).

But for \(\nu = 1\) we see at once that the set \(E_1 = (e_0, e_1)\) is not equivalent to any of its subsets, which here are \((e_0)\) and \((e_1)\).

Now take any two numbers \(\mu\) and \(\nu\) in the sequence \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots\) and suppose \(\mu\) comes earlier and \(\nu\) later. Then \(E_{\mu-1}\) is a subset of \(E_{\nu-1}\); hence \(E_{\mu-1}\) and \(E_{\nu-1}\) are not equivalent, and so their cardinal numbers \(\mu = \bar{\bar{E}}_{\mu-1}\) and \(\nu = \bar{\bar{E}}_{\nu-1}\) are not equal.

\Sp{Proof of} B. If the first of the two finite cardinal numbers \(\mu\) and \(\nu\) comes earlier and the second later, then \(\mu < \nu\). For if we consider the two sets \(M = E_{\mu-1}\) and \(N = E_{\nu-1}\), each of the two conditions in \Go{en-M46-s2}{§ 2} for \(\bar{\bar{M}} < \bar{\bar{N}}\) is satisfied. Condition 1) is satisfied because, by Theorem E, a subset of \(M = E_{\mu-1}\) can only have one of the cardinal numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \mu - 1\), and so by Theorem A cannot be equivalent to the set \(N = E_{\nu-1}\). Condition 2) is satisfied because here \(M\) itself is a part of \(N\).

\Sp{Proof of} C. Let \(\mathfrak{a}\) be a cardinal number smaller than \(\nu + 1\). By condition 2) of \Go{en-M46-s2}{§ 2} there is a subset of \(E_\nu\) with cardinal number \(\mathfrak{a}\). By Theorem E a subset of \(E_\nu\) can only have one of the cardinal numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu\).

Thus \(\mathfrak{a}\) is equal to one of the numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu\).

By Theorem B none of these is greater than \(\nu\).

Consequently there is no cardinal number \(\mathfrak{a}\) smaller than \(\nu + 1\) and greater than \(\nu\).~---

The following theorem will be important later:

F. \emph{“If \(K\) is any set of distinct finite cardinal numbers, there is a \(\varkappa_1\) among them that is smaller than the others and so is the smallest of all.”}

\NFolio{M46}{492}\Sp{Proof}. The set \(K\) either contains the number \(1\), in which case it is the smallest, \(\varkappa_1 = 1\); or it does not. In the latter case let \(J\) be the totality of \emph{all} the cardinal numbers in our sequence \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots\) that are smaller than every number in \(K\). If a number \(\nu\) belongs to \(J\), then all numbers \(< \nu\) belong to \(J\) as well. But \(J\) must have an element \(\nu_1\) such that \(\nu_1 + 1\), and hence all greater numbers, do not belong to \(J\), for otherwise \(J\) would include the totality of all finite numbers, though the numbers belonging to \(K\) are not in \(J\). So \(J\) is nothing other than the segment \((1,\penalty300  2,\penalty300  3,\penalty300  \ldots \nu_1)\). The number \(\nu_1 + 1 = \varkappa_1\) is necessarily an element of \(K\) and smaller than the others.

From F we infer:

G. \emph{“Every set \(K = \{\varkappa\}\) of distinct finite cardinal numbers can be put in the form of a sequence}
\[K = (\varkappa_1, \varkappa_2, \varkappa_3, \ldots)\]
\emph{such that}
\[\varkappa_1 < \varkappa_2 < \varkappa_3 \ldots.\text{”}\]

\Head{\SecMark{M46-s6}{§ 6. The Smallest Transfinite Cardinal Number, Aleph-Null}§ 6.}
\Head{The Smallest Transfinite Cardinal Number, Aleph-Null.}
Sets with a finite cardinal number are called \emph{‘finite sets’}; we will call all others \emph{‘transfinite sets’} and their cardinal numbers \emph{‘transfinite cardinal numbers’}.

The totality of \emph{all finite cardinal numbers \(\nu\)} gives us the most immediate example of a transfinite set. We call its cardinal number (\Go{en-M46-s1}{§ 1}) \emph{‘aleph-null’}, in symbols \(\aleph_0\), and so define
\[\aleph_0 = \overline{\overline{\{\nu\}}}. \tag{1}\]
That \(\aleph_0\) is a \emph{transfinite} number, that is, \emph{equal} to \emph{no finite} number \(\mu\), follows from the simple fact that when a new element \(e_0\) is added to the set \(\{\nu\}\), the union set \((\{\nu\}, e_0)\) is equivalent to the original set \(\{\nu\}\). For we can think of a one-to-one relation between the two, under which the element \(e_0\) of the first corresponds to the element \(1\) of the second, and the element \(\nu\) of the first to the element \(\nu + 1\) of the other. By \Go{en-M46-s3}{§ 3} we therefore have
\[\aleph_0 + 1 = \aleph_0. \tag{2}\]
But \Go{en-M46-s5}{§ 5} showed that \(\mu + 1\) always differs from \(\mu\), so \(\aleph_0\) is not equal to any finite number \(\mu\).

\emph{The number \(\aleph_0\) is greater than every finite number \(\mu\):}
\[\aleph_0 > \mu. \tag{3}\]
\NFolio{M46}{493}This follows in view of \Go{en-M46-s2}{§ 2}, since \(\mu = (\overline{\overline{1, 2, 3, \ldots \mu}})\), no part of the set \((1,\penalty300  2,\penalty300  3,\penalty300  \ldots \mu)\) is equivalent to the set \(\{\nu\}\), and \((1,\penalty300  2,\penalty300  3,\penalty300  \ldots \mu)\) is itself a part of \(\{\nu\}\).

On the other hand, \(\aleph_0\) is \emph{the smallest transfinite cardinal number.}

If \(\mathfrak{a}\) is any transfinite cardinal number different from \(\aleph_0\), then we always have
\[\aleph_0 < \mathfrak{a}. \tag{4}\]
This rests on the following theorems:

A. \emph{“Every transfinite set \(T\) has subsets with cardinal number \(\aleph_0\).”}

\Sp{Proof}. Once we have removed a finite number of elements \(t_1, t_2, \ldots t_{\nu-1}\) from \(T\) by some rule, it is always possible to take out a further element \(t_\nu\). The set \(\{t_\nu\}\), where \(\nu\) stands for any finite cardinal number, is a subset of \(T\) with cardinal number \(\aleph_0\), since \(\{t_\nu\} \sim \{\nu\}\) (\Go{en-M46-s1}{§ 1}).

B. \emph{“If \(S\) is a transfinite set with cardinal number \(\aleph_0\), and \(S_1\) is any transfinite subset of \(S\), then \(\bar{\bar{S}}_1 = \aleph_0\) as well.”}

\Sp{Proof}. We assume that \(S \sim \{\nu\}\). Given a law of correspondence between the two sets, denote by \(s_\nu\) the element of \(S\) that corresponds to the element \(\nu\) of \(\{\nu\}\); then
\[S = \{s_\nu\}.\]
The subset \(S_1\) of \(S\) consists of certain elements \(s_\varkappa\) of \(S\), and the totality of all the numbers \(\varkappa\) forms a transfinite part \(K\) of the set \(\{\nu\}\). By Theorem G, \Go{en-M46-s5}{§ 5}, the set \(K\) can be put in the form of a sequence
\[K = \{\varkappa_\nu\},\]
where
\[\varkappa_\nu < \varkappa_{\nu+1},\]
so we also have
\[S_1 = \{s_{\varkappa_\nu}\}.\]
It follows that \(S_1 \sim S\), and hence \(\bar{\bar{S}}_1 = \aleph_0\).~---

In view of \Go{en-M46-s2}{§ 2}, A and B give formula (4).

By adding \(1\) to both sides of (2) we infer that
\[\aleph_0 + 2 = \aleph_0 + 1 = \aleph_0,\]
and by repeating the same reasoning, that
\[\aleph_0 + \nu = \aleph_0. \tag{5}\]
But we also have
\[\aleph_0 + \aleph_0 = \aleph_0. \tag{6}\]
\NFolio{M46}{494}For by (1) of \Go{en-M46-s3}{§ 3}, \(\aleph_0 + \aleph_0\) is the cardinal number \((\overline{\overline{\{a_\nu\}, \{b_\nu\}}})\), since
\[\overline{\overline{\{a_\nu\}}} = \overline{\overline{\{b_\nu\}}} = \aleph_0.\]

Now we clearly have
\[\begin{gathered} \{\nu\} = (\{2\nu - 1\}, \{2\nu\}), \\ (\{2\nu - 1\}, \{2\nu\}) \sim (\{a_\nu\}, \{b_\nu\}), \end{gathered}\]
so
\[(\overline{\overline{\{a_\nu\}, \{b_\nu\}}}) = \overline{\overline{\{\nu\}}} = \aleph_0.\]
Equation (6) can also be written
\[\aleph_0 \cdot 2 = \aleph_0,\]
and by repeatedly adding \(\aleph_0\) to both sides we find that
\[\aleph_0 \cdot \nu = \nu \cdot \aleph_0 = \aleph_0. \tag{7}\]
But we also have
\[\aleph_0 \cdot \aleph_0 = \aleph_0. \tag{8}\]

\Sp{Proof}. By (6) of \Go{en-M46-s3}{§ 3}, \(\aleph_0 \cdot \aleph_0\) is the cardinal number of the set of bindings
\[\{(\mu, \nu)\},\]
where \(\mu\) and \(\nu\) are any two finite cardinal numbers chosen independently of each other. If \(\lambda\) also stands for an arbitrary finite cardinal number (so that \(\{\lambda\}\), \(\{\mu\}\), and \(\{\nu\}\) are only different notations for the same totality of all finite cardinal numbers), we have to show that
\[\{(\mu, \nu)\} \sim \{\lambda\}.\]
If we denote \(\mu + \nu\) by \(\varrho\), then \(\varrho\) takes all the numerical values \(2,\penalty300  3,\penalty300  4,\penalty300  \ldots\), and there are in all \(\varrho - 1\) elements \((\mu, \nu)\) for which \(\mu + \nu = \varrho\), namely these:
\[(1, \varrho - 1), (2, \varrho - 2), \ldots (\varrho - 1, 1).\]
In this order, imagine placing first the one element \((1, 1)\) for which \(\varrho = 2\), then the two elements for which \(\varrho = 3\), then the three elements for which \(\varrho = 4\), and so on. This gives us all the elements \((\mu, \nu)\) in the form of a single sequence:
\[(1, 1); \quad (1, 2), (2, 1); \quad (1, 3), (2, 2), (3, 1); \quad (1, 4), (2, 3), \ldots.\]
Here, as is easy to see, the element \((\mu, \nu)\) comes in the \(\lambda\)th place, where
\[\lambda = \mu + \frac{(\mu + \nu - 1)(\mu + \nu - 2)}{2}. \tag{9}\]
\(\lambda\) takes each numerical value \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots\) once; so by (9) there is a one-to-one relation between the two sets \(\{\lambda\}\) and \(\{(\mu, \nu)\}\).~---

\NFolio{M46}{495}Multiplying both sides of equation (8) by \(\aleph_0\) gives \(\aleph_0^3 = \aleph_0^2 = \aleph_0\), and repeated multiplication by \(\aleph_0\) gives the equation valid for every finite cardinal number \(\nu\):
\[\aleph_0^\nu = \aleph_0. \tag{10}\]

Theorems E and A of \Go{en-M46-s5}{§ 5} lead to the following theorem about \emph{finite} sets:

C. \emph{“No finite set \(E\) is equivalent to any of its subsets.”}

The following theorem for \emph{transfinite} sets stands in sharp contrast to this one:

D. \emph{“Every transfinite set \(T\) has subsets \(T_1\) equivalent to it.”}

\Sp{Proof}. By Theorem A of this section there is a subset \(S = \{t_\nu\}\) of \(T\) with cardinal number \(\aleph_0\). Let \(T = (S, U)\), so that \(U\) is made up of those elements of \(T\) that are different from the elements \(t_\nu\). If we set \(S_1 = \{t_{\nu+1}\}\), \(T_1 = (S_1, U)\), then \(T_1\) is a subset of \(T\), namely the one formed by leaving out the single element \(t_1\) from \(T\). Since \(S \sim S_1\) (Theorem B of this section) and \(U \sim U\), we also have (\Go{en-M46-s1}{§ 1}) \(T \sim T_1\).

These theorems, C and D, bring out most clearly the essential difference between finite and transfinite sets that was pointed out as early as 1877 in the \(84\)th volume of Crelle’s Journal, p. 242.

Now that we have introduced the smallest transfinite cardinal number \(\aleph_0\) and derived its most immediate properties, we face the question of the higher cardinal numbers and how they arise from \(\aleph_0\).

We will show that the transfinite cardinal numbers can be ordered by size, and that in this ordering they form a \emph{‘well-ordered set’} as the finite ones do, though in an extended sense.

From \(\aleph_0\) a definite law gives the \emph{next greater} cardinal number \(\aleph_1\), and from this the same law gives the \emph{next greater} \(\aleph_2\), and so it goes on.

But even the unlimited succession of cardinal numbers
\[\aleph_0, \aleph_1, \aleph_2, \ldots, \aleph_\nu, \ldots\]
does not exhaust the concept of the transfinite cardinal number. We will establish the existence of a cardinal number that we denote by \(\aleph_\omega\) and that proves to be the \emph{next greater} than \emph{all} the \(\aleph_\nu\). Just as \(\aleph_1\) arises from \(\aleph_0\), so there arises from this number a next greater \(\aleph_{\omega+1}\), and so it goes on without end.

\NFolio{M46}{496}For \emph{every transfinite cardinal number} \(\mathfrak{a}\) there is a \emph{next greater one,} which arises from it by a uniform law; but for every well-ordered set \(\{\mathfrak{a}\}\) of transfinite cardinal numbers \(\mathfrak{a}\) that ascends without end there is also a \emph{next greater one}, which arises from the set in a uniform way.

To give a rigorous foundation for this result, found in 1882 and stated in the short work “Grundlagen einer allgemeinen Mannigfaltigkeitslehre, Leipzig 1883,” as well as in vol. XXI of Math. Annalen, we use the so-called \emph{‘order types’}, whose theory we must first set out in the following sections.~---

\Head{\SecMark{M46-s7}{§ 7. The Order Types of Simply Ordered Sets}§ 7.}
\Head{The Order Types of Simply Ordered Sets.}
We call a set \(M\) \emph{‘simply ordered’} if there is a definite \emph{‘order of precedence’} among its elements \(m\) in which, of any two elements \(m_1\) and \(m_2\), one takes the \emph{‘lower’} and the other the \emph{‘higher’} rank, in such a way that if, of three elements \(m_1\), \(m_2\), and \(m_3\), say \(m_1\) is lower in rank than \(m_2\) and the latter lower than \(m_3\), then \(m_1\) is always lower in rank than \(m_3\).

We will express the relation between two elements \(m_1\) and \(m_2\) in which \(m_1\) has the lower rank and \(m_2\) the higher in the given order of precedence by the formulas
\[m_1 \prec m_2, \quad m_2 \succ m_1. \tag{1}\]
For example, any point set \(P\) defined on an infinite straight line is a simply ordered set if, of two points \(p_1\) and \(p_2\) belonging to it, we assign the lower rank to the one with the smaller coordinate (taking an origin and a positive direction as given).~---

It is clear that one and the same set can be ‘simply ordered’ by a great variety of laws. Take, for example, the set \(R\) of all positive rational numbers \(\frac{p}{q}\) (with \(p\) and \(q\) relatively prime) that are greater than \(0\) and smaller than \(1\). We have, to begin with, their ‘natural’ order of precedence by size. But we can also order them, for example, as follows (and in this ordering we will denote the set by \(R_0\)): of two numbers \(\frac{p_1}{q_1}\) and \(\frac{p_2}{q_2}\) for which the sums \(p_1 + q_1\) and \(p_2 + q_2\) have different values, the number with the smaller sum has the lower rank; if \(p_1 + q_1 = p_2 + q_2\), then the smaller of the two rational numbers ranks lower.

\NFolio{M46}{497}In this order of precedence, since only a finite number of distinct rational numbers \(\frac{p}{q}\) belong to any one value of \(p + q\), our set clearly has the form
\[R_0 = (r_1, r_2, \cdots, r_\nu, \cdots) = \left(\frac{1}{2}, \frac{1}{3}, \frac{1}{4}, \frac{2}{3}, \frac{1}{5}, \frac{1}{6}, \frac{2}{5}, \frac{3}{4}, \cdots\right),\]
where
\[r_\nu \prec r_{\nu+1}. \text{ --- }\]

So whenever we speak of a \emph{simply ordered} set \(M\), we take as given a \emph{definite order of precedence} of its elements in the sense just explained.~---

There are twofold, threefold, \(\nu\)-fold, and \(\mathfrak{a}\)-fold ordered sets, but for now we leave them out of our investigation. So let us use the shorter expression ‘ordered set’ in what follows, when what we mean is a ‘simply ordered set.’~---

Every ordered set \(M\) has a definite \emph{‘order type’}, or more briefly a definite \emph{‘type’}, which we will denote by
\[\bar{M}.\tag{2}\]
By this we mean \emph{the general concept that arises from \(M\) when we abstract only from the nature of the elements \(m\) but retain their order of precedence.}

Thus the order type \(\bar{M}\) is \emph{itself an ordered set}, whose elements are \emph{all ones}, with the same order of precedence among them as among the corresponding elements of \(M\) from which they arose by abstraction.

We call two ordered sets \(M\) and \(N\) \emph{‘similar’} if they can be put in one-to-one correspondence so that, whenever \(m_1\) and \(m_2\) are any two elements of \(M\) and \(n_1\) and \(n_2\) the corresponding elements of \(N\), the rank relation of \(m_1\) to \(m_2\) within \(M\) is always the same as that of \(n_1\) to \(n_2\) within \(N\). We call such a correspondence between similar sets a ‘mapping’ of them onto each other. In such a mapping, each subset \(M_1\) of \(M\) (which is clearly also an ordered set) corresponds to a similar subset \(N_1\) of \(N\).

We express the similarity of two ordered sets \(M\) and \(N\) by the formula
\[M \simeq N. \tag{3}\]

\emph{Every ordered set is similar to itself.}

\emph{If two ordered sets are similar to a third, they are also similar to each other.}

\NFolio{M46}{498}A little thought shows that \emph{two ordered sets have the same order type if and only if they are similar, so that of the two formulas}
\[\bar{M} = \bar{N}, \quad M \simeq N\tag{4}\]
\emph{each always follows from the other.}

If we also abstract from the order of precedence of the elements of an order type \(\bar{M}\), we get (\Go{en-M46-s1}{§ 1}) the cardinal number \(\bar{\bar{M}}\) of the ordered set \(M\), which is also the cardinal number of the order type \(\bar{M}\).

From \(\bar{M} = \bar{N}\) it always follows that \(\bar{\bar{M}} = \bar{\bar{N}}\), that is, ordered sets of the same type always have the same cardinality or cardinal number; the similarity of ordered sets always implies their equivalence. But two ordered sets can be equivalent without being similar.

We will use the lowercase letters of the Greek alphabet to denote order types.

If \(\alpha\) is an order type, then by
\[\bar{\alpha}\tag{5}\]
we mean the associated cardinal number.

The order types of finite simply ordered sets are of no special interest. For it is easy to see that all simply ordered sets of one and the same finite cardinal number \(\nu\) are similar to one another and so have one and the same type. The finite simple order types therefore obey the same laws as the finite cardinal numbers, and we may use the same symbols \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  \nu,\penalty300  \ldots\) for them, even though they are conceptually distinct from the cardinal numbers.

Things are quite different with \emph{transfinite order types;} for there are countlessly many distinct types of simply ordered sets of one and the same transfinite cardinal number, and their totality constitutes a separate \emph{‘class of types’}.

Each of these classes of types is thus determined by the transfinite cardinal number \(\mathfrak{a}\) common to all the individual types in the class; we therefore call it, briefly, the class of types \([\mathfrak{a}]\).

The one that naturally presents itself first, and whose full investigation must therefore also be the next specific aim of transfinite set theory, is the class of types \([\aleph_0]\), which includes all types with the smallest transfinite cardinal number \(\aleph_0\).

We must distinguish the cardinal number \(\mathfrak{a}\) that \emph{determines} the class of types \([\mathfrak{a}]\) from the cardinal number \(\mathfrak{a}'\) that \emph{in turn} \NFolio{M46}{499}\emph{is determined by the class of types \([\mathfrak{a}]\);} this is the cardinal number that (\Go{en-M46-s1}{§ 1}) belongs to the class of types \([\mathfrak{a}]\) insofar as it forms a \emph{well-defined set} \emph{whose elements are all the types \(\alpha\) with cardinal number \(\mathfrak{a}\).} We will see that \(\mathfrak{a}'\) is different from \(\mathfrak{a}\) and in fact always greater than \(\mathfrak{a}\).~---

If all the rank relations among the elements of an ordered set \(M\) are reversed, so that every ‘lower’ becomes a ‘higher’ and every ‘higher’ a ‘lower,’ we again get an ordered set, which we denote by
\[{}^{*}M\tag{6}\]
and call the \emph{‘inverse’} of \(M\).

When \(\alpha = \bar{M}\), we denote the order type of \({}^{*}M\) by
\[{}^{*}\alpha. \tag{7}\]
It may happen that \({}^{*}\alpha = \alpha\), as for example with the finite types, or with the type of the set \(R\) of all rational numbers greater than \(0\) and smaller than \(1\) in their natural order of precedence, a type we will study under the designation \(\eta\).

We note further that two similar ordered sets can be mapped onto each other either in just one way or in several ways. In the first case the type in question is similar to itself in only one way, in the other in several ways.

Thus not only all the finite types but also the types of transfinite ‘well-ordered sets,’ which will occupy us later and which we call transfinite ordinal numbers, admit just one mapping onto themselves. By contrast, the type \(\eta\) mentioned above is similar to itself in countlessly many ways.

We want to make this difference clear with two simple examples.

By \(\omega\) we mean the type of a well-ordered set
\[(e_1, e_2, \ldots, e_\nu, \ldots),\]
in which
\[e_\nu \prec e_{\nu+1}\]
and where \(\nu\) ranges over all finite cardinal numbers.

Another well-ordered set
\[(f_1, f_2, \ldots, f_\nu, \ldots)\]
with the condition
\[f_\nu \prec f_{\nu+1}\]
and of the same type \(\omega\) can clearly be ‘mapped’ onto the first only by taking \(e_\nu\) and \(f_\nu\) as corresponding elements. For in the mapping the lowest-ranking element \(e_1\) of the first must be put in correspondence with the lowest element \(f_1\) of the second, the next in rank after \(e_1\), namely \(e_2\), with the next after \(f_1\), namely \(f_2\), and so on.

\NFolio{M46}{500}Any other one-to-one correspondence between the two equivalent sets \(\{e_\nu\}\) and \(\{f_\nu\}\) is not a ‘mapping’ in the sense we specified above for the theory of types.

Take instead an ordered set of the form
\[\{e_{\nu'}\},\]
where \(\nu'\) ranges over all the positive and negative finite whole numbers together with \(0\), and where we likewise have
\[e_{\nu'} \prec e_{\nu'+1}.\]

This set has no element lowest in rank and no highest element. By the definition of the sum to be given in \Go{en-M46-s8}{§ 8}, its type is
\[{}^{*}\omega + \omega.\]
It is similar to itself in countlessly many ways.

For if we consider a set of the same type
\[\{f_{\nu'}\},\]
where
\[f_{\nu'} \prec f_{\nu'+1},\]
the two ordered sets can be mapped onto each other so that, with \(\nu_0'\) standing for a fixed one of the numbers \(\nu'\), the element \(e_{\nu'}\) of the first corresponds to the element \(f_{\nu_0'+\nu'}\) of the second. Since the choice of \(\nu_0'\) is arbitrary, we have infinitely many mappings here.

The concept of “order type” developed here, when extended in the same way to “multiply ordered sets,” embraces, alongside the concept of “cardinal number or cardinality” introduced in \Go{en-M46-s1}{§ 1}, everything “numerical” that can be thought of at all, and in this sense admits no further generalization. There is nothing arbitrary in it; it is the natural extension of the concept of number. \emph{It deserves special emphasis that the criterion for equality} (4) \emph{follows with absolute necessity from the concept of order type and therefore admits no alteration whatsoever.} Failure to recognize this is the chief cause of the serious errors in Mr. G. Veronese’s work “Grundzüge der Geometrie” (German translation by A. Schepp, Leipzig 1894).

There, on p. 30, the “enumeral or number of an ordered group” is defined in complete agreement with what we called the “order type of a simply ordered set.” (Zur Lehre vom Transfiniten, Halle 1890, pp. 68--75, reprint from the Ztschr. f. Philos. u. philos. Kritik, 1887).

\NFolio{M46}{501}But Mr. V. thinks he must add something to the criterion for equality. He says on p. 31: “Numbers whose units correspond uniquely and in the same order \emph{and of which one is neither a part of the other nor equal to a part of the other} are equal.”\Fn{In the original Italian edition (p. 27) this passage reads, word for word: “Numeri le unità dei quali si corrispondono univocamente e nel medesimo ordine, e di cui l'uno non è parte o uguale ad una parte dell' altro, sono uguali.”\Qm{183}}\Qt{183}{“Numbers whose units correspond uniquely and in the same order, and of which one is neither a part of the other nor equal to a part of the other, are equal.”}

This definition of equality contains a \emph{circle} and so becomes \emph{nonsense.}

What, then, does \emph{“not equal to a part of the other”} mean in his addition?

To answer this question we must first of all know when two numbers are equal or unequal. \emph{His definition of equality, then,} (quite apart from its arbitrariness) \emph{presupposes a definition of equality, which in turn presupposes a definition of equality that requires us to know all over again what is equal and unequal, and so on and so on, in infinitum.}

Now that Mr. V. has in this way, so to speak, \emph{voluntarily given up} the indispensable foundation for comparing numbers, we need not be surprised at the lawlessness with which he goes on to operate with his pseudotransfinite numbers and ascribes to them properties they cannot have for the simple reason that the numbers themselves, in the form he has contrived for them, have no existence at all except on paper. This also explains the striking resemblance his number constructions bear to Fontenelle’s utterly absurd “infinite numbers” in his “Géométrie de L'Infini, Paris 1727.”

Recently Mr. W. Killing, too, has voiced his misgivings about the foundation of Veronese’s book in the “Index lectionum” of the Academy in Münster (for 1895--96), and for that we owe him thanks.

\Head{\SecMark{M46-s8}{§ 8. Addition and Multiplication of Order Types}§ 8.}
\Head{Addition and Multiplication of Order Types.}
The union set \((M, N)\) of two sets \(M\) and \(N\), if the latter are ordered, can itself be viewed as an ordered set. In it the rank relations among the elements of \(M\), and likewise those among the elements of \(N\), remain as they were in \(M\) and \(N\), but all elements of \(M\) have lower rank than all elements of \(N\). If \(M'\) and \(N'\) are two other ordered sets, \(M \simeq M'\), \(N \simeq N'\), \NFolio{M46}{502}then \((M, N) \simeq (M', N')\) as well. Thus the order type of \((M, N)\) depends only on the order types \(\bar{M} = \alpha\), \(\bar{N} = \beta\); so we define:
\[\alpha + \beta = \overline{(M, N)}. \tag{1}\]
In the sum \(\alpha + \beta\), \(\alpha\) is called the \emph{‘augend’} and \(\beta\) the \emph{‘addend’}.

For any three types we can easily prove the associative law
\[\alpha + (\beta + \gamma) = (\alpha + \beta) + \gamma. \tag{2}\]
The commutative law, on the other hand, does not in general hold for addition of types. We can already see this in the following simple example.

If \(\omega\) is, as already mentioned in \Go{en-M46-s7}{§ 7}, the type of the well-ordered set
\[E = (e_1, e_2, \ldots, e_\nu, \ldots), \quad e_\nu \prec e_{\nu+1},\]
then \(1 + \omega\) is not equal to \(\omega + 1\).

For if \(f\) is a new element, by (1) we have
\[\begin{gathered} 1 + \omega = \overline{(f, E)}, \\ \omega + 1 = \overline{(E, f)}. \end{gathered}\]

But the set
\[(f, E) = (f, e_1, e_2, \ldots, e_\nu, \ldots)\]
is similar to the set \(E\), hence
\[1 + \omega = \omega.\]

The sets \(E\) and \((E, f)\), on the other hand, are not similar, because the first has no term highest in rank, while the second has the highest term \(f\). So \(\omega + 1\) is different from \(\omega = 1 + \omega\).

From two ordered sets \(M\) and \(N\) with types \(\alpha\) and \(\beta\) we can construct an ordered set \(S\) by substituting for each element \(n\) in \(N\) an ordered set \(M_n\) of the same type \(\alpha\) as \(M\), so that
\[\bar{M}_n = \alpha, \tag{3}\]
and imposing the following conditions on the order of precedence in
\[S = \{M_n\}:\tag{4}\]

1) any two elements of \(S\) that belong to one and the same set \(M_n\) keep the same rank relation in \(S\) as in \(M_n\),

2) any two elements of \(S\) that belong to two different sets \(M_{n_1}\) and \(M_{n_2}\) are given in \(S\) the rank relation that \(n_1\) and \(n_2\) have in \(N\).

The order type of \(S\) depends, as is easy to see, only on the types \(\alpha\) and \(\beta\); we define:
\[\alpha \cdot \beta = \bar{S}. \tag{5}\]
\NFolio{M46}{503}In this product \(\alpha\) is called the \emph{‘multiplicand’} and \(\beta\) the \emph{‘multiplier’}.

Given any \emph{mapping} of \(M\) onto \(M_n\), let \(m_n\) be the element of \(M_n\) that corresponds to the element \(m\) of \(M\).

We can then also write
\[S = \{m_n\}. \tag{6}\]

If we add a third ordered set \(P = \{p\}\) with order type \(\bar{P} = \gamma\), then by (5) we have
\[\begin{gathered} \alpha \cdot \beta = \overline{\{m_n\}}, \quad \beta \cdot \gamma = \overline{\{n_p\}}, \quad (\alpha \cdot \beta) \cdot \gamma = \overline{\{(m_n)_p\}}, \\ \alpha \cdot (\beta \cdot \gamma) = \overline{\{m_{(n_p)}\}}. \end{gathered}\]
But the two ordered sets \(\{(m_n)_p\}\) and \(\{m_{(n_p)}\}\) are similar and are mapped onto each other by taking their elements \((m_n)_p\) and \(m_{(n_p)}\) as corresponding.

Thus for three types \(\alpha\), \(\beta\), and \(\gamma\) we have the \emph{associative law}
\[(\alpha \cdot \beta) \cdot \gamma = \alpha \cdot (\beta \cdot \gamma). \tag{7}\]
From (1) and (5) the \emph{distributive law}
\[\alpha \cdot (\beta + \gamma) = \alpha \cdot \beta + \alpha \cdot \gamma\tag{8}\]
also follows easily, but only in this form, in which \emph{the factor with two terms serves as the multiplier}.

By contrast, for types the \emph{commutative law} does not hold in general for multiplication any more than for addition.

For example, \(2 . \omega\) and \(\omega . 2\) are different types. For by (5)
\[2 . \omega = \overline{(e_1, f_1; e_2, f_2; \ldots; e_\nu, f_\nu; \ldots)} = \omega;\]
on the other hand,
\[\omega \cdot 2 = \overline{(e_1, e_2, \ldots, e_\nu, \ldots; f_1, f_2, \ldots, f_\nu, \ldots)}\]
is clearly different from \(\omega\).

If we compare the definitions of the elementary operations for cardinal numbers given in \Go{en-M46-s3}{§ 3} with those set out here for order types, we easily see that the cardinal number of the sum of two types is equal to the sum of the cardinal numbers of the individual types, and that the cardinal number of the product of two types is equal to the product of the cardinal numbers of the individual types.

Thus every equation between order types that arises from the two elementary operations remains true if we replace all the types in it by their cardinal numbers.

\NFolio{M46}{504}\Head{\SecMark{M46-s9}{§ 9. The Order Type η of the Set R of All Rational Numbers Greater Than 0 and Less Than 1, in Their Natural Order of Precedence}§ 9.}
\Head{The Order Type \(\eta\) of the Set \(R\) of All Rational Numbers Greater Than \(0\) and Less Than \(1\), in Their Natural Order of Precedence.}
By \(R\) we mean, as in \Go{en-M46-s7}{§ 7}, the system of all rational numbers \(\frac{p}{q}\) (with \(p\) and \(q\) understood to be relatively prime) that are \(> 0\) and \(< 1\), \emph{in their natural order of precedence}, where the magnitude of the number determines its rank. We denote the order type of \(R\) by \(\eta\):
\[\eta = \bar{R}. \tag{1}\]
But there we also put the same set into a different order of precedence, in which we call it \(R_0\). Here rank is determined first by the magnitude of \(p + q\), and second, among rational numbers for which \(p + q\) has the same value, by the magnitude of \(\frac{p}{q}\) itself. \(R_0\) has the form of a well-ordered set of type \(\omega\):
\[R_0 = (r_1, r_2, \ldots, r_\nu, \ldots), \text{ where } r_\nu \prec r_{\nu+1}, \tag{2}\]
\[\bar{R}_0 = \omega. \tag{3}\]
Since \(R\) and \(R_0\) differ only in the order of precedence of their elements, they have the same cardinal number; and since obviously \(\bar{\bar{R}}_0 = \aleph_0\), we also have
\[\bar{\bar{R}} = \bar{\eta} = \aleph_0. \tag{4}\]
Thus the type \(\eta\) belongs to the class of types \([\aleph_0]\).

Second, we note that \(R\) has neither a lowest nor a highest element in rank.

Third, \(R\) has the property that \emph{between} any two of its elements there lie others in rank; we express this property by saying: \emph{\(R\) is ‘everywhere dense’}.

We will now show that these three characteristic marks determine the type \(\eta\) of \(R\), so that the following theorem holds:

“If a simply ordered set \(M\) satisfies the three conditions:

1) \(\bar{\bar{M}} = \aleph_0\).

2) \(M\) has no lowest and no highest element in rank.

3) \(M\) is everywhere dense, then the order type of \(M\) is \(\eta\):
\[\bar{M} = \eta.\text{”}\]

\Sp{Proof}. By condition 1), \(M\) can be put in the form \NFolio{M46}{505}of a well-ordered set of type \(\omega\); when we take it in this form, we denote \(M\) by \(M_0\) and write
\[M_0 = (m_1, m_2, \ldots, m_\nu, \ldots). \tag{5}\]

We must now show that
\[M \simeq R. \tag{6}\]
That is, we must prove that \(M\) can be \emph{mapped} onto \(R\) so that the relation in rank between any two elements in \(M\) is the same as that between the two corresponding elements in \(R\).

Let the element \(r_1\) in \(R\) be put into correspondence with the element \(m_1\) in \(M\).

\(r_2\) stands in a definite relation in rank to \(r_1\) in \(R\). By condition 2), there are countlessly many elements \(m_\nu\) of \(M\) that stand in the same relation in rank to \(m_1\) in \(M\) as \(r_2\) does to \(r_1\) in \(R\); \emph{from among them} we choose the one with the smallest index in \(M_0\), call it \(m_{\iota_2}\), and put it into correspondence with \(r_2\).

In \(R\), \(r_3\) stands in definite relations in rank to \(r_1\) and \(r_2\). By conditions 2) and 3), there are countlessly many elements \(m_\nu\) of \(M\) that stand in the same relations in rank to \(m_1\) and \(m_{\iota_2}\) in \(M\) as \(r_3\) does to \(r_1\) and \(r_2\) in \(R\). We choose the one with the smallest index in \(M_0\), call it \(m_{\iota_3}\), and put it into correspondence with \(r_3\).

We let the process of putting elements into correspondence continue by this law: if the \(\nu\) elements
\[r_1, r_2, r_3, \ldots, r_\nu\]
of \(R\) have been assigned definite elements
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_\nu}\]
of \(M\) as images, and these stand in the same relations in rank to one another in \(M\) as the corresponding elements in \(R\), then we assign as the image of the element \(r_{\nu+1}\) of \(R\) the element \(m_{\iota_{\nu+1}}\) of \(M\) with the smallest index in \(M_0\) among those that stand in the same relations in rank to
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_\nu}\]
in \(M\) as \(r_{\nu+1}\) does to \(r_1,\penalty300  r_2,\penalty300  \ldots,\penalty300  r_\nu\) in \(R\).

In this way we have assigned definite elements \(m_{\iota_\nu}\) of \(M\) as images to \emph{all} the elements \(r_\nu\) of \(R\), and the elements \(m_{\iota_\nu}\) have the same order of precedence in \(M\) as the corresponding elements \(r_\nu\) in \(R\).

But we still have to show that the elements \(m_{\iota_\nu}\) include \emph{all the elements \(m_\nu\) of \(M\)}, or, what is the same thing, that the sequence
\[1, \iota_2, \iota_3, \ldots, \iota_\nu, \ldots\]
\NFolio{M46}{506}is just a \emph{permutation} of the sequence
\[1, 2, 3, \ldots, \nu, \ldots.\]

We prove this by \emph{complete induction}, by showing that \emph{if} the elements \(m_1,\penalty300  m_2,\penalty300  \ldots,\penalty300  m_\nu\) occur in the mapping, \emph{then the same is true of the next element \(m_{\nu+1}\).}

Let \(\lambda\) be large enough that among the elements
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_\lambda}\]
we find the elements
\[m_1, m_2, \ldots, m_\nu\]
(which are assumed to occur in the mapping). The element \(m_{\nu+1}\) may already be among them; then \(m_{\nu+1}\) occurs in the mapping.

\emph{But if \(m_{\nu+1}\) is not among the elements}
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_\lambda},\]
it has a definite position in rank relative to these elements in \(M\); countlessly many elements of \(R\) have the same position in rank relative to \(r_1,\penalty300  r_2,\penalty300  \ldots,\penalty300  r_\lambda\) in \(R\), and of these let \(r_{\lambda+\sigma}\) be the one with the smallest index in \(R_0\).

Then, as is easy to see, \(m_{\nu+1}\) also has the same position in rank relative to
\[m_1, m_{\iota_2}, m_{\iota_3}, \ldots, m_{\iota_{\lambda+\sigma-1}}\]
in \(M\) as \(r_{\lambda+\sigma}\) has relative to
\[r_1, r_2, \ldots, r_{\lambda+\sigma-1}\]
in \(R\). Since \(m_1,\penalty300  m_2,\penalty300  \ldots,\penalty300  m_\nu\) have already occurred in the mapping, \(m_{\nu+1}\) is the element with the smallest index in \(M_0\) that has this position in rank relative to
\[m_1, m_{\iota_2}, \ldots, m_{\iota_{\lambda+\sigma-1}}.\]
Thus by our law of correspondence
\[m_{\iota_{\lambda+\sigma}} = m_{\nu+1}.\]

So in this case too the element \(m_{\nu+1}\) occurs in the mapping, and the element of \(R\) that corresponds to it is \(r_{\lambda+\sigma}\).

We thus see that our way of putting the elements into correspondence maps \emph{the whole set \(M\)} onto \emph{the whole set \(R\)}; \(M\) and \(R\) are similar sets, which was to be proved.

\ShortRule
The theorem just proved gives, for example, the following:

\NFolio{M46}{507}“\(\eta\) is the order type of the set of all negative and positive rational numbers, including zero, in their natural order of precedence.”

“\(\eta\) is the order type of the set of all rational numbers greater than \(a\) and less than \(b\), in their natural order of precedence, where \(a\) and \(b\) are any two real numbers, \(a < b\).”

“\(\eta\) is the order type of the set of all real algebraic numbers in their natural order of precedence.”

“\(\eta\) is the order type of the set of all real algebraic numbers greater than \(a\) and less than \(b\), in their natural order of precedence, where \(a\) and \(b\) are any two real numbers, \(a < b\).”

For all these ordered sets satisfy the three conditions that our theorem requires of \(M\) (see Crelle's Journal, \Go{en-f-C77-258}{vol. 77, p. 258}).

If we further consider, following the definitions in \Go{en-M46-s8}{§ 8}, sets of types \(\eta + \eta\), \(\eta\eta\), \((1 + \eta)\eta\), \((\eta + 1)\eta\), \((1 + \eta + 1)\eta\), we find that they too satisfy those three conditions. We thus have the theorems:
\[\eta + \eta = \eta, \tag{7}\]
\[\eta\eta = \eta, \tag{8}\]
\[(1 + \eta)\eta = \eta, \tag{9}\]
\[(\eta + 1)\eta = \eta, \tag{10}\]
\[(1 + \eta + 1)\eta = \eta. \tag{11}\]

Repeated use of (7) and (8) gives, for every finite number \(\nu\):
\[\eta \cdot \nu = \eta, \tag{12}\]
\[\eta^\nu = \eta. \tag{13}\]
By contrast, as is easy to see, for \(\nu > 1\) the types \(1 + \eta\), \(\eta + 1\), \(\nu \cdot \eta\), \(1 + \eta + 1\) are distinct both from one another and from \(\eta\). On the other hand, we have
\[\eta + 1 + \eta = \eta, \tag{14}\]
whereas \(\eta + \nu + \eta\) for \(\nu > 1\) differs from \(\eta\).

Finally, we should emphasize that
\[{}^{*}\eta = \eta. \tag{15}\]

\NFolio{M46}{508}\Head{\SecMark{M46-s10}{§ 10. The Fundamental Sequences Contained in a Transfinite Ordered Set}§ 10.}
\Head{The Fundamental Sequences Contained in a Transfinite Ordered Set.}
Take any simply ordered transfinite set \(M\). Every subset of \(M\) is itself an ordered set. For the study of the type \(\bar{M}\), the subsets of \(M\) that have types \(\omega\) and \({}^{*}\omega\) seem especially valuable. We call them \emph{‘fundamental sequences of the first order contained in \(M\)’}, the former (of type \(\omega\)) \emph{‘ascending’}, the latter (of type \({}^{*}\omega\)) \emph{‘descending’}.

Since we restrict our attention to fundamental sequences of the \emph{first order} (those of \emph{higher order} will also come into play in later investigations), we will call them simply \emph{‘fundamental sequences’} here.

An ‘ascending fundamental sequence’ thus has the form
\[\{a_\nu\}, \text{ where } a_\nu \prec a_{\nu+1}; \tag{1}\]
a ‘descending fundamental sequence’ has the form
\[\{b_\nu\}, \text{ where } b_\nu \succ b_{\nu+1}. \tag{2}\]
Throughout our discussion \(\nu\) (as well as \(\varkappa, \lambda, \mu\)) denotes an arbitrary finite cardinal number, or else a finite type or a finite ordinal number.

We call two ascending fundamental sequences \(\{a_\nu\}\) and \(\{a_\nu'\}\) contained in \(M\) \emph{‘coherent’}, in symbols
\[\{a_\nu\} \parallel \{a_\nu'\}, \tag{3}\]
if for every element \(a_\nu\) there are elements \(a_\lambda'\) such that
\[a_\nu \prec a_\lambda',\]
and for every element \(a_\nu'\) there are elements \(a_\mu\) such that
\[a_\nu' \prec a_\mu.\]

Two descending fundamental sequences \(\{b_\nu\}\) and \(\{b_\nu'\}\) contained in \(M\) are called \emph{‘coherent’}, in symbols
\[\{b_\nu\} \parallel \{b_\nu'\}, \tag{4}\]
if for every element \(b_\nu\) there are elements \(b_\lambda'\) such that
\[b_\nu \succ b_\lambda',\]
and for every element \(b_\nu'\) there are elements \(b_\mu\) such that
\[b_\nu' \succ b_\mu.\]

We call an ascending fundamental sequence \(\{a_\nu\}\) and a descending one \(\{b_\nu\}\) \emph{‘coherent’}, in symbols \NFolio{M46}{509}\[\{a_\nu\} \parallel \{b_\nu\}, \tag{5}\]
if 1) for all \(\nu\) and \(\mu\),
\[a_\nu \prec b_\mu,\]
and 2) there is \emph{at most one} element \(m_0\) in \(M\) (so either just one or none at all) such that for all \(\nu\),
\[a_\nu \prec m_0 \prec b_\nu.\]

The following theorems then hold:

A. \emph{“If two fundamental sequences are coherent with a third, then they are also coherent with each other.”}

B. \emph{“Two fundamental sequences running in the same direction, one of which is a subset of the other, are always coherent.”}

If there is an element \(m_0\) in \(M\) that stands in such a position relative to the ascending fundamental sequence \(\{a_\nu\}\) that

1) for every \(\nu\),
\[a_\nu \prec m_0,\]

2) for every element \(m\) of \(M\) that is \(\prec m_0\), there is a certain number \(\nu_0\) such that
\[a_\nu \succ m, \text{ for } \nu \eqqgtr \nu_0,\]
we will call \(m_0\) a \emph{‘limit element of \(\{a_\nu\}\) in \(M\)’} and at the same time a \emph{‘principal element of \(M\)’}.

Likewise we call \(m_0\) a \emph{‘principal element of \(M\)’} and at the same time a \emph{‘limit element of \(\{b_\nu\}\) in \(M\)’} if the following conditions are satisfied:

1) for every \(\nu\),
\[b_\nu \succ m_0,\]

2) for every element \(m\) of \(M\) that is \(\succ m_0\), there is a certain number \(\nu_0\) such that
\[b_\nu \prec m, \text{ for } \nu \eqqgtr \nu_0.\]

A fundamental sequence can \emph{never have more than one} limit element in \(M\); but in general \(M\) has many principal elements.

We can verify the following theorems:

C. \emph{“If a fundamental sequence has a limit element in \(M\), then all fundamental sequences coherent with it have the same limit element in \(M\).”}

D. \emph{“If two fundamental sequences (running in the same direction or in opposite directions) have one and the same limit element in \(M\), then they are coherent.”}

If \(M\) and \(M'\) are two similar ordered sets, so that
\[\bar{M} = \overline{M'}, \tag{6}\]
and we take \emph{any mapping} of the two sets, then, as is easy to see, the following theorems hold:

\NFolio{M46}{510}E. \emph{“Every fundamental sequence in \(M\) has a fundamental sequence in \(M'\) as its image, and conversely; each ascending sequence corresponds to an ascending sequence, each descending sequence to a descending sequence; coherent fundamental sequences in \(M\) have coherent fundamental sequences in \(M'\) as their images, and conversely.”}

F. \emph{“If a fundamental sequence in \(M\) has a limit element in \(M\), then the corresponding fundamental sequence in \(M'\) also has a limit element in \(M'\), and conversely; under the mapping the two limit elements are images of each other.”}

G. \emph{“The principal elements of \(M\) have principal elements of \(M'\) as their images, and conversely.”}

If a set \(M\) consists entirely of principal elements, so that every one of its elements is a principal element, we call it a \emph{‘set dense in itself’}.

If every fundamental sequence in \(M\) has a limit element in \(M\), we call \(M\) a \emph{‘closed set’}.

A set that is both ‘dense in itself’ and ‘closed’ is to be called a \emph{‘perfect set’}.

If a set has one of these three predicates, every similar set has the same predicate; we can therefore ascribe the same predicates to the corresponding order types as well. Thus there are \emph{‘types dense in themselves’}, \emph{‘closed types’}, \emph{‘perfect types’}, and likewise \emph{‘everywhere dense types’} (\Go{en-M46-s9}{§ 9}).

For example, \(\eta\) is a type ‘dense in itself’; as shown in \Go{en-M46-s9}{§ 9}, it is also ‘everywhere dense’, but not ‘closed’.

\(\omega\) and \({}^{*}\omega\) have no principal elements (principal ones); by contrast, \(\omega + \nu\) and \(\nu + {}^{*}\omega\) have one principal element each and are ‘closed’ types.

The type \(\omega \cdot 3\) has two principal elements but is not ‘closed’; the type \(\omega \cdot 3 + \nu\) has three principal elements and is ‘closed’.

\Head{\SecMark{M46-s11}{§ 11. The Order Type θ of the Linear Continuum X}§ 11.}
\Head{The Order Type \(\theta\) of the Linear Continuum \(X\).}
We turn to the study of the order type of the set \(X = \{x\}\) of all real numbers \(x\) that are \(\geqq 0\) and \(\leqq 1\), in their natural order of precedence, so that for any two of its elements \(x\) and \(x'\) we have
\[x \prec x', \text{ if } x < x'. \tag{1}\]
We denote this type as follows:
\[\bar{X} = \theta. \tag{1}\]

\NFolio{M46}{511}From the elementary theory of rational and irrational numbers we know that every fundamental sequence \(\{x_\nu\}\) in \(X\) has a limit element \(x_0\) in \(X\) and, conversely, that every element \(x\) of \(X\) is a limit element of coherent fundamental sequences in \(X\). Thus \(X\) is a \emph{‘perfect set’}, and \(\theta\) is a \emph{‘perfect type’}.

But this does not yet characterize \(\theta\) sufficiently. We must also consider the following property of \(X\):

\(X\) \emph{contains} the set \(R\) of order type \(\eta\) studied in \Go{en-M46-s9}{§ 9} as a subset, and \emph{in particular in such a way that between any two elements \(x_0\)} and \(x_1\) of \(X\) there lie elements of \(R\) in rank.

We will now show that \emph{these characteristic marks taken together} completely characterize the order type \(\theta\) of the linear continuum \(X\), so that the following theorem holds:

\emph{“If an ordered set \(M\) is such that} 1) \emph{it is ‘perfect’,} 2) \emph{it contains a set \(S\) with cardinal number \(\bar{\bar{S}} = \aleph_0\), which stands in such a relation to \(M\) that between any two elements \(m_0\) and \(m_1\) of \(M\) there lie elements of \(S\) in rank, then \(\bar{M} = \theta\).”}

\Sp{Proof}. If \(S\) had a lowest or a highest element, then by 2) they would have the same character as elements of \(M\); we could then remove them from \(S\) without this set losing the relation to \(M\) expressed in 2).

We therefore assume from the outset that \(S\) has no lowest and no highest element; by \Go{en-M46-s9}{§ 9}, \(S\) then has the order type \(\eta\).

For since \(S\) is a part of \(M\), by 2) there must be other elements of \(S\) between any two elements \(s_0\) and \(s_1\) of \(S\) in rank. Moreover, by 2) we have \(\bar{\bar{S}} = \aleph_0\).

The two sets \(S\) and \(R\) are therefore \emph{‘similar’} to each other,
\[S \simeq R. \tag{2}\]
We take any \emph{‘mapping’} of \(R\) onto \(S\) and claim that it also gives a definite \emph{‘mapping’} of \(X\) onto \(M\), as follows:

Let all the elements of \(X\) that also belong to the set \(R\) correspond as images to those elements of \(M\) that are also elements of \(S\) and that correspond to those elements of \(R\) under the assumed mapping of \(R\) onto \(S\).

But if \(x_0\) is an element of \(X\) that does not belong to \(R\), it can be taken as the limit element of a fundamental sequence \(\{x_\nu\}\) contained in \(X\). We can replace this sequence by a coherent fundamental sequence \(\{r_{\varkappa_\nu}\}\) contained in \(R\). The \NFolio{M46}{512}latter has as its image a fundamental sequence \(\{s_{\lambda_\nu}\}\) in \(S\) and \(M\), which by 1) has as its limit an element \(m_0\) in \(M\) that does not belong to \(S\) (F, \Go{en-M46-s10}{§ 10}). Let this element \(m_0\) in \(M\) (which remains the same if, in place of the fundamental sequences \(\{x_\nu\}\) and \(\{r_{\varkappa_\nu}\}\), we take others with the same limit element \(x_0\) in \(X\) [E, C, D, \Go{en-M46-s10}{§ 10}]) be the image of \(x_0\) in \(X\). Conversely, to each element \(m_0\) of \(M\) that does not occur in \(S\) there corresponds a uniquely determined element \(x_0\) of \(X\) that does not belong to \(R\) and of which \(m_0\) is the image.

We have thus established a one-to-one relation between \(X\) and \(M\), and we must show that it gives a ‘mapping’ of these sets.

This holds from the outset for those elements of \(X\) and \(M\) that also belong to the sets \(R\) and \(S\), respectively.

Let us compare an element \(r\) of \(R\) with an element \(x_0\) of \(X\) not belonging to \(R\); let the corresponding elements of \(M\) be \(s\) and \(m_0\).

If \(r < x_0\), there is an ascending fundamental sequence \(\{r_{\varkappa_\nu}\}\) with limit element \(x_0\), and from a certain \(\nu_0\) onward we have
\[r < r_{\varkappa_\nu} \text{ for } \nu \eqqgtr \nu_0.\]
The image of \(\{r_{\varkappa_\nu}\}\) in \(M\) is an ascending fundamental sequence \(\{s_{\lambda_\nu}\}\) with limit element \(m_0\) in \(M\), and we have (\Go{en-M46-s10}{§ 10}), first, \(s_{\lambda_\nu} \prec m_0\) for every \(\nu\), and on the other hand \(s \prec s_{\lambda_\nu}\) for \(\nu \eqqgtr \nu_0\); hence (\Go{en-M46-s7}{§ 7}) \(s \prec m_0\).

If \(r > x_0\), we conclude similarly that \(s \succ m_0\).

Finally, take two elements \(x_0\) and \(x_0'\) not belonging to \(R\) and the elements \(m_0\) and \(m_0'\) corresponding to them in \(M\). The same sort of reasoning shows that if \(x_0 < x_0'\), then \(m_0 \prec m_0'\).

This completes the proof of the similarity of \(X\) and \(M\), and so
\[\bar{M} = \theta.\]

\Sp{Halle}, March 1895.

\UnitStart{R95}{1}{1895b. On Transfinite Numbers}{1}
\Source{Rivista di Matematica 5 (1895), pp. 104–109}
\NFolio{R95}{104}\ChapTitle{On Transfinite Numbers}
\Center{\emph{Extract from a letter from Georg Cantor to G. Vivanti} - December \(13\)th, 1893}
\(\ldots\) Today I want to turn to those older authors, because you write that in your view “the orders at which functions become infinite give rise to a class of one-dimensional magnitudes that includes infinitely small and infinitely large elements.”

And you add: “There is therefore no doubt that your [i.e. my] claims cannot apply to the most general concept of magnitude, etc.”

Now let us see whether I really have sinned against the \emph{most general concept of magnitude}.

Nearly twenty-five years ago now, when the first edition of Thomae's “Abriss einer Theorie der Complexen Functionen und der Thetafunctionen. Halle, bei Nebert” appeared, I made the observation (and I am surprised that no one else has made it since) that his introduction of order magnitudes for the vanishing and becoming infinite of functions \emph{that do not vanish or become infinite like a power \(x^{\alpha}\) with a real exponent \(\alpha\), rational or irrational}, rests on a \emph{flagrant petitio principii}.

I have the \(2\)nd edition of this work (from 1873) before me. On p. 9 those order magnitudes are introduced as follows (NB. in place of \(x\) he uses the letter \(\delta\)): “If a number \(\alpha\) can be found such that, as \(x\) decreases, \(\Lim_{x=0} (f(y + x) - f(y)) : x^{\alpha}\) becomes equal to a \emph{finite nonzero number \(A\)}, then \(\alpha\) may be called the measure of the continuity of \(f(y)\) at that point \(y\). These measures of continuity, or, what amounts to the same thing, the orders of vanishing of a function, then form a \emph{continuous domain of magnitudes extending in one dimension, infinitely denser than the domain of the ordinary real numbers that this manifold \NFolio{R95}{105}also contains}, if we take the order \(x^{1}\) as the unit for measuring orders, so that \(x^{\alpha}\) is the \(\alpha\)th order and this order denotes a definite individual (element) in this manifold. If we make this order correspond to the number \(\alpha\), then the order of \(\frac{1}{\lg(x)}\) corresponds to a number that is smaller than any assignable number and yet is not zero.”

I stop here because this is the foundation for what follows in Thomae's book, and I say: the \emph{assumption} made here is that in a hypothetical extended domain of numbers there is a magnitude (Thomae denotes it by \(\lg\); I will call it \(j\)) that, as an order magnitude for vanishing, stands in exactly the same relation to \(\frac{1}{\lg(x)}\) as the magnitude \(\alpha\) stands to \(x^{\alpha}\).

\emph{If such a magnitude \(j\) existed}, it would have to be smaller than any magnitude, however small, in the ordinary real domain of magnitudes.

So whether this magnitude \(j\) may legitimately be introduced depends \emph{first} on whether there are any linear magnitudes at all that are not zero and yet are smaller than any real magnitude, however small, that is, \emph{whether there are actually infinitely small magnitudes or segments in the realm of the possible.}

If this question must be answered with an unqualified no (as I have proved), then \emph{under no circumstances may we speak of order magnitudes for becoming infinitely small in the case of functions that do not vanish like a power \(x^{\alpha}\), where \(\alpha\) denotes a positive real magnitude.}

So while \emph{Thomae}, \emph{du Bois}, \emph{Stolz}, etc., etc., believe that this line of thought can justify introducing the \emph{infinitesimi}, the truth, rather, is \emph{that their whole theory of the new order magnitudes hangs in the air, or rather is} nonsense, \emph{if in the realm of the possible (this is the sense in which I use the word} “nature” \emph{in its broadest sense) there are no actually infinitely small magnitudes.}

So you see that the \emph{vicious circle} in these gentlemen's train of thought leaves nothing to be desired.

But I go \emph{further still} and \emph{claim}:

\emph{Even if there were actually infinitely small magnitudes in all of nature, that is, in the realm of the possible (which, as is well known, there are not), there would still be among them} no \emph{magnitude \(j\) of the kind Mr. Thomae needs.}

\NFolio{R95}{106}For this magnitude \(j\) would, after all, have to satisfy
\[\Lim_{x=0} \frac{1}{\lg(x)} : x^{j} = A,\]
\emph{where \(A\) would be a finite nonzero real magnitude.}

But since \(j\) would be smaller than any real magnitude, however small, it is easy to show that \emph{for every real \(x\), however small}, the inequality
\[x^{j} > \frac{1}{2}\]
would hold.

For suppose the positive magnitude \(x\) to be \emph{given}; among \emph{the real magnitudes} there is always a magnitude \(\delta\) \emph{so small} that
\[x^{\delta} > \frac{1}{2}.\]
But since \(j < \delta\), all the more would we have \(x^{j} > \frac{1}{2}\).

So we would have
\[\Lim_{x=0} \frac{1}{\lg(x)} : x^{j} = 0,\]
which contradicts the assumption that \(A\) is nonzero.

If, in spite of all this, one still wanted to call the “order numbers” of the family \(j\) \emph{magnitudes} (I will have no part in that; I leave it to others), one would have to call them \emph{paper magnitudes}, because, as I have just shown, they have no existence anywhere but \emph{on the paper of their discoverers and followers.}

But Professor \emph{Paul du Bois-Reymond} (and with him Mr. \emph{Stolz}) is guilty of yet another oversight, which misled him into founding his “infinitary calculus.”

Let \(x\) be a positive variable quantity growing beyond all bounds, and let \(f(x), f_1(x), \ldots\) be continuous functions of \(x\) growing \emph{monotonically} (that is, without maxima or minima) to positive infinity.

As is well known, according to du Bois-Reymond each such function has a definite order magnitude \(j, j_1, \ldots\) corresponding to it, and these order magnitudes together form the “infinitary pantachy,” of which our linear continuum is supposed to be only a meager part.

\NFolio{R95}{107}He calls two functions \(f(x)\), \(f_1(x)\) infinitarily \emph{equal}, \(f(x) \asymp f_1(x)\), if \(\frac{f(x)}{f_1(x)}\) stays between two finite, nonzero, positive bounds \(A\) and \(B\).

He calls \(f(x)\) infinitarily smaller than \(f_1(x)\), in symbols \(f(x) \prec f_1(x)\), if
\[\Lim_{x=\infty} \frac{f(x)}{f_1(x)} = 0,\]
and finally takes \(f(x)\) to be infinitarily greater than \(f_1(x)\), in symbols \(f(x) \succ f_1(x)\), if
\[\Lim_{x=\infty} \frac{f_1(x)}{f(x)} = 0.\]
Corresponding to these three cases, he defines: \(j = j_1\); \(j < j_1\) and \(j > j_1\).

But it is easy to construct \emph{monotone continuous} functions \(f_1(x)\) that, even in comparison with the simplest function \(f(x) = x\), satisfy \emph{none of the three criteria he lays down} for being infinitarily equal, smaller, or greater, so that the corresponding order magnitudes \(j_1\) could not be said to be equal to 1, or to be \(> 1\), or to be \(< 1\).

Can such things still be called magnitudes?

So you see that the “infinitary pantachy” of Mr. \emph{du Bois-Reymond} is another paper magnitude that belongs in the \emph{wastepaper basket}!

To show you an example of such monotone continuous functions \(f_1(x)\), I take the following lemma (which you will easily prove for yourself) as given.

If
\[\begin{gathered} x_1, x_2, \ldots x_v, \ldots \\ y_1, y_2, \ldots y_v, \ldots\end{gathered}\]
are two infinite sequences of positive real magnitudes that increase monotonically to infinity with \(v\), so that
\[x_{v+1} > x_v, y_{v+1} > y_v\]
and
\[\Lim_{v=\infty} \frac{1}{x_v} = \Lim_{v=\infty} \frac{1}{y_v} = 0,\]
then there are functions \(f_1(x)\) that are \emph{monotone and continuous and have derivatives of arbitrarily high order}, and that satisfy the condition that for every \(v\),
\[f_1(x_v) = y_v.\]

\NFolio{R95}{108}If you apply this lemma to the following two sequences
\[\begin{gathered} x_1 = 1; \quad x_2 = 4; \quad x_3 = 5; \quad x_4 = 33; \quad x_5 = 34; \quad x_6 = 412; \quad x_7 = 413; \quad x_8 = 8265; \\ y_1 = 1; \quad y_2 = 2; \quad y_3 = 10; \quad y_4 = 11; \quad y_5 = 102; \quad y_6 = 103; \quad y_7 = 1652; \quad y_8 = 1653, \end{gathered}\]
which follow the law given by these formulas:
\[x_{2v+1} = x_{2v} + 1; \quad y_{2v} = y_{2v-1} + 1; \quad \frac{y_{2v}}{x_{2v}} = \frac{1}{v+1}; \quad \frac{y_{2v-1}}{x_{2v-1}} = v,\]
you get a monotone continuous function \(f_1(x)\) such that
\[\Lim_{v=\infty} \frac{f_1(x_{2v})}{x_{2v}} = \Lim_{v=\infty} \frac{x_{2v-1}}{f_1(x_{2v-1})} = 0.\]
So the quotient \(\frac{f_1(x)}{x}\) takes on, as \(x\) grows to infinity, both values smaller than any quantity, however small, and values larger than any finite quantity, however large.

Am I wrong, then, to put the infinitary order magnitudes of Thomae, du Bois-Reymond, and Stolz on a level with \emph{circular squares} and \emph{square circles}? Unfortunately, Professor \emph{Veronese}'s actually infinitely small segments fare no better!

I can only recommend that you get hold of \emph{Fontenelle'}s book “Géométrie de l'Infini,”\Qm{184}\Qt{184}{“Geometry of the Infinite”} which deserves full attention for its ingenious and substantial philosophical preface; but the mathematical foundation of the work is thoroughly \emph{absurd}! Compare his theory with Mr. Veronese's and you will find their agreement confirmed.

\ShortRule
\Center{\emph{Letter from Georg Cantor to G. Peano.}}
To Professor Dr. G. Peano in Turin.

\Right{\emph{Halle on the Saale, July 20, 1895.}}
Dear Colleague,

The German version of Professor G. Veronese's “Grundzüge der Geometrie” (Leipzig 1894, published by B. G. Teubner) puts me in a position to point out what shows, as plainly as can be, the \emph{inadmissibility} of his constructions of transfinite numbers.

\NFolio{R95}{109}In the \(3\)rd chapter of the introduction, § 45 (p. 30), he says in Definition II what he means by “number or enumeral of an ordered group.” It is \emph{exactly the same thing} as what I call the “order type of a simply ordered set” (Zur Lehre vom Transfiniten, Halle 1890, pp. 71-74). There I infer \emph{with absolute necessity and without any hypothesis} the following criterion of “equality”:

“Two simply ordered sets have one and the same order type if and only if they are ‘similar’.”

Mr. Veronese, for his part, thinks he must make an \emph{addition} to this condition, saying (p. 31): “Numbers whose units correspond uniquely and in the same order (NB. ‘similarity’) \emph{and of which one is neither a part of the other nor equal to a part of the other} are equal.”

But this makes his definition \emph{utterly meaningless} and turns it into a \emph{monstrous circle.}

What, then, does it mean in that addition to say that one number is to be \emph{equal to no part of the other}?

To answer that question, surely one must know \emph{beforehand} \emph{when} two numbers are equal or unequal!

\emph{So his definition of equality presupposes a definition of equality, which in turn presupposes a definition of equality for which we must know all over again what is equal, and so on, and so on in infinitum.}

Since, then, Mr. Veronese has \emph{by his arbitrary addition} \emph{voluntarily given up} the indispensable foundation for comparing numbers, it is no longer surprising that he goes on to ascribe to his pseudo-transfinite numbers properties they cannot have, for the simple reason that they themselves have no existence at all except on paper. \emph{All the conclusions} he draws from \emph{his} pseudo-transfinite number constructions therefore lack scientific justification as well.

Please accept, dear colleague, the assurance of my high regard.

\Right{\textsc{Georg Cantor.}}
\UnitStart{M49}{1}{1897. Transfinite Set Theory, 2}{1}
\Source{Mathematische Annalen 49 (1897), pp. 207–246}
\NFolio{M49}{207}\ChapTitle{Contributions to the Founding of Transfinite Set Theory.}
\Center{By}
\Center{\textsc{Georg Cantor} in Halle on the Saale.}
\Center{(Second Article.)}
\Head{\SecMark{M49-s12}{§ 12. Well-Ordered Sets}§ 12.}
\Head{Well-Ordered Sets.}
Among simply ordered sets, the \emph{well-ordered sets} have a distinguished place. Their order types, which we call ‘\emph{ordinal numbers}’, provide the natural material for a precise definition of the higher transfinite cardinal numbers or cardinalities. This definition agrees completely in form with the one that the system of all finite numbers \(\nu\) gave us for the smallest transfinite cardinal number, \emph{aleph-null} (\Go{en-M46-s6}{§ 6}).

We call a simply ordered set \(F\) (\Go{en-M46-s7}{§ 7}) ‘\emph{well-ordered}’ if its elements \(f\) \emph{ascend in a definite succession} from a lowest element \(f_1\), so that the following two conditions are satisfied:

I. “\emph{There is an element \(f_1\) in \(F\) that is lowest in rank}.”

II. “\emph{If \(F'\) is any subset of \(F\) and \(F\) has one or more elements higher in rank than all the elements of \(F'\), then there is an element \(f'\) of \(F\) that follows immediately after the totality \(F'\), so that there are no elements in \(F\) whose rank falls between \(F'\) and \(f'\).}”\Fn{Apart from its wording, this definition of a ‘well-ordered set’ agrees completely with the one introduced in vol. XXI of Math. Ann., p. 548 (Grundlagen e. allg. Mannigfaltigkeitslehre, p. 4).}

In particular, each individual element \(f\) of \(F\), \emph{unless it is the highest}, is followed in rank by a definite other element \(f'\) as the \emph{next higher}; this follows from condition II if we take \(F'\) to be the single element \(f\). Suppose further, for example, that \(F\) contains an infinite sequence of successive elements
\[e' \prec e'' \prec e''' \cdots e^{(\nu)} \prec e^{(\nu+1)} \cdots,\]
but that there are also elements in \(F\) that are \NFolio{M49}{208}higher in rank \emph{than all} the \(e^{(\nu)}\). Then by condition II, taking \(F'\) to be the totality \(\{e^{(\nu)}\}\), there must be an element \(f'\) such that not only
\[f' \succ e^{(\nu)}\]
for all values of \(\nu\), but there is also \emph{no element \(g\)} in \(F\) satisfying both conditions
\[\begin{gathered} g \prec f', \\ g \succ e^{(\nu)}\end{gathered}\]
for all values of \(\nu\).

Thus, for example, the three sets
\[\begin{gathered} (a_1, a_2, \ldots a_\nu, \ldots), \\ (a_1, a_2, \ldots a_\nu, \ldots b_1, b_2, \ldots b_\mu, \ldots), \\ (a_1, a_2, \ldots a_\nu, \ldots b_1, b_2, \ldots b_\mu, \ldots c_1, c_2, c_3),\end{gathered}\]
where
\[a_\nu \prec a_{\nu+1} \prec b_\mu \prec b_{\mu+1} \prec c_1 \prec c_2 \prec c_3,\]
are \emph{well-ordered.} The first two have no highest element; the third has the highest element \(c_3\). In the second and third, \(b_1\) follows immediately after all the elements \(a_\nu\); in the third, \(c_1\) follows immediately after all the elements \(a_\nu\) and \(b_\mu\).

In what follows we will extend the signs \(\prec\) and \(\succ\), explained in \Go{en-M46-s7}{§ 7} and used there to express the relation in rank between any two elements, to groups of elements, so that the formulas
\[\begin{gathered} M \prec N, \\ M \succ N\end{gathered}\]
express that, in a given order of precedence, all the elements of the set \(M\) rank lower or higher, respectively, than all the elements of the set \(N\).

\ShortRule
A. “\emph{Every subset \(F_1\) of a well-ordered set \(F\) has a lowest element.}”

\Sp{Proof}. If the lowest element \(f_1\) of \(F\) belongs to \(F_1\), then it is also the lowest element of \(F_1\).

Otherwise let \(F'\) be the totality of all elements of \(F\) that are lower in rank than all the elements of \(F_1\). Then for that very reason no element of \(F\) lies between \(F'\) and \(F_1\).

So if \(f'\) follows immediately after \(F'\) (by II), then it necessarily belongs to \(F_1\) and has the lowest rank there.

B. “\emph{If a simply ordered set \(F\) is such that both \(F\) and every one of its subsets have a lowest element, then \(F\) is a well-ordered set.}”

\NFolio{M49}{209}\Sp{Proof}. Since \(F\) has a lowest element, condition I is satisfied.

Let \(F'\) be a subset of \(F\) such that there are one or more elements \(\succ F'\) in \(F\); let \(F_1\) be the totality of all these elements, and \(f'\) the lowest element of \(F_1\). Then \(f'\) is obviously the element of \(F\) that follows immediately after \(F'\). Thus condition II is satisfied as well, and so \(F\) is a well-ordered set.

C. “\emph{Every subset \(F'\) of a well-ordered set \(F\) is likewise a well-ordered set.}”

\Sp{Proof}. By Theorem A, both \(F'\) and every subset \(F''\) of \(F'\) (since it is also a subset of \(F\)) have a lowest element; so by Theorem B, \(F'\) is a well-ordered set.

D. “\emph{Every set \(G\) similar to a well-ordered set \(F\) is likewise a well-ordered set.}”

\Sp{Proof}. If \(M\) is a set that has a lowest element, then, as follows immediately from the concept of similarity (\Go{en-M46-s7}{§ 7}), every set \(N\) similar to it has a lowest element too.

Now since \(G \simeq F\) by assumption and \(F\), being a well-ordered set, has a lowest element, the same is true of \(G\).

Every subset \(G'\) of \(G\) likewise has a lowest element, for under a mapping of \(G\) onto \(F\) the image of the set \(G'\) is a subset \(F'\) of \(F\), so that
\[G' \simeq F'.\]
But by Theorem A, \(F'\) has a lowest element, and hence so does \(G'\). So both \(G\) and every subset \(G'\) of \(G\) have a lowest element; by Theorem B, \(G\) is therefore a well-ordered set.

E. “\emph{If well-ordered sets are substituted for the elements \(g\) of a well-ordered set \(G\) in such a way that, when \(F_g\) and \(F_{g'}\) are the well-ordered sets substituted for the two elements \(g\) and \(g'\) and \(g \prec g'\), we also have \(F_g \prec F_{g'}\), then the set \(H\) formed in this way from the elements of all the sets \(F_g\) is well-ordered.}”

\Sp{Proof}. Both \(H\) and every subset \(H_1\) of \(H\) have a lowest element, which by Theorem B characterizes \(H\) as a well-ordered set. For if \(g_1\) is the lowest element of \(G\), then the lowest element of \(F_{g_1}\) is also the lowest element of \(H\). If, further, we take a subset \(H_1\) of \(H\), its elements belong to definite sets \(F_g\), which together form a subset of the well-ordered set \(\{F_g\}\), whose elements are the \(F_g\) and which is similar to the set \(G\). If, say, \(F_{g_0}\) is the lowest element of this subset, then the lowest element of the subset of \(H_1\) contained in \(F_{g_0}\) is also the lowest element of \(H_1\).

\NFolio{M49}{210}\Head{\SecMark{M49-s13}{§ 13. Segments of Well-Ordered Sets}§ 13.}
\Head{Segments of Well-Ordered Sets.}
If \(f\) is any element of the well-ordered set \(F\) \emph{other than the initial element \(f_1\)}, we will call the set \(A\) of all elements of \(F\) that are \(\prec f\) a ‘\emph{segment of \(F\)}’, and specifically the segment of \(F\) \emph{determined by the element \(f\)}. On the other hand, let the set \(R\) of all remaining elements of \(F\), \emph{including \(f\)}, be called a ‘\emph{remainder of \(F\)}’, and specifically the remainder of \(F\) \emph{determined by the element \(f\)}. By Theorem C, \Go{en-M49-s12}{§ 12}, the sets \(A\) and \(R\) are \emph{well-ordered}, and by \Go{en-M46-s8}{§ 8} and \Go{en-M49-s12}{§ 12} we can write:
\[F = (A, R), \tag{1}\]
\[R = (f, R'), \tag{2}\]
\[A \prec R. \tag{3}\]
\(R'\) is the part of \(R\) following the initial element \(f\) and reduces to \(0\) if \(R\) has no element other than \(f\).

If we take as an example the well-ordered set
\[F = (a_1, a_2, \ldots a_\nu, \ldots b_1, b_2, \ldots b_\mu, \ldots c_1, c_2, c_3),\]
then the element \(a_3\) determines the segment
\[(a_1, a_2)\]
and the corresponding remainder
\[(a_3, a_4, \ldots a_{\nu+2}, \ldots b_1, b_2, \ldots b_\mu, \ldots c_1, c_2, c_3);\]
the element \(b_1\) determines the segment
\[(a_1, a_2, \ldots a_\nu, \ldots)\]
and the corresponding remainder
\[(b_1, b_2, \ldots b_\mu, \ldots c_1, c_2, c_3);\]
the element \(c_2\) determines the segment
\[(a_1, a_2, \ldots a_\nu, \ldots b_1, b_2, \ldots b_\mu, \ldots c_1)\]
and the corresponding remainder
\[(c_2, c_3).\]

If \(A\) and \(A'\) are two segments of \(F\), \(f\) and \(f'\) the elements determining them, and
\[f' \prec f,\tag{4}\]
then \(A'\) is also a segment of \(A\).

We call \(A'\) the \emph{smaller} and \(A\) the \emph{larger} segment of \(F\):
\[A' < A. \tag{5}\]
Accordingly, we can also say that any \(A\) of \(F\) is smaller than \(F\) itself:
\[A < F. \tag{6}\]

\ShortRule
\NFolio{M49}{211}A. “\emph{If two similar well-ordered sets \(F\) and \(G\) are mapped onto each other, then to every segment \(A\) of \(F\) there corresponds a similar segment \(B\) of \(G\), and to every segment \(B\) of \(G\) there corresponds a similar segment \(A\) of \(F\); and the elements \(f\) and \(g\) of \(F\) and \(G\) that determine the corresponding segments \(A\) and \(B\) also correspond to each other under the mapping.}”

\Sp{Proof}. Suppose two similar simply ordered sets \(M\) and \(N\) are mapped onto each other, \(m\) and \(n\) are two corresponding elements, \(M'\) is the set of all elements of \(M\) that are \(\prec m\), and \(N'\) the set of all elements of \(N\) that are \(\prec n\). Then \(M'\) and \(N'\) correspond to each other under the mapping. For every element \(m'\) of \(M\) that is \(\prec m\) must (\Go{en-M46-s7}{§ 7}) correspond to an element \(n'\) of \(N\) that is \(\prec n\), and conversely.

Applying this general theorem to the well-ordered sets \(F\) and \(G\) gives what was to be proved.

B. “\emph{A well-ordered set \(F\) is not similar to any of its segments \(A\).}”

\Sp{Proof}. Suppose \(F \simeq A\), and let us set up a mapping of \(F\) onto \(A\). Then by Theorem A the image of the segment \(A\) of \(F\) is a segment \(A'\) of \(A\), so that \(A' \simeq A\). Thus we would also have \(A' \simeq F\), and \(A' < A\). From \(A'\) we would get in the same way a smaller segment \(A''\) of \(F\), so that \(A'' \simeq F\) and \(A'' < A'\), and so on.

We would thus get a \emph{necessarily infinite} sequence
\[A > A' > A'' \ldots A^{(\nu)} > A^{(\nu+1)}, \ldots\]
of ever smaller segments of \(F\), all similar to the set \(F\).

If we denote by \(f,\penalty300  f',\penalty300  f'',\penalty300  \ldots f^{(\nu)},\penalty300  \ldots\) the elements of \(F\) that determine these segments, we would have
\[f \succ f' \succ f'' \ldots f^{(\nu)} \succ f^{(\nu+1)}, \ldots.\]
We would thus have an \emph{infinite} subset
\[(f, f', f'', \ldots f^{(\nu)}, \ldots)\]
of \(F\) in which \emph{no element has the lowest rank}.

But by Theorem A, \Go{en-M49-s12}{§ 12}, such subsets of \(F\) are \emph{not possible.} The assumption of a mapping of \(F\) onto one of its segments thus leads to a contradiction, and so the set \(F\) is not similar to any of its segments.

\ShortRule
Although by Theorem B a well-ordered set \(F\) is not similar to any of its \emph{segments}, still, if \(F\) is \emph{infinite}, there are always \NFolio{M49}{212}\emph{other subsets} of \(F\) to which \(F\) is similar. For example, the set
\[F = (a_1, a_2, \ldots a_\nu, \ldots)\]
is similar to each of its remainders
\[(a_{\varkappa+1}, a_{\varkappa+2}, \ldots a_{\varkappa+\nu}, \ldots).\]
It is therefore significant that we can place alongside Theorem B the following theorem as well:

C. “\emph{A well-ordered set \(F\) is not similar to any subset of any of its segments \(A\).}”

\Sp{Proof}. Suppose \(F'\) is a subset of a segment \(A\) of \(F\) and \(F' \simeq F\). Take a mapping of \(F\) onto \(F'\). By Theorem A the image of the segment \(A\) of \(F\) will then be a segment \(F''\) of the well-ordered set \(F'\); let this segment be determined by the element \(f'\) of \(F'\). Now \(f'\) is also an element of \(A\) and determines a segment \(A'\) of \(A\) of which \(F''\) is a subset.

The assumption that there is a subset \(F'\) of a segment \(A\) of \(F\) such that \(F' \simeq F\) thus leads us to a subset \(F''\) of a segment \(A'\) of \(A\) such that \(F'' \simeq A\).

The same reasoning gives a subset \(F'''\) of a segment \(A''\) of \(A'\), such that \(F''' \simeq A'\). Continuing in this way, as in the proof of Theorem B, we get a \emph{necessarily infinite} sequence of ever smaller segments of \(F\)
\[A > A' > A'' \ldots A^{(\nu)} > A^{(\nu+1)} \ldots,\]
and with it the \emph{infinite} sequence of elements that determine these segments
\[f \succ f' \succ f'' \ldots f^{(\nu)} \succ f^{(\nu+1)} \ldots,\]
in which there would be no lowest element. This is impossible by Theorem A, \Go{en-M49-s12}{§ 12}. So there is no subset \(F'\) of a segment \(A\) of \(F\) such that \(F' \simeq F\).~---

D. “\emph{Two different segments \(A\) and \(A'\) of a well-ordered set \(F\) are not similar to each other.}”

\Sp{Proof}. If \(A' < A\), then \(A'\) is also a segment of the well-ordered set \(A\), and so by Theorem B it cannot be similar to \(A\).

E. “\emph{There is only \Sp{one} way to map two similar well-ordered sets \(F\) and \(G\) onto each other.}”

\Sp{Proof}. Suppose there are two different mappings of \(F\) onto \(G\), and let \(f\) be an element of \(F\) that would have different images \(g\) and \(g'\) in \(G\) under the two mappings. Let \(A\) be the segment of \(F\) determined by \(f\), and let \(B\) and \(B'\) be the segments of \(G\) determined by \(g\) and \(g'\). By Theorem A we have both \(A \simeq B\) \NFolio{M49}{213}and \(A \simeq B'\), and so we would also have \(B \simeq B'\), contrary to Theorem D.~---

F. “\emph{If \(F\) and \(G\) are two well-ordered sets, a segment \(A\) of \(F\) can have \Sp{at most one} segment \(B\) in \(G\) similar to it.}”

\Sp{Proof}. If the segment \(A\) of \(F\) had two segments \(B\) and \(B'\) in \(G\) similar to it, then \(B\) and \(B'\) would also be similar, which is impossible by Theorem D.~---

G. “\emph{If \(A\) and \(B\) are similar segments of two well-ordered sets \(F\) and \(G\), then for every smaller segment \(A' < A\) of \(F\) there is also a similar segment \(B' < B\) of \(G\), and for every smaller segment \(B' < B\) of \(G\) there is a similar segment \(A' < A\) of \(F\).}”

The \Sp{proof} follows from Theorem A when we apply it to the similar sets \(A\) and \(B\).

H. “\emph{If \(A\) and \(A'\) are two segments of a well-ordered set \(F\), \(B\) and \(B'\) are similar segments of a well-ordered set \(G\), and \(A' < A\), then \(B' < B\).}”

The \Sp{proof} follows from Theorems F and G.

I. “\emph{If a segment \(B\) of a well-ordered set \(G\) is not similar to any segment of a well-ordered set \(F\), then neither any segment \(B' > B\) of \(G\) nor \(G\) itself is similar to any segment of \(F\) or to \(F\) itself.}”

The \Sp{proof} follows from Theorem G.

K. “\emph{If for every segment \(A\) of a well-ordered set \(F\) there is a similar segment \(B\) of another well-ordered set \(G\), and conversely for every segment \(B\) of \(G\) there is a similar segment \(A\) of \(F\), then \(F \simeq G\).}”

\Sp{Proof}. We can map \(F\) and \(G\) onto each other by the following law: let the lowest element \(f_1\) of \(F\) correspond to the lowest element \(g_1\) of \(G\). If \(f \succ f_1\) is any other element of \(F\), then it determines a segment \(A\) of \(F\); by hypothesis this has a definite similar segment \(B\) of \(G\) corresponding to it. Let the element \(g\) of \(G\) that determines the segment \(B\) be the image of \(f\). And if \(g\) is any element of \(G\) that is \(\succ g_1\), then it determines a segment \(B\) of \(G\) to which, by hypothesis, a similar segment \(A\) of \(F\) corresponds; let the element \(f\) that determines this segment \(A\) be the image of \(g\).

It follows easily that the one-to-one correspondence thus defined between \(F\) and \(G\) is a \emph{mapping} in the sense of \Go{en-M46-s7}{§ 7}.

For if \(f\) and \(f'\) are any two elements of \(F\), \(g\) and \(g'\) \NFolio{M49}{214}their corresponding elements in \(G\), \(A\) and \(A'\) the segments determined by \(f\) and \(f'\), and \(B\) and \(B'\) those determined by \(g\) and \(g'\), and if, say,
\[f' \prec f,\]
then
\[A' < A.\]
By Theorem H, therefore, we also have
\[B' < B\]
and consequently
\[g' \prec g.\]

L. “\emph{If for every segment \(A\) of a well-ordered set \(F\) there is a similar segment \(B\) of another well-ordered set \(G\), but there is at least one segment of \(G\) for which there is no similar segment of \(F\), then there is a definite segment \(B_1\) of \(G\) such that \(B_1 \simeq F\).}”

\Sp{Proof}. Let us consider the totality of all segments of \(G\) for which there are no similar segments in \(F\). Among them there must be a \emph{smallest} segment, which we call \(B_1\). This follows because by Theorem A, \Go{en-M49-s12}{§ 12}, the set of elements that determine all these segments has a lowest element. The segment \(B_1\) of \(G\) determined by that element is the smallest in that totality. By Theorem I, for \emph{every} segment of \(G\) that is \(> B_1\) there is no similar segment in \(F\). So the segments \(B\) of \(G\) that have similar segments of \(F\) must all be \(< B_1\), and in fact for every segment \(B < B_1\) there is a similar segment \(A\) of \(F\), precisely because \(B_1\) is the smallest segment of \(G\) among those that have no similar segments in \(F\).

Thus for every segment \(A\) of \(F\) there is a similar segment \(B\) of \(B_1\), and for every segment \(B\) of \(B_1\) there is a similar segment \(A\) of \(F\); by Theorem K, therefore,
\[F \simeq B_1. \text{ --- }\]

M. “\emph{If the well-ordered set \(G\) has at least one segment for which there is no similar segment in the well-ordered set \(F\), then every segment \(A\) of \(F\) must have a similar segment \(B\) in \(G\).}”

\Sp{Proof}. Let \(B_1\) be the smallest segment in \(G\) of all those for which there are no similar segments in \(F\). (See the proof of L.) If there were segments in \(F\) with no similar segments in \(G\), there would be a smallest among these too; we call it \(A_1\). Then for every segment of \(A_1\) there would be a similar segment of \(B_1\), and for every segment of \(B_1\) a similar segment of \(A_1\). By Theorem K we would thus have
\[B_1 \simeq A_1.\]
\NFolio{M49}{215}But this contradicts the fact that there is no segment in \(F\) similar to \(B_1\). So there can be no segment in \(F\) without a similar segment in \(G\).~---

N. “\emph{If \(F\) and \(G\) are any two well-ordered sets, then either} 1) \emph{\(F\) and \(G\) are similar to each other, or there is} 2) \emph{a definite segment \(B_1\) of \(G\) that is similar to \(F\), or there is} 3) \emph{a definite segment \(A_1\) of \(F\) that is similar to \(G\); and each of these three cases excludes the possibility of the other two.}”

\Sp{Proof}. The relation of \(F\) to \(G\) can be \emph{of three kinds}.

1) For every segment \(A\) of \(F\) there is a similar segment \(B\) of \(G\), and conversely for every segment \(B\) of \(G\) there is a similar segment \(A\) of \(F\).

2) For every segment \(A\) of \(F\) there is a similar segment \(B\) of \(G\), but there is at least one segment of \(G\) to which no similar segment in \(F\) corresponds.

3) For every segment \(B\) of \(G\) there is a similar segment \(A\) of \(F\), but there is at least one segment of \(F\) to which no similar segment in \(G\) corresponds.

The case in which there is both a segment of \(F\) with no similar segment in \(G\) and a segment of \(G\) with no similar segment in \(F\) is impossible; Theorem M rules it out.

By Theorem K, in the \emph{first} case we have
\[F \simeq G.\]
By Theorem L, in the \emph{second} case there is a definite segment \(B_1\) of \(G\) such that
\[B_1 \simeq F,\]
and in the \emph{third} case a definite segment \(A_1\) of \(F\) such that
\[A_1 \simeq G.\]

But we cannot have \(F \simeq G\) and \(F \simeq B_1\) at the same time, since then we would also have \(G \simeq B_1\), contrary to Theorem B; and for the same reason we cannot have both \(F \simeq G\) and \(G \simeq A_1\).

But \(F \simeq B_1\) and \(G \simeq A_1\) cannot hold together either. For by Theorem A, from \(F \simeq B_1\) there would follow a segment \(B_1'\) of \(B_1\) such that \(A_1 \simeq B_1'\). So we would also have \(G \simeq B_1'\), contrary to Theorem B.~---

O. “\emph{If a subset \(F'\) of a well-ordered set \(F\) is not similar to any segment of \(F\), then it is similar to \(F\) itself.}”

\Sp{Proof}. \(F'\) is a well-ordered set by Theorem C, \Go{en-M49-s12}{§ 12}. If \(F'\) were similar neither to any segment of \(F\) nor to \(F\) itself, then by Theorem N there would be a segment \(F_1'\) of \(F'\) similar to \(F\). But \(F_1'\) is a subset of the segment \(A\) of \(F\) that is \NFolio{M49}{216}determined by the same element as the segment \(F_1'\) of \(F'\). So the set \(F\) would have to be similar to a subset of one of its segments, which contradicts Theorem C.

\Head{\SecMark{M49-s14}{§ 14. Ordinal Numbers of Well-Ordered Sets}§ 14.}
\Head{Ordinal Numbers of Well-Ordered Sets.}
By \Go{en-M46-s7}{§ 7}, every simply ordered set \(M\) has a definite \emph{order type} \(\bar{M}\); this is the general concept that comes from \(M\) when we retain the order of precedence of its elements but abstract from their nature, so that they become nothing but ones standing in a definite relation in rank to one another. \emph{All mutually similar sets, and only those, have one and the same order type.}

We call the order type of a well-ordered set \(F\) its ‘\emph{ordinal number}’.

Any two \emph{ordinal numbers} \(\alpha\) and \(\beta\) may stand in \emph{three different relations} to each other. For if \(F\) and \(G\) are two well-ordered sets such that
\[\bar{F} = \alpha, \quad \bar{G} = \beta,\]
then by Theorem N, \Go{en-M49-s13}{§ 13}, \emph{three} mutually exclusive cases are possible:

1)
\[F \simeq G.\]

2) There is a definite segment \(B_1\) of \(G\) such that
\[F \simeq B_1.\]

3) There is a definite segment \(A_1\) of \(F\) such that
\[G \simeq A_1.\]

As is easy to see, each of these three cases still holds when \(F\) and \(G\) are replaced by similar sets \(F'\) and \(G'\); so we have three mutually exclusive relations between the types \(\alpha\) and \(\beta\) as well.

\emph{In the \Sp{first} case, \(\alpha = \beta\); in the second, we say that \(\alpha < \beta\); in the \Sp{third}, that \(\alpha > \beta\).}

So we have the theorem:

A. “\emph{If \(\alpha\) and \(\beta\) are any two ordinal numbers, then either \(\alpha = \beta\), or \(\alpha < \beta\), or \(\alpha > \beta\).}”

From the definition of smaller and greater it follows easily:

B. “\emph{If \(\alpha, \beta, \gamma\) are three ordinal numbers and \(\alpha < \beta\), \(\beta < \gamma\), then also \(\alpha < \gamma\).}”

Thus the ordinal numbers, in their \emph{ordering by magnitude}, form a simply ordered set; later we will see that it is a \emph{well-ordered} set.~---

\NFolio{M49}{217}The operations of \emph{addition} and \emph{multiplication} of order types of arbitrary simply ordered sets, defined in \Go{en-M46-s8}{§ 8}, of course apply to ordinal numbers as well.

If \(\alpha = \bar{F}\), \(\beta = \bar{G}\), where \(F\) and \(G\) are two well-ordered sets, then
\[\alpha + \beta = \overline{(F, G)}. \tag{1}\]

The union set \((F, G)\) is obviously also a well-ordered set, so we have the theorem:

C. “\emph{The sum of two ordinal numbers is likewise an ordinal number.}”

In the sum \(\alpha + \beta\), \(\alpha\) is called the ‘\emph{augend}’ and \(\beta\) the ‘\emph{addend}’.

Since \(F\) is a \emph{segment} of \((F, G)\), we always have
\[\alpha < \alpha + \beta. \tag{2}\]
But \(G\) is not a \emph{segment} of \((F, G)\); it is a \emph{remainder}, and so, as we saw in \Go{en-M49-s13}{§ 13}, it can be similar to the set \((F, G)\). If it is not, then by Theorem O, \Go{en-M49-s13}{§ 13}, \(G\) is similar to a segment of \((F, G)\). Thus
\[\beta \leqq \alpha + \beta. \tag{3}\]

We thus have:

D. “\emph{The sum of two ordinal numbers is always greater than the augend, but is greater than or equal to the addend. If \(\alpha + \beta = \alpha + \gamma\), it always follows that \(\beta = \gamma\).}”

\emph{In general \(\alpha + \beta\) and \(\beta + \alpha\) are not equal.} On the other hand, if \(\gamma\) is a third ordinal number, we have
\[(\alpha + \beta) + \gamma = \alpha + (\beta + \gamma). \tag{4}\]
That is:

E. “\emph{The associative law holds for the addition of ordinal numbers.}”

If in the set \(G\) of type \(\beta\) we substitute for \emph{each} element \(g\) a set \(F_g\) of type \(\alpha\), then by Theorem E, \Go{en-M49-s12}{§ 12}, we get a \emph{well-ordered} set \(H\) whose type is completely determined by the types \(\alpha\) and \(\beta\) and is called the \emph{product} \(\alpha . \beta\):
\[\bar{F}_g = \alpha, \tag{5}\]
\[\alpha . \beta = \bar{H}. \tag{6}\]

F. “\emph{The product of two ordinal numbers is likewise an ordinal number.}”

In the product \(\alpha . \beta\), \(\alpha\) is called the ‘\emph{multiplicand}’ and \(\beta\) the ‘\emph{multiplier}’.

\emph{In general \(\alpha . \beta\) and \(\beta . \alpha\) are not equal.} But we have (\Go{en-M46-s8}{§ 8})
\[(\alpha . \beta) . \gamma = \alpha . (\beta . \gamma). \tag{7}\]
That is:

\NFolio{M49}{218}G. “\emph{The associative law holds for the multiplication of ordinal numbers.}”

In general (\Go{en-M46-s8}{§ 8}), the \emph{distributive} law holds here only in the following form:
\[\alpha . (\beta + \gamma) = \alpha . \beta + \alpha . \gamma. \tag{8}\]

As for the magnitude of the product, the following theorem holds, as is easy to see:

H. “\emph{If the multiplier is greater than \(1\), the product of two ordinal numbers is always greater than the multiplicand, but is greater than or equal to the multiplier. If \(\alpha\beta = \alpha\gamma\), it always follows that \(\beta = \gamma\).}”

On the other hand, it is obvious that
\[\alpha . 1 = 1 . \alpha = \alpha. \tag{9}\]
Here we have the further operation of \emph{subtraction}. If \(\alpha\) and \(\beta\) are two ordinal numbers and \(\alpha < \beta\), then there is always a definite ordinal number, which we call \(\beta - \alpha\), that satisfies the equation
\[\alpha + (\beta - \alpha) = \beta. \tag{10}\]
For if \(\bar{G} = \beta\), then \(G\) has a segment \(B\) such that \(\bar{B} = \alpha\); we call the corresponding remainder \(S\) and have
\[\begin{gathered} G = (B, S), \\ \beta = \alpha + \bar{S}, \end{gathered}\]
and so
\[\beta - \alpha = \bar{S}. \tag{11}\]

We see that \(\beta - \alpha\) is uniquely determined because the segment \(B\) of \(G\) is completely determined (Theorem D, \Go{en-M49-s13}{§ 13}), so that \(S\) too is uniquely given. --- We single out the following formulas, which follow from (4), (8), and (10):
\[(\gamma + \beta) - (\gamma + \alpha) = \beta - \alpha, \tag{12}\]
\[\gamma(\beta - \alpha) = \gamma\beta - \gamma\alpha. \tag{13}\]

It is important that even infinitely many ordinal numbers can always be added, their sum being a definite ordinal number that depends on the order of the summands.

If, for example,
\[\beta_1, \beta_2, \ldots \beta_\nu, \ldots\]
is an arbitrary singly infinite sequence of ordinal numbers and
\[\beta_\nu = \bar{G}_\nu, \tag{14}\]
then \NFolio{M49}{219}(Theorem E, \Go{en-M49-s12}{§ 12})
\[G = (G_1, G_2, \ldots G_\nu, \ldots)\tag{15}\]
is also a well-ordered set, whose ordinal number \(\beta\) is the sum of the \(\beta_\nu\). Thus
\[\beta_1 + \beta_2 + \cdots + \beta_\nu + \cdots = \bar{G} = \beta,\tag{16}\]
and, as follows easily from the definition of the product, we always have
\[\gamma \cdot (\beta_1 + \beta_2 + \cdots + \beta_\nu + \cdots) = \gamma \cdot \beta_1 + \gamma \cdot \beta_2 + \cdots + \gamma \cdot \beta_\nu + \cdots. \tag{17}\]
If we set
\[\alpha_\nu = \beta_1 + \beta_2 + \cdots + \beta_\nu, \tag{18}\]
then
\[\alpha_\nu = \overline{(G_1, G_2, \ldots G_\nu)}. \tag{19}\]
We have
\[\alpha_{\nu+1} > \alpha_\nu, \tag{20}\]
and by (10) we can express the numbers \(\beta_\nu\) in terms of the numbers \(\alpha_\nu\) as follows:
\[\beta_1 = \alpha_1; \quad \beta_{\nu+1} = \alpha_{\nu+1} - \alpha_\nu. \tag{21}\]
The sequence
\[\alpha_1, \alpha_2, \ldots \alpha_\nu, \ldots\]
thus represents an \emph{arbitrary} infinite sequence of ordinal numbers satisfying \emph{condition} (20). We call it a ‘\emph{fundamental sequence}’ of ordinal numbers (\Go{en-M46-s10}{§ 10}). Its relation to \(\beta\) can be stated as follows:

1) \(\beta\) is \(> \alpha_\nu\) for every \(\nu\), because the set \((G_1, G_2, \ldots G_\nu)\), whose ordinal number is \(\alpha_\nu\), is a \emph{segment} of the set \(G\), which has ordinal number \(\beta\).

2) If \(\beta'\) is \emph{any} ordinal number \(< \beta\), then from a certain \(\nu\) onward we always have
\[\alpha_\nu > \beta'.\]
For since \(\beta' < \beta\), there is a segment \(B'\) of the set \(G\) of type \(\beta'\). The element of \(G\) that determines this segment must belong to one of the subsets \(G_\nu\), which we will call \(G_{\nu_0}\). But then \(B'\) is also a segment of \((G_1, G_2, \ldots G_{\nu_0})\), and consequently \(\beta' < \alpha_{\nu_0}\), hence
\[\alpha_\nu > \beta'\]
for \(\nu \geqq \nu_0\).

\emph{Thus \(\beta\) is the ordinal number that comes next in magnitude after all the \(\alpha_\nu\)}; we will therefore call it the ‘\emph{limit}’ of the \(\alpha_\nu\) as \(\nu\) increases, and denote it by \(\Lim_{\nu} \alpha_\nu\), so that by (16) and (21) we have:
\[\Lim_{\nu} \alpha_\nu = \alpha_1 + (\alpha_2 - \alpha_1) + \cdots + (\alpha_{\nu+1} - \alpha_\nu) + \cdots. \tag{22}\]

\NFolio{M49}{220}We can state the foregoing in the following theorem:

I. “\emph{For every fundamental sequence \(\{\alpha_\nu\}\) of ordinal numbers there is an ordinal number \(\Lim_{\nu} \alpha_\nu\) that follows immediately in magnitude after all the \(\alpha_\nu\); it is given by formula} (22).”

If \(\gamma\) denotes any constant ordinal number, then the theorems expressed in the following formulas are easily proved with the help of formulas (12), (13), and (17):
\[\Lim_{\nu} (\gamma + \alpha_\nu) = \gamma + \Lim_{\nu} \alpha_\nu, \tag{23}\]
\[\Lim_{\nu} \gamma \cdot \alpha_\nu = \gamma \cdot \Lim_{\nu} \alpha_\nu. \tag{24}\]

\ShortRule
We already mentioned in \Go{en-M46-s7}{§ 7} that all simply ordered sets with a given \emph{finite} cardinal number \(\nu\) have one and the same order type. This can be proved here as follows. Every simply ordered set of \emph{finite} cardinal number is a \emph{well-ordered} set; for it must have a lowest element, as must every one of its subsets, which by Theorem B, \Go{en-M49-s12}{§ 12}, characterizes it as a well-ordered set.

The types of finite simply ordered sets are therefore nothing but \emph{finite ordinal numbers.} But two different ordinal numbers \(\alpha\) and \(\beta\) cannot have one and the same \emph{finite} cardinal number \(\nu\). For if, say, \(\alpha < \beta\) and \(\bar{G} = \beta\), there is, as we know, a segment \(B\) of \(G\) such that \(\bar{B} = \alpha\).

The set \(G\) and its subset \(B\) would then have the same finite cardinal number \(\nu\). This is impossible by Theorem C, \Go{en-M46-s6}{§ 6}.

The \emph{finite ordinal numbers} therefore agree in their properties with the \emph{finite cardinal numbers}.

It is quite otherwise with the \emph{transfinite ordinal numbers}. For one and the same transfinite cardinal number \(\mathfrak{a}\) there is an \emph{infinite} number of ordinal numbers, which form a unified, connected system that we call the ‘number class \(Z(\mathfrak{a})\)’. It is a part of the \emph{class of types} \([\mathfrak{a}]\) (\Go{en-M46-s7}{§ 7}).

The next object of our study is the number class \(Z(\aleph_0)\), which we will call the \emph{second number class}.

For in this connection we mean by the \emph{first number class} the totality \(\{\nu\}\) of all \emph{finite} ordinal numbers.~---

\NFolio{M49}{221}\Head{\SecMark{M49-s15}{§ 15. The Numbers of the Second Number Class Z(ℵ₀)}§ 15.}
\Head{The Numbers of the Second Number Class \(Z(\aleph_0)\).}
\emph{The second number class \(Z(\aleph_0)\) is the totality \(\{\alpha\}\) of all order types \(\alpha\) of well-ordered sets with cardinal number \(\aleph_0\)} (\Go{en-M46-s6}{§ 6}).

A. “\emph{The second number class has a smallest number \(\omega = \Lim_{\nu} \nu\).}”

\Sp{Proof}. By \(\omega\) we mean the type of the well-ordered set
\[F_0 = (f_1, f_2, \ldots f_\nu, \ldots),\tag{1}\]
where \(\nu\) runs through all finite ordinal numbers and
\[f_\nu \prec f_{\nu+1}. \tag{2}\]

Thus (\Go{en-M46-s7}{§ 7})
\[\omega = \bar{F}_0,\tag{3}\]
and (\Go{en-M46-s6}{§ 6})
\[\bar{\omega} = \aleph_0. \tag{4}\]
So \(\omega\) is a number of the second number class, and in fact the \emph{smallest.} For if \(\gamma\) is any ordinal number \(< \omega\), then (\Go{en-M49-s14}{§ 14}) it must be the type of a \emph{segment} of \(F_0\). But \(F_0\) has only segments
\[A = (f_1, f_2, \ldots f_\nu)\]
with a \emph{finite} ordinal number \(\nu\). Thus \(\gamma = \nu\).

There are therefore no \emph{transfinite} ordinal numbers smaller than \(\omega\), which is thus the smallest of them. By the definition of \(\Lim_{\nu} \alpha_\nu\) given in \Go{en-M49-s14}{§ 14}, we obviously have \(\omega = \Lim_{\nu} \nu\).

B. “\emph{If \(\alpha\) is any number of the second number class, then the next greater number of the same number class is \(\alpha + 1\).}”

\Sp{Proof}. Let \(F\) be a well-ordered set of type \(\alpha\) and cardinal number \(\aleph_0\):
\[\bar{F} = \alpha, \tag{5}\]
\[\bar{\alpha} = \aleph_0. \tag{6}\]
If \(g\) is a newly added element, we have
\[\alpha + 1 = \overline{(F, g)}. \tag{7}\]
Since \(F\) is a segment of \((F, g)\), we have
\[\alpha + 1 > \alpha. \tag{8}\]
Also
\[\overline{\alpha + 1} = \bar{\alpha} + 1 = \aleph_0 + 1 = \aleph_0 \quad (\text{§ 6}).\]

So the number \(\alpha + 1\) belongs to the second number class. But there are no ordinal numbers between \(\alpha\) and \(\alpha + 1\), for every number \(\gamma\) \NFolio{M49}{222}that is \(< \alpha + 1\) is the type of a segment of \((F, g)\). Such a segment can only be either \(F\) or a segment of \(F\). Hence \(\gamma\) is either \(=\) or \(< \alpha\).~---

C. “\emph{If \(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots \alpha_\nu,\penalty300  \ldots\) is any fundamental sequence of numbers of the first or second number class, then the number \(\Lim_{\nu} \alpha_\nu\) that follows it immediately in magnitude} (\Go{en-M49-s14}{§ 14}) \emph{also belongs to the second number class.}”

\Sp{Proof}. By \Go{en-M49-s14}{§ 14} we get the number \(\Lim_{\nu} \alpha_\nu\) from the fundamental sequence \(\{\alpha_\nu\}\) by forming another sequence \(\beta_1,\penalty300  \beta_2,\penalty300  \ldots \beta_\nu,\penalty300  \ldots\) such that
\[\beta_1 = \alpha_1, \beta_2 = \alpha_2 - \alpha_1, \ldots \beta_{\nu+1} = \alpha_{\nu+1} - \alpha_\nu, \ldots.\]
Now if \(G_1,\penalty300  G_2,\penalty300  \ldots G_\nu,\penalty300  \ldots\) are well-ordered sets such that
\[\bar{G}_\nu = \beta_\nu,\]
then
\[G = (G_1, G_2, \ldots G_\nu, \ldots)\]
is also a well-ordered set and
\[\Lim_{\nu} \alpha_\nu = \bar{G}.\]
So we need only show that
\[\bar{\bar{G}} = \aleph_0.\]

But since the numbers \(\beta_1,\penalty300  \beta_2,\penalty300  \ldots \beta_\nu,\penalty300  \ldots\) belong to the first or second number class,
\[\bar{\bar{G}}_\nu \leqq \aleph_0,\]
and hence
\[\bar{\bar{G}} \leqq \aleph_0 \cdot \aleph_0 = \aleph_0.\]
In any case, \(G\) is a transfinite set, so the case \(\bar{\bar{G}} < \aleph_0\) is ruled out.~---

\ShortRule
We call two \emph{fundamental sequences} \(\{\alpha_\nu\}\) and \(\{\alpha_\nu'\}\) of numbers of the first or second number class (\Go{en-M46-s10}{§ 10}) ‘\emph{coherent}’, in symbols
\[\{\alpha_\nu\} \parallel \{\alpha_\nu'\}, \tag{9}\]
if for \emph{every} \(\nu\) there are finite numbers \(\lambda_0\), \(\mu_0\) such that
\[\alpha_\lambda' > \alpha_\nu, \quad \lambda \geqq \lambda_0 \tag{10}\]
and
\[\alpha_\mu > \alpha_\nu', \quad \mu \geqq \mu_0. \tag{11}\]

\ShortRule
\NFolio{M49}{223}D. “\emph{The limit numbers \(\Lim_{\nu} \alpha_\nu\) and \(\Lim_{\nu} \alpha_\nu'\) of two fundamental sequences \(\{\alpha_\nu\}\), \(\{\alpha_\nu'\}\) are equal if and only if \(\{\alpha_\nu\} \parallel \{\alpha_\nu'\}\).}”

\Sp{Proof}. For brevity we put \(\Lim_{\nu} \alpha_\nu = \beta\), \(\Lim_{\nu} \alpha_\nu' = \gamma\).

Suppose first that \(\{\alpha_\nu\} \parallel \{\alpha_\nu'\}\). We claim that \(\beta = \gamma\). For if \(\beta\) were not equal to \(\gamma\), one of these two numbers would have to be the smaller, say \(\beta < \gamma\). From some \(\nu\) onward we would have \(\alpha_\nu' > \beta\) (\Go{en-M49-s14}{§ 14}), and so by (11) we would also have \(\alpha_\mu > \beta\) from some \(\mu\) onward. But this is impossible, since \(\beta = \Lim_{\nu} \alpha_\nu\), so that for every \(\mu\) we have \(\alpha_\mu < \beta\).

Conversely, suppose that \(\beta = \gamma\). Then because \(\alpha_\nu < \gamma\), we must have \(\alpha_\lambda' > \alpha_\nu\) from some \(\lambda\) onward, and because \(\alpha_\nu' < \beta\), we must have \(\alpha_\mu > \alpha_\nu'\) from some \(\mu\) onward; that is, \(\{\alpha_\nu\} \parallel \{\alpha_\nu'\}\).

E. “\emph{If \(\alpha\) is any number of the second number class and \(\nu_0\) is an arbitrary finite ordinal number, then \(\nu_0 + \alpha = \alpha\) and hence also \(\alpha - \nu_0 = \alpha\).}”

\Sp{Proof}. We first check that the theorem is true when \(\alpha = \omega\). We have
\[\begin{gathered} \omega = \overline{(f_1, f_2, \ldots f_\nu, \ldots)}, \\ \nu_0 = \overline{(g_1, g_2, \ldots g_{\nu_0})}, \end{gathered}\]
and hence
\[\nu_0 + \omega = \overline{(g_1, g_2, \ldots g_{\nu_0}, f_1, f_2, \ldots f_\nu, \ldots)} = \omega.\]
But if \(\alpha > \omega\), we have
\[\begin{gathered} \alpha = \omega + (\alpha - \omega), \\ \nu_0 + \alpha = (\nu_0 + \omega) + (\alpha - \omega) = \omega + (\alpha - \omega) = \alpha. \end{gathered}\]

F. “\emph{If \(\nu_0\) is any finite ordinal number, then \(\nu_0 \cdot \omega = \omega\).}”

\Sp{Proof}. To get a set of type \(\nu_0 \cdot \omega\), we substitute sets \((g_{\nu,1},\penalty300  g_{\nu,2},\penalty300  \ldots g_{\nu,\nu_0})\) of type \(\nu_0\) for the individual elements \(f_\nu\) of the set \((f_1,\penalty300  f_2,\penalty300  \ldots f_\nu,\penalty300  \ldots)\). We get the set
\[(g_{1,1}, g_{1,2}, \ldots g_{1,\nu_0}, g_{2,1}, \ldots g_{2,\nu_0}, \ldots g_{\nu,1}, g_{\nu,2}, \ldots g_{\nu,\nu_0}, \ldots),\]
which is obviously similar to the set \(\{f_\nu\}\); hence
\[\nu_0\omega = \omega.\]
We can reach the same result more briefly as follows: by (24), \Go{en-M49-s14}{§ 14}, since \(\omega = \Lim_{\nu} \nu\), we have
\[\nu_0\omega = \Lim_{\nu} \nu_0\nu.\]
On the other hand,
\[\{\nu_0\nu\} \parallel \{\nu\},\]
so
\[\Lim_{\nu} \nu_0\nu = \Lim_{\nu} \nu = \omega,\]
and therefore
\[\nu_0\omega = \omega.\]

\NFolio{M49}{224}G. “\emph{We always have}
\[(\alpha + \nu_0)\omega = \alpha\omega,\]
\emph{where \(\alpha\) is understood to be a number of the second number class and \(\nu_0\) one of the first.}”

\Sp{Proof}. We have
\[\Lim_{\nu} \nu = \omega.\]

By (24), \Go{en-M49-s14}{§ 14}, we therefore have
\[(\alpha + \nu_0)\omega = \Lim_{\nu} (\alpha + \nu_0)\nu.\]
But
\[\begin{aligned} (\alpha + \nu_0)\nu &= \overset{1}{\overset{\smile}{(\alpha + \nu_0)}} + \overset{2}{\overset{\smile}{(\alpha + \nu_0)}} + \cdots + \overset{\nu}{\overset{\smile}{(\alpha + \nu_0)}} \\ &= \alpha + \overset{1}{\overset{\smile}{(\nu_0 + \alpha)}} + \overset{2}{\overset{\smile}{(\nu_0 + \alpha)}} + \cdots + \overset{\nu - 1}{\overset{\smile}{(\nu_0 + \alpha)}} + \nu_0 \\ &= \overset{1}{\overset{\smile}{\alpha}} + \overset{2}{\overset{\smile}{\alpha}} + \cdots + \overset{\nu}{\overset{\smile}{\alpha}} + \nu_0 \\ &= \alpha\nu + \nu_0. \end{aligned}\]
Now, as is easy to see,
\[\{\alpha\nu + \nu_0\} \parallel \{\alpha\nu\},\]
and consequently
\[\Lim_{\nu} (\alpha + \nu_0)\nu = \Lim_{\nu} (\alpha\nu + \nu_0) = \Lim_{\nu} \alpha\nu = \alpha\omega.\]

H. “\emph{If \(\alpha\) is any number of the second number class, then the totality \(\{\alpha'\}\) of all numbers \(\alpha'\) of the first and second number classes that are less than \(\alpha\), taken in their order of magnitude, forms a well-ordered set of type \(\alpha\).}”

\Sp{Proof}. Let \(F\) be a well-ordered set such that \(\bar{F} = \alpha\); let \(f_1\) be the lowest element of \(F\). If \(\alpha'\) is an arbitrary ordinal number \(< \alpha\), there is (\Go{en-M49-s14}{§ 14}) a definite segment \(A'\) of \(F\) such that
\[\bar{A}' = \alpha';\]
conversely, each segment \(A'\) determines by its type \(\bar{A}' = \alpha'\) a number \(\alpha' < \alpha\) of the first or second number class. For since \(\bar{\bar{F}} = \aleph_0\), \(\bar{\bar{A}}'\) can only be a finite cardinal number or \(\aleph_0\).

The segment \(A'\) is determined by an element \(f' \succ f_1\) of \(F\), and conversely every element \(f' \succ f_1\) of \(F\) determines a segment \(A'\) of \(F\). Let \(f'\) and \(f''\) be two elements \(\succ f_1\) of \(F\), let \(A'\) and \(A''\) be the segments of \(F\) they determine, and let \(\alpha'\) and \(\alpha''\) be their order types. If, say, \(f' \prec f''\), then (\Go{en-M49-s13}{§ 13}) \(A' < A''\) and hence \(\alpha' < \alpha''\).

\NFolio{M49}{225}If we therefore put \(F = (f_1, F')\), then by putting the element \(f'\) of \(F'\) into correspondence with the element \(\alpha'\) of \(\{\alpha'\}\) we get a mapping between these two sets. Thus
\[\overline{\{\alpha'\}} = \overline{F'}.\]
But \(\bar{F}' = \alpha - 1\), and by Theorem E, \(\alpha - 1 = \alpha\), so
\[\overline{\{\alpha'\}} = \alpha.\]
Since \(\bar{\alpha} = \aleph_0\), we also have \(\overline{\overline{\{\alpha'\}}} = \aleph_0\); we therefore have the following theorem:

I. “\emph{The set \(\{\alpha'\}\) of all numbers \(\alpha'\) of the first and second number classes that are less than a number \(\alpha\) of the second number class has cardinal number \(\aleph_0\).}”

K. “\emph{Every number \(\alpha\) of the second number class either arises from a next smaller number \(\alpha_{-1}\) by adding \(1\):}
\[\alpha = \alpha_{-1} + 1;\]
\emph{or a fundamental sequence \(\{\alpha_\nu\}\) of numbers of the first or second number class can be given such that}
\[\alpha = \Lim_{\nu} \alpha_\nu.\text{”}\]

\Sp{Proof}. Let \(\alpha = \bar{F}\). If \(F\) has an element \(g\) highest in rank, then \(F = (A, g)\), where \(A\) is the segment of \(F\) determined by \(g\). We then have the first case, namely
\[\alpha = \bar{A} + 1 = \alpha_{-1} + 1.\]
So there is a \emph{next smaller} number, and that is the number we call \(\alpha_{-1}\).

But if \(F\) has no highest element, we look at the totality \(\{\alpha'\}\) of all numbers of the first and second number classes that are less than \(\alpha\). By Theorem H, the set \(\{\alpha'\}\) in its order of magnitude is similar to the set \(F\); thus none of the \emph{numbers \(\alpha'\)} is the greatest. By Theorem I, the set \(\{\alpha'\}\) can be put in the form \(\{\alpha_\nu'\}\) of a singly infinite sequence. If we start from \(\alpha_1'\), then in this order of precedence, which differs from the order of magnitude, the terms that come next, \(\alpha_2', \alpha_3' \ldots\), will in general be smaller than \(\alpha_1'\); but in any case there are terms farther along that are \(> \alpha_1'\). For \(\alpha_1'\) cannot be greater than all the other terms, since there is no greatest among the numbers \(\{\alpha_\nu'\}\). Let the number \(\alpha_\nu'\) with the smallest index among those greater than \(\alpha_1'\) be \(\alpha_{\varrho_2}'\). Similarly, let \(\alpha_{\varrho_3}'\) be the number in the sequence \(\{\alpha_\nu'\}\) with the smallest index among those greater than \(\alpha_{\varrho_2}'\). Continuing in this way, we get an infinite sequence of increasing numbers, a fundamental sequence:
\[\alpha_1', \alpha_{\varrho_2}', \alpha_{\varrho_3}', \ldots \alpha_{\varrho_\nu}', \ldots.\]
\NFolio{M49}{226}We have
\[\begin{gathered} 1 < \varrho_2 < \varrho_3 < \cdots < \varrho_\nu < \varrho_{\nu+1}, \cdots, \\ \alpha_1' < \alpha_{\varrho_2}' < \alpha_{\varrho_3}' < \cdots < \alpha_{\varrho_\nu}' < \alpha_{\varrho_{\nu+1}}', \cdots, \\ \alpha_\mu' < \alpha_{\varrho_\nu}' \text{ whenever } \mu < \varrho_\nu, \end{gathered}\]
and since obviously \(\nu \eqqless \varrho_\nu\), we always have
\[\alpha_\nu' \leqq \alpha_{\varrho_\nu}'.\]
We see from this that every number \(\alpha_\nu'\), and hence every number \(\alpha' < \alpha\), is exceeded by numbers \(\alpha_{\varrho_\nu}'\) for sufficiently large values of \(\nu\).

But \(\alpha\) is the number that comes next in order of magnitude after all the numbers \(\alpha'\), and hence it is also the next greater number with respect to all the \(\alpha_{\varrho_\nu}'\). So if we put \(\alpha_1' = \alpha_1\), \(\alpha_{\varrho_{\nu+1}}' = \alpha_{\nu+1}\), we have
\[\alpha = \Lim_{\nu} \alpha_\nu.\]

\ShortRule
Theorems B, C, \(\ldots\) K show that the numbers of the second number class arise from smaller numbers in two ways. Some, which we call \emph{numbers of the first kind}, are obtained from a next smaller number \(\alpha_{-1}\) by adding \(1\), according to the formula
\[\alpha = \alpha_{-1} + 1;\]
the others, which we call \emph{numbers of the second kind}, are such that \emph{there is no next smaller number \(\alpha_{-1}\) at all}. But these arise from \emph{fundamental sequences} \(\{\alpha_\nu\}\) as their \emph{limit numbers}, according to the formula
\[\alpha = \Lim_{\nu} \alpha_\nu.\]
Here \(\alpha\) is the number that comes \emph{next} in order of magnitude after all the numbers \(\alpha_\nu\).

We call these two ways in which greater numbers arise from smaller ones the \emph{first and second principles of generation} of the numbers of the second number class.

\Head{\SecMark{M49-s16}{§ 16. The Cardinality of the Second Number Class Is Equal to the Second Transfinite Cardinal Number in Order of Magnitude, Aleph-One}§ 16.}
\Head{The Cardinality of the Second Number Class Is Equal to the Second Transfinite Cardinal Number in Order of Magnitude, Aleph-One.}
Before we turn in the following sections to a closer study of the numbers of the second number class and the lawfulness that governs them, we want to answer the question of which cardinal number belongs to the set \(Z(\aleph_0) = \{\alpha\}\) of all these numbers.

\NFolio{M49}{227}A. “\emph{The totality \(\{\alpha\}\) of all numbers \(\alpha\) of the second number class forms, in order of magnitude, a well-ordered set.}”

\Sp{Proof}. If by \(A_\alpha\) we mean the totality, in order of magnitude, of all numbers of the \emph{second} number class that are less than a given number \(\alpha\), then \(A_\alpha\) is a well-ordered set of type \(\alpha - \omega\). This follows from Theorem H, \Go{en-M49-s15}{§ 15}. The set of all numbers \(\alpha'\) of the \emph{first} and \emph{second} number classes, denoted there by \(\{\alpha'\}\), is made up of \(\{\nu\}\) and \(A_\alpha\), so that
\[\{\alpha'\} = (\{\nu\}, A_\alpha).\]
Hence
\[\overline{\{\alpha'\}} = \overline{\{\nu\}} + \overline{A_\alpha},\]
and since
\[\overline{\{\alpha'\}} = \alpha, \quad \overline{\{\nu\}} = \omega,\]
we have
\[\overline{A_\alpha} = \alpha - \omega.\]

Let \(J\) be any subset of \(\{\alpha\}\) such that there are numbers in \(\{\alpha\}\) greater than all the numbers in \(J\). Let \(\alpha_0\), say, be one of these numbers. Then \(J\) is also a subset of \(A_{\alpha_0+1}\), and one for which at least the number \(\alpha_0\) in \(A_{\alpha_0+1}\) is greater than all the numbers in \(J\). Since \(A_{\alpha_0+1}\) is a well-ordered set, there must (\Go{en-M49-s12}{§ 12}) be a number \(\alpha'\) in \(A_{\alpha_0+1}\), and hence also in \(\{\alpha\}\), that comes next after all the numbers in \(J\). Thus \(\{\alpha\}\) satisfies condition II, \Go{en-M49-s12}{§ 12}; it also satisfies condition I, \Go{en-M49-s12}{§ 12}, since \(\{\alpha\}\) has \(\omega\) as its least number.~---

If we now apply Theorems A and \emph{C}, \Go{en-M49-s12}{§ 12}, to the well-ordered set \(\{\alpha\}\), we get the following theorems:

B. “\emph{Every totality of distinct numbers of the first and second number classes has a least number, a minimum.}”

C. “\emph{Every totality of distinct numbers of the first and second number classes, taken in order of magnitude, forms a well-ordered set.}”

\ShortRule
The first thing to show now is that the cardinality of the second number class differs from that of the first, which is \(\aleph_0\).

D. “\emph{The cardinality of the totality \(\{\alpha\}\) of all numbers \(\alpha\) of the second number class is not equal to \(\aleph_0\).}”

\Sp{Proof}. If \(\overline{\overline{\{\alpha\}}} = \aleph_0\), then we could put the totality \(\{\alpha\}\) in the form of a singly infinite sequence
\[\gamma_1, \gamma_2, \ldots, \gamma_\nu, \ldots,\]
so that \(\{\gamma_\nu\}\) would represent the totality of \emph{all} numbers of the second \NFolio{M49}{228}number class in an order of precedence different from their order of magnitude, and \(\{\gamma_\nu\}\) would no more contain a greatest number than \(\{\alpha\}\) does.

Starting from \(\gamma_1\), let \(\gamma_{\varrho_2}\) be the term of that sequence \(> \gamma_1\) with the smallest index, \(\gamma_{\varrho_3}\) the term \(> \gamma_{\varrho_2}\) with the smallest index, and so on. We get an infinite sequence of increasing numbers
\[\gamma_1, \gamma_{\varrho_2}, \ldots \gamma_{\varrho_\nu}, \ldots,\]
such that
\[\begin{gathered} 1 < \varrho_2 < \varrho_3 \cdots \varrho_\nu < \varrho_{\nu+1}, \cdots, \\ \gamma_1 < \gamma_{\varrho_2} < \gamma_{\varrho_3} \cdots \gamma_{\varrho_\nu} < \gamma_{\varrho_{\nu+1}}, \\ \gamma_\nu \leqq \gamma_{\varrho_\nu}. \end{gathered}\]
By Theorem C, \Go{en-M49-s15}{§ 15}, there would be a definite number \(\delta\) of the second number class, namely
\[\delta = \Lim_{\nu} \gamma_{\varrho_\nu},\]
greater than all the \(\gamma_{\varrho_\nu}\); consequently we would also have
\[\delta > \gamma_\nu\]
for every \(\nu\).

But \(\{\gamma_\nu\}\) contains \emph{all} numbers of the second number class, and therefore also the number \(\delta\); so for a definite \(\nu_0\) we would have
\[\delta = \gamma_{\nu_0},\]
which is incompatible with the relation \(\delta > \gamma_{\nu_0}\). The assumption \(\overline{\overline{\{\alpha\}}} = \aleph_0\) thus leads to a contradiction.

E. “\emph{An arbitrary totality \(\{\beta\}\) of distinct numbers \(\beta\) of the second number class, if infinite, has either the cardinal number \(\aleph_0\) or the cardinal number \(\overline{\overline{\{\alpha\}}}\) of the second number class.}”

\Sp{Proof}. The set \(\{\beta\}\) in its order of magnitude is a subset of the well-ordered set \(\{\alpha\}\), and hence by Theorem O, \Go{en-M49-s13}{§ 13}, it is similar either to a segment \(A_{\alpha_0}\) of the latter (that is, to the totality of all numbers of the second number class that are \(< \alpha_0\), taken in order of magnitude) or to the totality \(\{\alpha\}\) itself. As was shown in the proof of Theorem A, \(\overline{A_{\alpha_0}} = \alpha_0 - \omega\).

Thus we have either \(\overline{\{\beta\}} = \alpha_0 - \omega\) or \(\overline{\{\beta\}} = \overline{\{\alpha\}}\), so \(\overline{\overline{\{\beta\}}}\) is either \(= \overline{\alpha_0 - \omega}\) or \(= \overline{\overline{\{\alpha\}}}\). But \(\overline{\alpha_0 - \omega}\) is either a finite cardinal number or \(= \aleph_0\) (Theorem I, \Go{en-M49-s15}{§ 15}). The first case is ruled out here, since \(\{\beta\}\) is assumed to be an infinite set. Thus the cardinal number \(\overline{\overline{\{\beta\}}}\) is either \(= \aleph_0\) or \(= \overline{\overline{\{\alpha\}}}\).

F. “\emph{The cardinality of the second number class \(\{\alpha\}\) is the second transfinite cardinal number in order of magnitude, aleph-one.}”

\NFolio{M49}{229}\Sp{Proof}. There is no cardinal number \(\mathfrak{a}\) that is \(> \aleph_0\) and \(< \overline{\overline{\{\alpha\}}}\). For otherwise, by \Go{en-M46-s2}{§ 2}, there would have to be an infinite subset \(\{\beta\}\) of \(\{\alpha\}\) such that \(\overline{\overline{\{\beta\}}} = \mathfrak{a}\).

But by Theorem E, which we have just proved, the subset \(\{\beta\}\) has either the cardinal number \(\aleph_0\) or the cardinal number \(\overline{\overline{\{\alpha\}}}\). So the cardinal number \(\overline{\overline{\{\alpha\}}}\) is necessarily the next cardinal number in order of magnitude after \(\aleph_0\), which we call \(\aleph_1\).

In the second number class \(Z(\aleph_0)\) we therefore have the natural \emph{representative} of the second transfinite cardinal number in order of magnitude, \emph{aleph-one.}

\Head{\SecMark{M49-s17}{§ 17. Numbers of the Form ωμν₀ + ωμ-1ν1 + …+ νμ}§ 17.}
\Head{Numbers of the Form \(\omega^\mu\nu_0 + \omega^{\mu-1}\nu_1 + \cdots + \nu_\mu\).}
It is useful first to become familiar with those numbers of \(Z(\aleph_0)\) that are integral algebraic functions of finite degree in \(\omega\). Every such number can be put, and in only one way, in the form
\[\varphi = \omega^\mu\nu_0 + \omega^{\mu-1}\nu_1 + \cdots + \nu_\mu, \tag{1}\]
where \(\mu\), \(\nu_0\) are finite and nonzero, but \(\nu_1, \nu_2, \ldots \nu_\mu\) may also be zero. This rests on the fact that
\[\omega^{\mu'}\nu' + \omega^\mu\nu = \omega^\mu\nu \tag{2}\]
if \(\mu' < \mu\) and \(\nu > 0\), \(\nu' > 0\).

For by (8), \Go{en-M49-s14}{§ 14}, we have
\[\omega^{\mu'}\nu' + \omega^\mu\nu = \omega^{\mu'}(\nu' + \omega^{\mu-\mu'}\nu),\]
and by Theorem E, \Go{en-M49-s15}{§ 15},
\[\nu' + \omega^{\mu-\mu'}\nu = \omega^{\mu-\mu'}\nu.\]
Thus in an aggregate of the form
\[\cdots + \omega^{\mu'}\nu' + \omega^\mu\nu + \cdots\]
we can drop all terms that have terms of higher degree in \(\omega\) somewhere to their right. We can continue this procedure until we reach the form given in (1). We also point out that
\[\omega^\mu\nu + \omega^\mu\nu' = \omega^\mu(\nu + \nu'). \tag{3}\]
Now let us compare the number \(\varphi\) with a number \(\psi\) of the same kind:
\[\psi = \omega^\lambda\varrho_0 + \omega^{\lambda-1}\varrho_1 + \cdots + \varrho_\lambda. \tag{4}\]
If \(\mu\) and \(\lambda\) differ and, say, \(\mu < \lambda\), then by (2) we have
\[\varphi + \psi = \psi,\]
and hence
\[\varphi < \psi.\]

\NFolio{M49}{230}If \(\mu = \lambda\) and \(\nu_0\) and \(\varrho_0\) differ, with, say, \(\nu_0 < \varrho_0\), then by (2) we have
\[\varphi + \left( \omega^\lambda(\varrho_0 - \nu_0) + \omega^{\lambda-1}\varrho_1 + \cdots + \varrho_\mu \right) = \psi,\]
and hence also
\[\varphi < \psi.\]
Finally, if
\[\mu = \lambda, \quad \nu_0 = \varrho_0, \nu_1 = \varrho_1, \ldots \nu_{\sigma-1} = \varrho_{\sigma-1}, \quad \sigma \eqqless \mu,\]
but \(\nu_\sigma\) differs from \(\varrho_\sigma\) and, say, \(\nu_\sigma < \varrho_\sigma\), then by (2) we have
\[\varphi + \left( \omega^{\lambda-\sigma}(\varrho_\sigma - \nu_\sigma) + \omega^{\lambda-\sigma-1}\varrho_{\sigma+1} + \cdots + \varrho_\mu \right) = \psi,\]
and hence again
\[\varphi < \psi.\]

So we see that the numbers represented by the expressions \(\varphi\) and \(\psi\) can be equal only if the expressions are completely identical.

The \emph{addition} of \(\varphi\) and \(\psi\) gives the following result:

1) If \(\mu < \lambda\), then, as already noted above,
\[\varphi + \psi = \psi.\]

2) If \(\mu = \lambda\), we have
\[\varphi + \psi = \omega^\lambda(\nu_0 + \varrho_0) + \omega^{\lambda-1}\varrho_1 + \cdots + \varrho_\lambda.\]

3) If \(\mu > \lambda\), we have
\[\begin{aligned} \varphi + \psi = {} & \omega^\mu\nu_0 + \omega^{\mu-1}\nu_1 + \cdots + \omega^{\lambda+1}\nu_{\mu-\lambda-1} + \omega^\lambda(\nu_{\mu-\lambda} + \varrho_0) \\ & + \omega^{\lambda-1}\varrho_1 + \cdots + \varrho_\lambda. \end{aligned}\]
To multiply \(\varphi\) and \(\psi\), we note that if \(\varrho\) is a nonzero finite number, the following formula holds:
\[\varphi\varrho = \omega^\mu\nu_0\varrho + \omega^{\mu-1}\nu_1 + \cdots + \nu_\mu. \tag{5}\]
We get it easily by working out the sum \(\varphi + \varphi + \cdots + \varphi\) of \(\varrho\) terms.

By applying Theorem G, \Go{en-M49-s15}{§ 15}, repeatedly and taking F, \Go{en-M49-s15}{§ 15}, into account, we also get
\[\varphi\omega = \omega^{\mu+1}, \tag{6}\]
and hence
\[\varphi\omega^\lambda = \omega^{\mu+\lambda}. \tag{7}\]

By the distributive law [(8), \Go{en-M49-s14}{§ 14}],
\[\varphi\psi = \varphi\omega^\lambda\varrho_0 + \varphi\omega^{\lambda-1}\varrho_1 + \cdots + \varphi\omega\varrho_{\lambda-1} + \varphi\varrho_\lambda.\]
Formulas (4), (5), and (7) therefore give the following result:

1) If \(\varrho_\lambda = 0\), we have
\[\varphi\psi = \omega^{\mu+\lambda}\varrho_0 + \omega^{\mu+\lambda-1}\varrho_1 + \cdots + \omega^{\mu+1}\varrho_{\lambda-1} = \omega^\mu\psi.\]

2) If \(\varrho_\lambda\) is not \(= 0\), then
\[\begin{aligned} \varphi\psi = {} & \omega^{\mu+\lambda}\varrho_0 + \omega^{\mu+\lambda-1}\varrho_1 + \cdots + \omega^{\mu+1}\varrho_{\lambda-1} + \omega^\mu\nu_0\varrho_\lambda \\ & + \omega^{\mu-1}\nu_1 + \cdots + \nu_\mu. \end{aligned}\]

\NFolio{M49}{231}We come to a remarkable decomposition of the numbers \(\varphi\) as follows. Let
\[\varphi = \omega^\mu\varkappa_0 + \omega^{\mu_1}\varkappa_1 + \cdots + \omega^{\mu_\tau}\varkappa_\tau, \tag{8}\]
where
\[\mu > \mu_1 > \mu_2 > \cdots > \mu_\tau \geqq 0\]
and \(\varkappa_0, \varkappa_1, \ldots \varkappa_\tau\) are nonzero finite numbers. Then
\[\varphi = (\omega^{\mu_1}\varkappa_1 + \omega^{\mu_2}\varkappa_2 + \cdots + \omega^{\mu_\tau}\varkappa_\tau)(\omega^{\mu-\mu_1}\varkappa_0 + 1).\]
By applying this formula repeatedly, we get
\[\varphi = \omega^{\mu_\tau}\varkappa_\tau(\omega^{\mu_{\tau-1}-\mu_\tau}\varkappa_{\tau-1} + 1)(\omega^{\mu_{\tau-2}-\mu_{\tau-1}}\varkappa_{\tau-2} + 1) \cdots (\omega^{\mu-\mu_1}\varkappa_0 + 1).\]
But
\[\omega^\lambda\varkappa + 1 = (\omega^\lambda + 1)\varkappa\]
if \(\varkappa\) is a nonzero finite number, so we have:
\[\begin{gathered} \varphi = \omega^{\mu_\tau}\varkappa_\tau(\omega^{\mu_{\tau-1}-\mu_\tau} + 1)\varkappa_{\tau-1}(\omega^{\mu_{\tau-2}-\mu_{\tau-1}} + 1)\varkappa_{\tau-2} \ldots \\ \ldots (\omega^{\mu-\mu_1} + 1)\varkappa_0. \end{gathered} \tag{9}\]
The factors \(\omega^\lambda + 1\) that occur here are all \emph{indecomposable}, and a number \(\varphi\) can be represented in this product form \emph{in only one way}. If \(\mu_\tau = 0\), then \(\varphi\) is of the \emph{first} kind; in all other cases it is of the \emph{second} kind.

The apparent discrepancy between the formulas in this section and those already given in \Go{en-f-M21b-585}{vol. XXI, p. 585} (Grundl. p. 41) is due solely to the change in how we write the product of two numbers: we now put the multiplicand on the left and the multiplier on the right, whereas then we followed the opposite rule.

\Head{\SecMark{M49-s18}{§ 18. The Power γα in the Domain of the Second Number Class}§ 18.}
\Head{The Power \(\gamma^\alpha\) in the Domain of the Second Number Class.}
Let \(\xi\) be a \emph{variable} whose domain consists of the numbers of the first and second number classes, including \(0\). Let \(\gamma\) and \(\delta\) be two \emph{constants} belonging to the same domain, with
\[\delta > 0, \quad \gamma > 1.\]

We can then prove the following theorem:

A. “\emph{There is a single, completely determined, single-valued function \(f(\xi)\) of the variable \(\xi\) that satisfies the following conditions:}

1) \(f(0) = \delta\).

2) \emph{If \(\xi'\) and \(\xi''\) are two arbitrary values of \(\xi\), and if}
\[\xi' < \xi'',\]
\emph{then}
\[f(\xi') < f(\xi'').\]

\NFolio{M49}{232}3) \emph{For every value of \(\xi\) we have}
\[f(\xi + 1) = f(\xi)\gamma.\]

4) \emph{If \(\{\xi_\nu\}\) is an arbitrary fundamental sequence, so is \(\{f(\xi_\nu)\}\), and if}
\[\xi = \Lim_{\nu} \xi_\nu,\]
\emph{then}
\[f(\xi) = \Lim_{\nu} f(\xi_\nu).\text{”}\]

\Sp{Proof}. By 1) and 3) we have
\[f(1) = \delta\gamma, f(2) = \delta\gamma\gamma, f(3) = \delta\gamma\gamma\gamma, \ldots,\]
and since \(\delta > 0\), \(\gamma > 1\), we have
\[f(1) < f(2) < f(3) < \cdots < f(\nu) < f(\nu + 1), \cdots.\]
Thus the function \(f(\xi)\) is completely determined on the domain \(\xi < \omega\).

Now suppose the theorem is established for all values of \(\xi\) that are \(< \alpha\), where \(\alpha\) is any number of the second number class. Then it also holds for \(\xi \leqq \alpha\). For if \(\alpha\) is of the \emph{first} kind, it follows from 3) that
\[f(\alpha) = f(\alpha_{-1})\gamma > f(\alpha_{-1});\]
so conditions 2), 3), 4) are satisfied for \(\xi \leqq \alpha\) as well. But if \(\alpha\) is of the \emph{second} kind and \(\{\alpha_\nu\}\) is a fundamental sequence such that \(\Lim_{\nu} \alpha_\nu = \alpha\), it follows from 2) that \(\{f(\alpha_\nu)\}\) is also a fundamental sequence, and from 4) that \(f(\alpha) = \Lim_{\nu} f(\alpha_\nu)\). If we take another fundamental sequence \(\{\alpha_\nu'\}\) such that \(\Lim_{\nu} \alpha_\nu' = \alpha\), then by 2) the two fundamental sequences \(\{f(\alpha_\nu)\}\) and \(\{f(\alpha_\nu')\}\) are coherent; so we also have \(f(\alpha) = \Lim_{\nu} f(\alpha_\nu')\). Thus in this case too the value \(f(\alpha)\) is \emph{uniquely} determined.

If \(\alpha'\) is any number \(< \alpha\), we easily see that \(f(\alpha') < f(\alpha)\). So conditions 2), 3), 4) are satisfied for \(\xi \eqqless \alpha\) as well. It follows that the theorem holds \emph{for all values} of \(\xi\).

For if there were exceptional values of \(\xi\) for which the theorem did not hold, then by Theorem B, \Go{en-M49-s16}{§ 16}, one of them, which we call \(\alpha\), would have to be the \emph{least}. The theorem would then hold for \(\xi < \alpha\), but not for \(\xi \leqq \alpha\), in contradiction to what we have just proved.

Thus on the whole domain of \(\xi\) there is \emph{one} and only one function \(f(\xi)\) that satisfies conditions 1) through 4).

\ShortRule
\NFolio{M49}{233}If we give the constant \(\delta\) the value \(1\) and then denote the function \(f(\xi)\) by
\[\gamma^\xi,\]
we can state the following theorem:

B. “\emph{If \(\gamma\) is an arbitrary constant \(> 1\) belonging to the first or second number class, there is a completely determined function \(\gamma^\xi\) of \(\xi\) such that}

1) \(\gamma^0 = 1\).

2) \emph{If \(\xi' < \xi''\), then \(\gamma^{\xi'} < \gamma^{\xi''}\).}

3) \emph{For every value of \(\xi\) we have \(\gamma^{\xi+1} = \gamma^\xi\gamma\).}

4) \emph{If \(\{\xi_\nu\}\) is a fundamental sequence, then so is \(\{\gamma^{\xi_\nu}\}\), and if \(\xi = \Lim_{\nu} \xi_\nu\), we also have}
\[\gamma^\xi = \Lim_{\nu} \gamma^{\xi_\nu}.\text{”}\]

But we can also state the following theorem:

C. “\emph{If \(f(\xi)\) is the function of \(\xi\) characterized in Theorem} A, \emph{then}
\[f(\xi) = \delta\gamma^\xi.\text{”}\]

\Sp{Proof}. From (24), \Go{en-M49-s14}{§ 14}, we easily see that the function \(\delta\gamma^\xi\) satisfies not only conditions 1), 2), 3) of Theorem A, but also its condition 4). Since the function \(f(\xi)\) is unique, it must therefore be identical to \(\delta\gamma^\xi\).

D. “\emph{If \(\alpha\) and \(\beta\) are two arbitrary numbers of the first or second number class, with \(0\) included, then}
\[\gamma^{\alpha+\beta} = \gamma^\alpha\gamma^\beta.\text{”}\]

\Sp{Proof}. We consider the function \(\varphi(\xi) = \gamma^{\alpha+\xi}\).

Since by formula (23), \Go{en-M49-s14}{§ 14},
\[\Lim_{\nu} (\alpha + \xi_\nu) = \alpha + \Lim_{\nu} \xi_\nu,\]
we see that \(\varphi(\xi)\) satisfies the following four conditions:

1) \(\varphi(0) = \gamma^\alpha\).

2) If \(\xi' < \xi''\), then \(\varphi(\xi') < \varphi(\xi'')\).

3) For every value of \(\xi\) we have \(\varphi(\xi + 1) = \varphi(\xi)\gamma\).

4) If \(\{\xi_\nu\}\) is a fundamental sequence such that \(\Lim_{\nu} \xi_\nu = \xi\), then
\[\varphi(\xi) = \Lim_{\nu} \varphi(\xi_\nu).\]

By Theorem C, then, with \(\delta = \gamma^\alpha\), we have
\[\varphi(\xi) = \gamma^\alpha\gamma^\xi.\]
If we put \(\xi = \beta\) here, it follows that
\[\gamma^{\alpha+\beta} = \gamma^\alpha\gamma^\beta.\]

E. “\emph{If \(\alpha\) and \(\beta\) are two arbitrary numbers of the first or second number class, with \(0\) included, then}
\[\gamma^{\alpha\beta} = (\gamma^\alpha)^\beta.\text{”}\]

\NFolio{M49}{234}\Sp{Proof}. If we consider the function \(\psi(\xi) = \gamma^{\alpha\xi}\) and note that by (24), \Go{en-M49-s14}{§ 14}, we always have \(\Lim_{\nu} \alpha\xi_\nu = \alpha \Lim_{\nu} \xi_\nu\), we can assert the following on the basis of Theorem D:

1) \(\psi(0) = 1\).

2) If \(\xi' < \xi''\), then \(\psi(\xi') < \psi(\xi'')\).

3) For every value of \(\xi\) we have \(\psi(\xi + 1) = \psi(\xi)\gamma^\alpha\).

4) If \(\{\xi_\nu\}\) is a fundamental sequence, then so is \(\{\psi(\xi_\nu)\}\), and if \(\xi = \Lim_{\nu} \xi_\nu\), we also have \(\psi(\xi) = \Lim_{\nu} \psi(\xi_\nu)\).

Thus by Theorem C, if we put \(\delta = 1\) and substitute \(\gamma^\alpha\) for \(\gamma\), we have:
\[\psi(\xi) = (\gamma^\alpha)^\xi. \text{ --- }\]

We can state the following theorem about the \emph{magnitude} of \(\gamma^\xi\) compared with \(\xi\):

F. “\emph{If \(\gamma > 1\), then for every value of \(\xi\) we have}
\[\gamma^\xi \geqq \xi.\text{”}\]

\Sp{Proof}. The theorem is immediately clear in the cases \(\xi = 0\) and \(\xi = 1\). We now show that if it holds for all values of \(\xi\) less than a given number \(\alpha > 1\), it is also true for \(\xi = \alpha\).

If \(\alpha\) is of the \emph{first} kind, then by assumption
\[\alpha_{-1} \leqq \gamma^{\alpha_{-1}},\]
and hence also
\[\alpha_{-1}\gamma \eqqless \gamma^{\alpha_{-1}}\gamma = \gamma^\alpha,\]
so
\[\gamma^\alpha \geqq \alpha_{-1} + \alpha_{-1}(\gamma - 1).\]
Since both \(\alpha_{-1}\) and \(\gamma - 1\) are at least \(= 1\), and \(\alpha_{-1} + 1 = \alpha\), it follows that
\[\gamma^\alpha \geqq \alpha.\]

If, on the other hand, \(\alpha\) is of the \emph{second} kind, with
\[\alpha = \Lim_{\nu} \alpha_\nu,\]
then, since \(\alpha_\nu < \alpha\), by our assumption we have
\[\alpha_\nu \leqq \gamma^{\alpha_\nu},\]
and hence also
\[\Lim_{\nu} \alpha_\nu \leqq \Lim_{\nu} \gamma^{\alpha_\nu},\]
that is,
\[\alpha \leqq \gamma^\alpha.\]
Now if there were values of \(\xi\) for which
\[\xi > \gamma^\xi,\]
then by Theorem B, \Go{en-M49-s16}{§ 16}, one of them would have to be the \emph{least}; denoting it by \(\alpha\), we would have, for \(\xi < \alpha\), \NFolio{M49}{235}\[\xi \leqq \gamma^\xi,\]
but on the other hand
\[\alpha > \gamma^\alpha,\]
contrary to what we just proved. Thus for all values of \(\xi\) we have
\[\gamma^\xi \geqq \xi.\]

\Head{\SecMark{M49-s19}{§ 19. The Normal Form of the Numbers of the Second Number Class}§ 19.}
\Head{The Normal Form of the Numbers of the Second Number Class.}
Let \(\alpha\) be any number of the second number class. The power \(\omega^\xi\) becomes greater than \(\alpha\) for sufficiently large values of \(\xi\). By Theorem F, \Go{en-M49-s18}{§ 18}, this always happens for \(\xi > \alpha\), but in general it will happen even for smaller values of \(\xi\).

By Theorem B, \Go{en-M49-s16}{§ 16}, among the values of \(\xi\) for which
\[\omega^\xi > \alpha\]
one must be \emph{the least}; we call it \(\beta\) and can easily see that it \emph{cannot} be a number of the \emph{second} kind. For if
\[\beta = \Lim_{\nu} \beta_\nu,\]
then, since \(\beta_\nu < \beta\), we would have
\[\omega^{\beta_\nu} \eqqless \alpha,\]
and hence also
\[\Lim_{\nu} \omega^{\beta_\nu} \eqqless \alpha.\]
We would therefore have
\[\omega^\beta \eqqless \alpha,\]
whereas in fact
\[\omega^\beta > \alpha.\]

So \(\beta\) is of the \emph{first} kind. We denote \(\beta_{-1}\) by \(\alpha_0\), so that \(\beta = \alpha_0 + 1\), and can therefore assert \emph{that there is a completely determined number \(\alpha_0\) of the first or second number class that satisfies both conditions:}
\[\omega^{\alpha_0} \leqq \alpha, \quad \omega^{\alpha_0}\omega > \alpha. \tag{1}\]

From the second condition we conclude that the relation
\[\omega^{\alpha_0}\nu \leqq \alpha\]
does \emph{not hold for all finite numerical values of \(\nu\)}, since otherwise we would also have \(\Lim_{\nu} \omega^{\alpha_0}\nu = \omega^{\alpha_0}\omega \leqq \alpha\).

We denote by \(\varkappa_0 + 1\) the \emph{least finite number \(\nu\)} for which
\[\omega^{\alpha_0}\nu > \alpha.\]
By (1), \(\varkappa_0 > 0\).

\NFolio{M49}{236}\emph{So there is also a completely determined number \(\varkappa_0\) of the first number class} such that
\[\omega^{\alpha_0}\varkappa_0 \leqq \alpha, \quad \omega^{\alpha_0}(\varkappa_0 + 1) > \alpha.\tag{2}\]
If we put \(\alpha - \omega^{\alpha_0}\varkappa_0 = \alpha'\), we have
\[\alpha = \omega^{\alpha_0}\varkappa_0 + \alpha'\tag{3}\]
and
\[0 \leqq \alpha' < \omega^{\alpha_0}, \quad 0 < \varkappa_0 < \omega. \tag{4}\]
But \(\alpha\) can be represented in form (3) under conditions (4) in only \emph{one way}. For, working backward, from (3) and (4) we get first conditions (2) and from these conditions (1).

But only the number \(\alpha_0 = \beta_{-1}\) satisfies conditions (1), and conditions (2) uniquely determine the finite number \(\varkappa_0\). Taking Theorem F, \Go{en-M49-s18}{§ 18}, into account, we further find from (1) and (4) that
\[\alpha' < \alpha, \quad \alpha_0 \leqq \alpha. \tag{5}\]
We can therefore assert that the following theorem is true:

A. “\emph{Every number \(\alpha\) of the second number class can be put, and in only one way, in the form:}
\[\alpha = \omega^{\alpha_0}\varkappa_0 + \alpha',\]
\emph{so that}
\[0 \leqq \alpha' < \omega^{\alpha_0}, \quad 0 < \varkappa_0 < \omega;\]
\emph{\(\alpha'\) is always less than \(\alpha\), whereas \(\alpha_0\) is less than or equal to \(\alpha\).}”

If \(\alpha'\) is a number of the \emph{second} number class, we can apply Theorem A to it too, and we have
\[\alpha' = \omega^{\alpha_1}\varkappa_1 + \alpha'', \tag{5}\]
\[0 \leqq \alpha'' < \omega^{\alpha_1}, \quad 0 < \varkappa_1 < \omega,\]
and
\[\alpha_1 < \alpha_0, \quad \alpha'' < \alpha'.\]

In general we get a further sequence of similar equations:
\[\alpha'' = \omega^{\alpha_2}\varkappa_2 + \alpha''', \tag{6}\]
\[\alpha''' = \omega^{\alpha_3}\varkappa_3 + \alpha^{\mathrm{IV}}. \tag{7}\]
\[\ldots\]

\emph{But this sequence cannot be infinite; it must come to an end.}

For the numbers \(\alpha,\penalty300  \alpha',\penalty300  \alpha'',\penalty300  \ldots\) decrease in magnitude; we have
\[\alpha > \alpha' > \alpha'' > \alpha''' \ldots.\]

If a sequence of decreasing transfinite numbers were infinite, none of its terms would be the least; by Theorem B, \Go{en-M49-s16}{§ 16}, this is impossible. Thus for some \emph{finite} numerical value \(\tau\) we must have
\[\alpha^{(\tau+1)} = 0.\]
\NFolio{M49}{237}If we now combine equations (3), (5), (6), (7), we get the theorem:

B. “\emph{Every number \(\alpha\) of the second number class can be represented, and in only one way, in the form}
\[\alpha = \omega^{\alpha_0}\varkappa_0 + \omega^{\alpha_1}\varkappa_1 + \cdots + \omega^{\alpha_\tau}\varkappa_\tau,\]
\emph{where \(\alpha_0, \alpha_1, \ldots \alpha_\tau\) are numbers of the first or second number class that satisfy the conditions:}
\[\alpha_0 > \alpha_1 > \alpha_2 > \cdots > \alpha_\tau \geqq 0,\]
\emph{while \(\varkappa_0,\penalty300  \varkappa_1,\penalty300  \ldots \varkappa_\tau,\penalty300  \tau + 1\) are nonzero numbers of the first number class.}”

We will call the form established here for the numbers of the second number class their \emph{normal form}; let \(\alpha_0\) be called the ‘\emph{degree}’ and \(\alpha_\tau\) the ‘\emph{exponent}’ of \(\alpha\); for \(\tau = 0\), degree and exponent are equal.

\emph{Depending on whether the exponent \(\alpha_\tau\) is equal to or greater than \(0\), \(\alpha\) is a number of the first or the second kind.}

Let us take another number \(\beta\) in normal form:
\[\beta = \omega^{\beta_0}\lambda_0 + \omega^{\beta_1}\lambda_1 + \cdots + \omega^{\beta_\sigma}\lambda_\sigma. \tag{8}\]
The following formulas serve both to compare \(\alpha\) with \(\beta\) and to work out their sum and difference:
\[\omega^{\alpha'}\varkappa' + \omega^{\alpha'}\varkappa = \omega^{\alpha'}(\varkappa' + \varkappa), \tag{9}\]
\[\omega^{\alpha'}\varkappa' + \omega^{\alpha''}\varkappa'' = \omega^{\alpha''}\varkappa'', \quad \alpha' < \alpha''.\tag{10}\]
Here \(\varkappa, \varkappa', \varkappa''\) stand for finite numbers.

These are generalizations of formulas (2) and (3), \Go{en-M49-s17}{§ 17}.

To form the product \(\alpha\beta\), we use the following formulas:
\[\alpha\lambda = \omega^{\alpha_0}\varkappa_0\lambda + \omega^{\alpha_1}\varkappa_1 + \cdots + \omega^{\alpha_\tau}\varkappa_\tau, \quad 0 < \lambda < \omega, \tag{11}\]
\[\alpha\omega = \omega^{\alpha_0+1}, \tag{12}\]
\[\alpha\omega^{\beta'} = \omega^{\alpha_0+\beta'}, \quad \beta' > 0. \tag{13}\]

The exponentiation \(\alpha^\beta\) can easily be carried out using the following formulas:
\[\alpha^\lambda = \omega^{\alpha_0\lambda}\varkappa_0 + \cdots, \quad 0 < \lambda < \omega. \tag{14}\]
The additional terms on the right have lower degree than the first. It follows easily that the fundamental sequences \(\{\alpha^\lambda\}\) and \(\{\omega^{\alpha_0\lambda}\}\) are coherent, so that
\[\alpha^\omega = \omega^{\alpha_0\omega}, \quad \alpha_0 > 0. \tag{15}\]
It therefore also follows from Theorem E, \Go{en-M49-s18}{§ 18}, that
\[\alpha^{\omega^{\beta'}} = \omega^{\alpha_0\omega^{\beta'}}, \quad \alpha_0 > 0, \beta' > 0. \tag{16}\]

With the help of these formulas we can prove the following theorems:

\NFolio{M49}{238}C. “\emph{If the first terms \(\omega^{\alpha_0}\varkappa_0\), \(\omega^{\beta_0}\lambda_0\) of the normal forms of the two numbers \(\alpha\) and \(\beta\) are not equal, then \(\alpha\) is less or greater than \(\beta\) according as \(\omega^{\alpha_0}\varkappa_0\) is less or greater than \(\omega^{\beta_0}\lambda_0\). But if}
\[\omega^{\alpha_0}\varkappa_0 = \omega^{\beta_0}\lambda_0, \omega^{\alpha_1}\varkappa_1 = \omega^{\beta_1}\lambda_1, \ldots \omega^{\alpha_\varrho}\varkappa_\varrho = \omega^{\beta_\varrho}\lambda_\varrho,\]
\emph{and if \(\omega^{\alpha_{\varrho+1}}\varkappa_{\varrho+1}\) is less or greater than \(\omega^{\beta_{\varrho+1}}\lambda_{\varrho+1}\), then \(\alpha\) is correspondingly less or greater than \(\beta\).}”

D. “\emph{If the degree \(\alpha_0\) of \(\alpha\) is less than the degree \(\beta_0\) of \(\beta\), then}
\[\alpha + \beta = \beta.\]
\emph{If \(\alpha_0 = \beta_0\), then}
\[\alpha + \beta = \omega^{\beta_0}(\varkappa_0 + \lambda_0) + \omega^{\beta_1}\lambda_1 + \cdots + \omega^{\beta_\sigma}\lambda_\sigma.\]
\emph{But if}
\[\alpha_0 > \beta_0, \alpha_1 > \beta_0, \ldots \alpha_\varrho \geqq \beta_0, \alpha_{\varrho+1} < \beta_0,\]
\emph{then}
\[\alpha + \beta = \omega^{\alpha_0}\varkappa_0 + \cdots + \omega^{\alpha_\varrho}\varkappa_\varrho + \omega^{\beta_0}\lambda_0 + \omega^{\beta_1}\lambda_1 + \cdots + \omega^{\beta_\sigma}\lambda_\sigma.\text{”}\]

E. “\emph{If \(\beta\) is of the second kind \((\beta_\sigma > 0)\), then}
\[\alpha\beta = \omega^{\alpha_0+\beta_0}\lambda_0 + \omega^{\alpha_0+\beta_1}\lambda_1 + \cdots + \omega^{\alpha_0+\beta_\sigma}\lambda_\sigma = \omega^{\alpha_0}\beta;\]
\emph{but if \(\beta\) is of the first kind \((\beta_\sigma = 0)\), then}
\[\begin{aligned} \alpha\beta = {} & \omega^{\alpha_0+\beta_0}\lambda_0 + \omega^{\alpha_0+\beta_1}\lambda_1 + \cdots + \omega^{\alpha_0+\beta_{\sigma-1}}\lambda_{\sigma-1} + \omega^{\alpha_0}\varkappa_0\lambda_\sigma \\ & + \omega^{\alpha_1}\varkappa_1 + \cdots + \omega^{\alpha_\tau}\varkappa_\tau.\text{”}\end{aligned}\]

F. “\emph{If \(\beta\) is of the second kind \((\beta_\sigma > 0)\), then}
\[\alpha^\beta = \omega^{\alpha_0\beta};\]
\emph{but if \(\beta\) is of the first kind \((\beta_\sigma = 0)\), with \(\beta = \beta' + \lambda_\sigma\), where \(\beta'\) is of the second kind, then:}
\[\alpha^\beta = \omega^{\alpha_0\beta'}\alpha^{\lambda_\sigma}.\text{”}\]

G. “\emph{Every number \(\alpha\) of the second number class can be represented, and in only one way, in the product form:}
\[\alpha = \omega^{\gamma_0}\varkappa_\tau(\omega^{\gamma_1} + 1)\varkappa_{\tau-1}(\omega^{\gamma_2} + 1)\varkappa_{\tau-2} \cdots (\omega^{\gamma_\tau} + 1)\varkappa_0,\]
\emph{and we have}
\[\gamma_0 = \alpha_\tau, \gamma_1 = \alpha_{\tau-1} - \alpha_\tau, \gamma_2 = \alpha_{\tau-2} - \alpha_{\tau-1}, \ldots \gamma_\tau = \alpha_0 - \alpha_1,\]
\emph{while \(\varkappa_0, \varkappa_1, \ldots \varkappa_\tau\) mean the same as in the normal form. The factors \(\omega^\gamma + 1\) are all indecomposable.}”

H. “\emph{Every number \(\alpha\) of the second kind that belongs to the second number class can be represented, and in only one way, in the form}
\[\alpha = \omega^{\gamma_0}\alpha',\]
\emph{where \(\gamma_0 > 0\) and \(\alpha'\) is a number of the first kind belonging to the first or second number class.}”

\NFolio{M49}{239}I. “\emph{For two numbers \(\alpha\) and \(\beta\) of the second number class to satisfy the relation}
\[\alpha + \beta = \beta + \alpha,\]
\emph{it is necessary and sufficient that they have the form}
\[\alpha = \gamma\mu, \quad \beta = \gamma\nu,\]
\emph{where \(\mu\) and \(\nu\) are numbers of the first number class.}”

K. “\emph{For two numbers \(\alpha\) and \(\beta\) of the second number class, both of the first kind, to satisfy the relation}
\[\alpha\beta = \beta\alpha,\]
\emph{it is necessary and sufficient that they have the form}
\[\alpha = \gamma^\mu, \quad \beta = \gamma^\nu,\]
\emph{where \(\mu\) and \(\nu\) are numbers of the first number class.}”

To illustrate the scope of the \emph{normal form} we have established for the numbers of the second number class and of the \emph{product form} directly connected with it, we give here the proofs of the last two theorems, I and K, based on these forms.

From the assumption
\[\alpha + \beta = \beta + \alpha\]
we first conclude that the degree \(\alpha_0\) of \(\alpha\) must equal the degree \(\beta_0\) of \(\beta\). For if, say, \(\alpha_0 < \beta_0\), then by Theorem D we would have
\[\alpha + \beta = \beta,\]
and hence also
\[\beta + \alpha = \beta,\]
which is impossible, since [(2), \Go{en-M49-s14}{§ 14}]
\[\beta + \alpha > \beta.\]
We can therefore put
\[\alpha = \omega^{\alpha_0}\mu + \alpha', \quad \beta = \omega^{\alpha_0}\nu + \beta',\]
where the degrees of the numbers \(\alpha'\) and \(\beta'\) are less than \(\alpha_0\), and \(\mu\) and \(\nu\) are finite numbers different from \(0\).

Now by Theorem D,
\[\alpha + \beta = \omega^{\alpha_0}(\mu + \nu) + \beta', \quad \beta + \alpha = \omega^{\alpha_0}(\mu + \nu) + \alpha',\]
so
\[\omega^{\alpha_0}(\mu + \nu) + \beta' = \omega^{\alpha_0}(\mu + \nu) + \alpha'.\]
By Theorem D, \Go{en-M49-s14}{§ 14}, we therefore have
\[\beta' = \alpha'.\]
Thus
\[\alpha = \omega^{\alpha_0}\mu + \alpha', \quad \beta = \omega^{\alpha_0}\nu + \alpha',\]
\NFolio{M49}{240}and if we put
\[\omega^{\alpha_0} + \alpha' = \gamma,\]
then by (11)
\[\alpha = \gamma\mu, \quad \beta = \gamma\nu.\]
Suppose, on the other hand, that \(\alpha\) and \(\beta\) are two numbers of the second number class of the \emph{first kind} that satisfy the condition
\[\alpha\beta = \beta\alpha,\]
and assume that
\[\alpha > \beta.\]

Using Theorem G, let us think of both numbers in their product form, and let
\[\alpha = \delta\alpha', \quad \beta = \delta\beta',\]
where \(\alpha'\) and \(\beta'\) have no common left-end factor (other than \(1\)).

We then have
\[\alpha' > \beta'\]
and
\[\alpha'\delta\beta' = \beta'\delta\alpha'.\]
All the numbers that occur here and in what follows are of the \emph{first kind}, since this was assumed of \(\alpha\) and \(\beta\).

The last equation first shows (in view of Theorem G) that \(\alpha'\) and \(\beta'\) \emph{cannot both} be transfinite, since in that case they would have a common left-end factor. They also \emph{cannot} both be finite; for then \(\delta\) would be transfinite, and if \(\varkappa\) is the finite left-end factor of \(\delta\), we would have to have
\[\alpha'\varkappa = \beta'\varkappa,\]
and hence also
\[\alpha' = \beta'.\]
The only possibility left, then, is that
\[\alpha' > \omega, \quad \beta' < \omega.\]
But the finite number \(\beta'\) must be \(1\):
\[\beta' = 1,\]
for otherwise it would be contained as a part in the finite left-end factor of \(\alpha'\).

We conclude that \(\beta = \delta\), and consequently
\[\alpha = \beta\alpha',\]
where \(\alpha'\) is a number of the second number class of the first kind that must be less than \(\alpha\):
\[\alpha' < \alpha.\]
The relation
\[\alpha'\beta = \beta\alpha'\]
holds between \(\alpha'\) and \(\beta\).

\NFolio{M49}{241}So if \(\alpha' > \beta\) as well, we conclude in the same way that there is a transfinite number \(\alpha'' < \alpha'\) of the \emph{first kind} such that
\[\alpha' = \beta\alpha'', \quad \alpha''\beta = \beta\alpha''.\]
If \(\alpha''\) is still \(> \beta\), there is another such number \(\alpha''' < \alpha''\) such that
\[\alpha'' = \beta\alpha''', \quad \alpha'''\beta = \beta\alpha''',\]
and so on.

By Theorem B, \Go{en-M49-s16}{§ 16}, the sequence of decreasing numbers \(\alpha,\penalty300  \alpha',\penalty300  \alpha'',\penalty300  \alpha''',\penalty300  \ldots\) must \emph{come to an end.} For a definite finite index \(\varrho_0\) we will therefore have
\[\alpha^{(\varrho_0)} \leqq \beta.\]
If
\[\alpha^{(\varrho_0)} = \beta,\]
then
\[\alpha = \beta^{\varrho_0+1}, \quad \beta = \beta;\]
Theorem K would then be proved, and we would have
\[\gamma = \beta, \quad \mu = \varrho_0 + 1, \quad \nu = 1.\]

But if
\[\alpha^{(\varrho_0)} < \beta,\]
we put
\[\alpha^{(\varrho_0)} = \beta_1\]
and have
\[\alpha = \beta^{\varrho_0}\beta_1, \quad \beta\beta_1 = \beta_1\beta, \quad \beta_1 < \beta.\]
So there is also a finite number \(\varrho_1\) such that
\[\beta = \beta_1^{\varrho_1}\beta_2, \quad \beta_1\beta_2 = \beta_2\beta_1, \quad \beta_2 < \beta_1.\]
In general, by the same reasoning, we have
\[\beta_1 = \beta_2^{\varrho_2}\beta_3, \quad \beta_2\beta_3 = \beta_3\beta_2, \quad \beta_3 < \beta_2,\]
and so on.

By Theorem B, \Go{en-M49-s16}{§ 16}, the sequence of decreasing numbers \(\beta_1,\penalty300  \beta_2,\penalty300  \beta_3,\penalty300  \ldots\) must also \emph{come to an end.}

There is therefore a finite number \(\varkappa\) such that
\[\beta_{\varkappa-1} = \beta_\varkappa^{\varrho_\varkappa}.\]
If we put
\[\beta_\varkappa = \gamma,\]
then
\[\alpha = \gamma^\mu, \quad \beta = \gamma^\nu,\]
where \(\mu\) and \(\nu\) are the numerator and denominator of the continued fraction
\[\frac{\mu}{\nu} = \varrho_0 + \frac{1}{\varrho_1 +} \ddots + \frac{1}{\varrho_\varkappa}.\]

\NFolio{M49}{242}\Head{\SecMark{M49-s20}{§ 20. The ε-Numbers of the Second Number Class}§ 20.}
\Head{The \(\varepsilon\)-Numbers of the Second Number Class.}
The degree \(\alpha_0\) of a number \(\alpha\) is never greater than \(\alpha\), as is immediately clear from the normal form
\[\alpha = \omega^{\alpha_0}\varkappa_0 + \omega^{\alpha_1}\varkappa_1 + \cdots, \quad \alpha_0 > \alpha_1 > \cdots, \quad 0 < \varkappa_\nu < \omega\tag{1}\]
in view of Theorem F, \Go{en-M49-s18}{§ 18}; the question, though, is whether there are not numbers \(\alpha\) for which \(\alpha_0 = \alpha\).

In such a case, at any rate, the normal form of \(\alpha\) would have to reduce to its first term, and this term would have to be \(= \omega^\alpha\); that is, \(\alpha\) would have to be a root of the equation
\[\omega^\xi = \xi.\tag{2}\]
Conversely, every root \(\alpha\) of this equation would have normal form \(\omega^\alpha\); its degree would be equal to the number itself.

So the numbers of the second number class that are equal to their degree are precisely the roots of equation (2). Our task is to determine these roots in their totality. To distinguish them from all other numbers, we call them the ‘\emph{\(\varepsilon\)-numbers of the second number class}’.

That such \(\varepsilon\)-numbers do exist is shown by the following theorem:

A. “\emph{If \(\gamma\) is any number of the first or second number class that does not satisfy equation} (2), \emph{it determines a fundamental sequence \(\{\gamma_\nu\}\) by the equations}
\[\gamma_1 = \omega^\gamma, \gamma_2 = \omega^{\gamma_1}, \cdots \gamma_\nu = \omega^{\gamma_{\nu-1}}, \cdots.\]
\emph{The limit \(\Lim_{\nu} \gamma_\nu = E(\gamma)\) of this fundamental sequence is always an \(\varepsilon\)-number.}”

\Sp{Proof}. Since \(\gamma\) is not an \(\varepsilon\)-number, we have \(\omega^\gamma > \gamma\), that is, \(\gamma_1 > \gamma\). By Theorem B, \Go{en-M49-s18}{§ 18}, we therefore also have \(\omega^{\gamma_1} > \omega^\gamma\), that is, \(\gamma_2 > \gamma_1\), and it follows in the same way that \(\gamma_3 > \gamma_2\), and so on. Thus the sequence \(\{\gamma_\nu\}\) is a fundamental sequence. We call its limit, which is a function of \(\gamma\), \(E(\gamma)\), and we have:
\[\omega^{E(\gamma)} = \Lim_{\nu} \omega^{\gamma_\nu} = \Lim_{\nu} \gamma_{\nu+1} = E(\gamma).\]
So \(E(\gamma)\) is an \(\varepsilon\)-number.~---

B. “\emph{The number \(\varepsilon_0 = E(1) = \Lim_{\nu} \omega_\nu\), where}
\[\omega_1 = \omega, \omega_2 = \omega^{\omega_1}, \omega_3 = \omega^{\omega_2}, \cdots \omega_\nu = \omega^{\omega_{\nu-1}}, \ldots,\]
\emph{is the least of all \(\varepsilon\)-numbers.}”

\NFolio{M49}{243}\Sp{Proof}. Let \(\varepsilon'\) be any \(\varepsilon\)-number, so that
\[\omega^{\varepsilon'} = \varepsilon'.\]
Since \(\varepsilon' > \omega\), we have \(\omega^{\varepsilon'} > \omega^\omega\), that is, \(\varepsilon' > \omega_1\). It follows in the same way that \(\omega^{\varepsilon'} > \omega^{\omega_1}\), that is, \(\varepsilon' > \omega_2\), and so on.

In general we have
\[\varepsilon' > \omega_\nu,\]
and hence
\[\varepsilon' \geqq \Lim_{\nu} \omega_\nu,\]
that is,
\[\varepsilon' \geqq \varepsilon_0.\]
Thus \(\varepsilon_0 = E(1)\) is the least of all \(\varepsilon\)-numbers.

C. “\emph{If \(\varepsilon'\) is any \(\varepsilon\)-number, \(\varepsilon''\) the next greater \(\varepsilon\)-number, and \(\gamma\) any number between them,}
\[\varepsilon' < \gamma < \varepsilon'',\]
\emph{then \(E(\gamma) = \varepsilon''\).}”

\Sp{Proof}. From
\[\varepsilon' < \gamma < \varepsilon''\]
it follows that
\[\omega^{\varepsilon'} < \omega^\gamma < \omega^{\varepsilon''},\]
that is,
\[\varepsilon' < \gamma_1 < \varepsilon''.\]

In the same way we conclude from this that
\[\varepsilon' < \gamma_2 < \varepsilon'',\]
and so on. In general we have
\[\varepsilon' < \gamma_\nu < \varepsilon'',\]
and hence
\[\varepsilon' < E(\gamma) \leqq \varepsilon''.\]
By Theorem A, \(E(\gamma)\) is an \(\varepsilon\)-number. Since \(\varepsilon''\) is the next \(\varepsilon\)-number in order of magnitude after \(\varepsilon'\), we cannot have \(E(\gamma) < \varepsilon''\), so we must have
\[E(\gamma) = \varepsilon''.\]
---

Now \(\varepsilon' + 1\) is not an \(\varepsilon\)-number, if only because all \(\varepsilon\)-numbers, as follows from the defining equation \(\xi = \omega^\xi\), are of the \emph{second} kind. So \(\varepsilon' + 1\) is certainly less than \(\varepsilon''\), and we have the following theorem:

D. “\emph{If \(\varepsilon'\) is any \(\varepsilon\)-number, then \(E(\varepsilon' + 1)\) is the next greater \(\varepsilon\)-number.}”

The least \(\varepsilon\)-number \(\varepsilon_0\) is thus followed by the next greater one, which we call \(\varepsilon_1\),
\[\varepsilon_1 = E(\varepsilon_0 + 1);\]
\NFolio{M49}{244}this in turn is followed by the next greater one,
\[\varepsilon_2 = E(\varepsilon_1 + 1),\]
and so on.

In general, for the \((\nu + 1)\)th \(\varepsilon\)-number in order of magnitude we have the recursion formula
\[\varepsilon_\nu = E(\varepsilon_{\nu-1} + 1). \tag{3}\]
But that the infinite sequence
\[\varepsilon_0, \varepsilon_1, \ldots \varepsilon_\nu, \ldots\]
by no means includes the totality of all \(\varepsilon\)-numbers follows from the next theorem:

E. “\emph{If \(\varepsilon,\penalty300  \varepsilon',\penalty300  \varepsilon'',\penalty300  \ldots\) is any infinite sequence of \(\varepsilon\)-numbers such that}
\[\varepsilon < \varepsilon' < \varepsilon'' \cdots \varepsilon^{(\nu)} < \varepsilon^{(\nu+1)}, \cdots,\]
\emph{then \(\Lim_{\nu} \varepsilon^{(\nu)}\) is also an \(\varepsilon\)-number, namely the next \(\varepsilon\)-number in order of magnitude after all the \(\varepsilon^{(\nu)}\).}”

\Sp{Proof}.
\[\omega^{\Lim_{\nu} \varepsilon^{(\nu)}} = \Lim_{\nu} \omega^{\varepsilon^{(\nu)}} = \Lim_{\nu} \varepsilon^{(\nu)}.\]
That \(\Lim_{\nu} \varepsilon^{(\nu)}\) is the \emph{next \(\varepsilon\)-number} in order of magnitude after all the \(\varepsilon^{(\nu)}\) follows from the fact that \(\Lim_{\nu} \varepsilon^{(\nu)}\) is the \emph{next number of the second number class} in order of magnitude after all the \(\varepsilon^{(\nu)}\).

F. “\emph{The totality of all \(\varepsilon\)-numbers of the second number class, in their order of magnitude, forms a well-ordered set of the type \(\Omega\) of the second number class taken in its order of magnitude, and thus has cardinality aleph-one.}”

\Sp{Proof}. By Theorem C, \Go{en-M49-s16}{§ 16}, the totality of all \(\varepsilon\)-numbers of the second number class forms, in order of magnitude, a well-ordered set:
\[\varepsilon_0, \varepsilon_1, \ldots \varepsilon_\nu, \ldots \varepsilon_\omega, \varepsilon_{\omega+1}, \ldots \varepsilon_{\alpha'}, \ldots,\tag{4}\]
whose law of formation is stated in Theorems D and E.

Now if the index \(\alpha'\) did not run through all numbers of the second number class, there would have to be a least number \(\alpha\) that it did not reach. But this would contradict Theorem D if \(\alpha\) were of the first kind, and Theorem E if \(\alpha\) were of the second kind. Thus \(\alpha'\) takes on all the numerical values of the second number class.

If we denote the type of the second number class by \(\Omega\), then the type of (4) is
\[\omega + \Omega = \omega + \omega^2 + (\Omega - \omega^2);\]
\NFolio{M49}{245}but since \(\omega + \omega^2 = \omega^2\), it follows that
\[\omega + \Omega = \Omega.\]
Hence also
\[\overline{\omega + \Omega} = \bar{\Omega} = \aleph_1.\]

G. “\emph{If \(\varepsilon\) is any \(\varepsilon\)-number and \(\alpha\) is an arbitrary number of the first or second number class that is less than \(\varepsilon\):}
\[\alpha < \varepsilon,\]
\emph{then \(\varepsilon\) satisfies the three equations:}
\[\alpha + \varepsilon = \varepsilon, \quad \alpha\varepsilon = \varepsilon, \quad \alpha^\varepsilon = \varepsilon.\text{”}\]

\Sp{Proof}. If \(\alpha_0\) is the degree of \(\alpha\), then \(\alpha_0 \leqq \alpha\), and since \(\alpha < \varepsilon\), we also have \(\alpha_0 < \varepsilon\). But the degree of \(\varepsilon = \omega^\varepsilon\) is \(\varepsilon\); thus \(\alpha\) has a lower degree than \(\varepsilon\), so by Theorem D, \Go{en-M49-s19}{§ 19},
\[\alpha + \varepsilon = \varepsilon,\]
and hence also
\[\alpha_0 + \varepsilon = \varepsilon.\]
On the other hand, by formula (13), \Go{en-M49-s19}{§ 19}, we have
\[\alpha\varepsilon = \alpha\omega^\varepsilon = \omega^{\alpha_0+\varepsilon} = \omega^\varepsilon = \varepsilon,\]
and hence also
\[\alpha_0\varepsilon = \varepsilon.\]
Finally, in view of formula (16), \Go{en-M49-s19}{§ 19},
\[\alpha^\varepsilon = \alpha^{\omega^\varepsilon} = \omega^{\alpha_0\omega^\varepsilon} = \omega^{\alpha_0\varepsilon} = \omega^\varepsilon = \varepsilon.\]

H. “\emph{If \(\alpha\) is any number of the second number class, then the equation}
\[\alpha^\xi = \xi\]
\emph{has no roots other than the \(\varepsilon\)-numbers that are greater than \(\alpha\).}”

\Sp{Proof}. Let \(\beta\) be a root of the equation
\[\alpha^\xi = \xi,\]
so that
\[\alpha^\beta = \beta.\]
It follows first from this formula that
\[\beta > \alpha.\]

On the other hand, \(\beta\) must be of the second kind, since otherwise
\[\alpha^\beta > \beta\]
would hold. Thus by Theorem F, \Go{en-M49-s19}{§ 19}, we have
\[\alpha^\beta = \omega^{\alpha_0\beta},\]
and hence
\[\omega^{\alpha_0\beta} = \beta.\]

\NFolio{M49}{246}By Theorem F, \Go{en-M49-s18}{§ 18}, we have
\[\omega^{\alpha_0\beta} \geqq \alpha_0\beta,\]
and hence
\[\beta \geqq \alpha_0\beta.\]
But we cannot have \(\beta > \alpha_0\beta\); hence
\[\alpha_0\beta = \beta,\]
and therefore
\[\omega^\beta = \beta.\]
So \(\beta\) is an \(\varepsilon\)-number greater than \(\alpha\).

\Sp{Halle}, March 1897.

\UnitStart{L99}{1}{1899. Letters to and from Dedekind}{1}
\Source{Letters of July and August 1899, after the collected edition of 1932, pp. 443–450}
\NFolio{Z32}{443}\ChapTitle{From the Correspondence Between Cantor and Dedekind.}
\Head{\SecMark{L99-h2832}{1. Cantor to Dedekind}1. Cantor to Dedekind.}
\Right{Halle, July 28, 1899.}
\ldots{} You know that many years ago I arrived at a well-ordered sequence of cardinalities, or transfinite cardinal numbers, which I call the “alephs”:
\[\aleph_0, \aleph_1, \aleph_2 \ldots \aleph_{\omega_0}, \ldots.\]

\(\aleph_0\) means the cardinality of sets that are “countable” in the usual sense, \(\aleph_1\) is the next greater cardinal number,

\(\aleph_2\) the next greater after that, and so on; \(\aleph_{\omega_0}\) is the one that comes next after all \(\aleph_\nu\) (that is, the next greater one) and is equal to
\[\lim_{\nu \to \omega_0} \aleph_\nu,\]
and so on.

The great question was whether there are cardinalities of sets other than the alephs. For two years now I have had a proof that there are no others, so that, for example, the arithmetical linear continuum (the totality of all real numbers) has a definite aleph as its cardinal number.

If we start from the concept of a definite multiplicity (a system, a totality) of things, I have found it necessary to distinguish two kinds of multiplicities (I always mean \emph{definite} multiplicities).

For a multiplicity can be such that the assumption that \emph{all} its elements “are together” leads to a contradiction, so that it is impossible to conceive of the multiplicity as a unity, as “a finished thing.” I call such multiplicities \emph{absolutely infinite} or \emph{inconsistent multiplicities}.

As one easily sees, for example, the “totality of everything thinkable” is such a multiplicity; other examples will present themselves later.

If, on the other hand, the totality of elements of a multiplicity can be thought of without contradiction as “being together,” so that it is possible to gather them into “\emph{one} thing,” I call it a \emph{consistent multiplicity} or a “set.” (In French and Italian this \NFolio{Z32}{444}concept is aptly expressed by the words “ensemble” and “insieme.”)

Two equivalent multiplicities are either both “sets” or both inconsistent.

Every submultiplicity of a set is a set.

Every set of sets, if we break the latter down into their elements, is also a set.

Given a set \(M\), I call the general concept that belongs to it and to all sets equivalent to it, and to no others, its \emph{cardinal number} or its \emph{cardinality}, and denote it by \(m\). I arrive at the system of all cardinalities, which will later turn out to be an \emph{inconsistent} multiplicity, as follows.

A multiplicity is called “simply ordered” if its elements stand in an order of precedence such that, of any two of its elements, one is the earlier and the other the later, and of any three of its elements, one is the earliest, another the middle one, and the one left over the last among them in rank.

If the simply ordered multiplicity is a \emph{set}, by its \emph{type \(\mu\)} I mean the general concept under which it falls, as do all ordered sets \emph{similar} to it and no others. (I use the concept of \emph{similarity} in a more restricted sense than you do; I call two simply ordered multiplicities \emph{similar} if they can be related to each other one-to-one in such a way that the rank relation of corresponding elements is the same in both.)

A multiplicity is called \emph{well-ordered} if it satisfies the condition that every \emph{submultiplicity} has a \emph{first} element; I call such a multiplicity simply a “sequence.”

Every part of a “sequence” is a “sequence.”

Now if a sequence \(F\) has the character of a set, I call the type of \(F\) its “\emph{ordinal number}” or, more briefly, its “\emph{number}”; so when I speak in what follows of numbers without qualification, I will have in mind only ordinal numbers, that is, types of well-ordered sets.

I now consider the system of \emph{all numbers} and denote it by \(\Omega\).

It is proved in Math. Annalen, \Go{en-f-M49-216}{vol. 49, p. 216}, that of two different numbers \(\alpha\) and \(\beta\), one is always the smaller and the other the greater, and that if, for three numbers, \(\alpha < \beta\), \(\beta < \gamma\), then also \(\alpha < \gamma\).

So \(\Omega\) is a simply ordered system.

But it also follows easily from the theorems on well-ordered sets proved in § 13 that every multiplicity of numbers, that is, every part of \(\Omega\), contains a \emph{least} number.

\NFolio{Z32}{445}\emph{The system \(\Omega\), in its natural order of magnitude, therefore forms a “sequence.”}

If we add \(0\) to this sequence as another element, putting it in first place, we get a sequence \(\Omega'\):
\[0, 1, 2, 3, \ldots \omega_0, \quad \omega_0 + 1, \ldots, \quad \gamma, \ldots.\]
One easily sees that \emph{every} number \(\gamma\) that occurs in it is the \emph{type} of the \emph{sequence of all the elements that precede it} (including \(0\)). (The sequence \(\Omega\) has this property only from \(\omega_0 + 1\) onward.)

\(\Omega'\) (and therefore \(\Omega\) as well) \emph{cannot be a consistent} multiplicity; if \(\Omega'\) were consistent, it would, as a well-ordered set, have a number \(\delta\) greater than all the numbers in the system \(\Omega\); but since the system \(\Omega\) includes \emph{all} numbers, the number \(\delta\) occurs in it too. So \(\delta\) would be greater than \(\delta\), which is a contradiction. Thus:

A. \emph{The system \(\Omega\) of all numbers is an inconsistent, an absolutely infinite multiplicity.}

Since the \emph{similarity} of well-ordered sets also establishes their \emph{equivalence}, to every number \(\gamma\) there belongs a definite cardinal number \(\aleph(\gamma) = \bar{\gamma}\), namely the cardinal number of the well-ordered sets whose type is \(\gamma\).

I call the cardinal numbers that belong in this sense to the \emph{transfinite} numbers of the system \(\Omega\) “alephs,” and let the \emph{system of all alephs} be called \(\taw\) (\emph{Taw}, the last letter of the Hebrew alphabet).

I call the system of all numbers \(\gamma\) that belong to one and the same cardinal number \(\mathfrak{c}\) a “\emph{number class},” namely the number class \(\mathsf{Z}(\mathfrak{c})\). We can easily see that every number class has a least number \(\gamma_0\), and that there is a number \(\gamma_1\) outside \(\mathsf{Z}(\mathfrak{c})\) such that the condition
\[\gamma_0 \leqq \gamma < \gamma_1\]
is equivalent to the number \(\gamma\) belonging to the number class \(\mathsf{Z}(\mathfrak{c})\). Every number class is thus a definite “section” of the sequence \(\Omega\)\Fn{Here we keep using the theorem already mentioned, that \emph{every} totality of numbers, and so \emph{every} submultiplicity of \(\Omega\), has a \emph{minimum}, a \emph{least number}.}.

Certain numbers of the system \(\Omega\) each form a number class \emph{on their own}; these are the “\emph{finite}” numbers \(1,\penalty300  2,\penalty300  3,\penalty300  \ldots,\penalty300  \nu,\penalty300  \ldots\), which have the distinct “finite” cardinal numbers \(\bar{1},\penalty300  \bar{2},\penalty300  \bar{3},\penalty300  \ldots,\penalty300  \bar{\nu},\penalty300  \ldots\).

Let \(\omega_0\) be the least transfinite number. I call the aleph that belongs to it \(\aleph_0\), so that
\[\aleph_0 = \bar{\omega}_0;\]
\(\aleph_0\) is the \emph{least} aleph and determines the number class
\[\mathsf{Z}(\aleph_0) = \Omega_0.\]
\NFolio{Z32}{446}The numbers \(\alpha\) of \(\mathsf{Z}(\aleph_0)\) satisfy the condition
\[\omega_0 \leq \alpha < \omega_1\]
and are characterized by it; here \(\omega_1\) is the least transfinite number whose cardinal number is not equal to \(\aleph_0\). If we put
\[\bar{\omega}_1 = \aleph_1,\]
then \(\aleph_1\) is not only different from \(\aleph_0\) but is the next greater aleph, for one can prove that there is no cardinal number at all between \(\aleph_0\) and \(\aleph_1\). In this way we get the number class \(\Omega_1 = \mathsf{Z}(\aleph_1)\) immediately following \(\Omega_0\). It includes all numbers \(\beta\) that satisfy the condition
\[\omega_1 \leq \beta < \omega_2;\]
here \(\omega_2\) is the least transfinite number whose cardinal number differs from \(\aleph_0\) and \(\aleph_1\).

\(\aleph_2\) is the next greater aleph after \(\aleph_1\) and determines the number class \(\Omega_2 = \mathsf{Z}(\aleph_2)\) immediately following \(\Omega_1\), consisting of all numbers \(\gamma\) that are \(\geq \omega_2\) and \(< \omega_3\), where \(\omega_3\) is the least transfinite number whose cardinal number differs from \(\aleph_0\), \(\aleph_1\) and \(\aleph_2\), and so on. I also point out that
\[\begin{gathered} \bar{\bar{\Omega}}_0 = \aleph_1, \quad \bar{\bar{\Omega}}_1 = \aleph_2 \ldots \bar{\bar{\Omega}}_\nu = \aleph_{\nu+1}, \\ \sum_{\nu' = 0, 1, 2 \ldots \nu} \aleph_{\nu'} = \aleph_\nu, \end{gathered}\]
all of which is easy to prove.

Among the transfinite numbers of the system \(\Omega\) that have none of the \(\aleph_\nu\) as their cardinal number, there is again a least one, which we call \(\omega_{\omega_0}\), and with it we get a new aleph
\[\aleph_{\omega_0} = \bar{\omega}_{\omega_0},\]
which can also be defined by the equation
\[\aleph_{\omega_0} = \sum_{\nu = 0, 1, 2 \ldots} \aleph_\nu\]
and which we recognize as the \emph{next greater} cardinal number after all the \(\aleph_\nu\).

One can see that this process of forming the alephs and their corresponding number classes in the system \(\Omega\) is \emph{absolutely} without bounds.

B. \emph{The system \(\taw\) of all alephs}
\[\aleph_0, \aleph_1, \ldots \aleph_{\omega_0}, \aleph_{\omega_0 + 1}, \ldots \aleph_{\omega_1}, \ldots\]
\emph{forms, in their order of magnitude, a sequence similar to the system \(\Omega\), and therefore also inconsistent and absolutely infinite.}

\NFolio{Z32}{447}The question now arises whether this system \(\taw\) contains \emph{all transfinite cardinal numbers}. In other words, is there a \emph{set} whose cardinality is \emph{not an aleph}?

This question is to be answered in the \emph{negative}, and the reason lies in the \emph{inconsistency} we have recognized in the systems \(\Omega\) and \(\taw\).

\emph{Proof.} If we take a definite multiplicity \(V\) and suppose that it has \emph{no aleph as its cardinal number}, we conclude that \(V\) must be \emph{inconsistent}.

For it is easy to see that under this assumption the whole system \(\Omega\) can be projected into the multiplicity \(V\); that is, there must be a submultiplicity \(V'\) of \(V\) equivalent to the system \(\Omega\).

\(V'\) is \emph{inconsistent} because \(\Omega\) is, so the same must hold of \(V\).

Thus every transfinite \emph{consistent multiplicity}, every transfinite set, must have a \emph{definite aleph} as its cardinal number. Thus:

C. \emph{The system \(\taw\) of all alephs is nothing other than the system of all transfinite cardinal numbers.}

All sets are therefore in an \emph{extended sense “countable”}, in particular all “\emph{continua}.”

We see further from C that the theorem stated in Math. Annalen, vol. 46, is correct:

“If \(\mathfrak{a}\) and \(\mathfrak{b}\) are arbitrary cardinal numbers, then either \(\mathfrak{a} = \mathfrak{b}\) or \(\mathfrak{a} < \mathfrak{b}\) or \(\mathfrak{a} > \mathfrak{b}\).”

For the \emph{alephs}, as we have seen, have this property as magnitudes.

\Head{\SecMark{L99-h2879}{2. Cantor to Dedekind}2. Cantor to Dedekind.}
\Right{Hahnenklee, Aug. 28, 1899.}
\ldots{} One has to ask how I know that the well-ordered multiplicities or sequences to which I ascribe the cardinal numbers
\[\aleph_0, \aleph_1, \ldots, \aleph_{\omega_0}, \ldots \aleph_{\omega_1}, \ldots\]
really are “sets” in the sense of the word I have explained, that is, “consistent multiplicities.” Could it not be that even \emph{these} multiplicities are “inconsistent,” and that the contradiction in assuming that “all their elements are together” has \emph{simply not yet made itself felt}? My answer is that this question \emph{must also be extended to finite multiplicities}, and that careful consideration leads to the conclusion that even for finite multiplicities \emph{no} “proof” of their “consistency” can be given. In other words: The fact of the “consistency” of finite multiplicities is a simple, unprovable truth; \NFolio{Z32}{448}it is “\emph{The Axiom} of arithmetic” (in the old sense of the word). And in the same way the “consistency” of the multiplicities to which I assign the alephs as cardinal numbers is “the axiom of extended transfinite arithmetic.”

\Head{\SecMark{L99-h2882}{3. Cantor to Dedekind}3. Cantor to Dedekind.}
\Right{Hahnenklee, Aug. 31, 1899.}
\ldots{} Let us assign equivalent “sets” to one and the same cardinality \emph{class}, and inequivalent sets to different classes, and consider the system
\[S \text{ \emph{of all conceivable classes.}}.\]

At the same time I take \(\mathfrak{a}\) to mean the cardinal number or cardinality of the sets in the class in question, which is, of course, one and the same for all these sets.

Let \(M_{\mathfrak{a}}\) be any definite set of the class \(\mathfrak{a}\).

I maintain that the completely definite, well-defined system \(S\) is \emph{not a “set”}.

\emph{Proof.} If \(S\) were a set, then
\[T = \sum M_{\mathfrak{a}},\]
with this sum taken over all classes \(\mathfrak{a}\), would also be a \emph{set}; so \(T\) would belong to a definite class, say the class \(\mathfrak{a}_0\).

But now we have the following theorem:

“If \(M\) is any set of cardinal number \(\mathfrak{a}\), then we can always derive from it another set \(M'\) whose cardinal number \(\mathfrak{a}'\) is greater than \(\mathfrak{a}\).”

In the \emph{first} volume of the Berichte der “Deutschen Mathematikervereinigung,” I proved this theorem by a \emph{uniform procedure} for the cases nearest at hand, where \(\mathfrak{a}\) is equal to \(\aleph_0\) (countability in the usual sense of the word) and to \(\mathfrak{c}\), where \(\mathfrak{c}\) means the cardinality of the arithmetical continuum. This procedure can be extended \emph{without the slightest difficulty} to an arbitrary \(\mathfrak{a}\). The meaning of this method can be expressed simply by the formula
\[2^{\mathfrak{a}} > \mathfrak{a}.\]

So let \(\mathfrak{a}_0'\) be any cardinal number greater than \(\mathfrak{a}_0\). Then \(T\), with cardinality \(\mathfrak{a}_0\), contains as a part the set \(M_{\mathfrak{a}_0'}\) of the greater cardinality \(\mathfrak{a}_0'\), which is a contradiction.

The system \(T\), and hence the system \(S\) as well, are therefore \emph{\Sp{not} sets. So there are} definite multiplicities that are \emph{not also unities}, that is, multiplicities for which a real “being together of all their elements” is \emph{impossible}. It is these that I call “inconsistent systems,” and the others “sets.”

\NFolio{Z32}{449}\Head{\SecMark{L99-h2894}{4. Dedekind to Cantor}4. Dedekind to Cantor.}
\Right{August 29, 1899.}
\Head{\SecMark{L99-h2896}{A Theorem in the Theory of Systems}\Sp{A Theorem in the Theory of Systems.}}
If the system \(U\) is a part of the system \(T\), which in turn is a part of the system \(S\), and if \(S\) is similar to \(U\), then \(S\) is also similar to \(T\).

Proof: The theorem is obviously trivial if \(T\) is identical with \(S\) or with \(U\). In the opposite case, where \(T\) is a proper part of \(S\), let \(A\) be the system of all those elements of \(S\) that are not contained in \(T\), so that (in the notation of Dedekind, Cantor, Schröder)
\[S = \mathfrak{M}(A, T) = (A, T) = A + T.\]
By assumption \(S\) is similar to the (proper) part \(U\) of \(T\), so there is a similar mapping \(\varphi\) of \(S\) into itself, taking \(S\) to \(S' = \varphi(S) = U\); let \(A_0\) be the “chain of \(A\)” (§ 4 of my book “Was sind und was sollen die Zahlen?”), so that
\[A_0 = A + A_0'.\]
Since \(A_0\) is a part of \(S\), and so \(A_0' = \varphi(A_0)\) is a part of \(S' = \varphi(S) = U\), and hence \(A_0'\) is also a proper part of \(T\), \(A\) and \(A_0'\) have no element in common, and \(A_0\) is also a proper part of \(S\). Let \(B\) be the system of all those elements of \(S\) not contained in \(A_0\), so that
\[S = A + T = A_0 + B, \quad T = A_0' + B,\]
where \(A_0'\), as a part of \(A_0\), has no element in common with \(B\). We now define a mapping \(\psi\) of \(S\) by putting
\[\psi(s) = \varphi(s) \text{ or } \psi(s) = s,\]
depending on whether the element \(s\) of \(S\) is contained in \(A_0\) or in \(B\). This mapping \(\psi\) of \(S\) is similar; for if \(s_1\), \(s_2\) denote distinct elements of \(S\), then \emph{either} they are contained in \(A_0\), in which case \(\psi(s_1) = \varphi(s_1)\) is different from \(\psi(s_2) = \varphi(s_2)\) because \(\varphi\) is a similar mapping of \(S\) (and it is here, for the first and only time, that this fact comes into play); \emph{or} they are contained in \(B\), in which case \(\psi(s_1) = s_1\) is different from \(\psi(s_2) = s_2\);

\emph{or} one element \(s_1\) is contained in \(A_0\) and the other, \(s_2\), in \(B\), in which case \(\psi(s_1) = \varphi(s_1)\) is different from \(\psi(s_2) = s_2\), because \(\psi(s_1)\) is contained in \(A_0'\), but \(s_2\) in \(B\).

This similar mapping \(\psi\) takes \(S = A_0 + B\) to
\[\psi(S) = \psi(B) + \psi(A_0) = \varphi(A_0) + B = T,\]
since \(\psi(A_0) = \varphi(A_0) = A_0'\) and \(\psi(B) = B\). Which was to be proved.

\Head{\SecMark{L99-h2901}{5. Cantor to Dedekind}5. Cantor to Dedekind.}
\Right{Hahnenklee, Aug. 30, 1899.}
Many thanks for your kind letter, which reached me just last night, and especially for writing out the simple proof \NFolio{Z32}{450}that you gave for Theorem C (and with it for Theorem B) of my paper, using the means provided by your book “Was sind und was sollen die Zahlen.” Apart from its form, it agrees (if I am not mistaken) with the proof that Schröder first presented in the fall of 1896 at the meeting of natural scientists in Frankfurt am Main and published \(1\frac{1}{2}\) years later in a paper of the Leopoldina, and that the young Mr. Felix Bernstein reproduced independently in the seminar at Halle around Easter 1897. It really would be \emph{very valuable} if you could use the same means to prove the main Theorem A as well (from which the others, B, C, D, E, follow easily as corollaries).

Let us be clear about what would still be needed to reach this goal, beyond the proof of B already given!

From a purely logical standpoint, two arbitrary sets \(M\) and \(N\) present \emph{four} mutually exclusive cases:

I. There is a part of \(N\) that is equivalent (in your terminology, “similar”) to \(M\), but there is no part of \(M\) that is equivalent to \(N\).

II. There is no part of \(N\) that is equivalent to \(M\), but there is a part \(M_1\) of \(M\) that is equivalent to \(N\).

III. There is a part \(N_1\) of \(N\) that is equivalent to \(M\), and there is also a part \(M_1\) of \(M\) that is equivalent to \(N\).\Fn{N. B. When I speak of a “part,” I always mean a “proper part.”}

IV. There is neither a part of \(N\) equivalent to \(M\), nor a part of \(M\) equivalent to \(N\).

If we denote the cardinal numbers of \(M\) and \(N\) by \(\mathfrak{a}\) and \(\mathfrak{b}\), then by my definition of “Less” and “Greater” we have
\[\begin{aligned} &\text{In case I: } & &\mathfrak{a} < \mathfrak{b} \\ &\text{In case II: } & &\mathfrak{a} > \mathfrak{b}. \end{aligned}\]

What must be proved, then, is that \emph{both} in case III \emph{and} in case IV the sets \(M\) and \(N\) are equivalent, so that \(\mathfrak{a} = \mathfrak{b}\). For case III this has been done by you and by Messrs. Schröder and F. Bernstein in the direct proof of Theorem C. \emph{It remains, then, to prove the following theorem}: “If two sets \(M\) and \(N\) are such that neither \(M\) is equivalent to a part (in your terminology, a ‘proper part’) of \(N\), nor \(N\) to a part of \(M\), then \(M\) and \(N\) are equivalent (and are therefore both finite sets).”

Schröder says expressly that he cannot prove this theorem; I have \emph{likewise had no success with the simple means} that led you to the proof of C or B. I can prove it \emph{only indirectly} from A, for which I sketched the proof in my letter of Aug. 3.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to a page of the print on which the term stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, the word stands in parentheses. Where no work is named, the word is ordinary mathematical English.\par\smallskip
\noindent Cantor made many of his words himself and changed some of them on the way: \emph{Mannichfaltigkeit} slowly gives way to \emph{Menge}, and \emph{Mächtigkeit}, which he took from Jacob Steiner, gets \emph{Cardinalzahl} and for a while \emph{Valenz} beside it. The translation keeps these changes. Two choices differ from Jourdain's well-known translation of 1915: \emph{Menge} is ``set'' and not ``aggregate'', and \emph{Mächtigkeit} is ``cardinality'' and not ``power'', because ``power'' is needed for \emph{Potenz}.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4.4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{de-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-f-#4}{\PageFor{de-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4.4pt\Rule\end{minipage}\par\penalty0}

\Subhead{German}
\TermRow{1}{Abbildung, abbilden}{mapping, to map}{P92-248}{1888, p.~248. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~81 (\emph{imaging})}
\TermRow{2}{abgeschlossen}{closed}{M23-470}{1884a, p.~470. \Go{ref-3}{[3] Young}, p.~19; \Go{ref-4}{[4] Hobson}, p.~73}
\TermRow{3}{Ableitung}{derived set}{M15-1}{1879b, p.~1. \Go{ref-3}{[3] Young}, p.~23; \Go{ref-4}{[4] Hobson}, p.~71. The set of the limit points. In 1872 it is still the \emph{abgeleitete Punktmenge} (\Go{en-f-M05a-129}{1872a, p.~129}).}
\TermRow{4}{Abschnitt; Rest}{segment; remainder}{M49-210}{1897, p.~210. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~141; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~142. The two parts into which an element cuts a well-ordered set.}
\TermRow{5}{absolut unendlich; das Absolute}{absolutely infinite; the Absolute}{M21b-587}{1883b, p.~587. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~60; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~62. The infinite that cannot be increased or determined, as opposed to the transfinite.}
\TermRow{6}{abzählbar}{countable}{M15-4}{1879b, p.~4. \Go{ref-3}{[3] Young}, p.~34; \Go{ref-4}{[4] Hobson}, p.~78; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~47 (\emph{enumerable}); \Go{ref-7}{[7] Encyclopedia of Mathematics}, “Cardinality”. His countable sets are infinite.}
\TermRow{7}{actual unendlich; potenzial unendlich}{actually infinite; potentially infinite}{P88-230}{1886, p.~230. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~77; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~79; \Go{ref-2}{[2] Russell}, p.~143}
\TermRow{8}{Adhärenz; Cohärenz}{adherence; coherence}{A07-110}{1885b, p.~110. \Go{ref-3}{[3] Young}, p.~57; \Go{ref-4}{[4] Hobson}, p.~126. The isolated points of a set, and the others.}
\TermRow{9}{ähnlich}{similar}{M46-497}{1895a, p.~497. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~112; \Go{ref-4}{[4] Hobson}, p.~4. Of ordered sets that can be matched one to one with the order kept.}
\TermRow{10}{Alef}{aleph}{M46-492}{1895a, p.~492. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~104; \Go{ref-4}{[4] Hobson}, p.~223}
\TermRow{11}{Anzahl}{enumeral}{M21b-549}{1883b, p.~549. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~52. What a well-ordered set gets when it is counted off in its order: an ordinal number. The English word is Jourdain's. In its everyday sense \emph{Anzahl} is ``number''.}
\TermRow{12}{äquivalent}{equivalent}{C84-242}{1878, p.~242. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~40; \Go{ref-4}{[4] Hobson}, p.~9}
\TermRow{13}{Belegung; Belegungsmenge}{covering; covering set}{M46-487}{1895a, p.~487. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~94. A function from one set to another, and the set of all of them.}
\TermRow{14}{Cardinalzahl; Valenz}{cardinal number; valence}{P91a-94}{1887a, p.~94. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~74; \Go{ref-4}{[4] Hobson}, p.~9; \Go{ref-2}{[2] Russell}, p.~112. \emph{Valenz} stands for the same thing, in the paper of 1887 only. ``Valence'' is our rendering.}
\TermRow{15}{Condensation der Singularitäten}{condensation of singularities}{M19-588}{1882a, p.~588. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~48. Hankel's name for a way of making functions with infinitely many singular points.}
\TermRow{16}{Continuum}{continuum}{M21b-576}{1883b, p.~576. \Go{ref-3}{[3] Young}, p.~20; \Go{ref-4}{[4] Hobson}, p.~55. For Cantor a continuum is a set that is perfect and connected.}
\TermRow{17}{eigentlich-unendlich; uneigentlich-unendlich}{properly infinite; improperly infinite}{M21b-546}{1883b, p.~546. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~55; \Go{ref-2}{[2] Russell}, p.~331}
\TermRow{18}{einfach geordnet; \(n\)fach geordnet}{simply ordered; \(n\)-fold ordered}{P91b-269}{1887b, p.~269. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~110; \Go{ref-3}{[3] Young}, p.~124; \Go{ref-4}{[4] Hobson}, p.~203}
\TermRow{19}{\(\varepsilon\)-Zahl}{\(\varepsilon\)-number}{M49-242}{1897, p.~242. A number with \(\omega^\varepsilon=\varepsilon\).}
\TermRow{20}{Erzeugungsprincip; Hemmungs- oder Beschränkungsprincip}{principle of generation; principle of inhibition or limitation}{M21b-578}{1883b, p.~578. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~56; \Go{ref-4}{[4] Hobson}, p.~90; \Go{ref-2}{[2] Russell}, p.~313 (\emph{principle of formation}). The ways in which the infinite whole numbers come into being, and what holds them in classes.}
\TermRow{21}{Fundamentalreihe}{fundamental sequence}{M21b-567}{1883b, p.~567. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~26 (\emph{fundamental series}); \Go{ref-2}{[2] Russell}, p.~283 (\emph{fundamental series}). In 1883 what we call a Cauchy sequence. From 1887 on also a rising or falling sequence in an ordered set (\Go{en-f-M46-508}{1895a, p.~508}).}
\TermRow{22}{Gattung; Art (einer Punktmenge)}{species; kind (of a point set)}{M15-2}{1879b, p.~2. \Go{ref-4}{[4] Hobson}, p.~71. A set is of the first species and the \(n\)th kind when its \(n\)th derived set is finite and not empty.}
\TermRow{23}{gegenseitig eindeutig}{one-to-one}{N79-128}{1879a, p.~128. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~15; \Go{ref-2}{[2] Russell}, p.~29; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~88 (\emph{reciprocally univocal}); \Go{ref-7}{[7] Encyclopedia of Mathematics}, “Cardinality”}
\TermRow{24}{Grenzelement; Hauptelement}{limit element; principal element}{M46-509}{1895a, p.~509. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~131 (\emph{limiting element}); \Go{ref-3}{[3] Young}, p.~134 (\emph{limiting element}); \Go{ref-4}{[4] Hobson}, p.~206 (\emph{limiting element})}
\TermRow{25}{Grenzpunkt}{limit point}{M05a-129}{1872a, p.~129. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~30; \Go{ref-3}{[3] Young}, p.~17 (\emph{limiting point}); \Go{ref-2}{[2] Russell}, p.~290 (\emph{limiting point})}
\TermRow{26}{grösster gemeinsamer Divisor; kleinstes gemeinsames Multiplum}{greatest common divisor; least common multiple}{M17-355}{1880d, p.~355. \Go{ref-4}{[4] Hobson}, p.~73; \Go{ref-3}{[3] Young}, p.~69. Of point sets: their intersection and their union. A \emph{Divisor} of a set is a subset.}
\TermRow{27}{homogen}{homogeneous}{A07-110}{1885b, p.~110. \Go{ref-4}{[4] Hobson}, p.~128. Dense in itself, and of the same cardinality in every neighborhood of each of its points.}
\TermRow{28}{Idealzahl}{ideal number}{P91a-83}{1887a, p.~83. Our own rendering, since no established term was found. Another name for the order type, in 1887 and 1888.}
\TermRow{29}{immanente, transiente Realität}{immanent, transient reality}{M21b-562}{1883b, p.~562. \Go{ref-2}{[2] Russell}, p.~455. Reality in the understanding, and reality in the world outside it.}
\TermRow{30}{Inbegriff}{totality}{C77-258}{1874, p.~258. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~38}
\TermRow{31}{Inhalt, Volumen}{content, volume}{M23-473}{1884a, p.~473. \Go{ref-3}{[3] Young}, p.~76; \Go{ref-4}{[4] Hobson}, p.~155}
\TermRow{32}{Inhärenz; Residuum}{inherence; residue}{A07-117}{1885b, p.~117. \Go{ref-3}{[3] Young}, p.~61. What stays of a set when its coherence is taken again and again, and what is lost.}
\TermRow{33}{in sich dicht, insichdicht}{dense in itself}{M23-471}{1884a, p.~471. \Go{ref-3}{[3] Young}, p.~23; \Go{ref-4}{[4] Hobson}, p.~73; \Go{ref-7}{[7] Encyclopedia of Mathematics}, “Perfect set”. Every point of the set is a limit point of it.}
\TermRow{34}{isolirt}{isolated}{M21a-51}{1883a, p.~51. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~30; \Go{ref-3}{[3] Young}, p.~17; \Go{ref-4}{[4] Hobson}, p.~73}
\TermRow{35}{konsistente, inkonsistente Vielheit}{consistent, inconsistent multiplicity}{Z32-443}{1899, p.~443. A multiplicity is inconsistent when it is a contradiction to think of it as one finished thing. Only the consistent ones are sets.}
\TermRow{36}{Linearcontinuum}{linear continuum}{M20-115}{1882b, p.~115. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~38. A straight line or a segment of one.}
\TermRow{37}{Mächtigkeit}{cardinality}{C84-242}{1878, p.~242. \Go{ref-7}{[7] Encyclopedia of Mathematics}, “Cardinality”; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~86 (\emph{power}); \Go{ref-3}{[3] Young}, p.~34 (\emph{potency})}
\TermRow{38}{Mannigfaltigkeit, Mannichfaltigkeit}{manifold}{C84-242}{1878, p.~242. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~42; \Go{ref-3}{[3] Young}, p.~162; \Go{ref-2}{[2] Russell}, p.~67. The older word for a set. \emph{Mannichfaltigkeitslehre} is the theory of manifolds, the later theory of sets.}
\TermRow{39}{Menge; Punktmenge}{set; point set}{M05a-129}{1872a, p.~129. \Go{ref-3}{[3] Young}, p.~16; \Go{ref-4}{[4] Hobson}, p.~58; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~85 (\emph{aggregate})}
\TermRow{40}{Multiplicandus, Multiplicator; Augendus, Addendus}{multiplicand, multiplier; augend, addend}{M49-217}{1897, p.~217. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~64; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~119. For infinite numbers it matters which is which.}
\TermRow{41}{Normalform; Grad, Exponent}{normal form; degree, exponent}{M49-237}{1897, p.~237. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~187}
\TermRow{42}{obere Grenze}{least upper bound}{C73-296}{1871a, p.~296. \Go{ref-3}{[3] Young}, p.~32 (\emph{upper limit}); \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~21 (\emph{upper limit})}
\TermRow{43}{Ordnungstypus}{order type}{P91a-83}{1887a, p.~83. \Go{ref-4}{[4] Hobson}, p.~34; \Go{ref-3}{[3] Young}, p.~121 (\emph{ordinal type}); \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~75 (\emph{ordinal type})}
\TermRow{44}{Ordnungszahl}{ordinal number}{P91a-84}{1887a, p.~84. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~63; \Go{ref-3}{[3] Young}, p.~142; \Go{ref-4}{[4] Hobson}, p.~4. The order type of a well-ordered set.}
\TermRow{45}{perfect}{perfect}{M21b-575}{1883b, p.~575. \Go{ref-3}{[3] Young}, p.~20; \Go{ref-4}{[4] Hobson}, p.~73; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~132. A set that is the same as its derived set.}
\TermRow{46}{Potenzirung}{exponentiation}{M46-486}{1895a, p.~486. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~94}
\TermRow{47}{Rang, Rangordnung}{rank, order of precedence}{M46-496}{1895a, p.~496. \Go{ref-4}{[4] Hobson}, p.~2; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~110}
\TermRow{48}{reductibel}{reducible}{M21b-575}{1883b, p.~575. One of the derived sets, of finite or infinite order, is empty.}
\TermRow{49}{Schwankung}{oscillation}{M19-589}{1882a, p.~589. \Go{ref-4}{[4] Hobson}, p.~284; \Go{ref-3}{[3] Young}, p.~251}
\TermRow{50}{Semicontinuum}{semicontinuum}{M21b-590}{1883b, p.~590. \Go{ref-4}{[4] Hobson}, p.~51; \Go{ref-2}{[2] Russell}, p.~320}
\TermRow{51}{separirt}{separated}{M23-472}{1884a, p.~472. \Go{ref-7}{[7] Encyclopedia of Mathematics}, “Scattered space” (\emph{scattered}). No part of the set is dense in itself.}
\TermRow{52}{synkategorematisch, kategorematisch}{syncategorematic, categorematic}{M21b-561}{1883b, p.~561. The words of the scholastics for the potential and the actual infinite.}
\TermRow{53}{Theilmenge}{subset}{M23-453}{1884a, p.~453. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~86 (\emph{partial aggregate}); \Go{ref-3}{[3] Young}, p.~16 (\emph{component}); \Go{ref-4}{[4] Hobson}, p.~191 (\emph{sub-aggregate}). In the later papers a proper subset (\Go{en-f-M46-482}{1895a, p.~482}).}
\TermRow{54}{transfinit; überendlich}{transfinite; suprafinite}{M21b-557}{1883b, p.~557. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~23; \Go{ref-4}{[4] Hobson}, p.~7; \Go{ref-3}{[3] Young}, p.~142. ``Suprafinite'' is made after his own \emph{Suprafinitum}.}
\TermRow{55}{überall dicht, überalldicht}{everywhere dense}{M15-2}{1879b, p.~2. \Go{ref-3}{[3] Young}, p.~21; \Go{ref-4}{[4] Hobson}, p.~130; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~37}
\TermRow{56}{Umgebung}{neighborhood}{M05a-129}{1872a, p.~129. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~13; \Go{ref-3}{[3] Young}, p.~12; \Go{ref-4}{[4] Hobson}, p.~67}
\TermRow{57}{das Unendlichkleine}{the infinitely small}{M21b-553}{1883b, p.~553. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~16; \Go{ref-4}{[4] Hobson}, p.~41; \Go{ref-2}{[2] Russell}, p.~184}
\TermRow{58}{Vereinigungsmenge}{union set}{M46-485}{1895a, p.~485. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~91 (\emph{union-aggregate})}
\TermRow{59}{Verbindungsmenge}{set of bindings}{M46-485}{1895a, p.~485. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~92 (\emph{aggregate of bindings}). The set of all pairs with one element from each of two sets.}
\TermRow{60}{vollständige Induction}{complete induction}{M46-506}{1895a, p.~506. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~126; \Go{ref-2}{[2] Russell}, p.~122}
\TermRow{61}{Vielheit}{multiplicity}{Z32-443}{1899, p.~443. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~54}
\TermRow{62}{Vollkugel}{ball}{M21a-52}{1883a, p.~52. The solid body. A \emph{Kugel} is often only its surface, the sphere.}
\TermRow{63}{wohldefinirt}{well-defined}{M20-114}{1882b, p.~114. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~40. It is settled for every object whether it belongs to the set or not, even if nobody can tell.}
\TermRow{64}{wohlgeordnet}{well-ordered}{M21b-548}{1883b, p.~548. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~60; \Go{ref-3}{[3] Young}, p.~137; \Go{ref-2}{[2] Russell}, p.~250}
\TermRow{65}{Zahl erster, zweiter Art}{number of the first, second kind}{M49-226}{1897, p.~226. \Go{ref-4}{[4] Hobson}, p.~221. Of the first kind are the numbers that have one right before them, the successors of today; the others are the limit numbers.}
\TermRow{66}{Zahlenclasse}{number class}{M21b-547}{1883b, p.~547. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~58}
\TermRow{67}{Zahlengrösse}{numerical magnitude}{M05a-126}{1872a, p.~126. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~27}
\TermRow{68}{zusammengehörig}{coherent}{M46-508}{1895a, p.~508. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~129; \Go{ref-2}{[2] Russell}, p.~274. Of two fundamental sequences. It has nothing to do with the \emph{Cohärenz} of a point set.}
\TermRow{69}{zusammenhängend}{connected}{M21b-575}{1883b, p.~575. From each point of the set one can get to each other point by finitely many steps in the set, as short as one likes.}
\Subhead{Latin}
\TermRow{70}{aequatio primaria}{primary equation}{D67-8}{1867, p.~8. Our own rendering, since no established term was found. An equation \(aX^2+a'Y^2+a''Z^2=0\) whose coefficients have no square factor and no factor in common.}
\TermRow{71}{aequationes indeterminatae}{indeterminate equations}{H69-12}{1869c, p.~12. \Go{ref-5}{[5] Mathews}, p.~10}
\TermRow{72}{determinans}{determinant}{D67-3}{1867, p.~3. \Go{ref-5}{[5] Mathews}, p.~59; \Go{ref-6}{[6] Dickson}, p.~2}
\TermRow{73}{factor quadraticus}{square factor}{D67-20}{1867, p.~20. \Go{ref-5}{[5] Mathews}, p.~60}
\TermRow{74}{forma adjuncta}{adjoint form}{D67-3}{1867, p.~3. \Go{ref-6}{[6] Dickson}, p.~206}
\TermRow{75}{forma ternaria}{ternary form}{D67-2}{1867, p.~2. \Go{ref-5}{[5] Mathews}, p.~178; \Go{ref-6}{[6] Dickson}, p.~80}
\TermRow{76}{ordo}{order}{D67-10}{1867, p.~10. The three numbers \(\lambda\), \(\mu\), \(\nu\) by which he sorts the formal solutions.}
\TermRow{77}{primi inter se}{relatively prime}{D67-1}{1867, p.~1. \Go{ref-5}{[5] Mathews}, p.~2 (\emph{prime to each other})}
\TermRow{78}{proprie, improprie primitiva}{properly, improperly primitive}{D67-10}{1867, p.~10. \Go{ref-5}{[5] Mathews}, p.~60; \Go{ref-6}{[6] Dickson}, p.~19}
\TermRow{79}{residuum quadraticum}{quadratic residue}{D67-1}{1867, p.~1. \Go{ref-5}{[5] Mathews}, p.~32}
\TermRow{80}{solutio formalis}{formal solution}{D67-3}{1867, p.~3. Our own rendering, since no established term was found. A solution by three quadratic forms, which gives infinitely many solutions in numbers.}
\TermRow{81}{solutio irreducibilis}{irreducible solution}{D67-2}{1867, p.~2. A solution in three integers without a common divisor.}
\TermRow{82}{systema solutionum}{system of solutions}{D67-6}{1867, p.~6. All the formal solutions that are equivalent to a given one.}
\TermRow{83}{transformare in se ipsam}{to transform into itself}{D67-15}{1867, p.~15. \Go{ref-5}{[5] Mathews}, p.~89 (\emph{automorph}); \Go{ref-6}{[6] Dickson}, p.~38 (\emph{automorph})}
\Subhead{French}
\TermRow{84}{condensé partout}{everywhere dense}{A04-388}{1884b, p.~388. \Go{ref-3}{[3] Young}, p.~21; \Go{ref-4}{[4] Hobson}, p.~130}
\TermRow{85}{diviseur; le plus grand commun diviseur}{divisor; greatest common divisor}{A02-412}{1883c, p.~412. \Go{ref-4}{[4] Hobson}, p.~73}
\TermRow{86}{ensemble; ensemble de points}{set; point set}{A02-409}{1883c, p.~409. \Go{ref-3}{[3] Young}, p.~16; \Go{ref-4}{[4] Hobson}, p.~58}
\TermRow{87}{ensemble dérivé}{derived set}{A02-409}{1883c, p.~409. \Go{ref-3}{[3] Young}, p.~23; \Go{ref-4}{[4] Hobson}, p.~71}
\TermRow{88}{ensemble fermé; ensemble parfait}{closed set; perfect set}{A04-388}{1884b, p.~388. \Go{ref-3}{[3] Young}, p.~19; \Go{ref-3}{[3] Young}, p.~20; \Go{ref-4}{[4] Hobson}, p.~73}
\TermRow{89}{point-limite}{limit point}{A02-410}{1883c, p.~410. \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~30; \Go{ref-3}{[3] Young}, p.~17 (\emph{limiting point})}
\TermRow{90}{puissance}{cardinality}{A02-409}{1883c, p.~409. \Go{ref-7}{[7] Encyclopedia of Mathematics}, “Cardinality”; \Go{ref-1}{[1] Cantor, tr. Jourdain}, p.~86 (\emph{power})}
\TermRow{91}{volume, grandeur}{volume, size}{A04-388}{1884b, p.~388. \Go{ref-3}{[3] Young}, p.~76 (\emph{content})}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that have gone out of use or have a meaning of their own in these papers, and gives today's form. The links on the right open the page on which a sign is introduced.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the left; the print has them on the left in some papers and on the right in others. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words that the print spaces out or sets in italics are in italics here. The names of persons are in small capitals in the original text where the print sets them so. Titles and signatures keep the wording of the print but not its arrangement on the page. The papers in the \emph{Zeitschrift für Philosophie} are printed in Fraktur with upright letters in the formulas; here they have the type of the others.\par
\noindent The quotations in Latin, French, Greek and Italian stay in their own language, also in the translation. There a raised \textsf{\textbf{\small\textcolor{Ochre}{Q}}} with a number leads to an English version at the foot of the same page, which was made for this edition. A small circle in the original text marks a \Go{misprints}{misprint of the first printing}.
Decimal fractions have a comma in the German text and a point in the translation.\par
\Subhead{Numbers and equations, 1867--1874}
\KSym{D67-1}{1867, p.~1}{\(-a'a''Ra\)}{\(-a'a''\) is a quadratic residue of \(a\): there is a number \(w\) with \(w^2\equiv-a'a''\) mod \(a\). The sign is that of Gauss.}
\KSym{D67-3}{1867, p.~3}{\(\Sigma\pm\alpha\beta'\gamma''\)}{The determinant of the nine numbers \(\alpha\), \(\alpha'\), \(\alpha''\), \(\beta\), and so on, named by its first term.}
\KSym{D67-8}{1867, p.~8}{\([a,a',a'']=0\)}{Short for the equation \(aX^2+a'Y^2+a''Z^2=0\).}
\KSym{C72b-142}{1870b, p.~142}{\(\eqqless,\quad\eqqgtr\)}{\(\leqq\) and \(\geqq\), with the two strokes above.}
\KSym{M04-139}{1871b, p.~139}{\((z)\)}{The absolute value of \(z\), in this paper.}
\KSym{C84-246}{1878, p.~246}{\(e\gtrless\begin{smallmatrix}0\\1\end{smallmatrix}\)}{\(e\) is greater than \(0\) and smaller than \(1\).}
\Subhead{Sets of points, 1872--1885}
\KSym{M05a-129}{1872a, p.~129}{\(P',\ P'',\ \ldots,\ P^{(\nu)}\)}{The derived sets. \(P'\) consists of the limit points of \(P\), \(P''\) of those of \(P'\), and so on. \(P\) is of the first species when \(P^{(\nu)}\) has no point for some finite \(\nu\) (\Go{en-f-M15-2}{1879b, p.~2}).}
\KSym{M17-355}{1880d, p.~355}{\(P\equiv Q\)}{The two sets are the same, today \(P=Q\). The sign \(=\) is kept for numbers. From 1885 on Cantor writes \(P=Q\) for sets too (\Go{en-f-A07-110}{1885b, p.~110}).}
\KSym{M17-355}{1880d, p.~355}{\(\{P_1,P_2,P_3,\cdots\}\)}{The sum of sets no two of which have a point in common. From 1883 on he writes it \(P_1+P_2+P_3+\cdots\), and \(P-Q\) for what is left of \(P\) when its part \(Q\) is taken away (\Go{en-f-M21a-51}{1883a, p.~51}). Later, braces around elements stand for the set of these elements, as today (\Go{en-f-M46-481}{1895a, p.~481}).}
\KSym{M17-355}{1880d, p.~355}{\(\mathfrak{M}(P_1,P_2,\cdots),\quad\mathfrak{D}(P_1,P_2,\cdots)\)}{The \emph{least common multiple} and the \emph{greatest common divisor}, today the union \(P_1\cup P_2\cup\cdots\) and the intersection \(P_1\cap P_2\cap\cdots\). In the same way \(P\) is a \emph{divisor} of \(Q\) when it is a subset of \(Q\).}
\KSym{M17-356}{1880d, p.~356}{\(P\equiv O,\quad P\equiv0\)}{\(P\) has no point, today \(P=\varnothing\).}
\KSym{M17-356}{1880d, p.~356}{\(P\sim Q\)}{The sets are equivalent: their elements can be put in one-to-one correspondence. The sign first stands in a paper of 1878 (\Go{en-f-C84-249}{1878, p.~249}), and in the print of 1887 it is turned round (\Go{en-f-P91a-118}{1887a, p.~118}).}
\KSym{M17-357}{1880d, p.~357}{\(P^{(\infty)},\ P^{(\infty+1)},\ P^{(n_0\infty+n_1)},\ P^{(\infty^\infty)}\)}{The derived sets of infinite order, with which the transfinite numbers begin. In 1883 he puts \(\omega\) in the place of \(\infty\) (\Go{en-f-M21b-577}{1883b, p.~577}).}
\KSym{M23-473}{1884a, p.~473}{\(I(P)\)}{The content, or volume, of \(P\) in a space of \(n\) dimensions, in the paper in French \(\mathfrak{I}(P)\) (\Go{en-f-A04-386}{1884b, p.~386}). It is the limit of the volume of a neighborhood of \(P\), so that \(P\) and \(P\) together with its limit points have the same content. Today this is the outer content of Jordan.}
\KSym{A07-110}{1885b, p.~110}{\(Pa,\quad Pc\)}{The adherence of \(P\), its isolated points, and the coherence, the points of \(P\) that are limit points of \(P\). \(Pr\) and \(Pi\) are the residue and the total inherence, what is lost and what is left when the coherence is taken again and again (\Go{en-f-A07-117}{1885b, p.~117}). The letters act like exponents.}
\Subhead{The infinite numbers, 1883}
\KSym{M21b-547}{1883b, p.~547}{(I), (II), (III)}{The number classes. (I) holds the finite whole numbers, (II) the numbers \(\alpha\) whose predecessors form a countable infinite set, (III) those whose predecessors form a set of the cardinality of (II). From 1897 on the second class is \(Z(\aleph_0)\) (\Go{en-f-M49-220}{1897, p.~220}).}
\KSym{M21b-577}{1883b, p.~577}{\(\omega\)}{The first number after all the finite ones. In 1883 \(\Omega\) is the first number of the third class (\Go{en-f-M21b-582}{1883b, p.~582}), today \(\omega_1\).}
\KSym{M21b-551}{1883b, p.~551}{\(\beta\alpha,\quad 2\omega\)}{In the \emph{Grundlagen} the multiplier stands first: \(2\omega\) is \(\omega+\omega\), and \(\omega\cdot2\) is \(2+2+\cdots=\omega\). From 1887 on he writes it the other way round and gives his reason (\Go{en-f-P91a-96}{1887a, p.~96}): there, and in all later papers, \(\omega\cdot2=\omega+\omega\), as today.}
\KSym{M21b-583}{1883b, p.~583}{\(\beta-\alpha,\quad\beta_{-\alpha}\)}{The root of \(\alpha+\xi=\beta\), and the smallest root of \(\xi+\alpha=\beta\).}
\KSym{M21b-584}{1883b, p.~584}{\(\frac{\beta}{\alpha},\quad\frac{\underline{\beta}}{\alpha}\)}{The root of \(\beta=\xi\alpha\), and, with a double stroke, the smallest root of \(\beta=\alpha\xi\).}
\KSym{M21b-584}{1883b, p.~584}{\(\alpha_{-1}\)}{The number right before \(\alpha\), if there is one. The numbers that have one are of the first kind, today called successors; the others are of the second kind, today called limit numbers.}
\Subhead{Cardinal numbers and order types, 1887--1899}
\KSym{P91a-118}{1887a, p.~118}{\(\bar{M},\quad\bar{\bar{M}}\)}{The order type and the cardinal number of the set \(M\). Each stroke stands for one act of abstraction, the first from the nature of the elements, the second from their order.}
\KSym{P92-246}{1888, p.~246}{\(M\simeq N\)}{The ordered sets are similar: there is a one-to-one correspondence that keeps the order.}
\KSym{M46-485}{1895a, p.~485}{\((M,N),\quad(M.N)\)}{The union of two sets without common elements, and the set of all pairs \((m,n)\), today \(M\times N\).}
\KSym{M46-487}{1895a, p.~487}{\((N|M)\)}{The set of all coverings of \(N\) with \(M\), that is of all functions that assign an element of \(M\) to every element of \(N\), today \(M^N\). Its cardinal number is \(\mathfrak{a}^{\mathfrak{b}}\) when \(M\) has \(\mathfrak{a}\) and \(N\) has \(\mathfrak{b}\).}
\KSym{M46-488}{1895a, p.~488}{\(\mathfrak{o}\)}{The cardinality of the continuum, today \(\mathfrak{c}\) or \(2^{\aleph_0}\).}
\KSym{M46-492}{1895a, p.~492}{\(\aleph_0\)}{Aleph-null, the cardinal number of the set of all finite cardinal numbers. \(\aleph_1\) is the cardinal number of the second number class (\Go{en-f-M49-229}{1897, p.~229}).}
\KSym{M46-496}{1895a, p.~496}{\(m_1\prec m_2,\quad m_2\succ m_1\)}{In an ordered set, \(m_1\) has the lower and \(m_2\) the higher rank.}
\KSym{M46-499}{1895a, p.~499}{\({}^{*}M,\quad{}^{*}\alpha\)}{The ordered set in the opposite order, and its type.}
\KSym{M46-504}{1895a, p.~504}{\(\eta,\quad\theta\)}{The order types of the rational numbers between \(0\) and \(1\), and of all real numbers from \(0\) to \(1\) with the end points (\Go{en-f-M46-510}{1895a, p.~510}).}
\KSym{M46-508}{1895a, p.~508}{\(\{a_\nu\}\parallel\{a_\nu'\}\)}{The two fundamental sequences are coherent: for every element of the one there is a higher element of the other (in rising sequences), so that they have the same limit if they have one at all.}
\KSym{M49-219}{1897, p.~219}{\(\Lim_{\nu}\alpha_\nu\)}{The limit of the rising numbers \(\alpha_1,\alpha_2,\ldots\): the smallest number that is greater than all of them. In the earlier papers \(\lim\) and \(\Lim\) are ordinary limits.}
\KSym{M49-242}{1897, p.~242}{\(E(\gamma)\)}{The limit of \(\gamma\), \(\omega^\gamma\), \(\omega^{\omega^\gamma}\), \ldots. It is an \(\varepsilon\)-number, a number with \(\omega^\varepsilon=\varepsilon\).}
\KSym{Z32-445}{1899, p.~445}{\(\Omega,\quad\taw\)}{In the letters of 1899 \(\Omega\) is the system of all numbers (\Go{en-f-Z32-444}{1899, p.~444}) and \(\taw\) (\emph{taw}, the last letter of the Hebrew alphabet) the system of all alephs. Both are inconsistent: they cannot be thought of as finished sets.}

\clearpage\Drop{misprints}{0}{Misprints of the first printings}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the first printings}
\noindent The original text follows the first printings, misprints included. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. Cantor corrected nine of these places himself; the notes say where. They also say which errors the collected edition of 1932 still has; this was looked up for the whole thesis of 1867 and, in the other papers, for wrong numbers and references. The spelling of the time is no misprint, nor is the spelling of the \emph{Deutsche Litteraturzeitung}.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.13\linewidth][l]{Page}\makebox[.29\linewidth][l]{Print}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{c028}{D67-4}{1867, p.~4}{\(x\)}{\(X\)}{so also in the edition of 1932; the sums run over \(X\), \(Y\), \(Z\)}
\Mis{c029}{D67-4}{1867, p.~4}{\(x\)}{\(X\)}{so also in the edition of 1932}
\Mis{c030}{D67-4}{1867, p.~4}{\(x\)}{\(X\)}{so also in the edition of 1932}
\Mis{c032}{D67-5}{1867, p.~5}{\(\gamma'\)}{\(\bar{\gamma}'\)}{no stroke over \(\gamma'\) is to be seen in the copy in Ghent}
\Mis{c031}{D67-5}{1867, p.~5}{substutione}{substitutione}{}
\Mis{c034}{D67-6}{1867, p.~6}{\(F\)}{\(G\)}{}
\Mis{c033}{D67-6}{1867, p.~6}{\(\beta xy\)}{\(\beta xx\)}{}
\Mis{c035}{D67-7}{1867, p.~7}{\(Da\)}{\(Da'\)}{the letters \(a\) and \(a'\) have changed places in (3) and (4); so also in the edition of 1932}
\Mis{c036}{D67-7}{1867, p.~7}{\(>\)}{\(\geqq\)}{only the upper part of the sign has printed in the copy in Ghent}
\Mis{c037}{D67-7}{1867, p.~7}{\(Da'\)}{\(Da\)}{see the inequality above it}
\Mis{c038}{D67-8}{1867, p.~8}{\(a''\)}{\(a'\)}{}
\Mis{c039}{D67-8}{1867, p.~8}{\(2\)}{\(4\)}{so also in the edition of 1932}
\Mis{c040}{D67-9}{1867, p.~9}{\(-1\)}{\(+1\)}{}
\Mis{c041}{D67-9}{1867, p.~9}{nullos}{nullus}{}
\Mis{c042}{D67-10}{1867, p.~10}{\(\mathfrak{b}\)}{\(\mathfrak{b}^2\)}{}
\Mis{c043}{D67-10}{1867, p.~10}{\(\psi_0\)}{\(\chi_0\)}{}
\Mis{c044}{D67-11}{1867, p.~11}{(nothing)}{\(-\)}{}
\Mis{c045}{D67-12}{1867, p.~12}{(nothing)}{a comma}{}
\Mis{c046}{D67-12}{1867, p.~12}{(nothing)}{a comma}{}
\Mis{c047}{D67-13}{1867, p.~13}{primitivam}{primitivum}{}
\Mis{c048}{D67-13}{1867, p.~13}{5}{6}{so also in the edition of 1932}
\Mis{c049}{D67-14}{1867, p.~14}{\(\varphi_1\)}{\(\psi_1\)}{}
\Mis{c050}{D67-14}{1867, p.~14}{\(\eta''\zeta_1\)}{\(\lambda''\xi_1\)}{}
\Mis{c051}{D67-14}{1867, p.~14}{\(P\)}{\(Pw\)}{}
\Mis{c052}{D67-15}{1867, p.~15}{5}{6}{so also in the edition of 1932}
\Mis{c053}{D67-15}{1867, p.~15}{parapraphi}{paragraphi}{}
\Mis{c054}{D67-15}{1867, p.~15}{5}{6}{so also in the edition of 1932}
\Mis{c055}{D67-16}{1867, p.~16}{determinanten}{determinantem}{}
\Mis{c056}{D67-18}{1867, p.~18}{\(Aa'\)}{\(Aa\)}{}
\Mis{c057}{D67-19}{1867, p.~19}{(19)}{(9)}{}
\Mis{c058}{D67-19}{1867, p.~19}{\(\varphi\)}{\(\psi\)}{}
\Mis{c059}{D67-19}{1867, p.~19}{\(\psi\)}{\(\varphi\)}{}
\Mis{c060}{D67-19}{1867, p.~19}{\(-\)}{(nothing)}{a stroke at the end of the line and another at the beginning of the next}
\Mis{c061}{D67-22}{1867, p.~22}{4}{5}{so also in the edition of 1932}
\Mis{c062}{D67-23}{1867, p.~23}{(nothing)}{\(0\)}{}
\Mis{c063}{D67-23}{1867, p.~23}{(nothing)}{\(0\)}{}
\Mis{c064}{D67-23}{1867, p.~23}{(nothing)}{\(0\)}{}
\Mis{c065}{D67-24}{1867, p.~24}{multitudine \(\varphi(a')\)}{multitudinis \(a'\varphi(a')\)}{so also in the edition of 1932; the number for the first condition, in the line before, is formed in the right way}
\Mis{c286}{Z13-260}{1868, p.~260}{\((1, 0, -2)\)}{\((1, 0, 2)\)}{its determinant is \(-\)2}
\Mis{c285}{Z13-260}{1868, p.~260}{\(a\)}{\(\alpha\)}{}
\Mis{c287}{Z14a-123}{1869a, p.~123}{\(b\)}{\(\bar{b}\)}{}
\Mis{c288}{Z14a-123}{1869a, p.~123}{(nothing)}{\(\ldots\)}{}
\Mis{c289}{Z14a-127}{1869a, p.~127}{\(bb'\)}{\(b'b''\)}{it is \(n^{(k)}\frac{\beta}{b}\), and \(n^{(k)}=bb'\cdots b^{(k)}\)}
\Mis{c290}{Z14a-127}{1869a, p.~127}{(nothing)}{\(k\)}{the letter has fallen out}
\Mis{c292}{Z14b-152}{1869b, p.~152}{\(x^2)^{\lambda}\)}{\(x^{2^{\lambda}})\)}{}
\Mis{c291}{Z14b-152}{1869b, p.~152}{(nothing)}{\(8,\)}{the edition of 1932 has 18}
\Mis{c293}{Z14b-153}{1869b, p.~153}{\(2\lambda\)}{\(2^{\lambda}\)}{}
\Mis{c294}{Z14b-154}{1869b, p.~154}{\(A - 1\)}{\(a + 1\)}{as at the top of the page}
\Mis{c295}{Z14b-155}{1869b, p.~155}{\(667967\)}{\(665857\)}{2\(\cdot\)577\textsuperscript{2} \(-\) 1 = 665857; so also in the edition of 1932}
\Mis{c296}{Z14b-155}{1869b, p.~155}{\(667967\)}{\(665857\)}{so also in the edition of 1932}
\Mis{c297}{Z14b-155}{1869b, p.~155}{\(17617\)}{\(18817\)}{2\(\cdot\)97\textsuperscript{2} \(-\) 1 = 18817; so also in the edition of 1932}
\Mis{c298}{Z14b-155}{1869b, p.~155}{\(17617\)}{\(18817\)}{so also in the edition of 1932}
\Mis{c299}{Z14b-156}{1869b, p.~156}{\(2\lambda\)}{\(2^{\lambda}\)}{}
\Mis{c300}{Z14b-157}{1869b, p.~157}{\(2\lambda\)}{\(2^{\lambda}\)}{}
\Mis{c066}{H69-1}{1869c, p.~1}{\(B\)}{\(S\)}{}
\Mis{c067}{H69-2}{1869c, p.~2}{\(\xi\)}{\(\zeta\)}{}
\Mis{c068}{H69-3}{1869c, p.~3}{\(wu\)}{\(ww\)}{}
\Mis{c069}{H69-3}{1869c, p.~3}{\(\xi\)}{\(\zeta\)}{}
\Mis{c070}{H69-5}{1869c, p.~5}{\(\nu'\)}{\(\mu''\)}{}
\Mis{c071}{H69-9}{1869c, p.~9}{inventorum}{inventarum}{}
\Mis{c072}{H69-10}{1869c, p.~10}{4}{3}{so also in the edition of 1932}
\Mis{c073}{H69-11}{1869c, p.~11}{\(\nu''\)}{\(r''\)}{}
\Mis{c074}{H69-11}{1869c, p.~11}{\(\nu''\)}{\(r''\)}{}
\Mis{c075}{H69-11}{1869c, p.~11}{\(\nu''\)}{\(r''\)}{}
\Mis{c026}{C72a-133}{1870a, p.~133}{\(w\)}{\(v\)}{his own correction (vol. 73, p. 296)}
\Mis{c027}{C72a-133}{1870a, p.~133}{\(x\)}{\(w\)}{his own correction (vol. 73, p. 296)}
\Mis{c086}{M04-142}{1871b, p.~142}{ist}{zu verstehen ist}{}
\Mis{c087}{M05a-131}{1872a, p.~131}{159}{139}{}
\Mis{c089}{M05a-131}{1872a, p.~131}{\((x_0 x_1)\)}{\((x_0 \ldots x_1)\)}{}
\Mis{c088}{M05a-131}{1872a, p.~131}{\((p \ldots q)\)}{\((p' \ldots q')\)}{}
\Mis{c090}{M05a-132}{1872a, p.~132}{a semicolon}{a comma}{}
\Mis{c091}{M05b-134}{1872b, p.~134}{\(x'''\)}{\(x''\)}{}
\Mis{c076}{H73-35}{1873, p.~35}{Tolouse}{Toulouse}{}
\Mis{c077}{H73-35}{1873, p.~35}{Clairmont}{Clermont}{}
\Mis{c081}{H73-36}{1873, p.~36}{ou}{où}{}
\Mis{c082}{H73-36}{1873, p.~36}{defaut}{défaut}{}
\Mis{c078}{H73-36}{1873, p.~36}{mathematique}{mathématique}{}
\Mis{c079}{H73-36}{1873, p.~36}{voila}{voilà}{}
\Mis{c080}{H73-36}{1873, p.~36}{Arithmetique}{Arithmétique}{}
\Mis{c083}{H73-37}{1873, p.~37}{dificillimis}{difficillimis}{}
\Mis{c084}{H73-40}{1873, p.~40}{interesser}{intéresser}{}
\Mis{c085}{H73-40}{1873, p.~40}{prosperité}{prospérité}{}
\Mis{c191}{N79-130}{1879a, p.~130}{(nothing)}{\(-\)}{the place of the minus sign is empty}
\Mis{c192}{N79-133}{1879a, p.~133}{(nothing)}{\(-\)}{the place of the minus sign is empty}
\Mis{c092}{M15-1}{1879b, p.~1}{richerche}{ricerche}{}
\Mis{c093}{M15-1}{1879b, p.~1}{Academia}{Accademia}{}
\Mis{c094}{M15-6}{1879b, p.~6}{Reihen}{Reihe}{his own correction (vol. 21, p. 591)}
\Mis{c095}{M15-6}{1879b, p.~6}{a comma}{(nothing)}{}
\Mis{c096}{M16b-269}{1880b, p.~269}{\(\varphi\,\)}{\(\varphi_\nu\)}{}
\Mis{c097}{M16c-584}{1880c, p.~584}{Gleichnng}{Gleichung}{}
\Mis{c099}{M16c-584}{1880c, p.~584}{welcher}{welche}{}
\Mis{c098}{M16c-584}{1880c, p.~584}{\(\varrho_1^{\varrho-2}\)}{\(\nu_1^{\varrho-2}\)}{}
\Mis{c100}{M16c-585}{1880c, p.~585}{\(a\)}{\(\alpha\)}{}
\Mis{c101}{M16c-585}{1880c, p.~585}{\(a\)}{\(\alpha\)}{}
\Mis{c102}{M17-355}{1880d, p.~355}{\(P_2\)}{\(P_3\)}{}
\Mis{c103}{M19-588}{1882a, p.~588}{Ulisses}{Ulisse}{}
\Mis{c104}{M19-589}{1882a, p.~589}{ein}{(nothing)}{}
\Mis{c106}{M19-590}{1882a, p.~590}{242}{258}{}
\Mis{c107}{M19-590}{1882a, p.~590}{\(\omega_\gamma\)}{\(\omega_\nu\)}{}
\Mis{c105}{M19-590}{1882a, p.~590}{zu}{(nothing)}{}
\Mis{c109}{M19-594}{1882a, p.~594}{\(\omega^\lambda\)}{\(\omega_\lambda\)}{}
\Mis{c108}{M19-594}{1882a, p.~594}{a semicolon}{a colon}{}
\Mis{c110}{M20-114}{1882b, p.~114}{(nothing)}{, welches mit \(a\) gleiche Dimensionenzahl hat,}{his own correction (vol. 21, p. 591)}
\Mis{c111}{M20-118}{1882b, p.~118}{\(A\)}{\(A'\)}{}
\Mis{c112}{M20-120}{1882b, p.~120}{Kreischaar}{Kreisschaar}{}
\Mis{c113}{M20-120}{1882b, p.~120}{geraden}{Geraden}{}
\Mis{c114}{M21a-56}{1883a, p.~56}{(nothing)}{, falls nicht \(c\) und \(d\) isolirte Punkte von \(Q\) sind,}{his own correction (vol. 21, p. 591)}
\Mis{c115}{M21a-56}{1883a, p.~56}{(nothing)}{auch im letzteren Falle}{his own correction (vol. 21, p. 591)}
\Mis{c116}{M21b-547}{1883b, p.~547}{257}{258}{so also in the edition of 1932}
\Mis{c117}{M21b-555}{1883b, p.~555}{gebrauchte}{gebrauchtes}{}
\Mis{c118}{M21b-560}{1883b, p.~560}{veritables}{véritables}{}
\Mis{c119}{M21b-560}{1883b, p.~560}{considerée}{considérée}{}
\Mis{c120}{M21b-560}{1883b, p.~560}{(nothing)}{a comma}{}
\Mis{c121}{M21b-563}{1883b, p.~563}{ntexiste}{existent}{}
\Mis{c122}{M21b-566}{1883b, p.~566}{a comma}{\(+\)}{}
\Mis{c124}{M21b-571}{1883b, p.~571}{sich}{(nothing)}{}
\Mis{c123}{M21b-571}{1883b, p.~571}{Additiongesetz}{Additionsgesetz}{}
\Mis{c125}{M21b-575}{1883b, p.~575}{(nothing)}{eine}{}
\Mis{c126}{M21b-577}{1883b, p.~577}{(nothing)}{a comma}{}
\Mis{c127}{M21b-578}{1883b, p.~578}{(nothing)}{\(+\)}{}
\Mis{c128}{M21b-580}{1883b, p.~580}{\(k_\nu\)}{\(\varkappa_\nu\)}{}
\Mis{c129}{M21b-581}{1883b, p.~581}{verhandenen}{vorhandenen}{}
\Mis{c130}{M21b-586}{1883b, p.~586}{(nothing)}{a comma}{}
\Mis{c131}{M21b-587}{1883b, p.~587}{(nothing)}{“}{}
\Mis{c133}{M21b-588}{1883b, p.~588}{(nothing)}{\()\)}{}
\Mis{c132}{M21b-588}{1883b, p.~588}{(}{(nothing)}{}
\Mis{c134}{M21b-590}{1883b, p.~590}{Jourdin}{Jourdain}{}
\Mis{c135}{M21b-590}{1883b, p.~590}{\(o\)}{\(0\)}{}
\Mis{c136}{M21b-590}{1883b, p.~590}{ans}{aus}{}
\Mis{c137}{M21b-590}{1883b, p.~590}{desselben}{derselben}{}
\Mis{c001}{A02-409}{1883c, p.~409}{SITUES}{SITUÉS}{}
\Mis{c002}{A02-411}{1883c, p.~411}{(nothing)}{a full stop}{}
\Mis{c138}{M23-454}{1884a, p.~454}{1)}{1))}{}
\Mis{c139}{M23-455}{1884a, p.~455}{\(H_\nu\)}{\(H_{(\nu)}\)}{}
\Mis{c140}{M23-456}{1884a, p.~456}{(nothing)}{a comma}{}
\Mis{c141}{M23-460}{1884a, p.~460}{\(i_1 < i_2 < \cdots\)}{\(i_2 < i_3 < \cdots\)}{}
\Mis{c142}{M23-461}{1884a, p.~461}{\(p_{i_{\nu-1}}\)}{\(p_{i_\nu-1}\)}{}
\Mis{c143}{M23-463}{1884a, p.~463}{\(P^{(\gamma'}\)}{\(P^{(\gamma')}\)}{}
\Mis{c144}{M23-466}{1884a, p.~466}{(nothing)}{a comma}{}
\Mis{c145}{M23-467}{1884a, p.~467}{3}{4}{so also in the edition of 1932}
\Mis{c146}{M23-470}{1884a, p.~470}{(nothing)}{a comma}{}
\Mis{c147}{M23-474}{1884a, p.~474}{a semicolon}{a colon}{}
\Mis{c148}{M23-475}{1884a, p.~475}{\(Q_1\)}{\(Q\)}{}
\Mis{c149}{M23-477}{1884a, p.~477}{beweisende}{beweisender}{}
\Mis{c150}{M23-479}{1884a, p.~479}{E}{F}{}
\Mis{c151}{M23-481}{1884a, p.~481}{Mächtigket}{Mächtigkeit}{}
\Mis{c152}{M23-482}{1884a, p.~482}{\(\varphi_2\)}{\(\varphi_{\varkappa_2}\)}{}
\Mis{c153}{M23-483}{1884a, p.~483}{a full stop}{a comma}{}
\Mis{c154}{M23-484}{1884a, p.~484}{\(\alpha_\nu\)}{\(a_\nu\)}{}
\Mis{c155}{M23-485}{1884a, p.~485}{a full stop}{a comma}{}
\Mis{c156}{M23-486}{1884a, p.~486}{1}{15}{so also in the edition of 1932}
\Mis{c157}{M23-486}{1884a, p.~486}{2}{16}{so also in the edition of 1932}
\Mis{c159}{M23-487}{1884a, p.~487}{1}{15}{so also in the edition of 1932}
\Mis{c158}{M23-487}{1884a, p.~487}{2}{16}{so also in the edition of 1932}
\Mis{c160}{M23-487}{1884a, p.~487}{4}{18}{so also in the edition of 1932}
\Mis{c161}{M23-487}{1884a, p.~487}{4}{18}{so also in the edition of 1932}
\Mis{c162}{M23-487}{1884a, p.~487}{1}{15}{so also in the edition of 1932}
\Mis{c163}{M23-487}{1884a, p.~487}{1}{15}{so also in the edition of 1932}
\Mis{c164}{M23-487}{1884a, p.~487}{(nothing)}{ist}{}
\Mis{c003}{A04-381}{1884b, p.~381}{a}{à}{}
\Mis{c004}{A04-381}{1884b, p.~381}{leur}{leurs}{}
\Mis{c005}{A04-383}{1884b, p.~383}{\(\varphi_2\)}{\(\varphi_{k_2}\)}{}
\Mis{c006}{A04-383}{1884b, p.~383}{rélation}{relation}{}
\Mis{c007}{A04-385}{1884b, p.~385}{Certe}{Certes}{}
\Mis{c008}{A04-386}{1884b, p.~386}{\(c_\mu\)}{\(c_\rho\)}{}
\Mis{c009}{A04-387}{1884b, p.~387}{appellons}{appelons}{}
\Mis{c010}{A04-387}{1884b, p.~387}{resulte}{résulte}{}
\Mis{c011}{A04-387}{1884b, p.~387}{a}{à}{}
\Mis{c012}{A04-387}{1884b, p.~387}{ceux}{celles}{}
\Mis{c013}{A04-388}{1884b, p.~388}{ou}{où}{}
\Mis{c014}{A04-389}{1884b, p.~389}{peut être}{peut-être}{}
\Mis{c015}{A04-389}{1884b, p.~389}{tous}{toutes}{}
\Mis{c016}{A04-390}{1884b, p.~390}{il}{ils}{}
\Mis{c018}{A04-391}{1884b, p.~391}{\(\leqq a_\nu\)}{\(\geqq a_\nu\)}{}
\Mis{c017}{A04-391}{1884b, p.~391}{intermédiares}{intermédiaires}{}
\Mis{c019}{A04-392}{1884b, p.~392}{ou}{où}{}
\Mis{c273}{R84-267}{1884c, col.~267}{Schuhmacher}{Schumacher}{}
\Mis{c274}{R85-729}{1885a, col.~729}{fallen«}{fallen}{}
\Mis{c020}{A07-109}{1885b, p.~109}{a semicolon}{a colon}{}
\Mis{c021}{A07-111}{1885b, p.~111}{das}{dass}{}
\Mis{c022}{A07-115}{1885b, p.~115}{(nothing)}{\(\alpha\)}{}
\Mis{c023}{A07-118}{1885b, p.~118}{Gewissen}{gewissen}{}
\Mis{c024}{A07-120}{1885b, p.~120}{(nothing)}{\(U +\)}{by (14) and (17)}
\Mis{c025}{A07-124}{1885b, p.~124}{derselben}{desselben}{}
\Mis{c193}{P88-225}{1886, p.~225}{(nothing)}{“}{}
\Mis{c194}{P88-225}{1886, p.~225}{(nothing)}{a full stop}{}
\Mis{c195}{P88-226}{1886, p.~226}{nnd}{und}{}
\Mis{c196}{P88-227}{1886, p.~227}{Erkenn nis}{Erkenntnis}{}
\Mis{c197}{P88-229}{1886, p.~229}{mathemathica}{mathematica}{}
\Mis{c198}{P88-232}{1886, p.~232}{A}{O}{Otto Flügel, as on p. 253 of vol. 91}
\Mis{c199}{P91a-84}{1887a, p.~84}{Äehnlichkeit}{Ähnlichkeit}{}
\Mis{c200}{P91a-84}{1887a, p.~84}{a comma}{(nothing)}{}
\Mis{c201}{P91a-85}{1887a, p.~85}{συνκείμενον}{συγκείμενον}{}
\Mis{c202}{P91a-86}{1887a, p.~86}{a full stop}{a comma}{}
\Mis{c203}{P91a-87}{1887a, p.~87}{Génève}{Genève}{}
\Mis{c204}{P91a-87}{1887a, p.~87}{occassion}{occasion}{}
\Mis{c205}{P91a-88}{1887a, p.~88}{répétées}{répétés}{}
\Mis{c206}{P91a-88}{1887a, p.~88}{(nothing)}{a full stop}{}
\Mis{c207}{P91a-88}{1887a, p.~88}{\()\)}{(nothing)}{}
\Mis{c208}{P91a-90}{1887a, p.~90}{\()\)}{(nothing)}{}
\Mis{c209}{P91a-91}{1887a, p.~91}{sie}{Sie}{}
\Mis{c210}{P91a-92}{1887a, p.~92}{Bedauren}{Bedauern}{}
\Mis{c211}{P91a-92}{1887a, p.~92}{ihre}{Ihre}{}
\Mis{c212}{P91a-92}{1887a, p.~92}{Notwenwendigkeit}{Notwendigkeit}{}
\Mis{c214}{P91a-94}{1887a, p.~94}{(nothing)}{a full stop}{}
\Mis{c213}{P91a-94}{1887a, p.~94}{(nothing)}{a full stop}{}
\Mis{c216}{P91a-95}{1887a, p.~95}{\(b,^{(\nu)}\)}{\(b^{(\nu)}\)}{}
\Mis{c217}{P91a-95}{1887a, p.~95}{\(a,^{(\nu)}\)}{\(a^{(\nu)}\)}{}
\Mis{c215}{P91a-95}{1887a, p.~95}{uud}{und}{}
\Mis{c218}{P91a-97}{1887a, p.~97}{(nothing)}{a comma}{}
\Mis{c219}{P91a-97}{1887a, p.~97}{der}{von}{his own correction (vol. 91, p. 252)}
\Mis{c221}{P91a-100}{1887a, p.~100}{systematique}{systématique}{}
\Mis{c222}{P91a-100}{1887a, p.~100}{(nothing)}{a full stop}{}
\Mis{c220}{P91a-100}{1887a, p.~100}{Nährungsbrüchen}{Näherungsbrüchen}{}
\Mis{c223}{P91a-101}{1887a, p.~101}{(nothing)}{a full stop}{}
\Mis{c224}{P91a-104}{1887a, p.~104}{Orduungszahl}{Ordnungszahl}{}
\Mis{c225}{P91a-106}{1887a, p.~106}{(nothing)}{a full stop}{}
\Mis{c226}{P91a-109}{1887a, p.~109}{συνκατηγορηματικως}{συγκατηγορηματικῶς}{}
\Mis{c227}{P91a-109}{1887a, p.~109}{(nothing)}{a full stop}{}
\Mis{c228}{P91a-110}{1887a, p.~110}{(nothing)}{a full stop}{}
\Mis{c229}{P91a-111}{1887a, p.~111}{(nothing)}{a full stop}{}
\Mis{c230}{P91a-111}{1887a, p.~111}{Géometrie}{Géométrie}{}
\Mis{c231}{P91a-114}{1887a, p.~114}{Guilio}{Giulio}{}
\Mis{c232}{P91a-114}{1887a, p.~114}{a full stop}{(nothing)}{}
\Mis{c233}{P91a-119}{1887a, p.~119}{arithmetique}{arithmétique}{}
\Mis{c234}{P91a-119}{1887a, p.~119}{reellen}{rationalen}{}
\Mis{c235}{P91a-120}{1887a, p.~120}{(nothing)}{4.}{his own correction (vol. 91, p. 252)}
\Mis{c236}{P91a-121}{1887a, p.~121}{bei}{(nothing)}{his own correction (vol. 91, p. 252)}
\Mis{c237}{P91a-123}{1887a, p.~123}{Toricelli}{Torricelli}{}
\Mis{c238}{P91a-124}{1887a, p.~124}{a comma}{a full stop}{}
\Mis{c239}{P91a-125}{1887a, p.~125}{nicht}{nichts}{}
\Mis{c240}{P91b-252}{1887b, p.~252}{the space before the full stop}{the space behind it}{}
\Mis{c241}{P91b-253}{1887b, p.~253}{(nothing)}{“}{}
\Mis{c243}{P91b-256}{1887b, p.~256}{a full stop}{(nothing)}{}
\Mis{c242}{P91b-256}{1887b, p.~256}{eadam}{eadem}{}
\Mis{c246}{P91b-258}{1887b, p.~258}{c. 4, 203a 20}{c. 6, 207a 1}{so also in the edition of 1932}
\Mis{c244}{P91b-258}{1887b, p.~258}{posit}{possit}{}
\Mis{c245}{P91b-258}{1887b, p.~258}{ἁς}{ὡς}{}
\Mis{c247}{P91b-261}{1887b, p.~261}{1871}{1872}{so also in the edition of 1932}
\Mis{c248}{P91b-262}{1887b, p.~262}{περί}{περὶ}{}
\Mis{c252}{P91b-263}{1887b, p.~263}{Origines}{Origenes}{}
\Mis{c254}{P91b-263}{1887b, p.~263}{(}{[}{the bracket is closed as ]}
\Mis{c253}{P91b-263}{1887b, p.~263}{Origines}{Origenes}{}
\Mis{c249}{P91b-263}{1887b, p.~263}{uuiversa}{universa}{}
\Mis{c251}{P91b-263}{1887b, p.~263}{p}{q}{}
\Mis{c250}{P91b-263}{1887b, p.~263}{impossible}{impossibile}{}
\Mis{c255}{P91b-264}{1887b, p.~264}{daß,}{, daß}{}
\Mis{c256}{P91b-267}{1887b, p.~267}{(nothing)}{a full stop}{}
\Mis{c257}{P91b-267}{1887b, p.~267}{51}{266}{the numbers 51, 50 and 32 do not fit the journal; the edition of 1932 has 61}
\Mis{c258}{P91b-269}{1887b, p.~269}{(nothing)}{zu}{}
\Mis{c259}{P91b-269}{1887b, p.~269}{50}{266}{}
\Mis{c260}{P91b-270}{1887b, p.~270}{32}{259}{so also in the edition of 1932}
\Mis{c261}{P92-240}{1888, p.~240}{νοηθοὶ}{νοητοὶ}{}
\Mis{c262}{P92-241}{1888, p.~241}{κατά}{κατὰ}{}
\Mis{c263}{P92-241}{1888, p.~241}{a comma}{(nothing)}{}
\Mis{c264}{P92-242}{1888, p.~242}{(nothing)}{a full stop}{}
\Mis{c265}{P92-246}{1888, p.~246}{letzteren}{letzterem}{}
\Mis{c266}{P92-254}{1888, p.~254}{Ordnungsrichtnng}{Ordnungsrichtung}{}
\Mis{c267}{P92-258}{1888, p.~258}{(nothing)}{\(0,\)}{}
\Mis{c268}{P92-259}{1888, p.~259}{(nothing)}{a comma}{}
\Mis{c269}{P92-261}{1888, p.~261}{\(g^s\)}{\(g_s\)}{}
\Mis{c270}{P92-263}{1888, p.~263}{a comma}{(nothing)}{}
\Mis{c271}{P92-264}{1888, p.~264}{\(t'^{n - 1}\)}{\(t'_{n - 1}\)}{}
\Mis{c272}{P92-264}{1888, p.~264}{32}{33}{so also in the edition of 1932}
\Mis{c165}{M46-490}{1895a, p.~490}{\(E\)}{\(E'\)}{}
\Mis{c166}{M46-491}{1895a, p.~491}{(nothing)}{a semicolon}{}
\Mis{c167}{M46-493}{1895a, p.~493}{3}{2}{so also in the edition of 1932}
\Mis{c168}{M46-501}{1895a, p.~501}{Géometrie}{Géométrie}{}
\Mis{c169}{M46-507}{1895a, p.~507}{(nothing)}{a comma}{}
\Mis{c170}{M46-510}{1895a, p.~510}{.“}{‘.}{}
\Mis{c171}{M46-512}{1895a, p.~512}{welch ein}{welche in}{}
\Mis{c275}{R95-104}{1895b, p.~104}{\(: x^{\alpha})\)}{\() : x^{\alpha}\)}{}
\Mis{c276}{R95-106}{1895b, p.~106}{fur}{für}{}
\Mis{c277}{R95-106}{1895b, p.~106}{bestehten}{bestehen}{}
\Mis{c278}{R95-107}{1895b, p.~107}{Fallen}{Fällen}{}
\Mis{c280}{R95-107}{1895b, p.~107}{Grössersein}{Grösserseins}{}
\Mis{c279}{R95-107}{1895b, p.~107}{\(x_2\)}{\(y_2\)}{}
\Mis{c281}{R95-108}{1895b, p.~108}{Géomètrie}{Géométrie}{}
\Mis{c284}{R95-109}{1895b, p.~109}{: ».}{»:}{}
\Mis{c282}{R95-109}{1895b, p.~109}{Zuzatz}{Zusatz}{}
\Mis{c283}{R95-109}{1895b, p.~109}{unentberliche}{unentbehrliche}{}
\Mis{c172}{M49-208}{1897, p.~208}{(nothing)}{a comma}{}
\Mis{c173}{M49-209}{1897, p.~209}{wohlgeordnete}{wohlgeordneten}{}
\Mis{c174}{M49-209}{1897, p.~209}{znsammengenommen}{zusammengenommen}{}
\Mis{c175}{M49-212}{1897, p.~212}{uud}{und}{}
\Mis{c176}{M49-213}{1897, p.~213}{(nothing)}{“}{}
\Mis{c177}{M49-215}{1897, p.~215}{\(B\)}{\(G\)}{}
\Mis{c179}{M49-223}{1897, p.~223}{(nothing)}{a comma}{}
\Mis{c178}{M49-223}{1897, p.~223}{\(f_\nu\)}{\(f_\nu,\)}{}
\Mis{c180}{M49-223}{1897, p.~223}{a full stop}{a comma}{}
\Mis{c181}{M49-224}{1897, p.~224}{(nothing)}{\(+\)}{}
\Mis{c182}{M49-224}{1897, p.~224}{(nothing)}{\(+\)}{}
\Mis{c183}{M49-226}{1897, p.~226}{(nothing)}{\('\)}{}
\Mis{c184}{M49-227}{1897, p.~227}{14}{15}{}
\Mis{c185}{M49-228}{1897, p.~228}{14}{15}{}
\Mis{c186}{M49-228}{1897, p.~228}{(nothing)}{“}{}
\Mis{c187}{M49-228}{1897, p.~228}{\(\overline{\overline{\alpha_0 - \omega}}\)}{\(\overline{\alpha_0 - \omega}\)}{}
\Mis{c188}{M49-228}{1897, p.~228}{\(\overline{\overline{\alpha_0 - \omega}}\)}{\(\overline{\alpha_0 - \omega}\)}{}
\Mis{c189}{M49-242}{1897, p.~242}{\(\gamma\)}{\(\gamma_\nu\)}{}
\Mis{c190}{M49-246}{1897, p.~246}{19}{18}{}
\Mis{c301}{Z32-444}{1899, p.~444}{‘}{“}{}
\Mis{c302}{Z32-446}{1899, p.~446}{\(\bar{\Omega}\)}{\(\bar{\bar{\Omega}}\)}{}
\Mis{c303}{Z32-450}{1899, p.~450}{Korrolare}{Korollare}{}
\Mis{c304}{Z32-450}{1899, p.~450}{(nothing)}{von}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They say where some quotations and allusions come from, who some of the people are, and what became of questions that Cantor left open.\par
\Subhead{People, quotations and allusions}
\KSym{H73-35}{1873, p.~35}{Fermat's year of birth}{The first printing has 1608. The edition of 1932 changed this to 1601, the usual date then. Cantor's date is the better one: the mathematician was most probably born at the end of 1607 (K.~Barner, \href{https://doi.org/10.5802/afst.1231}{Ann.\ Fac.\ Sci.\ Toulouse (6) 18, special issue (2009), 119--135}).}
\KSym{H73-37}{1873, p.~37}{Some facts of the talk}{Fermat died in Castres. The Nikolaus Bernoulli who wrote the preface to the \emph{Ars conjectandi} was Jacob's nephew. Condorcet's \emph{Essai} came out in 1785 (\Go{en-f-H73-39}{1873, p.~39}). The method of least squares was first printed by Legendre, in 1805, and Gauss finds an orbit from three observations (\Go{en-f-H73-40}{1873, p.~40}). And Cardano had calculated the chances in games of dice in the century before Pascal and Fermat, in a book that was printed only in 1663.}
\KSym{M21b-572}{1883b, p.~572}{Leucippus and Democritus}{They were the first atomists. One would expect them beside Epicurus and Lucretius, who took over their atoms, and not beside Aristotle.}
\KSym{M21b-588}{1883b, p.~588}{Haller on eternity}{The line is from Albrecht von Haller's \emph{Unvollkommenes Gedicht über die Ewigkeit} (1736). He piles up ``monstrous numbers, mountains of millions'', time upon time and world upon world; and when he looks back to eternity from that dreadful height, all the power of number is still no part of it.}
\KSym{R84-266}{1884c, col.~266}{Let no one enter who knows no geometry}{Words said to have stood over Plato's door. This wording is in the \emph{Chiliades} of John Tzetzes, of the twelfth century.}
\KSym{R85-728}{1885a, col.~728}{Frege's answer}{Frege replied in the same volume of the journal, column 1030.}
\KSym{P91a-88}{1887a, p.~88}{Ben Akiba}{The old rabbi in Karl Gutzkow's tragedy \emph{Uriel Acosta} (1846). To everything new he answers: ``Und alles ist schon einmal dagewesen'', it has all been here before (act~IV, scene~2).}
\KSym{P91a-89}{1887a, p.~89}{The eternal number}{The words are Jacobi's. They end a parody of Schiller's poem ``Archimedes und der Schüler'' that he wrote to Alexander von Humboldt after the discovery of Neptune, and Kronecker printed it (\emph{Über den Zahlbegriff}, Journal für die reine und angewandte Mathematik 101 (1887), p.~338). A young man wants to be taught the divine art that has done astronomy such splendid service and found one more planet behind Uranus. It was divine, the wise man answers, before it ever explored the cosmos; what you see there is only a reflection.}
\KSym{P91a-105}{1887a, p.~105}{The great theologian}{Cardinal Johannes Baptist Franzelin, who died in Rome on 11~December 1886.}
\KSym{P91a-117}{1887a, p.~117}{Habent sua fata libelli}{The end of a verse of Terentianus Maurus (\emph{De litteris, de syllabis, de metris}, verse 1286). The whole verse says that it depends on what the reader can grasp: ``Pro captu lectoris habent sua fata libelli.'' The ``other journal'' was \emph{Acta Mathematica}. The paper that Cantor withdrew was printed in 1970 (I.~Grattan-Guinness, \href{https://doi.org/10.1007/BF02394569}{Acta Math.\ 124, 65--107}).}

\KSym{M46-481}{1895a, p.~481}{The three mottos}{The first is Newton's, from the General Scholium that he added to the \emph{Principia} in 1713. The second is Francis Bacon's, from the preface to \emph{Prodromi, sive Anticipationes Philosophiae Secundae} (\emph{Works}, ed.\ Spedding, Ellis and Heath, volume~V, Boston 1862, p.~182). Bacon has just spoken of Solon, who gave his citizens not the best laws, but the best that they would have accepted; a philosopher, he says, has no such choice. The third is Seneca's, from the \emph{Naturales quaestiones} (VII, 25, 4), where he speaks of the comets.}
\KSym{Z32-443}{1899, p.~443}{One letter or two?}{The edition of 1932, from which these letters are taken, prints under July~28 what Cantor wrote in two letters. The second one, of August~3, begins with the words ``If we start from the concept of a definite multiplicity''. That is the letter he means at the end (\Go{en-f-Z32-450}{1899, p.~450}). The two are printed apart in the edition of his letters by H.~Meschkowski and W.~Nilson (\emph{Georg Cantor: Briefe}, Berlin 1991).}
\Subhead{What became of it}
\KSym{D67-8}{1867, p.~8}{How large is the smallest solution?}{The bound with \(\frac43\) can be improved: if the equation has a solution in integers, not all zero, then it has one with \(|X|\leqq\sqrt{|a'a''|}\), \(|Y|\leqq\sqrt{|aa''|}\), \(|Z|\leqq\sqrt{|aa'|}\) (L.~Holzer, \href{https://doi.org/10.4153/CJM-1950-021-0}{Canad.\ J.\ Math.\ 2 (1950), 238--244}; a short proof is due to L.~J.~Mordell, \href{https://doi.org/10.1016/0022-314X(69)90019-5}{J.~Number Theory 1 (1969), 1--3}).}
\KSym{M05a-130}{1872a, p.~130}{Which points may be left out?}{Here the exceptional points may form a set whose \(\nu\)th derived set is empty, with a finite \(\nu\). In fact any countable set may be left out. The story of these theorems, down to the sets of uniqueness of our time, is told by R.~Cooke (\href{https://doi.org/10.1007/BF01886630}{Arch.\ Hist.\ Exact Sci.\ 45 (1993), 281--334}).}

\KSym{C84-257}{1878, p.~257}{Only two cardinalities on the line?}{This is the continuum hypothesis, stated for the first time. In 1883 Cantor hopes to have a strict proof soon (\Go{en-f-M21b-574}{1883b, p.~574}), and in 1884 he proves the theorem for closed sets and announces the rest for ``later sections'' that never came (\Go{en-f-M23-488}{1884a, p.~488}). The usual axioms of set theory cannot refute it (K.~Gödel, \href{https://doi.org/10.1073/pnas.24.12.556}{Proc.\ Nat.\ Acad.\ Sci.\ 24 (1938), 556--557}) and cannot prove it (P.~J.~Cohen, \href{https://doi.org/10.1073/pnas.50.6.1143}{the same journal, 50 (1963), 1143--1148}).}
\KSym{N79-127}{1879a, p.~127}{Can a line and a plane be matched continuously?}{That dimension is preserved when a one-to-one correspondence is continuous in both directions is true, but this proof has a gap. The step from \(n-1\) to \(n\) (\Go{en-f-N79-134}{1879a, p.~134}) uses that \(z'\), too, depends continuously on \(Z'\), and this is not shown. E.~Jürgens pointed to the gap in 1899 (Jahresbericht der Deutschen Mathematiker-Vereinigung~7, p.~53; there the two letters are interchanged). L.~E.~J.~Brouwer gave the first complete proof for every dimension (\href{https://doi.org/10.1007/BF01461154}{Math.\ Ann.\ 70 (1911), 161--165}). D.~M.~Johnson has told the history of the question (\href{https://doi.org/10.1007/BF00327627}{Arch.\ Hist.\ Exact Sci.\ 20 (1979), 97--188}).}
\KSym{A02-414}{1883c, p.~414}{The theorem of Cantor and Bendixson}{The theorem that every closed set consists of a perfect set and a set that is at most countable now bears both their names. What Bendixson wrote to Cantor stands in the same volume of \emph{Acta Mathematica}, right after this paper (\href{https://doi.org/10.1007/bf02415227}{Acta Math.\ 2 (1883), 415--429}).}
\KSym{M21b-550}{1883b, p.~550}{A law of thought}{That every set can be well-ordered Cantor promised to come back to, and he never printed a proof. E.~Zermelo derived it from the axiom of choice (\href{https://doi.org/10.1007/BF01445300}{Math.\ Ann.\ 59 (1904), 514--516}).}
\KSym{M21b-582}{1883b, p.~582}{A set between two sets of the same cardinality}{The general theorem that Cantor singles out here is now called the Cantor--Bernstein or Schröder--Bernstein theorem. Dedekind's proof stands at the end of this book, in his letter of 29~August 1899 (\Go{en-f-Z32-449}{1899, p.~449}).}
\KSym{M21b-590}{1883b, p.~590}{A perfect set that is nowhere dense}{This is the Cantor set: what is left of a line when its middle third is taken out, then the middle third of each of the two pieces, and so on. H.~J.~S.~Smith had described a set of the same kind eight years before (\href{https://doi.org/10.1112/plms/s1-6.1.140}{Proc.\ London Math.\ Soc.\ 6 (1874/75), 140--153}). The continuous function that rises from \(0\) to \(1\) and is constant on every gap of the set stands in the paper in French of 1884 (\Go{en-f-A04-387}{1884b, p.~387}); it is known as the Cantor function, or the devil's staircase (\href{https://doi.org/10.1016/j.exmath.2005.05.002}{Expo.\ Math.\ 24 (2006), 1--37}).}
\KSym{P91a-112}{1887a, p.~112}{Are there no infinitely small magnitudes?}{Cantor never accepted them, and he believed that he could prove them impossible.
But ordered systems of magnitudes that contain them were being built in those very years, by Stolz, Veronese and Levi-Civita, and they are free of contradiction. P.~Ehrlich has told the story (\href{https://doi.org/10.1007/s00407-005-0102-4}{Arch.\ Hist.\ Exact Sci.\ 60 (2006), 1--121}). In 1961 A.~Robinson founded the differential calculus itself on infinitely small numbers (\href{https://doi.org/10.1016/s1385-7258(61)50044-3}{Indag.\ Math.\ (Proceedings) 64, 432--440}).}
\KSym{P91b-270}{1887b, p.~270}{All cardinal numbers as one set}{Here Cantor speaks of the well-ordered set of all cardinal numbers, and he does so again in 1892 (\Go{en-f-J01-77}{1892, p.~77}). In 1897 he still calls the ordinal numbers, all together, a set (\Go{en-f-M49-216}{1897, p.~216}). In the letters of 1899 he shows that this leads to a contradiction, and he no longer counts such collections as sets (\Go{en-f-Z32-445}{1899, p.~445}, \Go{en-f-Z32-446}{1899, p.~446}).}
\KSym{P92-258}{1888, p.~258}{How many order types are there?}{For the twofold types of \(m\) elements these formulas give \(1,\ 4,\ 24,\ 196,\ 2016,\ 24976,\ \ldots\) pure ones and \(1,\ 5,\ 33,\ 281,\ 2961,\ 37277,\ \ldots\) in all. The same numbers count matrices without an empty row or column whose entries add up to \(m\): with the entries 0 and 1 in the first case, with any whole numbers from 0 on in the second (\href{https://oeis.org/A101370}{OEIS A101370}, \href{https://oeis.org/A120733}{A120733}). All of Cantor's formulas and tables for these numbers were compared by computer with a direct count of the types. They are right.}
\KSym{M46-493}{1895a, p.~493}{Choosing without end}{To find a countable set in any infinite set, Cantor takes out one element after another, though no rule says which. That this can go on forever is a form of the axiom of choice. Zermelo stated it in 1904 (\href{https://doi.org/10.1007/BF01445300}{Math.\ Ann.\ 59, 514--516}).}
\KSym{M49-242}{1897, p.~242}{The smallest \(\varepsilon\)-number}{The number \(\varepsilon_0=E(1)\) came back in 1936, when G.~Gentzen used induction up to \(\varepsilon_0\) to prove that arithmetic is free of contradiction (\href{https://doi.org/10.1007/BF01565428}{Math.\ Ann.\ 112 (1936), 493--565}).}
\KSym{Z32-443}{1899, p.~443}{Collections that cannot be thought of as finished}{C.~Burali-Forti had printed the contradiction about the series of all ordinal numbers in 1897 (\href{https://doi.org/10.1007/BF03015911}{Rend.\ Circ.\ Mat.\ Palermo 11, 154--164}). Zermelo's axioms (\href{https://doi.org/10.1007/BF01449999}{Math.\ Ann.\ 65 (1908), 261--281}) draw a line of another kind between what is a set and what is not. Cantor's rule that of two equivalent multiplicities both are sets or neither is (\Go{en-f-Z32-444}{1899, p.~444}) came back later as the axiom of replacement (A.~Fraenkel, \href{https://doi.org/10.1007/BF01457986}{Math.\ Ann.\ 86 (1922), 230--237}).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Georg Cantor, \emph{Contributions to the Founding of the Theory of Transfinite Numbers}, translated by Philip E.~B.~Jourdain (Chicago and London: Open Court, 1915). The papers of 1895 and 1897, with a long introduction that puts many words of the earlier papers into English.\enspace\href{https://archive.org/details/contributionstof00cant}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-30}{30}, \Go{g-34}{34}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-61}{61}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-89}{89}, \Go{g-90}{90}}
\GRef{2}{Bertrand Russell, \emph{The Principles of Mathematics}, volume~I (Cambridge: University Press, 1903). The first large English book that works with Cantor's ideas.}{\Go{g-7}{7}, \Go{g-14}{14}, \Go{g-17}{17}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-29}{29}, \Go{g-38}{38}, \Go{g-50}{50}, \Go{g-57}{57}, \Go{g-60}{60}, \Go{g-64}{64}, \Go{g-68}{68}}
\GRef{3}{W.~H.~Young and Grace Chisholm Young, \emph{The Theory of Sets of Points} (Cambridge: University Press, 1906).\enspace\href{https://archive.org/details/theoryofsetsofpo00youniala}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-3}{3}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-16}{16}, \Go{g-18}{18}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-31}{31}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-49}{49}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-64}{64}, \Go{g-84}{84}, \Go{g-86}{86}, \Go{g-87}{87}, \Go{g-88}{88}, \Go{g-89}{89}, \Go{g-91}{91}}
\GRef{4}{E.~W.~Hobson, \emph{The Theory of Functions of a Real Variable and the Theory of Fourier's Series}, second edition, volume~I (Cambridge: University Press, 1921).\enspace\href{https://archive.org/details/theoryfunctreal01hobsrich}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-3}{3}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-14}{14}, \Go{g-16}{16}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-22}{22}, \Go{g-24}{24}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-31}{31}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-39}{39}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-53}{53}, \Go{g-54}{54}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-65}{65}, \Go{g-84}{84}, \Go{g-85}{85}, \Go{g-86}{86}, \Go{g-87}{87}, \Go{g-88}{88}}
\GRef{5}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-71}{71}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-75}{75}, \Go{g-77}{77}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-83}{83}}
\GRef{6}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~III, \emph{Quadratic and Higher Forms} (Washington: Carnegie Institution, 1923).\enspace\href{https://archive.org/details/historyoftheoryo03dick_0}{\sffamily\footnotesize [Online]}}{\Go{g-72}{72}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-78}{78}, \Go{g-83}{83}}
\GRef{7}{\emph{Encyclopedia of Mathematics} (European Mathematical Society and Springer), read online in December 2026. The words of today; the title of the entry is given.\enspace\href{https://encyclopediaofmath.org}{\sffamily\footnotesize [Online]}}{\Go{g-6}{6}, \Go{g-23}{23}, \Go{g-33}{33}, \Go{g-37}{37}, \Go{g-51}{51}, \Go{g-90}{90}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This edition contains the mathematical and philosophical papers that Georg Cantor published from 1867 to 1897, each after its first printing and in the order in which they appeared, in the original language and in English. It has his two theses in Latin, with the short account of his life and the theses that he defended, the papers in German and French, the title and the foreword of the separate edition of the \emph{Grundlagen} of 1883, the talk on the history of probability, the reviews of Cohen and Frege, the letters that he printed himself or that were printed in his lifetime, and his obituary of Ludwig Scheeffer. At the end stand the letters that he and Richard Dedekind wrote to each other in the summer of 1899.\par
\noindent One paper is still missing: the table for Goldbach's conjecture that he gave to a congress in Caen in 1894 (\emph{Vérification jusqu'à 1000 du théorème empirique de Goldbach}, Association française pour l'avancement des sciences, Compte rendu de la 23\textsuperscript{e} session, pp.~117--134). We found no copy of it that can be read online.\par

\Subhead{The author}
\noindent Georg Cantor was born in St.~Petersburg on 3~March 1845. He studied in Zurich, Berlin and Göttingen, and taught in Halle from 1869 on. He died there on 6~January 1918. In the \Go{en-f-D67-26}{account of his life} that he added to his first thesis he tells of his youth himself.\par
\noindent Ernst Zermelo collected the papers in 1932 (\emph{Gesammelte Abhandlungen mathematischen und philosophischen Inhalts}, Berlin: Springer), with notes of his own and corrections in the text. This edition goes back to the first printings. Philip Jourdain translated the two parts of the last great paper into English (\Go{ref-1}{\emph{Contributions to the Founding of the Theory of Transfinite Numbers}}, 1915), and others have translated single papers since. An English edition of all of them is not known to us. Of the earlier translations only Jourdain's was used, and only for the glossary.\par

\Subhead{Reading the text}
\noindent The papers are cited by the year in which they were printed; where a year has more than one, letters tell them apart, so that 1883b is the \emph{Grundlagen}. The \Go{list-1}{contents} give the page of each paper in both languages. The words at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. Where Cantor refers to a page of his own earlier papers or to a section, the reference is a link.\par

\Subhead{The original text}
\noindent The original text is an AI transcription of 500 printed pages from photographs of the first printings. On 457 of them two AI models read the page independently of each other. On 329 pages the two readings were the same, and the 481 differences on the other 128 pages were all decided on enlarged photographs. A third reading followed on 282 pages: those for which better photographs were found, and a sample of the others. The thesis of 1867 was read from the first printing and compared, word by word and sign by sign, with the printing of 1932, and the talk of 1873 in the same way with the separate printing of 1874. Five pages have had one reading only: the title and foreword of the \emph{Grundlagen}, and pp.~102--104 of 1887a, where the machine reading of the Munich library was corrected against the photograph. The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 304 in all.
\par
\noindent For two pieces the first printing was not at hand: the obituary of Scheeffer (\emph{Bibliotheca Mathematica}, 1885) and the letters of 1899, which were first printed in 1932. They follow the edition of 1932, with its spelling, and only Cantor's and Dedekind's own words are taken from it. In 1888, pp.~261, 263 and~265, the beginnings of five formulas are lost in the binding of the copy that was photographed; they were supplied from the sentences around them.\par

\Subhead{The drawings}
\noindent The six drawings are new and were made after the print. In the table of order types of 1888 (\Go{en-f-P92-255}{p.~255}) the places of the points were read from the photograph by program and compared with the sums and products that Cantor gives for the 47 types. All of them agree.\par

\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Cantor: the short, sure steps of the proofs, the long breath and the pride of the \emph{Grundlagen}, the courtesy of the letters, and the sting when he answers a critic. The formulas were not given to the model to write. A program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph, and corrected. Titles of works stay in their own language, and so do the quotations in Latin, French, Greek and Italian, with an English version at the foot of the page. The \Go{glossary}{glossary} names works in English that use its terms.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 23~December 2026. Claude Opus 5.6 at effort low made the first reading, Claude Sonnet 5.6 at effort low the second, and Claude Opus 5.6 at effort low the third. Claude Opus 5.6 at effort max wrote the programs for the comparisons, decided the differences, assembled the original text, made the drawings, wrote the page on Cantor's way of speaking that the translator received, compiled the glossary, the notation guide and the notes, and set the reader. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort high, in seven separate runs, then read the whole translation beside the original. It proposed 106 changes; all were made, four of them in other words. Claude Opus 5.6 at effort max made 29 more.
\par\smallskip
\noindent The photographs come from the \href{https://gdz.sub.uni-goettingen.de}{Göttinger Digitalisierungszentrum} (\emph{Mathematische Annalen}, \emph{Journal für die reine und angewandte Mathematik}, \emph{Göttinger Nachrichten}, \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung}), from the \href{https://www.digitale-sammlungen.de}{Bavarian State Library in Munich} (\emph{Mathematische Annalen}, \emph{Zeitschrift für Philosophie und philosophische Kritik}, \emph{Rivista di Matematica}, \emph{Deutsche Litteraturzeitung}, the thesis of 1869, the reports of the society in Halle), from the \href{https://archive.org}{Internet Archive} (\emph{Mathematische Annalen}, \emph{Zeitschrift für Mathematik und Physik}, \emph{Acta Mathematica}), and through \href{https://books.google.com}{Google Books} from \href{https://www.google.com/books/edition/_/Nu49AAAAcAAJ}{Ghent University Library} (the thesis of 1867) and the \href{https://www.google.com/books/edition/_/1LPOSWUtK4UC}{Austrian National Library in Vienna} (the title and foreword of the \emph{Grundlagen}). The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/cantor}{on GitHub}.\par\smallskip
\noindent The papers are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, drawings, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}